\documentclass[11pt,twoside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[margin=25mm,bottom=24mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[pagebackref,bookmarksnumbered,colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{bookmark}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or\space(Cited on p.~#2.)\else\space(Cited on pp.~#2.)\fi}

\allowdisplaybreaks[3]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{auxlemma}{Lemma}[section]

\newtheorem{auxprop}[auxlemma]{Proposition}
\theoremstyle{definition}

\newtheorem{inputs}[theorem]{Earlier results}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\p}{\mathfrak p}
\newcommand{\q}{\mathfrak q}

\newcommand{\N}{\mathrm N}
\newcommand{\eps}{\varepsilon}
\newcommand{\HH}{\mathcal H}
\newcommand{\one}{\mathbf 1}
\newcommand{\Real}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\dd}{\,d}
\newcommand{\ii}{\mathrm i}
\newcommand{\al}{\preccurlyeq}

\hypersetup{pdftitle={Prime factors in sextic averages and a zero-free half-plane for unitary Hecke L-functions},pdfauthor={Baiying Liu}}
\title[Prime factors in sextic averages]{Prime factors in sextic averages and a zero-free half-plane for unitary Hecke $L$-functions}
\author[Baiying Liu]{Baiying Liu}
\date{}

\makeatletter

\renewcommand{\part}{\@startsection{part}{0}{\z@}%
  {1.4\linespacing\@plus.4\linespacing}{.45\linespacing}%
  {\normalfont\large\bfseries\centering}}
\def\l@part{\@tocline{0}{11pt plus 1pt}{0pt}{}{\bfseries}}
\def\l@section{\@tocline{1}{2pt}{1pc}{}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2.6pc}{3.2pc}{}}
\newcommand{\resultmark}[2]{%
  \ifnum\value{subsection}>0\relax
    \bookmark[level=3,dest=\@currentHref]{#1 \@currentlabel. #2}%
  \else
    \bookmark[level=2,dest=\@currentHref]{#1 \@currentlabel. #2}%
  \fi}
\makeatother
\begin{document}
\begin{abstract}
Let $F$ be a number field and let $\psi$ be a continuous unitary
Hecke character of $F$. We prove that $L_F(s,\psi)$ has no zeros in
\[
 \Re s>B_{\rm sh},\qquad B_{\rm sh}=0.8475127441296088 ,
\]
at any height. The only possible pole in this region is simple,
at $1+\ii t$ if $\psi=\N_F^{\ii t}$.

We use the finite-order Hecke theorem of OpenAI, Hu's cubic
theta transformation and the sextic functional equation and
moment estimates specified in the introduction. We prescribe
prime divisors in disjoint intervals and evaluate the resulting
sum in two orders. In the first evaluation the principal term
is a Mellin integral involving $1/L_F(s,\psi)$. In the second, two cubic
transformations and a Hecke functional equation give ordinary
and inverse sums with a common sextic twist. A convolution
identity separates the two long inverse factors.

In the ordinary moment we retain the square divisor and
the prime sums on each of two transformed classes. We choose
the length for counting tuples separately on each class
and use a shorter product to estimate the radical.
In the inverse moment we integrate the weighted sum of
the preceding prime deficits and subdivide the return
intervals. The two moment exponents depend on the resulting
integer lengths. We also prove that $B_{\rm sh}$ lies within
$2.35\cdot10^{-16}$ of the infimum of the boundaries attainable
in the separate two-moment comparison under the prescribed
numerical constraints.

The same zero-free region holds for the $L$-functions of all
finite-dimensional continuous unitary representations of the
Weil group of $F$. At $1+\ii t$ the pole order is the multiplicity
of $\N_F^{\ii t}$ in the representation.
\end{abstract}
\maketitle
{\linespread{0.97}\selectfont\tableofcontents}

\section{Introduction}\label{qrh20}

In this paper we study the quasi-Riemann hypothesis for unitary
Hecke and Weil $L$-functions over number fields. The main case is
a Hecke character of infinite order modulo powers of the norm.
We obtain an explicit bound for the real parts of the zeros in
Theorem~\ref{sh:bound}. Sections~\ref{qr21:contact}
and~\ref{qr21:Bperiod} give the first bounds for the estimates of Sections~\ref{qr21:ordinary} and~\ref{qr21:inverse}. Sections~\ref{opt:scope}--\ref{opt:second} refine
both estimates and optimize over $J$. In
Section~\ref{pnew:section} we use the second transfer and a
further change to the inverse estimate. Section~\ref{nq:section}
refines both moment estimates. In Section~\ref{st:section} we
increase the initial lengths and choose the two integers
in Section~\ref{st:integer}. Section~\ref{tr:section} gives the
third transfer. In Section~\ref{wt:section} we refine the two
moment estimates. In Section~\ref{ad:section} we allow the two
moment exponents to vary separately. In Section~\ref{sp:section}
we retain the prime sums at each transformation.
Section~\ref{sh:section} gives the final estimates and the choice of $J$ in
Theorem~\ref{sh:bound}.

Let $F$ be a number field. For a nonzero integral ideal $a$ put
$q_a=\N a=|\mathcal O_F/a|$. We normalize the norm character
$\N_F$ by
\[
 \N_F(a)=q_a,\qquad
 L_F(s,\psi\N_F^{\ii t})=L_F(s-\ii t,\psi).
\]
Let $S$ be a finite set of places containing the archimedean and
ramified places. Write $L_F^S$ for the Euler product outside $S$ and put
\[
 \beta_\psi=\sup\{\Re\rho:L_F(\rho,\psi)=0,\ 0<\Re\rho<1\}.
\]
For unitary $\psi$ the omitted Euler factors are regular and
nonzero in $\Re s>0$. Thus $L_F$ and $L_F^S$ have the same zeros
in the open critical strip, with the same multiplicities.

\begin{theorem}\leavevmode\label{thm:main}
\resultmark{Theorem}{Hecke and Weil L-functions}
Put
\begin{equation}\label{sh:boundary}
 B_{\rm sh}=\frac{1059390930162011}{1250000000000000}
          =0.8475127441296088 .
\end{equation}
Using the results in Section~\ref{intro:inputs}, the following assertions hold for every
number field $F$.
\begin{enumerate}
\item For every continuous unitary Hecke character $\psi$ of $F$,
the nontrivial zeros of $L_F(s,\psi)$ satisfy
\begin{equation}\label{eq:v4strip}
  1-B_{\rm sh}\le\Re\rho\le B_{\rm sh}.
\end{equation}
In fact $L_F(s,\psi)$ is holomorphic and nonzero in
$\Re s>B_{\rm sh}$, apart from the simple pole
at $1+\ii t$ if $\psi=\N_F^{\ii t}$.
\item Let $V$ be a finite-dimensional continuous unitary representation
of the Weil group $W_F$ and put
$m_V(t)=\dim\operatorname{Hom}_{W_F}(\N_F^{\ii t},V)$.
For $\Re s>B_{\rm sh}$ one has
\[
 \ord_s L_F(s,V)=
 \begin{cases}
 -m_V(t),&s=1+\ii t,\quad t\in\R,\\
 0,&\Re s\ne1 .
 \end{cases}
\]
\end{enumerate}
\end{theorem}

In the algebraic
normalization, let $\Psi$ have pure weight $w$ and put
$\psi=\Psi\N_F^{-w/2}$. If $\psi$ is unitary, then
\[
 L_F(s,\Psi)=L_F(s-w/2,\psi),\qquad
 1-B_{\rm sh}+\frac w2\le\Re\rho_\Psi\le B_{\rm sh}+\frac w2
\]
for every nontrivial zero $\rho_\Psi$ of $L_F(s,\Psi)$.

\subsection{Earlier bounds and the three estimates}\label{start20}

We first compare the two estimates in \cite[\S8]{ERH1922} with
the three estimates used in Sections~\ref{v4high:section}
and~\ref{v4tail:sec}. The difference comes from a second
application of the cubic theta transformation to the sum in
Section~\ref{v4ref:section}.

The cubic theta method of OpenAI
\cite[Theorem~1.1]{Q}, \cite[Theorem~1.2]{PRtheta} led to
Hu's exponent $7/8$ for the full unitary family
\cite[Theorems~1.1 and~1.2]{HuQRH}. Further bounds include
$(777-\sqrt{1081})/852$ in \cite[Theorem~1]{Gao},
an exponent near $.873332637445905$ in
\cite[Theorem~7.33]{LiuMixed}, and $13/15$ in Gao
\cite[Theorem~2]{GaoPairs} and in \cite[Theorem~A]{V}.
For the comparison of the two exponents in Gao's argument see
\cite[\S9, p.~15]{GaoPairs}.

\paragraph{The cubic and sextic covers.}
In \cite[(8.2), Proposition~8.1 and (28.5)]{ERH1922} we pair
a cubic theta sum with a sextic Kubota residue. The principal
frequency gives an integral of the reciprocal Hecke $L$-function.
Two reflections of type $A_2$ and a mixed first moment bound the
same sum. For $63/88\le r\le134/187$ the two exponents are
\[
 b_+(r)=\frac{17}{4}-\frac{3r}{2}-5\sqrt{\frac{1-r/2}{3}},
 \qquad b_-(r)=\frac{17r}{6}-\frac76 .
\]
Their comparison gives
\[
 \min_{63/88\le r\le134/187}\max\{b_+(r),b_-(r)\}
 =\frac{2786-935\sqrt3}{1352}=.86281989269\ldots .
\]
The support restrictions in \cite[\S\S22--28]{ERH1922} give
a further absolute improvement.

To see the effect of changing only the first estimate, put
$h_r=1-r/2$ and $0\le\eta\le1/5000$. Then
\[
 \begin{aligned}
 \min_{63/88\le r\le134/187}
       \max\{b_+(r)-\eta h_r,b_-(r)\}
   &=\frac92-\frac{17}{9q_\eta^2},\\
 q_\eta&=\frac{2\sqrt{363-39\eta}-10}{39}.
 \end{aligned}
\]
Indeed $b_-'(r)=17/6$ and
\[
 \frac{d}{dr}(b_+(r)-\eta h_r)
       =-\frac32+\frac{5}{4\sqrt{3h_r}}+\frac\eta2<0 .
\]
With $r=2-2/(3q^2)$, equality of the two entries becomes
$117q^2+60q=104-12\eta$. Its positive root lies in
$(.7206,.7207)$, giving $63/88<r<134/187$. Thus the minimum
occurs at their unique intersection. For $\eta=1/5000$ the
minimum is $.86271392767911\ldots$.

This calculation concerns the two exponents alone. Even if
the first exponent could be decreased arbitrarily, we would
still have
\[
 \max\{b_+(r)-\gamma,b_-(r)\}\ge b_-(63/88)=455/528>B_{\rm sh}
       \qquad(\gamma\ge0).
\]
We therefore change the reflected sum as well.

\paragraph{The second cubic transformation.}
The local identities of Lemmas~\ref{ex:05:pair}
and~\ref{ex:05:cancel} complete the second spherical index.
Proposition~\ref{ex:05:reduction} then gives a sum over
sixth-power-free ideals. The functional equation in
Lemma~\ref{v4tail:shift} puts the ordinary and inverse sums
over the same sextic twist.

Write $y$ for the exponent denoted by $y'$ in
\eqref{v4ref:scales}, and put
\[
 C_x(s)=s-5/6+x/3,\quad v'=2(x+y)-1,\quad
 D'=5x+6y-3,\quad X'=2D'-v'.
\]
The two nonprincipal estimates in Proposition~\ref{ex:06:other}
and the long inverse estimate \eqref{v4tail:long} give the three
comparisons
\[
 \begin{aligned}
 C_x(B_1)+y/2&=C_x(11/20)+5(1-x)/6,\\
 C_x(B_2)+y/2&=C_x(11/12),\\
 C_x(B_3)+y/2&=D'/3+(X'-y)/12 .
 \end{aligned}
\]
We use the analytic estimates at $x=14/25$. Solving these
identities for general $x,y$ gives
\[
 B_1=\frac{83}{60}-\frac56x-\frac y2,\qquad
 B_2=\frac{11}{12}-\frac y2,\qquad
 B_3=2x+\frac94y-\frac7{12}.
\]

\begin{auxlemma}[Comparison of the three exponents]\leavevmode\label{ex:01:balance}
\resultmark{Lemma}{Comparison of the three exponents}
Put $B=2797/3300-e$. If $B_1,B_2\le B$, then
\[
 B_3-B\ge\frac{11e}{2}.
\]
Equality holds precisely when $x=14/25$ and $y=38/275+2e$.
\end{auxlemma}
\begin{proof}
The identity $24B_1+21B_2+10B_3=55\cdot2797/3300$ gives
\[
 10(B_3-B)=55e+24(B-B_1)+21(B-B_2).
\]
Equality in the lemma is equivalent to $B_1=B_2=B$. Solving these
two linear equations gives the asserted values of $x$ and $y$.
\end{proof}

At $e=0$ all three exponents coincide. For $e>0$ we must account
for the difference $11e/2$ by estimating the ordinary and inverse
sums on the same family of twists. This is the role of the prescribed
prime divisors in Sections~\ref{count20}--\ref{exactsection20}.

\subsection{Arithmetic and analytic results used in the proofs}\label{intro:inputs}

In this subsection we specify the results used in
Sections~\ref{sec:notation}--\ref{v4tail:sec}. The choice of
generators outside $S$ enters both the local functional equations
and the moments of the character sums.

\begin{inputs}\label{hyp:v4}
\resultmark{Earlier results}{Arithmetic and analytic results}
\begin{enumerate}
\item For every number field $K$ and every finite-order Hecke
character $\theta$ of $K$, OpenAI
\cite[Theorem~1.1 and Corollary~1.2]{E} gives
\[
 L_K(\rho,\theta)=0,\quad 0<\Re\rho<1
 \quad\Longrightarrow\quad \Re\rho=\tfrac12 .
\]
In particular this applies to power residue characters of
varying conductor.
\item For $K\supset\mu_{12}$ we use Hu's cubic theta transformation
and its local formulas \cite[Propositions~3.1--3.2, Lemmas~3.3--3.4
and Theorem~3.5]{HuQRH}. For the sextic Kubota series we use the
completion, scattering matrix, functional equation and vertical
estimates of \cite[Theorem~9.1, (9.2)--(9.5) and (9.13)]{ERH1922},
and for the quadratic large sieve we use
\cite[Theorem~A.1]{ERH1922}.
\item For the ordinary and inverse moments we use the prescribed
generators and reciprocity of \cite[\S\S2,4]{ERH1922}, the two
orbital summations in \cite[proof of Lemma~6.1, \S\S6.1,6.3]{ERH1922}
and the ordinary fourth moment \cite[Lemma~18.2]{ERH1922}.
The smooth weights are common to the family. The omitted primes
divide a fixed ideal of polynomial norm, with the dependence
on the conductor specified there. Section~\ref{sec:shifts}
determines the dependence of the inverse moment on a fixed
multiplier.
\end{enumerate}
\end{inputs}

\paragraph{The prescribed Hecke character.}
The trace comparison in \cite[Theorem~1.1, p.~3, and
Theorem~31.1, p.~180]{LiuFinite} also gives part~(1) of
\ref{hyp:v4} over every number field.
OpenAI \cite[\S1.2, Table~2.1 and Lemma~3.3]{E} use a weighted
prime count with prescribed Frobenius, following the multiplicity
argument of Stepanov \cite{Stepanov} in Bombieri's formulation
\cite[\S\S I--II]{Bombieri}. Class field theory
\cite[Ch.~V, Theorems~5.3 and~5.5]{Milne} identifies $\theta$
with a character of a finite abelian Galois group.

For $t\in\R$ the first assertion gives
\[
 L_F(s,\theta\N_F^{\ii t})=L_F(s-\ii t,\theta)\ne0
                       \qquad(1/2<\Re s<1).
\]
For $\psi$ of infinite order modulo norm powers we keep its
archimedean component in the inverse sums. In
Lemma~\ref{v4shift:twists} we apply the finite-order theorem
to the quotient
\[
 (\Phi\theta_1)\overline{(\Phi\theta_2)}
       =\theta_1\bar\theta_2,\qquad
       \theta_1,\theta_2\ \text{of finite order}.
\]
Here the common unitary character $\Phi$ may have infinite order
modulo norm powers.

\paragraph{Metaplectic covers and moments.}
The transformation of \cite[Theorem~3.5]{HuQRH} allows marked
primes. For the sextic functional equation, \cite[\S9]{ERH1922}
extends the construction of Brubaker and Bump
\cite[Theorems~1, 4 and~5]{BB} to the continuous character at
infinity. For the quadratic large sieve of Goldmakher and Louvel
\cite[Definition~1 and Theorem~1.1]{GL} we use the proof in
\cite[Appendix~A]{ERH1922} for the generators of
Section~\ref{v4norm:arithmetic}.

For the fourth moment \eqref{v4shift:ordinary} compare
\cite[Theorem~4.2, (4.4)--(4.5)]{HuQRH} at $z=0$, $\kappa=1$.
After conjugation the fixed shift $w$ gives
$Z^q=q_{\operatorname{rad}(w)}$. Apply the estimate to two copies
of each sum with its own omitted Euler factors, and use
\[
 \sum_u |F_1(u)F_2(u)|^2
 \le\left(\sum_u|F_1(u)|^4\right)^{1/2}
     \left(\sum_u|F_2(u)|^4\right)^{1/2}.
\]
Every twist is nonprincipal since the fixed character has
infinite order modulo norm powers.

Starting with the orbital summations and ordinary fourth
moment in part~(3) of \ref{hyp:v4}, Lemma~\ref{v4shift:base}
establishes the two estimates with a fixed multiplier.
Sections~\ref{v4ref:section}--\ref{v4tail:sec} derive the
estimates for the marked sum from absolute convergence in
$\Re s>1$. The preliminary half-plane in
Proposition~\ref{prop:v4prelim} suffices for the successive
transfers of prime factors.

\subsection{The explicit comparison and the strict improvement}\label{ex:01:bounds}

Section~\ref{mark20} first gives a rational bound by fixing
the number of prime factors and their lengths. We then let the
total length of the prescribed primes tend to its upper limit
in Section~\ref{exactsection20}.

\begin{theorem}\leavevmode\label{thm:qrh20}
\resultmark{Theorem}{The rational bound}
Using the results in Section~\ref{intro:inputs}, for every number
field $F$ and every continuous unitary Hecke character $\psi$ of
$F$ we have
\begin{equation}\label{eq:qrh20}
 \beta_\psi\le \frac{2797}{3300}-\frac{3}{78125}
       =\frac{8740229}{10312500}<.847538 .
\end{equation}
\end{theorem}

Since $3/78125=38.4\cdot10^{-6}$, Theorem~\ref{thm:qrh20}
implies both of the weaker rational bounds
\[
 \beta_\psi\le\frac{2797}{3300}-20\cdot10^{-6}
             =\frac{1398467}{1650000}
             <\frac{2797}{3300}-10^{-6}.
\]
The first comparison, Theorem~\ref{thm:exact20}, gives
$B_{\rm c}=.84753238655077338189\ldots$.
Proposition~\ref{prop:scope20} describes the scope of this
comparison. The proof of Theorem~\ref{thm:v4strict} also gives
the periodicity result used in the intermediate comparisons.

The change in the moment estimates is summarized by the
following inequalities. Write $s_F=1-2b$ and $s_I=1-r$,
where $b$ and $r$ are the two lengths in
Lemma~\ref{qr21:Bstarts}. The convolution identity implies
an upper bound for $s_F+2s_I$. The two long moments in
Lemmas~\ref{qr21:F} and~\ref{qr21:I} give separate exclusions,
subject to
\[
 s_F+4\gamma_F\le .231018,\qquad s_I+4\gamma_I\le .2328567,\qquad \gamma_i\le\Gamma_i .
\]
At the limiting parameters $s_F+4\gamma_F=\Xi_F$ and
$\gamma_I=\Gamma_I$. Section~\ref{qr21:Bequation} gives
\begin{equation}\label{eq:v6continuous}
 \begin{gathered}
 P(e)=61875651978-948365298984455e\\
 \qquad{}-681757411543436250e^2-23329775030071640625e^3,\\
 P(e_*)=0,\quad e_*>0,\quad
 B_*=\frac{2797}{3300}-e_*=.84751332140716878858\ldots .
 \end{gathered}
\end{equation}
Proposition~\ref{qr21:Bopt} proves optimality for the continuous
comparison with the two moment estimates fixed. It allows the
cutoffs and the heights of the moments to vary.

With $J=3759460769$ prescribed primes, Corollary~\ref{qr21:Bfixed}
gives $B_{\rm r}^{(0)}<B_*<B_{\rm c}$.
Proposition~\ref{qr21:meshopt} proves optimality in the integer
comparison for this $J$ and bounds the further decrease possible
when $J$ varies. Requiring the comparison also for equal
deficits with $1-8x<t<1$, Proposition~\ref{qr21:varyj}
bounds this possible decrease by $1.446\cdot10^{-16}$.

Lemma~\ref{opt:count} retains a larger term in the number of twists.
Theorem~\ref{opt:fixed} determines the infimum over $J$ with
that count and the original moment ranges. We then use
Proposition~\ref{opt:change} to replace the three moment parameters by
\[
 \begin{array}{c|ccc}
 i&\Xi_i&\Gamma_i&a_i\\\hline
 F&.231018&.0016338&.009173\\
 I&.2328567&.0016478&.00865 .
 \end{array}
\]
At the new continuous optimum $\gamma_F=\Gamma_F$ and
$s_I+4\gamma_I=\Xi_I$. Theorems~\ref{opt:main} and~\ref{opt:secondmain}
give
\[
 B_{\rm r}<B_{\mathrm{mom}}<B_{\mathrm{int}}<B_{\rm r}^{(0)} .
\]
The infimum in Section~\ref{opt:second} for $J=3760918478$
is also the infimum over all $J$ under the conditions of
Section~\ref{opt:scope}.

Lemmas~\ref{pnew:F} and~\ref{pnew:I} permit
\[
 s_F+4\gamma_F\le .231047,\qquad s_I+4\gamma_I\le .23285309 .
\]
Both are equalities in the limiting calculation, and both
$\gamma_i$ are strictly below their respective upper bounds.
Theorem~\ref{pnew:bound} gives $B_{\rm q}<B_{\rm r}$.
Proposition~\ref{pnew:optimal} concerns the continuous
comparison for these estimates.

Lemmas~\ref{nq:F} and~\ref{nq:I} give
\[
 s_F+4\gamma_F\le .231060,\qquad s_I+4\gamma_I\le .23285433 .
\]
We also increase $a_F$ from $.009175$ to $.00925$.
Theorem~\ref{nq:bound} gives $B_{\rm a}<B_{\rm q}$.
Proposition~\ref{nq:optimal} determines the continuous infimum.

Lemmas~\ref{st:F} and~\ref{st:I} allow
\[
 s_F+4\gamma_F\le .231100,\qquad s_I+4\gamma_I\le .232839,
 \qquad (a_F,a_I)=(.00930,.009).
\]
Proposition~\ref{st:opt} gives the continuous infimum
$.84751306381383398\ldots$. Taking $J=3762129435$ in
Theorem~\ref{st:bound} gives the smaller bound
\begin{equation}\label{st:boundary}
 B_{\rm s}=.8475130638137994 .
\end{equation}

Lemmas~\ref{tr:F} and~\ref{tr:I} give
\[
 s_F+4\gamma_F\le .231140,\qquad
 s_I+4\gamma_I\le .232837665-.7365(Q-.001652345),
\]
where $\gamma_F\le .0016427$ and
$\gamma_I\le Q\in[.00164750,.00165420]$.
Proposition~\ref{tr:opt} gives the continuous infimum
$.84751295229792412\ldots$. With $Q=.00165341197509$
and $J=3760768035$, Theorem~\ref{tr:bound} gives
\begin{equation}\label{tr:boundary}
 B_{\rm t}=.8475129522978896 .
\end{equation}

Lemmas~\ref{wt:F} and~\ref{wt:I} give
\[
 s_F+4\gamma_F\le .231180,\qquad
 s_I+4\gamma_I\le .232835102-1.831(Q-.001655515),
\]
where $\gamma_F\le .00164545$ and
$\gamma_I\le Q\in[.00165611,.00165614]$.
Proposition~\ref{wt:opt} gives the continuous infimum
$.84751284557792797\ldots$. With $Q=.00165612295917$
and $J=3762350505$, Theorem~\ref{wt:bound} gives
\begin{equation}\label{wt:boundary}
 B_{\rm w}=\frac{8475128455778937}{10000000000000000}
          =.8475128455778937.
\end{equation}

Lemmas~\ref{ad:F} and~\ref{ad:I} give
\[
 s_F+4\gamma_F\le .231200,\qquad
 s_I+4\gamma_I\le .2328375238-.7338(Q-.001652345),
\]
where $\gamma_F\le .00164730$ and
$\gamma_I\le Q\in[.00165610,.00166075]$.
For $J=3765824647$ we use a finite set of values of $Q$
and choose $\gamma_F,\gamma_I$ separately. This yields
\begin{equation}\label{ad:boundary}
 B_{\rm ad}=\frac{339005114184783}{400000000000000}
          =.8475127854619575.
\end{equation}
Proposition~\ref{ad:necessary} excludes
$B\le.84751278546195730960$ within the comparison of
Section~\ref{ad:restrict}.

Lemmas~\ref{sp:F} and~\ref{sp:I} give
\[
 s_F+4\gamma_F\le .231210,\qquad
 s_I+4\gamma_I\le .2328376669-.7338(Q-.001652345),
\]
where $\gamma_F\le .00164760$ and
$\gamma_I\le Q\in[.00165837,.00165839]$.
Taking $J=3760675448$ in Section~\ref{sp:integer} gives
\begin{equation}\label{sp:boundary}
 B_{\rm sp}=\frac{4237563783649381}{5000000000000000}
          =.8475127567298762.
\end{equation}

Finally, Lemmas~\ref{sh:F} and~\ref{sh:I} give
\[
 s_F+4\gamma_F\le .23121436,\qquad
 s_I+4\gamma_I\le .2328377424-.7338(Q-.001652345),
\]
where $\gamma_F\le .00164789$ and
$\gamma_I\le Q\in[.00165863,.00165871]$.
Taking $J=3763734102$ in Section~\ref{sh:integer} gives
\eqref{sh:boundary}.
For each of the last eight comparisons the exact infimum
over positive integers $J$ remains open.

For the final pair of moment estimates we can nevertheless bound
the possible improvement. Let $B_{\rm opt}$ be the infimum of the
boundaries for which one pair $(J,\kappa)$ covers all the data
in \eqref{ad:restricteddata} by the separate numerical comparisons
of Section~\ref{sh:opt}. The heights and integer lengths may be
chosen independently, and $Q$ may depend on the endpoints.
Proposition~\ref{sh:near} gives
\[
 .847512744129608565084\le B_{\rm opt}\le B_{\rm sh},
 \qquad 0\le B_{\rm sh}-B_{\rm opt}\le2.34916\cdot10^{-16}.
\]
The lower bound concerns the numerical comparison alone.
It imposes no lower bound on the real parts of zeros.

\paragraph{An example over $\Q(\ii)$.}
For $0\ne\alpha\in\Z[\ii]$ put
\[
 \psi_4((\alpha))=(\alpha/|\alpha|)^4,\qquad
 L_4(s)=L_{\Q(\ii)}(s,\psi_4).
\]
The fourth power removes the ambiguity in the choice of generator.
For a split prime $p=(a+\ii b)(a-\ii b)$,
\[
 \psi_4((a+\ii b))+\psi_4((a-\ii b))
 = 2\Real\frac{(a+\ii b)^4}{p^2}
 = 2\frac{p^2-8a^2b^2}{p^2}.
\]
The restriction of $\psi_4$ to the connected component of the
norm-one id\`ele class group has infinite image. Thus
Theorem~\ref{thm:main} applies to $L_4(s)$ at every height.
Corollary~\ref{primes20} gives the corresponding estimate for
the sum over split primes. For Gao's signed sum over pairs
of split primes \cite[Theorem~1]{GaoPairs},
Corollary~\ref{ex:18:gaopairs} replaces the exponent $161/15$
by $9+2B_{\rm sh}$.

\subsection{Structure of the paper}

Section~\ref{sec:notation} fixes the notation and normalizations.
Section~\ref{intro:outline} outlines the proof of Theorem~\ref{thm:main}.
Sections~\ref{ex:03:II} and~\ref{ex:03:III} explain the two
constraints on the lengths of the polynomials, and
Section~\ref{ex:03:V} explains how we exclude equality in the first cubic bound.

Part~\ref{part:evaluations} (Sections~\ref{sec:shifts}--\ref{v4tail:sec})
gives the moment and density estimates for shifted sextic
characters, the two evaluations and the preliminary zero-free
half-plane. Part~\ref{part:rows}
(Sections~\ref{v4op:section}--\ref{sec:transfers}) treats the
sextic character matrix and the transfer of prime factors.

Part~\ref{part:moments}
(Sections~\ref{sec:ordinary}--\ref{sec:inversereturn}) proves
the four moment estimates used in the comparison.
Part~\ref{part:comparison}
(Sections~\ref{count20}--\ref{exactsection20}) proves
Theorems~\ref{thm:qrh20} and~\ref{thm:exact20}.
Part~\ref{part:strict} (Section~\ref{sec:v4strict}) proves
Theorem~\ref{thm:v4strict}. It also gives a criterion for the
periodicity of the two sets of limiting zeros.

Parts~\ref{v6:surviving} and~\ref{v6:complementary}
give the estimates for a square divisor of the twisting ideal and
for complementary divisors. We use the estimates of these parts
at intermediate lengths. Their respective bounds
\[
 B^{(1)}=.84752575574634\ldots,\qquad
 B^{(2)}=.84751978507999\ldots
\]
are proved in Theorems~\ref{VQ:pushc:main} and~\ref{VC:n20:main}.
Part~\ref{v6:newmoments} proves the two estimates used in
Section~\ref{qr21:contact}. Part~\ref{v6:final} gives the successive
cubic equations and rational bounds, then proves
the quadratic bounds of Sections~\ref{pnew:section} and~\ref{nq:section}
and the rational bounds of Sections~\ref{st:section}--\ref{sh:section}.
Finally
Part~\ref{v6:applications} completes the proof of
Theorem~\ref{thm:main} and treats prime sums, induction and
signed pairs of Gaussian primes.

\paragraph{Acknowledgments.}
OpenAI Codex assisted with the mathematical arguments, preparation
of the manuscript, verification of references and numerical checks.

\section{Notation and preliminaries}\label{sec:notation}
The two evaluations of the sum \eqref{v4ref:raw} involve the
same sextic residue symbol. To compare their phases we fix
generators of ideals outside $S$ and use one trace character in
both functional equations. In particular the ordinary equation
will give the factor in \eqref{v4tail:phase}, and the Kubota
equation will give the sum over local classes in \eqref{v4ref:fe}.
The estimates in Sections~\ref{sec:shifts}--\ref{v4tail:sec}
use the following normalization of the sums.

Write $q_a=\N a$ for an ideal $a$. We fix the field, the Hecke
characters occurring as fixed factors, the exceptional set of
places $S$, the number of factors and all positive prime lengths
before letting $U$ tend to infinity. Implied constants and the
orders of derivatives of the test functions may depend on these
data. The number of marked primes, though large, is fixed in
this sense. By a length we mean the limit of $\log_U q_a$ or of
$\log_U Y$ for a dyadic scale $Y$. An upper exponent $E$ means
a bound $U^{E+o(1)}$ along the chosen sequence.

An ordinary sum, an inverse sum and a prime sum have the
respective forms
\[
 \sum_a \frac{\lambda_u(a)}{\sqrt{q_a}}\,W(q_a/Y),\qquad
 \sum_a \frac{\mu(a)\lambda_u(a)}{\sqrt{q_a}}\,W(q_a/Y),\qquad
 \sum_{p\ {\rm prime}}\frac{(\log q_p)\lambda_u(p)}{\sqrt{q_p}}\,
 W(q_p/Y).
\]
We call the weight $q_a^{-1/2}$ the central normalization.
Each smooth function $W$ has support in a fixed compact
subinterval of $(0,\infty)$ and every fixed seminorm is
$U^{o(1)}$. We may restrict the summation to ideals prime to
an auxiliary ideal of polynomial norm. The ideal may differ
between factors and is fixed throughout the sum over $u$.

\subsection{Prescribed generators, unit classes and sextic characters}
\label{v4norm:arithmetic}
The quadratic estimate for the cubic sum in \eqref{v4shift:cubic}
requires a consistent choice of the generators in both arguments
of the residue symbol. We choose their local classes so that the
factor at $S$ in the reciprocity law is one.

Let $\mu_{12}\subset K$, $[K:\Q]=2r$. Choose $S$ as in
\cite[\S3.1, Proposition~3.1]{HuQRH} and
\cite[\S2.1]{ERH1922}. We include all infinite places, the
primes above $6$, those dividing the different, the primes
ramified in the fixed characters and the exceptional places
of the cubic theta series. We also include primes whose
classes generate the ideal class group. Thus
$\mathcal O=\mathcal O_{K,S}$ is principal. We fix $S$ before
choosing generators.

By an exterior ideal we mean an ideal of $\mathcal O$,
integral unless specified otherwise. We use the global trace
character $\prod_v e_v$, trivial on $K$, and the self-dual
additive measures. Put
\[
 K_S=\prod_{v\in S}K_v,\qquad e_S=\prod_{v\in S}e_v,\qquad
 |y|_S=\prod_{v\in S}|y_v|_v,\qquad |a|_S=q_{a\mathcal O}
 \quad(a\in K^\times).
\]

At a complex place $|y_v|_v=|y_v|^2$. The norm section $\ell_t$
has components $1$ at finite places and $t^{1/(2r)}$ at complex
places. Put
\[
 T_0=\ker|\cdot|_S\ \text{in } K_S^\times,\quad
 \Gamma=(\mathcal O^\times)^6,\quad
 \mathcal U=\mathcal O^\times/\Gamma,\quad
 \mathcal V_S=K_S^\times/(K_S^\times)^6 .
\]
Since $\mathcal O$ is principal, the quotient of the norm-one
id\`ele class group by the local units outside $S$ identifies
with $T_0/\mathcal O^\times$. This quotient is compact by
\cite[Corollary~4.3.1]{TateThesis}. By the $S$-unit theorem
\cite[Theorem~5.11]{MilneANT}, $\Gamma$ has finite index in
$\mathcal O^\times$, so $T_0/\Gamma$ is also compact.

The characteristic functions of the local integer rings outside
$S$ are self-dual for the trace pairing. Applying adelic duality
and Poisson summation
\cite[\S2.2, Theorem~4.1.4 and Lemma~4.2.4]{TateThesis}
with these functions gives, as in
\cite[Proposition~3.1(i)]{HuQRH},
\[
 (a\mathcal O)^\perp=a^{-1}\mathcal O,\qquad
 \operatorname{vol}(K_S/\mathcal O)=1 .
\]

Write $[y]$ for the class of $y$ in $\mathcal V_S$, and set
$H_S(x,y)=\prod_{v\in S}(x_v,y_v)_{6,v}$. Let $S_f$ denote
the set of finite places in $S$.

\begin{auxlemma}[Choice of generators]\leavevmode\label{ex:02:generators}
\resultmark{Lemma}{Choice of generators}
For the pairing $H_S$ there is a decomposition
\[
 \mathcal V_S=E\oplus\mathcal B,\qquad
 E=[\mathcal O^\times]\simeq\mathcal U,\qquad
 E^\perp=E,\qquad \mathcal B^\perp=\mathcal B .
\]
Every nonzero exterior ideal has a generator $a$ with
$[a]\in\mathcal B$. Such a generator is unique modulo $\Gamma$,
and the choice is multiplicative modulo $\Gamma$.
\end{auxlemma}
\begin{proof}
We recall the construction in \cite[Proposition~3.1(ii)]{HuQRH}.
For $h=2,3$, the local unit groups and the $S$-unit theorem give
\[
 \dim_{\mathbb F_h}K_S^\times/(K_S^\times)^h=2(|S_f|+r),
 \qquad
 \dim_{\mathbb F_h}\mathcal O^\times/(\mathcal O^\times)^h
     =|S_f|+r .
\]

Each finite place contributes $2$ to the first dimension,
with an additional $[K_v:\Q_h]$ if $v\mid h$. An $S$-unit that
is locally an $h$th power at $S$ defines an everywhere
unramified Kummer extension split at $S$.
By the reciprocity theorem \cite[Ch.~V, Theorem~5.3]{Milne}
its Galois group is a quotient of
$\operatorname{Cl}(\mathcal O_K)/\langle[p]:p\in S_f\rangle
=\operatorname{Cl}(\mathcal O)=1$.
Thus the class map on units is injective modulo $h$th powers.
Its image is isotropic by Hilbert reciprocity. Since $-1$ is a
sixth power, the local pairings are perfect and alternating
\cite[Ch.~III, Theorem~4.4 and Ch.~VIII, 5.10]{Milne}.
The dimension formulas show that the unit image is maximal
isotropic. Choosing complementary maximal isotropic subspaces
separately for $h=2,3$ gives $\mathcal B$.

Given a generator, multiply it by a unit to cancel its
$E$-component. The injectivity just proved gives uniqueness
modulo $\Gamma$. Products remain in the prescribed classes
because $\mathcal B$ is a subgroup.
\end{proof}

We call these generators \emph{allowed} and denote them by
the same letters as their ideals. Lemma~\ref{ex:02:generators}
gives the disjoint union
\[
 (\mathcal O\setminus\{0\})/\Gamma
     =\coprod_{\epsilon\in\mathcal U}
          \{\epsilon a:a\ \text{an allowed generator}\}.
\]
The component indexed by $\epsilon$ is the unit sector of
$\epsilon a$. We can expand any function of the class $[a]$
in a finite sum of Hecke characters unramified outside $S$.
Indeed each $\varphi\in\widehat{\mathcal B}$ gives a character
with ideal values $\varphi([a])$ and $S$-component
\[
 y\longmapsto\varphi(\operatorname{pr}_{\mathcal B}[y])^{-1}.
\]
Their product is one on $K^\times$, and finite Fourier
inversion on $\mathcal B$ gives the expansion.

Fix $\mu_{12}(K)\hookrightarrow\C^\times$. Write
$\chi_a(b)=(b/a)_6$ in the modulus convention, multiplicative
in $a$, using the exponent $(q_p-1)/6$ at $p$. Any power
retaining the unit condition is extended by zero on nonunits,
even for powers divisible by six. The Hilbert convention at
an exterior prime is $(x,p)_{6,p}=\chi_p(x)$ for a local unit
$x$. In the power reciprocity law \cite[Theorem~3, (7)]{BB}
the correction $H_S(a,b)$ is one for coprime allowed generators.
Thus, as in \cite[(3.1), (3.4)]{HuQRH},
\[
 \chi_a(b)=\chi_b(a),\qquad
 \chi_a(\epsilon)=H_S(a,\epsilon)
 \quad(\epsilon\in\mathcal U),\qquad \chi_a(-1)=1 .
\]

For a twisting parameter $u\in\mathcal O\setminus\{0\}$ we write
\[
 \xi_u(a)=\chi_a[u]=\chi_a(u).
\]
Square brackets in a residue symbol always enclose its argument.
If $u=\epsilon u_0\bmod\Gamma$ with $u_0$ allowed, then
reciprocity gives
\[
 \xi_u(a)=H_S(a,\epsilon)\chi_{u_0}(a),\qquad
 \chi_{(u)}(a)=(a/u)_6=\chi_{u_0}(a).
\]
Thus the twist can differ from the symbol with modulus $(u)$
by the factor $H_S(a,\epsilon)$ from the unit sector.
When $u$ indexes a twist in the sequel, the abbreviation
$\chi_u(a)$ means $\xi_u(a)$.
To indicate the modulus explicitly we use $\chi_{(u)}(a)$.

By the local Artin formula and the Hilbert product formula
\cite[Ch.~VIII, 5.8--5.10]{Milne}, the primitive character
inducing $\xi_u$ is the idelic product
$x\mapsto\prod_v(u,x_v)_{6,v}$. At $p$ with $j=\ord_p u$,
its restriction to units is $\chi_p^{-j}$, since the tame
symbol on two units is trivial. Thus its exterior conductor is
\[
 \prod_{p:\,6\nmid\ord_p u}p .
\]

The local factors at $S$ run through a fixed finite set.
On ideals coprime to $u$ the values are the Kummer character
of $K(\sqrt[6]{u})/K$ on arithmetic Frobenius
\cite[Ch.~VIII, 5.1--5.5]{Milne}. Consequently two such primitive
characters agree precisely when the parameters agree modulo
$K^{\times6}$, even if finitely many more primes are ignored
\cite[Proposition~3.1(iii), (3.2)]{HuQRH}. To see the converse,
suppose the quotient character is trivial on the remaining
primes.

By weak approximation, multiply any id\`ele by a
principal id\`ele so that its components at all omitted and
ramified places lie in the open local kernels. The quotient is
then trivial on every id\`ele. Surjectivity of reciprocity for
the Kummer extension of the quotient of the parameters gives
the assertion, as in \cite[\S2.1]{ERH1922}.

For squarefree ideals we use the quadratic large sieve of
Goldmakher and Louvel \cite[Definition~1 and Theorem~1.1]{GL}
in the form proved for these generators in
\cite[Theorem~A.1, p.~113]{ERH1922},
\begin{equation}\label{v4norm:quadratic}
 \sum_{q_a\le M}^{*}\left|\sum_{q_b\le N}^{*}
              c_b\chi_a(b)^3\right|^2
       \ll_\eps (2MN)^\eps(M+N)\sum_b|c_b|^2 .
\end{equation}
Here $M,N\ge1$, the stars restrict both sums to squarefree
exterior ideals, and $c_b$ are arbitrary complex coefficients.
The primitive quadratic character attached to an allowed $b$
has trivial infinite type and exterior conductor $b$.

To verify the conductor condition in the sieve, group the $b$
by their square class at $S$. If $b_1=gu$ and $b_2=gv$ are
in one class with $g=(b_1,b_2)$, then
\[
 \chi_a(b_1)^3\overline{\chi_a(b_2)^3}
     =\one_{(a,g)=1}\chi_{uv}(a)^3 .
\]
The primitive character on the right splits at $S$ and has
conductor $uv$. It is principal only if $u=v=1$. Cauchy's
inequality combines the boundedly many classes. For the
separate estimate involving sextic symbols we use the
finite-order theorem \cite[Corollary~1.2]{E}.

\subsection{Hecke characters and orientation}\label{ex:02:hecke}
The two characters in \eqref{v4ref:backgrounds} arise from
different Gauss sums. Their angular weights determine whether
we can apply the inverse estimate \eqref{v4shift:inverse} to
either character. We compute the weights in the convention for
character values on ideals.

For a unitary Hecke character $\nu$ unramified outside $S$,
we have
\[
 \nu(a\mathcal O)=\nu_S(a)^{-1},\qquad
 \nu_v(x)=|x|_v^{\ii\tau_v}(x/|x|)^{k_v}\quad(v\mid\infty),
 \qquad \mathbf m(\nu)=(-k_v)_{v\mid\infty}.
\]
Thus $\mathbf m$ is the angular vector for values on ideals,
as in \cite[(3.7)]{HuQRH}. The local character in
\cite[\S9.1]{ERH1922} is $\nu_S$, and the character used in
the period on allowed generators is $\nu_S^{-1}$.

A norm twist removes the common radial parameter and leaves
the relative radial parameters unchanged. The corresponding
identities for $L$-functions and the supremum of the real
parts of their zeros in the open critical strip are
\[
 L(s,\psi\N^{\ii t})=L(s-\ii t,\psi),\qquad
 L(s,\bar\psi)=\overline{L(\bar s,\psi)},\qquad
 \beta_{\psi\N^{\ii t}}=\beta_{\bar\psi}=\beta_\psi .
\]
On a dyad $q_a\asymp Y$, a fixed norm twist is absorbed as
$Y^{\ii t}(q_a/Y)^{\ii t}$ in the test function.

A character has finite order modulo norm powers precisely
when its restriction to the identity component of the norm-one
id\`ele class group is trivial. Indeed the quotient by that
component is profinite and its image under a continuous
circle character is finite. Such characters are covered by
\cite[Corollary~1.2]{E} after the norm shift. Otherwise the
image of the identity component is the full circle, so every
nonzero power is still nontrivial there.

For Hecke continuation and the functional equation we use
\cite[Theorem~4.4.1 and \S4.5]{TateThesis}. The vertical bounds
uniform in the conductor in \cite[\S2.2]{ERH1922} follow by
Stirling's formula \cite[(5.11.1)--(5.11.3)]{AskeyRoy}
and the Phragm\'en--Lindel\"of principle
\cite[\S6, p.~388]{PL1908}.
The split zeta integral of \cite[\S4.4]{TateThesis} gives
finite order in strips after removal of poles. In particular,
a character with nonzero angular weight has entire $L$-function,
also after finite twists.

For nonvanishing on $\Real s=1$, a norm twist reduces the
question to $s=1$. For $x>1$ the Euler products give
\[
 1\le\zeta_K^S(x)^3|L^S(x,\nu)|^4|L^S(x,\nu^2)|,\qquad
 3+4\cos t+\cos 2t=2(1+\cos t)^2 .
\]
A zero of $L^S(s,\nu)$ at $1$ would therefore force a pole
of $L^S(s,\nu^2)$ there, hence $\nu^2=1$. The trivial
character has a pole. For a nontrivial quadratic character
with class field $K'$ \cite[Ch.~V, Theorems~5.3 and~5.5]{Milne}
we have
\[
 \zeta_{K'}(s)=\zeta_K(s)L(s,\nu),\qquad
 L(1,\nu)=\frac{\operatorname{Res}_{s=1}\zeta_{K'}(s)}
                 {\operatorname{Res}_{s=1}\zeta_K(s)}\ne0 .
\]
The Euler factors omitted at $S$ are regular and nonzero there.

For the passage from $F$ to $K=F(\mu_{12})$ in
Lemma~\ref{ex:03:descent} we use the abelian induction identity
\cite[(2.3.5), (3.3.1)--(3.3.2), (3.5.3)]{TateWeil}.
With the exceptional places omitted it reads
\[
 L_K^S(s,\psi\circ\N_{K/F})=
 \prod_{\eta\in\widehat{\operatorname{Gal}(K/F)}}
                 L_F^S(s,\psi\eta).
\]
Here $S$ downstairs contains the ramification and upstairs
denotes all places above it. At an unramified prime of residue
degree $f$ the character values on Frobenius list all $f$th
roots of unity with multiplicity $[K:F]/f$. This proves the
identity by Euler products and continuation. All factors are
holomorphic in the open critical strip, so zeros of the
original factor persist there.

\paragraph{Bounds for a holomorphic logarithm.}
We record a disk estimate for the logarithms used in
Lemma~\ref{v4shift:buffer} and in
Sections~\ref{v4high:section} and~\ref{v4op:section}.

\begin{auxlemma}[Two bounds on concentric disks]\leavevmode\label{ex:02:disk}
\resultmark{Lemma}{Two bounds on concentric disks}
Let $f$ be holomorphic on a neighborhood of $|z-z_0|\le R$.
Write
\[
 M(r)=\max_{|z-z_0|\le r}|f(z)|,\qquad
 A=\max_{|z-z_0|=R}\Re(f(z)-f(z_0)).
\]
For $0<r_0<r<r_1<R$,
\[
 \begin{aligned}
 M(r_1)&\le |f(z_0)|+\frac{2r_1}{R-r_1}A,\\
 M(r)&\le M(r_0)^{1-\theta}M(r_1)^\theta,\qquad
 \theta=\frac{\log(r/r_0)}{\log(r_1/r_0)} .
 \end{aligned}
\]
\end{auxlemma}
\begin{proof}
For the Borel--Carath\'eodory inequality use the coefficient
argument of Borel \cite[pp.~365--366]{Borel1897}.
Write $g(z)=f(z_0+z)-f(z_0)=\sum_{n\ge1}a_nz^n$.
For $n\ge1$,
\[
 a_nR^n=\frac1\pi\int_0^{2\pi}
       \big(\Re g(Re^{\ii t})-A\big)e^{-\ii nt}\,dt,\qquad
 |a_n|R^n\le 2A .
\]
The last inequality follows from the mean value property.
Summation gives the first assertion.

For the three-circles inequality we may suppose $f\not\equiv0$.
On $r_0\le|z-z_0|\le r_1$ compare the subharmonic function
$\log|f(z)|$ with the harmonic function affine in $\log|z-z_0|$
taking the boundary values $\log M(r_0)$ and $\log M(r_1)$.
The maximum principle gives the second assertion.
\end{proof}

\paragraph{The fixed characters.}

We now determine the fixed characters arising from sextic
Gauss sums. For the allowed generators put
\[
 g_b(N)=\sum_{x\bmod b}^{\times}\chi_b(x)e_S(Nx/b),\qquad
 \gamma_j(c)=q_c^{-1/2}\sum_{x\bmod c}^{\times}
               \chi_c(x)^j e_S(x/c)\quad(c\ \text{squarefree}).
\]
The sign of $e_S$ in these sums is immaterial by
$\chi_c(-1)=1$. At a prime abbreviate $\gamma_j(p)$ by $g_j$.
We use the following two identities
\cite[Proposition~3(i)]{BB}, \cite[(3.5)]{HuQRH}.
\[
 g_jg_{-j}=1\quad(6\nmid j),\qquad
 \gamma_j(cc')=\gamma_j(c)\gamma_j(c')\chi_c(c')^{2j}
       \quad((c,c')=1).
\]

Indeed, for $\alpha=\chi_p^j\ne1$ put $x=ty$ in the product
of the Gauss sums. Orthogonality gives
\[
 q_p g_jg_{-j}=\sum_{t\ne0}\alpha(t)
             \sum_{y\ne0} e_S((t+1)y/p)
          =q_p\alpha(-1)-\sum_{t\ne0}\alpha(t)=q_p .
\]
Both variables here run over the residue field at $p$.
For the second identity write $x=c'x_1+cx_2\bmod cc'$,
where $x_1,x_2$ run modulo $c,c'$ respectively. The additive
character splits, and reciprocity gives the factor
$\chi_c(c')^j\chi_{c'}(c)^j=\chi_c(c')^{2j}$.

With the conventions of \cite[Lemmas~3.2--3.4]{PRtheta} and
\cite[\S4.1]{ERH1922}, the characters of
\cite[Proposition~3.1(iv), (3.3)]{HuQRH} satisfy
\[
 \gamma_2(p)^3=-\Lambda(p),\qquad
 G_{\rm fin}(p)=\bar\chi_p(4)\gamma_3(p),\qquad
 \gamma_1(p)\gamma_2(p)=-\Lambda(p)G_{\rm fin}(p).
\]
Here $\Lambda$ is the pullback by the norm to $\Q(\mu_3)$ of
the unitary character $\pi_+/|\pi_+|$ with generator
$\pi_+\equiv1\bmod 3$. Its angular entries are $\pm1$.
To check the last identity, put $\chi=\chi_p$ and
$J(\alpha,\beta)=\sum_x\alpha(x)\beta(1-x)$. Substitution
of $2x-1$ and counting square roots gives
\[
 J(\chi,\chi)=\bar\chi(4)J(\chi^3,\chi),\qquad
 \gamma_1(p)\gamma_2(p)=\gamma_2(p)^3G_{\rm fin}(p),
\]
where the second equality follows on expressing the Jacobi
sums as quotients of Gauss sums \cite[\S4.1]{ERH1922}.

For the sign, let $\mathfrak l$ lie below $p$ in $\Q(\mu_3)$,
put $q_{\mathfrak l}=\N\mathfrak l$, $q_p=q_{\mathfrak l}^f$ and
let $\alpha$ be the cubic power character at $\mathfrak l$.
Since $\chi_p^2$ is the norm lift of $\alpha$, the
Jacobi sum formula and
Davenport--Hasse lifting \cite[(0.8)]{DH},
\cite[Theorem~1.1]{HK} give
\[
 \sqrt{q_p}\,\gamma_2(p)^3
   =J(\chi_p^2,\chi_p^2)
   =(-1)^{f-1}J(\alpha,\alpha)^f=-\pi_+(\mathfrak l)^f .
\]
Here $J(\alpha,\alpha)\equiv0\bmod\mathfrak l$ and
$J(\alpha,\alpha)\equiv-1\bmod3$, with absolute value
$\sqrt{q_{\mathfrak l}}$ \cite[\S4.1]{ERH1922}.
For the general character interpretation see \cite{WeilJacobi}.

For the quadratic factor we use the normalized local Weil indices
$w_v$ of \cite[Lemma~3.4, (3.13)]{PRtheta} and
$w_S=\prod_{v\in S}w_v$. The product formula
\cite[Ch.~II, nos.~28--30, Proposition~5]{WeilIndex} gives,
as in the proof of \cite[Proposition~3.1(iv)]{HuQRH},
\[
 \gamma_3(p)=w_S(p^{-1})^{-1},\qquad
 w_S(a)w_S(b)=H_S(a,b)^3 w_S(ab).
\]
Since $H_S$ is trivial on $\mathcal B\times\mathcal B$,
the quadratic factor extends to a character of $\mathcal B$.
Equivalently one may use the quadratic local root numbers as
in \cite[\S6.1]{WatkinsJ} and \cite[\S4.1]{ERH1922}.
Thus $G_{\rm fin}$ has finite order and the completely
multiplicative extension of $\gamma_3$ from primes is
$G_{\rm fin}\xi_4$ with square one.

With the orientation preceding \cite[Proposition~3.2]{HuQRH},
we compute the fixed characters before introducing any further
finite twists. The ordinary functional equation in
Lemma~\ref{v4tail:shift} leads to the product $\rho\zeta$.
Conjugating it gives the same dependence on the twisting ideal
as in the inverse sum of \eqref{v4tail:columns}.

\begin{lemma}[Orientation and fixed backgrounds]\leavevmode\label{v4norm:orientation}
\resultmark{Lemma}{Orientation and fixed backgrounds}
After possible conjugation of $\psi$ we have
$L=\bar\Lambda\bar G_{\rm fin}\psi$ with $\mathbf m(L)\ne0$.
For $\upsilon,\epsilon\in\mathcal U$, put
$U_p=\chi_p(\upsilon)$, $V_p^{\rm u}=\chi_p(\epsilon)$.
At $p$ abbreviate $L(p),U_p,V_p^{\rm u}$ by $l,U,V$. The
following prime values define fixed unitary Hecke characters,
unramified outside $S$,
\[
 \begin{aligned}
 \rho(p)&=g_3l^2 U^2V^3,& \rho^6&=L^{12},\\
 \theta(p)&=\rho(p)^3l^{-1}U^{-1}V^4=g_3l^5U^{-1}V,&
 \zeta(p)&=\bar\rho(p)g_3\theta(p)^2=l^8U^{-4}V^{-1},\\
 \Phi_1&=\overline{\rho\zeta},&
 \Phi_2&=\Psi=\Lambda G_{\rm fin}\bar\theta\zeta .
 \end{aligned}
\]
At any place where $a=\mathbf m_v(L)\ne0$, $b=\mathbf m_v(\Lambda)$,
\[
 \big(\mathbf m_v(\rho),\mathbf m_v(\theta),\mathbf m_v(\zeta),
       \mathbf m_v(\Phi_1),\mathbf m_v(\Phi_2)\big)
   =(2a,5a,8a,-10a,b+3a).
\]

The weights of $\Phi_1$ and $\Phi_2$ at this place differ
from $0$ and from $b$. All weight assertions persist under
separate finite twists.
\end{lemma}
\begin{proof}
If $\mathbf m(\psi)=\mathbf m(\Lambda)$ then
$\mathbf m(\bar\psi)=-\mathbf m(\Lambda)\ne\mathbf m(\Lambda)$.
This proves the choice even when the original character has
only radial parameters at infinity. The factors $g_3,U,V$
are values of fixed finite-order characters, with
$g_3^2=U^6=V^6=1$. The formulas follow by multiplication,
and the last assertions use $a\in\Z\setminus\{0\}$, $b=\pm1$.
\end{proof}
Conjugating the ordinary sum with fixed character $\rho\zeta$,
including its test function, thus gives the same factor
$\overline{\xi_u(\cdot)}$ as in the inverse sum with fixed
character $\Psi$. For example, for the fourth harmonic on
$\Q(i,\sqrt3)$ one can order the places so that
\[
 \mathbf m(\psi)=(4,4),\qquad \mathbf m(\Lambda)=(1,-1),
 \qquad\mathbf m(\rho)=(6,10).
\]

\subsection{Omitted Euler factors}\label{v4norm:masks}
Replacing $u_*v^6$ by $u_*$ leaves the sextic symbol unchanged
away from $v$. In the proof of \eqref{v4shift:inverse} we must
therefore estimate the effect of omitting the primes dividing
$v$ from the ordinary and inverse sums.

For a primitive character $\lambda$ put $\lambda(p)=0$ when
ramified. For a nonzero exterior ideal $B$ write
\[
 \lambda^{[B]}(a)=\one_{(a,B)=1}\lambda(a),\qquad
 L^{SB}(s,\lambda)=L^S(s,\lambda)
                 \prod_{p\mid B}(1-\lambda(p)q_p^{-s}).
\]
In a product we omit the union of the excluded and ramified
primes of the factors, even when the primitive product is
unramified at one of these primes. For example,
\[
 u=u_*v^6 \quad\Longrightarrow\quad
 \xi_u(a)=\xi_{u_*}(a)\one_{(a,v)=1}.
\]
We may then take arbitrary integral powers on the unit group
and retain zero at every excluded prime. The extended functions
remain completely multiplicative.

The notation $d\mid B^\infty$ means that every prime divisor
of $d$ divides $B$. We shall use the following form of the
convolution identities in \cite[\S4.3]{ERH1922}.

\begin{auxlemma}[Omitting Euler factors]\leavevmode\label{ex:02:omitted}
\resultmark{Lemma}{Omitting Euler factors}
Let $F(Y),I(Y)$ be the ordinary and inverse sums formed with
a unitary character $\lambda$, extended by zero at any
previously omitted primes. Denote the same sums restricted
to $(a,B)=1$ by $F^{[B]}(Y),I^{[B]}(Y)$. Then
\[
 \begin{aligned}
 F^{[B]}(Y)&=\sum_{d\mid\operatorname{rad}B}
      \frac{\mu(d)\lambda(d)}{\sqrt{q_d}}F(Y/q_d),\\
 I^{[B]}(Y)&=\sum_{d\mid B^\infty}
      \frac{\lambda(d)}{\sqrt{q_d}}I(Y/q_d).
 \end{aligned}
\]
Uniformly for $q_B\le U^C$ and fixed $\sigma,C,C'>0$,
\[
 \sum_{d\mid B^\infty}q_d^{-\sigma}
      =\prod_{p\mid B}(1-q_p^{-\sigma})^{-1}=U^{o(1)},\qquad
 \#\{d\mid B^\infty:q_d\le U^{C'}\}=U^{o(1)}.
\]
Restricting a prime sum of positive length $x$ to $(p,B)=1$
changes it by at most $U^{-x/2+o(1)}$. These bounds hold even
when $B$ is chosen separately for each $u$.
\end{auxlemma}
\begin{proof}
In $\Real s>1$ multiply the two Dirichlet series by
$\prod_{p\mid B}(1-\lambda(p)q_p^{-s})$ and its reciprocal,
respectively, and compare coefficients.

For each $\eps>0$ and all sufficiently large $q_p$ we have
$(1-q_p^{-\sigma})^{-1}\le q_p^\eps$. Thus the product is
$\ll_{\sigma,\eps}q_B^\eps$, which proves the first bound.
The same argument applies to the product over prime divisors
of any integral ideal of $\mathcal O_K$, including primes
in $S$. Also,
\[
 \#\{d\mid B^\infty:q_d\le U^{C'}\}
    \le U^{C'\sigma}\sum_{d\mid B^\infty}q_d^{-\sigma}
    = U^{C'\sigma+o(1)} .
\]
Letting $\sigma$ decrease to zero proves the asserted count.
For the prime sum, the omitted terms contribute at most
\[
 U^{-x/2+o(1)}\sum_{p\mid B}\log q_p
 \le U^{-x/2+o(1)}\log q_B .
\]
The bound follows from $q_B\le U^C$.
\end{proof}

\subsection{The ordinary equation and its phase}
In \eqref{v4tail:phase}, applying the Hecke functional equation
at several ramified primes introduces a residue symbol for each
pair of primes. To determine its exponent we keep the value on a
uniformizer separate from the restriction to local units.

Use the Fourier kernel $e_v(-xy)$ and define the local homogeneous
multiplier
\[
 \Gamma_v(s,\mu)=\int_{K_v}|x|_v^{s-1}\mu(x)e_v(-x)\,dx
\]
by meromorphic continuation. Changing the sign simultaneously
at the places in $S$ multiplies the product by $\mu_S(-1)$,
which is one for the characters below. With the sign and
measures of \cite[\S9, calculation at (9.13)]{ERH1922}, the
local functional equation and the special test functions of
\cite[Theorem~2.4.1 and \S2.5]{TateThesis} give the following
formulas.

At a complex place, with $w=s+\ii\tau_v$,
$h=|k_v|$ and Fourier sign $\delta_v$,
\begin{equation}\label{v4norm:complex}
 \Gamma_v(s,\mu)=(\delta_v\ii)^h(2\pi)^{1-2w}
                   \frac{\Gamma(w+h/2)}{\Gamma(1-w+h/2)} .
\end{equation}
At a finite place let $\pi^{-d}\mathcal O_v$ be the annihilator
of $\mathcal O_v$, $Q=q_v$, $t=\mu(\pi)Q^{-s}$ and $f$ the
conductor exponent. Then
\begin{equation}\label{v4norm:finite}
 \Gamma_v(s,\mu)=
 \begin{cases}
 Q^{-d/2}t^{-d}(1-Q^{-1}t^{-1})/(1-t),& f=0,\\
 Q^{-(d+f)/2}t^{-d-f}\epsilon_v(\mu),& f>0,
 \end{cases}
 \qquad |\epsilon_v(\mu)|=1 .
\end{equation}
For $f=0$ sum the shells of valuation at least $-d$ and
the one of valuation $-d-1$. For $f>0$ only the shell of
valuation $-d-f$ survives, giving the primitive Gauss sum.

\begin{auxlemma}[The phase at ramified primes]\leavevmode\label{ex:02:phase}
\resultmark{Lemma}{The phase at ramified primes}
Let $\zeta$ be a unitary Hecke character unramified outside $S$,
$t$ a squarefree exterior ideal and $1\le j_p\le5$ for $p\mid t$.
For ideals prime to $t$ put
$\lambda=\zeta\prod_{p\mid t}\chi_p^{j_p}$, using allowed
generators. Its exterior conductor is $t$. At $s=1/2+z$ we have
\[
 L^S(s,\lambda)=L^S(1-s,\bar\lambda)
        \prod_{v\in S\ \mathrm{or}\ v\mid t}
                      \Gamma_v(s,\lambda_v)^{-1}.
\]
For any ordering of the primes dividing $t$,
\begin{equation}\label{v4norm:ordinary}
 \prod_{p\mid t}\Gamma_p(1/2+z,\lambda_p)^{-1}
   = q_t^{-z}\zeta(t)\prod_{p\mid t}\gamma_{j_p}(p)
       \prod_{\substack{p<p'\\p,p'\mid t}}\chi_p(p')^{j_p+j_{p'}} .
\end{equation}

The factors at $S$ depend on the Kummer parameter only
through $[\prod p^{j_p}]$. Their reciprocals are holomorphic
of polynomial growth on $-A\le\Real z\le a<1/2$.
\end{auxlemma}
\begin{proof}
The local Fourier identity for the Tate integral is
$Z_v(\widehat f,s,\lambda_v)=
\Gamma_v(s,\lambda_v)Z_v(f,1-s,\bar\lambda_v)$, by scaling
the homogeneous kernel. In the global zeta equation use the
self-dual integer functions off $S$ and $t$ and cancel the
remaining local integrals meromorphically
\cite[Theorem~4.4.1 and \S4.5]{TateThesis},
\cite[\S9, proof of (9.13)]{ERH1922}.

At $p\mid t$ the unit character is $\chi_p^{-j_p}$, so the
local conductor is $p$ and the Euler factor is one. Using
$(p,p)_{6,p}=1$ we get
\[
 \lambda_p(p)=\zeta(p)\prod_{p'\mid t,\ p'\ne p}\chi_{p'}(p)^{j_{p'}},
 \qquad
 \Gamma_p(1/2+z,\lambda_p)=\lambda_p(p)^{-1}q_p^z\gamma_{-j_p}(p).
\]
For the second equality integrate over $p^{-1}\mathcal O_p^\times$
and use $e_p(-x/p)=e_S(x/p)$ for $x\in\mathcal O$.
For each pair $p<p'$ the two local factors contribute
\[
 \chi_{p'}(p)^{j_{p'}}\chi_p(p')^{j_p}
        =\chi_p(p')^{j_p+j_{p'}} .
\]
Since $\gamma_{-j_p}(p)^{-1}=\gamma_{j_p}(p)$ and
$\prod_{p\mid t}q_p^{-z}=q_t^{-z}$, multiplication gives
\eqref{v4norm:ordinary}.

Since $\lambda_p(-1)=1$ off $S$, also $\lambda_S(-1)=1$.
At $S$ the local Hilbert symbols factor through $\mathcal V_S$.
Equations~\eqref{v4norm:complex}--\eqref{v4norm:finite} and
Stirling's formula give the asserted bounds, since for
$t_v=\lambda_v(\pi)Q^{-s}$ we have
$|Q^{-1}t_v^{-1}|=Q^{\Real s-1}<1$.
\end{proof}

\subsection{The angular Kubota equation}
The completed series in \eqref{v4ref:completed} has a twist
$\rho$ with nonzero angular weight. To shift the Mellin integral
in Section~\ref{v4ref:completion}, we need continuation for this
twist and bounds for the coefficient of each local class in the
functional equation.

The cocycle and splitting are those of
\cite[Theorems~4 and~5]{BB}. For the spherical functional
equation see \cite[Theorem~1]{BB}. We use
\cite[Theorem~9.1]{ERH1922} for the twist at infinity. To
separate the classes of $\mathcal B$ we expand each local
integral by finite Fourier inversion on $\mathcal V_S$, with
the normalization of Lemma~\ref{ex:02:phase}.

Let $\rho$ be unitary, unramified outside $S$, with
$\mathbf m(\rho)\ne0$. Put $\chi=\rho_S$ in the idelic
convention. For an allowed $N\ne0$ and
$P_0:\mathcal B\to\C$ put
\[
 \mathcal D_\rho(z,N;P_0)
 =L^S(1+6z,\rho^6)
   \sum_d P_0([d])\frac{\rho(d)g_d(N)}{q_d^{1+z}} .
\]
This converges absolutely for $\Real z>1/2$ at fixed $N$.
Indeed summation over lifts modulo $p^j$ gives zero for
$j>\ord_p N+1$. Off $N$ the modulus is therefore squarefree
and the Gauss sum has square-root size
\cite[Proposition~3(ii)--(iv)]{BB}. Define
\[
 T_\alpha(z,\chi)=\int_{[y]=\alpha}\chi(y)|y|_S^{z-1}e_S(y)\,dy,
 \qquad T(z,\chi)=\sum_{\alpha\in\mathcal V_S}T_\alpha(z,\chi)
                 =\prod_{v\in S}\Gamma_v(z,\chi_v).
\]
We interpret the integrals as homogeneous Fourier transforms
by meromorphic continuation. Since $\chi(-1)=1$ and $[-1]=1$,
the change of sign preserves every class integral. For
$\epsilon\in E$, $b\in\mathcal B$, $\eta\in\mathcal V_S$ define
\[
 P^\sharp(\epsilon b)=H_S(b,\epsilon)^{-1}P_0(b),\qquad
 P_\eta(b)=H_S(\eta,b)P^\sharp(b^{-1}\eta^{-1}).
\]

\begin{proposition}[The angular Kubota functional equation]\leavevmode\label{v4norm:kubota}
\resultmark{Proposition}{The angular Kubota functional equation}
The function $\mathcal D_\rho(z,N;P_0)$ is entire, of polynomial
growth in $q_N$ and $1+|\im z|$ on every fixed vertical strip,
and
\begin{equation}\label{v4norm:fe}
 \mathcal D_\rho(z,N;P_0)
 =\rho(N)q_N^{-z}\sum_{\eta\in\mathcal V_S}
       \frac{T_{[N]\eta}(z,\chi)}{T(6z,\chi^6)}
            \mathcal D_{\bar\rho}(-z,N;P_\eta).
\end{equation}
Each quotient and every fixed derivative are holomorphic
of polynomial vertical growth on closed vertical strips
in $\Real z<1/6$, uniformly in $N$. These assertions are
uniform over fixed finite lists of finite-order twists unramified outside
$S$, in particular over all such twists of order dividing six.

For $P_0=1$, write $\eta=\epsilon_0 b_0$,
$\omega=[N]\eta=\epsilon_0 b_\omega$ in $E\oplus\mathcal B$.
Then
\begin{equation}\label{v4norm:class}
 P_\eta([d])=H_S([d]^2b_0,\epsilon_0)^{-1}
 =H_S(b_\omega,\epsilon_0)^{-1}
                  H_S([N][d]^{-2},\epsilon_0).
\end{equation}
\end{proposition}
\begin{proof}
We apply \cite[Theorem~9.1, (9.2)--(9.5), (9.13)]{ERH1922}.
The hypothesis $\mathbf m(\rho)\ne0$ excludes characters
of finite order modulo norm powers. In the notation of that
theorem, write $w_v=z+\ii\tau_v$ and $h_v=|k_v|$ for $\chi_v$.
Then
\[
 \begin{aligned}
 C_{\rho,\beta}(N,z)
   &=\mathcal D_\rho(z,N;\one_{\{\beta\}})
                   \prod_{v\mid\infty}G_{h_v}(w_v),\\
 G_h(w)&=(2\pi)^{-5w}\frac{\Gamma(6w+3h)}{\Gamma(w+h/2)}
  =c_h(6^6(2\pi)^{-5})^w\prod_{j=1}^5\Gamma(w+h/2+j/6),
 \qquad c_h\ne0 .
 \end{aligned}
\]

In particular $1/G_h$ is entire. By Stirling's formula the
exponential growth of the reciprocal of the five gamma
factors cancels $\exp(-5\pi r|\im z|/2)$ in (9.5) of
\cite{ERH1922}. The dependence on $N$ in that estimate is
\[
 q_N^{\max(0,1/4-\Real z/2,-\Real z)+\eps}.
\]
Since the completed functions are entire for our $\rho$, the
maximum principle on small fixed circles about $\pm1/6$ removes
the factor $z^2-1/36$ from the estimate.

For $c\in\mathcal V_S$ put $H_c=H_S(c,\cdot)$. At a complex
place $H_{c,v}=1$, and \eqref{v4norm:complex} with the gamma
recurrence gives
\[
 \frac{\Gamma_v(z,\chi_v)}{\Gamma_v(6z,\chi_v^6)}
   =6(\delta_v\ii)^{-5h_v}\frac{G_{h_v}(-w_v)}{G_{h_v}(w_v)} .
\]
The product for $G_h$ shows that the right side is
holomorphic for $\Real z<1/6$. This meromorphic identity thus
also gives the continuation across simultaneous gamma poles at
negative integers. The exponential factors in Stirling's formula
cancel.

At a finite place we apply
\eqref{v4norm:finite} with $\mu=\chi_v H_{c,v}$ and
$t=\mu(\pi)Q^{-z}$. Since $\mu^6=\chi_v^6$, the local ratio
is a monomial times a constant if $\chi_v^6$ is ramified.
Otherwise its denominator divides $1-Q^{-1}t^{-6}$ in
Laurent polynomials, since $1-t$ divides $1-t^6$.
On any indicated strip $|Q^{-1}t^{-6}|=Q^{6\Real z-1}$
is bounded away from one. This proves the bounds for
$T(z,\chi H_c)/T(6z,\chi^6)$ and hence by finite Fourier
inversion for each class quotient. Cauchy's formula on a
slightly larger strip gives the derivative bounds. Twists
of order dividing six unramified outside $S$ form a finite
set, since their $S$-components factor through $\mathcal V_S$
and determine the ideal values.

It remains to identify the dependence on the classes. Divide
out the archimedean completion in (9.3), (9.13) of
\cite{ERH1922}. After extracting $\rho(N)q_N^{-z}$, the
matrix entry from $\beta$ to $\beta'$ becomes
\[
 \frac{1}{|E|}\sum_{c\in(\beta/\beta')E}
 H_S(c,[N]/(\beta\beta'))^{-1}
            \frac{T(z,\chi H_c)}{T(6z,\chi^6)} .
\]
For $P_0=\one_{\{\beta\}}$, $P_\eta(\beta')$ vanishes
unless $\eta=e/(\beta\beta')$, $e\in E$, when it equals
$H_S(e,\beta'/\beta)$. In
\[
 T_\alpha(z,\chi)=|\mathcal V_S|^{-1}
   \sum_{c\in\mathcal V_S}H_S(c,\alpha)^{-1}T(z,\chi H_c)
\]
the sum over $e$ now contributes
\[
 \frac{1}{|\mathcal V_S|}\sum_{e\in E}
         H_S(e,\beta'/\beta)H_S(c,e)^{-1}
    =\frac{\one_{c\in(\beta/\beta')E}}{|E|}.
\]
This is the matrix in \eqref{v4norm:fe}. Linearity proves
the formula for arbitrary $P_0$. If $P_0=1$, isotropy of
$\mathcal B$ and alternation of $H_S$ give, for $b=[d]$,
\[
 \begin{aligned}
 P_\eta(b)
 &=H_S(\epsilon_0,b)
     H_S(b^{-1}b_0^{-1},\epsilon_0^{-1})^{-1}\\
 &=H_S(b^2b_0,\epsilon_0)^{-1}
  =H_S(b_\omega,\epsilon_0)^{-1}H_S([N]b^{-2},\epsilon_0),
 \end{aligned}
\]
since $b_\omega=[N]b_0$. This proves \eqref{v4norm:class}.
\end{proof}

\section{Outlines of the proofs}\label{intro:outline}

In this section we explain how a zero of $L_F(s,\psi)$ leads to
two inequalities for the lengths of Dirichlet polynomials.
The first comes from the moments of sextic twists in
Sections~\ref{sec:ordinary}--\ref{sec:inversereturn}, the second
from the convolution identity in Section~\ref{sec:transfers}.
Their limiting equality gives the first cubic equation
and, with the longer moments in Part~\ref{v6:newmoments}, the
cubic equation \eqref{eq:v6continuous}. We begin with
the reduction to the fields on which the sextic symbols are defined.

\begin{lemma}[Reduction to fields containing $\mu_{12}$]\leavevmode\label{ex:03:descent}
\resultmark{Lemma}{Reduction to fields containing the twelfth roots of unity}
Fix $1/2\le B<1$. Suppose that for every $K\supset\mu_{12}$ and
every unitary Hecke character $\chi$ of $K$ of infinite order
modulo norm powers we have $\beta_\chi\le B$. Then
$\beta_\psi\le B$ for every number field $F$ and every continuous
unitary Hecke character $\psi$ of $F$.
\end{lemma}
\begin{proof}
Let $C_F^1$ denote the norm-one id\`ele class group of $F$.
If $\psi$ is trivial on its identity component, then
$\psi|_{C_F^1}$ has finite image by Section~\ref{ex:02:hecke}.
Splitting the norm, we obtain
\[
 \psi=\theta\N_F^{\ii t},\qquad
 \theta\ \text{of finite order},\qquad
 \beta_\psi=\beta_\theta\le\tfrac12
\]
by \cite[Corollary~1.2]{E}.

Otherwise put $K=F(\mu_{12})$, $G=\operatorname{Gal}(K/F)$ and
$\psi_K=\psi\circ\N_{K/F}$. For the natural map
$\iota:C_F^1\to C_K^1$,
\[
 \psi_K(\iota x)=\psi(x)^{[K:F]} .
\]
The image of the identity component under $\psi$ is the circle.
Thus $\psi_K$ also has infinite order modulo norm powers.
The abelian induction formula of Section~\ref{ex:02:hecke} gives
\[
 L_K^S(s,\psi_K)=\prod_{\eta\in\widehat G}L_F^S(s,\psi\eta).
\]
All factors are holomorphic in $0<\Re s<1$. The term $\eta=1$
therefore gives $\beta_\psi\le\beta_{\psi_K}\le B$.
\end{proof}

\subsection{Part I. Moments and the two evaluations}\label{ex:03:I}

By Lemma~\ref{ex:03:descent} we may work over $K\supset\mu_{12}$
with $\psi$ of infinite order modulo norm powers. The two
evaluations in Sections~\ref{v4ref:section}--\ref{v4tail:sec}
depend on the same choice of $\psi$ or $\bar\psi$. By
Lemma~\ref{v4norm:orientation} we may choose the character,
still denoted by $\psi$, so that
$\mathbf m(\bar\Lambda\bar G_{\rm fin}\psi)\ne0$.

\paragraph{The fixed multiplier.}
Let $w$ be as in \eqref{v4shift:cost}, and put
\[
 q=\log_Z q_{\operatorname{rad}(w)},\qquad
 X_2=\sum_{\ord_\p w\equiv2\bmod6}\log_Z q_\p .
\]
For $q_u\le Z^m$ and an inverse sum of length $D$,
Lemma~\ref{v4shift:base} gives
\[
 \sum_u|F_1 F_2|^2\preceq Z^{m+q},\qquad
 \sum_u|I|^2\preceq Z^{\max\{m,(m+5(D+q-X_2/2))/6\}} .
\]
Thus a valuation congruent to $2\bmod6$ contributes only half
its logarithmic prime norm to the inverse estimate. The density
estimate \eqref{v4shift:count} includes the full radical of $w$
in the parameter $P$.

\paragraph{The principal frequency.}
Put $x=14/25$, $X=Z^x$ and $Y=Z^{y'}$ as in \eqref{v4ref:scales}.
For one prescribed prime divisor of the ordinary ideal
$b_{\rm tot}$ in \eqref{v4ref:marks}, we insert the weight
\[
 \mathcal P_W(b_{\rm tot})
  =\sum_{\p\mid b_{\rm tot}}(\log q_\p) W(q_\p/Z^\kappa),
 \qquad W\in C_c^\infty(1,2),\quad
 \int W(v)\frac{dv}{v}=1 .
\]
The corresponding prime sum in the principal residue is
\[
 \sum_{\p\notin S}\frac{\log q_\p}{q_\p}
                 W(q_\p/Z^\kappa)=1+o(1).
\]

For $J$ such factors we take disjoint supports, with $J\kappa<y'$.
Equation~\eqref{v4high:principalmark} bounds the local errors.
The Mellin integral in \eqref{v4high:main} has integrand
proportional to
\[
 Z^{s-5/6+x/3} e^{(s-5/6)^2}
           \frac{H_\psi(s)}{L_K^S(s,\psi)}.
\]
The numerator $H_\psi$ is nonzero on $\Re s\ge b_{\min}$.
By Proposition~\ref{v4high:comparison},
\[
 \Delta=\beta_\psi-(11/12-y'/2)>0
 \quad\Longrightarrow\quad
 |Y^{1/2}I^\dagger_{\mathcal P}|\ge Z^{.27+\Delta/2}
\]
along a sequence $Z\to\infty$. For the enlarged range of $y'$
used in the last comparison see Lemma~\ref{qr21:Bselect}.

\paragraph{The transformed sum.}
The first cubic transformation and the sextic functional
equation give the two completed indices in
Section~\ref{v4ref:merge}. The second cubic transformation
in Section~\ref{v4ref:second} and the ordinary Hecke functional
equation in Section~\ref{v4tail:sec} give an ordinary sum with prescribed prime factors and an inverse
sum. In the last term of \eqref{v4tail:split} the product takes
the form \(A_uF_m I_{r_1}I_{r_2}\), with \(m+r_1+r_2=i\).
For $J=0$ the successive bounds for $\beta_\psi$
in the proof of Proposition~\ref{prop:v4prelim} are
\[
 \frac{11}{12},\qquad \frac{511}{600},\qquad \frac{2797}{3300}.
\]
The first two justify the subsequent moment estimates for every
finite twist of the fixed characters.

\subsection{Part II. Common twists and the lengths of the polynomials}
\label{ex:03:II}

Theorem~\ref{v4op:matrix} bounds the sextic character matrix
on subsets of the twisting family. In
Section~\ref{mixed20} we restrict the prime sums and both kinds
of Dirichlet polynomials to the same subset. This allows us to
compare the sums at a zero of a single $L$-function.

For each twist $\lambda_{i,u}$ of $\Phi_i$, $i=1,2$, set
\[
 a_{i,k}(u)=\max\Big(\{1/2\}\cup
 \{\Re\rho:L^S(\rho,\lambda_{i,u})=0,\ |\im\rho|\le U^{1/k},
                        \ 0<\Re\rho<1\}\Big).
\]
On a class with a large prime sum, apply Lemma~\ref{v4mix:center}.
First let $U\to\infty$ along a subsequence, then $k\to\infty$.
Choose an index $i$ attaining $\max_i\sigma_i$ in that lemma.
With the same Euler factors omitted in both sums, we have
\[
 F(a)=\lambda_{i,u}(a),\qquad I(a)=\mu(a)F(a),\qquad
 F*I=\one_{\{1\}}.
\]

Lemma~\ref{v4mix:moment} associates to $F,I$ two closed sets of
lengths $\Sigma(F),\Sigma(I)$ in $[0,11]$. Away from these sets
the corresponding normalized sums in \eqref{v4mix:bracket}
are smaller by a fixed power of $U$ on compact subintervals.
Lemma~\ref{v4mix:gap} gives
\[
 \left.
 \begin{gathered}
 \Sigma(F)\subset[0,b],\qquad
 \Sigma(I)\subset[0,r]\cup[C,11],\\
 b+r<10
 \end{gathered}
 \right\}\quad\Longrightarrow\quad b+r\ge C .
\]
Indeed, if $b+r<C$, we could truncate the inverse series at a
length between $b+r$ and $\min(C,10)$. Its product with the
ordinary polynomial would be close to one at a zero of the
ordinary $L$-function.

\subsection{Part III. The ordinary and inverse moments}\label{ex:03:III}

In Sections~\ref{sec:ordinary} and~\ref{sec:inverse} we use
Lemmas~\ref{v4tra:forward} and~\ref{v4tra:back} to transfer
prime factors between the polynomials and an auxiliary squarefree
ideal $p$. The twisting parameter changes from $u$ to $up^2$.
The inverse estimate depends on whether we fix $p$ or sum over it.

Write $q_p=U^{\ell+o(1)}$ and suppose
$q_\p\le U^{x+o(1)}$ for every $\p\mid p$. At a fixed $p$ the
quantity $q-X_2/2$ of Section~\ref{ex:03:I} is $\ell/2+o(1)$
for $w=p^2$, with logarithms to base $U$. In the sum over $p$,
Proposition~\ref{v4sqa:average} gives
\[
 \begin{gathered}
 \sum_{p\in\mathcal P_\ell}\sum_{0<q_u\le U^m}
      |I_{up^2}(U^D)|^2
 \preceq U^{\ell+\max\{m,(m+5(D+q_*))/6\}},\\
 q_*=\min\{\ell/2,\ell/3+x\}
     =\ell/2-(\ell-6x)_+/6 .
 \end{gathered}
\]
Here $x$ denotes the upper bound on the prime lengths.
This accounts for the term $(6Y-S')_+/44$ in
\eqref{v4sqa:return}. Sections~\ref{sec:ordinaryreturn}
and~\ref{sec:inversereturn} keep track of the decrease in the
first moment as primes are transferred back to the polynomials.

\subsection{Part IV. Comparison of the lengths}\label{ex:03:IV}

In Sections~\ref{count20} and~\ref{mark20} we count the choices
of the prescribed primes together with the twisting parameters
before reduction modulo sixth powers. The two inverse factors
contribute separately to \eqref{loss20}.
Lemmas~\ref{v4marks:pool} and~\ref{v4marks:common} give a common
prime sum for the resulting distinct twists.

We bound their number twice, first using the ordinary length $b$,
then the inverse length $r$. By Lemma~\ref{v4mix:gap},
\[
 s_F=1-2b,\qquad s_I=1-r,\qquad
 s_F+2s_I=3-2(b+r)\le3-2C .
\]
The two moment estimates in Lemmas~\ref{lem:newordinary}
and~\ref{lem:newinverse} lead to the reverse inequality in the
limit. For $s_I\ge.22497$ the largest admissible initial
transfer in the inverse estimate, before rounding to a multiple
of the prime length, is $.16666s_I-.02629$. Thus the two prime
lengths have different slopes as functions of $s_i$. At the
limiting values of Section~\ref{exactsection20} we have
\[
 \begin{array}{c|ccc}
 i & \Xi_i & h_i & k_i \\ \hline
 F & .227778 & 1      & 11/102-.022041\\
 I & .23130  & .66668 & 11/102+.05257 .
 \end{array}
\]
Solving $s_i+4\gamma_i=\Xi_i$ and
$\gamma_i=c+d(h_i s_i+k_i-2\gamma_i)$ gives
\[
 s_i=S_i(c,d)=\frac{(1+2d)\Xi_i-4c-4dk_i}{1+(2+4h_i)d}.
\]

By Lemma~\ref{ex:01:balance} the least difference $B_3-B$ is
$11e/2$. In the notation of Section~\ref{exactsection20}, write
$Y=38/275+2e$ for the exponent $y'$ of Section~\ref{ex:03:I}.
Set
\[
 p'=102/275+10e,\quad c_1=\frac{55e}{102p'},\quad
 d_1=\frac{11e}{Y},\quad L_*=\frac{79}{68}.
\]
Equality in \eqref{eq:cubic20} reads
\[
 S_F(c_1,d_1)+2S_I(c_1,d_1)=3-2L_*+6c_1 .
\]
Clearing denominators gives the polynomial of Theorem~\ref{thm:exact20}. In the proof we
fix the prime intervals and their number before taking the limit
in $Z$. Only then do we let $J\kappa$ approach $y'$ and finally
$e$ approach $e_*$ from below.

\subsection{Part V. The strict improvement}\label{ex:03:V}

In Section~\ref{sec:v4strict} we show that no sequence of
characters can approach equality in the comparison of
Section~\ref{ex:03:IV}. Such a sequence would give limiting
lengths $b_*,r_*,C_*$ with $b_*+r_*=C_*$.
An additional short factor in Lemma~\ref{lem:v4short} gives
$a>0$ such that for every fixed $0<\eta<a$, eventually
\[
 [\eta,a]\cap\big(\Sigma_n(F)\cup\Sigma_n(I)\big)=\varnothing .
\]

We apply $F*I=\one_{\{1\}}$ at translated arguments near the
same zero. After rescaling, Lemmas~\ref{v4rig:normalize}
and~\ref{v4rig:density} give an arithmetic progression of
limiting zeros divided between the two factors. By
Lemma~\ref{v4rig:periodic} the division is periodic, whence
$b_*/C_*\in\Q$. The cubic equation of Theorem~\ref{thm:exact20}
gives $b_*/C_*\notin\Q$ by Lemma~\ref{ex:17:irrational}. This proves
Theorem~\ref{thm:v4strict}.

\subsection{Parts VI and VII. Square divisors of the twisting ideal}
\label{v6:out:square}
In Sections~\ref{VQ:pushf:sec} and~\ref{VC:n20:ordinary}, a
square divisor remains in the twisting ideal after transfer of
the prescribed primes. We apply the moment estimates with
this divisor fixed before summing over its possible values.
In Section~\ref{VC:n20:inverse} we can also use the complementary
divisor. The length of an inverse sum and the length of the
primes in the higher powers then satisfy two inequalities. These
are the starting point for the choice between the two operations in
Section~\ref{qr21:inverse}.

In each comparison $P(e)$ denotes the polynomial obtained in that
part, and $e_*$ its positive root. The upper bounds
$B^{(1)},B^{(2)}$ are successive values of $2797/3300-e_*$.
The constants in the successive strict improvements are local
to each comparison.

\subsection{Part VIII. The two longer moments}\label{v6:out:long}
We explain the choice of lengths in Sections~\ref{qr21:ordinary}
and~\ref{qr21:inverse}. Put
\[
 z_i=s_i+k_i-2\gamma_i,\qquad k_i=11/102-2a_i-10^{-8}.
\]
The length of each prime sum is $x$. Before rounding to
a multiple of $x$ we take the following parameters.
\[
 \begin{array}{c|ccc}
 i & a_i & \Xi_i & \Gamma_i\\\hline
 F & .00915 & .231018 & .00163456\\
 I & .00865 & .2328567 & .00164745
 \end{array}
 \qquad s_i+4\gamma_i\le\Xi_i,\quad \gamma_i\le\Gamma_i .
\]
For $F$ the first transfer gives an auxiliary squarefree ideal $p$.
In Section~\ref{qr21:Fdiv}, when $(f,p)=1$ and $f^2\mid u$,
we may replace $(u,p)$ by $(u/f^2,pf)$ without changing $up^2$.
Section~\ref{qr21:Fchoice} uses a lower bound for the product
of distinct primes in the higher powers to choose the next operation.
For $I$ we apply the moment estimate with a square multiplier
twice, first with all these primes and then with a divisor.
The multiplier and the free variable may have common primes.
The finite comparisons in Sections~\ref{qr21:Farithmetic}
and~\ref{qr21:Iarithmetic} give the stated ranges.

\subsection{Parts IX and X. The final comparison and applications}
\label{v6:out:end}
For $c=c_1$ and $d=d_1$ of Section~\ref{ex:03:IV}, the limiting
equalities in Section~\ref{qr21:Bequation} are
\[
 \gamma_i=c+dz_i,\qquad s_F=\Xi_F-4\gamma_F,\quad\gamma_I=\Gamma_I,\qquad
 s_F+2s_I=23/34+6c .
\]
Eliminating $z_F$ introduces $1+6d$ in the denominator.
On the inverse side $z_I=(\Gamma_I-c)/d$ instead. Clearing
denominators gives the cubic in \eqref{eq:v6continuous}.
In Section~\ref{qr21:Bperiod} we fix $J=3759460769$ and keep the
permitted error of twice the prime length. At the limiting
parameters the ratio of the inverse length to the common prime
length is
\[
 \frac{z_I}{x_0}=\frac{J(\Gamma_I p'-(55/102)e)}{11e}.
\]
When $e$ increases through $B_0-B_{\rm r}^{(0)}$, this ratio passes
through an integer. The reduction by one in the available number
of factors rules out further improvement for this $J$ in
Proposition~\ref{qr21:meshopt}.

For the improved moments in Section~\ref{opt:moments}, the roles of
the two bounds on $\gamma_i$ are interchanged. The new equation
is obtained by eliminating $z_I$ using $1+6d$ and $z_F$ using $d$.
The last change of the ordinary length occurs at
\[
 \frac{J(\Gamma_Fp'-(55/102)e)}{11e}=3139113448,\qquad
 J=3760918478 .
\]
Section~\ref{opt:second} gives the corresponding construction.
For the converse the equal deficits first restrict $J$ to a finite
interval. A second test just below $t=1$ excludes all further
improvements within the stated comparison.

In Section~\ref{pnew:section} a second transfer on the ordinary
side and a new choice of the power on the inverse side allow
us to use $z_i=(\Xi_i+k_i-6c)/(1+6d)$ for both lengths.
We multiply the resulting equality by $p'(Y+66e)$ to obtain
\eqref{pnew:polynomial}. In Section~\ref{nq:section} the means
of $\beta'$ across consecutive intervals determine the ordinary
estimate. In the inverse estimate we integrate only over the
part used at the first return. Substituting \eqref{nq:parameters}
in the same calculation gives \eqref{nq:polynomial}.
We first choose the number of primes
at each strict inequality, then take the limit in the scale
of the sums and finally approach the root.

In Section~\ref{st:section} we retain the original pairs of
divisors at the first zero frequency. For the inverse moment
we keep the contribution of the prime deficit to the mixed product.
At the new lengths the two fractional parts in Lemma~\ref{st:digits}
allow us to shorten both prime products near the limiting value
of $\tau$. Away from this value the strict inequality follows
from the variation in the two exponents.

In Section~\ref{tr:section} a second square divisor gives a lower
bound for the radical after the second summation. We transfer
a third prescribed product and obtain a contradiction at both
ends of the interval for the new deficit. On the inverse side
we use the current deficit at each return. Varying $Q$ gives
the cubic in \eqref{tr:cubic}. For the fixed integers we verify
the upper bound for the inverse exponent after the adjustment
in Section~\ref{tr:integer}.

In Section~\ref{wt:ordinary} we separate the two ranges of
$E+L+\lambda$ before shortening the divisor. On the smaller
range this gives shorter lengths in the next two sums. On the
larger range the term $.724L$ enters the estimate directly.
In Section~\ref{wt:inverse} we weight the preceding prime deficits
by a polynomial in the current and preceding lengths. This gives
the second polynomial in \eqref{wt:Ipoly} and the interval
\eqref{wt:Irange}. Sections~\ref{wt:continuous} and~\ref{wt:integer}
give the limiting comparison and the choice of prescribed primes.

In Section~\ref{ad:ordinary} we choose the second product after the
first transformation. Section~\ref{ad:inverse} evaluates the
weighted integral at the length of the selected product.
Section~\ref{ad:integer} uses the first two possible integer
lengths for each moment. Their changes as the endpoints vary
also give the necessary inequality of Section~\ref{ad:restrict}.

In Section~\ref{sp:ordinary} we keep the prime sum estimate
at each of the two transformed arguments. This allows three
choices for the ratio of the two lengths in the second
transformation. Section~\ref{sp:inverse} splits the estimate
at $d=.02029$. We combine the resulting moment estimates
in Section~\ref{sp:integer}.

In Section~\ref{sh:ordinary} we use the full lower bound
for $J_*$ on each transformed class. In Section~\ref{sh:inverse}
we use a finer subdivision and verify the choice of order
at the later stopping points. Section~\ref{sh:integer} gives
the comparison for the resulting pair of estimates.

In Section~\ref{sec:v4conseq} we apply the functional equation
and use induction for representations of the Weil group.

\part{Moments and the two evaluations of the marked sum}\label{part:evaluations}
\section{Moments and density for shifted sextic characters}\label{sec:shifts}
Conjugating the ordinary factor in \eqref{v4tail:columns}
gives an ordinary sum and an inverse sum twisted by the same
sextic character. To bound their product we estimate the second
moment of the inverse sum and the fourth moment of the ordinary
sum. The dependence on the fixed part of the twist will also enter
the zero count in \eqref{v4tail:density}.

We first prove the two moment estimates
\eqref{v4shift:ordinary} and \eqref{v4shift:inverse}. The inverse
moment at $w=1$ gives \eqref{v4shift:tail} by a convergent
series of differences. The two moments together give
\eqref{v4shift:count} by detection of zeros. Through
Proposition~\ref{v4shift:density} we require no prior zero-free
half-plane for characters of infinite order modulo norm powers.
The estimate for products in Lemma~\ref{v4shift:products}
requires an initial zero-free half-plane. We specify at the end
of the section when this hypothesis becomes available.

\subsection{Fixed sextic multipliers and the unmarked moments}
\label{v4shift:setup}
For a fixed multiplier $w$, a prime whose exponent in $w$ is
$2\bmod 6$ contributes only half its logarithmic length to
$Q_1$ in \eqref{v4shift:inverse}. This distinction is used
for the square of a varying ideal in \eqref{v4sqa:inverse}.
We derive it from the local cubic transformation and show that
it persists through the two applications of Poisson summation.

Use the generators and reciprocity of
Section~\ref{v4norm:arithmetic} and
\cite[Proposition~3.1]{HuQRH}, with the orbital Poisson formula
and Gauss sums of \cite[\S\S2.1, 2.3, 4.1--4.3]{ERH1922}.
The proof combines the quadratic sieve
\cite[Theorem~A.1]{ERH1922}, the cubic transformation
\cite[Theorem~3.5]{HuQRH}, the two orbital summations in the
proof of \cite[Lemma~6.1]{ERH1922} and the ordinary fourth
moment \cite[Lemma~18.2]{ERH1922}. In the induction of
\cite[\S6]{ERH1922} we retain the individual valuations of $w$
in the cubic sum. The second orbital summation returns the
original multiplier. Thus $Q_1$ in \eqref{v4shift:cost}
occurs only once in the length condition.

Let $K\supset\mu_{12}$, $R=\mathcal O_{K,S}$ principal and
$\Gamma=(R^\times)^6$. The sum over $u$ runs through nonzero
elements of $R$ modulo $\Gamma$, with all the unit classes
of Lemma~\ref{ex:02:generators}. We use exterior norms $q_a$
and put
\[
 \chi_a[u]=(u/a)_6,\qquad
 \lambda_{i,uw}(a)=\Phi_i(a)\overline{\chi_a[uw]} .
\]

At a prime common to $a$ and $uw$ the symbol vanishes, even
if the positive valuation of $uw$ is divisible by six. The
$\Phi_i$ belong to a fixed finite set of unitary characters
unramified outside $S$, each of infinite order modulo norm
powers. For the inverse moment and the density estimate
involving $\Phi_i$ we also assume that
\[
 \vartheta_i=\Phi_i\bar\Lambda\bar G,\qquad
 \mathbf m(\vartheta_i)\ne0,
\]
where $G$ in \cite[\S4]{ERH1922} is $G_{\rm fin}$ of
Lemma~\ref{v4norm:orientation}. Finite twists at $S$ preserve
this hypothesis.

For the two characters of Lemma~\ref{v4norm:orientation}, take
a place where $l=\mathbf m_v(L)\ne0$. The two weights are
$-10l$ and $b+3l$, with $b=\mathbf m_v(\Lambda)=\pm1$.
Neither equals $0$ or $b$, so we may use the inverse estimate
for either character.

For $Z\ge2$ and $m\ge0$, hold a nonzero integral multiplier
$w$ fixed in the sum over $q_u\le Z^m$. Put
\begin{equation}\label{v4shift:cost}
 q=\log_Z q_{\operatorname{rad}(w)},\qquad
 X_2=\sum_{\ord_\p w\equiv2\bmod6}\log_Z q_\p,\qquad Q_1=q-X_2/2 .
\end{equation}
If $w=\epsilon w_0\bmod\Gamma$ with $w_0$ allowed, replace
$\Phi_i$ by $\Phi_i\overline{\xi_\epsilon}$ and $w$ by $w_0$.
The unit twists run over a fixed finite set and have zero angular
vector. We henceforth use an allowed $w$ and reduce its positive
valuations into $\{1,\ldots,6\}$, preserving the zeros. Thus
$q_w\le Z^{6q}$.

In each factor we may also exclude the primes dividing an
ideal $B$ of polynomial norm, fixed as $u$ varies. We denote
the ordinary, inverse and prime sums by $F,I,P$, respectively.
They have the form
\[
 \sum_{(a,B)=1}\alpha(a)\lambda_{i,uw}(a)q_a^{-1/2}
                  W(q_a/Y),\qquad
 \alpha(a)=1,\quad\mu(a),\quad\one_{a\ {\rm prime}}\log q_a .
\]
The length of a sum at scale $Y$ is $\log_Z Y$. We fix
upper bounds for $m,q$, all nonnegative lengths and each
$\log_Z q_B$. We also fix the number of factors and a compact
annulus for each test function.

The symbol $\preceq$ permits a factor $Z^\eps$ for every
fixed $\eps>0$ and a fixed finite seminorm of each test,
with its multiplicity in the expression. The derivative
orders may depend on $\eps$ and the fixed data. Each test
function in a moment is independent of $u$. Positivity gives
the corresponding bounds on dyadic intervals.

For the primitive character $\lambda^*$ inducing
$\lambda_{i,uw}$, let $E$ be the product of those exterior
primes dividing $uw$ at which $\lambda^*$ is unramified.
Before imposing $(a,B)=1$ we have
\[
 \mathfrak f_{\lambda^*}^{\,S} E\mid\operatorname{rad}(uw),
 \qquad
 \mathcal C(\lambda^*,t)\,q_E
 \ll Z^{m+q}(3+|t|)^{[K:\Q]} .
\]
Here the superscript $S$ denotes the exterior part of the
conductor and $\mathcal C$ is the analytic conductor. Indeed
the exterior residue character is tame, so its conductor
exponent is at most one.

If the local exponents cancel at a
shared prime, that prime occurs in $E$. At the finite places
in $S$ the local twists are trivial on sixth powers, an open
subgroup of finite index. The infinite type is fixed. Thus
the constants are uniform in $u,w$. This is the conductor
calculation in \cite[proof of Lemma~18.2, pp.~70--71]{ERH1922}.
After imposing $(a,B)=1$ the product of the omitted exterior
primes at which $\lambda^*$ is unramified is
\[
 E_B=\operatorname{lcm}\left(E,\!
         \prod_{\substack{p\mid B\\ \lambda^*\ {\rm unramified\ at}\ p}}p
                        \right).
\]
Since $E_B\mid E\operatorname{rad}(B)$, we have
\[
 \mathcal C(\lambda^*,t)\,q_{E_B}
 \ll Z^{m+q}q_{\operatorname{rad}(B)}(3+|t|)^{[K:\Q]} .
\]

\begin{lemma}[Two moments with a fixed multiplier]\leavevmode\label{v4shift:base}
\resultmark{Lemma}{Two moments with a fixed multiplier}
For two ordinary factors with arbitrary bounded lengths, and for one
inverse factor of length $D$, respectively,
\begin{align}
 \sum_{q_u\le Z^m}|F_1 F_2|^2&\preceq Z^{m+q},
                                                \label{v4shift:ordinary}\\
 \sum_{q_u\le Z^m}|I|^2&\preceq
         Z^{\max\{m,(m+5(D+Q_1))/6\}}.           \label{v4shift:inverse}
\end{align}
There is no restriction on sixth-power divisors of $u$.
\end{lemma}

\begin{proof}[Proof of \eqref{v4shift:ordinary}]
Apply \cite[Lemma~18.2, pp.~70--74]{ERH1922} with $j=-1$,
$Y=Z^m$ and $Q=Z^q$ to each fourth moment separately. The
extra finite character induced by
$a\mapsto\overline{\chi_a[w]}$ has exterior conductor dividing
$\operatorname{rad}(w)$ by tame ramification. Include this
radical in the excluded primes, so that cancellation of the
two local exponents of $u,w$ does not restore any Euler factor.
Cauchy--Schwarz gives
\[
 \sum_{q_u\le Z^m}|F_1 F_2|^2
 \le \prod_{i=1}^2
     \left(\sum_{q_u\le Z^m}|F_i|^4\right)^{1/2}
 \preceq Z^{m+q}.
\]

One can also apply \cite[Theorem~4.2, (4.4)--(4.5), p.~20]{HuQRH}
directly. In Hu's notation take $z=0$, $\kappa=1$, no prime
factors, and $M=m+q$. For $\overline{F_i}$ take
$\omega_0=\overline{\Phi_i}$, $\vartheta=1$, $b_1=w$, $e_1=1$
and $\mathfrak R=B_i$. Use two copies of
$x^{-1/2}\overline{W_i(x)}$ at scale $Y_i$ to convert Hu's
$Y_i^{-1/2}$ to $q_a^{-1/2}$. Any common norm twist can be
put in the test up to a scalar of modulus one. The support of
$w$ is counted before cancellation. Each $u$ belongs to
$\mathcal R_0$ since a finite twist of $\overline{\Phi_i}$
cannot be principal. The same argument applies with distinct
$B_1,B_2$ and requires no prior zero-free region.
\end{proof}

For the inverse moment it is the local exponent $4\bmod6$ in
the argument $J$ of the cubic sum that gives the term $X_2/2$
in \eqref{v4shift:cost}, since $J$ will contain $w^5$.
We refine the estimate without marked primes in
\cite[Lemma~5.1]{ERH1922} as follows.

\begin{auxlemma}[A completed cubic sum]\leavevmode\label{ex:04:cubic}
\resultmark{Lemma}{A completed cubic sum}
As for $u$, sum over $k\in(R\setminus\{0\})/\Gamma$,
including all unit sectors. Let $V$ be a fixed smooth
function supported on a compact annulus in $(0,\infty)$.
The dependence on $V$ is through the finite seminorm in
$\preceq$, uniformly for that annulus.
For a nonzero integral generator $J$, fixed as $k$ varies, write
\[
 \mathcal W(J)=
 \prod_{\p\mid J}q_\p^{1-\one_{\ord_\p J\equiv4\bmod6}/2},
 \qquad \mathcal W(w^5)=Z^{Q_1}.
\]

If $\mathbf m(\vartheta_i)\ne0$, then
\begin{equation}\label{v4shift:cubic}
 \sum_{0<q_k\ll A}\left|
  \sum_{c\ {\rm sf}}\sum_n
  \frac{\gamma_2(c)\vartheta_i(cn^3)\chi_{cn^3}[kJ]}
       {\sqrt{q_c}\,q_n}\,V(q_{cn^3}/Y)\right|^2
 \preceq A+\frac{A^2\mathcal W(J)^2}{Y}.
\end{equation}
The estimate is uniform for $q_J\le Z^{B_J}$ and
$1\le A,Y\le Z^{B_*}$ for any fixed $B_J,B_*>0$.
\end{auxlemma}
\begin{proof}
Write $(k)=g s d$, where $g$ is the full powerful part, $s$
is the product of primes of $J$ occurring exactly once in $k$,
and $d$ is the remaining squarefree part. Apply
\cite[Theorem~3.5, (3.20)--(3.28), pp.~12--13]{HuQRH}
with fixed ideal $g s(J)$ and varying ideal $d$, without
marked primes or additional coprimality conditions. We retain
the unit sector of $kJ$.

In the transformed sum let $f\mid\operatorname{rad}(gJ)$ be
the divisor for which the local Dirichlet series occur,
and let $a'$ be their summation ideal, supported on $f$.
For $j=\ord_\p(kJ)\bmod6$ and $p=q_\p$, the coefficients of
\cite[Lemma~3.4, (3.19), p.~11]{HuQRH} satisfy
\[
 \sum_{e\ge0}|s_{\p,j,e}|\ll1,\qquad
 \sum_{e\ge0}p^{1-e/2}|s_{\p,j,e}|\ll
 \begin{cases}
    p^{1/2},&j=0,4,\\
    p,& j=1,2,3,5.
 \end{cases}
\]
Indeed at $j=4,e=0$ the sum of the additive character over the units
is $-1$, so $|s_{\p,4,0}|=p^{-1/2}$.

At $e=1+3k$, $k\ge0$, and
$e=3k$, $k\ge1$, the weighted terms are at most $p^{1/2-5k/2}$
and $p^{3/2-5k/2}$ respectively. Only $e=0$ occurs in the other
classes, with modulus $p^{-1/2}$ for $j=0$ and at most one otherwise.
The scalar at each prime outside $f$ has modulus at most one.
Consequently
\begin{equation}\label{v4shift:digits}
 q_f\sum_{a'}q_{a'}^{-1/2}
          \prod_{\p\mid f}|s_{\p,j,\ord_\p a'}|
       \preceq (q_gq_s)^{1/2}\mathcal W(J).
\end{equation}
Indeed a prime of $f$ outside $J$ has valuation at least two
in $g$. For $\ord_\p J\equiv4\bmod6$, the local bound is
$O(\sqrt p)$ if $\p\nmid gs$ and $O(p)$ otherwise. In the
second case $p\le p^{(1+\ord_\p(gs))/2}$. All other primes
of $J$ contribute a factor $p$ to $\mathcal W(J)$.

Fix $g,s,f,a',n'$ and the finite classes in the transformation.
Put
$q_d\asymp D_0$, $q_{c'}\asymp C$, and
\[
 H_0=\frac{D_0^2q_f^2}{Yq_{a'}q_{n'}^3}.
\]
The only symbol coupling $d$ to $c'n'$ is $\chi_d[c'n']^3$.
Absorb $\chi_d[n']^3$ into the coefficient of $d$. After
extracting the local bounds and $1/q_{n'}$, the coefficient
of the squarefree ideal $c'$ has squared norm $O(1)$ on its
dyadic interval by the normalization $q_{c'}^{-1/2}$.

Separate the annular transform by Fourier expansion in the
two logarithmic coordinates. Its derivatives satisfy the
same bounds as the transform by \cite[Proposition~3.2, (3.8),
and Lemma~3.3, (3.17)]{HuQRH}.
We apply the quadratic sieve \eqref{v4norm:quadratic}, proved
for these generators in \cite[Theorem~A.1, p.~113]{ERH1922}.
Compare the quadratic Hecke family inequality
\cite[Theorem~1.1]{GL} and its application to this symbol in
\cite[(4.12), p.~23]{HuQRH}. The resulting $\ell^2$ norm
over $d$ is bounded by
\[
 Z^\eps(\sqrt{D_0}+\sqrt C)
       \min\{(C/H_0)^{1/4},(C/H_0)^{-2}\}
\]
apart from the extracted factors and a seminorm of the test
function.

This bound holds for arbitrarily large dual dyads.
Indeed $D_0,H_0\ll Z^{B_1}$ uniformly in $a',n'$ for fixed
$B_1$. Write $t=C/H_0$ and use decay of order three for the
transform and its derivatives in the Fourier expansion. For
$0<\xi<1$ the factor from the sieve then satisfies
\[
 (2D_0C)^{\xi/2}\min(t^{1/4},t^{-3})
       \ll Z^{B_1\xi}\min(t^{1/4},t^{-2}).
\]
Take $B_1\xi<\eps$. The sum over dyadic $C\gg1$ is
\[
 \ll Z^\eps(\sqrt{D_0}+\sqrt{H_0})\min(1,H_0).
\]
For $H_0<1$ the sharper bound
$O(Z^\eps(1+\sqrt{D_0})H_0^2)$ follows by geometric summation.

Put $H_1=D_0^2 q_f^2/(Yq_{a'})$. Then
\[
 \sum_{n'}\frac{\min(1,H_1/q_{n'}^3)}{q_{n'}}
                   \ll 1+\log(2+H_1)
\]
by splitting at $q_{n'}=H_1^{1/3}$. This estimates the
coefficient of $\sqrt{D_0}$. For $\sqrt{H_0}$ the series has
weight $q_{n'}^{-5/2}$ and converges absolutely. Apply the
unweighted local bound to the first term and
\eqref{v4shift:digits} to the second. Since $D_0\ll A/(q_gq_s)$,
the squared norm at fixed $g,s$ is bounded by
\[
 \frac{Z^{o(1)}}{q_gq_s}
            \left(A+\frac{A^2\mathcal W(J)^2}{Y}\right).
\]
At fixed $g$ there are $Z^{o(1)}$ choices of $s,f$ by the
divisor bound. The representation $g=a^2b^3$, $b$ squarefree,
gives $\sum_{g\ {\rm powerful}}q_g^{-1}<\infty$. Summing
over $g$ proves \eqref{v4shift:cubic}.
\end{proof}

\begin{proof}[Proof of \eqref{v4shift:inverse}]
We modify the induction of
\cite[Lemma~6.1, (6.1)--(6.3), pp.~17--19]{ERH1922}.
The two orbital summations are those in the inverse moment
of \cite[\S4.5]{HuQRH}. The fixed coefficient is
$\overline{\chi_a[w]}=\chi_a[w^5]$, including the value zero.
For $p\mid w$ we have
\[
 5\ord_p w\equiv4\bmod6\quad\Longleftrightarrow\quad
 \ord_p w\equiv2\bmod6 .
\]
Thus the completed cubic sum of Lemma~\ref{ex:04:cubic}
charges $\mathcal W(w^5)=Z^{Q_1}$ before the auxiliary
divisors enter.
For every fixed $\Delta>0$ the estimate needed on the ball is
\begin{equation}\label{v4shift:short}
 \sum_{0<q_u\le T}|I_{uw}(A)|^2\preceq T
       \qquad(1\ll A,\quad A Z^{Q_1}\le T Z^{-\Delta}).
\end{equation}
First take $B=1$ and use $g=w^5$ in the notation of
\cite[Lemma~6.1]{ERH1922}. In the induction
we write ideal letters for their norms in positive real
expressions. Fix $0<\eta\ll\sigma_0\ll\min(\Delta,\eps)$
and induct on $\log_Z A$ in steps of $\sigma_0/2$, starting
with the elementary bound $O(TA)$ for $A\le Z^{\sigma_0}$.

After the first orbital summation in \cite[\S6.1]{ERH1922},
let $C$ be the common divisor, $e\mid C$ the divisor used
to impose coprimality with $C$, and $t$ the divisor used to
make the two remainders coprime. The scales and the resulting
expression are
\[
 N=A/(Ct),\quad K_1=A^2e/(C^2T),\quad
 J=e^5t^4C^6w^5,\qquad \frac{T}{eAt}
                  \sum_{0<q_j\ll K_1 Z^\eta}|\mathcal T_j(N)|^2 .
\]

Here $q_J\le (Ct)^{11}q_w^5\ll A^{11} Z^{30q}$ since
$e\mid C$ and $Ct\ll A$ whenever the sum is nonempty. Thus a
fixed $B_J$ suffices throughout the induction. The sum
$\mathcal T_j$ is the sum over squarefree $c$ in
\eqref{v4shift:cubic} with $k=j,n=1$, since
\[
 \mu(c)\Phi_i(c)\bar\gamma_1(c)=\gamma_2(c)\vartheta_i(c).
\]
The diagonal is $\preceq T$. The fixed multiplier is
independent of the Poisson variable and factors over divisors even
when its value is zero.

For $Ct<Z^{\sigma_0}$ complete by cubes, using
$\rho_j(n)=\vartheta_i(n)^3\chi_n[jJ]^3$.
By the cube inversion of \cite[Lemma~4.3, (4.10), pp.~21--22]{HuQRH},
the squarefree sum equals the sum of the completed expressions at
$Y=N/h^3$ with weights $\mu(h)\rho_j(h)/h$. Indeed
$\sum_{h\mid n}\mu(h)=\one_{n=1}$. For $h\le Z^{\sigma_0}$
apply Lemma~\ref{ex:04:cubic} with
$\mathcal W(J)\le Ct\,\mathcal W(w^5)$. Indeed at each
prime dividing $Ct$ a change of valuation multiplies
$\mathcal W$ by at most the norm of the prime, also when
that prime divides $w$.

With the Cauchy weights $1/h$, before summing over $C,t,e,h$,
the two terms are bounded up to $Z^{O(\sigma_0+\eta)}$ by
\[
 \frac{T}{eAt}\left(K_1+
                 \frac{K_1^2 Z^{2Q_1}}{N/h^3}\right)
   =\frac{A}{C^2t}+\frac{A^2 Z^{2Q_1} e h^3}{C^3 T}.
\]
For a nonempty sum at scale below one the annular support
bounds the scale away from zero, so we can use scale one
with a bounded change of test function. Since $e\mid C$
and $Ct,h\le Z^{\sigma_0}$, the sum is
$\preceq Z^{O(\sigma_0+\eta)}(A+A^2 Z^{2Q_1}/T)$.
In \eqref{v4shift:short} the two terms in parentheses are
at most $TZ^{-\Delta}$ and $TZ^{-2\Delta}$, respectively.

For $Ct\ge Z^{\sigma_0}$ take $H=1$. For $Ct<Z^{\sigma_0}$
and $h>Z^{\sigma_0}$ expand the remaining completed sums in
$n$ and put $H=hn$. After Cauchy--Schwarz these terms have
weight $1/H$ up to divisor multiplicities. The common factor
$\rho_j(H)$ has modulus at most one.
The second orbital summation of \cite[\S6.3]{ERH1922} at
$K_2=K_1Z^{2\eta}$ gives a diagonal $\preceq A Z^{O(\eta)}$.
For common divisor $D'$, $e'\mid D'$ and coprimality divisor $b'$,
the nonzero frequency $l$ gives
\[
 \begin{gathered}
 A'=\frac A{CtH^3D'b'},\qquad
 u'=lee'(tD'/e')^2,\qquad q_{u'}\ll T H^{-6} Z^{O(\eta)},\\
 \frac{T}{eAt}\frac{K_2}{e'(N/H^3)b'}
                    =\frac{H^3 Z^{2\eta}}{Ce'b'} .
 \end{gathered}
\]

Indeed, under the coprimality conditions, the remaining
phase on $a$ is
\[
 \chi_a[w^5]\bar\chi_a[e]\chi_a[tD']^{-2}
      \chi_a[e']\bar\chi_a[l]=\bar\chi_a[u'w] .
\]
Thus both $w$ and $Q_1$ are unchanged. For fixed $C,H,b'$,
the ideals $e,e',t,D'/e'$ divide $(u')$, so the same
divisor estimate and separation of test functions as in
\cite[\S6.3]{ERH1922} apply. The class of $u'$ then
determines that of $l$.

Enlarge the bound on $q_{u'}$ to $T'=T H^{-3}Z^{c\eta}$
for a sufficiently large fixed $c$. Since
\[
 A'\le AZ^{-\sigma_0},\qquad T'/A'\ge T/A ,
\]
the induction hypothesis applies with the same $\Delta$.
For the remaining excluded primes use
Lemma~\ref{ex:02:omitted} of Section~\ref{v4norm:masks}
and \cite[\S4.3]{ERH1922}.
Restricting an inverse sum to indices prime to $B$ introduces
coefficients $\lambda_{i,u'w}(d)/\sqrt{q_d}$, $d\mid B^\infty$,
at the shorter scales $A'/q_d$. Their total absolute value
is at most
\[
 \prod_{\p\mid B}(1-q_\p^{-1/2})^{-1}=Z^{o(1)} .
\]
For each $u'$ take the supremum of the unrestricted
sum in absolute value over the shorter scales
$A'/q_d\le\min(A/H^3,AZ^{-\sigma_0})$. The preceding
Euler product is uniform even when $B$ depends on $u'$.
Apply Sobolev's inequality in the logarithmic coordinate
on each dyadic interval before summing over $u'$. This
also permits the original restrictions. The factor
$H^3$ cancels against $H^{-3}$ in $T'$, leaving harmonic
weights $1/C,1/b',1/H$ up to divisor multiplicities.

For uniformity fix an upper bound $B_2$ on the initial
$\log_Z A$. The induction has at most
$N_0=2+\lceil 2B_2/\sigma_0\rceil$ steps. In each step
$T'/T\le Z^{c\eta}$, and the multiplier $Z^{Q_1}$ in the
length condition remains unchanged. Hence all scales stay
in a fixed polynomial range if $cN_0\eta<1$. The factor
$Z^{O(\sigma_0)}$ occurs only on reaching the initial case
or estimating the completed sum. Given $\eps$, choose
$\sigma_0$ first, then $\eta$ and the exponents from the
individual estimates so that their total over at most $N_0$
steps is at most $\eps$.

The required derivatives are also finite in number. Starting
with the orders needed at the end of the induction, allow
one further Euler derivative for the Sobolev bound at each
preceding step. Choose the Fourier decay order there to
dominate the polynomial seminorms of the subsequent tests.
This proves \eqref{v4shift:short} uniformly in the multiplier
and the ideals of excluded primes.

\paragraph{Averaging over sixth powers.}
To remove the length restriction, we use the averaging of
\cite[Lemma~17.6, p.~151]{Q} for fixed infinity type as in
\cite[Lemma~5.1, pp.~38--39]{HuQRH}. Following
\cite[proofs of (7.2) and (16.2), pp.~19, 59--60]{ERH1922},
fix $\nu>0$ and put
\[
 T=Z^m,\qquad H=\max(2,T,Z^{D+Q_1+2\nu}).
\]
At scale $H$, condition \eqref{v4shift:short} holds with
$\Delta=\nu$, allowing fixed dyadic constants. Put
$A_0=(H/T)^{1/6}$ and $Y=Z^D$. For each exterior ideal
$a$ of norm at most $A_0$ we have
\[
 I_{uw}(Y)=
 \sum_{\substack{d\mid\operatorname{rad}(a)\\(d,B)=1}}
  \frac{\mu(d)\lambda_{i,uw}(d)}{\sqrt{q_d}}\,
                          I_{ua^6w}(Y/q_d) .
\]
Here $d$ is the product of the primes dividing both $a$ and
the squarefree summation ideal. We retain the zeros at primes
dividing $uw$ and the restriction to ideals prime to $B$.

For sixth-power-free $u$ we recover $(u,a)$ from $ua^6$,
before multiplication by $w$, by taking exterior valuations
and retaining the unit class. There are $\gg A_0$ choices
of $a$ by orbital summation at modulus one
\cite[(2.3), proof of (7.2)]{ERH1922}. Averaging over these
ideals and using Cauchy--Schwarz with the divisor bound,
we obtain for the sum over sixth-power-free $u$
\[
 \preceq \frac1{A_0}\sum_{q_d\le A_0}\frac1{q_d}
    \sum_{0<q_k\le H}|I_{kw}(Y/q_d)|^2
       \preceq H/A_0=T^{1/6}H^{5/6}.
\]
The annular support again permits bounded changes of weights
at nonempty scales below one. Let $\nu$ decrease to zero.

For general $u=u_*v^6$ fix $v$ and apply this estimate to
$u_*$ with bound $T/q_v^6$ and the additional restriction
to ideals prime to $v$. The two terms have respective weights
$q_v^{-6}$ and $q_v^{-1}$. Summing over $q_v\le T^{1/6}$
proves \eqref{v4shift:inverse}.
\end{proof}

\subsection{Exceptional twists and a density estimate with a fixed multiplier}
\label{v4shift:zeros}
We apply Lemma~\ref{v4shift:base} to the Dirichlet polynomials
that detect zeros of $L^S(s,\lambda_{i,uw})$. The estimate
\eqref{v4tail:exceptional} also requires a count for all finite
twists of a single character. In that count the quotient of two
twists has finite order, so \cite[Corollary~1.2]{E} applies to
its $L$-function as in \cite[\S2.2]{ERH1922}.

\begin{lemma}[Bounds inside a zero-free box]\leavevmode\label{v4shift:buffer}
\resultmark{Lemma}{Bounds inside a zero-free box}
Let $L$ be one of the Hecke $L$-functions of
Section~\ref{v4shift:setup}, of conductor $Z^{O(1)}$. Suppose
it has no zeros in
\[
 \Real s>a,\qquad |\im s-t_0|\le T+2,
 \qquad 1/2\le a\le1,\quad T,|t_0|\le Z^{O(1)} .
\]
Then for fixed $\eta>0$, $\Real s\ge a+\eta$ and
$|\im s-t_0|\le T$,
\begin{equation}\label{v4shift:log}
 |L(s)|+|1/L(s)|+|L'(s)/L(s)|\ll_\eta Z^{o(1)} .
\end{equation}
This bound allows the omission of Euler factors at primes
dividing any ideal of polynomial norm. If $T\ge Z^h$ for
fixed $h>0$, then any of the three centrally normalized sums
of length $0\le\ell\le A$, for any fixed $A>0$, with test function multiplied by
$(q_a/Y)^{-it_0}$, has modulus $\preceq Z^{(a+\eta-1/2)\ell}$.
\end{lemma}

\begin{proof}
It suffices to take $0<\eta<1/8$. For $|t-t_0|\le T$
consider disks about $2+it$ with radii
\[
 R_1=2-a-\eta/4,\qquad R_2=2-a-\eta/2,\qquad
 R_3=2-a-3\eta/4 .
\]
Choose the logarithm of the primitive $L$-function given by
the Euler product at the center. Its real part is bounded
above by $O(\log Z)$ on the largest disk by the polynomial
strip bound of \cite[\S2.2]{ERH1922}.
For the disk argument compare \cite[proof of Theorem~14.2,
pp.~336--337]{TitchmarshZeta} for $\zeta$ and
\cite[(2.1), (7.4), pp.~8, 20]{ERH1922} for the Hecke family.

The first inequality in Lemma~\ref{ex:02:disk} gives
an $O_\eta(\log Z)$ bound for the
modulus of the logarithm on the disk of radius $R_2$. The
Euler product gives $O(1)$ on the disk of radius $1/2$.
The second inequality at radius $R_3$ therefore gives
\[
 \max_{|s-2-it|\le R_3}|\log L(s)|
 \ll_\eta(\log Z)^{1-c_\eta},\qquad
 c_\eta=\frac{\log(R_2/R_3)}{\log(2R_2)}>0 .
\]
Apply Cauchy's formula with radius $\eta/8$ to the logarithm
and use absolute convergence farther right. For the extra local
products and their logarithmic derivatives use
\[
 \prod_{\p\mid B}(1-q_\p^{-1/2})^{-1}=Z^{o(1)},
 \qquad
 \sum_{\p\mid B}\frac{\log q_\p}{\sqrt{q_\p}-1}
             \ll \log(2q_B),
\]
respectively. The first bound also applies to the reciprocals.

For the three sums shift the Mellin integral of $L$, $1/L$
or $-L'/L$ from real part $2$ to $a+\eta$, truncating at
distance $Z^h$ from $t_0$. Since $Y\le Z^A$, the initial tails and
horizontal segments are
$O(Z^{3A/2-h(J-1)+o(1)})$ times a seminorm of order $J$.
Take $J>1+(1+3A/2)/h$. In the prime sum the contribution of powers of
order $k\ge2$ is $O((1+\log(2Y))^2)$ times the test norm,
by the count of ideals of norm $O(Y^{1/k})$. This proves
the assertion for each fixed $A$.
\end{proof}

We first apply the inverse moment with $w=1$. Fix $\Phi_i$
as in that estimate. For sixth-power-free $u$ with
$U\le q_u<2U$ and $U\ge1$ put
\[
 F_u(s)=L^S(s,\lambda_u),\qquad
 P_{u,D}(s)=\sum_a\mu(a)\lambda_u(a)q_a^{-s}V_0(q_a/D),
\]
where $\lambda_u=\lambda_{i,u}$ and $V_0$ is smooth, equals
one on $(0,1]$ and vanishes on $[2,\infty)$. On $\Real s>1$
the Euler product with the same primes omitted gives
\[
 G_u(s)=\frac{1}{F_u(s)}
       =\sum_a\mu(a)\lambda_u(a)q_a^{-s},\qquad
 R_u(s)=G_u(s)-P_{u,U}(s).
\]

\begin{auxlemma}[An initial zero-free half-plane]\leavevmode\label{ex:04:start}
\resultmark{Lemma}{An initial zero-free half-plane}
We have $F_u(s)\ne0$ for $\Real s>11/12$. For fixed
$\eta,\nu>0$, uniformly on $11/12+\eta\le\Real s\le2$,
there is a fixed $A$ such that
\begin{equation}\label{v4shift:tail}
 \begin{aligned}
 \sum_{U\le q_u<2U}|R_u(s)|^2
     &\ll_{\eta,\nu}U^{1/6+\nu}(1+|\im s|)^A,\\
 |F_u(s)|+|G_u(s)|&\ll_{\eta,\nu}(2+U(1+|\im s|))^\nu .
 \end{aligned}
\end{equation}
Here the sum is restricted to sixth-power-free $u$.
\end{auxlemma}
\begin{proof}
For each $D\ge U\ge1$, apply \eqref{v4shift:inverse} with
$Z=2UD$, $Z^m=2U$ and length $\log_Z D$.

In the central
normalization $P_{u,2D}-P_{u,D}$ has scalar $D^{1/2-s}$ and
test function $t^{1/2-s}(V_0(t/2)-V_0(t))$. Thus
\[
 \sum_{U\le q_u<2U}|P_{u,2D}(s)-P_{u,D}(s)|^2
 \ll_{\eta,\nu'}(UD)^{\nu'}(1+|\im s|)^A
             U^{1/6}D^{-2\eta},
\]
since $D^{1-2\Real s}D^{5/6}\le D^{-2\eta}$. Both the test
order and $A$ are independent of the dyadic interval.
Take $\nu'<\min(\eta,\nu/3)$ and sum the square roots over
$D=2^jU$, $j\ge0$. The series
\[
 P_{u,U}+\sum_{j\ge0}\big(P_{u,2^{j+1}U}-P_{u,2^jU}\big)
\]
converges locally uniformly on $\Real s>11/12$, using
absolute convergence farther right.

For each $u$ the
product of its limit with the entire $F_u$ is one on
$\Real s>1$, hence throughout the half-plane by continuation.
This proves nonvanishing and the first bound in
\eqref{v4shift:tail}. For the second, apply
Lemma~\ref{v4shift:buffer} with $Z=2+U(1+|\im s|)$ in the
resulting half-plane. Absolute convergence extends this
bound to all $\Real s\ge11/12+\eta$.
\end{proof}

Taking $u=1$ in Lemma~\ref{ex:04:start} gives the same
zero-free half-plane for any fixed character of infinite
order modulo norm powers over $K$. Include its ramification
in $S$ and conjugate if necessary to meet the angular
hypothesis, as in \cite[\S4]{ERH1922}. Undoing a conjugation
or a norm twist preserves this half-plane. Removing or
restoring finitely many Euler factors preserves all zeros
in $\Real s>0$.

\begin{lemma}[Finite twists of a fixed character]\leavevmode\label{v4shift:twists}
\resultmark{Lemma}{Finite twists of a fixed character}
Let $\Phi$ be a fixed unitary Hecke character of infinite
order modulo norm powers over a field of degree $n$.
For $3/4<\sigma<1$ and $C\ge2$,
\begin{equation}\label{v4shift:twistcount}
 \sum_{\theta}\ \sum_{\substack{L(\beta+i\gamma,\Phi\theta)=0\\
   \sigma\le\beta<1,\ \N\mathfrak f_\theta(1+|\gamma|)^n\le C}}
     1\ll_{\Phi,\sigma,\eps} C^{1-\sigma+\eps}.
\end{equation}
The outer sum runs over distinct finite-order characters
at their conductors. We count zeros with multiplicity.
\end{lemma}

\begin{proof}
We detect each zero by a large value of an ordinary or
inverse sum with common coefficients. In the inner products
of their coefficient vectors the fixed character cancels.
This permits the use of \cite[Corollary~1.2]{E} for the
off-diagonal terms, even when the twists range over all
finite-order characters.

In this proof alone $a,b$ run through all nonzero integral
ideals of $\mathcal O_K$, with their full norms including
primes in $S$. We use the primitive coefficients of
$\psi=\Phi\theta$, zero at ramified primes. Applying the
conductor divisibility for products to $\psi=\Phi\theta$
and $\theta=\bar\Phi\psi$, and using the finitely many
possible infinity types, gives
\[
 \mathcal C(\psi,t)\asymp_\Phi
          \N\mathfrak f_\theta(3+|t|)^n .
\]

By dyadic subdivision it suffices to consider
$\N\mathfrak f_\theta(1+|\gamma|)^n\asymp C$.
Each unit interval meeting this range contains
$O_\Phi(\log(2C))$ zero ordinates for a fixed character.
Indeed, apply Jensen's formula
\cite[(7)--(8), p.~362]{Jensen1899} at $2+it$, with $t$
the midpoint and radii $5/2,3$. The Euler product bounds the
value at the center away from zero. The polynomial strip
bound of \cite[\S2.2]{ERH1922} applies on the larger disk,
since these characters have no pole. We may assume
$C\ge2^{10}$. Bounded intervals for $C$ contain only finitely
many twists by finiteness of ray class groups
\cite[Chapter~V, Theorem~1.7, p.~150]{Milne}, and their
heights are bounded.

Choose $0<10\eta<\sigma-3/4$ and $\lambda=\eta/100$.
Partition the zeros into $O(C^\eta\log(2C))$ lists so that
in each list the ordinates for each character are spaced by
at least $C^\eta$. Indeed, place the zeros in increasing
order, with multiplicity. At each step only the preceding
interval of length $C^\eta$ for that character excludes
any lists.

On a list consider
\[
 v_j(a)=\psi_j(a)q_a^{-i\gamma_j}V_j(q_a/D),\qquad
 C^\lambda\le D\le C^{1/2+2\eta},
\]
with uniformly smooth weights on a common annulus. Then
\[
 \|v_j\|_2^2\ll D,\qquad
 |\langle v_j,v_k\rangle|\ll_{\eta,\nu}D^{1/2}C^\nu
       \quad(j\ne k)
\]
for every $\nu>0$.

Indeed, for $j\ne k$ put $\delta=\gamma_j-\gamma_k$,
$W=V_j\overline{V_k}$ and
$\mathfrak b=\mathfrak f_{\psi_j}\mathfrak f_{\psi_k}$.
With Euler factors at primes dividing $\mathfrak b$ omitted,
Mellin inversion gives
\[
 \sum_a v_j(a)\overline{v_k(a)}
  =\frac{1}{2\pi i}\int_{(2)}\widehat W(z)D^z
       L^{(\mathfrak b)}(z+i\delta,\theta_j\bar\theta_k)\,\dd z .
\]
The conductor of the quotient divides
$\mathfrak f_{\theta_j}\mathfrak f_{\theta_k}$, so its
analytic conductor on this integral is
$\ll C^3(3+|\im z|)^n$. Shift to $1/2+\nu'$ for
small fixed $\nu'>0$. The finite-order
theorem \cite[Corollary~1.2]{E} and the disk argument of
\cite[\S2.2, (2.1)]{ERH1922} give subpower growth there,
first removing a possible principal pole by multiplication
by $(s-1)/(s+1)$. The omitted factors contribute $C^{o(1)}$
by Lemma~\ref{ex:02:omitted} of Section~\ref{v4norm:masks}.
Since $D\le C^{1/2+2\eta}$, taking $\nu'$ sufficiently
small and using rapid decay of $\widehat W$ bounds the new
integral by $O_{\eta,\nu}(D^{1/2}C^\nu)$. A residue occurs
only for $\theta_j=\theta_k$, at $z=1-i\delta$. The omitted
local factors in this residue have modulus at most one.
Thus the residue is $O_A(D(1+|\delta|)^{-A})$ and
is negligible by the spacing.

Suppose $J$ indices in the list satisfy
$|\sum_a c(a)v_j(a)|\ge A D^{\sigma-\eta}$ with $A\ge1$
and a common coefficient sequence $|c(a)|\le1$. Apply
Bombieri's Gram matrix inequality \cite{BombieriSieve} in
the form \cite[Theorem~1, (1)]{HarcosBHM}. The coefficient
vector on the common annulus has squared norm $O(D)$.
Bounding the matrix norm by the maximum absolute sum over
$k$ for fixed $j$ gives
\[
 \begin{aligned}
 JA^2D^{2\sigma-2\eta}&\ll D^2+JD^{3/2}C^\nu,\\
 J&\ll A^{-2}D^{2-2\sigma+2\eta}
 \le A^{-2}C^{1-\sigma+O(\eta)} .
 \end{aligned}
\]
Indeed $\nu<\lambda(2\sigma-2\eta-3/2)$ allows the second
term on the right to be absorbed, since $D\ge C^\lambda$.

Let $V$ be smooth, one through $1$ and zero from $2$ onwards.
For $\rho=\beta+i\gamma$ on the list set $X=C^{1/10}$,
$Y=C^{1/2}$ and
\[
 M=\sum_a \mu(a)\psi(a)q_a^{-\rho}V(q_a/X),\qquad
 S=\sum_b \psi(b)q_b^{-\rho}V(q_b/Y).
\]
In $MS$ the part with extra weight $V(2q_aq_b/X)$ equals
$V(2/X)=1$ by M\"obius inversion, since $Y\ge X\ge2$ and
the original cutoffs are one on the support of the extra
weight. The remainder has $q_a q_b>X/2$.

On the other hand, apply Mellin inversion to $S$, shift to
$\Real z=-2$ and use the Hecke functional equation
\cite[\S\S4.4--4.5]{TateThesis}. Writing
$L(s,\psi)=\mathcal R_\psi(s)L(1-s,\bar\psi)$, we get
\[
 \begin{aligned}
 S&=C^{1/2-\beta}\sum_b\bar\psi(b)q_b^{\rho-1}
                     V_\rho(q_b/Y),\\
 V_\rho(y)&=\frac1{2\pi i}\int_{(-2)}\widehat V(z)
       \frac{\mathcal R_\psi(\rho+z)}{C^{1/2-\beta-z}}
                    y^z\dd z .
 \end{aligned}
\]
The zero removes the pole at $z=0$. On negative lines the
normalized ratio is polynomially bounded in $1+|\im z|$ by
Stirling, since $1+|\gamma+\im z|$ and $1+|\gamma|$ differ
by a factor at most $1+|\im z|$ in either direction. The
numerator gamma factors are regular for $\Real z<0$.
Moving to $-\lambda$ or $-A$ bounds each fixed Euler derivative
by $O(y^{-\lambda})$ at zero and $O_A(y^{-A})$ at infinity.
Truncating the dyadic sum at $YC^\eta$ gives an error
$O(C^{-10})$ by taking $A$ sufficiently large.

Separate the weight of the direct remainder on dyads
$D_1,D_2$ by a Fourier series in
$\log(q_a/D_1)+\log(q_b/D_2)$. The only transition is at
$D_1D_2\asymp X$, and the Fourier coefficient of order $h$
is $O_A((1+|h|)^{-A})$ for every $A$. Use $h=0$ for
uncoupled weights. Extract the real powers of the scales.
For the transformed factor divide also by
\[
 B(D)=(Y/D)^\lambda(1+D/Y)^{-3}.
\]
After conjugating that factor, the resulting sums have the
form $\sum_a c(a)v_j(a)$, with coefficients $1$ or $\mu$
times a common unit-modulus Fourier character.

At least one of these sums with $D\ge C^\lambda$ has modulus
$\ge(1+|h|)^2D^{\sigma-\eta}$. Otherwise each such factor
in the direct remainder, including its normalization, is
$O((1+|h|)^2D^{-\eta})$. With one shorter factor the total
exponent is at most $\lambda-\eta(1/10-\lambda)<0$.
The Fourier coefficients are rapidly decreasing, so the
direct remainder is $o(1)$ and $MS=1+o(1)$.

The same supposition gives $M\ll C^\lambda\log C$.
Each transformed sum with $D\ge C^\lambda$ is bounded by
a constant times
\[
 \begin{aligned}
 C^{1/2-\beta}D^{\beta+\sigma-1-\eta}B(D)
 &=Y^{\sigma-\beta-\eta}
     (D/Y)^{\beta+\sigma-1-\eta-\lambda}(1+D/Y)^{-3}\\
 &\ll Y^{\sigma-\beta-\eta}\le Y^{-\eta},
 \end{aligned}
\]
since $0<\beta+\sigma-1-\eta-\lambda<1$.
Each shorter sum is $O(C^{1/2-\beta+2\lambda})$. Hence
$MS=o(1)$, a contradiction. Group the zeros by the factor,
dyadic intervals and Fourier index so obtained, and apply
the Gram estimate with $A=(1+|h|)^2$. The sum over $h$
converges. There are $O(C^\eta\log^3 C)$ choices of lists
and dyadic intervals. Taking $\eta$ sufficiently small and
summing the conductor and height ranges proves
\eqref{v4shift:twistcount}.
\end{proof}

\paragraph{Exceptional twists for sextic multipliers.}
Return to exterior ideals and write $u=u_*v^6$ with
$u_*$ sixth-power-free. For fixed $v$ the inducing twists
are distinct up to bounded unit multiplicity. Indeed $w$
cancels in the quotient of two such twists. A nonzero
difference of exterior valuations modulo six gives
nontrivial tame inertia. Equal exterior ideals leave only
the unit classes, by \cite[\S2.1, pp.~7--8]{ERH1922}.

Write $n_K=[K:\Q]$, $H=m+q$ and $\ell=\log_Z q_v$,
so $0\le\ell\le m/6$. The conductor is $\ll Z^{H-6\ell}$.
Let $N_\sigma(h)$ count the $u$ with $q_u\le Z^m$ for which
$L^S(s,\lambda_{i,uw})$ has a zero of real part at least
$\sigma$ and height at most $4Z^h$. For $0<\omega<1/20$ and
$0<n_Kh\le\omega H$, use \eqref{v4shift:twistcount} with
$\sigma=3/4+\omega$ and $\eps=\omega/4$. On each dyadic
interval for $q_v$ the exponent is at most
\[
 \ell+(H-6\ell+n_Kh)(1/4-3\omega/4)\le H/4-\omega H/2.
\]

At $\sigma=5/6$, for every $\nu>0$ and $0<h\le1$,
\[
 N_{5/6}(h)\ll_\nu
 Z^{(H+n_Kh)(1/6+\nu)}
 \sum_{q_v\le Z^{m/6}}q_v^{-1-6\nu}
 \ll_\nu Z^{(H+n_Kh)(1/6+\nu)} .
\]
For prescribed $\eps>0$ choose $\nu$ and then $h$ small
enough that $\nu H+(1/6+\nu)n_Kh<\eps$ throughout the
bounded range of $H$. Thus the limiting upper exponent
is $H/6$ as $\nu,h$ decrease to zero. When $H=0$ the
number of $u$ is bounded. A finite union over the fixed
characters $\Phi_i$ satisfies the same estimates.

For products $up^2$ of norm at most $Z^H$, decompose the
product into its sixth-power-free part and a sixth power
before summing. For each product the number of pairs
$(u,p)$ is bounded by a divisor function. The line
$\Real s=1$ is zero-free by Section~\ref{ex:02:hecke} and
\cite[\S2.2]{ERH1922}. Omitting unramified Euler factors
creates zeros only on $\Real s=0$.

In particular for $H=1$ the exceptional set at
$3/4+\omega$ has size $O_\omega(Z^{.3})$ for
$0<n_Kh\le\omega$. On its complement
apply Lemma~\ref{v4shift:buffer} with $a=3/4+\omega$,
$\eta=\omega$, $t_0=0$ and $T=Z^h$. Replacing the test
by $t^{-1/4}W(t)$ and multiplying by $Y^{-1/4}$ gives
a factor at most $Y^{2\omega}$ after the moment normalization.
Thus for each $\eps>0$ and $1\le Y\le Z^{22}$ we have
\begin{equation}\label{v4shift:cap}
 \left|\sum_{(a,B)=1}\alpha(a)\lambda_{i,uw}(a)q_a^{-3/4}
                            W(q_a/Y)\right|
             \ll_\eps Z^\eps\|W\|_{C^{J(\eps)}} .
\end{equation}
Choose $44\omega<\eps/2$ to absorb $Y^{2\omega}$, then
choose $h$ and finally the order $J(\eps)$. For a decreasing sequence of
values of $\eps$ take the union of all exceptional sets
through each finite stage before letting $Z$ grow. More
generally, let $1/2\le\sigma<3/4$ be a common abscissa. If
for every $\eta>0$ the remaining functions have no zeros
to the right of $\sigma+\eta/2$ up to height $Z^{h(\eta)}$
for some $h(\eta)>0$, the same proof replaces $3/4$ by
$\sigma$.

\begin{proposition}[Density with a fixed multiplier]\leavevmode\label{v4shift:density}
\resultmark{Proposition}{Density with a fixed multiplier}
Fix $0<d\le1/2$, $\eps>0$. There is $h>0$, independent of $w$, such
that for $P\ge2$ and $L_0=q_{\operatorname{rad}(w)}\le P$,
\begin{equation}\label{v4shift:count}
 \begin{gathered}
 \sum_{q_u\le P/L_0}
  \#\{\rho:L^S(\rho,\lambda_{i,uw})=0,\
       \Real\rho\ge(1+d)/2,\ |\im\rho|\le P^h\}
     \ll_\eps P^{R_6(d)+\eps},\\
 R_6(d)=1-\frac{10d}{15-6d}.
 \end{gathered}
\end{equation}
Zeros are counted with multiplicity, and $u$ may have
arbitrary sixth-power divisors.
\end{proposition}

\begin{proof}
We may take $P\ge8$ since bounded $P$ gives finitely many
$u$ and reduced multipliers, and the heights are bounded
for $h\le1$. Write $\ell=\log_P L_0$. At $Z=P$, $m=1-\ell$,
apply \eqref{v4shift:ordinary} and \eqref{v4shift:inverse}
with $Q_1\le\ell$. For lengths $r,s\in[0,22]$ the inverse
second moment and ordinary fourth moment have respective
upper exponents
\[
 e_\ell(r)=\max\{1-\ell,(1+5r)/6+2\ell/3\},\qquad 1.
\]
For the unshifted partition see
\cite[Theorem~7.1, (7.1)--(7.4), pp.~19--21]{ERH1922}.
We use the moments before partitioning as in
\cite[Lemma~16.1, pp.~59--60]{ERH1922}. To see how to
choose the cutoffs, at $\ell=0$ balance the two inverse
exponents with the ordinary exponent by taking
\[
 \begin{gathered}
 t_0=\frac{15}{15-6d},\qquad \kappa_0=\frac{2t_0}{3},\\
 1-d\kappa_0=\frac{1+5t_0}{6}-dt_0
     =1-2d(t_0-\kappa_0)=R_6(d).
 \end{gathered}
\]
For $\ell>0$ shorten both cutoffs by $\ell/d$. This keeps
$t-\kappa$ and $1-\ell-d\kappa$ fixed, and changes the
other inverse exponent by $(5/3-5/(6d))\ell\le0$.

If $1-\ell\le R_6(d)$, there are $O(P^{1-\ell})$ choices
of $u$ and $O((1+P^h)\log(2P))$ zeros for each $u$.
Indeed the analytic conductor is $\ll P(3+|t|)^{[K:\Q]}$,
so the preceding Jensen argument applies to the primitive
series. Otherwise put
\[
 t=t_0-\ell/d,\qquad
 \kappa=\kappa_0-\ell/d>0,\quad t-\kappa=t_0/3,\quad
 1/3\le t\le5/4 .
\]
We use the successive height intervals of
\cite[Lemmas~8.1--8.2, pp.~56--58]{Q} in the form of
\cite[\S7.2]{ERH1922}. Choose a small $\omega>0$.
For each $u$ contributing to the count, let $\beta_j$ be
the largest real part of a zero up to height $3j P^h$ for
$1\le j\le\lceil1/\omega\rceil+2$.

Since the $\beta_j$
increase weakly and are bounded by one, some consecutive
values differ by at most $\omega$. Choose a zero
$\rho=\beta+i\gamma$ with $\beta=\beta_j$ in the earlier
interval. The next interval and Lemma~\ref{v4shift:buffer}
give for either centrally normalized sum of scale $N\le P^{22}$
with modulation $(q_a/N)^{-i\gamma}$ the upper bound
\[
 P^\nu N^{\beta-1/2+4\omega}\|W\|_{C^J}
\]
up to a constant for any fixed $\nu>0$. For $\beta+4\omega>1+\omega$
use absolute convergence. The product of the inducing conductor
and the radical of the unramified primes deleted by $uw$ is
$\ll P$ even when local exponents cancel.

For the detection of a zero by two Dirichlet polynomials
compare \cite[proof of Proposition~8.3]{Q} and
\cite[proof of Theorem~7.1, \S7.2]{ERH1922}. Here we keep
$\lambda=\lambda_{i,uw}$, including its vanishing at the
excluded primes. With the smooth cutoff $V$ of the preceding
proof consider
\[
 \frac1{2\pi i}\int_{(2)}P^{20z}\Gamma(z)L^S(\rho+z,\lambda)
   \sum_a\mu(a)\lambda(a)q_a^{-\rho-z}V(q_a/P^t)\dd z .
\]
At $z=0$ the zero cancels the pole. Write $\mathfrak f$ for
the full conductor of the primitive $\lambda^*$ and $E$ as
in Section~\ref{v4shift:setup}.

On $-1/4\le\Real z\le2$ we
have $\Real(\rho+z)\ge1/4$. Take $A=3/2$ in the strip bound
of \cite[\S2.2]{ERH1922}, using absolute convergence to the
right of that strip. For a fixed $A_1>0$ this gives
\[
 \begin{aligned}
 |L^S(\rho+z,\lambda)|
 &\ll (\N\mathfrak f)^2(1+|\gamma+\im z|)^{A_1}
                  \prod_{\p\mid E}(1+q_\p^{-1/4})\\
 &\ll P^2(1+|\gamma+\im z|)^{A_1},
 \end{aligned}
\]
since the local product is at most $q_E^2$ and
$(\N\mathfrak f)q_E\ll P$. The exponential decay of $\Gamma(z)$
allows the shift to $-1/4$. By the trivial inverse estimate and
$|\gamma|\ll_\omega P^h$ the integral has exponent at most
\[
 -5+2+t(5/4-\beta)+A_1h\le-3+15/16+A_1h .
\]
Take $0<h<1/(1+A_1)$, to be decreased further below.

On the original line the extra weight $V(2q_aq_b/P^t)$
gives $e^{-1/P^{20}}$ by M\"obius inversion, since
$P^t\ge P^{1/3}\ge2$. Hence the double sum with weight
\[
 V(q_a/P^t)(1-V(2q_aq_b/P^t))\exp(-q_aq_b/P^{20})
\]
has modulus $1+o(1)$. Truncate smoothly at product norm $P^{21}$
with negligible error. The inverse and ordinary factors
lie in dyadic intervals of scales $P^r,P^s$ starting at
norm one. Up to $O(1/\log P)$ they satisfy
\[
 r\le t,\qquad r+s\ge t,\qquad r,s\le22 .
\]

Expand the weight, including the bounded real annular powers,
in the two logarithmic coordinates. Every fixed derivative
is uniformly bounded. For $r\ge\kappa$ use the pointwise
bound on the ordinary factor, and for $r<\kappa$ use it on
the inverse. Since $\beta\ge(1+d)/2$, the normalization
$P^{(1/2-\beta)(r+s)}$ then implies that, for some dyadic
intervals and Fourier indices $k_1,k_2$, the squared
modulus of the other centrally normalized sum is
\[
 \gg (1+|k_1|+|k_2|)^A
 \begin{cases}
   P^{dr-O(\omega+\nu)}&\text{for the inverse sum if }r\ge\kappa,\\
   P^{ds-O(\omega+\nu)}&\text{for the ordinary sum if }r<\kappa .
 \end{cases}
\]

Here $A$ can be any prescribed fixed exponent. Otherwise
sum the complementary upper bounds against the Fourier
coefficients, choosing the decay order after $A$ and the
order in the pointwise estimate. There are only logarithmically
many dyadic intervals in each variable, contradicting the
lower bound for the double sum.

For fixed $k_1,k_2$ take the supremum in $\gamma$ by Sobolev's
inequality on unit intervals before summing over $u$, as in
\cite[\S4.3, p.~14, and \S7.2, pp.~20--21]{ERH1922}.
The first derivative inserts $\log(q_a/N)$ on the fixed
annulus. Thus the moment estimates acquire at most a fixed
polynomial factor in $|k_1|+|k_2|$ and $1+P^h$. First
choose $\omega,\nu$ and the exponents in the moment bounds
sufficiently small in terms of $\eps$. Next take $h$ small
enough to allow for that polynomial and the number of zeros
per $u$, and $A$ large enough for the sum over $k_1,k_2$ to
converge. Choose the orders of the pointwise estimate and
the Fourier decay last.

Apart from the resulting arbitrarily small terms, the
exponent for the number detected by the inverse sum is at most
\[
 \max_{\kappa\le r\le t}(e_\ell(r)-dr)
 =\max\left\{1-\ell-d\kappa,\,
                (1+5t)/6+2\ell/3-dt\right\}
 =R_6(d).
\]
Indeed the first term equals $R_6(d)$ and the second equals
$R_6(d)+(5/3-5/(6d))\ell$. The fourth moment in the other
case gives $1-2d(t-\kappa)=R_6(d)$. This proves
\eqref{v4shift:count}, uniformly even as $\kappa\downarrow0$.
\end{proof}

For $q_u\le Z^p$ and fixed radical length $Q$, take
$P=Z^{p+Q+\eta}$ on each fixed mesh. If $h_*$ is the least
positive height exponent needed for its positive thresholds,
choose $0<\theta<\eta h_*/2$ so $4Z^\theta<P^{h_*}$
for large $Z$. At $d=0$ use the elementary count of $u$.
Letting the mesh size, $\eps$ and $\eta$ decrease to zero
gives the upper exponent $(p+Q)R_6(d)$, with $R_6(1/2)=7/12$.
For a sum of length $\ell$, shifting past the upper endpoint
of its zero interval gives the pointwise exponent $d\ell/2$.
This requires no positive lower bound on $p+Q$.

\subsection{Products of short sums with a fixed multiplier}
\label{v4shift:mixed}
After Poisson summation in Section~\ref{v4tra:section} the
remaining prime sums have a common sextic twist with the ordinary or
inverse sums. To prove \eqref{v4tra:short} we need a moment estimate
in terms of the total length of those sums and the maximum
length of any one of them.

\begin{lemma}[Products with short sums]\leavevmode\label{v4shift:products}
\resultmark{Lemma}{Products with short sums}
Suppose the primitive $L$-functions of each $\Phi_i$ and
all its finite twists have no zeros in $\Real s>b$ for some
$1/2\le b\le7/8$. Let $B$ be either a product of two ordinary
sums of total length $D$ or one inverse sum of length $D$.
Take $n$ further sums $\mathcal Q_i$ of the three types
above, with lengths
\[
 0\le x_i\le x,\qquad z=\sum_i x_i,\qquad T=D+z.
\]

The fixed characters and excluded primes may differ between
factors as in Section~\ref{v4shift:setup}, with a common
twist $a\mapsto\overline{\chi_a[uw]}$. Put
\[
 (M,B_0)=
 \begin{cases}
  (m+q,m+q)&\text{for the ordinary pair},\\
  (m-Q_1,m)&\text{for the inverse}.
 \end{cases}
\]
If $T\le M$, then
\begin{equation}\label{v4shift:product}
 \sum_{q_u\le Z^m}\left|B\prod_{i=1}^n \mathcal Q_i\right|^2
     \preceq Z^{B_0+(D+2z-M+6x)_+/4}.
\end{equation}
The factors may be identical. For $w=1$ we have $M=B_0=m$.
For the inverse factor alone, \eqref{v4shift:inverse} also
applies when $D>M$, giving exponent $m+5(D-M)_+/6$.
\end{lemma}

\begin{proof}
For an ordinary pair and sufficiently short prime sums, the
condition $D+2z\le M$ occurs in \cite[Theorem~4.9]{LiuSel}
and \cite[Theorem~2, p.~3]{Gao}, with the coefficient
restrictions and exceptional sets specified there. Here
we prove the estimate for all $u$ by induction. In the
inductive step a factor of length $y$ is transferred to
the first frequency by $h\mapsto hp^4$. The second orbital
summation reduces $m$ by $6y$ and keeps $w$ fixed.

Induct on $n$ with the same $x$. The case $n=0$ is
Lemma~\ref{v4shift:base}, independently of $b$. Given $\eps>0$,
choose a sufficiently small fixed $\delta>0$. If $m+q\le\delta$,
the elementary bound for the squared sum, apart from test
seminorms, is
\[
 Z^{m+T+o(1)}\le Z^{B_0+\delta+o(1)}
 \qquad(T\le M\le m+q,\quad m\le B_0).
\]
Suppose henceforth that $m+q>\delta$. Write $d_*=D+2z-M$.
If $d_*\ge-4x$, form the union of the exceptional sets at
$3/4+\omega$ for the fixed characters, as after
Lemma~\ref{v4shift:twists}.

For the squared modulus of a sum
of length $a$, Lemma~\ref{v4shift:buffer} gives limiting
exponents at most
\[
 a/2\quad\text{outside this union},\qquad
 (2b-1)a\le3a/4\quad\text{for all }u .
\]
Here we use the zero-free box and the all-height hypothesis,
respectively. The conductor bound in
Section~\ref{v4shift:setup} makes these estimates uniform in
the finite twist. Choose $0<\omega<1/20$ small in terms of
$\eps$, then $0<h<\omega\delta/[K:\Q]$ and finally the
derivative orders. This $h$ works for every $m+q>\delta$.
Choose $\delta$ and the other small exponents so that their
sum over the finitely many steps is at most $\eps$.

For the exceptional set the upper exponent is at most
\[
 (m+q)/4+3T/4\le B_0
\]
since $3Q_1\ge q$. On the complement use the pointwise
bound for the last factor and apply induction, noting that
\[
 x_n/2+(d_*-2x_n+6x)_+/4=(d_*+6x)_+/4 .
\]

\paragraph{Separating the powerful part.}
It remains to consider $d_*<-4x$, so $T<M-4x-z$.
Conjugate the product so that the symbol on the product
ideal $a$ is $\chi_a[u]$. The coefficient in the factor
indexed by $a_i$ contains
\[
 \alpha_i(a_i)\bar\Phi_i(a_i)\chi_{a_i}[w]\one_{(a_i,B_i)=1}.
\]
On writing $a_i=l_i a_i'$, the two symbols, the fixed
character and the coprimality condition split
multiplicatively, including their zeros. For an inverse sum use
\[
 \mu(l_i a_i')=\mu(l_i)\mu(a_i')\one_{(l_i,a_i')=1}.
\]
For a prime sum, $l_i\ne1$ requires $l_i$ to be the entire
prime, leaving the single term $a_i'=1$ and a logarithmic
factor. Thus extracting $l_i$ gives the normalization
$q_{l_i}^{-1/2}$ up to logarithms.

Fix the full powerful part of $a$, of length $w_0$, and its
distribution among the factors. Apply the triangle inequality
in $\ell^2$ over $u$. Writing each powerful ideal as $a_0^2b_0^3$
with $b_0$ squarefree gives
\[
 \#\{a_0^2 b_0^3:q_{a_0}^2 q_{b_0}^3\ll Z^{w_0}\}
 \ll Z^{w_0/2}\sum_{b_0}q_{b_0}^{-3/2}\ll Z^{w_0/2},
\]
as in \cite[proof of Lemma~4.8, p.~27]{HuQRH}. This cancels
$Z^{-w_0/2}$ up to a divisor bound for the distributions.
The remaining scalar depending on $u$ has modulus at most
one apart from logarithms. The remaining product ideal is
squarefree, prime to the powerful part, and has length
$X=T-w_0$.

In both orbital summations use
\cite[\S2.3, (2.3)]{ERH1922}, equivalently
\cite[Lemma~3.6, (3.31), pp.~15--16]{HuQRH} with trivial
continuous character and no other excluded primes.
For a periodic coefficient $f$ modulo $a$, invariant under
$\Gamma$, the complete sum at frequency $h$ is
\[
 \sum_{x\bmod a} f(x)e(hx/a).
\]
At scale $Y$ its multiplier is $Y/q_a$ times the transformed
test evaluated at $Yq_h/q_a$ if $h\ne0$, and a constant
times $Y/q_a$ at zero.

Use a nonnegative orbital majorant vanishing at zero, as
constructed immediately before \cite[Lemma~18.2]{ERH1922}.
Indeed, vary a single complex coordinate of a compact
norm-one neighborhood by dilations through bounded positive
norms. The closure is compact and avoids the origin because
a second complex coordinate stays away from zero. A
sufficiently large nonnegative smooth function of compact
support away from zero gives the majorant. The transformed
test and its fixed Euler derivatives are bounded by
$O_N((1+|\log t|)^{C_S}(1+t)^{-N})$.

At each summation
truncate the nonzero frequencies at the dual scale times
$Z^\zeta$, using arbitrarily many derivatives to make the
tail negligible. Use a common truncation on each dyadic
box. We suppress $O_n(\zeta)$ in the length formulas until
we check the endpoints.

\paragraph{First orbital summation.}
At frequency zero the two squarefree products must
coincide, since a prime in just one gives a nonprincipal
complete sum. The normalized diagonal is at most
$Z^{m+o(1)}$ by the divisor bound.

At nonzero frequency write $C$ for the common divisor of the
two products and $a,b$ for their coprime remainders. Expand
$\one_{(u,C)=1}$ by M\"obius inversion. For $E\mid C$
write $u=Eu'$, so the scale of $u'$ becomes $Z^m/q_E$.

Let $c,e$ be the lengths of $C,E$ and put $L=X-c$.
The coefficient of $a$ contains $\chi_a[E]$ in addition to
$\chi_a[w]$. The modulus is $ab$. With
\[
 G(a,h)=q_a^{-1/2}\sum_{x\bmod a}\chi_a[x]e(hx/a)
\]
the normalized complete sum is
$G(a,h)\overline{G(b,-h)}$. Indeed the two cross factors
from the Chinese remainder theorem cancel by reciprocity.
Keeping central normalization on the two remainders, the
exponent of the scalar and the upper bound for the length
of $h$ are respectively
\[
 m-X-e,\qquad K_0=2L+e-m.
\]

Indeed the extracted normalizations give $q_C^{-1}$ and
Poisson summation gives $Z^m/(q_E\sqrt{q_aq_b})$.
The original scale is therefore $Z^m$ even if $q>m$.
If $K_0$ is negative by more than the truncation error,
there are no nonzero frequencies.

The calculation so far assumed $(a,b)=1$. Impose this
condition in the separated expression by
$\sum_{D_0\mid a,b}\mu(D_0)$, and apply Cauchy--Schwarz
to the two sides, including the outer sums over ideals.
On one side write $a=p a'$, where $p$ is what remains of
the last factor $\mathcal Q_n$, of length $y\le x_n$. If
it has already been fully extracted, take $p=1$, $y=0$.

For the transfer of a prime to the frequency see
\cite[\S4.5, Proposition~4.8]{LiuSel}. Here $p$ may be
composite. Since $a$ is squarefree, multiplicativity and
reciprocity give for $(p,a')=1$
\[
 G(pa',h)=G(p,h)G(a',h)\chi_{a'}[p]^2
                     =G(p,h)G(a',hp^4) .
\]
The last expression vanishes when $(p,a')\ne1$ because the
character of squarefree $a'$ is primitive. It therefore enforces
that condition after separation.

Write $D_0=D_p D_a$ with $D_p\mid p,D_a\mid a'$. The
number of choices is bounded by the number of divisors of
$D_0$.
Separate the annular tests and apply Cauchy--Schwarz in
$p$. The sum of the squared normalized weights is
$\preceq1$ since $|G(p,h)|\le1$. Group the nonnegative
terms by the nonzero orbit
\[
 H=hp^4,\qquad K=K_0+4y,\qquad L'=L-y .
\]
For fixed $H,D_a$ the ideals $p,D_p$ are divisors of $H$
and thus determine $h,D_0$ with divisor multiplicity.
After separation the other tests are independent of $p$,
and $G(a',H)$ already enforces $(a',p)=1$. We now have a
sum of squares over $H$ of length at most $K$, with
$D_a\mid a'$ and $a'$ of length $L'$.

\paragraph{Second orbital summation.}
Enlarge the positive sum over $H$ to the smooth orbital
majorant at length $K$. For two ideals $A,B'$ of length
$L'$ use the correlation
\[
 \begin{aligned}
 &\sum_{H\bmod AB'}G(A,H)\overline{G(B',H)}e(-lH/(AB'))
           =\sqrt{q_Aq_{B'}}\,\mathcal F(A,B';l),\\
 &\mathcal F(A,B';l)=
     \sum_{\substack{x\bmod A,\ y\bmod B'\\ B'x-Ay\equiv l\bmod AB'}}
                 \chi_A[x]\overline{\chi_{B'}[y]} .
 \end{aligned}
\]
This follows by additive orthogonality. Compare the correlation
in \cite[proof of Lemma~18.2, pp.~72--73]{ERH1922}
for $j=1$ and squarefree denominators. At zero the only
contribution is from $A=B'$, and
$\mathcal F(A,A;0)=\phi(A)\le q_A$. If $D_a$ has length
$f$, the number of possible $A$ is at most $Z^{L'-f+o(1)}$.
Thus the zero frequency gives exponent at most $K-f$.
Including the choices of $C,E,D_a$ gives
\[
 m-X-e+c+f+K-f=L+4y\le M\le B_0 .
\]

At nonzero frequency write $A=G_0 a_1$, $B'=G_0 b_1$,
where $G_0=(A,B')$ has length $g$. The remainders are
coprime and prime to $G_0$. The congruence requires $G_0\mid l$,
and then determines $x\bmod a_1$ and $y\bmod b_1$ from
$B'x\equiv l$ and $Ay\equiv-l$, respectively. Modulo $G_0$
substitute $x'=b_1x$, $y'=a_1y$. Their difference is $l/G_0$,
and the extra character factors cancel by reciprocity,
\[
 \overline{\chi_{a_1}[G_0 b_1]}\chi_{b_1}[G_0 a_1]\,
 \overline{\chi_{G_0}[b_1]}\chi_{G_0}[a_1]=1 .
\]
Thus
\[
 \mathcal F(A,B';l)=\mathcal F(G_0,G_0;l)
             \chi_{a_1}[l]\overline{\chi_{b_1}[-l]} .
\]
At each prime of $G_0$ the two units have prescribed
difference $l/G_0$.

For nonzero difference their ratio runs through all nonzero
field elements except $1$, giving $-1$ for the local sum.
For difference zero the sum is $q_\p-1$. Write $V$ for the
product of the latter primes, of length $\nu$. Thus
\[
 l=G_0 Vh',\qquad |\mathcal F(G_0,G_0;l)|\le q_V,\qquad \nu\le g.
\]
Retain this scalar until both remaining products are formed.

Since $-1$ is a sixth power, the first side has symbol
$\chi_{a_1}[Elw]$ and the second its conjugate. Undoing the
initial conjugation gives the new twisting parameter and its
length bound
\begin{equation}\label{v4shift:free}
 u_{\rm new}=El,\qquad
             \log_Z q_{u_{\rm new}}\le e+2L'-K=m-6y .
\end{equation}
Restoring the truncation errors gives the upper bound
$m-6y+C_n\zeta$ for some fixed $C_n>0$. Since $q_{El}\ge1$,
there are no nonzero frequencies if $m-6y<-C_n\zeta$.
Otherwise we may use the larger exponent
$\max(0,m-6y)+C_n\zeta=m-6y+O_n(\zeta)$.
The identity in \eqref{v4shift:free} follows from
\[
 e+2L'-K=e+2(L-y)-(2L+e-m+4y)=m-6y .
\]
The two factors $\chi_{a_1}[Ew]$ and $\chi_{a_1}[l]$
combine into $\chi_{a_1}[u_{\rm new}w]$ even at common primes.
Consequently $q$, $X_2$ and $Q_1$ are unchanged, and the
same fixed characters occur after undoing conjugation.

Sum over $C/E$ only after applying the estimate for fixed
$C/E$, with at most $Z^{c-e+o(1)}$ choices. For given
$El\ne0$, the ideals $E,G_0,V$ are divisors, as is
$D_a\mid G_0$. The choices, including their distribution
among the factors, are bounded by a divisor function.
Since $EG_0\mid El$, the symbol enforces coprimality
with $E,G_0$ and $D_a$. The conditions at $C/E$, the
powerful part and the original excluded primes remain fixed.
The Poisson multiplier has exponent $K-L'$,
and the correlation and the two extracted normalizations
give the further exponent $\nu-g$. The total exponent of
these factors is
\[
 m-X-e+(K-L')+\nu-g+c-e=5y-e+\nu-g\le5y .
\]

\paragraph{Remaining coprimality and uniformity.}
Impose coprimality of the two remainders by a common
M\"obius divisor $B_1$. Expand squarefreeness on each side
by $\sum_{D_1^2\mid a_1}\mu(D_1)$ and its analogue before
the last application of Cauchy--Schwarz. To impose
$\operatorname{lcm}(B_1,D_1^2)\mid a_1$, distribute each
required prime power among the factors. Use
inclusion-exclusion over the distributions, taking
coordinatewise maxima on intersections. This gives only
a bounded number of possibilities per prime. Extract the
divisors as above, fixing $B_1$, the square divisors and
their distributions before summing over $El$. For example,
extracting $b$ from an inverse index $ba$ uses
$\mu(ba)=\mu(b)\mu(a)\one_{(a,b)=1}$. The resulting
exclusions are fixed. For a prime index any nonunit
extracted divisor fixes that prime and removes the sum.

For squarefree $B_1$ of polynomial norm,
\[
 \sum_{D_1\ {\rm sf}}
 q_{\operatorname{lcm}(B_1,D_1^2)}^{-1/2}
              \preceq q_{B_1}^{-1/2},
\]
where the sum is restricted to polynomial norm. Indeed for
$D_1=d e'$, $d\mid B_1$, $(e',B_1)=1$, the summand is
$q_{B_1}^{-1/2}q_d^{-1/2}q_{e'}^{-1}$. Multiplying the
bounds for the two sides leaves the harmonic weight
$q_{B_1}^{-1}$.

At every step, partition the extracted norms dyadically and
expand the smooth kernels on fixed logarithmic boxes before
applying Cauchy--Schwarz. After multiplication of the Fourier
characters by fixed outer cutoffs, the remaining tests are
independent of $p$ in $H=hp^4$ and of the divisors of $El$.
Dependence on these parameters remains in the Fourier
coefficients, which decrease rapidly and uniformly up to
logarithms by the derivative estimates for the orbital
transforms. We can therefore sum the nonnegative terms
over all $El$ up to the enlarged bound with the stated
multiplicities. Each estimate for a shorter product uses
fixed coprimality conditions in the remaining sums.

On each side the new parameters are $M-6y,B_0-6y$, and
there are at most $n-1$ further sums. A fully extracted
factor of $B$ leaves only the unit ideal. The lengths satisfy
\[
 \begin{aligned}
 D'&\le D,\qquad z'\le z-y,\\
 D'+z'&\le T-y\le M-4x-2y\le M-6y,\\
 D'+2z'-(M-6y)&\le d_*+4y .
 \end{aligned}
\]
Induction gives at most
\[
 5y+B_0-6y+(d_*+4y+6x)_+/4
                 \le B_0+(d_*+6x)_+/4 .
\]

To allow for the dyadic endpoints and frequency cutoffs,
increase the bounds on the twisting parameters and $x$ by
$O_n(\zeta)$ through the finitely many steps. Choose $\zeta$
sufficiently small in terms of $\eps$. Determine the derivative
orders starting with the last step, so the Fourier decay at
each step dominates all subsequent seminorms. For this order
of choices compare
\cite[Lemma~4.12 and Remark~4.13, pp.~36--37]{HuQRH}.
\end{proof}

\paragraph{Order of application.}
Lemma~\ref{ex:04:start} gives the initial zero-free
half-plane $\Real s>11/12$ by \eqref{v4shift:tail}.
For $J=0$ and $y'=.13$ the unmarked comparison of
Section~\ref{sec:prelim} uses Lemma~\ref{v4shift:base},
Lemma~\ref{v4shift:buffer} and the two zero counts above.
It does not require Lemma~\ref{v4shift:products}. For every
character of infinite order modulo norm powers the resulting
upper bound for the real parts of zeros is
\[
                 11/12-.13/2=511/600<171/200 .
\]
A finite twist preserves infinite order modulo norm powers.

Thus after this comparison we may use $b=171/200$ in
Lemma~\ref{v4shift:products}. In particular the squared
modulus of a sum of length $a$ has upper exponent
$(2b-1)a=.71a$, as needed for the subsequent transfers.
Only nonvanishing is applied separately to each twist.
The uniform bounds use the original fixed $S$ and
Lemma~\ref{v4shift:buffer}.

\section{From the marked integral to a sixth-power-free sum}
\label{v4ref:section}

When $\beta_\psi>b(y')$, Proposition~\ref{v4high:comparison}
uses the principal frequency to bound $Y^{1/2}|I^\dagger_{\mathcal P}|$
from below along a sequence. To estimate the same integral
from above, we apply the cubic transformation twice, with
the angular functional equation of Proposition~\ref{v4norm:kubota}
between the two applications. The twisting ideal $d_*$ in
\eqref{v4ref:dual} is sixth-power-free, and all the marked
prime divisors occur in a single ideal $b_Rb$. The resulting
estimate is stated in Proposition~\ref{ex:05:reduction}.

We start with Hu's integral \cite[(6.1)--(6.3)]{HuQRH}.
For the Gaussian, the two test functions and integration over
the norm-one subgroup see OpenAI
\cite[(4.1)--(4.2), (7.1)--(7.3)]{PRtheta}.
In the first transformation we keep the cross terms of
\eqref{v4ref:pair}. Their changes in \eqref{v4ref:increment}
produce the character factors for the Gauss sums at
arbitrary moduli in \eqref{v4ref:fullcrt}. After reflection,
Lemma~\ref{ex:05:cancel} removes the interior terms in
the sum over $h_1$ from \eqref{v4ref:choices}. We then verify that
the second cubic transformation of \cite[Theorem~3.5]{HuQRH}
applies to the whole index $cn^3$, including the primes
common to $c$ and $n$.

\subsection{Normalization and local conditions on the marked integral}
\label{v4ref:initial}

We specify the local modifications of the integral
\eqref{v4ref:raw} before summing over its marked prime divisors.
Their exponents determine the pairings in \eqref{v4ref:pair}
and the Euler factors in the principal term of
Section~\ref{v4high:section}.

Let $K$ be a number field containing $\mu_{12}$. We use the
conventions of Section~\ref{v4norm:arithmetic} and
\cite[Proposition~3.1]{HuQRH}. Fix a set $S$ containing the
archimedean places, the places over $6$, those dividing the
different and the fixed finite conductors, and the exceptional
places of the cubic theta series. Enlarge $S$ so that
$\mathcal O=\mathcal O_{K,S}$ is principal. We sum over
integral ideals outside $S$.

By Lemma~\ref{ex:02:generators}
we may denote an ideal and its allowed generator by the
same letter, with $q_a=\N a=|a|_S$. Put
\[
 \Gamma=(\mathcal O^\times)^6,\quad
 \mathcal U=\mathcal O^\times/\Gamma,\quad
 \mathcal V_S=K_S^\times/K_S^{\times6}=E\oplus\mathcal B .
\]
The pairing $H_S$ is the product of the local sixth Hilbert symbols.
The unit image $E$ and the complement $\mathcal B$ are isotropic.
Allowed generators have class in $\mathcal B$ and are multiplicative
modulo $\Gamma$. Write $[a]$ for this class. With
$\chi_a(d)=\chi_a[d]=(d/a)_6$ in the modulus convention one has
\[
 \chi_a(b)=\chi_b(a),\qquad
 \chi_a(\epsilon)=H_S(a,\epsilon)\quad(\epsilon\in\mathcal U)
\]
for coprime allowed $a,b$.

For arbitrary $u$, the sextic twist
at $a$ is $\chi_a(u)$. If a factor requires a unit, we extend
it by zero on nonunits, even when the exponent of the
character is divisible by six.

Use the self-dual trace measures, additive character $e_S$ and norm
section $\ell_t$ of \cite[\S3.1]{HuQRH}. Thus $\ell_t$ is one at
the finite places and $t^{1/(2r)}$ at the $r$ complex places.
For a prime $p$ put $q=q_p$ and write
\[
 g_b(m)=\sum_{d\bmod b}\chi_b(d)e_S(md/b),\qquad
 \gamma_j(c)=q_c^{-1/2}\sum_{d\bmod c}\chi_c(d)^j e_S(d/c)
 \quad(c\ \text{squarefree}).
\]

Locally abbreviate $\gamma_j(p)$ by $g_j$ when $6\nmid j$.
Since $12\mid q-1$, $\chi_p(-1)=1$. Thus the two additive signs
agree in these Gauss sums. Orthogonality gives the first
identity below, and the second is the Chinese remainder
formula of \cite[(3.5)]{HuQRH}.
\begin{equation}\label{v4ref:crt}
 g_jg_{-j}=1,\qquad
 \gamma_j(cc')=\gamma_j(c)\gamma_j(c')\chi_c(c')^{2j}
 \quad ((c,c')=1).
\end{equation}
For the first formula substitute $x=ty$ in the product of the
prime sums. The sum over $y\ne0$ is $q-1$ at $t=-1$ and $-1$
elsewhere. The second formula uses the inverse complementary
modulus in each additive character and then reciprocity.

Let $\Lambda$ and $G_{\rm fin}$ be the unitary and finite-order
characters of \cite[Proposition~3.1(iv), (3.3)]{HuQRH}. We have
\[
 \gamma_1(p)\gamma_2(p)=-\Lambda(p)G_{\rm fin}(p),
 \qquad \gamma_3(p)^2=1,
\]
and $\gamma_3(p)$ extends to a fixed quadratic or trivial character.
For the signs see \cite[Lemma~3.4, (3.9), (3.13)]{PRtheta}
and the calculation over $K$ in \cite[\S4.1]{ERH1922}.

Let $\mathfrak q$ be the prime of $\Q(\mu_3)$ below $p$,
$q_0=\N\mathfrak q$ and $f=[k(p):k(\mathfrak q)]$, where
$k$ denotes the residue field. Identify $\mu_3$ with its
reduction at $\mathfrak q$ and take the cubic power
residue character
\[
 \alpha(x)=x^{(q_0-1)/3}\qquad(x\in k(\mathfrak q)^\times).
\]
Then $\chi_p^2=\alpha\circ\N_{k(p)/k(\mathfrak q)}$ since
$(q_0-1)(1+q_0+\cdots+q_0^{f-1})=q-1$.

Write $\N$ for this residue field norm and $G$ for the
unnormalized Gauss sums. Applying the Davenport--Hasse lifting
relation \cite[(0.8)]{DH}, in the form of Hoshi and Kanai
\cite[Theorem~1.1]{HK}, to $G(\alpha)$ and $G(\alpha^2)$ gives
\[
 \begin{aligned}
 J(\alpha,\alpha)&=G(\alpha)^2/G(\alpha^2),\\
 \sqrt q\,\gamma_2(p)^3
    &=J(\alpha\circ\N,\alpha\circ\N)=(-1)^{f-1}J(\alpha,\alpha)^f .
 \end{aligned}
\]
Let $\pi_+$ generate $\mathfrak q$ with $\pi_+\equiv1\bmod3$.
The chosen power of $x$ gives $J(\alpha,\alpha)\equiv0\bmod
\mathfrak q$ by summing $(x(1-x))^{(q_0-1)/3}$ in the residue
field. For a primitive cube root $\zeta$ write
$\alpha(x)=\zeta^{j(x)}$ for $x\ne0$. Since each value of
$\alpha$ occurs equally often,
\[
 \sum_{x\ne0,1}\big(j(x)+j(1-x)\big)\equiv0\pmod3 .
\]
Expanding modulo $(1-\zeta)^2=(3)$ gives
$J(\alpha,\alpha)\equiv q_0-2\equiv-1\bmod3$.
Together with $|J(\alpha,\alpha)|=\sqrt{q_0}$ this gives
$J(\alpha,\alpha)=-\pi_+$ as in \cite[\S4.1]{ERH1922}.
Thus the lifted Jacobi sum is $-\pi_+^f$ and
$\gamma_2(p)^3=-\Lambda(p)$.

As in Lemma~\ref{v4norm:orientation}, remove the global norm twist
of $\psi$ and conjugate if necessary so
that $L=\bar\Lambda\bar G_{\rm fin}\psi$ has a nonzero angular
weight. This is possible since the angular weights of $\Lambda$
are $\pm1$. Write $l=L(p)$.

We shall use the following scales and exponents.
\begin{equation}\label{v4ref:scales}
\begin{gathered}
 x=14/25,\qquad .13\le y'\le38/275+.000090,\qquad
 X=Z^x,\quad Y=Z^{y'},\\
 M=x+y',\quad v'=2M-1,\quad D'=y'+3v'-M=5x+6y'-3,\\
 X'=2D'-v',\qquad p'=y'+X'-D'.
\end{gathered}
\end{equation}
At $y'=.13$ the last three lengths are $.58,.78,.33$.
At $y'=38/275+\nu$ they are
$173/275+6\nu,237/275+10\nu,102/275+5\nu$.
Throughout we have $D'<.630$, $v'<.397$, $y'+v'<.54$.

Set $T_0=K_S^1$, $P_G(t)=e^{-(\log t)^2/4}/(2\sqrt\pi)$.
For functions on $(0,\infty)$ use the Mellin transform
\[
 \widehat W(s)=\int_0^\infty W(x)x^s\,\frac{dx}{x},
 \qquad \widehat P_G(s)=e^{s^2}.
\]
For $W_0$ on $K_S$ let $\widehat W_0$ denote the additive
Fourier transform.

\begin{auxlemma}[Test functions for the principal residue]\leavevmode\label{ex:05:tests}
\resultmark{Lemma}{Test functions for the principal residue}
There exist a Schwartz--Bruhat function $W_0$ supported on
a compact subset of $K_S^\times$ and a function
$W_1\in C_c^\infty((0,\infty))$ satisfying
\[
 \widehat W_0(0)=0,\quad
 \mathcal M(z)=\int_{K_S^\times}\widehat W_0(t)|t|_S^z\,d^\times t,
 \quad\mathcal M(1/6)\ne0,\quad \int_0^\infty W_1(t)\,dt\ne0.
\]
We may take $W_1$ nonnegative. For every such $W_0$ the
integral defining $\mathcal M$ is holomorphic on
$\Real z>0$ and rapidly decreasing in $|\im z|$ on each
closed vertical strip there.
\end{auxlemma}

\begin{proof}
Use the construction in \cite[(6.2)]{HuQRH} and
\cite[(7.1)--(7.2)]{PRtheta}. At one complex place $v$ take
the difference of two nonnegative smooth radial functions
on separated annuli with equal positive additive integrals.
Their integrals against $|t|_v^{5/6}d^\times t$ differ since
this measure is a positive constant times $|t|_v^{-1/6}\,dt$.
At every other place take a nonnegative, nonzero factor
supported on an annulus. The resulting tensor product $W_0$ has
$\widehat W_0(0)=0$, whereas
\[
 \int_{K_S^\times}W_0(t)|t|_S^{5/6}\,d^\times t\ne0 .
\]
Tate's local functional equation
\cite[Theorem~2.4.1 and \S2.5]{TateThesis} pairs $1/6$ with
$5/6$. Its factors for the trivial character are finite and
nonzero there by \eqref{v4norm:complex}--\eqref{v4norm:finite}.
This proves $\mathcal M(1/6)\ne0$. Take $W_1$ nonnegative
and nonzero.

Since $\widehat W_0$ is Schwartz--Bruhat, the integral for
$\mathcal M$ converges absolutely for $\Real z>0$, uniformly
on compact subsets. On a strip $0<\sigma_0\le\Real z\le\sigma_1$ the
same holds for all fixed radial logarithmic derivatives of
$\widehat W_0$ at a complex place. Repeated integration by
parts in $\log|t|_v$ gives the rapid decay.
\end{proof}

Fix $W_0,W_1$ as in Lemma~\ref{ex:05:tests}. In particular
$\mathcal M(1/6)\widehat W_1(1)\ne0$ in the double residue of
Section~\ref{v4high:principal}.

The unmodified integral, with $L$ evaluated on the entire
ideal $\mathfrak a=cn^3$, is
\begin{equation}\label{v4ref:raw}
\begin{aligned}
 I(X,Y,Z)
 ={}&\int_{T_0/\Gamma}\sum_b\frac{W_1(q_b/Y)}{Y\sqrt{q_bX}}
 \sum_{m\in\mathcal O}\frac{g_b(-m)}{\sqrt{q_b}}\,
 W_0\left(\frac{m}{t\ell_{q_bX}}\right)\\
 &\quad{}\cdot
 \sum_{\substack{c\ {\rm squarefree},\,n\\ \mathfrak a=cn^3}}
 \frac{\gamma_2(c)L(\mathfrak a)}{\sqrt{q_c}\,q_n}
 \chi_{\mathfrak a}(m)P_G(q_{\mathfrak a}/Z)\,dt .
\end{aligned}
\end{equation}
Here $dt$ is quotient Haar measure. We allow $c$ and $n$ to
have common prime divisors. Multiplying $m$ by a sixth power
of a unit preserves the symbols and, by a change of variable,
$g_b(-m)$. The integral therefore descends to $T_0/\Gamma$.

On a compact set of representatives the $b,m$ ranges are
finite by the ideal count and the discreteness of $\mathcal O$
in $K_S$. The support of $W_0$ excludes $m=0$. For each
$\sigma>1/2$ the Gaussian in \cite[(6.1)]{HuQRH} satisfies
$P_G(t)\ll_\sigma t^{-\sigma}$, whence
\[
  \sum_{c\ {\rm squarefree},\,n}
  \frac{|P_G(q_{cn^3}/Z)|}{\sqrt{q_c}\,q_n}
  \ll_\sigma Z^\sigma
      \zeta_K^S(\sigma+1/2)\zeta_K^S(3\sigma+1).
\]
The same argument applies to each of the following local
modifications.

\paragraph{Local factors and dilations.}
At a chosen prime $p$ specify a tuple
$(\alpha,\beta,\gamma;R_p,S_p,J_p;C_p)$ and one of the rules
$1,U,C$. Multiply the arguments of $I$ by $q^\alpha,q^\beta,q^\gamma$
respectively and multiply its summand by
\[
 C_p\,\chi_p(m)^{R_p}\chi_p(b)^{S_p}
 \begin{cases}
 1&J_p=0,\\
 \chi_p(\mathfrak a)^{J_p}&J_p>0 .
 \end{cases}
\]

In particular $p\nmid mb$. The rule $1$ makes no further change.
The rule $C$ multiplies the summand by
$\one_{p\mid\mathfrak a}-q^{-1}$. The rule $U$ adds to the
original term a second term in which $\gamma,R_p$ both increase
by three and the summand acquires the additional factor
$-l^{-3}\one_{p\mid\mathfrak a}$. For each unordered pair of
chosen primes include the following factor with the
exponents of the term in question.
\begin{equation}\label{v4ref:physicalpair}
 \chi_p(p')^{\,2R_pR_{p'}+R_pJ_{p'}+R_{p'}J_p}.
\end{equation}
A dilation of index
$\delta_0$ at $p$ acts by
\begin{equation}\label{v4ref:dilation}
 (\alpha,\gamma)\longmapsto(\alpha-6\delta_0,\gamma-12\delta_0),
 \qquad C_p\longmapsto C_p q^{-\delta_0}l^{12\delta_0}.
\end{equation}

\paragraph{Initial local terms.}
Before dilation the parameters are as follows. In the upper
part of the table take integers $\delta_0\ge1$, and in the
lower part take $\delta_0\ge0$.
\begin{equation}\label{v4ref:old}
\begin{array}{c|rrr|rrr|l|c}
 &\alpha&\beta&\gamma&R_p&S_p&J_p&C_p&\text{rule}\\ \hline
 0&0&0&0&0&0&0&1&U\\
 D&-1&0&0&0&-1&1&q^{-1/2}&1\\
 B&1&-1&0&-1&2&0&q^{-1}g_1&U\\
 C&0&0&3&3&0&0&l^{-3}&C\\
 T&1&-2&0&-2&3&1&q^{-2}g_2&1\\
 E&-2&0&0&0&-2&2&q^{-1}&1\\
 BC&1&-1&3&2&2&0&q^{-1}g_1l^{-3}&C\\ \hline
 B^+&-1&-1&-4&3&0&0&q^{-3/2}g_1g_2l^4&U\\
 C^+&-4&0&-5&-1&2&0&q^{-1/2}g_4l^5&C\\
 T^+&0&-2&-4&2&2&0&q^{-5/2}g_1^2g_2l^4&U\\
 E^+&-5&0&-6&0&1&5&q^{-3/2}l^6&1\\
 (BC)^+&-4&-1&-7&0&3&3&q^{-2}g_1g_2l^7&1
\end{array}
\end{equation}
Even in case $0$ the condition $p\nmid mb$ is imposed. One
may also leave the prime unrestricted.

\paragraph{Further local terms.}
To specify these terms we use a tuple $(j,k,\ell;P,S;A)$.
The local exponent $S$ is distinct from the set of places.
Put
\[
 t=2P+S,\qquad r=-3P-2S,\qquad e=(-r\bmod6)\in\{0,\ldots,5\}.
\]
Locally write $K$ for the valuation of the frequency. Take
\[
\begin{array}{c|rcc|l}
 t\bmod6&K&J_p&\text{rule}&D_{\rm loc}\\ \hline
 0&0&0&U&1\\
 4&-2&0&C&q^{-1/2}g_2\\
 1,2,3,5&-2&(4-t\bmod6)&1&g_{J_p-4}g_{J_p}
\end{array}
\]
and prescribe
\begin{equation}\label{v4ref:physical}
 \begin{gathered}
 \alpha=k-j,\qquad \beta=-k,\qquad \gamma=\ell-2j-K,\\
 R_p=P+K,\qquad S_p=S,\qquad C_p=q^{-k/2}A l^K/D_{\rm loc}.
 \end{gathered}
\end{equation}
Thus $2R_p+S_p+J_p\equiv0\bmod6$. The coefficient
$A$ excludes the two unit factors in the first cubic transformation.
Write $q^{-H}$ for the bound on $|A|$ obtained by replacing
$1-q^{-1}$ by one.

Take $L_1=3n+i$ locally, $n\ge0$, $i=0,1$. The family
$\mathcal C$ has $k=0,1$ and
\begin{equation}\label{v4ref:C}
\begin{aligned}
 \ell&=L_1,\quad e=(3\ell+k\bmod6),\quad j=3\ell+k-e,\\
 P&=-k-\ell,\quad S=2k,\quad
 A=q^{-n-(i+k)/2}g_2^i g_1^k l^{5\ell+2k-2e}.
\end{aligned}
\end{equation}
For $\mathcal D_m$, $2\le m\le5$, set $L_1=0$ unless $m=4$ and use
\begin{equation}\label{v4ref:D}
\begin{aligned}
 k&=0,\quad \ell=2m-2+L_1,\quad e=(-2m+3L_1\bmod6),\\
 j&=3\ell-m-e,\qquad P=2-L_1,\qquad S=-m,\\
 A&=q^{-m/2-n-i/2}g_2^i l^{8m-10-2e+5L_1}\,b_m/s_m,\\
 (s_2,s_3,s_4,s_5)&=(1,g_1g_3,q^{-1/2}g_2,1),\\
 b_m&=1\ (m\ne4),\qquad b_4=\one_{L_1>0}-q^{-1}.
\end{aligned}
\end{equation}
In both families $0\le e\le4$. Put $a=e+1$ and
$N_0=\lfloor(L_1+2)/6\rfloor$. A change of size $h$ means the
substitution
\[
 (j,P,S)\longmapsto(j+h,P+2h,S-h)
\]
with $k,\ell$ unchanged. Write $\rho_0=g_3 l^2$.

If $N_0=0$ either keep the original term or make a change of
size $a$ and multiply $A$ by $q^{-1/2}g_a\rho_0^a$.
If $N_0>0$, first choose $0\le h_1<N_0$ and make a change
of size $-6h_1$ with multiplier $q^{-h_1}\rho_0^{-6h_1}$.
Then make one further change from the following table.
\begin{equation}\label{v4ref:choices}
 \begin{array}{c|ccc}
 h&0&a&a-6\\ \hline
 \text{multiplier}&1-q^{-1}&q^{-1/2}g_a\rho_0^a&
             -q^{-1/2}g_a\rho_0^{a-6}.
 \end{array}
\end{equation}
Apply \eqref{v4ref:physical} to the resulting tuple and then
\eqref{v4ref:dilation} with $\delta_0\ge0$.

Adjoin these terms only for $\mathcal C$ with $n\ge1$ and for
$\mathcal D_3,\mathcal D_4,\mathcal D_5$. As
\eqref{v4ref:olddata} will show, the initial terms already
include $\mathcal C$ with $n=0$ and $\mathcal D_2$. Define
$I^\dagger$ by summing over finite sets of chosen primes,
with one choice at each prime.

\paragraph{The marked prime divisors.}
In each summand of $I^\dagger$ put
\begin{equation}\label{v4ref:marks}
 \begin{gathered}
 b_{\rm tot}=b\prod_{p\ {\rm chosen}}p^{-\beta_p},\\
 \mathcal P(b_{\rm tot})=
 \prod_{i=1}^J\sum_{p\mid b_{\rm tot}}(\log q_p)
                  W_i^{\rm pr}(q_p/Z^\kappa).
 \end{gathered}
\end{equation}
Fix an integer $J\ge0$ and $\kappa>0$. Choose the smooth prime
weights with supports in pairwise disjoint compact subintervals
of $(1,2)$. The empty product is one. Inserting
$\mathcal P(b_{\rm tot})$ defines $I^\dagger_{\mathcal P}$.

\begin{auxlemma}[Support of the marked integral]\leavevmode\label{ex:05:support}
\resultmark{Lemma}{Support of the marked integral}
For $Z\ge2$ use the scales \eqref{v4ref:scales}, the tests of
Lemma~\ref{ex:05:tests} and the local terms
\eqref{v4ref:old}--\eqref{v4ref:choices} with their prescribed
dilations. For a chosen prime $p$ let $\alpha_p,\beta_p$ be
the exponents before dilation and write $\delta_p$ for the
dilation index at $p$. Put
\[
 j(p)=-\alpha_p-\beta_p,\qquad
 D_0=\prod_{p\ {\rm chosen}}q_p^{j(p)+6\delta_p}.
\]
On the support of each term we have
\[
 \begin{gathered}
 j(p)+6\delta_p\ge2,\qquad
 1\le q_m\asymp XY/D_0,\qquad q_{b_{\rm tot}}\asymp Y,\\
 |\mathcal P(b_{\rm tot})|\ll(1+\log Z)^J .
 \end{gathered}
\]
For fixed $Z$ only finitely many choices of primes, local
terms and dilations contribute. Both $I^\dagger$ and
$I^\dagger_{\mathcal P}$ converge absolutely.
\end{auxlemma}

\begin{proof}
The first seven terms of \eqref{v4ref:old} have
$j(p)\ge0$ and $\delta_p\ge1$. The last five have
$j(p)=2,4,2,5,5$, respectively. In the additional terms
$j(p)$ is the value of $j$ in \eqref{v4ref:physical} after
the changes in \eqref{v4ref:choices}. For $N_0=0$ its
minimum in $\mathcal C$ with $n\ge1$ and in
$\mathcal D_3,\mathcal D_4,\mathcal D_5$ is respectively
$6,9,10,17$.

If $N_0>0$, the largest decrease of $j$ from its value in
\eqref{v4ref:C} or \eqref{v4ref:D} is
$6(N_0-1)+6-a\le6N_0-1\le L_1+1$. Hence
\[
 j(p)\ge
 \begin{cases}
  2L_1-5&\text{in }\mathcal C,\\
  2L_1+9&\text{in }\mathcal D_4 ,
 \end{cases}
 \qquad L_1\ge4 .
\]
In particular every chosen prime contributes at least $q_p^2$
to $D_0$.

Let $X_1,Y_1$ be the first two arguments after modification.
By \eqref{v4ref:dilation} and the supports of $W_0,W_1$,
\[
 X_1Y_1=XY/D_0,\qquad
 q_m\asymp q_b X_1,\qquad q_b\asymp Y_1
        =Y\prod_{p\ {\rm chosen}}q_p^{\beta_p}.
\]
This proves the two norm estimates. Since $m\ne0$ is integral
outside $S$, $q_m\ge1$, so $D_0\ll XY$. This bounds the
primes and their exponents. The estimates for $j(p)$ bound
$L_1$ and the preceding changes as well. Thus at fixed $Z$
the sum over modifications is finite.

Finally $\sum_{p\mid b_{\rm tot}}\log q_p\le\log q_{b_{\rm tot}}$.
Each $W_i^{\rm pr}$ is bounded, so \eqref{v4ref:marks} gives
the stated estimate. Absolute convergence now follows from
the estimate after \eqref{v4ref:raw} for each modification.
\end{proof}


\subsection{The cubic transformation with prescribed local conditions}
\label{v4ref:hu}

The two applications of the cubic transformation concern
different divisibility conditions on $cn^3$. The first comes
from the local terms of Section~\ref{v4ref:initial}, the second
from the multiplicities of $d_*$ in \eqref{v4ref:fold}.
We give a single formula in which the local factors and the
dependence on the frequency class are explicit.

Patterson's cubic theta series \cite{Patterson} is the
classical example over $\Q(\mu_3)$. Over $K$ we use the
Kazhdan--Patterson construction with rank $2$, covering
degree $3$ and parameter $c=2$. The residual representation
and its Whittaker expansion are given in
\cite[Theorems~II.2.1, II.2.2]{KP}, with the correction
\cite[p.~203]{KPcorr} to the latter. Here the rank is one
less than the covering degree and $2(c+1)\equiv0\bmod3$.
Thus \cite[Corollary~I.3.6 and Theorem~II.2.5(a),(b)]{KP}
gives nonvanishing of the global functional and uniqueness
of the local models. For the normalization at the spherical
vectors, including the correction at $S$, see
\cite[Proposition~5.1 and Appendix~A.1--A.2]{PRtheta}
and \cite[\S3.2]{HuQRH}.

We use Hu's local calculation and marked transformation
\cite[Lemma~3.4, Theorem~3.5 and (3.27)--(3.29)]{HuQRH}.
Let $\vartheta$ be a unitary Hecke character unramified
outside $S$ with a nonzero angular weight at some complex
place. Write $m=\upsilon m_0$ with $m_0$ an allowed generator
and $\upsilon\in\mathcal U$. Let $r_0$ be squarefree, and
let $\mathcal Q$ be a finite set of primes not dividing
$m_0r_0$. For a smooth annular test $W$ or $W=P_G$ and
$T>0$, consider the sum
\begin{equation}\label{v4ref:primal}
 \sum_{\substack{c\ {\rm squarefree},\,n\\ \mathfrak a=cn^3}}
 \frac{\gamma_2(c)\vartheta(\mathfrak a)}{\sqrt{q_c}\,q_n}
 \chi_{\mathfrak a}(m)\one_{(\mathfrak a,r_0)=1}
 \prod_{p\in\mathcal Q}\one_{p\mid\mathfrak a}\,
 W(q_{\mathfrak a}/T).
\end{equation}

In Hu's notation the varying squarefree factor is $1$ and the
fixed ideal is $(m_0)$. The latter may have primes of valuation
one and may have common prime divisors with $r_0$. At
$p\mid m_0r_0$ put $J_p=v_p(m_0)\bmod6$. We require
$p\nmid\mathfrak a$ there even when $J_p=0$.
For $a\in\Z$ put
\[
 V_a=\begin{cases}
 q^{-n-i/2}g_2^i&a=3n+i,\quad n\ge0,\quad i=0,1,\\
 0&\text{otherwise}.
 \end{cases}
\]

Let $K$ denote the valuation of the frequency at $p$, $u_0$
the exponent of $\chi_p$ on its unit part, and $D_p$ the local
scalar. In the table a free prime lies outside $m_0r_0$ and
$\mathcal Q$. The cases indexed by $J_p$ refer to
$p\mid m_0r_0$. We take $a\ge0$ and omit terms with zero
coefficient.
\begin{equation}\label{v4ref:digits}
\begin{array}{l|rcl}
 \text{case}&K&u_0\bmod6&D_p\\ \hline
 \text{free}&a&2a&V_a\\
 J_p=0,\ v=0&a&2a&(1-q^{-1})V_a\\
 J_p=0,\ v\ne0&-2&2&-q^{-1/2}g_2\\
 J_p\in\{1,2,3,5\}&-2&2-J_p&g_{J_p-4}g_{J_p}\\
 J_p=4,\ a=0&-2&4&-q^{-1/2}g_4\\
 J_p=4,\ a>0&a-2&4+2a&(q-1)V_a/(\sqrt q\,g_2)\\
 p\in\mathcal Q,\ v=0&a&2a&q^{-1}V_a\\
 p\in\mathcal Q,\ v\ne0&-2&2&q^{-1/2}g_2
\end{array}
\end{equation}
Here $v$ is the residue class in the finite Fourier expansion
at $p$.

We call a prime active when we take the sum over
$v\ne0$. This includes every $p\mid m_0r_0$ with $J_p\ne0$.
Only a free prime or a prime with $v=0$ carries an ordinary
spherical index of valuation $a$. At an active prime there
is no additional spherical index, even when $u_0=0$.

\begin{lemma}[Marked cubic transformation]\leavevmode\label{ex:05:cubic}
\resultmark{Lemma}{Marked cubic transformation}
Under the hypotheses of \eqref{v4ref:primal}, write $K_p,u_p$ for
$K,u_0$ in \eqref{v4ref:digits}. The sum \eqref{v4ref:primal}
equals the absolutely convergent sum
\begin{equation}\label{v4ref:theta}
\begin{aligned}
 \sum_{\epsilon,\,{\rm choices}}
 &\Phi_{\upsilon,\epsilon,\vartheta,W}
       \left(T\prod_p q_p^{K_p}\right)
 \prod_p D_p
 \big(\vartheta(p)\chi_p(\upsilon)\big)^{-K_p}
 \chi_p(\epsilon)^{u_p+2K_p}\\
 &\hspace{14mm}\cdot
 \prod_{p<p'}\chi_p(p')^{u_pK_{p'}+u_{p'}K_p}.
\end{aligned}
\end{equation}
For each $\epsilon\in\mathcal U$ the sum runs over the local
choices in \eqref{v4ref:digits} that are trivial at almost all
primes. Any ordering of the primes gives the same expression.
For $A_0\ge1$ and integers $h\ge0$, $J_0>4r A_0+h+1$, we have
\begin{equation}\label{v4ref:profile}
 |(t\partial_t)^h\Phi_{\upsilon,\epsilon,\vartheta,W}(t)|
 \ll_{A_0,h,J_0} p_{J_0}(W)\min(t^{1/4},t^{-A_0}).
\end{equation}
Here $p_j(W)=\max_{i\le j}\|(t\partial_t)^iW\|_\infty$ on
a fixed annulus. For $P_G$ replace $p_j(W)$ by a constant
depending on the orders. The implied constants may also depend
on the field, $S$ and the fixed character $\vartheta$, uniformly in
$m_0,r_0,\mathcal Q$.
\end{lemma}

\begin{proof}
We first check convergence of the transformed sum assuming
\eqref{v4ref:profile}. Fix $m_0,r_0,\mathcal Q$ and a unit
$\epsilon$. Let $F$ be the product of the active primes,
including the active marked primes. The dual
frequency has absolute norm
$q_{a_F}q_{c'}q_{n'}^3/q_F^2$ with $a_F$ supported on $F$.
In this description $v_p(a_F)=K_p+2$ there, and the remaining
spherical index $c'n'^3$ avoids $F$.

For $\sigma>1/2$ the
absolute Dirichlet majorant with the frequency norm raised
to $-\sigma$ for this choice of $F$ is at most
\[
 q_F^{2\sigma}\zeta_K^S(\sigma+1/2)\zeta_K^S(3\sigma+1)
 \prod_{p\mid F}\sum_{a\ge0}|D_p(a-2)|q_p^{-\sigma a},
\]
where $D_p(a-2)$ denotes the active term at $K=a-2$.
By \eqref{v4ref:digits} each local sum is $O_\sigma(1)$.
After summing over $F$ we obtain a bound polynomial in the
norm of $\operatorname{rad}(m_0r_0)\prod_{p\in\mathcal Q}p$.
Taking $A_0=2$ in \eqref{v4ref:profile} now gives absolute
convergence for each $T>0$.

By \cite[Proposition~3.2, Lemma~3.3 and Theorem~3.5]{HuQRH},
$\Phi_{\upsilon,\epsilon,\vartheta,W}$ is a finite sum of
Mellin integrals of the form
\[
 \frac{1}{2\pi i}\int_{(0)}
 \widehat W(-s)\,C_* A_*^s B_*(s)
 \prod_{\nu=1}^{2r}
 \frac{\Gamma(a_\nu+s+i t_\nu)}
      {\Gamma(a_\nu-s-i t_\nu)}\,t^{-s}\,ds .
\]
Here $A_*>0$, $a_\nu=(|m_v|+1)/2\pm1/6\ge1/3$ at a complex
place of angular weight $m_v$, and the $t_\nu$ retain its
fixed radial parameter. The factors $B_*$ from the finite places
in $S$ are holomorphic on $\Real s>-1/3$ and bounded on closed
vertical substrips there.
Hu obtains the two shifted gamma factors at each complex
place from the angular Whittaker vector
\cite[proof of Proposition~3.2]{HuQRH}. For the finite
cutoff and the estimates on the sets of fixed norm see also
\cite[Lemmas~5.3--5.4]{PRtheta}. Integration over rotations at
a place of nonzero angular weight annihilates both constant terms.

For $-1/4\le\sigma=\Real s\le A_0$ the numerator has no pole.
Stirling's formula bounds the gamma product by
$O_{A_0}((1+|\im s|)^{4r\sigma})$. After $h$ logarithmic
derivatives and $J_0$ integrations by parts the integrand is
\[
 \ll p_{J_0}(W)t^{-\sigma}(1+|\im s|)^{4rA_0+h-J_0}.
\]
The exponent of $1+|\im s|$ is less than $-1$. The horizontal
integrals therefore tend to zero. Moving to $\Real s=-1/4$
for $t\le1$ and to $\Real s=A_0$ for $t\ge1$ proves
\eqref{v4ref:profile}. For the Gaussian the factor $e^{s^2}$
gives the same conclusion directly. The case $0<A_0<1$ follows
from the estimate with $A_0=1$.

It remains to identify the local scalars and phases in Hu's
formula. At a prime $p$ let $\psi_p$ denote the local additive character,
$W_p$ the normalized spherical Whittaker function and
$\chi=\chi_p$. For units $t,v$ we use the lifts and spherical values
of \cite[(5.4)--(5.6)]{PRtheta}. Before summing over $v$ in
\cite[Lemma~6.2, (6.14)]{PRtheta}, the exterior Weyl
formula of \cite[proof of Lemma~3.4]{HuQRH} gives
\[
 W_p(a(p^{a-2}t)wn(v/p))
  =V_a\,\chi(t)^{4+2a}\chi(v)^4\psi_p(p^{a-1}t/v).
\]
Indeed $wn(v/p)=n(p/v)a(-p^2/v^2)\bar n(p/v)$ in the chosen
lifts, with $a(y)$ the diagonal of ratio $y$, $n,\bar n$ the
two unipotents and $w$ the Weyl element. The torus multiplier on
$p^k t,p^h u$ is $\chi(u)^{-2k}\chi(t)^{2h}$ for units $t,u$.
It gives $\chi(v)^{4(a-2)}\chi(t)^4$, while the resulting diagonal
gives $V_a\chi(t)^{2a}\chi(v)^{-4a}$.

For $J_p\ne0$ the finite Fourier weight is zero at $v=0$
and $\chi(v)^{-J_p}/(\sqrt q\,g_{-J_p})$ at $v\ne0$.
For the conditions $p\nmid\mathfrak a$ and $p\mid\mathfrak a$
the respective weights on the residue field are
\[
 \one_{v=0}-q^{-1},\qquad q^{-1}.
\]
Their Fourier transforms give the indicated character power
extended by zero, the indicator of the units and the indicator
of divisibility, respectively.

At $a=0$ substitute $x=t/v$. The unit power is $8-J_p$, and
the remaining sum is $\sqrt q\,g_{J_p-4}$ unless $J_p=4$,
when it is $-1$. At $a>0$ the additive character is trivial, so
only $J_p=4$ contributes to the sum over $v\ne0$. At $v=0$
the weight multiplies the spherical value. This gives
\eqref{v4ref:digits}.

The frequency is $\epsilon\prod_p p^{K_p}$ modulo $\Gamma$.
Its unit part at $p$ gives the pairwise factor in
\eqref{v4ref:theta} and the power $u_p$ on $\chi_p(\epsilon)$.
In the integral of \cite[(3.29)]{HuQRH} the class
$\kappa_0=[\epsilon]\prod_p[p]^{K_p}$ enters through
$\one_{\mathcal B}(\kappa_0[v]^{-1})H_S(\kappa_0,[v])^2$.
The indicator restricts $[v]$ to $[\epsilon]\mathcal B$.
For $[v]=[\epsilon]b_v$, isotropy gives
\[
 H_S(\kappa_0,[v])^2=H_S(\epsilon,b_v)^2
                     \prod_p\chi_p(\epsilon)^{2K_p}.
\]
The remaining integral thus depends on the two unit classes
and the fixed period. The frequency occurs with the inverse
of the period on allowed generators. Unit reciprocity gives
the additional factor $\chi_p(\upsilon)^{-K_p}$, proving
\eqref{v4ref:theta}.
\end{proof}

\subsection{The first transformation and its multiplication law}
\label{v4ref:first}

We apply Lemma~\ref{ex:05:cubic} with $\vartheta=L$ to
\eqref{v4ref:raw} and its local modifications. The point
of the pairwise factors in \eqref{v4ref:physicalpair} is that
the same multiplication law will hold at every prime. This
will allow us to complete the Dirichlet series
\eqref{v4ref:kub}.

In each term a prime with $J_p>0$ multiplies the argument $m$
of the sextic twist by $p^{J_p}$. The divisibility conditions
in the rules $U,C$ occur only at chosen primes with $J_p=0$
and $p\nmid m$. These primes are therefore disjoint from the
modified argument, as required in \eqref{v4ref:primal}.

By Lemmas~\ref{ex:05:support} and~\ref{ex:05:cubic} only
finitely many local modifications occur and each transformed
sum converges absolutely. We may therefore unfold the sum
over unit orbits. Write $m=\upsilon m_0\bmod\Gamma$ and fix
$\upsilon,\epsilon$ in \eqref{v4ref:theta}. Abbreviate
$U_p=\chi_p(\upsilon)$ and $V_p^{\rm u}=\chi_p(\epsilon)$ by
$U,V$ in local calculations. Put
\[
 \begin{aligned}
 W_\infty(t)&=\int_{T_0}W_0(a\ell_t)\,da,\\
 \mathcal V(M_1,B_1,C_1)
 &=\sqrt{\frac{M_1}{XY}}\,
 W_\infty\left(\frac{M_1}{B_1X}\right)
 W_1\left(\frac{B_1}{Y}\right)
 \Phi_{\upsilon,\epsilon,L,P_G}\left(\frac{ZC_1}{M_1^2}\right).
 \end{aligned}
\]
Indeed, for a nonzero orbit, summing the integrals of
$W_0(\gamma m/(t\ell_{q_b X}))$ over $\gamma\in\Gamma$ unfolds
integration on a fundamental domain to integration on $T_0$.
Invariance under translation and inversion gives
$W_\infty(q_m/(q_b X))$. The same calculation applies with
the modified $X$ at a chosen prime.
The first two scales satisfy $M_1\asymp Z^M$, $B_1\asymp Y$ on
support. By \eqref{v4ref:profile}, all fixed logarithmic derivatives
are $O_{A_0}(\min(1,(Z^{v'}/C_1)^{A_0}))$ for $A_0>0$.

\begin{lemma}[Multiplication of the local factors]\leavevmode\label{ex:05:pair}
\resultmark{Lemma}{Multiplication of the local factors}
For fixed $\upsilon,\epsilon$ the contribution to
$Y^{1/2}I^\dagger_{\mathcal P}$ is a sum over local tuples
$(j,k,\ell;P,S;A)$. The tuple at $p$ contributes $q^j,q^k,q^\ell$
to $M_1,B_1,C_1$ and $A U^PV^t$ to the coefficient, with
$t=2P+S$. The summand is the product of these coefficients,
$\mathcal V(M_1,B_1,C_1)$, $\mathcal P(\prod_p p^{k_p})$ and
the factors $\chi_p(p')^{\mathfrak B}$ for $p<p'$, where
\begin{equation}\label{v4ref:pair}
 \mathfrak B((P,S),(P',S'))=-2PP'-PS'-P'S\bmod6 .
\end{equation}
At an unmodified prime use \eqref{v4ref:ordinary} and
\eqref{v4ref:bare}. At a chosen prime use the prescribed
tuple of \eqref{v4ref:physical}, or the corresponding
term of \eqref{v4ref:old} as computed below. A dilation
adds $6\delta_0$ to $j$ and multiplies the coefficient by
$q^{-\delta_0}l^{12\delta_0}$.
\end{lemma}

\begin{proof}
First suppose the prime is unmodified.
Write $j=v_p(m_0)$, $k=v_p(b)$. After including the square root in
$\mathcal V$, the additive weight is $q_m^{-1/2}g_b(-m)/q_b$.
Apart from the unit factors, the local part is $q^{-j/2}A_{j,k}$,
where
\begin{equation}\label{v4ref:ordinary}
 A_{j,k}=
 \begin{cases}
 1& k=0,\\
 1-q^{-1}&0<k\le j,\ 6\mid k,\\
 q^{-1/2}g_k& k=j+1,\ 6\nmid k,\\
 -q^{-1}&k=j+1,\ 6\mid k,\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
For the prime-power Gauss sum evaluation see
\cite[Proposition~3(ii)--(iv)]{BB}.
For $k>j+1$ the sum over lifts of a unit one step below the
additive conductor vanishes.

For $0<k\le j$ the additive
character is trivial, and for $k=j+1$ we obtain the Gauss
sum modulo $p$.
The complementary modulus contributes
$U^{-k}\chi_p((b/p^k)/(m_0/p^j))^k$.
Take $K,u_0,D_p$ from \eqref{v4ref:digits} for this first transform,
using the free rule if $j=0$ and $J_p=j\bmod6$ otherwise.
The tuple is
\begin{equation}\label{v4ref:bare}
 \ell=2j+K,\qquad P=-k-K,\qquad S=2k-j,\qquad
 A=q^{-j/2}A_{j,k}D_p l^{-K}.
\end{equation}
In fact $u_0=2K-j\bmod6$ on the nonzero support. Hence
$u_0+2K=2P+S\bmod6$. The resulting exponent for two primes is
\[
 2kk'-kj'-k'j+u_0K'+u'_0K\equiv\mathfrak B((P,S),(P',S')) .
\]

Now let $p$ be a chosen prime. Since $p\nmid mb$, we account
for a positive $J_p$ by replacing $m$ by $mp^{J_p}$ in the
theta sum alone. The unit $\upsilon$ is unchanged. For the
modified arguments $X_1,Y_1,Z_1$ the exterior factor becomes
$(Y/Y_1)^{1/2}$ after the same normalization.
The local exponents and coefficient before pairing
are
\[
 \begin{gathered}
 j=-\alpha-\beta,\qquad k=-\beta,\qquad \ell=2j+\gamma+K,\\
 C_p q^{-\beta/2}D_p l^{-K}U^{R_p-K}V^{u_0+2K}.
 \end{gathered}
\]

The exponents against an unmodified prime and against another
chosen prime are, respectively,
\begin{align*}
 &R_p j'+S_p k'+u_0 K'+u'_0 K,\\
 &u_0K'+u'_0K+2R_pR_{p'}+R_pJ_{p'}+R_{p'}J_p .
\end{align*}
In rule $C$ subtraction of $q^{-1}$ cancels the term from the
zero residue in the divisibility condition.
In rule $U$ the zero residue of the second term cancels the
first term of spherical valuation $a+3$, since $V_{a+3}=q^{-1}V_a$.
The nonzero residues cancel valuation $1$, since $V_1=q^{-1/2}g_2$.
In each comparison $K$ decreases by three, $u_0$ stays unchanged
modulo six, and $\gamma,R_p$ increase by three. The factor $l^{-3}$
compensates the change in $l^{-K}$. The two pair differences are
$3(j'-u'_0)$ and $3(J_{p'}-u'_0)$ modulo six, both zero. Only
$(K,u_0)=(0,0)$ remains in rule $U$.

For the surviving choices $P=R_p-K$, $S=S_p$,
$u_0\equiv2K-J_p$ and $J_p\equiv-2R_p-S_p\bmod6$.
The two exponents above therefore both give \eqref{v4ref:pair}.
For instance the mixed exponent is $Pj'+Sk'+tK'$. The coefficient
is $A U^PV^t$ by \eqref{v4ref:physical}. The dilation adds
$6\delta_0$ to $j$, leaves $k,\ell$ unchanged and multiplies
the coefficient by $q^{-\delta_0}l^{12\delta_0}$.
\end{proof}

\paragraph{Changes of size and the initial local terms.}
Put
\begin{equation}\label{v4ref:rho}
 \rho(p)=g_3l^2U^2V^3,\qquad \rho^6=L^{12}.
\end{equation}
This is a unitary Hecke character unramified outside $S$.
The factor $g_3$ is the fixed quadratic or trivial character
above, and $U,V$ are Kummer characters of the fixed units.

In particular $\mathbf m(\rho)=2\mathbf m(L)\ne0$ and
$\rho$ varies in a fixed finite family. Its finite conductor
is bounded and its analytic conductor at height $\tau$ is
$\ll (3+|\tau|)^{[K:\Q]}$ by its fixed infinity type.
Under the change of size $h$, the exponents $t,r$ increase by
$3h,2h$ modulo six. Including the units thus changes the factor
$\rho_0^h$ in $A$ to $\rho(p)^h$. By Lemma~\ref{ex:05:pair}
two such changes increase the exponent in \eqref{v4ref:pair} by
\begin{equation}\label{v4ref:increment}
 h r'+h'r+2hh'\pmod6.
\end{equation}

Before dilation the upper part of \eqref{v4ref:old} gives
precisely the following terms at unmodified primes.
\begin{equation}\label{v4ref:olddata}
 \begin{array}{c|rrr|rr|r|l}
 &j&k&\ell&P&S&e&A\\ \hline
 0&0&0&0&0&0&0&1\\
 D&1&0&0&2&-1&4&q^{-1/2}g_1g_3l^2\\
 B&0&1&0&-1&2&1&q^{-1/2}g_1\\
 C&0&0&1&-1&0&3&q^{-1/2}g_2l^{-1}\\
 T&1&2&0&0&3&0&q^{-1}g_1g_2g_3l^2\\
 E&2&0&2&2&-2&2&q^{-1}l^2\\
 BC&0&1&1&-2&2&4&q^{-1}g_1g_2l^{-1}
 \end{array}
\end{equation}
Indeed, for $j=1,2$ the local terms in \eqref{v4ref:bare} have
$K=-2$ and respective scalars $g_1g_3,1$. For $j=0$ use $K=0,1$.
In case $BC$ we add the exponents of $B,C$ and multiply their
scalars. There is no symbol between two factors at the same prime.

On $0,B,C,T,E,BC$ the change of size $a=e+1$ with full multiplier
$q^{-1/2}g_a\rho(p)^a$ gives respectively
$D,B^+,C^+,T^+,E^+,(BC)^+$. For example at $BC$ the new scalar
before the units is $q^{-3/2}g_2g_3l^9$, using $g_1g_5=1$.
These substitutions explain exactly the two initial dilation
ranges. In particular the family $\mathcal C$ with $n=0$ starts
at $0,B,C,BC$ and $\mathcal D_2$ starts at $E$.

\subsection{Completion and the angular Kubota equation}
\label{v4ref:completion}

The change in the exponent in \eqref{v4ref:increment} is
precisely the one required to complete the sum over moduli
in \eqref{v4ref:kub}. After applying the functional equation of
Proposition~\ref{v4norm:kubota}, we shall use the dependence of
the transformed sum on $[N/d^2]$ to cancel terms with the same
class and the same norm.

Kubota \cite{Kubota} obtains Dirichlet series of power
residue Gauss sums from Fourier coefficients of metaplectic
Eisenstein series. For the cover, the splitting and the
nonzero Fourier coefficient see Brubaker and Bump
\cite[Theorems~4, 5 and 7]{BB}. In the spherical equation
\cite[(2)--(4) and Theorem~1]{BB} take $n=6$ and
$2s_{\rm BB}=1+z$. With $\Psi=P^\sharp$, their (4)
gives the class operation $P_\eta$ of
Section~\ref{sec:notation}. Their (3) uses $\zeta_K(1+6z)$.
The completion here uses $L^S(1+6z,\rho^6)$ and the
nonzero angular weight of $\rho$, as in the extension
proved in \cite[Theorem~9.1]{ERH1922}.

For an allowed integral numerator $N\ne0$ and a function $P_0$
on $\mathcal B$, put
\begin{equation}\label{v4ref:kub}
 \mathcal D_\rho(z,N;P_0)
  =L^S(1+6z,\rho^6)\sum_d
       P_0([d])\frac{\rho(d)g_d(N)}{q_d^{1+z}}.
\end{equation}
We use $P_0=1$ unless indicated. For bounded $P_0$ the sum
converges absolutely for $\Real z>1/2$ at fixed $N$. Outside
the primes of $N$ the modulus is squarefree on the Gauss
support, with square-root cancellation by \eqref{v4ref:crt}.
At a prime dividing $N$, \eqref{v4ref:ordinary} restricts the
modulus exponent to at most $v_p(N)+1$.

\paragraph{Gauss sums at arbitrary moduli.}
Write $N=\prod p^{e_p}$, $0\le e_p\le5$, and $d=\prod p^{i_p}$.
For $0\le e\le5$ put
\[
 \mathcal G_i(e)=
 \begin{cases}
 1&i=0,\\
 q^{-1/2}g_{e+1}&i=e+1,\ e<5,\\
 -q^{-1}&i=6,\ e=5,\\
 0&\text{otherwise}.
 \end{cases}
\]
By \eqref{v4ref:ordinary}, $\mathcal G_i(e)=A_{e,i}$. The case
$0<i\le e$, $6\mid i$ cannot occur. The local additive
unit is $(N/p^{e_p})(d/p^{i_p})^{-1}$ modulo $p$ and
its character occurs with power $-i_p$. Consequently
\begin{equation}\label{v4ref:fullcrt}
 \frac{g_d(N)}{q_d}=\prod_p\mathcal G_{i_p}(e_p)
 \prod_{p<p'}\chi_p(p')^{2i_pi_{p'}-i_pe_{p'}-i_{p'}e_p}.
\end{equation}
This formula includes the primes common to $N$ and $d$.

Fix a prime $p$ and write $N=p^eN^{(p)}$ with $p\nmid N^{(p)}$.
For $\Real z>1/2$ let $G_e$ be the sum over $d$ in
\eqref{v4ref:kub} with $P_0=1$, without the $L$-factor. Let
$F_e$ be the same sum restricted to $p\nmid d$. We may impose
the same conditions on the valuations of $d$ at other primes
in both sums. Put
\[
 Z_p=q^{-1-6z}\rho(p)^6,\qquad
 A_e(N^{(p)},z)=q^{-1/2-(e+1)z}g_{e+1}
      \rho(p)^{e+1}\chi_p(N^{(p)})^{-e-1}\quad(e<5).
\]

\begin{lemma}[Local inversion]\leavevmode\label{ex:05:inverse}
\resultmark{Lemma}{Local inversion}
With this notation, for $\Real z>1/2$ we have
\begin{equation}\label{v4ref:inverse}
 \begin{aligned}
 G_e&=F_e+A_e F_{4-e},&
 (1-Z_p)F_e&=G_e-A_e G_{4-e}\qquad(e<5),\\
 G_5&=(1-Z_p)F_5 .
 \end{aligned}
\end{equation}
For several primes one uses the current $N^{(p)}$ in each
factor $A_e$. The result is independent of the order.
\end{lemma}

\begin{proof}
For $e<5$ the two possibilities in \eqref{v4ref:fullcrt}
are $i_p=0$ and $i_p=a=e+1$. The former gives $F_e$.
In the latter, for each $p'\ne p$ the exponent on
$\chi_p(p')$ is
\[
  2a i_{p'}-ae_{p'}-i_{p'}e=-ae_{p'}-i_{p'}(e-2a).
\]
The first summands give $\chi_p(N^{(p)})^{-a}$ on
multiplication. The others are precisely those for $i_p=0$
with numerator exponent $e-2a\equiv4-e\bmod6$.
Together with $\mathcal G_a(e)\rho(p)^a q^{-az}$ this
gives $A_e F_{4-e}$. Since $g_a g_{6-a}=1$ and
$\chi_p(N^{(p)})^6=1$, we have $A_e A_{4-e}=Z_p$.
Substituting the first identity with $e$ replaced by $4-e$
gives the inverse. At $e=5$ the term
$i_p=6$ leaves the exponent unchanged modulo six and contributes
$-Z_p F_5$. Finally an earlier change of size $a'$ at $p'$
adds $2aa'$ to the exponent on $\chi_p(p')$, which is
symmetric in the two primes by \eqref{v4ref:increment}.
\end{proof}

\paragraph{Rearrangement into pairs.}
Group a tuple with $e<5$ and its change of size $a=e+1$ into
a pair. Include all dilations of both terms. Before pairing
with other primes the second term has the additional factor
$q^{-1/2}g_a\rho(p)^a$. For $\mathcal C,\mathcal D_m$ with
$N_0>0$ fix $h_1$ in \eqref{v4ref:choices} and temporarily
include $-6h_1$ in $j$. The three terms are the sum of two
pairs.

For the initial term of each pair the first scale
exponent, numerator exponent and relative coefficient are
\begin{equation}\label{v4ref:pairbases}
 (j,e,1),\qquad
 (j+a-6,4-e,-q^{-1/2}g_a\rho(p)^{a-6}).
\end{equation}
The second pair starts with the change of size $a-6$ in
$(P,S)$. A further change of size $6-a$ returns to the
initial tuple of the first pair, with relative coefficient
$-q^{-1}g_ag_{6-a}=-q^{-1}$. Adding the two contributions
gives $1-q^{-1}$ in \eqref{v4ref:choices}. Both pairs have
the common factor $q^{-h_1}\rho(p)^{-6h_1}$.

Among the terms \eqref{v4ref:bare} at unmodified primes, set
aside the seven cases in \eqref{v4ref:olddata}. Let
$\mathfrak f$ be the squarefree product of the primes where
one of the remaining terms of \eqref{v4ref:bare} occurs, and
fix these terms. In particular the cases with $j=0$ and
$\ell\ge3$ at such primes are distinct from the additional
terms with $j>0$. All primes outside $\mathfrak f$ now occur
in pairs starting in $\mathcal C,\mathcal D_m$ or $T$. The
pair $0,D$ is allowed at every otherwise unused prime.

\paragraph{Initial truncation and absolute convergence.}
Fix $0<\eta<.01$ and $A>0$. On the support $B_1\asymp Y$
multiply $\mathcal V$ by $\omega(C_1/Z^{v'+\eta})$, where
$\omega$ is smooth, equal to one up to $1$ and zero from $2$
onwards. This factor is common to both members of a pair
and to the two pairs in \eqref{v4ref:pairbases}.

We show that this changes the sum by $O(Z^{-A})$. In the
initial expansion
$j,k,\ell\ge0$. For \eqref{v4ref:bare} this uses $K\ge-2$ when
$j>0$ and $K\ge0$ otherwise. All local absolute coefficients
are at most one. In \eqref{v4ref:D} the possible $q^{1/2}$ in
$1/s_4$ is absorbed by $q^{-m/2}$. In the case $J_p=4$
with $a>0$ use $|V_a|\le q^{-1/2}$. The undilated term $0$
is the unique term of degree $j+k+\ell=0$. At degree $u\ge1$
the number of possibilities is $O((1+u)^c)$ with an absolute
$c$. Indeed $L_1\le\ell$, $h_1\le L_1+1$, and the dilation
index is at most $j/6$.

At an unmodified prime $K=\ell-2j$
determines $a$ once the case of \eqref{v4ref:digits} has
been specified. Weighting each local term by $q^{-3u}$ gives
a convergent Euler majorant. Hence on $C_1\asymp C'$ we have
by \eqref{v4ref:marks} and \eqref{v4ref:profile}
\[
 \sum_{C_1\asymp C'}|\text{terms}|\ll_{A_0}(1+\log Z)^J (Z^{M+y'}C')^3
                    \min(1,(Z^{v'}/C')^{A_0}).
\]
Taking $A_0>3+(A+6)/\eta$ and summing dyadically over
$C'\gg Z^{v'+\eta}$ gives the stated error. Henceforth
$\mathcal V$ includes this cutoff.

We shall sum the terms $D$ at the otherwise unused primes
and all dilations in the complete series. Every prime of
$\mathfrak f$ and every prime at which a pair starts with a
nontrivial term has $k+\ell>0$. At either starting point of
\eqref{v4ref:pairbases}, including the smaller one with
exponent $j+a-6$, the first exponent lies in $[0,3\ell+k]$.
The remaining unmodified terms with $j>0$ satisfy
$j\le(\ell+2)/2$, and $j=1$ has already been removed. For
$T$ we have $j=1,k=2$. Thus $j\le3(k+\ell)$ at all these
primes before the positive changes or the local inversions.

Put $P_*=B_1C_1\ll Z^{y'+v'+\eta}\le Z$ for large $Z$.
For fixed $k+\ell>0$ the same count gives a polynomial in
$1+k+\ell$ as an upper bound on the number of starting
terms and choices in \eqref{v4ref:inverse} at that prime.
Weighting by $P_*^{-3}$ gives a convergent Euler product.
There are therefore $O(Z^3)$ possible collections of such
terms. We retain even those whose first scale exceeds the
support of $\mathcal V$. Their integrals vanish before the
functional equation is applied, but removing them at this
point could prevent the subsequent cancellations.

\paragraph{Mellin inversion and the complete series.}
Fix the units, the initial terms of the pairs and the terms
at $\mathfrak f$. Let $M_\circ,B_1,C_1$ be the products of
$q^j,q^k,q^\ell$ for these terms and put $N=\prod p^{e_p}$
with $e_p=-r_p\bmod6$. Denote the product of their coefficients,
including the unit factors and the pairings in
Lemma~\ref{ex:05:pair}, by $c_\circ$. Write
\[
 \widehat{\mathcal V}(z;B_1,C_1)
   =\int_0^\infty\mathcal V(t,B_1,C_1)t^z\,\frac{dt}{t}.
\]

With $V_z=Z^{-Mz}\widehat{\mathcal V}(z;B_1,C_1)$ we have
on every fixed strip $|\Real z|\le A_1$ and for all fixed
$i,h,J_1\ge0$,
\begin{equation}\label{v4ref:mellinbound}
 \big|(B_1\partial_{B_1})^i(C_1\partial_{C_1})^h V_z\big|
 \ll_{A_1,i,h,J_1}(1+|\im z|)^{-J_1}.
\end{equation}
Indeed put $t=Z^M u$. Then $u$ lies in a fixed compact annulus,
all required logarithmic derivatives are bounded by
\eqref{v4ref:profile}, and we may integrate by parts $J_1$ times
in $\log u$. The cutoff also has uniform logarithmic derivatives.

For each subset $\mathcal J$ of the primes $p\mid\mathfrak f$
with $e_p<5$, make the simultaneous replacements
\[
 (e_p,j_p)\longmapsto(4-e_p,j_p+e_p+1)\qquad(p\in\mathcal J).
\]
Write $N_{\mathcal J},M_{\mathcal J}$ for the resulting
numerator and first scale. Let $a_{\mathcal J}$ be the
product of $-A_{e_p}(N^{(p)},0)$ for $p\in\mathcal J$,
updating the other exponents as in Lemma~\ref{ex:05:inverse}.

\begin{lemma}[Completion of the sum over moduli]\leavevmode\label{ex:05:completion}
\resultmark{Lemma}{Completion of the sum over moduli}
For the terms just fixed, the contribution to the truncated
$Y^{1/2}I^\dagger_{\mathcal P}$ is
\begin{equation}\label{v4ref:completed}
 \mathcal P(b_{\rm tot}) c_\circ\sum_{\mathcal J}a_{\mathcal J}
 \frac1{2\pi i}\int_{(2)}
 \widehat{\mathcal V}(z;B_1,C_1) M_{\mathcal J}^{-z}
             \mathcal D_\rho(z,N_{\mathcal J};1)\,dz .
\end{equation}
The scales and numerators satisfy
\begin{equation}\label{v4ref:polynomial}
 M_\circ\le P_*^3,\qquad
 M_{\mathcal J}\le P_*^8,\qquad q_{N_{\mathcal J}}\le P_*^5 .
\end{equation}
\end{lemma}

\begin{proof}
Apply Mellin inversion in the first argument of $\mathcal V$
on $\Real z=2$. The dilations give geometric series with
absolute ratios $q^{-13}$. At each otherwise unused prime the
term $D$ has absolute weight $q^{-5/2}$ including its Mellin
power. Both Euler majorants converge, and the other choices
are finite by the preceding count. Thus
\eqref{v4ref:mellinbound} with $J_1=2$ permits summation
under the integral.

For a squarefree product $d$ of otherwise unused primes, the
terms $D$ give $\rho(d)\gamma_1(d)/\sqrt{q_d}$ by
\eqref{v4ref:crt}, since $\mathfrak B((2,-1),(2,-1))=2$.
Their pairings with the fixed terms give $\bar\chi_d(N)$,
since $\mathfrak B((2,-1),(P,S))=r$. Including the Mellin
power gives $\rho(d)g_d(N)/q_d^{1+z}$.

At each pair with a nontrivial initial term,
\eqref{v4ref:increment} gives precisely the factor
$\chi_p(N^{(p)})^{-a}$ and the change of numerator required
for $G_e=F_e+A_eF_{4-e}$ in Lemma~\ref{ex:05:inverse}.
Thus the modulus becomes unrestricted outside $\mathfrak f$.
At every prime outside $\mathfrak f$ the dilations have
ratio $Z_p$, so their sum supplies the product
\[
 L^S(1+6z,\rho^6)\prod_{p\mid\mathfrak f}(1-Z_p).
\]

Apply the inverse identities of Lemma~\ref{ex:05:inverse}
at the primes of $\mathfrak f$. Each factor $1-Z_p$ cancels,
including the one at $e_p=5$. The second term in
$G_e-A_eG_{4-e}$ contributes $-A_e(N^{(p)},0)$ and multiplies
the first scale by $q^a$. It changes $(P,S)$ by $(2a,-a)$,
leaves $k,\ell$ unchanged and has relative absolute coefficient
$q^{-1/2}$. This gives \eqref{v4ref:completed} with no
reciprocal local factors. We have worked entirely in the
region of absolute convergence, so no zero-free region for
$L^S(1+6z,\rho^6)$ is needed.

We proved $j\le3(k+\ell)$ for the initial terms. Each
replacement adds at most five to $j$ at a prime with
$k+\ell>0$, and every numerator exponent lies between zero
and five. Multiplication over primes proves
\eqref{v4ref:polynomial}.
\end{proof}

\paragraph{The angular equation and its class factor.}
In \eqref{v4ref:completed} we apply
Proposition~\ref{v4norm:kubota} with \eqref{v4ref:rho} and
the allowed numerator $N=N_{\mathcal J}$. For the completion,
the initial bound and the matrix see
\cite[(9.2), (9.5), (9.13)]{ERH1922}, respectively. Here
$\mathbf m(\rho)=2\mathbf m(L)\ne0$ by \eqref{v4ref:rho}.
Take $P_0=1$ in \eqref{v4norm:fe}. We keep the class
integrals separate until the dependence on $N$ has been
combined with the class of the reflected modulus $d$.

For $\chi=\rho_S$ in the idelic convention, let
\[
 T_\eta(z,\chi)=\int_{[y]=\eta}\chi(y)|y|_S^{z-1}e_S(y)\,dy,\qquad
 T(z,\chi)=\sum_{\eta\in\mathcal V_S}T_\eta(z,\chi),
\]
with the integrals defined by homogeneous Fourier transformation
and continuation. Here $\eta$ in a class subscript is a sixth-power
class, separate from the positive cutoff parameter.
The series \eqref{v4ref:kub} is entire with
polynomial vertical strip growth at fixed $N$, and
\begin{equation}\label{v4ref:fe}
 \mathcal D_\rho(z,N;1)=
 \rho(N) q_N^{-z}\sum_{\eta\in\mathcal V_S}
 \frac{T_{[N]\eta}(z,\chi)}{T(6z,\chi^6)}
                 \mathcal D_{\bar\rho}(-z,N;P_\eta).
\end{equation}

The quotients are holomorphic with polynomial vertical growth
on $-A_1\le\Real z\le0$ for every fixed $A_1>0$ by
Proposition~\ref{v4norm:kubota}. They range over a fixed finite
family indexed by classes and the unit choices in \eqref{v4ref:rho}.
The nonzero angular weight excludes poles of the completed series.

For $\eta=\epsilon_0 b_0\in E\oplus\mathcal B$ and $D_0\in\mathcal B$,
the class operation is
\[
 \begin{aligned}
 P_\eta(D_0)&=H_S(\eta,D_0)
          H_S(D_0^{-1}b_0^{-1},\epsilon_0^{-1})^{-1}\\
             &=H_S(D_0^2b_0,\epsilon_0)^{-1}.
 \end{aligned}
\]
Change variable to $\omega=[N]\eta=\epsilon_0 b_\omega$.
Since $[N]\in\mathcal B$, the unit part stays fixed and, for
$D_0=[d]$, the class factor becomes
\begin{equation}\label{v4ref:class}
 P_\eta([d])=
 H_S(b_\omega,\epsilon_0)^{-1}
 H_S([N][d]^{-2},\epsilon_0).
\end{equation}
By \eqref{v4norm:class} the sum of the Tate quotients with
these factors therefore depends on $N,d$ only through
$[N/d^2]$.

We need an estimate uniform in $N$ when moving the line of
integration. For $A_1\ge2$, $|P_0|\le1$ and $\Real z=A_1$,
\[
 |\mathcal D_\rho(z,N;P_0)|
 \le\zeta_K^S(1+6A_1)\zeta_K^S(A_1)
\]
by $|g_d(N)|\le q_d$. The same holds for $\bar\rho$.
On $\Real z=-A_1$ use \eqref{v4ref:fe} and $|P_\eta|=1$.
For an integer $\mathfrak d(A_1)$ bounding the growth degree of the
quotients this gives
\begin{equation}\label{v4ref:strip}
 |\mathcal D_\rho(z,N;1)|
 \ll_{A_1} q_N^{A_1}(1+|\im z|)^{\mathfrak d(A_1)}
 \qquad (|\Real z|\le A_1).
\end{equation}

Indeed apply the maximum principle on the strip to
\[
 q_N^{-A_1}\mathcal D_\rho(z,N;1)
 (1+A_1+z)^{-\mathfrak d(A_1)}e^{\varepsilon z^2}.
\]
For each fixed $N$ the polynomial growth from
Proposition~\ref{v4norm:kubota} makes the horizontal integrals
and the horizontal boundary suprema tend to zero for
$\varepsilon>0$. The vertical boundary bounds are independent of
$N$ up to the factor $e^{\varepsilon A_1^2}$. First take the
height to infinity, then let $\varepsilon$ tend to zero.

At fixed $N=N_{\mathcal J}$ move the integral in
\eqref{v4ref:completed} to $\Real z=-2$. There are no residues.
The estimate \eqref{v4ref:mellinbound} with
$J_1>\mathfrak d(2)+1$ suffices by \eqref{v4ref:strip}
with $A_1=2$. Apply \eqref{v4ref:fe} and expand the two
absolutely convergent series. Apart from the fixed coefficients
and the class factor just computed, the integrand is the
sum over $\mathfrak l,d$ of
\begin{equation}\label{v4ref:reflected}
 V_z(B_1,C_1)\rho(N)
  \frac{\bar\rho(\mathfrak l)^6}{q_{\mathfrak l}}\,
  \bar\rho(d)\frac{g_d(N)}{q_d}
  \left(\frac{Z^M q_{\mathfrak l}^6 q_d}
              {M_{\mathcal J}q_N}\right)^z,
 \qquad V_z=Z^{-Mz}\widehat{\mathcal V}.
\end{equation}

By \eqref{v4ref:polynomial}, on this line the sum of the
absolute values, apart from the class factor and $V_z$, is
bounded by
\[
 Z^{26}\sum_{\mathfrak l,d}q_{\mathfrak l}^{-13}q_d^{-2}
 \ll Z^{26}.
\]
Hence we may interchange the sums and the integral and combine
the local terms before estimating their absolute values.

\paragraph{Cancellation at each prime.}
Let $i_d=v_p(d)$ and $a=e+1$. For $e<5$ the local factors
in \eqref{v4ref:reflected} are as follows, by
\eqref{v4ref:fullcrt} and \eqref{v4ref:class}. We give the
exponent of $q$ in $M_{\mathcal J}q_N/q_d$, the multiplier
of the initial scalar, the exponent of $[p]$ in $[N/d^2]$
and the change in $(P,S)$ for the pairings. The scalar
already includes the unit factors.
\begin{equation}\label{v4ref:alternatives}
\begin{array}{c|c|c|c|c}
 i_d&\text{size exponent}&\text{scalar}&
       \text{class exponent}&\Delta(P,S)\\ \hline
 0&j+e&\rho(p)^e&e&(0,0)\\
 a&j+e-a&q^{-1/2}g_a\rho(p)^{e-a}&e-2a&(2a,-a)
\end{array}
\end{equation}
For $e=5$ at $\mathfrak f$, the second line instead has $i_d=6$,
size exponent $j-1$, scalar $-q^{-1}\rho(p)^{-1}$, and unchanged
class and pairing.

\begin{lemma}[Cancellation among the paired terms]\leavevmode\label{ex:05:cancel}
\resultmark{Lemma}{Cancellation among the paired terms}
For the pairs in \eqref{v4ref:pairbases} with $N_0>0$, summation
over $h_1$ and the two possibilities in
\eqref{v4ref:alternatives} leaves just the initial term and
one further term, both represented with $i_d=0$. In the
following formula $j$ is the initial exponent in
\eqref{v4ref:C} or \eqref{v4ref:D}, before the temporary
change by $-6h_1$ in \eqref{v4ref:pairbases}. The second
term is obtained from the first by
\begin{equation}\label{v4ref:endpoint}
 j\longmapsto j-6N_0,\qquad
 \text{additional multiplier }-q^{-N_0}\rho(p)^{-6N_0}.
\end{equation}
This holds for every fixed choice at the other primes. For
$N_0=0$ both terms of \eqref{v4ref:alternatives} remain.
\end{lemma}

\begin{proof}
For a fixed $h_1$ write $j'=j-6h_1$. Apply
\eqref{v4ref:alternatives} to both initial terms of
\eqref{v4ref:pairbases}, using $j'$ there. The second line
for the first and the first line for the second have the
same exponent $j'-1$ and the same class exponent $4-e\bmod6$.
Their pairings agree
by \eqref{v4ref:increment}, since $a-6\equiv a\bmod6$. Their
scalars cancel by $a-6+4-e=e-a$. The remaining contribution
of the second pair has the original pairing and class,
scale exponent $j'+e-6$ and, with the coefficient of the
first initial tuple factored out, scalar
\[
 -q^{-1}g_ag_{6-a}\rho(p)^{a-6+4-e-(6-a)}
        =-q^{-1}\rho(p)^{e-6}.
\]

Restoring the common factor $q^{-h_1}\rho(p)^{-6h_1}$,
we obtain the negative of the initial contribution at
$h_1+1$. Summing over $0\le h_1<N_0$ gives
\eqref{v4ref:endpoint}. All these cancellations preserve
the class factor by \eqref{v4ref:class}. They take place on
the line of absolute convergence, before subdividing the
$d$-sum or taking absolute values in the class sum.
\end{proof}

\subsection{The two completed indices}\label{v4ref:merge}

After the cancellations in Lemma~\ref{ex:05:cancel} we can
group the local terms by a sixth-power-free ideal $d_*$.
For each $d_*$ we obtain two independent summation indices
$b$ and $\mathfrak a=cn^3$. We
determine their ranges and the characters by which they are
twisted. This will allow us to apply Lemma~\ref{ex:05:cubic}
to the full sum over $\mathfrak a$.

Let $R$ be the squarefree product of the following primes.
Include all primes of $\mathfrak f$ and all those of type
$T$, and fix $i_d$ at each of them. For
$\mathcal C,\mathcal D_m$ include precisely the primes
giving the second term of \eqref{v4ref:alternatives} at
$N_0=0$ with a nontrivial initial term, and those giving
the negative endpoint \eqref{v4ref:endpoint} at $N_0>0$.

At the primes of $R$ fix the terms after the local inversions
and the cancellations of Lemma~\ref{ex:05:cancel}. Keep $e$
as it was before the choice of $i_d$, but replace $(P,S)$
by $(P+2i_d,S-i_d)$ in all subsequent pairings. In particular
$t=2P+S$ now refers to this last pair. Bound the absolute value
of the entire local coefficient by $q^{-H}$. To the initial
$H$ add $1/2$ for the replacement in Lemma~\ref{ex:05:completion},
$N_0$ for the negative endpoint and $1/2$ or $1$ for a positive
$i_d$ according as $i_d<6$ or $i_d=6$.

We have
\begin{equation}\label{v4ref:fixed}
 w=3\ell+k-j-e+i_d,\qquad H\ge1,\qquad w\ge1\quad(p\mid R).
\end{equation}
Indeed $T$ has $H\ge1$, $w=1+i_d$. At $\mathfrak f$ write
$j_{\rm old}$ for the exponent before the replacement
$(e,j)\mapsto(4-e,j+e+1)$. With or without the replacement,
\[
 w\ge 3\ell+k-j_{\rm old}-5.
\]
If $j_{\rm old}=0$ then $\ell\ge3$ and $H\ge1$.
At $j_{\rm old}=1$ only $D,T$ occur. At $j_{\rm old}=2$ the
removal of $E$ leaves $k=3,\ell=2,e=5$. For $j_{\rm old}\ge3$
use $\ell\ge2j_{\rm old}-2$ and $H\ge j_{\rm old}/2$.

For $\mathcal C$ and $\mathcal D_m$ at $N_0=0$ a prime of $R$
has $w=e+1$ or $m+e+1$, respectively. The initial $H$ is
at least $1/2$ and the positive $i_d$ contributes another
$1/2$. At $N_0>0$ we have $w=6N_0$ or $4+6N_0$, respectively,
and $H\ge N_0$.

\paragraph{The indices outside the fixed primes.}
Define $b,d_*,c,n$ to be coprime to $R$.
For $p\nmid R$ put $p\mid b$ with multiplicity one precisely
in type $\mathcal C$ with $k=1$. Give $d_*$ multiplicity one
if the initial term is $0$ and $i_d=1$, multiplicity $m$ at
the remaining primes of type $\mathcal D_m$, and multiplicity
zero elsewhere. Thus $b$ is squarefree, $d_*$ is
sixth-power-free and $(b,d_*)=(bd_*,R)=1$. Put
\[
 H_*=\prod_{p^m\parallel d_*}p^{2m-2},\qquad
 \mathfrak a=cn^3,\qquad C_0=q_{H_*}q_{\mathfrak a}.
\]

For $p\nmid R$ of type $\mathcal C$ or $\mathcal D_4$ define
$v_p(c),v_p(n)$ by $L_1=3v_p(n)+v_p(c)$ with $v_p(c)=0,1$.
Set both valuations to zero elsewhere. Then $c$ is squarefree, and
$c,n$ may have primes in common. The ideal $\mathfrak a$ is
coprime to $R$ and to the primes of $d_*$ of multiplicity
$1,2,3,5$. At multiplicity four it receives the weight
$\one_{p\mid\mathfrak a}-q^{-1}$. There is no restriction at
the primes of $b$. Conversely the uniqueness of $L_1=3n+i$
recovers the local term from these ideals at every prime
outside $R$.

In $\mathcal C$ we have $j+e=3\ell+k$ and in $\mathcal D_m$
we have $j+e=3\ell-m$. The initial term $0$ with $i_d=1$
has scale exponent $-1$. Consequently
\begin{equation}\label{v4ref:fold}
 \begin{gathered}
 b_R=\prod_{p\mid R}p^k,\quad b_{\rm tot}=b_R b,\quad
 B_1=q_{b_R b},\quad C_1=C_0\prod_{p\mid R}q_p^\ell,\\
 \frac{M_{\mathcal J}q_N}{q_d}
   =\frac{q_b C_0^3}{q_{d_*}}\prod_{p\mid R}q_p^{j+e-i_d}.
 \end{gathered}
\end{equation}
In particular every prime weight in \eqref{v4ref:marks} depends
only on $b_Rb$, even when a marked prime divides both $b$
and $cn^3$.

\paragraph{Ranges of summation and separation of the weights.}
Use a smooth dyadic partition with $q_b\asymp B$, $C_0\asymp C$,
$q_{d_*}\asymp D$ and $q_{\mathfrak l}\asymp L_0$. Passing
to subsequences, write $b_0,c_0,d_0$ for the limiting logarithms
of $B,C,D$ to base $Z$. For a local quantity $F$ at the
primes of $R$ write
\[
 [F]=\lim\sum_{p\mid R} F_p\log_Z q_p .
\]

We distinguish these limits from sixth-power classes in
$\mathcal V_S$ by specifying the latter explicitly. Keep
$0<\eta<.01$ fixed for now. After the cancellations the
base of the $z$-power in \eqref{v4ref:reflected} is, by
\eqref{v4ref:fold},
\[
 \mathcal R=
 \frac{Z^M q_{\mathfrak l}^6 q_{d_*}}
       {q_b C_0^3\prod_{p\mid R}q_p^{j+e-i_d}}
 \asymp
 \mathcal R_0:=
 \frac{Z^M L_0^6 D}{B C^3\prod_{p\mid R}q_p^{j+e-i_d}} .
\]
For given $q_{d_*}$ and $C_0$ this expression is independent
of the distribution of prime divisors of $d_*$ among the
five possible multiplicities. A restriction on
$\mathcal R_0$ therefore imposes no separate condition on $H_*$.

The total contribution from $\mathcal R_0>Z^\eta$ is
$O(Z^{-A})$. In fact each term remaining after the
cancellations, including the negative endpoint, can be
estimated in absolute value using the original indices of
that term. Thus \eqref{v4ref:polynomial} still applies.
For fixed indices move the contour to $\Real z=-2-A_2$,
$A_2>0$. The function $V_z$ and the class factor are holomorphic
throughout the intervening strip. Use \eqref{v4ref:mellinbound}
with $J_1>\mathfrak d(2+A_2)+1$ and sum the absolute values
with the factor $\mathcal R^{-2}$ as in \eqref{v4ref:reflected}.
The contribution from the indicated range is
\[
 \ll_{A_2}(1+\log Z)^J Z^{3+26-\eta A_2}.
\]

Indeed $\mathcal R^{-A_2}\ll_{A_2} Z^{-\eta A_2}$, the number
of choices before \eqref{v4ref:completed} is $O(Z^3)$, their
coefficients have modulus at most one and the supports of
the dyadic weights have bounded overlap. Take
$A_2>(30+A)/\eta$. We may first argue for finite sums and
then pass to the limit by the two absolute majorants.

On the remaining ranges,
$q_{\mathfrak l}^6q_d\ll Z^{13+\eta}$ by
\eqref{v4ref:polynomial}. Both indices are therefore bounded
by powers of $Z$. Take convergent subsequences of the bounded
logarithmic lengths. At fixed $\eta$, the two cutoffs introduce
an error $O(\eta)$ in the upper bounds. After the estimates
at fixed $\eta$, let $\eta$ decrease to zero. By
\eqref{v4ref:fold} the limiting lengths satisfy
\begin{equation}\label{v4ref:lengths}
 \begin{gathered}
 b_0=y'-[k],\qquad c_0=v'-[\ell]-\delta_C,\qquad
 d_0=D'-[w]-3\delta_C-\delta_D,\\
 \delta_C\ge0,\qquad \delta_D\ge6\lim\log_Z q_{\mathfrak l}\ge0 .
 \end{gathered}
\end{equation}
Indeed $d_0+6\lim\log_Z q_{\mathfrak l}$ is at most
$b_0+3c_0+[j+e-i_d]-M$.

For each remaining range the sum in \eqref{v4ref:reflected}
is finite. We can move its integral to $\Real z=0$ by
holomorphy of the class factor and \eqref{v4ref:mellinbound}.
Thus no infinite Dirichlet series is expanded on that line.
The factor $\mathcal R^{i\im z}$ is a product of separate
powers of norms.

Insert smooth cutoffs on slightly enlarged dyadic intervals
and apply Fourier inversion in $\log(q_b/B)$ and $\log(C_0/C)$.
In these coordinates $B_1=q_{b_R}q_b$ and
$C_1=C_0\prod_R q_p^\ell$, so the logarithmic derivatives
of the weight still satisfy \eqref{v4ref:mellinbound}.
Include the power of $q_{d_*}$ in its own dyadic weight.
The test in $C_0/C$ is a smooth test on the full spherical
index at scale $C/q_{H_*}$, independent of $H_*$ after
rescaling.

For the Fourier variable $\tau\in\R^2$ and $z=it$
the product of the Fourier coefficient and class factor is
\[
    \ll_{J_1,J_2}(1+|t|)^{\mathfrak d(2)-J_1}(1+|\tau|)^{-J_2}
\]
for arbitrary fixed $J_1,J_2$. Here the powers of norms
occur in the separated tests. Their derivatives of any
fixed order are bounded by a polynomial in $1+|t|+|\tau|$.
If this polynomial has degree $h$, take
$J_1>\mathfrak d(2)+h+1$, $J_2>h+2$. The sum of
$q_{\mathfrak l}^{-1}$ over the retained range is logarithmic.

Summed over the choices at the primes of $R$, the weights
$\prod_{p\mid R}q_p^{-H}$ contribute $Z^{o(1)}$. Indeed,
for $r_p=1+j+k+\ell+i_d$ on $R$ we have
$\prod_R q_p^{r_p}\le Z^{O(1)}$ by the preceding restrictions.
The number of local terms of degree $r$ is polynomial in
$r$, even before combining coincident terms. Thus for any
fixed $\eta>0$, \eqref{v4ref:fixed} bounds the sum by
\[
 Z^{O(\eta)}\prod_p\left(1+\sum_{r\ge1}
             O((1+r)^A)q_p^{-1-\eta r}\right)\ll_\eta Z^{O(\eta)}
\]
for a fixed $A$. Here $\eta$ can be taken arbitrarily small.

\paragraph{The spherical character.}
At $p\nmid R$ the exponent of $[p]$ in $[N/d^2]$ in
\eqref{v4ref:class} is congruent to $k+3L_1-2m$, with absent
indices set to zero. This includes the exponent $-2$ for
the initial term $0$ with $i_d=1$. Expand the class factor
in characters of $\mathcal B$ before estimating the individual
terms. A character $\xi$ contributes, up to fixed factors,
\[
 \xi(b)\xi(\mathfrak a)^3\bar\xi(d_*)^2.
\]

On allowed generators $\xi$ is a finite-order Hecke character
unramified outside $S$, as in \cite[Proposition~3.1(iii)]{HuQRH}.
Indeed extend it trivially on $E$ and compose with the
projection to $\mathcal V_S$. This character of $K_S^\times$
is trivial on $\mathcal O^\times$, so its inverse supplies
the $S$-component of the idele class character with the
stated ideal values. The order divides six, and $\xi^3$
satisfies $(\xi^3)^2=1$.

Define
\begin{equation}\label{v4ref:theta2}
 \theta(p)=\rho(p)^3 l^{-1}U^{-1}V^4=g_3l^5 U^{-1}V .
\end{equation}
We may absorb $\xi^3$ in the Hecke character of the second
transformation. In $\mathcal C$ multiplication by $\rho(p)^e$
gives the coefficient
\[
 q^{-n-(i+k)/2}g_2^i g_1^k
       (\rho(p)U^{-1})^k\,\theta(p)^{L_1}.
\]
Indeed $e\equiv3L_1+k$ and $\rho^6=L^{12}$. In $\mathcal D_4$
factor out $b_4$ and the remaining coefficient at $L_1=0$
with $b_4$ omitted. This leaves $V_{L_1}\theta(p)^{L_1}$
by $e\equiv-8+3L_1$.

A prime of $b$ and a single power of a prime in $\mathfrak a$
contribute $(-1,2)$ and $(-1,0)$ to $(P,S)$, respectively.
Their mutual pairing in \eqref{v4ref:pair} is zero and their
self-pairings are $2$ and $4$. Since
$4L_1L'_1\equiv4ii'\bmod6$, multiplication over primes gives
$\gamma_1(b)$ and $\gamma_2(c)$ by \eqref{v4ref:crt}.

For $p^m\parallel d_*$ the vector before the spherical part
is $(2,-m)$, including the change in the term $0$ for $m=1$.
We have
\begin{equation}\label{v4ref:mixed}
 \mathfrak B((2,-m),(P',S'))=(m-4)P'-2S'
     \equiv m r'+(2m-2)t'\pmod6 .
\end{equation}
This gives exponents $-m,4-m$ against $b,\mathfrak a$ and
$-8+2m+2m'$ against another prime of $d_*$. A fixed prime of
$R$ gives $S,t$ against $b,\mathfrak a$. We use these exponents
in Section~\ref{v4ref:second}.

\begin{lemma}[The range $d_0\le.54$]\leavevmode\label{ex:05:short}
\resultmark{Lemma}{The range up to 0.54}
For limiting exponents satisfying \eqref{v4ref:lengths}
and $d_0\le.54$, the contribution at scales $B,C,D$ is at most
\[
 Z^{o(1)}(\sqrt D+B+\sqrt{BC})\le Z^{.27+o(1)}.
\]
\end{lemma}

\begin{proof}
Fix $n$ and the part of $d_*$ of multiplicities $2,3,4,5$.
The sum of $q_n^{-1}$ in the indicated range is logarithmic.
At the four multiplicities the absolute weights are bounded
by $q^{-1},q^{-3/2},q^{-3/2},q^{-5/2}$, respectively, allowing
for $q^{1/2}$ in $1/s_4$. The product argument used after
\eqref{v4ref:lengths} bounds their sum by $Z^{o(1)}$. The
centered weights at multiplicity four can now be included
in the coefficient of $c$.

Write $d$ for the remaining squarefree part of $d_*$. By
\eqref{v4ref:mixed} the factors coupling $d$ with $b,c$ are
$\bar\chi_d(b)\chi_d(c)^3$, extended by zero at common primes.
Include the factor involving $n$ in the coefficient of $d$.
There is no coprimality condition between $b$ and $c$.

For squarefree $d,b,c$ with $q_d\asymp D_1\ll D$,
$q_b\asymp B$, $q_c\asymp C_2\ll C$ and coefficients of
modulus at most one, put
\[
 P_d=\sum_b\frac{\beta_b\bar\chi_d(b)}{\sqrt{q_b}},\qquad
 Q_d=\sum_c\frac{\gamma_c\chi_d(c)^3}{\sqrt{q_c}}.
\]
Then
\begin{equation}\label{v4ref:sieves}
 \sum_d |P_d|^2\ll Z^{o(1)}(D_1+B\sqrt{D_1}),\qquad
 \sum_d |Q_d|^2\ll Z^{o(1)}(D_1+C_2).
\end{equation}
For the second inequality apply \eqref{v4norm:quadratic}.
The ideal count gives $\sum_c|\gamma_c|^2/q_c\ll1$. This is the
quadratic large sieve of Goldmakher and Louvel
\cite[Definition~1 and Theorem~1.1]{GL} in the form proved
for these generators in \cite[Theorem~A.1]{ERH1922}.

For the first inequality majorize the $d$-sum by a smooth
nonnegative weight on a slightly larger interval and extend
it to all ideals before expanding. The diagonal is $O(D_1)$.
For distinct $b,b'$ the quotient character in $d$ is
nonprincipal. Indeed $b/b'$ has valuation $\pm1$ at some
prime, so the corresponding Kummer character has nontrivial
tame inertia there. Its exterior conductor divides $bb'$,
its conductor at $S$ is bounded by the finiteness of the
local sixth-power classes, and its archimedean type is trivial
\cite[Proposition~3.1(iii), (3.2)]{HuQRH}. Thus its primitive
conductor has norm $O(B^2)$. We omit all primes of $bb'$,
including those at which the exponents cancel.

Apply \eqref{v4op:finite} with $U=Z$ to the primitive character
with these omissions. The smooth character sum is
$O_\varepsilon(\sqrt{D_1}Z^\varepsilon)$ by the finite-order
zero-free half-plane \cite[Corollary~1.2]{E}, as in
\cite[(2.1)--(2.2)]{ERH1922}. The sum of the absolute weights
over $b,b'$ is $O(B)$. This proves the first estimate of
\eqref{v4ref:sieves}, also with $d$ unrestricted as to
squarefreeness or with the symbol conjugated.

For $D_1\ge C_2$ apply Cauchy's inequality to the sum over
$d$, with the normalization $D_1^{-1/2}$. Apart from a factor
$Z^{o(1)}$, the bound is
\[
 D_1^{-1/2}(D_1+B\sqrt{D_1})^{1/2}(D_1+C_2)^{1/2}
       \ll \sqrt{D_1}+B\ll \sqrt D+B .
\]
For $D_1<C_2$ use $|P_d|\ll\sqrt B$ and Cauchy's inequality
on $Q_d$, giving $Z^{o(1)}\sqrt{BC}$. The prime weights
\eqref{v4ref:marks} multiply the coefficients $\beta_b$ by
at most $O((1+\log Z)^J)$. The separated integrals and the
sum of the fixed weights have already been bounded. Finally
$d_0\le.54$, $b_0\le y'$ and $b_0+c_0\le y'+v'<.54$ by
\eqref{v4ref:lengths} and \eqref{v4ref:scales}.
\end{proof}

By Lemma~\ref{ex:05:short}, \eqref{v4ref:fixed} and
\eqref{v4ref:lengths}, it remains to consider
\begin{equation}\label{v4ref:window}
 .54\le d_0\le D'<.630,\qquad
 [1]\le[w]\le D'-.54<.090 .
\end{equation}

\subsection{The second cubic transformation}\label{v4ref:second}

In the range \eqref{v4ref:window} we apply
Lemma~\ref{ex:05:cubic} to $\mathfrak a=cn^3$ for each
$d_*$. The exponent $4-m$ in \eqref{v4ref:mixed} determines
the local conditions at $p^m\parallel d_*$. After transformation
these conditions give a single character
$\chi_{c'n'^3}(d_*)$ in \eqref{v4ref:dual}.

For this second application of \cite[Theorem~3.5]{HuQRH},
reciprocity converts the mixed powers of
\eqref{v4ref:mixed} into the factors
$\chi_{\mathfrak a}(p)^{4-m}$ at $p^m\parallel d_*$,
$m\ne4$, and $\chi_{\mathfrak a}(p)^t$ at $p\mid R$
on the permitted indices. Take $\vartheta=\theta\xi^3$
in \eqref{v4ref:primal}, with $\xi$ the character used in
the expansion of \eqref{v4ref:class}. The angular weights of
$\vartheta$ are five times those of $L$ by \eqref{v4ref:theta2}. Take $\upsilon=1$, $r_0=R$ and
an allowed generator $m_0$ with exponents $4-m\bmod6$ at
$p^m\parallel d_*$ for $m\ne4$ and $t\bmod6$ at $p\mid R$.
Use the representatives in $\{0,\ldots,5\}$, with exponent
zero at all other primes. Thus $\mathfrak a$ is coprime
to $R$ even at $t=0$.

At multiplicity four use the centered factor
$\one_{p\mid\mathfrak a}-q^{-1}$, with no condition of
coprimality. These primes are disjoint from $m_0r_0$, as
required in Lemma~\ref{ex:05:cubic} after expanding the
product of centered factors. The norm of $m_0$ is at most
$(q_Rq_{d_*})^5$. The exterior conductors divide
$R\operatorname{rad}(d_*)$ by tame ramification. Hence the
arithmetic parameters are bounded by powers of $Z$ and
$\vartheta$ varies in a fixed finite family. All factors
involving $b$, including $\mathcal P(b_Rb)$, are independent
of $\mathfrak a$.

\paragraph{Local terms of the second transformation.}
At $m=4$ the term with $p\in\mathcal Q$, $v=0$ contributes
$q^{-1}V_a$ with $K=a$, $u_0=2a$. These are precisely
$q^{-1}$ times the free terms, with the same class and
pairings. The subtraction cancels them for every $a$.
The term with $v\ne0$ gives $K=-2$, $u_0=2$ and
$s_4=q^{-1/2}g_2$. For $m\ne4$ put $J_p\equiv4-m\bmod6$.
Then $J_p\in\{1,2,3,5\}$, so $K=-2$,
$u_0\equiv2-J_p$ and $s_m=g_{J_p-4}g_{J_p}$.
Using $g_i g_{6-i}=1$ for $1\le i\le5$ gives from
\eqref{v4ref:digits} the table
\begin{equation}\label{v4ref:forced}
\begin{array}{c|ccccc}
 m&1&2&3&4&5\\ \hline
 \text{condition}&3&2&1&\text{centered mark}&5\\
 u_0\bmod6&5&0&1&2&3\\
 s_m&g_5g_3&1&g_1g_3&q^{-1/2}g_2&1
\end{array}
\end{equation}
The numerical entries in the first line below $m$ give $J_p$.
In particular $u_0\equiv m-2$. Both new spherical variables
$c',n'$ are coprime to $d_*$. Even at multiplicity four we
require $p\nmid n'$ even though the exponent on $n'$ is a
multiple of six.

Let $f\mid R$ be the product of the active primes in $R$,
and let $a_f$ have exponents $a'\ge0$ there and zero
elsewhere. At these primes $K=a'-2$, $u_0=2K-t\bmod6$,
and both $c',n'$ are coprime to $f$. At $p\mid R/f$ put
$K=u_0=t=0$ in the fixed factors and allow all spherical
valuations in $c'n'^3$. Include $1-q^{-1}$ among the fixed
coefficients. Thus no coprimality condition is imposed
on $c'n'^3$ at $R/f$.

Bound the absolute value of the new coefficient at $p\mid R$
by $q^{-H_\theta}$. For $p\mid R/f$ take $H_\theta=0$.
For $p\mid f$ use
\[
 \begin{array}{c|c|c}
 \text{condition}&a'&H_\theta\\ \hline
 \text{any }t&0&\one_{t=0,4}/2\\
 t=4&1+3k,\ k\ge0&k\\
 t=4&3k,\ k\ge1&k-1/2 .
 \end{array}
\]
For $t=4$ this follows by taking absolute values in
$(q-1)V_{a'}/(\sqrt q\,g_2)$. Thus for
$\beta_f(a_f)=\prod_{p\mid R}q_p^{-H_\theta}$,
\begin{equation}\label{v4ref:digitcost}
 \sum_{f,a_f}\beta_f(a_f)\le Z^{o(1)},\qquad
 \sum_{f,a_f}q_{a_f}^{1/4}\beta_f(a_f)
       \le q_R^{1/4} Z^{o(1)} .
\end{equation}
Indeed, at $t=4$ the two sums over $a'>0$ in the first
estimate are bounded by $\sum_{k\ge0}q^{-k}$ and
$\sum_{k\ge1}q^{1/2-k}$. In the second estimate these become
\[
 q^{1/4}\sum_{k\ge0}q^{-k/4},\qquad
 q^{1/2}\sum_{k\ge1}q^{-k/4}\ll q^{1/4}.
\]
Thus the local bounds, including $a'=0$, are $O(1)$ and
$O(q^{1/4})$, respectively. The product of the absolute
constants is $Z^{o(1)}$ by the divisor bound at $R$.

\paragraph{The twist by $d_*$.}
For two primes of $d_*$ the new exponent in
\eqref{v4ref:theta} cancels the previous one, since
\[
 (-8+2m+2m')-2(m-2)-2(m'-2)=0 .
\]
Against a fixed prime of $R$ with parameters $P',S',t',K'$ the
total exponent is
\[
 (m-4)P'-2S'+(m-2)K'-2(2K'-t')
          \equiv m(P'+K')\pmod6 .
\]
At $p^m\parallel d_*$ the exponents on $c',n'$ are
$u_0+2K=m-6\equiv m$ and $3u_0\equiv3m$. For $p\mid R$ they
are $4K-t$ and $3(4K-t)$ modulo six. Thus the fixed exponents
are
\begin{equation}\label{v4ref:powers}
 \begin{array}{c|ccc}
 \text{variable}&d_*& b& c'n'^3\\ \hline
 \text{power at }p\mid R&P+K&S&4K-t .
 \end{array}
\end{equation}
We still impose $(d_*b,R)=1$ and $(c'n',f)=1$, even when
a displayed exponent vanishes.

For the new frequency unit $\epsilon'$ the exponent in
\eqref{v4ref:theta} is $u_0+2K$. This gives
$\chi_{d_*}(\epsilon')$ on $d_*$ and
$\chi_{c'}(\epsilon')^2\chi_{c'n'^3}(\epsilon')^2
 =\chi_{c'n'^3}(\epsilon')^4$
on the spherical index. These characters are unramified
outside $S$. At $p\mid d_*$ the period contributes
$\theta(p)^2$, unchanged by the quadratic twist $\xi^3$.
On $c'n'^3$ it gives the inverse character.

At $m=1$ the original coefficient $q^{-1/2}g_1\bar\rho(p)$
combines with $s_1=g_5g_3$. Set
\begin{equation}\label{v4ref:zeta}
 \zeta=\bar\rho\,\gamma_3\theta^2,\qquad
 \zeta(p)=l^8U^{-4}V^{-1}
\end{equation}
before including the fixed twists. For $2\le m\le5$, factor
out the spherical part of \eqref{v4ref:D} and the centered
weight already used. Then $e=(-2m\bmod6)$ is even and
\begin{align*}
 q^{-m/2}\frac{l^{8m-10-2e}}{s_m}\,
 U^2V^{4-m}\rho(p)^e s_m\theta(p)^2
 &=q^{-m/2}l^{8m}U^{2e}V^{6-m+3e}\\
 &=q^{-m/2}\zeta(p)^m .
\end{align*}
In particular $s_4$ cancels the factor $q^{1/2}$ in $1/s_4$.
The further factor $\bar\xi(d_*)^2$ from \eqref{v4ref:class}
is a character evaluated on all of $d_*$.

\paragraph{The characters in the ordinary functional equation.}
Up to finite-order twists unramified outside $S$, put
\begin{equation}\label{v4ref:backgrounds}
 \begin{aligned}
 \Psi&=\Lambda G_{\rm fin}\bar\theta\zeta,\\
 \mathbf m(\rho\zeta)&=10\mathbf m(L),\qquad
 \mathbf m(\Psi)=\mathbf m(\Lambda)+3\mathbf m(L).
 \end{aligned}
\end{equation}
Here $\mathbf m$ denotes the vector of angular weights in the
ideal convention. These equalities follow from \eqref{v4ref:rho},
\eqref{v4ref:theta2} and \eqref{v4ref:zeta}. At a place where
$\mathbf m(L)$ is nonzero, the corresponding entry of
$\mathbf m(\Psi)$ is neither zero nor the entry of
$\mathbf m(\Lambda)$.

Consider a prime outside $R$ occurring only in $b$ or only
in $c'$ among the prime divisors of $b,c'$ and the primes
of odd valuation in $n'$. In the character of $d_*$ in
\eqref{v4ref:dual} its exponent is $-1$ or $1$ modulo six,
respectively. The root factor in \eqref{v4tail:phase}
supplies $\zeta(p)g_5$ or $\zeta(p)g_1$. Thus the local
products are
\[
   \rho(p)g_1\zeta(p)g_5=(\rho\zeta)(p),\qquad
   \bar\theta(p)g_2\zeta(p)g_1=-\Psi(p).
\]

The exponents for two primes in the same set are $2-2$ and
$4+2$, respectively, and for one prime in each set the
exponent is $-1+1$. The minus sign in the second product gives
the M\"obius factor on the squarefree product of such primes
of $c'$. For the ordinary functional equation, its phase and
the pairings with the remaining primes see
Lemma~\ref{v4tail:shift} and the calculation leading to
\eqref{v4tail:columns}. These formulas explain the occurrence
of $\rho\zeta$ and $\Psi$ in \eqref{v4ref:backgrounds}.

\paragraph{The transformed sums.}
The argument of the transformed test is
\[
 \frac{(C/q_{H_*})\,q_{a_f}q_{c'n'^3}}
      {q_{\operatorname{rad}(d_*)}^2 q_f^2}
   =\frac{Cq_{a_f}q_{c'n'^3}}{q_{d_*}^2 q_f^2},
 \qquad q_{H_*}q_{\operatorname{rad}(d_*)}^2=q_{d_*}^2 .
\]
Sum over all $d_*$ with $q_{d_*}\asymp D$. Even if the
original test at scale $C/q_{H_*}$ vanishes at every spherical
index, Lemma~\ref{ex:05:cubic} holds at this positive scale.
We therefore impose no restriction on the powerful part
of $d_*$.

From now on let $X$ denote the dyadic scale of $q_{c'n'^3}$
and put $X_0=D^2 q_f^2/C$. After separating the weight by
Fourier inversion in $\log(q_{d_*}/D)$ and $\log(q_{c'n'^3}/X)$,
we obtain sums of the form
\begin{equation}\label{v4ref:dual}
\begin{aligned}
 &\sum_{d_*\ {\rm sixth\text{-}power\text{-}free}}
   \frac{\zeta(d_*)\xi_1(d_*)}{\sqrt{q_{d_*}}}
        W_d(q_{d_*}/D)\\
 &\qquad{}\cdot\sum_{b\ {\rm squarefree}}
   \frac{\gamma_1(b)\rho(b)\xi_2(b)}{\sqrt{q_b}}\,
       \mathcal P(b_R b) W_b(q_b/B)
              \bar\chi_{d_*}(b)\,\mathcal T_X(d_*),\\
 &\mathcal T_X(d_*)=
  \sum_{\substack{c'\ {\rm squarefree},\, n'\\(c'n',f)=1}}
  \frac{\gamma_2(c')\bar\theta(c'n'^3)\xi_3(c'n'^3)}
       {\sqrt{q_{c'}}\,q_{n'}}\,
       \chi_{c'n'^3}(d_*)W_c(q_{c'n'^3}/X).
\end{aligned}
\end{equation}
Here $\xi_1,\xi_2,\xi_3$ represent the powers in
\eqref{v4ref:powers}. The first two vanish on nonunits
at $R$ and the third on nonunits at $f$.

At $R/f$ the third
factor is identically one, including on nonunits. Their
exterior conductors divide $R,R,f$, respectively.
We allow $\zeta,\rho,\bar\theta$ to include separate fixed
twists unramified outside $S$. Explicitly, the additional
factors on $b,d_*,c'n'^3$, in that order, are
\[
 U^{-1}\xi,\qquad
 \bar\xi^2\chi_{(\cdot)}(\epsilon'),\qquad
 \bar\xi^3\chi_{(\cdot)}(\epsilon')^4 .
\]
The identities \eqref{v4ref:backgrounds} refer to the
characters before absorbing these factors.

Keep the weights $\prod_{p\mid R}q_p^{-H}$ and $\beta_f(a_f)$
from \eqref{v4ref:fixed} and \eqref{v4ref:digitcost} outside
the sum. The remaining kernel and each of its fixed logarithmic
derivatives are bounded by a constant times
\begin{equation}\label{v4ref:kernel}
 \min\left\{(Xq_{a_f}/X_0)^{1/4},
             (Xq_{a_f}/X_0)^{-A_0}\right\}
 \qquad (A_0>0)
\end{equation}
by Lemma~\ref{ex:05:cubic}. Indeed insert smooth cutoffs
equal to one on the two annuli. Integration by parts in both
logarithms bounds the Fourier transform by
\eqref{v4ref:kernel} times $(1+|\tau_1|+|\tau_2|)^{-A_1}$
for any fixed $A_1$, with the constant bounded by a higher
fixed seminorm of the test. Include the Fourier powers in the
new annular tests. This permits any fixed polynomial dependence
on their derivatives in subsequent estimates.

Write $x'=\lim\log_Z X$, $\phi=\lim\log_Z q_f$ and
$x'_0=\lim\log_Z X_0$. We may restrict to
\begin{equation}\label{v4ref:cut}
 \begin{gathered}
 x'_0=2d_0+2\phi-c_0\ge1.08-v'>.683,\\
 x'\le x'_0-\lim\log_Z q_{a_f}=2d_0-c_0-[K].
 \end{gathered}
\end{equation}
Indeed $[K]=\lim\log_Z q_{a_f}-2\phi$. Before taking limits
put $r_X=Xq_{a_f}/X_0$. On $r_X>Z^\eta$, for fixed $A_3>0$
apply \eqref{v4ref:kernel} with $A_0=A_3+2$ to obtain the
majorant
\[
    Z^{-\eta A_3} X_0^2 q_{a_f}^{-2} X^{-2}.
\]
For small fixed $\eta$, the length inequalities with their
$O(\eta)$ errors give $B,D,q_R\le Z$ and $C\gg1$, so
$X_0\ll Z^4$.

Summing $X^{-2}$ over the dyadic intervals
containing a fixed $q_{c'n'^3}$ bounds the absolute spherical
sum with this factor by a constant times
\[
        \sum_{c',n'} q_{c'}^{-5/2}q_{n'}^{-7}<\infty .
\]
Use \eqref{v4ref:digitcost} for $f,a_f$ and the absolute
estimate $O((1+\log Z)^J\sqrt{BD})$ for the two other sums.
With the preceding bounds for the fixed weights and integrals,
the omitted terms contribute $O(Z^{9-\eta A_3+o(1)})$.
Taking $A_3>(10+A)/\eta$ gives $O(Z^{-A})$.

In the remaining ranges $X$ and $q_{a_f}$ are both
$O(Z^{4+\eta})$. For $r_X\le1$ we retain the factor
$r_X^{1/4}$ in \eqref{v4ref:kernel}.

\begin{proposition}[Reduction to sixth-power-free twists]\leavevmode\label{ex:05:reduction}
\resultmark{Proposition}{Reduction to sixth-power-free twists}
Let $\mathcal S$ denote the sum \eqref{v4ref:dual} and put
$\mathcal K=\min(r_X^{1/4},r_X^{-2})$. For any fixed $E_0$
the following implication holds for limiting exponents.
\begin{equation}\label{v4ref:reduction}
\begin{aligned}
 &\mathcal K\,\beta_f(a_f)
       \prod_{p\mid R}q_p^{1-H}\,|\mathcal S|
                           \le Z^{E_0+o(1)}
 \quad\text{on all retained ranges}\\
 &\hspace{10mm}\Longrightarrow\quad
       Y^{1/2}|I^\dagger_{\mathcal P}|
                    \le Z^{\max(.27,E_0)+o(1)} .
\end{aligned}
\end{equation}
The first inequality is required along every sequence
satisfying \eqref{v4ref:lengths}, \eqref{v4ref:window}
and \eqref{v4ref:cut} in the limit and for which each fixed
seminorm of the annular tests is $Z^{o(1)}$. One may also
keep the sum over the fixed choices and apply
\eqref{v4ref:digitcost} before estimating individual ranges.
\end{proposition}

\begin{proof}
Lemma~\ref{ex:05:short} accounts for the exponent $.27$.
For the other ranges write
\[
 \prod_{p\mid R}q_p^{-H}=q_R^{-1}\prod_{p\mid R}q_p^{1-H}.
\]
Summing $q_R^{-1}$ over $q_R\le Z$ gives $O(1+\log Z)$.
For fixed $R$, put $u_p=1+j+k+\ell+i_d+v_p(a_f)$ at each
$p\mid R$. By \eqref{v4ref:polynomial} and the last truncation,
$\prod_{p\mid R}q_p^{u_p}\le Z^{C_*}$ for a fixed $C_*$.
At a given $u_p$ there are $O((1+u_p)^c)$ possibilities,
including the choice of whether $p\mid f$. Thus for each
$\delta>0$ the number of choices for this $R$ is at most
\[
 Z^{C_*\delta}\prod_{p\mid R}\sum_{u\ge1}
             O((1+u)^c)q_p^{-\delta u}
       \le Z^{C_*\delta}C_\delta^{\omega(R)}= Z^{C_*\delta+o(1)} .
\]
Here $\omega(R)$ counts the prime divisors of $R$. Taking
$\delta$ arbitrarily small gives multiplicity $Z^{o(1)}$.
The number of dyadic intervals in each variable and the sum
of $q_{\mathfrak l}^{-1}$ are logarithmic.

We can obtain any fixed power of decay simultaneously in
all the Fourier variables. First prescribe the order $A_1$
in the last Fourier inversion after \eqref{v4ref:kernel}.
For the second cubic transformation choose $J_0$ in
\eqref{v4ref:profile} for $h\le A_1$ and $A_0\ge2$. Its
Mellin variable $s$ is independent of the earlier $z$ in
\eqref{v4ref:reflected}. The required seminorms of the test
in $C_0/C$ are bounded by a fixed polynomial in the earlier
frequencies. Increase $J_1,J_2$ in the first Fourier estimate
by its degree. This proves the asserted decay after factoring
out $\mathcal K$, uniformly in $d_*$. Each norm in a separated
test is divided by its own dyadic scale.

Finally fix an integer $k\ge101$ and take $\eta=1/k$ in the
three truncations. Before Fourier integration the retained
absolute sums are bounded by powers of $Z$. The integral
over the range where any Fourier or vertical frequency
exceeds $Z^{1/k}$ is therefore $O(Z^{-A})$ for any prescribed
$A$, by the successive choices of orders just described.
For each $k$ these orders and all constants are fixed before
$Z$ tends to infinity.

Suppose the conclusion fails by a fixed positive power of $Z$.
For successive $k$ choose $Z$ among the values for which it
fails, large enough that the constants and multiplicities
above together contribute $Z^{o(1)}$ along the sequence.

For instance take $\delta=1/k$
and bound the constants at that $k$ by $Z^{1/k}$. The short
ranges contribute at most $Z^{.27+O(1/k)+o(1)}$. The bounds
for the absolute integrals then give a retained sum violating
the first inequality in \eqref{v4ref:reduction} by a fixed
positive power. Each fixed logarithmic derivative of the
selected tests is bounded by $Z^{O(1/k)}$ times a fixed
constant. Passing to a subsequence of the bounded lengths
gives all the closed conditions of the proposition, a
contradiction.
\end{proof}

\section{The principal frequency and the two nonprincipal contours}
\label{v4high:section}

Poisson summation in $m$ in \eqref{v4ref:raw} separates a term
containing $1/L_K^S(s,\psi)$. We show that the prime divisors
marked in \eqref{v4ref:marks} leave its principal residue unchanged
up to a power of $Z$ of smaller order. A zero of $L_K^S(s,\psi)$
then gives a lower bound to compare with
Corollary~\ref{v4tail:conclusion}.

Use the parameters of \eqref{v4ref:scales}--\eqref{v4ref:marks}
and the test functions of Lemma~\ref{ex:05:tests}.
Assume that $\psi$ is nontrivial on the connected component of
the norm-one idele classes, with the orientation in
\eqref{v4ref:raw}. Write $\beta_\psi$ for the supremum of the
real parts of its nontrivial zeros. Put
\begin{equation}\label{v4high:boundary}
 \begin{gathered}
 h=1-x=11/25,\qquad C_x(s)=s-5/6+x/3,\qquad
 b(y')=11/12-y'/2,\\
 b_{\min}=2797/3300-1/14000,\qquad
 b(y')>b_{\min},\qquad C_x(b(y'))+y'/2=.27 .
 \end{gathered}
\end{equation}
In particular for $0\le\nu\le .000090$, $y'=38/275+\nu$,
\[
  b(y')-b_{\min}=\frac1{14000}-\frac{\nu}{2}
       \ge\frac{37}{1400000},\qquad
  y'\le\frac{152099}{1100000}=.138272-\frac1{5500000}.
\]
In this section $\widehat W(w)=\int_0^\infty W(t)t^w\,dt/t$
for a test on the positive real axis.

\begin{proposition}[The principal residue and a lower bound]\leavevmode\label{v4high:comparison}
\resultmark{Proposition}{The principal residue and a lower bound}
Take a fixed integer $J\ge0$ and $\kappa>0$ with $J\kappa<y'$.
For $J>0$ use \eqref{v4ref:marks} with
$\widehat W_i^{\rm pr}(0)=1$ for each $i$. For $J=0$ use
$I^\dagger_{\mathcal P}=I^\dagger$. Include in $S$ all primes of
sufficiently small norm before choosing the generators and tests.
If $\Delta=\beta_\psi-b(y')>0$, then for some $\omega>0$,
\begin{equation}\label{v4high:main}
 I^\dagger_{\mathcal P}
  =\frac{c_\psi}{2\pi i}\int_{(2)}
      Z^{C_x(s)}e^{(s-5/6)^2}
      \frac{H_\psi(s)}{L_K^S(s,\psi)}\,ds
     +O\big(Z^{C_x(\beta_\psi)-\omega}\big).
\end{equation}
Here $c_\psi\ne0$, and $H_\psi$ is bounded, holomorphic and
nonvanishing on $\Re s\ge b_{\min}$. Both are independent of $Z$
and of the prime tests. On a sequence $Z\to\infty$,
\begin{equation}\label{v4high:force}
             |Y^{1/2}I^\dagger_{\mathcal P}|
                          \ge Z^{.27+\Delta/2}.
\end{equation}
\end{proposition}

We compute the effect of the local modifications
\eqref{v4ref:old}--\eqref{v4ref:choices}. The finite transform in
Lemma~\ref{ex:06:orbital} gives \eqref{v4high:insert} after a
change of frequency. We retain the prime divisibility conditions
in the Euler product of Lemma~\ref{ex:06:euler} until we take
the principal residue. Fix the field, $S$, the character, $J$
and the test functions before letting $Z\to\infty$.
The implied constants and the initial scale may depend on these data.

\subsection{The finite transform and orbital Poisson summation}
\label{v4high:poisson}

To factor the finite Fourier transform of \eqref{v4ref:raw},
we must account for the interaction of different primes in
\eqref{v4ref:physicalpair}. A change of frequency will cancel
these interactions and give the local sums used in
Section~\ref{v4high:local}.

Use the Haar measure $d^\times_0t$ on $T_0$ determined by
\[
 d^\times(t\ell_r)=d^\times_0t\,\frac{dr}{r}
       \qquad(t\in T_0,\ r>0).
\]
The measure $dt$ in \eqref{v4ref:raw} is its quotient by
counting measure on $\Gamma$. By Lemma~\ref{ex:05:support} the initial sums at fixed $Z$ are
absolutely convergent. First omit the prime weights.
For a nonzero exterior modulus $B$ and a function $f$ on
$\mathcal O/B\mathcal O$ put
\[
 \widehat f_B(H)=\sum_{m\bmod B}f(m)e_S(Hm/B),\qquad
 \mathcal W(r)=\int_{T_0}\widehat W_0(y\ell_r)\,d^\times_0 y .
\]
Here $\widehat W_0$ uses the additive kernel $e_S(-xy)$.
For $A=\mathfrak a=cn^3$ define
\[
 \mathcal C(b,A,H_0)=q_b^{-1}\sum_{m\bmod bA}
     g_b(-m)\chi_A(m)e_S(H_0m/(bA)).
\]

\begin{auxlemma}[Orbital Poisson summation and the finite transform]
\leavevmode\label{ex:06:orbital}
\resultmark{Lemma}{Orbital Poisson summation and the finite transform}
Let $f(\gamma m)=f(m)$ for $\gamma\in\Gamma$ and let $W_0$
be as in Section~\ref{v4ref:initial}, with
$W_0(0)=\widehat W_0(0)=0$. For $R>0$,
\[
 \begin{aligned}
 &\int_{T_0/\Gamma}\sum_{m\in\mathcal O}
       f(m)W_0\left(\frac{m}{t\ell_R}\right)\,dt\\
 &\qquad=\frac R{q_B}
      \sum_{H_0\in(\mathcal O\setminus\{0\})/\Gamma}
       \widehat f_B(H_0)\,
       \mathcal W\left(\frac{R q_{H_0}}{q_B}\right).
 \end{aligned}
\]
The sums converge absolutely and $\widehat{\mathcal W}(z)=\mathcal M(z)$
for $\Re z>0$ in the Mellin convention of this section.

For $B=bA$ and $f(m)=q_b^{-1/2}g_b(-m)\chi_A(m)$ the finite
transform is $\widehat f_{bA}(H_0)=\sqrt{q_b}\,\mathcal C(b,A,H_0)$,
where
\[
 \mathcal C(b,A,H_0)
   = \sum_{\substack{d\bmod b\\H_0\equiv Ad\bmod b}}\chi_b(d)
       \sum_{v\bmod A}\chi_A(v)
         e_S\left(\frac{(H_0-Ad)v}{bA}\right).
\]
This formula allows common factors of $b$ and $A$.
\end{auxlemma}

\begin{proof}
Use the lattice and measures of Section~\ref{v4norm:arithmetic}.
The lattice $B\mathcal O$ has covolume $q_B$ and dual
$B^{-1}\mathcal O$. Apply Tate's Poisson formula
\cite[Lemma~4.2.4]{TateThesis} on each coset of $B\mathcal O$.
Translation gives the positive sign in the finite transform,
and multiplication by $t\ell_R$ has additive modulus $R$.
Thus for each $t\in T_0$,
\[
 \sum_{m\in\mathcal O}f(m)W_0\left(\frac{m}{t\ell_R}\right)
  =\frac R{q_B}\sum_{H\in\mathcal O}
       \widehat f_B(H)\widehat W_0\left(\frac{t\ell_R H}{B}\right).
\]

By the Schwartz--Bruhat bounds both series converge absolutely
and uniformly on a compact set of representatives of
$T_0/\Gamma$. The two zero terms vanish. Substitution in the
finite sum gives $\widehat f_B(\gamma H)=\widehat f_B(H)$.
As in \cite[Lemma~3.6]{HuQRH} and \cite[\S2.3, (2.3)]{ERH1922}
with trivial continuous character, integrate over $T_0/\Gamma$
and unfold $H=\gamma H_0$ on each nonzero orbit. Since
\[
 \frac{H_0}{B}\ell_{q_B/q_{H_0}}\in T_0,
\]
translation in $T_0$ gives the asserted integral $\mathcal W$.

For $\Re z>0$ the integral of
$|\widehat W_0(y)|\,|y|_S^{\Re z}$ against $d^\times y$
is finite by the local Schwartz--Bruhat bounds. The same holds
after any fixed number of differentiations along $\ell_r$.
For each compact interval $I$ of positive length use
\[
  \sup_{v\in I}|g(v)|
       \le |I|^{-1}\int_I |g(v)|\,dv+\int_I|g'(v)|\,dv
\]
with $g(v)=\widehat W_0(y\ell_{e^v})$ and its derivatives.
Integration over $y\in T_0$ makes the right side finite by
the preceding bounds.

Hence the orbital integral converges
absolutely for every $r>0$ and is smooth in $\log r$.
Decomposing the measure as above and applying Fubini gives
\[
 \int_0^\infty \mathcal W(r)r^z\,\frac{dr}{r}
    =\int_{K_S^\times}\widehat W_0(y)|y|_S^z\,d^\times y
    =\mathcal M(z).
\]
Differentiation in $\log r$ gives rapid vertical decay on
closed positive strips, as in \cite[\S2.3]{ERH1922}, so Mellin
inversion applies.

Finally $g_b(-\gamma m)=g_b(-m)$ by a change of summation
variable, and $\chi_A(\gamma)=1$. Expand $g_b(-m)$ and write
$m=v+Aj$ with $v\bmod A$, $j\bmod b$. The inner sum is
\[
  \sum_{j\bmod b} e_S\left(\frac{(H_0-Ad)j}{b}\right)
      =q_b\one_{H_0\equiv Ad\bmod b}.
\]
This gives the formula for $\mathcal C$ in
\cite[(6.4)]{HuQRH} without inverting $A$ modulo $b$.
\end{proof}

Apply Lemma~\ref{ex:06:orbital} to the $m$ sum in
\eqref{v4ref:raw} with $R=q_bX$, $B=bA$. The argument of
$\mathcal W$ and the multiplier after normalization are
\[
 \frac{R q_{H_0}}{q_B}=\frac{Xq_{H_0}}{q_A},\qquad
 \frac{q_bX}{q_bq_A}\frac{\sqrt{q_b}}{\sqrt{q_b X}}
      = X^{1/2}/q_A .
\]
As in \cite[(6.5)--(6.6)]{HuQRH}, use Mellin variables
$z,w,s+z-1$ for $\mathcal W$, $W_1$ and $P_G$, respectively.
Since $\widehat P_G(v)=e^{v^2}$, the common factor is
\begin{equation}\label{v4high:kernel}
 \mathcal K=X^{1/2-z}Z^{s+z-1}Y^{w-1}
         e^{(s+z-1)^2}\mathcal M(z)\widehat W_1(w).
\end{equation}
Before the local modifications the summand multiplying $\mathcal K$ is
\begin{equation}\label{v4high:bare}
 q_{H_0}^{-z}q_b^{-w}q_A^{-s}
 \frac{\gamma_2(c)L(A)}{\sqrt{q_c}\,q_n}\,\mathcal C(b,A,H_0).
\end{equation}

For coprime blocks $b_1 A_1,b_2 A_2$ write
$m=m_1 b_2 A_2+m_2 b_1 A_1$. The Gauss sums become
$g_{b_i}(-A_{3-i}m_i)$. Their cross characters cancel the powers
of $b_i$ from $\chi_{A_{3-i}}$. The remaining factor
$\chi_{A_1}(A_2)^2=\chi_{c_1}(c_2)^2$ cancels the cross term
of $\gamma_2(c)$ in \eqref{v4ref:crt}.

For $(v,bA)=1$ the substitution $m'=vm$ gives
\[
 \begin{aligned}
 g_b(-v^{-1}m')&=\chi_b(v)g_b(-m'),\\
 \mathcal C(b,A,vH_0)&=\chi_b(v)\overline{\chi_A(v)}
                               \mathcal C(b,A,H_0).
 \end{aligned}
\]
In particular the unit part of a local frequency matters only
modulo sixth powers. Thus $H_0=u r_0^6$ modulo $\Gamma$ gives a
product of local sums for fixed $u$. Here and below $r_0$ is an allowed
generator, and $u$ retains its unit class and has sixth-power-free
exterior part. We write $\chi_u(a)=\chi_a(u)$ for the twisting
character, extended by zero at the primes dividing $u$.

\paragraph{The change of frequency at a chosen prime.}
At the chosen primes write
\[
 a=v_p(A)=3n_0+e_0,\quad e_0=0,1,\qquad i_0=v_p(H_0).
\]
First expand rule $U$ in \eqref{v4ref:old}. The subtracted term
uses the increased $\gamma,R_p$ and the scalar $-l^{-3}$.
Take $\alpha,\beta,\gamma$ before the dilation in
\eqref{v4ref:dilation}. Put
\[
 j_p=R_p+a,\qquad d_p=\alpha-\gamma-1+6\delta_0+a.
\]
For every allowed entry
\begin{equation}\label{v4high:congruences}
 d_p\ge0,\qquad d_p\equiv j_p-1+S_p,\qquad
                   2R_p+S_p+J_p\equiv0\pmod6 .
\end{equation}
The two congruences follow from \eqref{v4ref:old} or
\eqref{v4ref:physical}. For the latter use
$k+j-\ell-P-S\equiv0$, preserved under each change
$(j,P,S)\mapsto(j+d,P+2d,S-d)$. The subtraction changes the
two sides of the first congruence by $-3,3$, respectively.
We include the check of $d_p\ge0$ below.

Write $A'$ for the part of $A$ outside the chosen primes.
Since $p\nmid mb$ at each chosen prime, apply
Lemma~\ref{ex:06:orbital} with modulus $bA'\prod p$ and
the dilation of \eqref{v4ref:raw} specified in \eqref{v4ref:dilation}.
The modified residue factors depend on $m$ only through its
class modulo $p$ and are invariant under $\Gamma$.
At $p$ the normalized local sum is
\[
 \mathcal B_{j_p,p}(t)=q^{-1/2}
     \sum_{d\ne0\bmod p}\chi_p(d)^{j_p}e_S(td/p).
\]
The powers on $b,A'$ from the Chinese remainder theorem are
$j_p-1+S_p$ and $j_p+1+4e_0+J_p$, respectively. The new
$m$ contributes $j_p$ to both, the old $g_b,\chi_{A'}$ contribute
$-1,1$, and \eqref{v4ref:crt} gives $4e_0$ on $A'$.
By \eqref{v4high:congruences} these powers are $d_p,-d_p$
modulo six.

Apply the substitution formula for $\mathcal C$ with
$A'$ in place of $A$ and $v=\prod p^{d_p}$, prime to $bA'$.
By reciprocity the product of the cross characters is
$\chi_b(v)\overline{\chi_{A'}(v)}$. Hence the frequency
modulo $bA'$ becomes $H_0\prod p^{d_p}$. Write
\[
 H_0\prod p^{d_p}=u r_0^6,\quad
 \rho=v_p(u)=(i_0+d_p\bmod 6),\quad
 u_{(p)}=u/p^\rho .
\]
For a given $u$ the allowed $i_0\ge0$ are exactly those in this
congruence, with $v_p(r_0)=\lfloor(i_0+d_p)/6\rfloor$.

Writing the new local argument as $p^{i_0}u_{(p)}$ adds
$j_pd_{p'}+j_{p'}d_p$ to the cross power on $\chi_p(p')$
by rescaling the local Gauss sums. If $i_0>0$ the sum vanishes
unless $6\mid j_p$, in which case the same rule holds.
Including \eqref{v4ref:physicalpair}, the total cross power is
\[
 \begin{aligned}
 &4e_0 e'_0+j_p+j_{p'}+j_pd_{p'}+j_{p'}d_p\\
 &\hspace{8mm}
   +J_pa'+J_{p'}a+2R_pR_{p'}+R_pJ_{p'}+R_{p'}J_p
       \equiv0\pmod6 .
 \end{aligned}
\]
Indeed $d_p\equiv-1-R_p-J_p+a$ and
$4e_0 e'_0\equiv4aa'$. This proves independence of the prime factors
after the change of index.

Write the scalar before dilation as $q^{-\lambda}\zeta_p$,
$|\zeta_p|\le1$, including any subtraction sign. In
\eqref{v4ref:physical} take
$\lambda=H+k/2-\one_{t\equiv4\bmod6}/2$ with $H$ from that
prescription. Put
\[
 E_p=-\lambda-\tfrac12+\alpha/2+\beta(w-1)+\gamma(s-1).
\]
After extracting $q_u^{-z}$ the term at this prime is
\begin{equation}\label{v4high:insert}
 \begin{aligned}
 &\zeta_p l^{12\delta_0+a}g_2^{e_0}
     \mathcal B_{j_p,p}(p^{i_0}u_{(p)})\,\Delta_p(a)\\
 &\quad{}\cdot
 q^{E_p+\delta_0(8-12s)+a(1-s)-n_0-e_0/2
                       -6z\lfloor(i_0+d_p)/6\rfloor}.
 \end{aligned}
\end{equation}
Here $\Delta_p(a)$ is $1$ on an unrestricted entry,
$\one_{a>0}$ for a subtraction, $\one_{a>0}-q^{-1}$ for rule $C$,
and $\one_{a=0}$ for $J_p>0$.

For the exponent of $q$ put $\alpha_*=\alpha-6\delta_0$ and
$\gamma_*=\gamma-12\delta_0$. The new modulus contributes
$q^{-1/2}$ after normalization of $\mathcal B$. The Gaussian
still has $q^a$ in its argument, whereas the argument of
$\mathcal W$ contains $q^{-1}$. From \eqref{v4high:kernel}
and \eqref{v4ref:dilation} the total exponent before including
$q_{H_0}^{-z}$ is
\[
 \begin{aligned}
 &-\lambda-\delta_0-\tfrac12+\alpha_*(1/2-z)+\beta(w-1)
                    +\gamma_*(s+z-1)\\
 &\quad{}+a(1-s-z)+z-n_0-e_0/2\\
 &\qquad=E_p+\delta_0(8-12s)+a(1-s)-n_0-e_0/2-zd_p .
 \end{aligned}
\]
Now $q_{H_0}^{-z}\prod q_p^{-zd_p}=q_u^{-z}q_{r_0}^{-6z}$,
which gives the floor in \eqref{v4high:insert}.

\subsection{The three local regions}\label{v4high:local}

The local factors from \eqref{v4high:bare} and
\eqref{v4high:insert} must converge both on the two contours
for $u\ne1$ and near the principal residue for $u=1$.
The projection in Section~\ref{v4high:marks} also requires their
constant terms as series in $q^{-w}$.

Write $\sigma=\Re s$, $\omega_1=\Re w$, $\xi_1=\Re z$.
Consider the closed regions above the respective corners
\begin{equation}\label{v4high:corners}
 \left(\frac{11}{20},\frac12,\frac12\right),\qquad
 \left(\frac34,\frac12,\frac16\right),\qquad
 \left(b_{\min},\frac{19}{20},\frac{33}{200}\right).
\end{equation}
The third is needed only for $u=1$. The following bounds also
apply when the local variable $q^{-w}$ is set to zero.

\paragraph{The modified local sums.}
If $6\nmid j_p$, the normalized Gauss sum vanishes for $i_0>0$
and has modulus one for $i_0=0$. If $6\mid j_p$ the values are
$-q^{-1/2}$ for $i_0=0$ and $q^{1/2}(1-q^{-1})$ otherwise.
Consequently an upper exponent in \eqref{v4high:insert} is
\begin{equation}\label{v4high:exponent}
\begin{aligned}
 \Re E_p+\delta_0(8-12\sigma)
    &+a(1-\sigma)-\lfloor a/3\rfloor-(a\bmod 3)/2
                 -6\xi_1\lfloor(i_0+d_p)/6\rfloor\\
    &-\one_{\text{rule }C,\ a=0}
        +\one_{6\mid j_p}(\one_{i_0>0}-1/2).
\end{aligned}
\end{equation}
Consider together the entries $0,D$ of \eqref{v4ref:old}
with $a=0$ and $i_0=0,1$, respectively. Both have $\rho=5$, $\beta=0$.
At $\delta_0=1$ their sum is exactly
\[
 l^{12}q^{8-12s}\big(-q^{-1}+(1-q^{-1})q^{-1}\big)
    =-l^{12}q^{6-12s}.
\]

The same cancellation holds at each subsequent dilation.
For the other terms the table gives upper bounds for
\eqref{v4high:exponent}, rounded upwards at each of the three
corners. A dash denotes an empty class.
\begin{equation}\label{v4high:table}
\begin{array}{c|rr|rr|r}
 &\multicolumn{2}{c|}{1}&\multicolumn{2}{c|}{2}&3\\
 &\rho=0&\rho>0&\rho=0&\rho>0&\rho=0\\ \hline
 0       &-1.60&-.50&-2&-2&-3.15\\
 D       &-2.60&-.60&-3&-3&-4.15\\
 B       &-2.10&-.50&-2.50&-2.25&-4.10\\
 C       &-2.60&-.50&-3&-2.50&-4.10\\
 T       &-2.60&\text{--}&-3&\text{--}&-5\\
 E       &-3.60&-.60&-4&-3&-5\\
 BC      &-3.10&-.50&-3.50&-2.50&-5\\ \hline
 B^+     &-1.60&-.20&-1.75&-1&-2.64\\
 C^+     &-1.75&-.30&-2.50&-1.50&-3.07\\
 T^+     &-2.85&-.20&-2.25&-1&-3.58\\
 E^+     &-2.30&-1.30&-3.50&-2.50&-4.07\\
 (BC)^+  &-3.35&-.35&-2.75&-1.75&-3.87\\ \hline
 \mathcal C,\ n\ge1&-1.85&-.45&-3&-2.25&-3.90\\
 \mathcal D_3&-3.35&-.60&-4&-3&-5.10\\
 \mathcal D_4&-3.65&-1.70&-5.75&-4.50&-7.10\\
 \mathcal D_5&-4.20&-2.50&-7&-6&-9.30
\end{array}
\end{equation}

We detail the finite calculation and the reduction to the indices
used in it. Take the least allowed $\delta_0$ in each case.
For the last four cases of \eqref{v4high:table} use
$L_1=0,1,3,4,6,7,9$ subject to \eqref{v4ref:C}--\eqref{v4ref:D}
and the restrictions following \eqref{v4ref:choices}. Take
\[
 \begin{array}{c|l}
 N_0=0&\text{the two changes }0,e+1\\
 N_0=1&h_1=0,\quad\text{all three changes in }\eqref{v4ref:choices}.
 \end{array}
\]
The initial value of $H$ before these changes is
\[
 \begin{cases}
 n+(i+k)/2&(\mathcal C),\\
 m/2+n+i/2-\one_{m=4}/2+\one_{m=4,\ L_1=0}&(\mathcal D_m).
 \end{cases}
\]
Add $h_1$ when present and $1/2$ for a nonzero last change.
Use the resulting $j,P,S$ in \eqref{v4ref:physical}.

For every case use $a=0,1,3,4,6$ and $i_0=0,\ldots,7$,
including both terms of rule $U$. Omit $a=0$ on a subtraction,
$a>0$ if $J_p>0$, and $i_0>0$ unless $6\mid j_p$.
At $a=0$ and $\rho=5$ the remaining progressions for $0,D$
start at $i_0=6,7$, respectively, after the cancellation above.
For each remaining pair substitute
\[
 d_p=\alpha-\gamma-1+6\delta_0+a,\quad
 \rho=(i_0+d_p\bmod6),\quad
 \lfloor(i_0+d_p)/6\rfloor=(i_0+d_p-\rho)/6.
\]

Taking maxima in \eqref{v4high:exponent} gives the table.
For example, for $B^+$ the subtracted term at
$a=1,i_0=0$ has $d_p=0$ and $j_p=7$.
Its exponent $-2\sigma-\omega_1$ at the third corner equals
$-610997/231000$, the largest value at that corner before rounding.
The same substitutions give
\[
  d_p\ge0,\qquad
  \gamma-12\delta_0-a\le0,\quad\beta\le0,\quad
  -(i_0+d_p-\rho)\le0.
\]
The last three inequalities give the signs of the slopes in the
three real parts. The least $j$ for $\mathcal C$ with $n\ge1$,
$\mathcal D_3,\mathcal D_4,\mathcal D_5$ is respectively $6,9,10,17$.

After separating the values at zero, the increments on
increasing $\delta_0$ by one, $a$ by six or $i_0$ by six are
\[
 8-12\sigma-6\xi_1<0,\qquad 4-6\sigma-6\xi_1<0,\qquad -6\xi_1<0 .
\]
For $N_0\ge1$ each unit increase
of $h_1$ adds $12\sigma+6\xi_1-10$, so it suffices to use both
endpoints $0,N_0-1$. On adding six to $L_1$, the respective
increments of $(j,H)$ are $(18,2),(12,3)$, and those of
\eqref{v4high:exponent} are
\[
 19-30\sigma-12\xi_1,\qquad 9-18\sigma-6\xi_1 .
\]

Both are strictly negative on all three regions. These changes
preserve $d_p\ge0$ and the signs of the slopes. The geometric
decay absorbs the factor $N_0$ counting intervening choices.
Denote the sum of \eqref{v4high:insert} over these choices by
$B_p(u)$, including the two terms combined at $\rho=5$. Then
\[
  |B_p(u)|
 \ll\begin{cases}
 q^{-3/2}&(\rho=0),\\
 1&(\rho>0,\ \text{first two regions}),
 \end{cases}
\]
where the absolute value at $\rho=5$ is taken after the indicated
cancellation.

\paragraph{The unmodified local sum.}
Denote by $P_p$ the local sum of \eqref{v4high:bare} after
extracting $q_u^{-z}$. Write $d=v_p(b)$, $a=v_p(A)$ and
$\rho+6t_0$ for the frequency valuation. At $a=0$, Fourier
orthogonality for $g_b$ gives $1$ if $d=0$ and the character
$\chi_{p^d}(H_0)$ for $d>0$.

For $a>0$ the variable $m$ is a unit. Then $d\ge2$ gives zero
by summing the lifts in $g_{p^d}$. For $d=0,1$ the finite sum is
$q^{-d/2}g_1^d$ times the unit sum of $\chi_p^{a-d}$ at frequency
$H_0$ modulo $p^{a+d}$. Write $i_0=\rho+6t_0$ and $b_0=a+d$.
If $6\nmid a-d$, summing the lifts forces $i_0=b_0-1$ and the
unit sum has modulus $q^{b_0-1/2}$. If $6\mid a-d$, the unit sum is
\[
 \begin{cases}
 q^{b_0}(1-q^{-1})&i_0\ge b_0,\\
 -q^{b_0-1}&i_0=b_0-1,\\
 0&i_0<b_0-1.
 \end{cases}
\]

At $\rho=0$ set
\[
 V=q^{-6z},\quad W=\chi_u(p)q^{-w},\quad
 D=\psi(p)\overline{\chi_u(p)}q^{-s},\quad E=l^6 q^{4-6s}V .
\]
For $a=0$ the sums over $d=0$ and $d\ge1$ give $1/(1-V)$
and $W/(1-W)$, respectively. For $a>0$ the lift conditions
above give the following full list at $\rho=0$. The last
column includes the sum over the indicated $t_0$.
\[
 \begin{array}{c|c|c|l}
 a&d&t_0&\text{contribution}\\ \hline
 6i,\ i\ge1&0&\ge i&E^i(1-q^{-1})/(1-V)\\
 6i,\ i\ge1&1&i&E^iW\\
 6i+1,\ i\ge0&0&i&-DE^i\\
 6i+1,\ i\ge0&1&\ge i+1&-DE^i(q-1)WV/(1-V)
 \end{array}
\]
Indeed, when $6\nmid a-d$ we need $6t_0=a+d-1$.
When $6\mid a-d$ the value $6t_0=a+d-1$ does not occur
for $d=0,1$. The cases $a\equiv3,4\bmod6$ therefore vanish.
At $a=6i+1$ we used $g_1g_2 l=-\psi(p)$ by
Lemma~\ref{v4norm:orientation} and the prime Gauss identities
of Section~\ref{sec:notation}. Summing with the phases of
\cite[\S6.3]{HuQRH} gives the unmodified factor
of \cite[(7.19)]{PRtheta},
\begin{equation}\label{v4high:unchanged}
 P_p=\frac1{1-V}+\frac W{1-W}
  +\frac E{1-E}\left(\frac{1-q^{-1}}{1-V}+W\right)
  -\frac D{1-E}\left(1+\frac{(q-1)WV}{1-V}\right).
\end{equation}
In particular
\[
 \left|\frac{(1-V)(1-W)}{1-D}P_p-1\right|
 \ll |VW|+|D|(|V|+|W|)+q|DWV|+|E|\ll q^{-21/20}.
\]

For the other valuations compare the six cases in
\cite[Lemma~7.1]{Q} and \cite[(7.21)--(7.22)]{PRtheta}.
We need bounds on the regions of \eqref{v4high:corners}.
For $\rho>0$, $a=0$ forces $d=0$. At $a=6i+\delta>0$
remove $q^{(4-6\sigma)i-6\xi_1 t_0}$ from the absolute summand.
The remaining powers are bounded by
\[
 \begin{array}{c|rrrr}
 &\delta=0&1&3&4\\ \hline
 d=0&0&-\sigma&3/2-3\sigma&2-4\sigma\\
 d=1&-\omega_1&1-\sigma-\omega_1&
       2-3\sigma-\omega_1&5/2-4\sigma-\omega_1 .
 \end{array}
\]
Here $t_0\ge i$ except at $d=\delta=0$ with $\rho+6t_0=a-1$.
In that case the factor $q^{-1}$ in the finite sum gives total exponent
\[
  (4-6\sigma-6\xi_1)(i-1)+3-6\sigma .
\]
Consequently $P_p=O(1)$ on the first two regions.

\paragraph{The Euler product.}
Let $\widetilde P_p$ be $P_p$ plus \eqref{v4high:insert}
summed over all choices and valuations with the specified $\rho$.
Put
\[
 H_{u,p}=
 \begin{cases}
 (1-V)(1-W)\widetilde P_p/(1-D)&(\rho=0),\\
 (1-q^{-6z})\widetilde P_p&(\rho>0),
 \end{cases}
 \qquad H_u=\prod_{p\notin S}H_{u,p}.
\]

\begin{auxlemma}[Euler product after Poisson summation]\leavevmode\label{ex:06:euler}
\resultmark{Lemma}{Euler product after Poisson summation}
In the first two regions of \eqref{v4high:corners}, and also
in the third for $u=1$, the local factors satisfy
\[
 H_{u,p}=\begin{cases}
 1+O(q^{-21/20})&p\nmid u,\\
 O(1)&p\mid u.
 \end{cases}
\]
These estimates hold also at $q^{-w}=0$. Products over arbitrary
subsets of exterior primes are holomorphic and
$\ll_\epsilon q_u^\epsilon$ there.

For $S$ sufficiently large,
$H_1$ is nonvanishing in the third region. Without the prime
weights we have
\begin{equation}\label{v4high:Euler}
 I^\dagger=\frac1{(2\pi i)^3}
 \iiint_{(2),(2),(2)}\mathcal K\,\zeta_K^S(6z)
       \sum_u q_u^{-z}H_u(s,w,z)
        \frac{L_K^S(w,\chi_u)}{L_K^S(s,\psi\bar\chi_u)}
                      \,ds\,dw\,dz .
\end{equation}
\end{auxlemma}
\begin{proof}
Combine \eqref{v4high:unchanged} and the bound following it
with the estimates for $\rho>0$ and for the modified local sums.
The Gauss sum estimates and the geometric majorants give absolute
local constants. The estimates at $q^{-w}=0$ follow by retaining
only the constant terms. Separating bounded norms gives
$\prod_{p\mid u}O(1)\ll_\epsilon q_u^\epsilon$.
The bounds at $p\nmid u$ remain summable in a neighborhood of
each region, with $21/20$ replaced by some smaller number
strictly greater than one. This proves holomorphy.

Include all primes up to a fixed norm in $S$ so that
$|H_{1,p}-1|\le1/2$ in the third region. This choice can precede
the choice of generators since the bounds use only absolute values
of the unit phases. Absolute convergence now gives the assertion
about $H_1$.

By the definition of $H_{u,p}$ and the convention at $p\mid u$,
\[
 \widetilde P_p=\frac{1-\psi(p)\overline{\chi_u(p)}q^{-s}}
 {(1-q^{-6z})(1-\chi_u(p)q^{-w})}\,H_{u,p}.
\]
For $p\mid u$ the numerator and the second factor of the
denominator are both one. To obtain \eqref{v4high:Euler},
first restrict the chosen primes and the local indices to
finite ranges and apply
Lemma~\ref{ex:06:orbital} as in Section~\ref{v4high:poisson}.
On the initial lines the
local sums of absolute values satisfy the required majorants
even before combining the two terms at $\rho=5$.
At $p\nmid u$ the unmodified series has sum of absolute values
$1+O(q^{-2})$ there by the valuation calculation.
At $p\mid u$ the absolute local sums are bounded. We have
\[
 \sum_u q_u^{-2+\epsilon}<\infty\qquad(0<\epsilon<1)
\]
and rapid vertical decay in \eqref{v4high:kernel}. The original
sum stabilizes at fixed $Z$ by the support condition following
\eqref{v4ref:choices}. Thus dominated convergence justifies
the interchanges and gives \eqref{v4high:Euler}.
\end{proof}

\subsection{Disjoint prime projections}\label{v4high:marks}

We impose the divisibility conditions of \eqref{v4ref:marks}
on the Euler product in Lemma~\ref{ex:06:euler}. Disjointness
of the prime supports lets us isolate one prime sum for each
mark, with an error uniform in the other Mellin variables.

At a single prime put $T=q^{-w}$ and abbreviate
$H_{u,p}(s,w,z)$ to $H_p(T)$, with $s,z,u$ fixed.
Before extracting $L_K^S(w,\chi_u)$ the exponent of $T$ is
$v_p(b_{\rm tot})$. Indeed at an insertion prime $p\nmid b$
it is $-\beta$ by \eqref{v4high:insert}, and in the unchanged
entry it is $v_p(b)$. Therefore the divisibility condition in
\eqref{v4ref:marks} removes the constant term. After normalization
the exact replacement is
\begin{equation}\label{v4high:projection}
\begin{aligned}
 H_p^\#(T)
   &=H_p(T)-(1-\chi_u(p)T)H_p(0)\\
   &=\chi_u(p)T H_p(T)
     +(1-\chi_u(p)T)\big(H_p(T)-H_p(0)\big).
\end{aligned}
\end{equation}
This holds at $\chi_u(p)=0$ as well. The two terms combined
at $\rho=5$ both have $\beta=0$, so their cancellation persists.
Formula \eqref{v4high:projection} involves no division by a
possibly vanishing local factor.

Put $N=Z^\kappa$ and
$\omega_{i,p}=(\log q_p)W_i^{\rm pr}(q_p/N)$.
Let $E_i$ be the exterior prime support of $\omega_{i,p}$ and
$E_0$ the complement of their union. Define
\[
 \begin{aligned}
 H_E&=\prod_{p\in E}H_p(T_p),\qquad T_p=q_p^{-w},\qquad
 P_i=\sum_{p\in E_i}\omega_{i,p}\chi_u(p)T_p,\\
 R_i&=\sum_{p\in E_i}\omega_{i,p}(1-\chi_u(p)T_p)
                \big(H_p(T_p)-H_p(0)\big)H_{E_i\setminus\{p\}} .
 \end{aligned}
\]
The sets $E_i$, $i\ge1$, are pairwise disjoint. Hence every
choice selects distinct primes, and in \eqref{v4high:Euler} one
replaces $H_u$ by
\begin{equation}\label{v4high:product}
 H_u^{\mathcal P}
 =H_{E_0}\prod_{i=1}^J
      \left(\sum_{p\in E_i}\omega_{i,p} H_p^\#(T_p)
                      H_{E_i\setminus\{p\}}\right)
 =H_{E_0}\prod_{i=1}^J(H_{E_i}P_i+R_i).
\end{equation}
Indeed, on the initial lines we may sum the absolutely
convergent series first over the local valuations. A valuation
$n$ contributes with multiplicity $\one_{n\ge1}$ at the selected
prime, which gives \eqref{v4high:projection} irrespective of $n$.
Multiplication over the disjoint sets then gives
\eqref{v4high:product}. Its right side continues to the regions
of Lemma~\ref{ex:06:euler} for each fixed $Z$.

For $p\nmid u$, Lemma~\ref{ex:06:euler} gives
$H_p(T_p)-H_p(0)=O(q_p^{-21/20})$. For $p\mid u$ the
difference is bounded. Since there are $O_K(N)$ ideals of
norm at most $2N$, we obtain
\begin{equation}\label{v4high:projectionerror}
 |R_i|\ll_{\epsilon,W_i^{\rm pr}} q_u^\epsilon
      \left(N^{-1/40}+\sum_{p\mid u}|\omega_{i,p}|\right).
\end{equation}
The last sum is $O_{W_i^{\rm pr}}(\log(2q_u))$.

\begin{auxlemma}[The prime sums]\leavevmode\label{ex:06:prime}
\resultmark{Lemma}{The prime sums}
Assume the disjoint supports in \eqref{v4ref:marks} and the
normalizations $\widehat W_i^{\rm pr}(0)=1$ for $1\le i\le J$
as in Proposition~\ref{v4high:comparison}.
For $u\ne1$, on each closed strip in $\Re w>1/2$,
\[
 P_i\ll_\epsilon (q_u Z)^\epsilon (1+|\Im w|)^A
\]
for some fixed $A$, uniformly in $0<J\kappa<y'$ for fixed $J$
and fixed test functions. For $u=1$ in the third region of
\eqref{v4high:corners}, uniformly in the other two heights,
\begin{equation}\label{v4high:principalmark}
 \begin{aligned}
 H_1^{\mathcal P}(s,1,z)&=H_1(s,1,z)+O(N^{-1/40}),\\
 |H_1^{\mathcal P}(s,w,z)|&\ll
        N^{J/20}\log^J(2N)\qquad(\Re w=19/20).
 \end{aligned}
\end{equation}

The first error vanishes for $J=0$.
\end{auxlemma}
\begin{proof}
For $u\ne1$ the finite-order character inducing $\chi_u$
is nonprincipal. By \cite[Proposition~3.1(iii)]{HuQRH}, the
Kummer characters agree exactly when the two parameters agree
modulo global sixth powers. Among the sixth-power-free
parameters this forces equal valuations, and then the quotient
is a sixth power of an $S$-unit. In particular no other unit
class gives a principal pole. The conductor norm is $O_S(q_u)$
by Section~\ref{v4shift:setup}.

Use finite-order nonvanishing in $\Re w>1/2$
\cite[Corollary~1.2]{E}, with the boundary argument and vertical
estimates of \cite[\S2.2, (2.1)]{ERH1922}. To recall the argument, put
\[
  \mathfrak C=(2+q_u)(3+|t|),\qquad
  f(w)=
   \begin{cases}
     L_K^S(w,\chi_u)&u\ne1,\\
     \dfrac{w-1}{w+1}\,\zeta_K^S(w)&u=1 .
   \end{cases}
\]
Take the logarithm determined by the Euler product and the pole
factor to the right of $1$. On a disk about $2+it$ with fixed
left edge in $\Re w>1/2$, polynomial growth gives
$\Re\log f\ll\log\mathfrak C$. With this choice of logarithm use
Lemma~\ref{ex:02:disk}. The Borel--Carath\'eodory bound on a smaller
disk of radius $R>1/2$ is $|\log f|\ll\log\mathfrak C$.

On radius $1/2$ the logarithm is bounded by absolute convergence.
For $1/2<r<R$ the three-circles inequality gives
\[
  \max_{|w-2-it|\le r}|\log f(w)|
    \ll_{r,R} (\log\mathfrak C)^\theta,\qquad
       \theta=\frac{\log(2r)}{\log(2R)}<1 .
\]
Cauchy's inequality bounds the derivative on smaller disks.
Thus $f,1/f,f'/f\ll_\epsilon\mathfrak C^\epsilon$ at fixed
distance inside the half-plane. Here the radii depend only on
that distance, and we use absolute convergence further right.
The same subpower estimate for the omitted Euler factors follows
by separating bounded norms.

Mellin invert the prime sum with prime powers included, using
\[
 -\frac1{2\pi i}\int_{(2)}
    \frac{(L_K^S)'}{L_K^S}(w+v,\chi_u)
             \widehat W_i^{\rm pr}(v)N^v\,dv .
\]
The terms supported on prime powers of order at least two
are $O_{W_i^{\rm pr}}(N^{1/2-\Re w}\log^2(2N))$ by counting ideals.
Choose $\delta>0$ smaller than the distance of the closed strip
from $1/2$ and move to $\Re(w+v)=1/2+\delta$.
For $u\ne1$ no pole is crossed. The two factors
\[
  N^{1/2+\delta-\Re w},\qquad N^{1/2-\Re w}\log^2(2N)
\]
are bounded for $N\ge1$, proving the first assertion.

For $u=1$, $w=1$ the pole at $v=0$ has residue
$\widehat W_i^{\rm pr}(0)=1$. Taking $\delta=1/8$ gives
$P_i=1+O_{W_i^{\rm pr}}(N^{-3/8})$. At $\Re w=19/20$ we use
the absolute bound $O_{W_i^{\rm pr}}(N^{1/20}\log(2N))$.
Together with \eqref{v4high:projectionerror} these bounds imply
\eqref{v4high:principalmark} by \eqref{v4high:product}.
Indeed for $J>0$ we telescope the difference at $w=1$,
bounding all other factors by constants. For $J=0$ the
products coincide.
\end{proof}

\subsection{Nonprincipal frequencies}\label{v4high:nonprincipal}

To estimate the terms with $u\ne1$ in \eqref{v4high:Euler},
we use Lemma~\ref{v4shift:twists} to separate the twists having
zeros in a prescribed rectangle. For the other twists,
Lemma~\ref{v4shift:base} permits different contours for a short
polynomial and the remainder of the inverse series.

\begin{auxprop}[The sum over nonprincipal frequencies]\leavevmode\label{ex:06:other}
\resultmark{Proposition}{The sum over nonprincipal frequencies}
For fixed $J$ and fixed tests as in Proposition~\ref{v4high:comparison},
sum the absolute values of the integrals in \eqref{v4high:Euler}
over $u\ne1$ with $H_u^{\mathcal P}$ in place of $H_u$. Uniformly
for $.13\le y'\le 38/275+.000090$ and $0<J\kappa<y'$, and also
for $J=0$, the resulting sum is
\begin{equation}\label{v4high:nonprincipalbound}
                      O_\epsilon(Z^{C_x(b(y'))+\epsilon}).
\end{equation}
\end{auxprop}
\begin{proof}
We first use \eqref{v4shift:tail} and \eqref{v4shift:twistcount}
to treat the inverse and the twists with a zero in a specified
rectangle. For the other twists we move the polynomial part and
the part containing the square of the inverse remainder on
separate contours.

In the notation of
Section~\ref{v4shift:setup}, use $\Phi_i=\psi$ and multiplier $1$.
The angular hypothesis for the inverse sum
is precisely $\mathbf m(\psi\bar\Lambda\bar G_{\rm fin})\ne0$
by the orientation in \eqref{v4ref:raw}. The character
$\psi\bar\chi_u$ remains nontrivial on the connected norm-one
component, so its $L$-function is entire. Put
\[
 F_u(s)=L_K^S(s,\psi\bar\chi_u),\quad G_u(s)=1/F_u(s),\qquad
 \mathcal L_{u,Z}=e^{(s+z-1)^2}\mathcal M(z)\widehat W_1(w)
          \zeta_K^S(6z)H_u^{\mathcal P}L_K^S(w,\chi_u).
\]

For any $\epsilon>0$ and $A>0$ we have
\begin{equation}\label{v4high:decay}
 |\mathcal L_{u,Z}|\ll_{\epsilon,A}
 (q_uZ)^\epsilon(1+|\Im s|+|\Im w|+|\Im z|)^{-A}
\end{equation}
on closed boxes of real parts in
\[
 \begin{array}{lll}
 \sigma>11/20,&\omega_1>1/2,&\xi_1\ge1/2,\\
 \sigma\ge3/4,&\omega_1>1/2,&\xi_1>1/6 .
 \end{array}
\]
The kernel $\mathcal L_{u,Z}$ is holomorphic there.
Apply Lemmas~\ref{ex:06:euler} and~\ref{ex:06:prime} with
$0<\delta<\min_{\rm box}(\omega_1-1/2)$ in the prime sum
shift. The factor $N^{1/2+\delta-\omega_1}$ is at most one,
and $N^{1/2-\omega_1}\log^2(2N)$ is bounded uniformly for $N\ge1$.
The primes dividing $u$ in \eqref{v4high:projectionerror}
contribute $O(\log(2q_u))$ inside the parentheses. Using a
sufficiently small multiple of $\epsilon$ in each of the
$J+1$ factors in \eqref{v4high:product} and in $L_K^S(w,\chi_u)$
gives the power $(q_u Z)^\epsilon$ in \eqref{v4high:decay},
including the logarithms. No positive lower bound on $\kappa$
is required.

The resulting polynomial in the heights is absorbed by $\widehat W_1$
in $\Im w$, $\mathcal M$ in $\Im z$, and the Gaussian in
$\Im(s+z)$. Indeed the finite local integrals for $\mathcal M$
converge on closed positive strips, and integration by parts at
a complex place gives arbitrary vertical decay.
All contours are moved at fixed $Z$.

Take $0<\eta<1/24$, $T=Z^\tau$ with $\tau>0$ small.
For $q_u>Z^{h+\eta}$ move $z$ to a large fixed real part $B$,
keeping $s,w$ on their initial lines. The factor
$(Z^h/q_u)^B$ and the bound $O(U)$ for the number of parameters
of norm at most $U$ give
\[
 \sum_{q_u>Z^{h+\eta}} q_u^\epsilon(Z^h/q_u)^B
 \ll Z^{(h+\eta)(1+\epsilon)-\eta B}\qquad(B>1+\epsilon).
\]
This makes the contribution smaller than any prescribed negative
power of $Z$ by choosing $B$ sufficiently large.
On the remaining dyads $U\le q_u<2U$ write $U=Z^d$.
The common exponent, apart from \eqref{v4high:decay} and $G_u$,
is
\begin{equation}\label{v4high:power}
 C_x(\sigma)+h(\xi_1-1/6)+y'(\omega_1-1)-d\xi_1 .
\end{equation}

\paragraph{The inverse tail.}
Take $V_0$ smooth, one on $[0,1]$ and zero on $[2,\infty)$.
Use
\[
 \begin{aligned}
 P_{u,D}(s)&=\sum_a\mu(a)(\psi\bar\chi_u)(a)q_a^{-s}V_0(q_a/D),\\
 P_u&=P_{u,U},\qquad R_u=G_u-P_u,\qquad
 G_u=2P_u-F_uP_u^2+F_uR_u^2 .
 \end{aligned}
\]
For $D\ge U$ and $11/12+\eta\le\sigma\le2$, apply
\eqref{v4shift:inverse} with auxiliary scale $2UD$, norm bound
$q_u\le2U$ and inverse scale $D$. In the normalization with
weight $q_a^{-1/2}$ the test and outside scalar are
\[
    t^{1/2-s}\big(V_0(t/2)-V_0(t)\big),\qquad D^{1/2-s}.
\]

The support is contained in $[1,4]$ and each fixed seminorm
is bounded by a fixed power of $1+|\Im s|$. Since
$\max\{2U,(2U)^{1/6}D^{5/6}\}\ll U^{1/6}D^{5/6}$, this gives
\[
 \sum_{q_u\asymp U}|P_{u,2D}(s)-P_{u,D}(s)|^2
 \ll_{\eta,\epsilon'} (1+|\Im s|)^A (UD)^{\epsilon'}
      U^{1/6}D^{-2\eta}.
\]
Take $0<\epsilon'<\min(\eta,\epsilon/3)$ and sum the norms
for $D=2^jU$ as in Lemma~\ref{ex:04:start},
\eqref{v4shift:tail}. The locally uniform limit
multiplied by the entire $F_u$ is one by absolute
convergence on $\sigma>1$ and then by continuation. Hence
$G_u$ is holomorphic on $\sigma>11/12$ and
\begin{equation}\label{v4high:tail}
 \sum_{q_u\asymp U}|R_u(s)|^2
       \ll_{\eta,\epsilon}U^{1/6+\epsilon}(1+|\Im s|)^A
       \qquad(11/12+\eta\le\sigma\le2)
\end{equation}
for every $\epsilon>0$, including $u=1$. The second bound
in \eqref{v4shift:tail} gives subpower bounds for $F_u,G_u$
at fixed distance to the right of $11/12$.

\paragraph{Twists with zeros in the rectangle.}
Let $\mathcal E_\alpha$ consist of the $u\ne1$ on this dyad for which
$F_u$ has a zero in $\Re s\ge\alpha$, $|\Im s|\le4T$.
By the Kummer identification used in Lemma~\ref{ex:06:prime},
the primitive characters inducing $\bar\chi_u$ are distinct,
also across unit classes, with conductor norm at most $c_S U$
for a fixed $c_S$. Deleting
Euler factors introduces zeros only on $\Re s=0$.
Apply \eqref{v4shift:twistcount} with $\Phi=\psi$,
$C=2+c_S U(1+4T)^{[K:\mathbb Q]}$ and thresholds $5/6$ and
$3/4+\eta/2$, both strictly between $3/4$ and $1$. Thus
\[
 \#\mathcal E_{5/6}\ll U^{1/6+\epsilon}(1+T)^A,\qquad
 \#\mathcal E_{3/4+\eta/2}\ll U^{1/4+\epsilon}(1+T)^A .
\]

In the first set move to
$(\sigma,\omega_1,\xi_1)=(11/12+\eta,1/2+\eta,1/6+\eta)$.
On $\mathcal E_{3/4+\eta/2}\setminus\mathcal E_{5/6}$
move to $(5/6+\eta,1/2+\eta,1/4)$.
In the second move take $w,z$ first at $\Re s=2$ and move
only the segment $|\Im s|\le T$. The zero-free rectangle
permits Lemma~\ref{v4shift:buffer} for $G_u$ on the new
segment and on its joins, since $T+2\le4T$ for large $Z$.
The joins and discarded tails are negligible by
\eqref{v4high:decay}, with decay order chosen after $\tau$.
The preceding count estimates give, in the two cases respectively,
\[
 U^{-1/6-\eta}\#\mathcal E_{5/6}
    +U^{-1/4}\#\mathcal E_{3/4+\eta/2}
       \ll U^\epsilon(1+T)^A .
\]
By \eqref{v4high:power} the resulting exponents of $Z$,
up to $O(\eta+\epsilon)$ and the factor $(1+T)^A$, are
\[
 C_x(11/12-y'/2),\qquad C_x(5/6+h/12-y'/2).
\]

\paragraph{Twists without zeros in the rectangle.}
Let $\mathcal U$ denote the remaining nonprincipal parameters.
Use Lemma~\ref{v4shift:buffer} with $a=3/4+\eta/2$ and gap
$\eta/4$. Since $3T+2\le4T$ for large $Z$, it bounds $F_u,G_u$
by $O_{\eta,\epsilon}(Z^\epsilon)$ on $\sigma\ge3/4+3\eta/4$,
$|\Im s|\le3T$.
Also $P_u(s)\ll_{\eta,\epsilon}Z^\epsilon$ on
$\sigma\ge3/4+\eta$, $|\Im s|\le2T$.
Indeed Mellin invert $V_0$ against $G_u(s+v)U^v$ and move the
segment $|\Im v|\le T$ from $\Re v=2$ to $\Re v=-\eta/4$.
In fact
\[
 \widehat V_0(v)=-\frac1v\int_1^2 V_0'(y)y^v\,dy
\]
by integration by parts. Its only pole is at zero with residue
one, so the residue of the integral is $G_u(s)$.
By Mellin decay the horizontal joins and the original tails
are $O_B(Z^{-B})$ for every fixed $B>0$.

On $\sigma=1/2+\eta$ we claim
\[
 \sum_{\mathcal U}|F_u(s)|^4+\sum_{\mathcal U}|P_u(s)|^2
      \ll_{\eta,\epsilon} U^{1+\epsilon}(1+|\Im s|)^A .
\]
For $F_u$ first insert the cutoff $V_0(q_a/U^{10})$.
Moving its Mellin line to $-1$ gives the residue $F_u(s)$
and an error $O(U^{-10}U^2(1+|\Im s|)^A)$ by the functional
equation and the vertical bounds in \cite[\S2.2, (2.1)]{ERH1922},
since the conductor norm is $O(U)$ and $F_u$ is entire.

Split both cutoffs into smooth dyads $q_a\asymp D$.
For $P_u$ use \eqref{v4shift:inverse} with $D\ll U$, so that
the maximum there is $O(U)$. For $F_u$ use
\eqref{v4shift:ordinary} with the same factor twice and
$D\ll U^{10}$. These lengths are bounded on the scale $2U$.
In both cases the extra factor is
$D^{1/2-s}(q_a/D)^{1/2-s}$. The annular tests are common to all
$u$. Their fixed seminorms grow polynomially in $1+|\Im s|$
uniformly in $D$, since the rescaled cutoff arguments stay
bounded on nonempty dyads. Sum the respective
$\ell^2$ and $\ell^4$ norms with weights $D^{-\eta}$.
For bounded $U$ use the finitely many functions directly.

Interpolate on the strip from $1/2+\eta$ to $3/4+\eta$.
At $s=11/20+\eta+it$, $|t|\le T$, the interpolation fraction
is $1/5$, so
\[
 \sum_{\mathcal U}|F_u(s)|^5+\sum_{\mathcal U}|P_u(s)|^{5/2}
      \ll_{\eta,\epsilon} U^{1+\epsilon} Z^{O(\epsilon)}(1+T)^A .
\]
For the three-lines argument multiply each finite vector by
$e^{(s'-s)^2}$, with $s'$ the strip variable. The Gaussian
absorbs the polynomial bounds for $|\Im s'|>2T$. For the left
exponents $p=4,2$ put
\[
 q=5p/4,\qquad
 \zeta=4(s'-1/2-\eta-it),\qquad
 \zeta\big|_{s'=s}=1/5 .
\]
In an $\ell^{q'}$ unit dual vector replace each nonzero modulus
$a$ by $a^{q'((1-\zeta)/p'+\zeta)}$, retaining the phase.
The dual norms on the two boundaries are then one in
$\ell^{p'}$ and $\ell^1$, respectively. At $s'=s$ we recover
the original vector, proving the interpolation.

Move $2P_u-F_uP_u^2$ to $(11/20+\eta,1/2+\eta,1/2)$.
Both terms are entire in $s$. For $|t|\le T$, H\"older gives
\[
 \begin{aligned}
 \sum_{\mathcal U}|2P_u-F_uP_u^2|
 &\le 2(\#\mathcal U)^{3/5}\|P\|_{5/2}
   +\|F\|_5\|P\|_{5/2}^2\\
 &\ll U^{1+\epsilon}Z^{O(\epsilon)}(1+T)^A ,
 \end{aligned}
\]
where all norms are on $\mathcal U$. Since $d\le h+\eta$,
the term $h(1/2-1/6)+d/2$ is at most $5h/6+\eta/2$.
Thus the limiting exponent in \eqref{v4high:power} is at most
\[
 C_x(11/20+5h/6-y'/2)=C_x(11/12-y'/2).
\]
Move $F_uR_u^2$ to $(11/12+\eta,1/2+\eta,1/6+\eta)$.
In both moves take $w,z$ first at $\Re s=2$. On the strip of
the second move $R_u$ is holomorphic by \eqref{v4high:tail},
and \eqref{v4shift:tail} gives
\[
 \sum_{\mathcal U}|F_uR_u^2|
 \le \sup_{\mathcal U}|F_u|\sum_{\mathcal U}|R_u|^2
 \ll_{\eta,\epsilon} U^{1/6+\epsilon}(1+|t|)^A .
\]
Multiplication by $U^{-\xi_1}$ leaves at most
$U^\epsilon(1+|t|)^A$, giving the same limiting exponent.
For the polynomial part outside $|t|\le T$ one can use
absolute summation for $P_u$ and polynomial strip growth in
conductor and height for $F_u$, since \eqref{v4high:decay}
holds for every decay order.

The contour displacements change the limiting exponents by
$O(\eta)$ uniformly for $.13\le y'\le38/275+.000090$, since
$d\le h+\eta$ in \eqref{v4high:power}. Given the final $\epsilon$,
first take $\eta$ and the auxiliary exponents sufficiently small.
This fixes the powers of $1+T$ in the counts and the moment
bounds. Next choose $\tau$ sufficiently small for those powers,
then the order of decay in \eqref{v4high:decay} for the tails
and joins. Summing the logarithmically many dyads proves
\eqref{v4high:nonprincipalbound} with the stated uniformity.
\end{proof}

\subsection{The principal residues and Mellin inversion}
\label{v4high:principal}

By Proposition~\ref{ex:06:other} it remains to study the term
$u=1$ of \eqref{v4high:Euler}. The two zeta factors have poles
at $w=1$ and $z=1/6$. Lemma~\ref{ex:06:prime} lets us remove
the prime weights from the double residue. We first give the
Mellin argument that turns this residue into a lower bound.

\begin{auxlemma}[Mellin inversion and the zero abscissa]
\leavevmode\label{ex:06:mellin}
\resultmark{Lemma}{Mellin inversion and the zero abscissa}
Suppose $\beta_\psi>b_{\min}$ and let $H_\psi$ be bounded,
holomorphic and nonvanishing on $\Re s\ge b_{\min}$. For fixed
$H_\psi$ and $c_\psi\ne0$ put
\[
 F(Z)=\frac{c_\psi}{2\pi i}\int_{(2)}
          Z^{C_x(s)}e^{(s-5/6)^2}
          \frac{H_\psi(s)}{L_K^S(s,\psi)}\,ds \qquad (Z>0).
\]
For each $\omega'>0$ the ratio
$|F(Z)|/Z^{C_x(\beta_\psi)-\omega'}$ is unbounded as $Z\to\infty$.
\end{auxlemma}

\begin{proof}
We adapt the Mellin argument of \cite[Proposition~8.1]{ERH1922}.
Suppose $F(Z)\ll Z^{C_x(\beta_\psi)-\omega'}$ for large $Z$.
On $\Re s\ge2$ the reciprocal Euler product converges absolutely
and is bounded. Shifting the line arbitrarily far to the right
gives $F(Z)\ll_A Z^A$ at zero for every fixed $A>0$, since the
Gaussian makes the horizontal integrals tend to zero. Choose
$0<\delta<\min(\omega',\beta_\psi-b_{\min})$. Then
\[
 \mathcal F(s)=\int_0^\infty F(Z)Z^{-C_x(s)}\,\frac{dZ}{Z}
\]
is holomorphic for $\Re s>\beta_\psi-\delta$ by locally
uniform absolute convergence.

On $s=2+it$, Fourier inversion in $\log Z$ computes the
transform. Indeed the defining integral for
$e^{-C_x(2)v}F(e^v)$ is the inverse Fourier integral of
\[
 t\longmapsto c_\psi e^{(2+it-5/6)^2}
             \frac{H_\psi(2+it)}{L_K^S(2+it,\psi)} .
\]
This function is Schwartz by Cauchy's estimates on a fixed
strip about $\Re s=2$ and Gaussian decay. Thus on this line,
and then by the identity theorem,
\[
 L_K^S(s,\psi)\mathcal F(s)
       =c_\psi e^{(s-5/6)^2}H_\psi(s)
           \qquad(\Re s>\beta_\psi-\delta).
\]
Here $L_K^S(s,\psi)$ is entire by our hypothesis on $\psi$
and the holomorphy theorem for Hecke characters
\cite[Theorem~4.4.1 and \S4.5]{TateThesis}.
By definition of the supremum there is a zero in this
half-plane, whereas the right side is nonzero there.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{v4high:comparison}]
Assume $\Delta>0$. Use the two residue contours in the proof
given by OpenAI \cite[Lemma~10.5, (10.17)--(10.19)]{Q}.
Lemma~\ref{ex:06:euler} justifies the use of the third region
of \eqref{v4high:corners} for the local factors here. For $u=1$ in
\eqref{v4high:Euler}, with the replacement
\eqref{v4high:product}, $L_K^S(w,\chi_1)=\zeta_K^S(w)$. Choose
\[
 0<\eta_0<\min\left\{\frac{\Delta}4,\,
       \frac{y'-J\kappa}{40(1+h)},\,\frac h{1200},\,\frac{\kappa}{80}\right\}.
\]
Omit the last entry when $J=0$.
First move the three lines to
$(\beta_\psi+\eta_0,1+\eta_0,1/6+\eta_0)$.

For fixed $\eta_0$ the half-plane $\Re s\ge\beta_\psi+\eta_0$
lies a positive distance inside the zero-free half-plane.
Use Lemma~\ref{ex:02:disk} with the logarithm chosen as in
Lemma~\ref{ex:06:prime}. This gives
$1/L_K^S(s,\psi)\ll_{\eta_0,\epsilon}(3+|\Im s|)^\epsilon$
on the shifted half-plane. Together with the decay of
\eqref{v4high:kernel} and the polynomial strip bounds for the
zeta factors away from their poles \cite[\S2.2]{ERH1922},
this justifies the horizontal limits.

Move $w$ to $19/20$, then $z$ to $33/200$ in the residue at
$w=1$. By \eqref{v4high:principalmark} the resulting integrals
are $O(Z^{C_x(\beta_\psi)-\Omega_i}\log^J(2Z))$, respectively, with
\[
 \begin{aligned}
 \Omega_1&=(y'-J\kappa)/20-(1+h)\eta_0>(y'-J\kappa)/40,\\
 \Omega_2&=h/600-\eta_0>h/1200 .
 \end{aligned}
\]
In the double residue replace $H_1^{\mathcal P}$ by $H_1$ on
$\Re s=\beta_\psi+\eta_0$. For $J>0$ the error is
\[
  O(Z^{C_x(\beta_\psi)-\kappa/40+\eta_0}),\qquad
        \kappa/40-\eta_0>\kappa/80 .
\]
For $J=0$ the replacement is exact. The remaining factors are
\[
 H_\psi(s)=H_1(s,1,1/6),\qquad
 c_\psi=\frac16\left(\operatorname*{Res}_{w=1}\zeta_K^S(w)\right)^2
               \mathcal M(1/6)\widehat W_1(1)\ne0 .
\]

Here $W_1$ is the positive norm test of \eqref{v4ref:raw}, separate
from $W_1^{\rm pr}$ when $J>0$. The factor $1/6$ comes from
$\zeta_K^S(6z)$. Lemma~\ref{ex:06:euler} gives the asserted
properties of $H_\psi$. Return $s$ to the line $2$ in the main
term. Proposition~\ref{ex:06:other} with $\epsilon=\Delta/2$
now proves \eqref{v4high:main} for any
\begin{equation}\label{v4high:saving}
 0<\omega<\min\left\{\frac{\Delta}{2},\,
     \frac{y'-J\kappa}{40},\ \frac h{1200},\ \frac{\kappa}{80}\right\},
\end{equation}
again omitting the last entry when $J=0$.

For a common positive lower bound on $\Delta,y'-J\kappa$
and, if $J>0$, on $\kappa$, we can choose $\eta_0$,
$\epsilon$ and $\omega$ using that
lower bound throughout. All principal contours then stay at
fixed distance from the singularities except for the two
specified crossings. The local majorants in the third region
and the vertical decay give common constants for the fixed
tests. When $J\kappa$ approaches $y'$ we apply the comparison
for each fixed strict inequality before passing to the limit.

Write $F(Z)$ for the principal integral in \eqref{v4high:main},
including its constant. If \eqref{v4high:force} fails for all
large $Z$, then \eqref{v4high:boundary} gives
\[
 \begin{aligned}
 F(Z)&\ll Z^{.27+\Delta/2-y'/2}+Z^{C_x(\beta_\psi)-\omega}\\
     &\ll Z^{C_x(\beta_\psi)-\omega'},\qquad
        \omega'=\min\{\Delta/2,\omega\}>0 .
 \end{aligned}
\]
Since $\beta_\psi>b(y')>b_{\min}$, this contradicts
Lemma~\ref{ex:06:mellin}. The transform in that lemma involves
only the unmarked principal integral. Thus the variation of the
prime supports with $Z$ requires no differentiation.
\end{proof}

\section{Common sextic twists and a preliminary zero-free half-plane}
\label{v4tail:sec}

Proposition~\ref{ex:05:reduction} reduces the estimate of the
reflected sum to sums over sixth-power-free ideals $d_*$.
The ordinary Hecke functional equation in $d_*$ gives two
Dirichlet polynomials with a common sextic twist. We estimate their
product by the moments of Section~\ref{sec:shifts}. With no marked
primes the resulting upper bound, together with
Proposition~\ref{v4high:comparison}, gives the zero-free
half-plane of Proposition~\ref{prop:v4prelim}.

\subsection{The sum after the second cubic transformation}

We express the sum \eqref{v4ref:dual} of Section~\ref{v4ref:second}
in a form suitable for
summation over $d_*$. In particular we need both the dependence
of its conductor on the primes of $R$ and the position of the
marked divisors of \eqref{v4ref:marks}.

Let $K\supset\mu_{12}$ and use the conventions of
Section~\ref{v4ref:initial}. For an exterior ideal $a$ put
$q_a=\N a$. We use the prescribed generators and extend each
residue symbol by zero on nonunits. In the notation of
\eqref{v4ref:scales} we have
\begin{equation}\label{v4tail:scales}
 \begin{gathered}
 x=14/25,\qquad .13\le y'\le 38/275+.000090,\qquad
 v'=2(x+y')-1,\\
 D'=5x+6y'-3,\qquad X'=2D'-v',\qquad p'=y'+X'-D'.
 \end{gathered}
\end{equation}

We call the limiting logarithm to base $Z$ of a dyadic scale its
\emph{length}. All lengths are bounded. The notation $\preceq$
allows a factor $Z^\eps$ for each fixed $\eps>0$ and finitely
many seminorms of the smooth weights. Inequalities between lengths
hold on arbitrary convergent subsequences.

Equivalently one may
enlarge the ranges by an arbitrarily small fixed power of $Z$,
take the upper limit and then let the exponent of this power
tend to zero. We allow a fixed number $J\ge0$ of marked prime
divisors. Constants and derivative orders may depend on $J$,
the prime length $\kappa>0$ and the original test functions.

Write $b_{\rm tot}=b_R\mathfrak b$, where
$b_R=\prod_{\p\mid R}\p^{k_\p}$ and $\mathfrak b$ varies over
squarefree ideals prime to $R$. The marked divisors occur with
the weights
\[
 \mathcal P_j(a)=\sum_{\p\mid a}(\log q_\p)
                          W_j^{\rm pr}(q_\p/Z^\kappa),\qquad
 \mathcal P(a)=\prod_{j=1}^J\mathcal P_j(a)
\]
with smooth $W_j^{\rm pr}$ on disjoint compact subintervals of
$(1,2)$, as in \eqref{v4ref:marks}. The estimates here allow
$J\kappa\le y'$. For comparison with \eqref{v4high:force} take
$J\kappa<y'$ and $\widehat W_j^{\rm pr}(0)=1$, keeping the norm
weight $W_1$ of \eqref{v4ref:raw} separate.

A prime dividing the argument occurs only once in the corresponding
sum. By Lemmas~\ref{ex:05:pair} and~\ref{ex:05:completion} the
local pairings and changes of variables preserve $k_\p$.
Thus $\mathcal P(b_{\rm tot})$ remains in the $\mathfrak b$
sum through both theta identities, by \eqref{v4ref:fold}.
For ideals $a$ of polynomial norm the inequality
$\sum_{\p\mid a}\log q_\p\le\log q_a$ gives
$\mathcal P(a)\ll(1+\log Z)^J$.

Use Proposition~\ref{ex:05:reduction} with the lengths of
\eqref{v4ref:lengths}. We record the separated form of
\eqref{v4ref:dual} and its dependence on the primes of $R$
from \eqref{v4ref:powers}, \eqref{v4ref:digitcost},
\eqref{v4ref:kernel} and \eqref{v4ref:cut}. At $\p\mid R$ write
$k,\ell,w,H,P,S$ for the local parameters and $q_\p^{-H}$ for
the bound on the first scalar. Put $t_{\rm loc}=2P+S\bmod6$.
Here $S$ is an integer. In characters and Euler products $S$
continues to denote the fixed set of places.

For local numbers $a_\p$ write
\[
        [a]=\lim\sum_{\p\mid R}a_\p\log_Z q_\p .
\]
If $B,C,D$ are the initial dyadic scales and their lengths
are $b_0,c_0,d_0$, respectively, then
\begin{equation}\label{v4tail:initial}
 \begin{aligned}
 b_0&=y'-[k],& c_0&=v'-[\ell]-\delta_C,\\
 d_0&=D'-[w]-3\delta_C-\delta_D,& \delta_C,\delta_D&\ge0 .
 \end{aligned}
\end{equation}

By \eqref{v4ref:fixed} we have $w,H\ge1$.
For $d_0\le .54$, Lemma~\ref{ex:05:short} gives
$\sqrt D+B+\sqrt{BC}\preceq Z^{.27}$, since $y'+v'<.54$.
We may therefore assume $d_0\ge.54$.

Let $f\mid R$ be the product of the primes of $R$ active in the
second theta identity and let $a_f$ be the ideal supported on
$f$ in \eqref{v4ref:digitcost}. Write
$K_\p=\ord_\p a_f-2$ on $f$ and $K_\p=0$ on $R/f$. At an
inactive prime of $R$ we have $t_{\rm loc}=0$. Put
\[
 X_0=D^2q_f^2/C,\quad \phi=\lim\log_Z q_f,\quad
 x'_0=\lim\log_Z X_0,\quad x'=\lim\log_Z X,
\]
where $X$ is the dyadic scale of $q_{c'n'^3}$ after transformation.

\begin{auxlemma}[Separation after the second cubic transformation]\leavevmode\label{ex:07:separation}
\resultmark{Lemma}{Separation after the second cubic transformation}
Fix $B,C,D$ as in \eqref{v4tail:initial} with $d_0\ge.54$,
the choices at $R$ and the ideals $f,a_f$. Keep the majorant
$\beta_f(a_f)\prod_{\p\mid R}q_\p^{-H}$ outside the sum.
At scale $X$ the separated sums have the following form, with
independent smooth factors in $q_{d_*}/D$ and $q_{\mathfrak b}/B$
understood. The test $V_X$ is common to all $d_*$, and no
additional condition is imposed on the powerful part of $d_*$.
\begin{equation}\label{v4tail:dual}
 \begin{aligned}
 &\sum_{\substack{d_*\ {\rm sixth\ power\ free}\\(d_*,R)=1}}
 \frac{\zeta(d_*)\xi_1(d_*)}{\sqrt{q_{d_*}}}
 \sum_{\substack{\mathfrak b\ {\rm sf}\\(\mathfrak b,R)=1}}
 \frac{\gamma_1(\mathfrak b)\rho(\mathfrak b)\xi_2(\mathfrak b)}
      {\sqrt{q_{\mathfrak b}}}
 \mathcal P(b_R\mathfrak b)\overline{\chi_{d_*}(\mathfrak b)}
 \,\mathcal T_X(d_*),\\
 &\mathcal T_X(d_*)=
 \sum_{\substack{c'\ {\rm sf},\,n'\\(c'n',f)=1}}
 \frac{\gamma_2(c')\bar\theta(c'n'^3)\xi_3(c'n'^3)}
      {\sqrt{q_{c'}}q_{n'}}
 \chi_{c'n'^3}(d_*)\,V_X(q_{c'n'^3}/X).
 \end{aligned}
\end{equation}

At $\p\mid R$ the exterior exponents of $\xi_1,\xi_2,\xi_3$
are $P+K_\p,S,4K_\p-t_{\rm loc}$, respectively. The last twist
is identically one at $R/f$, even on nonunits. Before absorbing
separate finite twists unramified outside $S$ we have
$\zeta=\bar\rho\gamma_3\theta^2$, with the quadratic Gauss
factors $\gamma_3$ extended multiplicatively from the primes.
At a place where $L$ has angular weight $l\ne0$, the weights of
$\rho,\theta,\zeta$ are $2l,5l,8l$, respectively.

For the retained ranges we have the following bounds.
The minimum bounds the kernel and each fixed logarithmic
derivative up to a constant depending on $A\ge1$, the order
and finitely many original seminorms.
\begin{equation}\label{v4tail:kernel}
 \begin{gathered}
 [1]\le[w]\le D'-.54<.090,\qquad d_0+\phi\le D'<.630,\\
 x'_0=2d_0+2\phi-c_0\ge1.08-v'>.683,\qquad
 x'\le2d_0-c_0-[K_\p],\\
 \min\big\{(Xq_{a_f}/X_0)^{1/4},(Xq_{a_f}/X_0)^{-A}\big\},
 \qquad
 \sum_{a_f}\beta_f(a_f) q_{a_f}^{\theta_0}
                 \preceq q_f^{\theta_0}\quad(\theta_0=0,1/4).
 \end{gathered}
\end{equation}
\end{auxlemma}
\begin{proof}
The powers of the symbols are given by \eqref{v4ref:powers}.
The congruence
$3(4K_\p-t_{\rm loc})\equiv3(2K_\p-t_{\rm loc})\pmod6$
allows us to evaluate the last twist on $c'n'^3$.
The characters are those of \eqref{v4ref:dual}, with
$\mathfrak b$ in place of $b$. Their angular weights follow
from \eqref{v4ref:rho}, \eqref{v4ref:theta2} and \eqref{v4ref:zeta}.

For $H_*=\prod_{\p^m\parallel d_*}\p^{2m-2}$ the argument of the
transformed test is
\[
 \frac{(C/q_{H_*})q_{a_f}q_{c'n'^3}}
      {q_{\operatorname{rad}(d_*)}^2q_f^2}
    =\frac{Cq_{a_f}q_{c'n'^3}}{q_{d_*}^2q_f^2}.
\]
Lemma~\ref{ex:05:cubic} applies for every $C/q_{H_*}>0$.
Hence the test depends on $d_*$ only through its norm.
Fourier inversion in $\log(q_{d_*}/D)$ and $\log(q_{c'n'^3}/X)$
as in \eqref{v4ref:kernel} gives \eqref{v4tail:dual} and the
indicated majorant, retaining $c'n'^3$ as a single argument of
$V_X$.

Since $\phi\le[1]\le[w]$, the first line of \eqref{v4tail:kernel}
follows from \eqref{v4tail:initial} and \eqref{v4ref:window}.
For the second, use $\lim\log_Z q_{a_f}=[K_\p]+2\phi$ to get
\[
 \lim\log_Z(Xq_{a_f}/X_0)=x'-2d_0+c_0+[K_\p].
\]
A strictly positive limit gives arbitrary power decay by
\eqref{v4ref:cut}, permitting absolute summation over $c',n'$
and $a_f$ in the omitted ranges.

Finally, fixing $f$ in the calculation of \eqref{v4ref:digitcost},
at each $\p\mid f$ with $q=q_\p$ the sum over $\ord_\p a_f$
of the local majorants weighted by $q^{\theta_0\ord_\p a_f}$
is at most
\[
 1+\frac{q^{\theta_0}+q^{-1/2+3\theta_0}}{1-q^{-1+3\theta_0}}
                 \ll q^{\theta_0}.
\]
The product of local constants and the number of divisors
$f\mid R$ are $Z^{o(1)}$ by the divisor bound.
\end{proof}

\paragraph{Separation of the smooth weights.}
At every subsequent separation we divide the individual norms
into smooth annuli. When using rapid decay in a product or a
quotient of norms, we retain or omit entire products of these
annuli. On each such product write the weight as a function of the
logarithms of the individual normalized norms, using a smooth
cutoff on a slightly larger box. If its derivatives through order
$N$ are bounded by $M_N$, its Fourier transform is
$O_N(M_N(1+\|\mathbf t\|)^{-N})$.

Each fixed seminorm of a separated weight grows at most
polynomially in $1+\|\mathbf t\|$. Take $N$ larger than the
sum of the polynomial degrees plus the dimension plus two,
increasing the orders of the original seminorms accordingly.
The resulting majorants are integrable. In particular we may
divide each separated weight by the maximum of one and its
required seminorm, including that factor in the majorant.
For a prime sum keep the original multiplier $W_j^{\rm pr}$.

We separate the class conditions on the prescribed generators
by finite character orthogonality. All these operations precede
estimation by nonnegative sums over the twisting ideals.
Different factors may have different scales and smooth weights.
For each factor these are common to all twists in the given
dyadic range.

\subsection{Two ranges estimated by the large sieve}

When $X$ is small relative to $X_0/q_{a_f}$, the factor of
exponent $1/4$ in \eqref{v4tail:kernel} suffices in combination
with the sieves of \eqref{v4ref:sieves}. A further application of
the cubic transformation allows us to use these sieves also for
large sixth powers in the M\"obius expansion of the condition
on $d_*$. We apply Lemma~\ref{ex:05:cubic} to the full
$\mathcal T_X(d_*)$ of \eqref{v4tail:dual} before separating
$c'$ and $n'$ in this second case.

For $q_c\asymp N$ and $|\alpha_c|\preceq1$ the two estimates are
\begin{equation}\label{v4tail:sieves}
 \begin{aligned}
 \sum_{q_d\asymp M}
  \left|\sum_c^*\frac{\alpha_c\chi_d(c)}{\sqrt{q_c}}\right|^2
     &\preceq M+N\sqrt M,\\
 \sum_{q_d\asymp M}^*
  \left|\sum_c^*\frac{\alpha_c\chi_d(c)^3}{\sqrt{q_c}}\right|^2
     &\preceq M+N .
 \end{aligned}
\end{equation}

Stars indicate squarefree ideals. These estimates are
\eqref{v4ref:sieves} from the proof of Lemma~\ref{ex:05:short}.
The first sum includes all $d$. Indeed distinct squarefree
indices give a nonprincipal finite-order
character in $d$ of conductor $\ll N^2$, with additional zeros
at the primes of the two indices. Finite-order ERH
\cite[Corollary~1.2]{E} and \cite[\S2.2, (2.1)--(2.2)]{ERH1922}
give $\preceq\sqrt M$ for each smooth off-diagonal sum.
The second bound is the quadratic large sieve
\cite[Definition~1 and Theorem~1.1]{GL} in the form
\eqref{v4norm:quadratic} for the prescribed generators
\cite[Theorem~A.1, p.~113]{ERH1922}.
Both inequalities allow conjugation of the symbol and restriction
of the outer sum to an arbitrary subset.

\begin{lemma}[The two short ranges]\leavevmode\label{v4tail:cut}
\resultmark{Lemma}{The two short ranges}
The contribution with $x'\le .33$ has exponent at most $.257$.
For $x'>.33$ extend the $d_*$ sum in \eqref{v4tail:dual} to
all ideals prime to $R$ and insert $\sum_{g^6\mid d_*}\mu(g)$.
Multiplying the latter sum by a smooth function of $q_g/Z^{.02}$
equal to one up to one and zero from two onwards changes the
sum by a term of exponent at most $.260$.
\end{lemma}
\begin{proof}
Use the separation of Lemma~\ref{ex:07:separation}.

For $x'\le .33$ fix $n'$ and apply the first inequality of
\eqref{v4tail:sieves} to the sums over $\mathfrak b$ and $c'$.
The symbol from $n'^3$ is a bounded factor depending on $d_*$.
Summation over $n'$ is harmonic. Since $2b_0<d_0$,
Cauchy--Schwarz bounds the two sums together with the
$d_*$ sum, apart from the kernel and fixed factors, by
\[
 D^{-1/2}(D+B\sqrt D)^{1/2}(D+X\sqrt D)^{1/2}
 \preceq \sqrt D+D^{1/4}\sqrt X .
\]
For the kernel use \eqref{v4tail:kernel} with $\theta_0=1/4$,
so that
\[
 \sum_{a_f}\beta_f(a_f)(Xq_{a_f}/X_0)^{1/4}
 \preceq (Xq_f/X_0)^{1/4}
 \preceq Z^{(x'-.683+.090)/4}.
\]
This gives an upper exponent of
\[
 \max(d_0/2,d_0/4+x'/2)+(x'-.683+.090)/4<.257 .
\]
The fixed-prime weights have sum $\preceq1$ by the argument
preceding Proposition~\ref{v4tail:reduction}.

For $x'>.33$ the extension in $d_*$ retains all zeros of the
characters in \eqref{v4tail:dual}. By Lemma~\ref{ex:07:separation}
there is no separate restriction on its powerful part.
In a dyadic range omitted by the cutoff write
\[
 q_g=Z^{G+o(1)},\quad G\ge .02,\qquad d_*=d_1 H_0,\qquad
 q_{H_0}=Z^{h+o(1)},\quad h\ge6G ,
\]
where $H_0$ is the full powerful part and $d_1$ is squarefree,
coprime to $H_0$. With $g$ squarefree, write
$H_0=g^6 H_g H_\perp$, where $H_g\mid g^\infty$ and
$H_\perp$ is powerful and prime to $g$. We have
\[
 \sum_{\substack{H_0\ {\rm powerful}\\ g^6\mid H_0,\ q_{H_0}\ll D}}
       q_{H_0}^{-1/2}\preceq q_g^{-3},\qquad
 \sum_{g\ {\rm on\ dyad}}q_g^{-3}\preceq Z^{-2G},\qquad
 q_{\operatorname{rad}(H_0)}\le q_{H_0}^{1/2}/q_g^2 .
\]

Indeed summation over $H_g$ gives at most
$\prod_{\p\mid g}(1-q_\p^{-1/2})^{-1}\preceq1$, and writing
$H_\perp=a^2b^3$ with $b$ squarefree leaves a harmonic sum
in $a$. The last inequality follows from the lower bounds
six and two for the valuations of $H_0$ on and off $g$,
respectively, at primes of $H_0$.

With $g,H_0$ fixed, apply Lemma~\ref{ex:05:cubic}
to $\mathcal T_X(d_1H_0)$ for each squarefree $d_1$, before
separating $c'$ and $n'$. For
$r_3=\prod_{\p\mid f}\p^{j_\p}$ with
$j_\p\equiv4K_\p-t_{\rm loc}\pmod6$, $0\le j_\p\le5$, the
corresponding data with $d_1$ varying in
\cite[Theorem~3.5]{HuQRH} are
\[
 m=d_1H_0r_3,\qquad d=d_1,\qquad h_{\rm Hu}=H_0r_3,\qquad
 r_{\rm Hu}=f,\qquad \mathcal Q=\varnothing .
\]

We have $(d_1,H_0f)=1$. The omitted primes of $f$ may divide
$H_0r_3$. A prime dividing the fixed factor to an exponent
divisible by six still imposes its original coprimality
condition. The character $\bar\theta$, up to finite twist,
has angular component $-5l\ne0$, and all marked divisors are
in the $\mathfrak b$ sum.

Write $K_\p^*,u_\p^*$ for the local exponents in this
application. By \eqref{v4ref:digits} each $\p\mid d_1$ is active,
with
\[
 J_\p=1,\qquad K_\p^*=-2,\qquad u_\p^*=1,\qquad
 D_\p=g_{-3}g_1,\qquad |D_\p|=1.
\]
Let $f_1$ be the product of the active primes outside $d_1$.
Then $f_1\mid\operatorname{rad}(H_0)f$. Put
$a_{f_1}=\prod_{\p\mid f_1}\p^{K_\p^*+2}$.
For the new spherical index $c''n''^3$ we have
$(c''n'',d_1f_1)=1$. By \eqref{v4ref:theta} the argument
of the kernel is
\[
 \frac{Xq_{a_{f_1}}q_{c''}q_{n''}^3}{q_{d_1}^2q_{f_1}^2}.
\]

Put $D_1=D/q_{H_0}$ and take $q_{c''}\asymp C''$,
$q_{n''}\asymp N''$. By \eqref{v4ref:profile} we may retain
only the ranges with
$Xq_{a_{f_1}}C''(N'')^3\preceq D_1^2q_{f_1}^2$.
Indeed the absolute summation used for \eqref{v4ref:cut}
applies here with the sum of the local majorants over $f_1,a_{f_1}$
bounded by $Z^{o(1)}$, as in \eqref{v4tail:kernel} at
$\theta_0=0$. In particular
\[
 C''\preceq D_1^2 q_{\operatorname{rad}(H_0)}^2 q_f^2/X
       \preceq Z^{2d_0+2\phi-h-4G-x'} .
\]
If the upper bound is below one by a fixed power of $Z$,
the sum is negligible.

Separate this kernel by Fourier inversion in the logarithms of
$q_{d_1}/D_1,q_{c''}/C'',q_{n''}/N''$, using the derivative
bounds of \eqref{v4ref:profile}. After separation of the finite
class conditions the only factor coupling $d_1$ to $c'',n''$
is $\chi_{d_1}(c''n'')^3$, extended by zero on nonunits.
Indeed for $\p'\nmid d_1 f_1$ put $a=\ord_{\p'}(c''n''^3)$.
The exponent in \eqref{v4ref:theta} against $\p\mid d_1$ is
\[
 u_\p^*a+2aK_\p^*=a-4a\equiv3a
       \equiv3\ord_{\p'}(c''n'')\pmod6,
\]
in agreement with \cite[(3.27)--(3.28)]{HuQRH}.
For each $n''$ include its symbol in the weight of $d_1$ and
sum harmonically over $n''$. The $\mathfrak b$ sum contains
$\overline{\chi_{d_1}(\mathfrak b)}$.
Hence \eqref{v4tail:sieves} gives, apart from the first kernel,
the local factors of the transformation and the $H_0$ weight,
the bound
\[
 D_1^{-1/2}\sqrt{D_1+B\sqrt{D_1}}\sqrt{D_1+C''}
 \ll (1+\sqrt B D_1^{-1/4})(\sqrt{D_1}+\sqrt{C''}).
\]

Use the bound one for the first kernel in the term
$\sqrt{D_1}$ and the quarter power in the term $\sqrt{C''}$.
After summation over $g,H_0$ the upper exponent is
\[
 \max\left\{\frac{d_0-h}{2}-2G,\ 
 d_0+\phi-\frac h2-4G-\frac{x'}2+\frac{x'-.683+.090}{4}\right\}
 +\left(\frac{y'}2-\frac{d_0-h}{4}\right)_+ .
\]

Each branch decreases in $h$ even with the positive part.
At $h=.12$ that part vanishes by $2y'<.54-.12$.
Now use $G\ge.02$, $x'\ge.33$ and $d_0+\phi\le D'<.630$.
The two branches are bounded above by
\[
 \frac{.630-.12}{2}-.04=.215,\qquad
 .630-.06-.08-\frac{.33}{2}
       +\frac{.33-.683+.090}{4}=.25925<.260 .
\]
\end{proof}

\subsection{The primitive character in the ordinary functional equation}

To use the equation of Section~\ref{sec:notation}, we determine
the primitive character in the $d_*$ sum after the truncation of
Lemma~\ref{v4tail:cut}. Even at primes where the character is
unramified, the original residue symbols may exclude multiples
of the prime.

For a retained squarefree $g$ put $d_*=g^6d_2$. The factor
depending on $g$ is
\begin{equation}\label{v4tail:gweight}
        \mu(g)\zeta^6(g)q_g^{-3}\one_{(g,R\mathfrak b c'n')=1}.
\end{equation}
There is no condition at $g$ on $d_2$ or on the dual ideal
introduced below. The symbol of $g^6$ equals one on units,
and $g^6$ is trivial in the finite group of generator
classes modulo sixth powers.

At $\p\mid R$ write $c=\ord_\p c'$ and $n=\ord_\p n'$.
Here $c=0,1$ and both exponents vanish on $f$. Put
\begin{equation}\label{v4tail:conductorR}
 \alpha\equiv P+K_\p+c+3n\pmod6,\qquad
 \epsilon_\p=\one_{\alpha\ne0},\quad
 0\le h_\p\le1-\epsilon_\p,\qquad
 t_R=\prod_{\p\mid R}\p^{\epsilon_\p},\quad
 h_R=\prod_{\p\mid R}\p^{h_\p}.
\end{equation}
Take the least residue for $\alpha$. The exponent $h_\p$
arises from M\"obius inversion at the unramified primes
excluded by $R$.

Let $\mathfrak c,n_1$ be the parts of $c',n'$ prime to $R$.
Write $n_1=r_0s_1^2$ with $r_0$ squarefree, allowing
$(r_0,s_1)>1$. At $\p\nmid R$ the exponent on $d_2$ is
\[
 e=-i+j+3k\bmod6,\qquad
 (i,j,k)=(\one_{\p\mid\mathfrak b},\one_{\p\mid\mathfrak c},
                           \one_{\p\mid r_0}).
\]
The notation $(i,j,k)$ is local to this calculation. Write
\[
 \mathfrak b=b'_0b'_1,\qquad \mathfrak c=c'_0c'_1
\]
with $b'_0,c'_0$ the products of the types $100,010$.
The ramified product off $R$ is $b'_0c'_0r_0$.
The unramified primes off $R$ excluded by the residue symbols
are those of type $110$, with product $P_{11}$, and the primes
of $s_1$ outside $\mathfrak b\mathfrak c r_0$.
M\"obius inversion therefore gives
\begin{equation}\label{v4tail:ordinary}
 \begin{gathered}
 d_2=h_Rh_0h_1d_3,\quad h_0\mid P_{11},\quad
 h_1\mid\operatorname{rad}(s_1),\quad
 (h_1,\mathfrak b\mathfrak c r_0)=1,\quad s_1=h_1s_0,\\
 t=t_R b'_0c'_0r_0,\qquad D_3=D/(q_g^6q_{h_Rh_0h_1}).
 \end{gathered}
\end{equation}

At each unramified excluded prime the identity
$\one_{\p\nmid d_2}=1-\one_{\p\mid d_2}$ gives one of the
divisors in \eqref{v4tail:ordinary}. With
$h'=h_Rh_0h_1$ these terms have scalar
$\mu(h')\lambda(h')/\sqrt{q_{h'}}$ in the normalized sum,
where the primitive character on $d_3$ away from $S$ is
\[
 \lambda=\zeta\prod_{\p\mid t}\chi_\p^{e_\p},
       \qquad e_\p=\alpha\quad(\p\mid t_R).
\]
Here $\lambda(h')$ is evaluated with this primitive character,
since $(t,h')=1$. There is no further exclusion at $h'$ on
$d_3$. Each $\chi_\p^{e_\p}$ in the product is nontrivial
modulo $\p$ and trivial on principal units. Thus the exterior
conductor of $\lambda$ is exactly $t$.
It has a nonzero angular component $8l$.

\begin{lemma}[The primitive functional equation]\leavevmode\label{v4tail:shift}
\resultmark{Lemma}{The primitive functional equation}
For $a=1/3$ or $a=5/12$, the functional equation expresses the
normalized $d_3$ sum, up to a negligible error, as a finite
sum over dyadic ranges with coefficients
$\bar\lambda(d')/\sqrt{q_{d'}}$. Apart from the factors at
$S$ the phase is
\begin{equation}\label{v4tail:phase}
 \zeta(t)\prod_{\p\mid t}\gamma_{e_\p}(\p)
    \prod_{\substack{\p<\mathfrak q\\ \p,\mathfrak q\mid t}}
           \chi_\p(\mathfrak q)^{e_\p+e_{\mathfrak q}} .
\end{equation}

On every retained range
$\lambda_0=-\lim\log_Z(D_3 q_{d'}/q_t)\ge0$, and the
normalized kernel is $\preceq Z^{-a\lambda_0}$.
\end{lemma}
\begin{proof}
Use Tate's functional equation
\cite[Theorems~2.4.1, 4.4.1 and \S4.5]{TateThesis}
with the Fourier sign of \eqref{v4norm:finite}. The ideal $t$
in \eqref{v4tail:ordinary} is squarefree and $\zeta$ is
unramified outside $S$, so Lemma~\ref{ex:02:phase} applies
with $j_\p=e_\p$. At $\p\mid t$, including $\p\mid t_R$, the
local unit character is $\chi_\p^{-e_\p}$. The Hilbert symbol
of the allowed uniformizer with itself is one since $-1$ is a
sixth power. Thus
\[
 \lambda_\p(\p)=\zeta(\p)
       \prod_{\mathfrak q\mid t,\ \mathfrak q\ne\p}
                        \chi_{\mathfrak q}(\p)^{e_{\mathfrak q}} .
\]

Only $\p^{-1}\mathcal O_\p^\times$ contributes to the local
Tate integral. For $v\in\mathcal O$ the local additive
character at $-v/\p$ equals $e_S(v/\p)$. The local multiplier
at $1/2+z$ and its reciprocal are, respectively,
\[
 \lambda_\p(\p)^{-1}q_\p^z\gamma_{-e_\p}(\p),\qquad
 \lambda_\p(\p)q_\p^{-z}\gamma_{e_\p}(\p).
\]
Multiplication and reciprocity give \eqref{v4tail:phase}
and $q_t^{-z}$. The Kummer character at $S$ depends only on
the class of $\prod_{\p\mid t}\p^{e_\p}$, so a finite
character expansion separates these factors.

For a smooth annular test $V_D$ the normalized sum equals
\[
 \frac{1}{2\pi i}\int_{(1)}
      \widehat V_D(z)D_3^z L^S(1/2+z,\lambda)\,dz .
\]
The nonzero angular component excludes poles. Move to a line
$\Real z<-1/2$, using rapid Mellin decay and polynomial strip
growth of $L^S$ at fixed data. By \eqref{v4norm:ordinary} the
integrand there is
\[
 \widehat V_D(z)\,\varepsilon_t
 \prod_{v\in S}\Gamma_v(1/2+z,\lambda_v)^{-1}
 \sum_{d'}\frac{\bar\lambda(d')}{\sqrt{q_{d'}}}
                    (D_3q_{d'}/q_t)^z ,
\]
where $\varepsilon_t$ denotes \eqref{v4tail:phase}. This
series converges absolutely on the new line.
Retain entire products of dyadic ranges for the factors in
this ratio, including $g$, when the ratio is $\ll Z^\eps$.
On the other ranges move farther left, keeping two additional
powers of decay for absolute summation over $d'$. All other
variables have polynomial total mass.

On each retained range move back to $\Real z=a$.
The gamma numerators at $1/2-z$ have real arguments at least
$1/2-a\ge1/12$, reciprocal gamma factors are entire and the
ratios have polynomial strip growth by Stirling's formula.
At an unramified finite place in $S$ the quotient of deletion
polynomials has denominator of modulus at least
$1-q_\p^{-(1/2-a)}$. The remaining fixed conductor powers
are bounded on the strip. Letting $\eps$ tend to zero gives
the assertion about $\lambda_0$.

For $q_g\asymp Y_g$ the factor $Y_g^{-6z}$ is already included
in the dyadic scale. Only $(q_g/Y_g)^{-6z}$ remains in the
normalized test. Every fixed derivative is bounded by a
polynomial in $1+|\im z|$, which the rapid decay of the
original Mellin transform absorbs.
\end{proof}

\subsection{The common sextic twist and the coprimality conditions}

We combine the phase \eqref{v4tail:phase} with the Gauss factors
in \eqref{v4tail:dual}. The two resulting characters are of the
form needed for Lemma~\ref{v4shift:base} once we have separated
the common twisting ideal from the remaining coprimality
conditions. We compute the two exponents from
\eqref{v4ref:crt}, \eqref{v4tail:ordinary} and
\eqref{v4tail:phase}, retaining every coprimality condition
even where the resulting exponent is zero modulo six.

The cross exponent in $\gamma_j(ab)$ for coprime squarefree
$a,b$ is $2j$, by \eqref{v4ref:crt}. At primes of $b'_0$
and $c'_0$ the respective Gauss products are given by the
identities of Section~\ref{sec:notation}, with the character
of \cite[Proposition~3.1(iv), (3.3)]{HuQRH} and the
normalizations of \cite[\S4.1]{ERH1922}.
\[
 \gamma_1(\p)\gamma_5(\p)=1,\qquad
 \gamma_2(\p)\gamma_1(\p)=-\Lambda(\p)G_{\rm fin}(\p).
\]
Within $b'_0$ and $c'_0$ the exponents are $2-2$ and $4+2$,
respectively. The exponent between $b'_0$ and $c'_0$ is zero
modulo six.

For the five types other than $000,100,010$, the
exponents against $b'_0,c'_0$ before including $h_0h_1$ are
\[
 2i+(e-1)\one_{e\ne0},\qquad 4j+(e+1)\one_{e\ne0}.
\]
In fact the first exponent is $i+j+2k$ modulo six and the
second is its negative, as the following congruences show.
\[
 \begin{array}{c|ccccc}
 (i,j,k)&001&110&101&011&111\\ \hline
 e=-i+j+3k&3&0&2&4&3\\
 2i+(e-1)\one_{e\ne0}&2&2&3&3&4\\
 4j+(e+1)\one_{e\ne0}&4&4&3&3&2
 \end{array}\pmod6 .
\]
The factor $\lambda(h_0h_1)$ contributes $(-1,1)$,
and $\bar\lambda(d')$ contributes $(1,-1)$ times its
valuations. Thus the powers against $b'_0$ are those of
$d'b'_1c'_1r_0^2/(h_0h_1)$ modulo six, with the opposite
powers against $c'_0$. Replacing $h_1^{-1}$ by $h_1^5$ on units
and using $n_1=r_0 h_1^2s_0^2$, we get the ideal $u$ and
the normalization
\begin{equation}\label{v4tail:row}
 u=d'b'_1c'_1r_0^2h_1^5/h_0,\qquad
 \frac{1}{q_{n_1}\sqrt{q_{d'b'_1c'_1h_0h_1}}}
       =\frac{1}{\sqrt{q_u}\,q_{h_0}q_{s_0}^2}.
\end{equation}

Since $h_0\mid(b'_1,c'_1)$, all primes of
$b'_1c'_1r_0h_0h_1d'$ remain in $u$, including those whose
valuation is zero modulo six. Thus $\chi_u(b'_0)$ and
$\overline{\chi_u(c'_0)}$ have precisely the required zeros
against these primes. A prime of $s_0$ alone imposes no
condition on $b'_0,c'_0$. Given $u,s_0$, the five divisors
$b'_1,c'_1,r_0,h_0,h_1$ of $u$ determine $d'$. Thus the
multiplicity is $Z^{o(1)}$ by the divisor bound, and
$\sum_{s_0}q_{s_0}^{-2}<\infty$.

At $\p\mid R$ the signed exponents are
\[
 S+(\alpha-1)\epsilon_\p-h_\p,\qquad
 4K_\p-t_{\rm loc}+4c+(\alpha+1)\epsilon_\p+h_\p .
\]
Using $t_{\rm loc}\equiv 2P+S$ and
\eqref{v4tail:conductorR}, their sum is congruent to
\[
 S+4K_\p-t_{\rm loc}+4c+2\alpha\epsilon_\p
      \equiv 6(K_\p+c+n)\equiv0\pmod6 .
\]
Thus a single fixed multiplier suffices. Put
\begin{equation}\label{v4tail:fixed}
 \begin{gathered}
 \widehat q_\p=(S+(\alpha-1)\epsilon_\p-h_\p\bmod6),\quad
 Q_\p=\one_{\widehat q_\p\ne0},\quad Q=[Q_\p],\qquad
 Q_b=Q_c=\prod_{\p\mid R}\p^{\widehat q_\p},\\
 \Phi_b=\rho\zeta,\qquad \Psi=\Lambda G_{\rm fin}\bar\theta\zeta .
 \end{gathered}
\end{equation}
Take least residues and retain coprimality with $R$ even
at primes where $\widehat q_\p=0$. Up to finite twists at
$S$ the two coefficients are
\begin{equation}\label{v4tail:columns}
 \Phi_b(b'_0)\chi_{uQ_b}(b'_0),\qquad
 \mu(c'_0)\Psi(c'_0)\overline{\chi_{uQ_c}(c'_0)} .
\end{equation}

The factor $\mu(c'_0)$ is the product of the minus signs at
the primes of the squarefree ideal $c'_0$. Conjugating the
first sum, together with its test function, gives angular
components $-10l$ and $l_\Lambda+3l$ for the respective fixed
characters. Both differ from zero and from $l_\Lambda=\pm1$,
as required in Section~\ref{v4shift:setup}, by
\eqref{v4ref:backgrounds} and invariance of the angular
components under finite twists.

On $q_a\asymp N$ one may
incorporate a fixed norm twist in the test function by writing
$q_a^{it}=N^{it}(q_a/N)^{it}$. This translates the zero
ordinates by a bounded amount.

\paragraph{Coprimality and squarefreeness.}
To impose $(b'_0,c'_0)=1$ and squarefreeness of $b'_0$,
sum \eqref{v4tail:columns} over all ideals with the factors
$\sum_{a_0\mid(b'_0,c'_0)}\mu(a_0)$ and
$\sum_{j_0^2\mid b'_0}\mu(j_0)$. Divide $b'_0$ by
$L_b=[a_0,j_0^2]$ and $c'_0$ by $a_0$, where brackets on
ideals denote the least common multiple. The quotient in the
inverse sum must be prime to $a_0$. The normalization factors
satisfy
\[
 \sum_{a_0,j_0\ {\rm sf}}(q_{a_0}q_{L_b})^{-1/2}\preceq1
\]
for polynomial norms, by the local factor $1+2/q+q^{-3/2}$.

In \eqref{v4tail:gweight} retain $(g,\mathcal J)=1$, where
\[
               \mathcal J=R b'_1c'_1 n_1 L_b a_0 .
\]
Expand coprimality of the remaining quotients with $g$ by
M\"obius inversion over $h_b,h_c\mid g$. Factoring out these
divisors gives the scalar $(q_{h_b}q_{h_c})^{-1/2}$, and
the new inverse quotient must also be prime to $h_c$.
The characters evaluated on the divisors are bounded
functions of $u$. The lengths can only decrease.

\paragraph{Marked prime divisors.}
Even after M\"obius inversion the marked divisors must be
taken on the full original ideal. Put
\[
 D_b=L_bh_b,\qquad b'_0=D_b n_b,\qquad
 B_{\rm ext}=b_R b'_1D_b .
\]

\begin{auxlemma}[Separation of the marked divisors]\leavevmode\label{ex:07:marks}
\resultmark{Lemma}{Separation of the marked divisors}
Let $b$ be the length of $n_b$ and $i$ that of the final
inverse quotient. After separation of the smooth weights,
the ordinary sum with the marked divisors is a sum of terms
indexed by $\mathcal I\subseteq\{1,\ldots,J\}$. Apart from
a factor independent of the remaining variable $g$, each
term is a product $A_u$ of one ordinary sum of length $b-K$
and $|\mathcal I|$ prime sums of length $\kappa$.

On the
support of such a term we have
\begin{equation}\label{v4tail:marks}
       K=|\mathcal I|\kappa\le\min(b,J\kappa),\qquad
       J\kappa-K\le y'-b .
\end{equation}
The primes chosen for $\mathcal I$ are distinct and may
divide the argument of the remaining ordinary sum.
\end{auxlemma}
\begin{proof}
For each $j$ we have the identity
\[
 \mathcal P_j(B_{\rm ext} n_b)=\mathcal P_j(B_{\rm ext})
   +\sum_{\substack{\p\mid n_b\\\p\nmid B_{\rm ext}}}
                         (\log q_\p)W_j^{\rm pr}(q_\p/Z^\kappa).
\]

After $h_b,h_c$ have been fixed, the first term is independent
of the remaining variable $g$ and may be included in the
weight of $u$. In the second term
coprimality with $R$ excludes primes of $b_R$, and the symbol
of $u$ excludes primes of $b'_1$. The additional exclusion at
$D_b$ is fixed. Let $\mathcal I$ consist of the indices $j$
for which we choose the second term and put
$n_b=n_0\prod_{j\in\mathcal I}\p_j$. The supports are
disjoint, so these primes are distinct. The ideal $n_0$
may be divisible by any of them.

The primes chosen for $\mathcal I$ divide $n_b$. Each index
outside $\mathcal I$ requires a distinct prime divisor of
$B_{\rm ext}$ in the corresponding support. Thus a nonzero
term requires
\[
 Z^{J\kappa-K}\le q_{B_{\rm ext}},\qquad
 q_{B_{\rm ext}}q_{n_b}\asymp Y .
\]
Taking lengths gives \eqref{v4tail:marks}. Separation in the
logarithms of $q_{n_0}$ and the $q_{\p_j}$ gives the stated
product, with the original weights $W_j^{\rm pr}$ on the prime
sums.
\end{proof}

We impose the support condition of Lemma~\ref{ex:07:marks}
before enlarging any nonnegative sum. In the limit the two
inequalities depend only on the lengths. The condition that
the marked factors on $B_{\rm ext}$ be nonzero for indices
outside $\mathcal I$ may also be included in the weight of
$u$, since it is independent of the remaining $g$.

If $K=b$, the residual ordinary sum is $Z^{o(1)}$ by absolute
summation. Write $I_u$ for the inverse sum. Each sum is
normalized by $q_a^{-1/2}$ in its own index $a$. The
dependence of $A_u,I_u$ on $u$ is now entirely through
\eqref{v4tail:columns}, with additional fixed exclusions.

\begin{lemma}[Summation over sixth powers]\leavevmode\label{v4tail:signed}
\resultmark{Lemma}{Summation over sixth powers}
Suppose the fixed primitive background $\zeta^6$ has no zero
in $\Real s>\beta_{\rm in}$, where $1/2<\beta_{\rm in}<1$.
For $h=[h_b,h_c]$, $(h,\mathcal J)=1$, a smooth annular test
$V_g$ and $q_g\asymp Y_g$ one has
\begin{equation}\label{v4tail:gsum}
 \sum_{\substack{h\mid g\\(g,\mathcal J)=1}}
       \frac{\mu(g)\zeta^6(g)}{q_g^3}V_g(q_g/Y_g)
          \preceq Y_g^{\beta_{\rm in}-3}q_h^{-\beta_{\rm in}} .
\end{equation}
The estimate is uniform for polynomial norms of the specified
divisors and ideals, with a fixed smooth seminorm of $V_g$.
After summation over the divisors the factor is
$\preceq Z^{-(3-\beta_{\rm in})G}$, where $G=\lim\log_Z Y_g$.
\end{lemma}
\begin{proof}
Fix the exterior ideals, divisors and Fourier variables first.
By \eqref{v4tail:gweight} and Lemma~\ref{ex:07:marks} the
conditions on $g$ after the two M\"obius inversions are
$(g,\mathcal J)=1$ and $h_b,h_c\mid g$. In particular
$B_{\rm ext}=b_R b'_1L_b h_b$ is now fixed. Neither the prime
tests nor the remaining quotients impose any further condition on
$g/h$. The only arithmetic dependence on $g$ left by
\eqref{v4tail:ordinary}--\eqref{v4tail:marks} is that in
\eqref{v4tail:gsum}. The smooth cutoff of Lemma~\ref{v4tail:cut}
and the normalized power of $q_g$ in Lemma~\ref{v4tail:shift}
are part of $V_g$. Here it is essential that the truncation
of the dual sum used entire products of dyadic ranges.

Write $g=hg_1$. If $h$ is not squarefree the sum vanishes.
Otherwise the M\"obius factor forces $(g_1,h)=1$, and
$\mu(g)\zeta^6(g)=\mu(h)\zeta^6(h)\mu(g_1)\zeta^6(g_1)$
on these terms. For $\Real s>1$ the Dirichlet series of
$\mu(g_1)\zeta^6(g_1)$ with $(g_1,h\mathcal J)=1$ is
\[
 \mathcal D_h(s)=\frac1{L^S(s,\zeta^6)}
        \prod_{\p\mid h\mathcal J}
                    (1-\zeta^6(\p)q_\p^{-s})^{-1}.
\]
Thus the left side of \eqref{v4tail:gsum} equals
\[
 \frac{\mu(h)\zeta^6(h)}{2\pi i\,Y_g^3}
 \int_{(2)}
     \widehat V_g(s-3)(Y_g/q_h)^s\mathcal D_h(s)\,ds .
\]
The angular component of $\zeta^6$ is $48l\ne0$.
For small fixed $\eps>0$, take the analytic logarithm of
$L^S(s,\zeta^6)$ on the disk about $2+it$ of radius
$2-\beta_{\rm in}-\eps/2$, normalized by the Euler product at
the center. Polynomial growth in vertical strips gives
$\Real\log L^S(s,\zeta^6)\le C_\eps\log(3+|t|)$.
Borel--Carath\'eodory
in Lemma~\ref{ex:02:disk} gives
\[
 |\log L^S(s,\zeta^6)|\ll_\eps\log(3+|t|)
 \qquad(|s-(2+it)|\le 2-\beta_{\rm in}-\eps).
\]
Together with absolute convergence on $\Real s\ge2$, this
gives polynomial growth of the reciprocal throughout
$\Real s\ge\beta_{\rm in}+\eps$.

The additional product is $Z^{o(1)}$ on this half-plane.
Indeed for fixed $\delta>0$ and polynomial $q_a$ the product
$\prod_{\p\mid a}(1-q_\p^{-\delta})^{-1}$ is $Z^{o(1)}$
by the divisor bound. Moving the integral to
$\Real s=\beta_{\rm in}+\eps$ now gives
$\ll_\eps Y_g^{-3}(Y_g/q_h)^{\beta_{\rm in}+\eps} Z^\eps$,
with a fixed seminorm of $V_g$. The extra powers are
absorbed in \eqref{v4tail:gsum} by taking $\eps$ sufficiently
small. The sum vanishes if $(h,\mathcal J)>1$.

Finally
\[
 \sum_{h_b,h_c\ {\rm sf}}
 \frac{q_{[h_b,h_c]}^{-\beta_{\rm in}}}{\sqrt{q_{h_b}q_{h_c}}}
   =\prod_\p(1+2q_\p^{-\beta_{\rm in}-1/2}
                         +q_\p^{-\beta_{\rm in}-1})<\infty .
\]
The uniform bound in $\mathcal J$ may be included in the
weight of $u$. The seminorms in the separation are summable
as explained after \eqref{v4tail:kernel}. In particular we
sum with the signs $\mu(g)$ before taking absolute values.
\end{proof}

\subsection{Lengths and local exponents at the fixed primes}

To estimate the common twists in \eqref{v4tail:columns} we need
the length of $u$ and the radical of the fixed multiplier.
We express both in the local parameters of
Section~\ref{v4ref:merge}, keeping the factor from each prime
of $R$ in the upper bound. The local powers below come from
the length of $\mathfrak c n_1^3$ in \eqref{v4tail:kernel},
the conductor in \eqref{v4tail:ordinary} and the normalization
in \eqref{v4tail:row}.

At $\p\mid R$ write $q_\p^{-H_\theta}$ for the absolute
majorant for the corresponding term in the second transformation,
and put
\begin{equation}\label{v4tail:local}
 \begin{aligned}
 V&=-2w-K_\p+\ell-c-3n,\qquad
 T=-k+V+w+\epsilon_\p+h_\p,\\
 W&=1-H-H_\theta-(c+h_\p)/2-n .
 \end{aligned}
\end{equation}
Here $T$ is a number, distinct from the local type denoted
by the same letter. The leading one in $W$ accounts for a
factor $q_\p^{-1}$ which we sum over the fixed primes.

For the parameters of \eqref{v4ref:fixed} and
\eqref{v4tail:conductorR} the product of the prime powers
with exponents
\[
             d_\p=1+j+k+\ell+i_d+\ord_\p a_f+c+n
\]
has norm $\le Z^A$ for some fixed $A$, by the initial support,
\eqref{v4tail:initial} and \eqref{v4tail:kernel}. For each
$d_\p$ there are at most $(d_\p+1)^C$ choices of the data,
with $C$ fixed. For any fixed $\delta>0$ their total count at
a specified $R$ is bounded by
\[
 Z^{A\delta}\prod_{\p\mid R}\sum_{d\ge1}
       (d+1)^C q_\p^{-\delta d}\le Z^{A\delta}C_\delta^{\omega(R)} .
\]

Letting $\delta\downarrow0$ gives $Z^{o(1)}$ choices at each
$R$. Since $\sum_{q_R\le Z^A}q_R^{-1}\preceq1$, we may take
a supremum over $R$ after factoring out $q_R^{-1}$ or keep the
weighted sum over $R$. The same argument before the second
transformation uses only the initial parameters and $H\ge1$.

\begin{proposition}[Reduction to a common sextic twist]\leavevmode\label{v4tail:reduction}
\resultmark{Proposition}{Reduction to a common sextic twist}
Assume the hypothesis of Lemma~\ref{v4tail:signed} and take
$a\in\{1/3,5/12\}$ as in Lemma~\ref{v4tail:shift}.
On the remaining dyadic ranges write $q_u\asymp U=Z^{p+o(1)}$.
Apart from $q_R^{-1}$ and summable majorants, the contribution
of each range is bounded by
\begin{equation}\label{v4tail:average}
 Z^{\mathcal E+o(1)} U^{-1/2}\sum_{q_u\asymp U}|A_u I_u|,
 \qquad
 \mathcal E=[W]-(3-\beta_{\rm in})G-a\lambda_0 .
\end{equation}
All restrictions on $u$ may be retained in a bounded weight.
For each nonzero contribution \eqref{v4tail:marks} holds and
\begin{equation}\label{v4tail:lengths}
 \begin{aligned}
 &0\le G\le.02,\qquad [w]\le D'-d_0\le D'-.54,\qquad b\le y'-[k],\\
 &i\le X'+[V]-5\delta_C-2\delta_D,\\
 &y'-[k]+i-d_0+6G+[\epsilon_\p+h_\p]\le p+\lambda_0
       \le p'+[T]+6G-2\delta_C-\delta_D .
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
After including the local factors of the second transformation
the remaining normalization at $\p\mid R$ is
$q_\p^{-(c+h_\p)/2-n}$. Equations \eqref{v4tail:row},
\eqref{v4tail:gsum} and Lemma~\ref{v4tail:shift} give
\eqref{v4tail:average}, since the multiplicities at each $u$
are divisor bounded and $\sum_{s_0} q_{s_0}^{-2}<\infty$.

The entire index $\mathfrak c n_1^3$ away from $R$ has length
at most
\[
 2d_0-c_0-[K_\p+c+3n]=X'+[V]-5\delta_C-2\delta_D .
\]
This bounds $i$ since the inverse sum has only been shortened.
Before removing any divisors of $b'_0,c'_0$,
\eqref{v4tail:ordinary} and \eqref{v4tail:row} give the identities
\begin{equation}\label{v4tail:ratio}
 \frac{q_u q_t}{D_3q_{d'}}
 =\frac{q_{\mathfrak b}q_{\mathfrak c}q_{r_0}^3q_{h_1}^6
          q_{t_Rh_R}q_g^6}{D}
 =\frac{q_{\mathfrak b}q_{\mathfrak c n_1^3}q_{t_Rh_R}q_g^6}
          {D q_{s_0}^6}.
\end{equation}
The $h_0$ factors cancel. In the middle expression use that
$q_{\mathfrak c}$ dominates the inverse scale and
$q_{r_0}^3q_{h_1}^6\ge1$. In the last expression we obtain
\[
 \begin{aligned}
 p+\lambda_0
 &=y'-[k]+\lim\log_Z q_{\mathfrak c n_1^3}
           +[\epsilon_\p+h_\p]+6G-d_0-6\lim\log_Z q_{s_0}\\
 &\le y'-[k]+X'+[V]-5\delta_C-2\delta_D
                     +[\epsilon_\p+h_\p]+6G-d_0\\
 &=p'+[T]+6G-2\delta_C-\delta_D
 \end{aligned}
\]
by $q_{s_0}\ge1$ and \eqref{v4tail:initial}. Both calculations
use the original $\mathfrak b$ length $y'-[k]$.
This proves \eqref{v4tail:lengths}, in particular
$p+\lambda_0\ge y'-[k]+i-d_0\ge b+i-d_0$.
\end{proof}

\begin{lemma}[Local inequalities at the fixed primes]\leavevmode\label{v4tail:ledger}
\resultmark{Lemma}{Local inequalities at the fixed primes}
Write
\[
 A(d)=1/12+(25/24)(1/2-d),\qquad B(d)=.32+.36 A(d).
\]
At each $\p\mid R$ we have $H,w\ge1$, $V,W\le0$,
$Q_\p\le w/2$, and
\begin{equation}\label{v4tail:checks}
 \begin{aligned}
 E_1&=W+481T/882+Q_\p-w/3\le0,\\
 E_2&=W+11T/42+V/5+Q_\p\le0,\\
 E_3&=W+k/12-w/3+V/12+5Q_\p/6\le0,\\
 E_4(d)&=W+B(d)T-k/4+.244dV+.488Q_\p\le0
                                      \qquad(.4\le d\le.5).
 \end{aligned}
\end{equation}
For $j=1,2$ also $E_j-(T+2k+Q_\p)/4\le0$.
With $C_\p=-E_3$ we have
\begin{equation}\label{v4tail:cost}
 \begin{gathered}
 C_\p\ge1/12,\qquad k\le12C_\p,\qquad -V\le48C_\p,\qquad
 Q_\p\le12C_\p,\\
 -V+k-w\le36C_\p,\qquad
 V-k+w+Q_\p\le V-k+w+\widehat q_\p\le3C_\p .
 \end{gathered}
\end{equation}
For $.26\le d\le.4$ we have $E_4(d)\le .5625(.4-d)w$.
\end{lemma}
\begin{proof}
\emph{Finite ranges.}
We first give the finite ranges in which the extrema occur.
Use \eqref{v4ref:ordinary}, \eqref{v4ref:bare},
\eqref{v4ref:olddata}, \eqref{v4ref:C}, \eqref{v4ref:D}
and the choices in \eqref{v4ref:fixed}.

In the following
table $H$ is the initial local exponent, before the change
of variables and the choice of $i_d$. In the $\mathfrak f$
cases the index $j$ of the type is its original value.
\[
 \begin{array}{c|ccc|cc|c}
  \text{type}&j&k&\ell&P&S&H\\ \hline
  T&1&2&0&0&3&1\\
  \mathfrak f_{0,3}&0&0,1&3&-k-3&2k&1+k/2\\
  \mathfrak f_2&2&3&2&-1&4&3/2\\
  \mathfrak f_3&3&0,4&4&2-k&2k-3&3/2+\one_{k=4}/2
 \end{array}
\]
Here $e=(3P+2S\bmod6)$. Only for $\mathfrak f$ with $e<5$
do we also allow the substitution
\[
 (j,P,S,H,e)\longmapsto
 (j+e+1,P+2(e+1),S-e-1,H+1/2,4-e).
\]
For both types take $i_d=0,e+1$ with the current $e$.
These exhaust the small ordinary cases since $j=1$ has been
removed, $j=2$ leaves only $k=3$, and $j=0$ requires $\ell\ge3$.

For the other families use $m=0$ for $\mathcal C$ and
$m=2,3,4,5$ for $\mathcal D_m$. Write $L_1=3n_0+i_0$,
$i_0=0,1$, $N=\lfloor(L_1+2)/6\rfloor$. For the initial
ranges take $L_1=0,1,3$ at $N=0$ and $4,6,7,9$ at $N=1$.
At $m=0$ take $k=0,1$ except for the empty tuple $L_1=k=0$.
At $m>0$ take $k=0$ and require $L_1=0$ unless $m=4$.
For $N>0$, Lemma~\ref{ex:05:cancel} gives the changes
$j\mapsto j-6N$, $H\mapsto H+N$ in the negative term
of \eqref{v4ref:endpoint}. Including this term, the initial
parameters are
\[
 \begin{array}{c|ccc|c}
 &\ell&P&S&2H\\ \hline
 m=0 &L_1&-k-L_1&2k&2n_0+i_0+k+2N\\
 m>0 &2m-2+L_1&2-L_1&-m&
 m+2n_0+i_0-\one_{m=4}+2\one_{m=4,L_1=0}+2N
 \end{array}
\]
Here $e=(3P+2S\bmod6)$, $j=3\ell+k-m-e-6N$ and
$i_d=(e+1)\one_{N=0}$. In every family make the substitution
\[
 w=3\ell+k-j-e+i_d,\qquad
 (P,S,2H)\longmapsto
 (P+2i_d,S-i_d,2H+\one_{i_d>0}+\one_{i_d=6}).
\]
Use $t_{\rm loc}=2P+S\bmod6$ with the new values.

The possibilities for $a'=\ord_\p a_f$ at an active prime
follow from \eqref{v4ref:digits} and
the majorants preceding \eqref{v4ref:digitcost}.
For the finite calculation it suffices to use
\[
 \begin{array}{c|c|c|c}
    \text{condition}&K_\p&H_\theta&(c,n)\\ \hline
    t_{\rm loc}=0,\ \text{inactive}&0&0&\{0,1\}^2\\
    \text{active},\ a'=0&-2&\one_{t_{\rm loc}\in\{0,4\}}/2&(0,0)\\
    t_{\rm loc}=4,\ a'=1,3,4&a'-2&
       \lfloor a'/3\rfloor-\one_{3\mid a'}/2&(0,0)
 \end{array}
\]
Increasing $n$ by two in the first line or $a'$ by six in the
active cases at $t_{\rm loc}=4$ preserves the residues and
decreases $V,T,W$. This includes the step from zero to six.

For each tuple calculate $\alpha,\epsilon_\p$ by
\eqref{v4tail:conductorR} and take $h_\p$ through the integers
$0\le h_\p\le1-\epsilon_\p$. Substitution in
\eqref{v4tail:fixed} and \eqref{v4tail:local} gives
$H,w\ge1$, $V,W\le0$, $2Q_\p\le w$ and the following
componentwise maxima. In the last four lines the subscript is
$N$.
\[
 \setlength{\arraycolsep}{4pt}
 \begin{array}{c|r|rrrrr}
 &\#&E_1&E_2&E_3&E_4(.4)&E_4(.5)\\ \hline
 T&8&-1/3&0&-1/6&-1/2&-1/2\\
 \mathfrak f_{0,3}&40&-107/441&-8/105&-7/4&-149/5000&-89/500\\
 \mathfrak f_2&2&-7/6&-1/2&-11/12&-5/4&-5/4\\
 \mathfrak f_3&26&-29/147&-8/105&-7/4&-149/5000&-89/500\\
 \mathcal C_0&20&-107/441&-8/105&-1/12&-149/5000&-89/500\\
 \mathcal C_1&45&-802/441&-53/35&-11/3&-12399/10000&-29/20\\
 \mathcal D_0&21&-29/147&-8/105&-7/4&-149/5000&-89/500\\
 \mathcal D_1&23&-1310/441&-263/105&-25/4&-2131/1250&-1039/500
 \end{array}
\]

For example the first line with $i_d=0$ has $t_{\rm loc}=3$,
$K_\p=-2$, $\alpha=4$, $Q_\p=0$, $w=1$ and $V=T=W=0$.
For these $185$ choices we have
\[
       12C_\p=-12W-k+4w-V-10Q_\p .
\]
The ratios below have the following maxima.
\[
 \begin{array}{c|rrrrrr}
  \text{numerator}&k&-V&Q_\p&V-k+w+Q_\p&-V+k-w&V-k+w+\widehat q_\p\\ \hline
  \text{ratio to }C_\p&12&48&12&18/13&36&20/7 .
 \end{array}
\]
The last two maxima occur at
$(w,V,k,\widehat q_\p,C_\p)=(2,-4,1,2,1/12)$ and
$(4,-3,0,4,7/4)$, respectively. Increasing $n$ or $a'$ as
above fixes the residues and does not increase $V,W$.
In $-V-48C_\p$ and $-V+k-w-36C_\p$ their coefficients are
$(3,48)$ and $(2,36)$, respectively, so these bounds persist
as do the others in \eqref{v4tail:cost}.

\emph{Remaining ranges.}
For all other initial parameters we have $\ell\le w+u_0$,
$H\ge H_1$, $w\ge w_1$ and $0\le k\le w$, with
\[
 \begin{array}{c|rrr}
     &u_0&H_1&w_1\\ \hline
  \mathfrak f,\ j\ge4&-3&2&9\\
  \mathfrak f,\ j=0,\ \ell\ge4&-3&3/2&7\\
  \mathcal C,\ N\ge2&3&5&12\\
  \mathcal D_4,\ N\ge2&5&7&16
 \end{array}
\]
In the first two lines $w\ge3\ell+k-j-5$ even after the
additional substitution, and $\ell\ge2j-2$ in the first.
In the last two lines use $6N-2\le L_1\le6N+3$, the additional
summand $N$ in $H$, and $w=6N$ or $4+6N$. Thus
\[
 V\le-w+u_0+2,\qquad T\le u_0+3,\qquad W\le1-H_1.
\]

Substitution in \eqref{v4tail:checks} with $w\ge w_1$,
$Q_\p\le1$ and $k/12-w/3\le-w/4$ gives all four signs,
using the two endpoints for $E_4$. In these ranges
$V\le-7$ and $C_\p\ge(w-1)/4$. Also
\[
 \begin{aligned}
 -V+k-w&\le -V\le12C_\p-3w+10,\\
 V-k+w+\widehat q_\p
   &\le u_0+7\le 3(H_1-1)+3w_1/4-3/4\le 3C_\p .
 \end{aligned}
\]
The middle inequality on the second line uses the four displayed
triples, and the last uses $V\le-7$, $W\le1-H_1$ and $k\le w$.
This proves \eqref{v4tail:cost}.

\emph{The modified inequalities.}
For $E_1,E_2$ we need only consider $T+2k+Q_\p<0$.
Integrality and \eqref{v4tail:local} give
\[
 T\le-1-2k-Q_\p,\qquad V\le-1-k-Q_\p-w.
\]
In particular $Q_\p=1$ implies $w\ge2$ and $V\le-4$.
By $W\le0$ and $k\ge0$,
\[
\begin{aligned}
 E_1-(T+2k+Q_\p)/4
     &\le (481/882-1/4)T+3Q_\p/4-w/3,\\
 E_2-(T+2k+Q_\p)/4
     &\le (11/42-1/4)T+V/5+3Q_\p/4 .
\end{aligned}
\]
Both right sides are nonpositive for $Q_\p=0,1$ by the bounds
just obtained.

Finally, for $.26\le d\le.4$,
\[
 E_4(d)=E_4(.4)+(.4-d)(.375T-.244V),\qquad
 .375T-.244V\le.375(w+1).
\]
For $w\ge2$ the latter is at most $.5625w$. For $w=1$
the finite list gives $E_4(.4)\le-.029$ and
$.1875\cdot .14<.029$. This proves the last bound.
\end{proof}

\subsection{Moments with the fixed shift}

Lemma~\ref{v4shift:base} bounds the fourth moment of the ordinary
sum and the second moment of the inverse sum in
\eqref{v4tail:columns}. We shall also need these estimates for
each of the shorter polynomials obtained by splitting the
inverse coefficient.

For the ordinary estimate we use \cite[Lemma~18.2, pp.~70--74]{ERH1922}
with two identical factors. For the inverse estimate
Section~\ref{sec:shifts} retains the fixed multiplier in the
orbital summations of \cite[proof of Lemma~6.1, \S\S6.1, 6.3]{ERH1922}.

The unmarked comparison needs no estimate for products of prime
sums. For the marked comparison we shall derive two fourth
moment bounds, one from moments of individual prime sums and
one from \eqref{v4shift:product}.

Let $F(a)=\Psi(a)\overline{\chi_{uQ_c}(a)}$, with all the
fixed Euler factors of the inverse sum omitted, and put
$I=\mu F$. For a smooth annular weight $V$ and a scale $N$
with $\log_Z N\to t$, let $F_t,I_t$ denote the normalized
sums with coefficients $F,I$ and weight $V(q_a/N)$. The
weight may differ from one occurrence to another. A unit
mass denotes the single coefficient at the unit ideal, of
length zero.

\begin{lemma}[Moments of the ordinary and inverse factors]\leavevmode\label{v4tail:pieces}
\resultmark{Lemma}{Moments of the ordinary and inverse factors}
For $q_u\asymp U$ as in \eqref{v4tail:average}, with a smooth
annular weight in each sum independent of $u$, we have
\begin{equation}\label{v4tail:moments}
 \sum_u |F_m|^4\preceq Z^{p+Q},\qquad
 \sum_u |I_r|^2\preceq Z^{E(r)},\qquad
 E(r)=\max\{p,\ p/6+5(r+Q)/6\}.
\end{equation}
The fourth moment estimate also holds for $\Phi_b\chi_{uQ_b}$,
with separate fixed coprimality conditions in the ordinary
product. The estimates hold over a larger range of $u$ with
$p$ replaced by the corresponding exponent.
\end{lemma}
\begin{proof}
In Lemma~\ref{v4shift:base} take $w=Q_c=Q_b$ and $m=p$.

Put $L_0=q_{\operatorname{rad}(w)}$. The lengths of
\eqref{v4shift:cost} satisfy $q=Q$ and $Q_1\le Q$ in the limit.
Use \eqref{v4shift:ordinary} on two copies of the ordinary
factor and \eqref{v4shift:inverse} with $D=r$ and $Q_1\le Q$.
For $\Phi_b\chi_{uQ_b}$ conjugate the sum together with its
test function, as after \eqref{v4tail:columns}. The additional
coprimality conditions are fixed as $u$ varies. An arbitrarily
small increase in the exponent of the radius covers the
dyadic constants.

In particular this argument includes $u=u_*v_*^6$ with
$u_*$ sixth-power-free. For fixed $v_*$ the character of
$u_*$ retains the exclusions at the primes of $v_*$.
The amplification in Lemma~\ref{v4shift:base} recovers
$(u_*,a)$ from $u_*a^6$ before multiplication by $w$.
This applies even when $(u_*,v_*)>1$. For fixed $v_*$
the inverse bound is at most
\[
 Z^{o(1)}\left(U/q_{v_*}^6
         +U^{1/6}Z^{5(r+Q)/6}/q_{v_*}\right),
\]
with the test seminorm understood. The first sum over $v_*$
converges and the second is harmonic. Unit masses require
only the trivial count of ideals $u$. The same proof applies
at any larger radius.
\end{proof}

\subsection{Zero abscissae and the unmarked fourth moment}

We partition the twists in \eqref{v4tail:average} according to
the rightmost zeros in a finite height range. On each part,
Lemma~\ref{v4shift:buffer} bounds the individual polynomials,
while Lemma~\ref{v4shift:twists} and
Proposition~\ref{v4shift:density} bound the number of twists.

For the rest of the section suppose that $\beta_{\rm in}$ is
an upper bound for the real parts of the zeros of the primitive
$L$-functions in both families and of the primitive $L$-function
inducing $\zeta^6$. We use the following parameters.
\begin{equation}\label{v4tail:cases}
 \begin{array}{c|ccc}
 &y'&\beta_{\rm in}&a\\ \hline
 J=0&.13&11/12&1/3\\
 J=0&38/275&7/8&1/3\\
 J\ge1&38/275+\nu,\quad 0\le\nu\le .000090&171/200&5/12 .
 \end{array}
\end{equation}

The two unmarked cases are alternatives. The first requires
only the bound $11/12$. In the marked case assume
$0<\kappa\le10^{-5}$. For $\nu>.000082$ require also
$0<\kappa\le10^{-11}$ and a primitive zero abscissa at most
$171/200$ for $\overline{\Phi_b}$ and every finite twist of
it. Proposition~\ref{prop:v4prelim} supplies this last
hypothesis from the unmarked comparisons before we apply the
marked estimate.

For each $u$ and each of the two characters of
\eqref{v4tail:columns}, consider the largest real part of a
zero of its primitive $L$-function up to height $4Z^\tau$,
with lower cutoff $1/2$. Omitted Euler factors have no
zeros in $\Real s>0$. Fix a partition into intervals of width at most
$\eta>0$ before choosing the height exponent $\tau>0$. If the abscissa is at most $\sigma$, then a factor
of length $l_0$ formed with this character has upper exponent
\begin{equation}\label{v4tail:cap}
                l_0(\sigma-1/2)+O(\eta).
\end{equation}

Indeed apply Lemma~\ref{v4shift:buffer} at ordinate zero with
$T=2Z^\tau$ and on the line $\Real s=\sigma+2\eta$. The
larger height $4Z^\tau$ allows the enlargement required in
that lemma and any fixed translation of the ordinates.

The ordinary, inverse and prime sums all satisfy the hypotheses.
Their primitive characters have polynomial conductor and a
nonzero angular component. The extra omissions are fixed and
the weights are common to the twists. The global estimate on
$\Real s=\beta_{\rm in}+2\eta$ follows in the same way. For
each prescribed error exponent choose the derivative orders
after fixing $\tau$.

Call a twist exceptional when at least one of the two
abscissae is $\ge3/4+\eta$.

\begin{auxlemma}[Exceptional twists]\leavevmode\label{ex:07:exceptional}
\resultmark{Lemma}{Exceptional twists}
Under the assumptions of \eqref{v4tail:cases}, take the
limit as the error and height exponents and then $\eta$
tend to zero. In either unmarked case the contributions to
\eqref{v4tail:average} from the exceptional twists with
larger abscissa in $[3/4+\eta,5/6)$ and $[5/6,1]$ have
respective upper exponents
\begin{equation}\label{v4tail:exceptional}
        D'/4+(y'+X')/12,\qquad
        D'/3+(\beta_{\rm in}-5/6)(y'+X').
\end{equation}

In the marked case the total exceptional contribution has
upper exponent $D'/4+.105(y'+X')<.262512$.
\end{auxlemma}
\begin{proof}
For fixed $3/4<\sigma\le5/6$ the number of $u$ for which
either abscissa reaches $\sigma$ has limiting exponent at
most $(1-\sigma)(p+Q)$ as the height and error exponents
tend to zero. Indeed for fixed $v_*$ in $u=u_*v_*^6$ and a
fixed unit sector, the twists by $u_*Q_c$ are distinct.

In the quotient of two such twists the fixed multiplier
cancels. The exterior valuations modulo six recover $u_*$
by tame inertia. The conductor norm of the finite twist is
$\ll U L_0/q_{v_*}^6$, with $L_0=q_{\operatorname{rad}(Q_c)}$.
In \eqref{v4shift:twistcount} the height multiplies this bound
by $(1+4Z^\tau)^{[K:\mathbf Q]}$, where $K$ here denotes the
field. Apply Lemma~\ref{v4shift:twists} for each fixed
character and sum over $v_*$. The sum of
$q_{v_*}^{-6(1-\sigma)}$ is at most logarithmic even at $5/6$.
Take $\tau$ sufficiently small after choosing $\sigma$ and
the admissible error exponent.

In the two unmarked cases separate the exceptional twists
according to whether the larger abscissa is below $5/6$
or at least $5/6$. The respective count exponents are at
most $(p+Q)/4,(p+Q)/6$, and the pointwise exponents for
$|A_u I_u|$ are at most
$(b+i)/3,(\beta_{\rm in}-1/2)(b+i)$ in the limit.
Insert these estimates in \eqref{v4tail:average}.

If $\omega=1/4$ or $1/6$, then
\[
 -p/2+\omega(p+Q)-a\lambda_0
 \le (1/2-\omega)(D'-b-i),
\]
since $p+\lambda_0\ge b+i-d_0$, $d_0+Q\le D'$ and
$\omega\le1/2-\omega\le a$. Together with $[W]\le0$ and
$b+i\le y'+X'$ this gives \eqref{v4tail:exceptional}.

In the marked case take $\omega=1/4$ for all exceptional
twists and use the global pointwise exponent $.355(b+i)$.
This gives the asserted bound throughout the stated interval.
\end{proof}

\paragraph{The other twists.}
Here $|A_u|$ has exponent at most $b/4$ by summing
\eqref{v4tail:cap} over the factors. For the character of
the inverse sum let $\sigma_0$ be the left endpoint of the
interval containing its abscissa and put $d=2\sigma_0-1$
in the limit. Include $3/4$ as a partition point and use it
as the left endpoint for the interval just above $3/4$.
Thus $0\le d\le.5$. By Proposition~\ref{v4shift:density}
the number of $u$ has upper exponent
\begin{equation}\label{v4tail:density}
      (p+Q) R_6(d),\qquad R_6(d)=1-\frac{10d}{15-6d}.
\end{equation}

Apply \eqref{v4shift:count} with $P=Z^{p+Q+\eta}$,
$w=Q_c$, $L_0=q_{\operatorname{rad}(w)}$, so $P/L_0$ covers
the original dyadic range of $u$. At $d=0$ use the trivial
count of ideals. For a fixed partition take $\tau$ smaller
than $\eta/2$ times the least of the finitely many positive
height exponents in that proposition. This also covers $p+Q=0$.
Let the error exponents and then the mesh tend to zero.
Using the upper endpoint in \eqref{v4tail:cap} gives an
exponent at most $dl_0/2$ for each factor of length $l_0$
with the character of the inverse sum.

Suppose $\sum |A_u|^4$ over these twists has exponent at
most $p+Q+\Delta_4$. On this set $\mathcal U_0$ of twists,
H\"older's inequality gives
\[
 \sum_{\mathcal U_0}|A_u I_u|
 \le \left(\sum_{\mathcal U_0}|A_u|^4\right)^{1/4}
           (\#\mathcal U_0)^{3/4}\sup_{\mathcal U_0}|I_u|.
\]
Use \eqref{v4tail:density} for the count and
\eqref{v4tail:cap} for the last factor. Inserting these
bounds in \eqref{v4tail:average} gives the upper exponent
\begin{equation}\label{v4tail:holder}
 \mathcal E-p/2+(p+Q)(1/4+3R_6(d)/4)+di/2+\Delta_4/4 .
\end{equation}

For $J=0$ take $\Delta_4=0$ by
Lemma~\ref{v4tail:pieces}, \eqref{v4tail:moments}.
The tangent at $.4$ to the concave function
$-1/4+3R_6(d)/4$ is
\[
 A_0(d)=\frac{481-625d}{882},\qquad
 A_0(0)=481/882,\quad A_0(.4)=11/42 .
\]
The coefficient of $Q$ in \eqref{v4tail:holder} is at most
one. For $0\le d\le.4$ insert the upper bounds for $p,i$ from
\eqref{v4tail:lengths}. The expression at $\p\mid R$ is
affine in $d$, with values $E_1+w/3,E_2$ at $0,.4$,
respectively. By \eqref{v4tail:checks} and $[w]\le D'-.54$
the unmarked bound is
\begin{equation}\label{v4tail:unmarked}
 H(d)=A_0(d)p'+dX'/2+.02(6A_0(d)-3+\beta_{\rm in})_+
                         +(1-d/.4)(D'-.54)/3 .
\end{equation}

\subsection{The fourth moment with marked prime divisors}

The marked product $A_u$ requires an estimate for $\Delta_4$ in
\eqref{v4tail:holder}. For the first bound we take high moments
of the individual prime sums on a larger range of $u$. The
ordinary factor still contributes the full radical length of
the fixed multiplier in \eqref{v4tail:moments}.

\begin{lemma}[The fourth moment with prescribed primes]\leavevmode\label{v4tail:prime}
\resultmark{Lemma}{The fourth moment with prescribed primes}
In the marked case, for the nonexceptional twists put
\[
      P_*=\max(p,p'-2[k]-Q),\qquad M=P_*+Q .
\]
For $0<\kappa\le10^{-5}$ one may take
\begin{equation}\label{v4tail:fourth}
       \Delta_4=P_*-p+\frac{(y')^2}{p'-2\kappa}
\end{equation}
in \eqref{v4tail:holder}, uniformly for
$0\le K\le\min(b,J\kappa)$ at fixed $J,\kappa$.
\end{lemma}
\begin{proof}
Write $A_u=A_u^{(0)}\prod_{j=1}^n P_j(u)$, $n=|\mathcal I|$,
with ordinary length $b-K$ and $K=n\kappa$. The fixed
deletions on the prime factors may be different. Since
\[
 P_*\ge p'-2y'-(D'-.54)/2=.05 ,
\]
the integer $m_*=\lfloor P_* /(2\kappa)\rfloor$ is positive.
There are only finitely many possible $m_*$ for fixed $\kappa$.
Apply the pointwise estimates only to the original
nonexceptional twists. In the moments we may sum over all
$q_u\le Z^{P_*}$, increasing the exponent by an arbitrarily
small amount at the endpoint.

For each prime factor,
\begin{equation}\label{v4tail:primegram}
       \sum_{q_u\le Z^{P_*}} |P_j(u)|^{2m_*}\preceq Z^{P_*}.
\end{equation}
Indeed after raising to the $m_*$th power, the coefficients
before central normalization are $Z^{o(1)}$ by the divisor
bound with fixed $m_*$. All fixed twists, including $Q_b$,
are in those coefficients. The product length is $m_*\kappa$.
Expand its squared norm with a smooth majorant in $q_u$.
For a pair of product indices $a,b_1$ with ratio a sixth power,
write $a=c v_1^6,b_1=c v_2^6$ with the same sixth-power-free
$c$. The absolute sum of these normalized pairs is bounded
up to subpowers by
\[
    \sum_{q_c\ll Z^{m_*\kappa}}\frac1{q_c}
                   \left(\sum_v q_v^{-3}\right)^2\preceq1 .
\]

For all other pairs the character in $u$ is nonprincipal.
The finite-order argument of \eqref{v4tail:sieves} gives
$\preceq Z^{P_*/2}$ per pair, including the additional Euler
omissions. The absolute weights have sum
$\preceq Z^{m_*\kappa}$. Since $2m_*\kappa\le P_*$, this gives
\eqref{v4tail:primegram}. Both estimates allow repeated
primes in the product.

Set $P_1=2m_*\kappa$. The ordinary fourth moment on the
larger range has exponent at most $M$. On the original set
the pointwise exponents for $|A_u^{(0)}|^4$ and $|P_j(u)|^4$
are at most $b-K$ and $\kappa$, respectively.

If $2n\le m_*$ put $\alpha=2n/m_*=4K/P_1$ and estimate
$|A_u^{(0)}|^{4\alpha}$ pointwise. Apply H\"older's inequality
with weights $1-\alpha$ on the ordinary fourth moment and
$2/m_*$ on each prime moment \eqref{v4tail:primegram}. The
upper exponent minus $M$ is
\[
     \alpha(b-K)+(1-\alpha)M+\alpha P_*-M
              =4K(b-K-Q)/P_1 .
\]
At $\alpha=1$ omit the ordinary moment.

If $2n>m_*$, estimate the ordinary fourth power pointwise.
Apply H\"older's inequality with weights $1/n$ to the factors
$|P_j(u)|^{2m_*/n}$ and the pointwise estimate to the
remaining powers of $|P_j(u)|$. The upper exponent minus
$M$ is at most
\[
 b-K+P_*+K-m_*\kappa/2-M=b-Q-P_1/4 .
\]
Both expressions are at most $(b-Q)_+^2/P_1$. For the first
use $4K(b-Q-K)\le(b-Q)^2$ when $b>Q$ and $K\ge0$
otherwise. For the second use
$P_1(b-Q)-P_1^2/4\le (b-Q)^2$ when $b>Q$.

For $s_0=[k]+Q$ one has $b-Q\le y'-s_0$ and
$P_1\ge p'-2s_0-2\kappa$. If $s_0<y'$, use
$p'-2\kappa>2y'$ to obtain
\[
 \frac{(y'-s_0)^2}{p'-2s_0-2\kappa}
                   \le\frac{(y')^2}{p'-2\kappa}.
\]
For $s_0\ge y'$ the excess over $M$ is nonpositive. Since
$M-(p+Q)=P_*-p$, this proves \eqref{v4tail:fourth}.
\end{proof}

For $0\le d\le.26$ the choice $P_*=p'-2[k]-Q$ adds
$(p'-2[k]-Q-p)/4$ to \eqref{v4tail:holder}. Since
$A_0(d)\ge11/42>1/4$, we may still insert the upper bound
for $p$ from \eqref{v4tail:lengths}. This decreases the
coefficient of $G$ and replaces $E_j$, $j=1,2$, by
$E_j-(T+2k+Q_\p)/4$, nonpositive by
Lemma~\ref{v4tail:ledger}. Thus for either choice of $P_*$
the marked estimate is
\begin{equation}\label{v4tail:marked}
           H(d)+\frac{(y')^2}{4(p'-2\kappa)} .
\end{equation}
This bound is convex in $d$. At both endpoints it increases
with $\nu$ and $\kappa$. For the second term use
$p'=5y'-.32$ and $5y'-.64-4\kappa>0$. We need this estimate
only for $\nu\le.000082$. Substituting $\nu=.000082$,
$\kappa=10^{-5}$ gives upper bounds $.267775,.269987$
at $0,.26$, respectively.

For shorter prime factors we can apply the mixed moment
estimate of Section~\ref{v4shift:mixed} after the preliminary
unmarked comparison.

\begin{auxlemma}[Fourth moment of the marked product]\leavevmode\label{ex:07:mixed}
\resultmark{Lemma}{Fourth moment of the marked product}
Use the notation of Lemma~\ref{v4tail:prime}. Suppose that
$\overline{\Phi_b}$ and all its finite twists have primitive
zero abscissae at most $171/200$. Then
\[
 \sum_u|A_u|^4\preceq Z^{M+(2b+2K-M+6\kappa)_+/4}.
\]
\end{auxlemma}
\begin{proof}
Conjugate $A_u$ together with its test functions and apply
Lemma~\ref{v4shift:products} to two copies of each factor.
The two ordinary sums form the ordinary pair, and the
$2|\mathcal I|$ prime sums have the same varying sextic
symbol. The multipliers, omissions and test functions are fixed
over the larger range of $u$.

In \eqref{v4shift:product} take
\[
 \begin{gathered}
 m=P_*=\max(p,p'-2[k]-Q),\qquad
 w=Q_b,\qquad q=Q,\\
 M=B_0=P_*+Q=\max(p+Q,p'-2[k]),\qquad
 D=2(b-K),\qquad z=2K,\qquad x_{\rm prime}=\kappa .
 \end{gathered}
\]
The parameter $P_*+Q$ includes the full radical length of
the fixed multiplier. The hypothesis on total length follows
from
\[
 D+z=2b\le2y'-2[k]<p'-2[k]\le M .
\]
An arbitrarily small increase in the exponent $P_*$ covers
the dyadic constants. Since $D+2z=2b+2K$, the result follows.
\end{proof}

By Lemma~\ref{ex:07:mixed} the additional terms in
\eqref{v4tail:holder} are bounded by
\[
 \frac{P_*-p}{4}+\frac{(2b+2K-M+6\kappa)_+}{16}
 \le\frac{P_*-p}{4}+\frac{(2y'+2J\kappa-p'+6\kappa)_+}{16}.
\]
Here we used $b\le y'-[k]$, $K\le J\kappa$ and $M\ge p'-2[k]$.
For the first term the modified local inequalities apply as in
\eqref{v4tail:marked}. Consequently for $0\le d\le.26$ the
upper exponent is
\begin{equation}\label{v4tail:sharp}
 H(d)+H_*,\qquad
 H_*=\frac{(2y'+2J\kappa-p'+6\kappa)_+}{16}
        \le\frac{.32-y'+6\kappa}{16}.
\end{equation}

For $.000066\le\nu\le.000090$ and $0<\kappa\le10^{-11}$,
the last fraction is $<.01136$ by substitution at the smallest
$\nu$. Adding it to $H(d)$ gives an increasing function of
$\nu$ at both endpoints, since the slope there is
$5A_0(d)+5d+2(1-d/.4)-1/16>0$. Substituting $\nu=.000090$
gives upper bounds $.266299,.268504$ at $0,.26$ respectively.
Convexity in $d$ gives the bound between the endpoints.

\subsection{Splitting the inverse coefficient}

For $.4\le d\le.5$ without marked divisors and
$.26\le d\le.5$ with them, we estimate the inverse sum in
\eqref{v4tail:average} by splitting its coefficient $I=\mu F$
at a length determined by \eqref{v4tail:moments}. We keep the
lengths of both inverse factors so that we can apply the second
moment estimate separately to each.

Let $P$ now denote the coefficient $I$ multiplied by a smooth
cutoff equal to one up to $Z^{p-Q}$ and zero from $2Z^{p-Q}$
onwards. If $p<Q$ take $P=0$. The zeros of $F$ from all
the excluded primes preserve complete multiplicativity.
For every ideal $c$,
\[
 (F*I)(c)=\sum_{a\mid c}F(c/a)\mu(a)F(a)
         =F(c)\sum_{a\mid c}\mu(a)=\one_{c=(1)} .
\]
Hence
\begin{equation}\label{v4tail:split}
          I=2P-F*P*P+F*(I-P)*(I-P).
\end{equation}
Indeed expanding the last product gives $I-2P+F*P*P$.

Apply the original smooth weight and central normalization
to \eqref{v4tail:split}. Divide each factor into annuli and
separate the weight of the product by Fourier inversion in
the logarithms. The cutoff and its complement have bounded
logarithmic derivatives. If $m$ is the length of the ordinary
factor and $r,s$ those of the inverse factors, then
\[
 m+r+s=i,\qquad
 \begin{cases}
 r+Q,\ s+Q\le p &\text{for }F*P*P,\\
 r+Q,\ s+Q\ge p &\text{for }F*(I-P)*(I-P).
 \end{cases}
\]

The term $2P$ is included in the first case by taking unit
masses for the ordinary factor and one inverse factor.
Denote the separated sums by $F_m,I_r,I_s$ in both cases.
They use the same inducing function. Thus
\eqref{v4tail:moments} applies separately to $I_r,I_s$,
and the pointwise exponent for each factor of length $l_0$
is at most $dl_0/2$.

\paragraph{Two short inverse factors.}
Apply H\"older's inequality with weights $2/5,2/5,1/5$ to
$|I_r|^2,|I_s|^2,|F_m|^4$, respectively. This accounts for
four fifths of each exponent in $|I_r I_s F_m|$. Estimate the
remaining fifth pointwise. Including $U^{-1/2}$ gives the
upper exponent
\[
    -p/2+4p/5+(p+Q)/5+di/10=p/2+Q/5+di/10 .
\]
Alternatively apply \eqref{v4tail:density} and all three
pointwise bounds. Since the tangent to $R_6$ at $.5$ is
$1/2+A(d)$, this gives
\[
 -p/2+(p+Q)R_6(d)+di/2\le A(d)p+Q+di/2 .
\]

Taking the convex combination with weights $.64,.36$ gives
\[
 .64(p/2+Q/5+di/10)+.36(A(d)p+Q+di/2)
             =B(d)p+.488Q+.244di .
\]
Add $b/4+\mathcal E$ and use \eqref{v4tail:lengths}. The
local term is $E_4(d)$, so Lemma~\ref{v4tail:ledger}
gives the convex upper bound
\begin{equation}\label{v4tail:short}
 \begin{aligned}
 S(d)={}&y'/4+B(d)p'+.244dX'
       +.02(6B(d)-3+\beta_{\rm in})_+\\
       &\quad +.5625(.4-d)_+(D'-.54).
 \end{aligned}
\end{equation}
In the marked case substitution of $\nu=.000090$ gives upper
bounds $.269656,.266271,.269796$ at $.26,.4,.5$, respectively.
Thus both short terms have exponent below $.27$.

\paragraph{Two long inverse factors.}
Apply Cauchy--Schwarz and \eqref{v4tail:moments} to $I_r,I_s$.
Use the pointwise exponent $dm/2$ for $F_m$. Including
$U^{-1/2}$, we obtain
\[
 \begin{aligned}
 -p/2+\tfrac12(E(r)+E(s))+dm/2
 &=-p/3+5Q/6+5i/12-(5/12-d/2)m\\
 &\le-p/3+5Q/6+5i/12-m/6 .
 \end{aligned}
\]

In the lower bound for $p+\lambda_0$ we need the original
length of $\mathfrak b$, before removing any divisors. Put
\[
 A=D'-d_0-[w],\quad B_1=X'+[V]-i,\quad
 \eta_1=p+\lambda_0-y'+[k]-i+d_0,\quad
 \Delta_b=y'-[k]-b .
\]
These numbers are nonnegative by \eqref{v4tail:lengths}.
Adding $b/4+\mathcal E$ gives the bound
\begin{equation}\label{v4tail:long}
 \begin{aligned}
 &D'/3+(X'-y')/12-[C_\p]-(3-\beta_{\rm in})G
                 -(a-1/3)\lambda_0\\
 &\hspace{19mm}{}-A/3-B_1/12-\eta_1/3-\Delta_b/4-m/6 .
 \end{aligned}
\end{equation}
Indeed substitution for $p$ in $-p/3$ contributes
$+\lambda_0/3$, giving $-\lambda_0/12$ in total for $a=5/12$.
The terms $6G+[\epsilon_\p+h_\p]$ in \eqref{v4tail:lengths}
are already included in $\eta_1$.

\begin{corollary}[The remaining inverse ranges]\leavevmode\label{v4tail:conclusion}
\resultmark{Corollary}{The remaining inverse ranges}
In each unmarked case of \eqref{v4tail:cases} the entire
reflected sum has exponent at most $.27$.
In the marked case the same bound holds except possibly
for the product with two long inverse factors. The latter
satisfies \eqref{v4tail:long}, with
$D'/3+(X'-y')/12=.27+11\nu/4$.
\end{corollary}
\begin{proof}
In the two unmarked cases, \eqref{v4tail:exceptional},
\eqref{v4tail:unmarked}, \eqref{v4tail:short} and
\eqref{v4tail:long} give the following upper bounds, rounded
upwards.
\[
 \setlength{\arraycolsep}{3pt}
 \begin{array}{c|cc|cc|cc|c}
 \beta_{\rm in}&\multicolumn{2}{c|}{\text{exceptional}}&
 H(0)&H(.4)&S(.4)&S(.5)&D'/3+(X'-y')/12\\ \hline
 11/12&.220834&.269167&.217075&.242429&.241337&.243494&.2475\\
 7/8&.240607&.251364&.254915&.269507&.266387&.269506&.2700
 \end{array}
\]

In particular $6B(.5)-25/12=1/60>0$, so the positive part
in \eqref{v4tail:short} contributes even at this endpoint
in the first line. Convexity gives the bounds on the entire
intervals.

In the marked case use Lemma~\ref{ex:07:exceptional} and
\eqref{v4tail:short}, together with \eqref{v4tail:marked}
for $\nu\le.000082$ and \eqref{v4tail:sharp} for
$.000082<\nu\le.000090$. The latter uses the additional
hypothesis on finite twists stated after \eqref{v4tail:cases}.
The remaining constant follows from \eqref{v4tail:scales}.
Lemma~\ref{ex:05:short} covers $d_0\le.54$ and
Lemma~\ref{v4tail:cut} covers the two discarded ranges for
$d_0\ge.54$. Proposition~\ref{ex:05:reduction} with $E_0=.27$
now gives the asserted bound for the entire unmarked sum.
In the marked case apply the same summation to the terms
already bounded by $Z^{.27+o(1)}$, keeping the sum over the fixed
choices for the product with two long inverse factors.
\end{proof}

\paragraph{Summation over the fixed prime sets.}
For the application in Section~\ref{mark20} we need a form of
\eqref{v4tail:long} which retains the sum over $R$. At each
$R$ choose one set of dyadic ranges and weights giving at
least half the supremum of the normalized majorant
\[
        Z^{\mathcal E+o(1)}U^{-1/2}
                      \sum_u|A_u F_m I_r I_s| .
\]
We use only terms satisfying \eqref{v4tail:marks}. At each
$R$ fix the outer divisors $a_0,j_0,h_b,h_c$, the local
parameters, the dyadic ranges and the separated weights.
For fixed $u,s_0$ the divisor bound controls the sum over
$b'_1,c'_1,r_0,h_0,h_1$ in the weight of $u$. Then use
$\sum_{s_0}q_{s_0}^{-2}<\infty$. For these inner divisors only
the dyadic ranges need be independent of $u$.

Impose the support condition on the marked divisors of
$B_{\rm ext}$ before enlarging the ranges for the moment
estimates. After removing $q_R^{-1}$ the remaining majorants
outside the displayed expression have sum $Z^{o(1)}$ at each
$R$. Normalize the seminorms before making the choice at $R$.
Their orders may increase sufficiently slowly along a sequence
by fixing successively each error exponent and the orders
it requires.

Partition the remaining $u$ according to the magnitudes of
all factors, including each prime sum. Values below $Z^{-10}$
are negligible by absolute summation. Indeed the lengths
sum to at most $y'+X'$, and \eqref{v4tail:lengths} with
$T\le w+1$ bounds the number of $u$. Write $u=u_*v_*^6$ with
$u_*$ sixth-power-free and $u_*Q_b=\widetilde u\,a_6^6$
with $\widetilde u$ sixth-power-free. Refine the partition by
the lengths of both sixth roots and by the unit sector.

Group the ideals $R$ according to the lengths, the bracket
sums including $[1]$, the fixed characters, the indices of the
remaining marked divisors, the magnitude exponents and the
exponent for the number of $u$. For a fixed mesh there are
boundedly many classes. Letting the mesh tend to zero
sufficiently slowly keeps their number $Z^{o(1)}$.

On such a class let $j$ be the exponent for the number of $u$
at each $R$. Write $l_A,l_r,l_s$ for the exponents of
$|A_u|,|I_r|,|I_s|$ and $-\rho_R$ for that of $\sum_R q_R^{-1}$.
Thus $\#\{R\}=Z^{[1]-\rho_R+o(1)}$. Put
\[
 \delta_A=b/4-l_A,\qquad
 \delta_t=\tfrac12\big(p/6+5(t+Q)/6-j\big)-l_t
                              \quad(t=r,s).
\]
The two numbers $\delta_r,\delta_s$ refer to the two inverse
factors separately, even when $r=s$. These numbers,
$\delta_A$ and $\rho_R$ are nonnegative by
\eqref{v4tail:cap}, \eqref{v4tail:moments} and harmonic
summation. In the marked case a contribution of exponent
at least $.27$ requires
\begin{equation}\label{v4tail:loss}
 \begin{aligned}
 [C_\p]+2.145G+\lambda_0/12+A/3+B_1/12
    &+\eta_1/3+\Delta_b/4+m/6\\
    &+\delta_A+\delta_r+\delta_s+\rho_R\le11\nu/4 .
 \end{aligned}
\end{equation}

Indeed the restricted sum over $u$ before normalization has
exponent at most $j+l_A+l_r+l_s+m/4$. Substituting for
$l_A,l_r,l_s$ in this expression and summing the weights
$q_R^{-1}$ subtracts $\delta_A+\delta_r+\delta_s+\rho_R$
from the bound in \eqref{v4tail:long}. In particular the
weights are common to the twists for each selected $R$, and
the count precedes reduction of $u$ modulo sixth powers.

\subsection{The unmarked comparison and the preliminary bound}\label{sec:prelim}

The upper bound in Corollary~\ref{v4tail:conclusion} contradicts
\eqref{v4high:force} if a zero lies to the right of $b(y')$.
We apply this comparison twice. The first choice of $y'$ gives
the hypothesis on the zero abscissae needed for the second.

\begin{proposition}[A preliminary zero-free half-plane]\leavevmode\label{prop:v4prelim}
\resultmark{Proposition}{A preliminary zero-free half-plane}
Using the results in Section~\ref{intro:inputs}, for every number
field $K$ containing $\mu_{12}$ and every unitary Hecke
character $\psi$,
\[
 \beta_\psi\le\frac{2797}{3300}.
\]
The first unmarked comparison alone gives
$\beta_\psi\le511/600<171/200$.
\end{proposition}
\begin{proof}

We use only the two cases with $J=0$ in \eqref{v4tail:cases}.
The first rests on the initial half-plane of
Lemma~\ref{ex:04:start}.

Finite-order characters and their norm twists are covered by
\cite[Corollary~1.2]{E} and the nonvanishing on the line
$\Real s=1$ in \cite[\S2.2]{ERH1922}. Otherwise choose the
orientation of Section~\ref{v4ref:initial}.

Lemma~\ref{ex:04:start} with $u=1$ gives the initial
zero-free half-plane $\Real s>11/12$. In the proof of
\eqref{v4shift:tail} the inverse estimate of
Lemma~\ref{v4shift:base} at $U=1$ gives, for fixed $\eta>0$,
\[
 |P_{1,2D}(s)-P_{1,D}(s)|
  \ll_\eta D^{-\eta/2}(1+|\im s|)^A
 \qquad(11/12+\eta\le\Real s\le2).
\]
Thus the differences with $D=2^j$, $j\ge0$, are locally
uniformly summable in $\Real s>11/12$. The limit of
$P_{1,2^j}$ times $F_1(s)=L_K^S(s,\lambda_1)$ in the chosen
orientation is one on $\Real s>1$ by absolute convergence.
Both factors are holomorphic on $\Real s>11/12$, so the
identity theorem gives the same equality there. The Euler
factors omitted at $S$ are nonzero throughout $\Real s>0$.

The resulting bound $11/12$ is invariant under conjugation
and norm twists. It applies to every fixed character occurring
in \eqref{v4tail:cases}, including the sixth power in the
signed sum. Indeed $\zeta^6$ has angular weight $48l\ne0$
at a place where the weight of $L$ is $l\ne0$, by
Lemma~\ref{v4norm:orientation}. Every finite twist of either
character in \eqref{v4tail:columns} is still nontrivial on
the connected norm-one component. The argument up to this
point is independent of any earlier bound for infinite-order
characters and of Lemma~\ref{v4shift:products}.

Take $J=0$. If $\beta_\psi>b(y')=11/12-y'/2$, the lower
bound \eqref{v4high:force} has exponent strictly greater
than $.27$. In each unmarked case of \eqref{v4tail:cases},
once the corresponding $\beta_{\rm in}$ is available,
Corollary~\ref{v4tail:conclusion} gives an upper bound
$\preceq Z^{.27}$. Thus
\[
 \begin{array}{c|c|c}
 \beta_{\rm in} & y' & b(y')\\ \hline
 11/12&13/100&511/600\\
 7/8&38/275&2797/3300 .
 \end{array}
\]
The first line holds for every character under consideration.
Since $511/600<7/8$, it gives both the hypothesis for the
second line and the boundary of
\cite[Theorem~1.2, p.~2]{HuQRH} over these fields.

In each comparison the character and test functions are
fixed before $Z$ tends to infinity. Apply the preceding
nonvanishing assertion to each finite twist separately,
enlarging $S$ for that assertion alone if necessary.
For families of increasing conductor, keep the original
$S$ fixed and use the uniform conductor estimates of
Section~\ref{sec:shifts} and Lemma~\ref{v4shift:buffer}.
\end{proof}

We may therefore use $171/200$ in the marked comparison and
apply Lemma~\ref{v4shift:buffer} inside the resulting zero-free
boxes. The moment and density estimates apply to families
of varying conductor with the uniformity stated in
Section~\ref{sec:shifts}.

\part{Sextic twists and the transfer of prime factors}\label{part:rows}
\section{Sextic character sums over a subset of the twists}\label{v4op:section}

The second moments in \eqref{v4tra:norms} involve products of
Dirichlet polynomials with a common sextic twist. We bound the
operator norm of the character matrix on an arbitrary set of
sixth-power-free parameters $u$. The number of distinct tuples
$(u_2,u_3,u_4,u_5)$ in the factorization $u=\prod_{i=1}^5u_i^i$
enters the second of our two bounds. This distinction is useful
when many of the parameters have the same prime factors of
multiplicity at least two.

For a family defined by prescribing prime products of positive
total length see \cite[Theorem~3.10, (3.26), p.~14]{LiuSel}.
The large sieve in \cite[Theorem~1.1, p.~2]{dF} concerns two
indices both free of $n$th powers. Here the argument $a$ of
the character may contain arbitrary powers. We apply duality
and Lemma~\ref{ex:08:orbit} in the $a$ variable. Summing over
all four higher factors gives the term $U^{A+2Q}$ in
\eqref{v4op:full} at every length of $a$. Restricting to
the tuples occurring in the given family and using
Lemma~\ref{ex:08:kernel} gives $U^{A+Q+g}$ and the term
involving $h_k$ in \eqref{v4op:thin}. Corollary~\ref{v4op:count}
converts both bounds into inequalities for the size of the
family.

\subsection{Two bounds for the operator norm}

The reciprocity law of Section~\ref{v4norm:arithmetic}
allows us to sum over $a$ by duality. For a fixed tuple
$(u_2,\ldots,u_5)$, the number of possible ideals
$u_1$ will determine the size of the off-diagonal terms.
We state the estimates with separate bounds on this number
and on the norm of $u_1$.

Use the prescribed generators of Section~\ref{v4shift:setup},
as in \cite[Proposition~3.1(i)--(iii), pp.~6--7]{HuQRH}
and \cite[\S2.1, pp.~6--7]{ERH1922}.
Thus $K\supset\mu_{12}$,
$\mathcal O=\mathcal O_{K,S}$ is principal, and $S$ contains the
infinite places and the primes over $6$ or dividing the different.
Both $u$ and $a$ are integral exterior ideals. We write
$q_a=\N a$ and represent $a$ in an element argument by its
prescribed generator, unique modulo $\Gamma=(\mathcal O^\times)^6$.
Define the matrix $C$ by
\[
  \vartheta_b(y)=\chi_b[y]=(y/b)_6,\qquad
  C_{u,a}=\vartheta_a(u)=\vartheta_u(a).
\]

The generators are multiplicative modulo $\Gamma$ and the last
equality is reciprocity. At a common prime both entries are zero.
In powers of symbols we retain the zero on nonunits, including
when the exponent is divisible by six. A negative exponent on a
unit means the corresponding power of the conjugate symbol.

Lengths are bounded and measured to base $U\to\infty$.
A dyad of length $t$ means $q_a=U^{t+o(1)}$. In this section
$F\preceq G$ means $|F|\ll_\eps U^\eps G$ for each fixed
$\eps>0$. This convention absorbs the logarithmic number of
dyads in a polynomial range of norms. We fix the integer $k$
in \eqref{v4op:thin}, the prime length $x>0$ and the numbers
of factors and repetitions in each application of
Lemma~\ref{v4op:columns} before letting $U\to\infty$.
All implicit constants may depend on these fixed data.

\begin{theorem}\leavevmode\label{v4op:matrix}
\resultmark{Theorem}{The norm of a sextic character matrix}
Let $\mathcal U$ be a set of distinct sixth-power-free ideals
\[
 u=\prod_{i=1}^5 u_i^i,\qquad
 u_i\ \text{squarefree},\qquad (u_i,u_j)=1\quad(i\ne j).
\]
On fixed dyads let $u_1$ have length $A'\le A$ and
$u_2u_3u_4u_5$ have length $Q$. Suppose the tuples
$(u_2,u_3,u_4,u_5)$ take at most $U^{g+o(1)}$ distinct values,
each with multiplicity at most $U^{R+o(1)}$. For $u\in\mathcal U$
and $a$ ranging over a norm annulus of length $N$, we have
\begin{equation}\label{v4op:full}
 \|C\|_{\rm op}^2\preceq
 U^N+U^{A+2Q}+U^{N/2+Q/2+R}.
\end{equation}

For every fixed integer $k\ge1$ put
\[
 h_k=\max\left\{\frac g2+\frac{A-R}{k},\
                     g+\frac{A/2-R}{k}\right\}.
\]
Then
\begin{equation}\label{v4op:thin}
 \|C\|_{\rm op}^2\preceq
 U^N+U^{A+Q+g}+U^{N/2+R+h_k}.
\end{equation}
The bounds hold also for the conjugate matrix and for a fixed
unit sector. Both right sides are nondecreasing in $A$ and $N$.
\end{theorem}

When $A+2Q\le N$, the term $U^{A+2Q}$ in \eqref{v4op:full}
is bounded by $U^N$. We retain both terms for $A+2Q>N$.
If only an upper bound for the length of $a$ is
known, apply duality and add the squared norms over the dyads
of $a$. Multiplying the prescribed generators of all $u$ by
one $S$-unit multiplies $C_{u,a}$ by a number of modulus one
depending only on $a$. This proves the assertion about a fixed
sector. There are only finitely many sectors.

\subsection{Character sums and orbital Poisson summation}

Two different sums occur in the expansion of the dual norm
in \eqref{v4op:positive}. Poisson summation over the orbits
of $\Gamma$, reciprocity and M\"obius inversion separate the
two squarefree factors $c_1,c'_1$ defined below. We then
estimate correlations in the new variables by a square-root
bound for finite-order characters, as in the proof of
Lemma~\ref{v4shift:twists}.

\paragraph{Finite-order characters.}
We give the conductor dependence in the logarithm estimate
of \cite[\S2.2, (2.1), p.~8]{ERH1922}. We use finite-order ERH
\cite[Corollary~1.2]{E} and nonvanishing on $\Real s=1$ as
in Section~\ref{sec:notation}.

\begin{auxlemma}[A smooth finite-order character sum]\leavevmode\label{ex:08:finite}
\resultmark{Lemma}{A smooth finite-order character sum}
Let $\xi$ be a primitive nonprincipal finite-order Hecke
character of conductor norm $q$. Let $E$ be an integral
ideal of $\mathcal O_K$ divisible by the finite primes of
$S$ and all primes at which Euler factors are omitted. Fix
$B\ge1$. For $1\le X,q,\N E\le U^B$ and a fixed smooth
annular weight $V$,
\begin{equation}\label{v4op:finite}
 \sum_{(a,E)=1}\xi(a)V(q_a/X)\preceq X^{1/2}.
\end{equation}

The implicit bound is uniform for $V$ in a bounded subset of
$C^2$ on a fixed compact annulus.
\end{auxlemma}
\begin{proof}
For $0<\delta<1/4$ use the logarithm of $L(s,\xi)$ defined
by continuation of the Euler series to $\Real s>1/2$.
On the disk about $2+it$ of radius $3/2-\delta/4$, the
functional equation, Stirling's formula and convexity bound
its real part above by $O_\delta(\log(q(3+|t|)))$.
Lemma~\ref{ex:02:disk} gives the same bound for the modulus
on the disk of radius $3/2-\delta/2$.

On the disk of radius
$1/2$ the Euler series is bounded. Hadamard's three circles
theorem at radius $3/2-\delta$ now gives
\[
 \sup_{1/2+\delta\le\sigma\le2}|\log L(\sigma+it,\xi)|
 \ll_\delta \bigl(\log(q(3+|t|))\bigr)^{\theta_\delta},
 \qquad \theta_\delta=\frac{\log(3-2\delta)}{\log(3-\delta)}<1 .
\]
Thus
\[
 |L(1/2+\delta+it,\xi)|\ll_{\delta,\eps}
             (q(3+|t|))^\eps,\qquad
 \prod_{\p\mid E}(1-q_\p^{-1/2})^{-1}\preceq1 .
\]
For the product separate the finitely many primes with
$(1-q_\p^{-1/2})^{-1}>q_\p^\eps$. The remaining product
is at most $(\N E)^\eps$.

Mellin inversion on $\Real s=2$
and a shift to $1/2+\delta$ give
\[
 \left|\sum_{(a,E)=1}\xi(a)V(q_a/X)\right|
 \ll_{\delta,\eps} \|V\|_{C^2}X^{1/2+\delta}(q\N E)^\eps .
\]
Here $0<\eps<1$, and two logarithmic integrations by parts
on a fixed annulus give the integrable majorant
$(1+|t|)^{-2+\eps}$ and vanishing horizontal integrals.
Given $\rho>0$, choose $B(\delta+2\eps)<\rho$ before
taking $U\to\infty$. The resulting factor is at most $U^\rho$,
which proves \eqref{v4op:finite}.
\end{proof}

For the principal character the trivial bound is $O_V(X)$
by the ideal count. A product of symbols in the variable $a$
satisfies \eqref{v4op:finite} whenever some exterior
prime has nonzero total exponent modulo six. In fact, by
reciprocity the primitive character is the Kummer character
of the product of the radicands with the indicated exponents,
as in Section~\ref{v4norm:arithmetic} and
\cite[\S2.1, p.~7]{ERH1922}.
At that prime the local valuation is nonzero modulo six,
so tame inertia acts nontrivially. Its exterior conductor is
squarefree, and at $S$ the local sixth-power classes form a
fixed finite group. Primes at which the exponent cancels
but a symbol vanishes are put in $E$.

\paragraph{The sum over orbits.}
We use the orbital summation formula of
\cite[Lemma~3.6, (3.31), p.~15]{HuQRH}, also given in
\cite[(2.3), p.~9]{ERH1922}. Take the continuous character
trivial and impose no additional coprimality conditions.
We specify the normalization. Let
$K_S=\prod_{v\in S}K_v$, $T_0=\ker|\cdot|_S$ in $K_S^\times$,
and choose $\ell_t$ of norm $t$ with finite components one
and equal positive complex components. Use the trace additive
character $\mathrm e_S$ and self-dual measure, with a minus
sign in the Fourier transform of a test. The lattice
$\mathcal O\subset K_S$ is self-dual of covolume one, by
adelic Poisson summation \cite[Lemma~4.2.4, p.~333]{TateThesis}
with the self-dual integral tests outside $S$. The quotient
$T_0/\Gamma$ is compact by the
$S$-unit theorem and the compactness argument in
Section~\ref{v4norm:arithmetic}.

Take a nonnegative smooth $W$ supported
on a compact annulus and equal to one on the rescaled annulus
of summation. Choose $\varphi_0\in C_c^\infty(T_0)$ of integral
one and put
\[
 \varphi(y)=W(|y|_S)\varphi_0(y/\ell_{|y|_S}),\qquad
 W^\vee(t)=\int_{T_0}\widehat\varphi(z\ell_t)\,d^\times z .
\]
Extend $\varphi$ by zero. For a $\Gamma$-invariant function
$P$ modulo $F$, write
\[
 \widehat P(h)=\sum_{x\bmod F}P(x)\mathrm e_S(hx/F).
\]
\begin{auxlemma}[Orbital Poisson summation]\leavevmode\label{ex:08:orbit}
\resultmark{Lemma}{Orbital Poisson summation}
With the preceding notation suppose $\widehat P(0)=0$.

For $Y>0$ we have
\begin{equation}\label{v4op:orbit}
 \sum_{[x]} P(x)W(|x|_S/Y)
   =\frac Y{q_F}\sum_{[h]}\widehat P(h)
                 W^\vee(Y|h|_S/q_F),
\end{equation}
where $[x]$ and $[h]$ run over the nonzero orbits of
$\mathcal O$ under $\Gamma$. For all integers $i,J\ge0$,
\begin{equation}\label{v4op:decay}
 |(t\partial_t)^iW^\vee(t)|
 \ll_{i,J}(1+|\log t|)^{O_S(1)}(1+t)^{-J}.
\end{equation}
\end{auxlemma}
\begin{proof}
Apply lattice Poisson summation on each coset of $F\mathcal O$
with test $\varphi(xz/\ell_Y)$. Integrate over $z\in T_0/\Gamma$
and unfold the orbits. The transformed argument is
$\ell_Y h/(Fz)$, of norm $Y|h|_S/q_F$. The terms at zero
vanish by $\varphi(0)=\widehat P(0)=0$. This gives
\eqref{v4op:orbit}.

To prove \eqref{v4op:decay}, partition the logarithms of
the local norms into unit intervals. Fixing the sum of the positive parts of their lower
endpoints in $[l,l+1)$ leaves $O_S((1+l+|\log t|)^{O_S(1)})$
boxes of bounded measure on the norm fiber. Here
$l\ge\max(0,\log t)-O_S(1)$ and Schwartz decay gives
$O_J(\exp(-(J+1)l))$ on each box. Summing over $l$
gives the asserted bound. The same argument applies after
differentiation along $\ell_t$.
\end{proof}

\subsection{Duality and separation of the two squarefree parts}

The orbital formula \eqref{v4op:orbit} gives a Gauss sum
for a product of two sextic characters, one conjugated.
Primes dividing $u$ exactly once and absent from $u'$ have
exponent $1$. Exchanging $u,u'$ gives exponent $-1$.
Consequently the mutual character factor is trivial on
coprime pairs. This permits separate
estimates for the two sums in Cauchy--Schwarz.

\begin{proof}[Proof of \eqref{v4op:full} in Theorem~\ref{v4op:matrix}]
By duality it suffices to bound
\[
 \sum_{q_a\asymp X}\left|\sum_{u\in\mathcal U}
              \alpha_u C_{u,a}\right|^2,\qquad
 \sum_{u\in\mathcal U}|\alpha_u|^2=1,\quad X=U^{N+o(1)} .
\]
By positivity this sum is at most
\begin{equation}\label{v4op:positive}
 \sum_{[x]} W(|x|_S/X)
              \left|\sum_{u\in\mathcal U}\alpha_u\vartheta_u(x)\right|^2 .
\end{equation}
Every prescribed representative occurs in \eqref{v4op:positive},
and all further contributions are nonnegative. Since there are
$|\mathcal O^\times/\Gamma|$ orbits per ideal and the squared
coefficients sum to one, the diagonal $u=u'$ contributes
$\preceq U^N$.

For $u\ne u'$ put
\[
 d_{ij}=(u_i,u'_j),\qquad
 c_i=u_i/\prod_j d_{ij},\qquad c'_j=u'_j/\prod_i d_{ij}.
\]
The displayed factors are squarefree and pairwise coprime.
Subdivide their norms into dyads, treating the unit ideal
separately in each variable. Put
\[
 D=\sum_{i,j}\log_U q_{d_{ij}},\qquad
 D_0=\sum_i\log_U q_{d_{ii}},\qquad J_0=\prod_i d_{ii}.
\]

In $\vartheta_u(x)\overline{\vartheta_{u'}(x)}$ the exponents
on $c_i,c'_j,d_{ij}$ are $i,-j,i-j$, respectively. The factors
$d_{ii}$ contribute only the condition $(x,J_0)=1$. For each
of the other nonunit factors $b$, let $\nu_b$ be its nonzero
exponent modulo six. Set
\[
 F=\prod_b b,\qquad P(x)=\prod_b\vartheta_b(x)^{\nu_b},
 \qquad f=\log_U q_F=2(A'+Q)-D-D_0+o(1).
\]
Since $u\ne u'$, at least one such factor occurs.
Thus $P$ is primitive modulo $F$ and $\widehat P(0)=0$.
Expand $\one_{(x,J_0)=1}$ over divisors $\delta\mid J_0$,
put $e=\log_U q_\delta$ and replace $x$ by $\delta x$.
This introduces $\mu(\delta)P(\delta)$.

Apply Lemma~\ref{ex:08:orbit} with $Y=X/q_\delta$. On dividing
$\widehat P(h)$ by $\sqrt{q_F}$ we obtain the following
scalar and frequency range, for fixed $\eta>0$,
\[
  \frac{X}{q_\delta\sqrt{q_F}}=U^{N-e-f/2+o(1)},\qquad
  \log_U|h|_S\le K_1+\eta+o(1),\qquad K_1=f-N+e ,
\]
up to a negligible remainder. On a fixed product of dyads put
$Y_*=\max(q_\delta q_F/X)$ and retain $|h|_S\le U^\eta Y_*$.
Enlarge $B$ so that $Y_*\le U^B$ and the sum of the
absolute outer coefficients, including the scalar, is
at most $U^B$.

This is possible by the ideal count and
$\|\alpha\|_2=1$. For a tail $O(U^{-M})$ choose an integer
$J_1>(2B+M)/\eta$ and use \eqref{v4op:decay} with $J=J_1+3$.
The discarded kernel is
$\ll U^{-\eta J_1}(1+|h|_S/U^B)^{-2}$, and the sum of
the last weight over the orbits is $O(U^B)$.
If $U^\eta Y_*<1$ there are no remaining frequencies.
Write $h=\upsilon t$ in a fixed unit sector, with $t$
prescribed and $\upsilon\in\mathcal O^\times/\Gamma$, and
divide the range of $q_t$ into dyads. Replacing norms by
the upper endpoints in length inequalities changes them by
$O(1/\log U)$.

Choose the generator of $F$ to be the product of the
generators of the factors $b$. Writing $x=\sum_b x_b F/b$ modulo $F$ gives
\begin{align}
 \frac{\widehat P(h)}{\sqrt{q_F}}
 &=\prod_b \tau_{\nu_b}(b)\,
              \overline{\vartheta_b(h)^{\nu_b}}
      \prod_{\{b,b'\}}\vartheta_b(b')^{\nu_b+\nu_{b'}},
       \label{v4op:crt}\\
 \tau_\nu(b)&=q_b^{-1/2}\sum_{y\bmod b}
                   \vartheta_b(y)^\nu\,\mathrm e_S(y/b).
       \notag
\end{align}
The second product runs over unordered pairs. Its exponent
$\nu_b+\nu_{b'}$ follows from
$\vartheta_b(b')=\vartheta_{b'}(b)$. At each prime the
additive character is primitive and the multiplicative
character nontrivial. By orthogonality the Gauss sum has
modulus $\sqrt{q_\p}$ at a unit frequency and vanishes at a
nonunit frequency. Hence $|\tau_{\nu_b}(b)|=1$ and the zeros
of $\widehat P(h)$ are accounted for by the symbols at $h$.

Put $c=c_1$, $c'=c'_1$. Their exponents add to zero, so
their mutual factor is one for $(c,c')=1$. Include the
coprimality condition by writing
\[
             \one_{(c,c')=1}=\sum_{l\mid c,c'}\mu(l).
\]
For each $l$ extend the expression to all $c,c'$ with
$l\mid c,c'$, keeping the other local conditions. Impose no
further condition $u\ne u'$ on these pairs. The terms with
$(c,c')\ne1$ sum to zero over $l$, including a possible
$u=u'$ with $c=c'\ne1$. For $c=c'=1$ the original choice
of a nonunit factor in $F$ already precludes $u=u'$.
Thus \eqref{v4op:crt} is used only on its coprime domain.

Fix $d_{ij},\delta,l$ and put
$\mathbf r=(c_2,\ldots,c_5)$, $\mathbf s=(c'_2,\ldots,c'_5)$.
The only factor in \eqref{v4op:crt} coupling $c$ to
$t,\mathbf s$ is
\begin{equation}\label{v4op:interaction}
 B_c(t,\mathbf s)=
 \overline{\vartheta_c(t)}
       \prod_{i=2}^5\overline{\vartheta_c(s_i)^{i-1}} .
\end{equation}
The exponents $i-1$, $2\le i\le5$, already enforce
$(c,s_i)=1$. Include $\overline{\vartheta_c(\upsilon)}$,
the Gauss sum at $c$, the symbols at $\delta,d_{ij}$ and
the factors involving $c,\mathbf r$ in the coefficient of $c$.
On the other side the corresponding factor is
$\overline{B_{c'}(t,\mathbf r)}$. The symbol for the unit
ideal is identically one.

Before applying Cauchy--Schwarz, separate
$W^\vee(Xq_t/(q_\delta q_F))$ on the fixed dyads. Multiply
by a smooth cutoff on each slightly enlarged logarithmic
interval and expand in Fourier series. For $s$ coordinates
integrate by parts $s+2$ times in a coordinate of largest
frequency. By \eqref{v4op:decay} the coefficients satisfy
\[
 |a_{\mathbf n}|\ll U^{o(1)}(1+|\mathbf n|)^{-s-2},
 \qquad \sum_{\mathbf n\in\Z^s}|a_{\mathbf n}|\le U^{o(1)} .
\]
Each exponential has modulus one.
The factors $q_b^{-1/2}$ in the scalar separate exactly after
extracting their dyadic sizes. The cutoff $U^\eta Y_*$ is
common to the box. Thus the coefficient of $c$ in each mode
satisfies $|\beta_c|\ll|\alpha_u|$ and is independent of
$t,\mathbf s$.

More explicitly, apart from the scalar, each mode is bounded
by the geometric mean of two sums of squares. The first is
\begin{equation}\label{v4op:firstsquare}
 \sum_{(d_{ij}),\delta,l,\mathbf r}
      \ \sum_{t,\mathbf s}
           \left|\sum_c\beta_c B_c(t,\mathbf s)\right|^2 ,
\end{equation}
and the second interchanges the two sides. Indeed apply
Cauchy--Schwarz over the divisors, the two tuples and the
frequency, using that the remaining factors outside the
two inner sums have modulus at most one. Conditions on
$\mathbf r,\mathbf s,t$ alone can now be dropped by
positivity. Those on $c$ arising from $u$, the fixed
divisors and $l\mid c$ remain in $\beta_c$.

For each choice of the outer indices in \eqref{v4op:firstsquare},
the tuple $(u_2,\ldots,u_5)$ is fixed. Thus the support
$\mathcal C$ of $\beta$ has size $\preceq U^R$. Furthermore,
\begin{equation}\label{v4op:divisors}
 \sum_{(d_{ij}),\delta,l,\mathbf r}\|\beta\|_2^2
      \preceq \sum_u|\alpha_u|^2 .
\end{equation}
Indeed for fixed $u$ the $d_{ij}$ divide $u_i$,
$\delta\mid J_0$, $l\mid c$, and its remaining factors are
determined. The ideal divisor bound applies with a fixed
number of choices of positions. The identical argument
works with $u'$ in the second square.

\paragraph{Summation over all tuples.}
In the inner square of \eqref{v4op:firstsquare} allow
$t,s_2,\ldots,s_5$ to range independently over exterior
ideals. Use nonnegative smooth majorants on the dyads, whose
lengths sum to $L\le K_1+\eta+Q+o(1)$. For
$c\ne\widetilde c$, a prime in the symmetric difference of
their supports has nonzero exponent in each of the five
correlations. Up to sign the exponents are $1,1,2,3,4$.

By Lemma~\ref{ex:08:finite} in each variable the off-diagonal
sum for each pair is $\preceq U^{L/2}$, and the diagonal
is $\preceq U^L$ per index. Since
$\|\beta\|_1^2\le|\mathcal C|\|\beta\|_2^2$, we obtain
\[
 \sum_{t,\mathbf s}\left|\sum_c\beta_c B_c(t,\mathbf s)\right|^2
 \preceq (U^L+U^{L/2+R})\|\beta\|_2^2 .
\]
Use \eqref{v4op:divisors} on both sides and restore the
scalar. Up to $O(\eta)+o(1)$ the exponents are at most
\[
 \begin{aligned}
 N-e-f/2+L&\le f/2+Q\le A'+2Q,\\
 N-e-f/2+L/2+R&\le N/2+Q/2+R .
 \end{aligned}
\]
Adding the original diagonal and letting $\eta$ decrease
to zero proves \eqref{v4op:full}.
\end{proof}

\paragraph{Summation over the tuples occurring in the family.}
For the bound \eqref{v4op:thin} retain in
\eqref{v4op:firstsquare} only the set $\HH$ of possible
tuples $\mathbf s$ for the fixed divisors. We have
$|\HH|\preceq U^g$ because the factors removed from the
$u'_i$ are fixed. Sum over this set independently of $c,t$,
keeping the zeros of \eqref{v4op:interaction}. Majorize the
dyad of $t$ by a smooth weight. The diagonal contributes
$\preceq U^{K_1+\eta+g}$ per index. Off the diagonal the sum
over $t$ is $\preceq U^{(K_1+\eta)/2}$ by
\eqref{v4op:finite}. Reciprocity leaves, up to conjugation,
the kernel
\[
 T(c,\widetilde c)=\sum_{\mathbf s\in\HH}
       \xi_{\mathbf s}(c)\overline{\xi_{\mathbf s}(\widetilde c)},
 \qquad \xi_{\mathbf s}(c)=\prod_{i=2}^5\vartheta_{s_i}(c)^{i-1}.
\]
Only $|\HH|$ and the restrictions on a single tuple enter
the following estimate. The sum over $c,\widetilde c$ may
be enlarged to all ideals, including those with square
factors, since the summands are nonnegative.

\begin{auxlemma}[Moment of the correlation kernel]\leavevmode\label{ex:08:kernel}
\resultmark{Lemma}{Moment of the correlation kernel}
Let $\HH$ have size $\preceq U^g$ and consist of tuples
$(s_2,\ldots,s_5)$ of pairwise coprime squarefree exterior
ideals of polynomial norm. For the kernel $T$ defined above,
$Y=U^{A'+o(1)}$ and every fixed integer $k\ge1$, we have
\begin{equation}\label{v4op:trace}
 \sum_{q_c,q_{\widetilde c}\le Y}|T(c,\widetilde c)|^{2k}
       \preceq U^{2A'+kg}+U^{A'+2kg}.
\end{equation}
\end{auxlemma}
\begin{proof}
Majorize both ranges by the same sum of smooth dyadic tests
$V$ on all ideals. Expanding gives a sum over $\HH^{2k}$ of
\[
 \left|\sum_c V(q_c)
         \prod_{i=1}^k \xi_{\mathbf s^{(i)}}(c)
         \prod_{i=k+1}^{2k}\overline{\xi_{\mathbf s^{(i)}}(c)}
 \right|^2 .
\]

If some exterior exponent is nonzero modulo six,
Lemma~\ref{ex:08:finite} gives $\preceq U^{A'}$ per tuple list.
Otherwise each prime occurs at least twice in the list,
since the four entries of any one tuple are pairwise
coprime and squarefree and their four exponents are nonzero.

To count such lists, assign each prime its pattern
$\pi\in\{0,2,3,4,5\}^{2k}$, where $0$ means absence and the
other values specify the entry. Let $z_\pi$ be the product
of primes with that pattern, allowing $z_\pi=1$. Only patterns
with at least two nonzero positions are required. At position
$i$ let $F_i$ be the indicator of the possible lists
$(z_\pi:\pi_i\ne0)$ there. Choosing one tuple and factoring
its four entries into a bounded number of divisors gives
$\|F_i\|_2^2\preceq U^g$ for counting measure.

On dropping
the mutual coprimality of the pattern variables the count
is at most
\[
 \sum_{(z_\pi)}\prod_{i=1}^{2k}F_i((z_\pi)_{\pi_i\ne0})
     \le \prod_{i=1}^{2k}\|F_i\|_2\preceq U^{kg}.
\]
Indeed sum one variable at a time. For a variable occurring
in $m\ge2$ factors, apply H\"older with exponent $m$ and
bound each $\ell^m$ norm by its $\ell^2$ norm. The resulting
partial $\ell^2$ norms iterate to the full norms. The
trivial bound $\preceq U^{2A'}$ for these lists completes
\eqref{v4op:trace}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{v4op:matrix}]
Take $Y=U^{A'+o(1)}$ containing the support of $c$.
Apply H\"older with exponents $2k$ and $2k/(2k-1)$,
then Lemma~\ref{ex:08:kernel}, to obtain
\[
 \begin{aligned}
 \sum_{c,\widetilde c\in\mathcal C}
       |\beta_c\beta_{\widetilde c}T(c,\widetilde c)|
 &\le \|\beta\|_2^2|\mathcal C|^{1-1/k}
       \left(\sum_{q_c,q_{\widetilde c}\le Y}
                         |T(c,\widetilde c)|^{2k}\right)^{1/(2k)}\\
 &\preceq \|\beta\|_2^2 U^{R+h_k}.
 \end{aligned}
\]
Here the two exponents before replacing $A'$ by $A$ are
$R(1-1/k)+A'/k+g/2$ and $R(1-1/k)+A'/(2k)+g$.
Now apply \eqref{v4op:divisors} and the identical estimate
on the second side. The scalar satisfies, up to $o(1)$,
\[
 N-e-f/2+K_1+g\le A'+Q+g,\qquad
 N-e-f/2+K_1/2=N/2-e/2\le N/2 .
\]
Include the original diagonal. With $k,\eta$ fixed, take
the upper limiting exponent as $U\to\infty$ and then let
$\eta\downarrow0$. This proves \eqref{v4op:thin}.
\end{proof}

\begin{corollary}[Counting large character sums]\leavevmode\label{v4op:count}
\resultmark{Corollary}{Counting large character sums}
Suppose $\#\mathcal U=U^{j+o(1)}$ and a fixed vector $\lambda$
of squared norm $\preceq1$ satisfies
$|(C\lambda)_u|^2\ge U^{N/2-\omega-o(1)}$ for every $u\in\mathcal U$.
Then
\begin{equation}\label{v4op:counting}
 \begin{aligned}
 j+N/2-\omega&\le\max\{N,A+2Q,N/2+Q/2+R\},\\
 j+N/2-\omega&\le\max\{N,A+Q+g,N/2+R+h_k\}.
 \end{aligned}
\end{equation}
If $A+2Q\le1$, $j=g+R>1/2$, $g\le Q$, $1<N<2j$
and $\omega=0$, then $g=0$.
\end{corollary}
\begin{proof}
Sum the lower bound and apply Theorem~\ref{v4op:matrix}.
For the last assertion $R=j-g>1/2-Q\ge A/2$.
If $g>0$, choose a fixed $k$ large enough that $h_k<g$.
Then $A+Q+g\le1$ and all three entries of the second
maximum are strictly less than $j+N/2$.
\end{proof}

\subsection{Products with a common twist and the removal of sixth powers}

In \eqref{v4tra:norms} the twisting parameter is $up^2$.
To apply Theorem~\ref{v4op:matrix} we must remove its sixth
powers and count the pairs $(u,p)$ with a given reduced
parameter. For a sum over primes we can first restore the
omitted Euler factors and then take powers of the same sum.

Write $\mathcal B(N)$ for either right side of
\eqref{v4op:full} or \eqref{v4op:thin}, with the parameters
of a fixed set $\mathcal U$ of distinct sixth-power-free
ideals. Taking $p=1$ includes the unshifted case.

\begin{lemma}[Products with a common twist]\leavevmode\label{v4op:columns}
\resultmark{Lemma}{Products with a common twist}
Let $\mathcal I$ be a set of pairs $(u,p)$ with $u$ a
nonzero element of $\mathcal O$ modulo $\Gamma$ and $p$
an exterior ideal. In one fixed sector write, modulo $\Gamma$,
\[
 up^2=\upsilon u_* b^6,\qquad
 \upsilon\in\mathcal O^\times/\Gamma,\quad
 u_*\in\mathcal U,\quad q_b\le U^{v+o(1)} .
\]
Use prescribed generators for $u_*,b,p$. Take a fixed number
$m$ of Dirichlet polynomials with the same varying symbol.
Conjugate individual sums if necessary before taking the
absolute value of their product, so the product has the form
\begin{equation}\label{v4op:product}
 P(u,p)=\prod_{\nu=1}^m
 \left(\sum_{q_a\asymp X_\nu}
  \frac{b_\nu(a)}{\sqrt{q_a}}\,\overline{\vartheta_a(up^2)}
 \right),\qquad \prod_\nu X_\nu=U^{N+o(1)} .
\end{equation}

For fixed $b$ the scales $X_\nu$, index ranges and
coefficients $b_\nu$ are common to all pairs, with
$|b_\nu(a)|\preceq1$. They may include different fixed
unitary characters, finite twists, fixed exterior multipliers,
separate coprimality conditions, M\"obius factors and
restrictions to primes. Then
\begin{equation}\label{v4op:project}
 \sum_{(u,p)\in\mathcal I}|P(u,p)|^2
                    \preceq U^v\mathcal B(N).
\end{equation}
One may insert a smooth weight depending on the pair $(u,p)$
in the multiple sum, provided the weights have common compact
support in the rescaled positive orthant and logarithmic
derivatives of every fixed order bounded by $U^{o(1)}$.

Consider also the single prime sum of length $x>0$,
\begin{equation}\label{v4op:prime}
 \mathcal Q(u,p)=\sum_{\substack{a\ {\rm prime}\\ q_a\asymp X}}
           \frac{b_1(a)}{\sqrt{q_a}}\,
           \overline{\vartheta_a(up^2)},\qquad
 X=U^{x+o(1)},\qquad |b_1(a)|\preceq1 .
\end{equation}
The scale and coefficients, including the test function and
fixed coprimality conditions, are now independent of $u,p,b$.
Suppose that for each $u_*\in\mathcal U$ at least
one representative in $\mathcal I$ satisfies
$|\mathcal Q(u,p)|\ge U^{(1/4-d/2)x-o(1)}$ for a fixed $d<3/2$.
Then for each fixed positive integer $m$ the inequalities
\eqref{v4op:counting} hold with $N=mx$, $\omega=Nd$, where
$j$ counts distinct reduced parameters $u_*$. The exponent
$v$ does not occur in these inequalities.
\end{lemma}

\begin{proof}
For $a=\prod_\nu a_\nu$ the common character factor is
exactly
\[
 \prod_\nu\overline{\vartheta_{a_\nu}(up^2)}
      =\overline{\vartheta_a(\upsilon)}\,
         \overline{C_{u_*,a}}\,\one_{(a,b)=1}.
\]
Indeed a sixth power contributes one on units and zero
elsewhere. This holds also when $b$ and $u_*$ share primes
or one prime occurs repeatedly in $a$. Absorb the sector
factor by multiplying each $b_\nu(a_\nu)$ by
$\overline{\vartheta_{a_\nu}(\upsilon)}$.

For fixed
multipliers $h_\nu$ and characters $\Phi_\nu$ the additional
factor is
\[
           \prod_\nu\overline{\vartheta_{a_\nu}(h_\nu)}
                           \Phi_\nu(a_\nu)
\]
before summing over the factorizations. Retain its zeros
even if the exponents cancel modulo six. If $a_\nu=l_\nu a'_\nu$
then the factor from $\Phi_\nu$ is
$\Phi_\nu(l_\nu)\Phi_\nu(a'_\nu)$, also for a finite or norm
twist. In each case the same matrix $C$ applies.

For a fixed $b$ the coefficients after these substitutions are
\[
 \lambda_b(a)=\frac{\one_{(a,b)=1}}{\sqrt{q_a}}
       \sum_{\substack{\prod a_\nu=a\\q_{a_\nu}\asymp X_\nu}}
                     \prod_\nu b_\nu(a_\nu),\qquad
 \sum_a|\lambda_b(a)|^2
    \preceq \sum_{q_a\asymp\prod X_\nu}\frac{\tau_m(a)^2}{q_a}
    \preceq1 .
\]
Here $\tau_m$ counts ordered ideal factorizations, allowing
common prime divisors among the factors. The divisor bound
applies for fixed $m$ even with repeated copies of one sum.
For given $b,u_*$ the divisibility $p^2\mid u_* b^6$ allows
$\preceq1$ choices of $p$, each determining $u$ modulo
$\Gamma$. At each $b$ enlarge the sum of squares to all
$u_*\in\mathcal U$ and apply \eqref{v4op:full} or
\eqref{v4op:thin} to $\overline C\lambda_b$. Summing over
the $\preceq U^v$ choices of $b$ proves \eqref{v4op:project}.

For the extra smooth test, take logarithmic coordinates on
a fixed enlarged box and use a common cutoff equal to one
on its support. The Fourier coefficient at
$\mathbf n\in\Z^m$ for any pair has modulus
$\ll_J U^{o(1)}(1+|\mathbf n|)^{-J}$ by integration by
parts. For each mode the exponential factors in the
coefficients of the polynomials are common to all pairs
at fixed $b$. Only the scalar Fourier coefficient of the
extra weight depends on $(u,p)$ within this set.
Apply the triangle inequality in $\ell^2(\mathcal I)$ and
sum over the modes with $J>m$.

For \eqref{v4op:prime} choose one such representative of
each $u_*$. Before taking powers replace
$\overline{\vartheta_a(up^2)}$ by
$\overline{\vartheta_a(\upsilon)}\,\overline{C_{u_*,a}}$.
Only the primes of $b$ can change a term. If $r$ of these
primes lie on the annulus, then
$U^{r(x+o(1))}\le q_b\le U^{v+o(1)}$ by multiplying their
norms. Thus $r=O(1)$ for fixed $x>0$ and bounded $v$.
By the coefficient bound in \eqref{v4op:prime} the difference
is $O_x(U^{-x/2+o(1)})$, of relative size
$O_x(U^{-(3/4-d/2)x+o(1)})=o(1)$. All fixed coprimality
conditions remain, and the symbol still vanishes at primes
dividing $u_*$.

The $m$-th power now has a common vector
of coefficients, of squared norm $\preceq1$ by the same
divisor estimate. Its value at each $u_*$ has squared
modulus at least $U^{N/2-Nd-o(1)}$. Apply
Corollary~\ref{v4op:count} to obtain both inequalities
in \eqref{v4op:counting}.
\end{proof}

\paragraph{Prime divisors excluded separately for each pair.}
The estimate \eqref{v4op:project} extends to ordinary,
inverse and prime sums with an extra condition $(a,D)=1$,
where $D$ has polynomial norm and may depend on $(u,p)$.
Let $F(a)$ be the completely multiplicative coefficient,
including the varying symbol and the fixed exclusions, with
$|F|\le1$. For the ordinary and inverse sums we have,
respectively,
\begin{align*}
 F(a)\one_{(a,D)=1}
  &=\sum_{\substack{lr=a\\l\mid D}}\mu(l)F(l)F(r),\\
 \mu(a)F(a)\one_{(a,D)=1}
  &=\sum_{\substack{lr=a\\\p\mid l\,\Rightarrow\,\p\mid D}}
                                F(l)\mu(r)F(r).
\end{align*}

The second equality follows by cancelling the degree-one
Euler polynomial with its geometric series at each omitted
prime. Both expansions have total absolute weight in $l$
after central normalization at most
\[
 \sum_{\p\mid l\,\Rightarrow\,\p\mid D} q_l^{-1/2}
   =\prod_{\p\mid D}(1-q_\p^{-1/2})^{-1}\preceq1 .
\]
To obtain common coefficient vectors, split the $r$-sum into
dyads $q_r\asymp Y$ with $Y\ll X_\nu$.

On each dyad expand
the smooth test at $q_lq_r/X_\nu$ in $\log(q_r/Y)$ with a
fixed cutoff. Only $q_lY\asymp X_\nu$ contributes. Hence the
Fourier bounds are uniform in $l$. Sum the scalars involving
$l$ in absolute value for each pair $(u,p)$ before taking
the $\ell^2(\mathcal I)$ norm. The preceding Euler product
bound and the summable Fourier majorant now give a common
vector for each dyad and mode.

For a sum over primes of fixed positive length $x$, subtract
the omitted primes individually. Their total contribution
is $O_x(U^{-x/2+o(1)})$. This leaves a product with one
fewer prime sum. In all cases the new total length is at
most $N+o(1)$, so monotonicity in \eqref{v4op:full} and
\eqref{v4op:thin} suffices. If no sum remains use the unit
ideal at length zero. The argument for the ordinary and
inverse coefficients uses the smooth annular weights to
separate the dependence on $(u,p)$ from the summation
variable $a$.

\paragraph{Changing the total length.}
For the application to \eqref{v4tra:norms}, suppose that
the product in \eqref{v4op:product} has length $L$ and satisfies
\[
       \sum_{(u,p)\in\mathcal I}|P(u,p)|^2
              \ge U^{v+J+L/2-o(1)} .
\]
One can shorten the product to length $L'$ by removing prime
sums of length $x$ whose squared moduli on $\mathcal I$ are
at most $U^{(1/2-d)x+o(1)}$. One can also extend it to $L'$
by adjoining copies of a fixed prime sum whose squared modulus
there is at least $U^{(1/2-d)x-o(1)}$.

In either case
$|L'-L|/x$ is a fixed integer. Apply the pointwise inequalities
before enlarging $\mathcal I$. The new sum of squares is at least
\[
 U^{v+J+L/2+(1/2-d)(L'-L)-o(1)}
     =U^{v+J+L'/2+d(L-L')-o(1)}.
\]
Thus \eqref{v4op:project} and \eqref{v4op:full} give
\begin{equation}\label{v4op:class}
 J+L'/2+d(L-L')
 \le\max\{L',A+2Q,L'/2+Q/2+R\}.
\end{equation}

In particular, on a class of Lemma~\ref{ex:11:selection},
let $\mathcal D$ index the prime sums to be removed. Their
squared moduli have limiting exponents $\alpha_i$ there, so
\[
 \prod_{i\in\mathcal D}|Q_i(u,p)|^2
 \le U^{\sum_{i\in\mathcal D}\alpha_i+o(1)}
 \le U^{(1/2-d)(L-L')+o(1)},\qquad L-L'=x|\mathcal D|.
\]
The error is uniform on the class by the choice of dyads.
For this upper bound no individual sum need attain the minimum
defining $d$. In Section~\ref{ex:13:turn} we shall keep the
term $d(L-L')$ in \eqref{v4op:class}.

For a power of the single prime sum \eqref{v4op:prime},
the second assertion of Lemma~\ref{v4op:columns} gives
\eqref{v4op:counting} directly with $\omega=Nd$, independently
of $v$.

\subsection{A quadratic sieve with a second varying symbol}
\label{v4sieve:section}

In Proposition~\ref{v4sqa:average} averaging over
square multipliers introduces a second varying residue symbol
beside a quadratic character. Applying \eqref{v4norm:quadratic}
for each value of the second parameter gives
\eqref{v4sieve:separate}. To improve the dependence on that
parameter we shall apply Poisson summation to both symbols
together and iterate \eqref{v4sieve:step}.

For the quadratic large sieve on odd squarefree integers see
\cite[Theorem~1, p.~237]{HBquad}. Its number field analogue
\cite[Definition~1 and Theorem~1.1]{GL} applies to
\eqref{v4norm:quadratic}. Indeed the square class at $S$ of
the allowed generator gives the class map. The reciprocity
factor is one, and for coprime squarefree parameters in the
same class the conductor of the quotient character is their
product. See \cite[(4.12), p.~23]{HuQRH} and the direct proof
in \cite[Theorem~A.1, pp.~113--116]{ERH1922}.

Use the allowed generators and the notation of
Section~\ref{v4op:section}. The scales $C,D,P\ge1$ are norms,
bounded by a fixed power of $U$. Put
\[
 \mathcal V=\{1,2,4,5\}\pmod 6,\qquad
 M_\nu((d,p),c)=\chi_d[c]^3\chi_p[c]^\nu,\qquad
 \nu\in\mathcal V .
\]
Here $c,d,p$ are squarefree exterior ideals,
$q_c\asymp C$, $q_d\asymp D$, $q_p\asymp P$, and $(d,p)=1$.
The letter $p$ may denote a composite ideal. Write
$\mathcal B(C,D,P)$ for the maximum of $\|M_\nu\|_{\rm op}^2$
over these four exponents, and $\mathcal B_x(C,D,P)$ for
the corresponding maximum with
$q_\p\le U^x$ for every $\p\mid p$. Restricting the pairs
$(d,p)$ or the ideals $c$ to arbitrary subsets can only
decrease these norms. In particular the allowed $d$ may
depend on $p$.

\begin{lemma}[Two varying symbols]\leavevmode\label{v4sieve:joint}
\resultmark{Lemma}{Two varying symbols}
Using the results in Section~\ref{intro:inputs}, we have
\begin{equation}\label{v4sieve:jointbound}
       DP^2\preceq C
       \quad\Longrightarrow\quad
       \mathcal B(C,D,P)\preceq C\sqrt P .
\end{equation}
\end{lemma}

We first reduce the estimate to a sum over all $c$ with
distinct second indices. The same reduction applies to
$\mathcal B_x$.
We may use dyads $[C,2C]$, $[D,2D]$, $[P,2P]$ throughout.
Fixed dilations require boundedly many such dyads. In the
induction use
\begin{equation}\label{v4sieve:slack}
                  DP^2\le C U^\eta,\qquad 0<\eta<\delta/10,
\end{equation}
where $\delta>0$ is small. At each induction step the
scale $D$ decreases by a factor at least $U^\delta$.

For all scales we have
\begin{equation}\label{v4sieve:separate}
              \mathcal B(C,D,P)\preceq P(C+D)
\end{equation}
by fixing $p$, including its symbol in the coefficients
indexed by $c$, and using \eqref{v4norm:quadratic}. If
$P\le U^\delta$, \eqref{v4sieve:slack} gives
$P(C+D)\preceq C\sqrt P\,U^{\delta/2+\eta}$. We may
therefore assume $P>U^\delta$.

\paragraph{A lower bound for the squarefree part of $c$.}
For the corresponding restriction with one varying symbol
compare \cite[\S A.4, p.~115]{ERH1922}. Take
$\sum_{d,p}|\alpha_{d,p}|^2=1$. By duality the squared
norm is bounded by the supremum over these coefficients of
\begin{equation}\label{v4sieve:major}
 \sum_{[c]}W(q_c/C)\one_{q_{c_0}\ge D^2/C}
       \left|\sum_{d,p}\alpha_{d,p}\chi_d[c]^3\chi_p[c]^\nu
       \right|^2,\qquad (c)=c_0s^2,\quad c_0\ \text{squarefree}.
\end{equation}
The sum is over all nonzero integral orbits modulo $\Gamma$,
with $q_c=|c|_S$. Here $W$ is a nonnegative smooth annular
majorant of $\one_{[1,2]}$. Since $P>U^\delta$ and
$\eta<\delta/10$, \eqref{v4sieve:slack} gives $D\le C$.
Thus every original squarefree $c$ is included. Write
$c=\epsilon c_0s^2$ modulo $\Gamma$, with $\epsilon$
in one of finitely many unit sectors. No coprimality
condition is imposed on $c_0,s$.

\begin{auxlemma}[Restriction on the squarefree part]\leavevmode\label{ex:08:squarefree}
\resultmark{Lemma}{Restriction on the squarefree part}
Under \eqref{v4sieve:slack} with $P>U^\delta$ and
$\sum_{d,p}|\alpha_{d,p}|^2=1$, the terms $p=p'$ in
\eqref{v4sieve:major} contribute $\preceq C$. For $p\ne p'$
the restriction $q_{c_0}\ge D^2/C$ may be removed with an
error $\preceq DP^2$ after summation over the parameters.
\end{auxlemma}

\begin{proof}
Consider first the terms $p=p'$ in the square. For fixed
$\epsilon,s,p$ absorb $\one_{(s,d)=1}$ and the unit factor
in the coefficient of $d$. The remaining restriction
$(c,p)=1$ may be dropped in this sum of squares. Since
$q_s\ll C/D$ on the support, \eqref{v4norm:quadratic}
bounds the total contribution by
\[
 \preceq\sum_{q_s\ll C/D}(D+C/q_s^2)\ll C .
\]
For $p\ne p'$ it remains to estimate the sum over
$q_{c_0}<D^2/C$.

Fix $p,p'$ and put $b=(p,p')$, $B=P/q_b$. Up to the
omitted Euler factors at $S,b,d,d'$, the character of
$s$ is induced by $(\chi_p\overline{\chi_{p'}})^{2\nu}$.
It is nonprincipal since $2\nu\not\equiv0\bmod6$ and
$p\ne p'$. Its primitive character $\xi$ has exterior
conductor $(p/b)(p'/b)$ and conductor norm $\ll B^2$
by the local description following \eqref{v4op:finite}.
Mellin inversion expresses the $s$-sum as the integral of
\[
 \widehat W(z)(C/q_{c_0})^z L(2z,\xi)
    \prod_{\p\in\mathcal E}(1-\xi(\p)q_\p^{-2z})
\]
with measure $\dd z/(2\pi\ii)$ on $\Real z=1$.
Here $\mathcal E$ includes the finite primes of $S$ and
those dividing $pp'dd'$. Move to $\Real z=\rho$
for arbitrarily small fixed $\rho>0$. There is no pole.
The functional equation, the absolutely convergent bound
to the right of $1$ and convexity give
\[
 |L(2\rho+2\ii t,\xi)|
     \ll_\rho B^{1+O(\rho)}(1+|t|)^{O_K(1)} .
\]

Indeed the conductor exponent for $L(z',\xi)$ on
$\Real z'=-\rho$ is $1/2+\rho$ and the archimedean type
is fixed. Each product over a subset of the omitted primes
is bounded by the divisor function of the corresponding
ideal. Thus the integral is $\preceq B$ by the rapid decay of
$\widehat W$ and the polynomial bounds for $C,B$, on taking
$\rho$ arbitrarily small. In the sum over $d,d'$ we retain
the Euler factors on this line until we have separated the
two sets of coefficients.

For the coefficient sum on this line write
$g=(d,d')$, $d=g d_1$, $d'=g d_2$. First take the
omissions over $S$ and $gpp'$, then those of $d_1,d_2$
away from this set separately. This identity holds on
$(d_1,d_2)=1$. Extend the separated expression to all
$d_1,d_2$ by multiplying by
$\sum_{l\mid d_1,d_2}\mu(l)$. At fixed $g,l$ the factors
of $c_0$ from $g,p,p'$ have modulus at most one. The two
remaining symbols are quadratic in $d_1,c_0$ and $d_2,c_0$.
Cauchy--Schwarz in $c_0$ and \eqref{v4norm:quadratic} give
the factor
\[
                   \preceq D+D^2/C\ll D .
\]
In summing the squared coefficient norms over $g,l$, each
$d$ occurs with at most divisor multiplicity, since
$g\mid d$, $l\mid d/g$. The same applies to $d'$.

Write
$\alpha_p=(\alpha_{d,p})_d$. Since $B\le P$ and there are
$O(P)$ choices of $p$, the subtracted part is bounded by
\[
 \preceq\sum_{p\ne p'} BD\|\alpha_p\|_2\|\alpha_{p'}\|_2
          \ll DP^2 .
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{v4sieve:joint}]
By Lemma~\ref{ex:08:squarefree} and \eqref{v4sieve:slack}
the contribution of the equal indices and the error in
removing the restriction are together $\preceq CU^\eta$.
We estimate the full sum over $c$ with $p\ne p'$.
Write
\[
\begin{gathered}
 b=(p,p'),\quad g=(d,d'),\quad r=(d,p'),\quad r'=(d',p),\\
 d=gru,\qquad d'=gr'v,\qquad p=br'a,\qquad p'=bra'.
\end{gathered}
\]
The eight factors are pairwise coprime and squarefree.
Distinguish unit ideals from nonunits on each dyad. In
particular at least one of $r'a,ra'$ is a nonunit. Set
\[
 D_1=\frac D{q_gq_r},\quad D_2=\frac D{q_gq_{r'}},\quad
 B=\frac P{q_b},\quad P_1=\frac B{q_{r'}},\quad P_2=\frac B{q_r}.
\]

These give the scales of $u,v,a,a'$ respectively.
All nonempty scales here and below are bounded below by a
positive constant and may be rounded up to $1$ if necessary.
The product of the two characters has the exponents
\[
 \begin{array}{c|rrrrrr}
 \text{block}&u&v&a&a'&r&r'\\ \hline
 \text{exponent}&3&-3&\nu&-\nu&3-\nu&\nu-3 .
 \end{array}
\]
The primes of $bg$ contribute only the restriction
$(c,bg)=1$. The product $P_F$ of the six displayed symbols
is primitive of nonunit modulus $F=uvaa'rr'$ with
$q_F\asymp D_1D_2 B^2$. Expand $\one_{(c,bg)=1}$ over
$e\mid bg$, replace $c$ by $ec$ and retain
$\mu(e)P_F(e)$. Apply \eqref{v4op:orbit} with $Y=C/q_e$.
There is no zero frequency. After normalizing the Gauss
sum as in \eqref{v4op:crt}, the scalar is
\[
                 \frac{C}{q_e\sqrt{q_F}}
                 \asymp\frac{C}{q_eB\sqrt{D_1D_2}} .
\]

Write a nonzero frequency as $\epsilon t s^2$ modulo
$\Gamma$, with $t$ squarefree and $\epsilon$ fixed in
$\mathcal O^\times/\Gamma$. Take $q_t\asymp N$ and a smooth dyadic
partition in $q_s\asymp S_0$. Up to a negligible tail
keep only whole boxes satisfying
\begin{equation}\label{v4sieve:freq}
             N S_0^2\ll U^\eta q_eD_1D_2 B^2/C .
\end{equation}
Indeed take the maximum of $q_e q_F/C$ over the other
dyads and keep a box whenever its lower endpoint is at
most $U^\eta$ times this maximum. By \eqref{v4op:decay}
the discarded terms sum to $O(U^{-M})$ for any fixed $M$.
Here the other variables have polynomial ranges and
there are $O(R)$ frequency orbits of norm at most $R$.
The summation over $s$ thus retains a smooth weight.

Separate $W^\vee(Cq_tq_s^2/(q_eq_F))$ in the logarithmic
coordinates of the dyads before Cauchy--Schwarz. On fixed
slightly larger annuli its derivatives of every fixed order
are $U^{o(1)}$ by \eqref{v4op:decay}. With smooth cutoffs
there, the Fourier coefficients at $\mathbf n$ are
$\ll_J U^{o(1)}(1+|\mathbf n|)^{-J}$ for any fixed $J$.
Choosing $J$ sufficiently large allows any fixed polynomial
growth in the Fourier indices from the smooth $s$-weight.
The scalar separates exactly after extracting its dyadic
size.

In \eqref{v4op:crt} the dependence on $s$ is
\[
        \one_{(s,uv)=1}
        \chi_{r'a}[s]^{-2\nu}\chi_{ra'}[s]^{2\nu}.
\]
Expand the two conditions $(s,u)=(s,v)=1$ by
M\"obius inversion over $\lambda\mid u$, $\lambda'\mid v$,
$\lambda\lambda'\mid s$. Since $(u,v)=1$, we have
$(\lambda,\lambda')=1$. The coefficients are
$\mu(\lambda)\mu(\lambda')$. Put
\[
 \begin{gathered}
  u=\lambda u_0,\qquad v=\lambda'v_0,\qquad
  q_\lambda\asymp A_1,\quad q_{\lambda'}\asymp A_2,\\
  s=\lambda\lambda's_0,\qquad
  Y=S_0/(A_1A_2)\gg1 .
 \end{gathered}
\]

The $s_0$-sum has a nonprincipal cubic character of conductor
norm $\ll B^2$. It is independent of $u_0,v_0,t$ at fixed
$a,a',b,g,r,r',e,\lambda,\lambda'$ and Fourier mode.
There is no remaining coprimality of $s_0$ with $uv$ or $t$.
Use the contour shift in the proof of
Lemma~\ref{ex:08:squarefree} with $L(z,\xi)$ in place of
$L(2z,\xi)$ for the bound $\preceq B$.
Lemma~\ref{ex:08:finite} gives the other bound. Thus the
modulus of this sum is
\begin{equation}\label{v4sieve:cubic}
                           \preceq\min(B,\sqrt Y),
\end{equation}
up to a factor polynomial in the Fourier index. The
character on $\lambda\lambda'$ stays outside the sum
and retains all its zeros.

\paragraph{The two new matrices.}
The mutual exponent of $u,v$ in \eqref{v4op:crt} is zero.
Replace $\one_{(u,v)=1}$ by $\sum_{l\mid u,v}\mu(l)$.
As in the proof of \eqref{v4op:interaction}, extend all
remaining factors to $l\mid u,v$ while retaining
$(\lambda,\lambda')=1$. The order matters here. We first
expand the conditions on $s$, then remove $(u,v)=1$ by
M\"obius inversion. At any common prime of $u,v$ the
extended expression is independent of $l\mid(u,v)$, so
the sum over $l$ vanishes. In particular there is no
further condition between $u_0$ and $\lambda'$ or between
$v_0$ and $\lambda$.

The only dependence of the $u_0$-sum on $t,a'$ and of the
$v_0$-sum on $t,a$ is respectively
\begin{equation}\label{v4sieve:interact}
 \chi_{u_0}[t]^3\chi_{u_0}[a']^{3-\nu},\qquad
 \chi_{v_0}[t]^3\chi_{v_0}[a]^{\nu-3}.
\end{equation}
Indeed the frequency gives the powers $-3,3$ on $t$,
and the cross factors in \eqref{v4op:crt} give $3-\nu,\nu-3$.
These are nonzero modulo six and enforce the indicated
coprimalities. Include the Gauss factors of $u,v$, their
symbols at $\epsilon,e$ and the fixed factors, the symbols
involving $u,a$ or $v,a'$, and the conditions $l\mid u,l\mid v$
in the respective coefficients.

The remaining factors, including
the symbols on $\lambda,\lambda'$ at $t,a',a$, have modulus
at most one and lie outside the two sums. A nonzero term
requires $(a',t)=(a,t)=1$ by the frequency symbols.
By reciprocity the products in \eqref{v4sieve:interact}
are entries of matrices of the original type, since
$\pm(3-\nu)\in\mathcal V$.

At fixed $b,g,r,r',e,l,\lambda,\lambda'$ take
Cauchy--Schwarz over $t,a,a'$. The first square is bounded by
\[
 \sum_a\sum_{\substack{t,a'\\(t,a')=1}}
  \left|\sum_{u_0}\beta_a(u_0)
           \chi_{u_0}[t]^3\chi_{u_0}[a']^{3-\nu}\right|^2
   \le \mathcal B_1\sum_a\|\beta_a\|_2^2 ,
 \qquad
 |\beta_a(u_0)|\ll|\alpha_{gr\lambda u_0,br'a}|.
\]
Here the restrictions $l\mid\lambda u_0$ and those on the
original coefficient are retained. The second square uses
$v_0,a'$ instead of $u_0,a$. The squared norm bounds needed
are at the respective scales
\begin{equation}\label{v4sieve:children}
 \begin{array}{c|ccc}
       &C'&D'&P'\\\hline
  \mathcal B_1&D_1/A_1&N&P_2\\
  \mathcal B_2&D_2/A_2&N&P_1 .
 \end{array}
\end{equation}
In the estimate for $\mathcal B_x$ the same upper bound
on the prime factors holds for $a',a$ because $a'\mid p'$
and $a\mid p$. We may enlarge the ranges of $t,a,a'$ in
the sums of squares while keeping this bound and the two
indicated coprimality conditions.

Cauchy--Schwarz over $\lambda,\lambda'$ gives a factor
$\sqrt{A_1A_2}$, since the first coefficient majorant is
independent of $\lambda'$ and the second of $\lambda$.
Apply Cauchy--Schwarz once more to the common indices.
Indeed
\[
 \sum_{b,g,r,r',e,l,\lambda,a}\|\beta_a\|_2^2
                     \preceq\|\alpha\|_2^2
\]
since $gr\mid d$, $br'\mid p$, $e\mid bg$,
$\lambda,l\mid d/(gr)$ and $a=p/(br')$. Each original pair
$(d,p)$ therefore occurs with at most divisor multiplicity.
Interchanging the two sides gives the same bound. Consequently
the contribution is bounded by the supremum over the dyads of
\begin{equation}\label{v4sieve:step}
 \preceq \frac{C}{q_e B\sqrt{D_1D_2}}\min(B,\sqrt Y)
             \sqrt{A_1\mathcal B_1}\sqrt{A_2\mathcal B_2}.
\end{equation}
The sums over dyads and Fourier modes introduce at most a
factor $U^{o(1)}$.

\paragraph{Induction on the scale of the quadratic character.}
By \eqref{v4sieve:slack}, \eqref{v4sieve:freq} and
$q_e\le q_b q_g$,
\begin{equation}\label{v4sieve:ratio}
 N\ll\frac{D U^{2\eta}}{S_0^2},\qquad
 \frac{A_i N}{D_i}
  \ll \frac{U^{2\eta} A_i}{q_b S_0^2}
  \ll \frac{U^{2\eta}}{q_b S_0Y}
  \ll \frac{U^{2\eta}}{Y^2}.
\end{equation}
If $B\le U^\delta$ or $Y\le B U^{3\eta}$, use
\eqref{v4sieve:separate} in both squares. The right side of
\eqref{v4sieve:step} is then
\[
 \preceq C U^{2\eta}\min(B,\sqrt Y)\frac{\sqrt{P_1P_2}}B
 \ll C\sqrt P\, U^{\delta/2+4\eta},
\]
using $P_i\le B\le P$. In the remaining case
$B>U^\delta$, $Y>B U^{3\eta}$, each line of
\eqref{v4sieve:children} satisfies
\[
 D'=N\ll D U^{-2\delta-4\eta},\qquad
 D'(P')^2/C'\ll U^{2\eta} B^2/Y^2\ll U^{-4\eta}.
\]

Thus \eqref{v4sieve:slack} holds at both new sets of
scales and $D'\le D U^{-\delta}$ for large $U$, even after
fixed dilations. If $D\le U^\delta$, the preceding bound
$N\ll D U^{-2\delta-4\eta}$ leaves no nonzero frequency.
Otherwise apply the induction hypothesis with main bound
$C'\sqrt{P'}$ in both squares. Omitting the common small
power of $U$ for the moment, \eqref{v4sieve:step} gives
\[
       \preceq C(P_1P_2)^{1/4}
                      \frac{\min(B,\sqrt Y)}B\le C\sqrt P .
\]

To obtain a bound $\ll_\eps C\sqrt P\,U^\eps$, take
$\delta>0$ with $\delta/2<\eps/3$. If $C,D,P\le U^M$
initially, the induction has at most $2+M/\delta$ steps,
and all scales stay polynomially bounded. The geometric
mean in \eqref{v4sieve:step} bounds the exponent of the
extra power of $U$ by the larger of the two exponents at
the next step. The exponent $\delta/2$ occurs only once.
Choose $\eta$ and the exponents in the analytic and divisor
bounds sufficiently small for this fixed number of steps.
The subtracted part is $\preceq DP^2\le CU^\eta$.
Since $DP^2\preceq C$ implies \eqref{v4sieve:slack} for each
such $\eta$ eventually, this proves \eqref{v4sieve:jointbound}.
\end{proof}

\begin{lemma}[Second index with small prime factors]\leavevmode\label{v4sieve:smooth}
\resultmark{Lemma}{Second index with small prime factors}
With the same hypotheses, for every fixed $x\ge0$ one has
\begin{equation}\label{v4sieve:smoothbound}
        DP^2\preceq C
        \quad\Longrightarrow\quad
        \mathcal B_x(C,D,P)\preceq C U^{x/2}.
\end{equation}
This holds also for a uniform bound $q_\p\le U^{x+o(1)}$
on the primes in the second index.
\end{lemma}

\begin{proof}
Use the same induction on $D$. For $P\le U^\delta$,
\eqref{v4sieve:separate} gives $\preceq CU^{\delta+\eta}$.
For larger $P$ apply \eqref{v4sieve:step}. If $B\le U^\delta$
or $Y\le U^{3\eta}$, the two separate estimates together
give $\preceq CU^{\delta+4\eta}$. If $B>U^\delta$ and
$Y>B U^{3\eta}$, apply the induction hypothesis with the
same $x$ to the two lines of \eqref{v4sieve:children}.
Substituting $C'U^{x/2}$ into \eqref{v4sieve:step}, with
the common small power of $U$ suppressed, gives
\[
              \preceq C U^{x/2}\frac{\min(B,\sqrt Y)}B
              \le C U^{x/2}.
\]

It remains to treat $B>U^\delta$ and $U^{3\eta}<Y\le B U^{3\eta}$.
Put $T=Y U^{-3\eta}$, so $1<T\le B$. In either line of
\eqref{v4sieve:children} write $Z=\min(P',T)$, rounding
a scale below $1$ as above. For each second index, say
$a'$ in the first line, choose a divisor $h$ with
\[
                      Z U^{-x}\ll q_h\le Z .
\]
Multiply the primes in a fixed order until the next would
take the norm above $Z$. If the list ends sooner, take
the whole ideal of norm $\asymp P'$. At fixed $k=a'/h$
absorb $\chi_{u_0}[k]^{3-\nu}$ from \eqref{v4sieve:interact}
in the coefficients indexed by $u_0$. This can only decrease
their $\ell^2$ norm. The remaining pairs are $(t,h)$ with
$(t,h)=1$. For fixed $k$ the choice of divisor merely
restricts the set of such pairs.

Split into dyads $q_h\asymp V$. By \eqref{v4sieve:ratio},
\[
                   D'V^2/C'\ll U^{2\eta}T^2/Y^2=U^{-4\eta}.
\]
Lemma~\ref{v4sieve:joint} therefore gives the squared bound
$\preceq C'\sqrt V$ at fixed $k$. There are $O(P'/V)$
choices of $k$. Summing the positive squares over $k$
and the dyads gives, for this line,
\[
           \preceq C' P' Z^{-1/2}U^{x/2}.
\]
This holds for both lines without a relation between $P_1$
and $P_2$ other than $P_i\le B$.

Since $\min(P_i,T)\gg P_i T/B$,
the combined bound in \eqref{v4sieve:step} is
\[
 \preceq C U^{x/2}\frac{\sqrt Y}B
   \frac{\sqrt{P_1P_2}}{(\min(P_1,T)\min(P_2,T))^{1/4}}
 \ll C U^{x/2+3\eta/2}\frac{(P_1P_2)^{1/4}}{\sqrt B}
 \ll C U^{x/2+3\eta/2}.
\]
This completes the induction. Choose $\delta,\eta$ and
the other small exponents in the same order as in the
proof of Lemma~\ref{v4sieve:joint}. That lemma is applied
only when no further induction is needed. For the bound
$U^{x+o(1)}$ on prime norms, apply the result with $x+\eps$
and then let $\eps$ tend to zero.
\end{proof}

\section{A common family and transfer of prime factors}\label{sec:transfers}

The ordinary and inverse sums in Section~\ref{sec:shifts}
may involve different fixed Hecke characters. The sextic
twist is common to the factors. We use this fact twice,
first to obtain lower bounds for products at lengths
determined by zeros, and then to move prime factors between
these products and the twisting parameter by the two
summations in Lemmas~\ref{v4tra:back} and~\ref{v4tra:forward}.

\subsection{Two fixed characters and the lengths determined by zeros}
\label{mixed20}

A large sum over primes for one character need not determine
which of the two twisted $L$-functions has a zero farthest
to the right. We group the twists by their zero abscissae
and keep the larger of the two limiting values. For that
character the inverse identity gives the inequality
$b+r\ge C$ in Lemma~\ref{v4mix:gap}, used to count twists
in Lemma~\ref{lem:count20}.

Use the generators and unit sectors of Section~\ref{v4shift:setup}.
Write $\chi_u(a)=\chi_a[u]$ and
\[
    \lambda_{i,u}(a)=\Phi_i(a)\overline{\chi_u(a)},\qquad i=1,2 .
\]
Here $\Phi_i$ are fixed unitary characters, unramified outside
$S$ and nontrivial on the connected component of the norm-one
id\`ele classes. Remove global norm twists and include any
fixed finite twists at $S$ in $\Phi_i$. As in
Lemma~\ref{v4norm:orientation}, require $\Phi_i\bar\Lambda\bar G$
to have a nonzero angular vector whenever $\Phi_i$ may supply
an inverse sum, where $G=G_{\rm fin}$. We impose this condition
on both characters if either may supply that sum.

The same arguments apply to any fixed finite list of such
characters. We use the lengths and smooth weights of
Section~\ref{sec:notation}. Proposition~\ref{prop:v4prelim}
gives the zero-free half-plane at all heights required by
Lemma~\ref{v4shift:products}, also for each finite twist.

For two ordinary sums with different fixed twists see
\cite[Theorem~2, p.~3]{Gao}, with the exclusions and
partition of primes specified there. In the products below
the common factor is the sextic symbol on the product of
the indices, including its zeros. We check this for the
two fixed characters before using
Lemma~\ref{v4shift:products} and the two transfers.

\begin{lemma}[Two fixed characters in the moment estimates]\leavevmode\label{lem:two20}
\resultmark{Lemma}{Two fixed characters in the moment estimates}
In Lemmas~\ref{v4shift:base}, \ref{v4shift:products},
\ref{v4tra:oneblock}, \ref{v4tra:back} and
\ref{v4tra:forward}, one may use one fixed character for
the ordinary pair or the single inverse factor and the
other for the prime sums. For each new product one may
choose the fixed character of the ordinary pair or the
inverse factor afresh.
\end{lemma}
\begin{proof}
In a fixed unit sector, modulo $\Gamma$, write
\[
 up^2=\upsilon u_*b_6^6,\qquad
 \Phi_i^\upsilon(a)=\Phi_i(a)\overline{\chi_a[\upsilon]}
\]
with prescribed generators for $u_*,b_6,p$.
The character part of a product at indices $a_\nu$ is
\[
 \overline{\chi_{u_*}\Big(\prod_\nu a_\nu\Big)}
 \one_{(\prod_\nu a_\nu,b_6)=1}
       \prod_\nu\Phi_{i(\nu)}^\upsilon(a_\nu) .
\]

The fixed coprimality conditions on the individual factors
remain in force. If the argument is $up^2$ itself, the
symbol includes the unit and vanishes at the primes of
$b_6$. One then uses the original $\Phi_i$ without a separate
indicator. Equivalently, for the argument $\upsilon u_*$
use the original $\Phi_i$ and keep the indicator.
The same rule applies to a fixed multiplier.

When $a_\nu=l_\nu a_\nu'$ the fixed character contributes
$\Phi_{i(\nu)}(l_\nu)\Phi_{i(\nu)}(a_\nu')$. Only the common
symbol enters the complete sums. Thus after the substitutions
in \eqref{v4shift:free} and \eqref{v4tra:free} each shortened
factor retains its own fixed character and the same new
varying symbol, including its zeros. In Lemma~\ref{v4tra:forward}
retain the divisor of the transferred product and the
coprimality of that product with the preceding squarefree
ideal. For the reverse transfer apply \eqref{v4tra:blocks}
to each factor of the prescribed decomposition. The
sufficient condition $S-6w\ge2x$ applies when each such
factor has length at most $x$.

Without prime sums the required estimates are
\eqref{v4shift:ordinary} and \eqref{v4shift:inverse}.
Lemma~\ref{v4op:columns} permits the same factorizations
and fixed characters in \eqref{v4op:full} and
\eqref{v4op:thin}. There one first uses the actual length
of $u_1$ on each dyad and then replaces it by an upper
bound.

The pointwise estimates apply to each factor separately.
For the exceptional sets sum over the fixed list of
characters. If the unshifted parameter has length at most
$m$, the radical of the fixed multiplier has length $q$
and the sixth power removed from the unshifted parameter
has length $6v$, Lemma~\ref{v4shift:twists} gives an upper
exponent
\[
 v+(m-6v+q)/4=(m+q)/4-v/2\le (m+q)/4
\]
as in Lemma~\ref{v4shift:products}. For
$q_{up^2}\le U^{H+o(1)}$, divisor multiplicity gives an
upper exponent $H/4$ as in Lemma~\ref{v4tra:back}.
These arguments apply after each transfer.
\end{proof}

\paragraph{Choosing the common abscissa.}
We use the exceptional count \eqref{v4shift:twistcount}
and the zero-free box of Lemma~\ref{v4shift:buffer} to
choose a common abscissa for the moment comparison.
Let $u$ range over sixth-power-free parameters with
$q_u\le U^{1+o(1)}$ in a fixed unit sector. For each $i$
use the primitive $L$-function inducing $\lambda_{i,u}$.
Deleting finitely many Euler factors leaves its zeros in
$\Real s>0$ unchanged.

Take a sequence $\omega_j\downarrow0$ in $(0,1/4)$.
For each $j$ exclude the parameters $u$ for which some
$L$-function in the list has a zero in
\begin{equation}\label{v4mix:exclude}
        \Real s\ge3/4+\omega_j,\qquad |\im s|\le U^{h_j},
\end{equation}
where $h_j>0$ is sufficiently small in terms of $\omega_j$.
Within a fixed sector distinct sixth-power-free parameters
give distinct finite twists. Indeed by
\cite[\S2.1, p.~7]{ERH1922}, equality of the twists would
make the quotient of the parameters a sixth power, forcing
all exterior valuations in $\{0,\ldots,5\}$ to agree.
Section~\ref{v4shift:setup} gives conductor norm $\ll q_u$.

Hence the number of exceptional $u$ in
\eqref{v4shift:twistcount} has upper exponent
\[
       (1+[K:\Q]h_j)(1/4-\omega_j+\eps_j)<1/4
\]
for suitable $\eps_j,h_j>0$. Impose successively longer
finite lists of exclusions, increasing the scales so that
the union has size at most $U^{1/4+o(1)}$. This leaves the
count exponent unchanged whenever it is greater than $1/4$.
For a weighted moment we first bound the exceptional
contribution and then choose a class.

\begin{lemma}[Selection of the limiting abscissae]\leavevmode\label{v4mix:center}
\resultmark{Lemma}{Selection of the limiting abscissae}
The remaining parameters $u$ admit a partition into
$U^{o(1)}$ classes. Choose one nonempty class at each scale.
After passage to a subsequence there are numbers
\[
  \tfrac12\le\sigma_i\le\tfrac34,\qquad
  \sigma=\max_i\sigma_i=\tfrac34-\delta/2,\qquad \delta\ge0 ,
\]
such that every centrally normalized ordinary, inverse or
prime sum of length $h$ for any $\Phi_i$ has squared modulus
at most $U^{(1/2-\delta)h+o(1)}$ throughout the class.
Both the test functions and the omitted Euler factors may
depend on $u$, provided each fixed seminorm is uniformly
$U^{o(1)}$ and the ideals of excluded primes have polynomial
norm.

If a prime sum $Q$ of fixed positive limiting length
$x$ satisfies, for every $u$ in the class,
\begin{equation}\label{v4mix:large}
               |Q|^2\ge U^{(1/2-d)x-o(1)},\qquad d<1/2 ,
\end{equation}
then $0\le\delta\le d$. Under \eqref{v4mix:large}, for a
fixed $i$ attaining the
maximum and for every such $u$ there is a zero $\rho$
of the corresponding $L$-function with
\begin{equation}\label{v4mix:rho}
            \Real\rho=\sigma+o(1),\qquad |\im\rho|\le U^{o(1)} .
\end{equation}

All errors here are uniform on the selected class.
\end{lemma}
\begin{proof}
For $k\ge1$ let $a_{i,k}(u)$ be the maximum of $1/2$
and the real parts of the zeros for $\lambda_{i,u}$ at
heights $|\im s|\le U^{1/k}$. Subdivide the range of
each of the first $K_0$ entries for every $i$ into
intervals of length $1/K_0$, where
\[
 K_0\longrightarrow\infty,\qquad K_0\log(2K_0)=o(\log U).
\]
The number of classes is $\exp(O(K_0\log(2K_0)))=U^{o(1)}$.
For a count, one class has the same limiting exponent by
addition. The analogous assertion for $\mathcal M_1$ follows
by the triangle inequality applied to $\mathcal M_1^{1/2}$
in \eqref{v4tra:norms}.

A diagonal subsequence gives a limit $a_{i,k}$ for each
fixed entry, uniformly over the chosen class. The limits
are nonincreasing in $k$. For each $j$, taking $1/k<h_j$
in \eqref{v4mix:exclude} gives $a_{i,k}\le3/4+\omega_j$.
Thus $\sigma_i=\lim_k a_{i,k}\le3/4$.

Given $\eta>0$ sufficiently small, fix $k$ large enough
for all $i$. For large $U$ the functions are zero-free in
$\Real s>\sigma+\eta/2$, $|\im s|\le U^{1/k}$.
Lemma~\ref{v4shift:buffer} with $t_0=0$ and
$T=U^{1/(2k)}$ allows a shift to $\sigma+\eta$, since
$T+2\le U^{1/k}$. The proof of \eqref{v4shift:cap}
applies with this abscissa. For bounded lengths the
derivative orders are fixed once $k$ and $\eta$ are
chosen. The squared modulus has upper exponent
\[
 2(\sigma+\eta-1/2)h=(1/2-\delta+2\eta)h.
\]
Let $\eta\downarrow0$. Comparing with \eqref{v4mix:large}
gives $\delta\le d$ since $x>0$.

In particular $\sigma>1/2$ under \eqref{v4mix:large}.
Fix an index $i$ with $\sigma_i=\sigma$. Let $k=k(U)$
tend to infinity sufficiently slowly that
$a_{i,k}(u)=\sigma+o(1)$ uniformly on the class. The maxima then exceed
$1/2$ and are attained at zeros satisfying \eqref{v4mix:rho}.
\end{proof}

\paragraph{Lengths at the selected abscissa.}
Assume \eqref{v4mix:large}. For the character indexed by
$i$ in \eqref{v4mix:rho} write
\[
 F(a)=\lambda_{i,u}(a),\qquad I(a)=\mu(a)F(a) .
\]
Denote the corresponding exterior Euler series by $L_F$.
We may omit the same extra Euler factors from $F$ and $I$
at the primes of an ideal of polynomial norm, as in
Section~\ref{v4norm:masks}. When $u$ comes from a
representative $ub_6^6$, we may drop the
extra condition $(a,b_6)=1$ in both factors before forming
the brackets for $u$, keeping every zero of the symbol at $u$.
We use a common set of extra omissions throughout any
family to which we apply the moment estimates of
Sections~\ref{sec:shifts} and~\ref{v4tra:section}.

At each prime the two local series are reciprocals, both
equal to $1$ at an omitted prime. The omitted Euler factors
do not vanish in $\Real s>0$. Hence $F*I=\one_{\{1\}}$ and
$L_F(\rho)=0$. For $A=F,I$ define
\begin{equation}\label{v4mix:bracket}
 [A]_{l,W}=\sum_a A(a)q_a^{-\sigma}W(q_a/U^l),
 \qquad 0\le l\le11,\quad
 W\in C_c^\infty(0,\infty),\quad
 \operatorname{supp}W\subset[1/4,4] .
\end{equation}
By the proof of Lemma~\ref{v4mix:center}, for every
$\epsilon>0$ there is a fixed integer $k(\epsilon)$ such that
\begin{equation}\label{v4mix:cap}
          |[A]_{l,W}|\ll_\epsilon
                 U^\epsilon\|W\|_{C^{k(\epsilon)}}
\end{equation}
uniformly for the indicated $l$ and all $u$ in the class.
Indeed multiply the test function by $t^{1/2-\sigma}$,
the central sum by $U^{(1/2-\sigma)l}$ and take
$\eta<\epsilon/22$ in the preceding proof.

\begin{lemma}[Lengths and lower bounds for the moments]\leavevmode\label{v4mix:moment}
\resultmark{Lemma}{Lengths and lower bounds for the moments}
Let a class of $U^{j+o(1)}$ distinct sixth-power-free
parameters satisfy Lemma~\ref{v4mix:center}, including
\eqref{v4mix:large} with a common test function and scale
for $Q$. After passing to a subsequence and restricting to
a subclass of size $U^{j+o(1)}$, there are closed sets
$\Sigma(F),\Sigma(I)\subset[0,11]$, both containing zero,
with the following properties. For each compact
$\mathcal K\subset[0,11]\setminus\Sigma(A)$ there are $\eta>0$
and a fixed $k$ such that
\[
 |[A]_{l,W}|\ll U^{-\eta}
 \quad(l\in\mathcal K,\quad \|W\|_{C^k}\le1)
\]
uniformly on the subclass, with the support in
\eqref{v4mix:bracket}.

For $l\in\Sigma(A)$ put $D=p_A l$, where $p_F=2$ and
$p_I=1$. For each fixed integer $n\ge0$, set $z=nx$.
There exist scales $Y=U^{l+o(1)}$ and smooth weights
$W_*$ common to all $u$, supported on a fixed annulus,
with every fixed seminorm $U^{o(1)}$, such that
\begin{equation}\label{v4mix:lower}
 \begin{aligned}
 A_*(u)&=\sum_a A(a)q_a^{-1/2}W_*(q_a/Y),\\
 \sum_u\left|A_*(u)^{p_A}Q(u)^n\right|^2
     &\ge U^{j+(1/2-\delta)D+(1/2-d)z-o(1)} .
 \end{aligned}
\end{equation}
One may pass to a further subsequence for the chosen
length. If the parameters are grouped by at most $U^{g+o(1)}$
tuples, some group satisfies \eqref{v4mix:lower} with
$j-g$ in place of $j$. An upper bound for the moment with
one tuple fixed must therefore be at least this large in
exponent.
\end{lemma}

\begin{proof}
Before taking powers of $Q$, restore any primes omitted
because of $b_6$ in a representative of $u$. The same
argument removes any additional exclusions depending on $u$
at an ideal of polynomial norm. At most $O_x(1)$ of its
prime divisors occur on the annulus. As in the proof of
Lemma~\ref{v4op:columns}, the change is $O_x(U^{-x/2+o(1)})$.
Thus \eqref{v4mix:large} still holds.
Exclusions common to all $u$ may remain.

Fix $\sigma$ by Lemma~\ref{v4mix:center} before refining
the class. To obtain uniform upper and lower estimates at
lengths near a given $l$, we partition by suprema over
intervals and over unit balls of test functions.
For each closed rational interval $J\subset[0,11]$
and each positive integer $k$ consider
\[
 H_{A,J,k}(u)=\max\left\{-1,\
  \log_U\sup_{\substack{l\in J\\\|W\|_{C^k}\le1}} |[A]_{l,W}|
                          \right\}
\]
with the support of \eqref{v4mix:bracket} and
$\log_U0=-\infty$. All entries are in $[-1,12]$ for large
$U$ by the ideal count. Partition by the first $K_0$
entries of an enumeration, to precision $1/K_0$, with
$K_0$ as in Lemma~\ref{v4mix:center}. Keep a class of the
same count exponent and take a subsequence giving uniform
limits for each fixed entry. Denote them by $H_{A,J,k}$.
Remove from $[0,11]$ the relative interiors of the intervals
$J$ for which $H_{A,J,k}<0$ for some $k$.

Let $\Sigma(A)$
be the complement of this union. At $l=0$ one can isolate
the ideal of norm one, so $0\in\Sigma(A)$. A finite subcover
of any compact subset of the union gives the first bound,
taking the largest of the finitely many derivative orders.

If $l\in\Sigma(A)$ then on every closed rational neighborhood
$J$ of $l$ and for each fixed $k$ the supremum in the
definition of $H_{A,J,k}(u)$ is at least $U^{-o(1)}$
uniformly in $u$. We next choose a single weight giving
a lower bound for many $u$. Fix $0<\eta<1/4$, take $J$
of diameter less than $\eta$ and choose $k>1+20/\eta$.
For each $u$ choose $l'\in J$ and a test in the indicated
unit ball giving modulus at least $U^{-\eta}$ for large
$U$.

Choose a dyad
$Y\le U^{l'}<2Y$ and absorb the ratio in the test at
scale $Y$. In $\log(q_a/Y)$ expand on a fixed interval
containing $\log[1/4,8]$ in its interior, multiplying
the series by a fixed smooth cutoff equal to one on this
support and zero near the ends of the interval. The
Fourier coefficients are $O_k((1+|m|)^{-k})$, and their
absolute sum is bounded already in order two.

For the
product of the cutoff and any single mode the bracket
is $O(U^{11})$ by counting ideals. Thus the sum over
$|m|>U^\eta$ is
\[
             O_k(U^{11+(1-k)\eta})=o(U^{-\eta}).
\]
For each $u$ some mode with $|m|\le U^\eta$ gives a
bracket of modulus $\gg U^{-\eta}$. Among the
$O(U^\eta\log U)$ choices of dyad and mode together,
at least one works for $U^{j-\eta+o(1)}$ or more values
of $u$.
Let $\eta\downarrow0$ sufficiently slowly, increasing
the scale after each choice of $J,k$ and the associated
constants. A single dyad and mode then give modulus at
least $U^{-o(1)}$ for $U^{j+o(1)}$ values of $u$. We have
$Y=U^{l+o(1)}$, and every fixed seminorm of the resulting
weight $W$ is $U^{o(1)}$.

Set $W_*(t)=t^{1/2-\sigma}W(t)$. Then
\[
 A_*(u)=Y^{\sigma-1/2}\sum_a A(a)q_a^{-\sigma}W(q_a/Y).
\]
Take $p_A$ copies and use \eqref{v4mix:large}. Since
$2\sigma-1=1/2-\delta$, summing their squared moduli
with $|Q(u)|^{2n}$ gives \eqref{v4mix:lower}. The number
of groups can only decrease under restriction. Summing
over the groups proves the last assertion.
\end{proof}

The identity $F*I=\one_{\{1\}}$ forces an inequality
between the two sets of lengths. If $b+r<L_0<C$ in the
notation below, the truncated product at $\rho$ tends to one
by convolution and to zero by $L_F(\rho)=0$.

\begin{lemma}[The sum of the two lengths]\leavevmode\label{v4mix:gap}
\resultmark{Lemma}{The sum of the two lengths}
For the class of Lemma~\ref{v4mix:moment} and a fixed
index $i$ attaining $\sigma$, let $b,r\ge0$ and suppose
\[
 \Sigma(F)\subset[0,b],\qquad
 \Sigma(I)\subset[0,r]\cup[C,11],\qquad b+r<10 .
\]
Then $b+r\ge C$.
\end{lemma}
\begin{proof}
Suppose $b+r<C$. Choose
\[
          b+r<L_0<L_1<\min(C,10).
\]
Take $V$ smooth on $[0,\infty)$, equal to one through
$1$ and zero from $2$ onwards. Put $X=U^{10}$,
$Y=U^{L_0}$ and form the polynomials
\[
 F_X(s)=\sum_a F(a)q_a^{-s}V(q_a/X),\qquad
 I_Y(s)=\sum_a I(a)q_a^{-s}V(q_a/Y).
\]
The coefficients of $F_X I_Y$ agree with the unit mass
for $q_a\le Y$, by the exact inverse identity in
$\Real s>1$. We first show that for the zeros of
\eqref{v4mix:rho}, uniformly on the class,
\begin{equation}\label{v4mix:unit}
              F_X(\rho)I_Y(\rho)=1+o(1),
              \qquad |I_Y(\rho)|\le U^{o(1)} .
\end{equation}

Choose a smooth function $\Theta$ equal to zero through
$1/2$ and one from $1$ onwards. Then, exactly,
\[
 F_X(\rho)I_Y(\rho)-1
 =\sum_{a,b'} F(a)I(b')(q_a q_{b'})^{-\rho}
           V(q_a/X)V(q_{b'}/Y)\Theta(q_aq_{b'}/Y).
\]
Indeed below $Y$ all convolution coefficients vanish
except at the unit, where $\Theta(1/Y)=0$ for large $U$.
Divide the variables into smooth dyads of scales $U^h,U^{h'}$
with $h,h'\ge0$, including the norm one in the first dyad.

For a contributing pair
\[
 h\le10+o(1),\qquad h'\le L_0+o(1),\qquad h+h'\ge L_0-o(1).
\]
Choose $\eta>0$ with $b+r+2\eta<L_0$. On each contributing
pair of dyads either $h\in[b+\eta,11]$ or
$h'\in[r+\eta,L_1]$. These two compact intervals avoid
$\Sigma(F)$ and $\Sigma(I)$ respectively. By
Lemma~\ref{v4mix:moment}, one factor is therefore
$\ll U^{-\eta'}$ for some fixed $\eta'>0$ on a suitable
$C^k$ unit ball. For the other factor apply
\eqref{v4mix:cap} with $\epsilon<\eta'/2$.

On each dyad the rescaled cutoffs have bounded logarithmic
derivatives of every fixed order, including $\Theta$ since
its derivatives vanish outside the transition interval.
Replacing $\sigma$ by $\rho$ introduces a factor bounded
by $U^{o(1)}$ in each fixed derivative order, since
$\Real\rho-\sigma=o(1)$ and $|\im\rho|\le U^{o(1)}$.
Expand the resulting smooth test in the two logarithmic
variables against fixed outer cutoffs supported in
$[1/4,4]$, taking the dyadic partition supported in
$[1/2,2]$. The coefficients are
$O_A(U^{o(1)}(1+|m_1|+|m_2|)^{-A})$ for each fixed $A$.

If the two required derivative orders are $k_1,k_2$, take
$A>k_1+k_2+2$. The powers of $1+|m_i|$ from differentiating
the modes are then summable against the coefficient bound.
The $O((1+\log U)^2)$ pairs of dyads contribute
$\ll U^{-\eta'/2+o(1)}$ in total. Applying
\eqref{v4mix:cap} separately to the dyads in $I_Y$ for
arbitrarily small $\epsilon$ proves \eqref{v4mix:unit}.

Finally the Mellin transform $\widehat V(w)$ extends
as $-w^{-1}\int_0^\infty V'(t)t^w\,dt$, with residue
one at zero and rapid decay on fixed strips at infinity.
In
\[
 F_X(\rho)=\frac1{2\pi\ii}\int_{(2)}
               L_F(\rho+w)X^w\widehat V(w)\,dw
\]
move the line to $\Real w=1/4-\Real\rho$. The inducing
character is nontrivial even modulo norm twists, so $L_F$
is entire. The zero $L_F(\rho)=0$ cancels the pole at
$w=0$. The conductor norm is at most $U^{1+o(1)}$.
The strip argument of \cite[\S2.2, p.~8]{ERH1922},
taking $A=3/2$ there, bounds the primitive function on
$\Real s=1/4$ by $U^{2+o(1)}(1+|\im s|)^{O(1)}$.

For an ideal $B$ of polynomial norm, the product for the
omitted primes is bounded by
\[
 \prod_{\p\mid B}(1+q_\p^{-1/4})=U^{o(1)}
\]
by separating the finitely many small primes. These bounds,
together with absolute convergence farther right and the
decay of $\widehat V$, justify the contour shift. Hence
\[
     |F_X(\rho)|\le U^{2+10(1/4-\sigma)+o(1)}
                        \le U^{-1/2+o(1)} .
\]
Together with the inverse bound this contradicts
\eqref{v4mix:unit}.
\end{proof}

\subsection{Transferring prime factors to and from a squarefree ideal}
\label{v4tra:section}

For the products of Lemma~\ref{lem:two20} the twisting
parameter will have the form $up^2$, with $p$ squarefree.
We estimate two moments in $u$ and $p$. One can transfer
a divisor of $p$ to the Poisson frequency
(Lemmas~\ref{v4tra:oneblock} and~\ref{v4tra:back}), or
adjoin prime factors from the product of sums to $p$
(Lemma~\ref{v4tra:forward}). The first step applies even
when the total length of the prime sums exceeds the range
of Lemma~\ref{v4shift:products}.

For the change of frequency by the fourth power of a
marked prime in an ordinary product see
\cite[\S4.5, pp.~29--30, and Proposition~4.8,
pp.~32--35]{LiuSel}. Two Poisson summations on a signed
difference occur in \cite[\S7.3, pp.~21--26]{LiuMixed}.
Here the two changes in \eqref{v4tra:side} come from
$\chi_a[e]^2G(a,h)=G(a,he^4)$ and from splitting
$G(pa,h)$ by \eqref{v4tra:crt}, respectively. We give both
calculations with the normalizations of \eqref{v4tra:norms}.

\paragraph{Family and exponents.}
Use the exterior ideals and generators of Section~\ref{v4norm:arithmetic}
over $K\supset\mu_{12}$. Write $S_K$ for the fixed set of
places, $\mathcal O=\mathcal O_{K,S_K}$ and
$\Gamma=(\mathcal O^\times)^6$. Thus $\mathcal O$ is principal.
For an exterior ideal $a$ use an allowed generator, multiplicative
modulo $\Gamma$, and put
\[
 q_a=\N a,\qquad \chi_a[k]=(k/a)_6 .
\]
Every positive power of this symbol vanishes on nonunits modulo
$a$. On coprime allowed generators $\chi_a[b]=\chi_b[a]$, and
$\chi_a[-1]=1$. We sum over nonzero $u\in\mathcal O$
modulo $\Gamma$ and retain the unit sector of $u$.
The number of sectors per ideal is bounded.

For each fixed character of Lemma~\ref{lem:two20} consider
ordinary sums, inverse sums and sums over primes in central
normalization. Their coefficients, apart from the character
and the smooth weight, are respectively
\[
 q_a^{-1/2},\qquad \mu(a)q_a^{-1/2},\qquad
 \one_{a\ {\rm prime}}(\log q_a)q_a^{-1/2}.
\]
After the choice of orientation the character in each factor
is $\Phi_i(a)\overline{\chi_a[k]}$. The $\Phi_i$ are fixed
unitary characters unramified outside $S_K$, nontrivial on the
connected norm-one component.

For an inverse sum we require
$\Phi_i\bar\Lambda\bar G$ to have a nonzero angular weight
at some complex place, as in Lemma~\ref{v4norm:orientation},
where $G$ here denotes the finite correction $G_{\rm fin}$.
We allow a separate fixed coprimality condition of polynomial
norm in each factor. The smooth weights are supported on fixed
compact annuli. Within each factor the norm scale, weight and
coprimality condition are independent of $u$ and $p$.

Let $B$ be a product of two ordinary sums or a single inverse
sum, of total length at most $D$. Each further factor $Q_i$ is a
prime sum of length $x>0$, and $z$ is their total length. Let
$p$ run through a family of squarefree auxiliary ideals of
length $w$, with at most divisor multiplicity. For a common
bound $T_*=U^{H-2w+o(1)}$ on $q_u$ define
\begin{equation}\label{v4tra:norms}
\begin{aligned}
 E(p)&=\sum_{0<q_u\le T_*}
               \left|B(up^2)\prod_i Q_i(up^2)\right|^2,\\
 \mathcal M_1&=U^{-w}\left(\sum_p E(p)^{1/2}\right)^2,
 &\mathcal M_2&=\sum_p E(p).
\end{aligned}
\end{equation}

By Cauchy--Schwarz, $\mathcal M_1\le U^{o(1)}\mathcal M_2$.
At $w=0$ one may take $p=1$ for an upper bound. Indeed,
in $\mathcal M_2$ send $(u,p)$ to $k=up^2$. Then
$q_k\le U^{H+o(1)}$ and $p^2\mid(k)$ gives divisor
multiplicity, with the entire symbol evaluated at $k$.
For lower bounds we may restrict the sum to a subset of
pairs $(u,p)$. Apply any pointwise estimate valid only on
that subset before enlarging the remaining positive sum.

Lengths are bounded limiting logarithms to base $U$. We fix
$x$, the number of factors and the number of transfers before
letting $U\to\infty$. Write $\preceq$ for an upper bound up
to $U^{o(1)}$ when every fixed seminorm of the weights is
$U^{o(1)}$. Equivalently, for a bound with an additional
factor $U^\eps$ it suffices to control finitely many
derivatives, with the orders depending on $\eps$.

Let $\mathfrak e_j(H,w,D,z)$ denote the limsup of
$\log_U\mathcal M_j$, with $\log 0=-\infty$.
In a supremum over moments we allow subsequences, the
remaining factors with their respective fixed characters,
common tests and coprimality conditions of the same kind,
the prescribed auxiliary ideals, and any common bound on
$q_u$ of the indicated limiting length.

In later uses of
\eqref{v4tra:norms} the bounds
$q_u\ll U^{H-2w}$ and $q_{up^2}\ll U^H$ abbreviate
$q_u\ll T_*$ and $q_{up^2}\ll T_*q_p^2$ respectively.
Here $q_p=U^{w+o(1)}$ uniformly in $p$.
Use the actual dyadic scales in all smooth tests and Poisson
summations, taking limits only in exponent comparisons.

When invoking Lemma~\ref{v4shift:products} at equality in
its length constraint, first increase the length in $u$ and
the upper bound for the prime lengths by arbitrarily small
fixed amounts, then let these increases tend to zero.
There are only finitely many steps at fixed $x$.
The total length of the remaining prime sums is a multiple
of $x$. A factor of $B$ reduced to the unit ideal may be
represented by a unit mass.
A strictly negative limiting length for a nonzero integral
index gives an empty sum.

\paragraph{Orbital Poisson summation.}
We need the version of Lemma~\ref{ex:08:orbit} with the
zero frequency retained and a smooth majorant for a ball.
As in \cite[Lemma~3.6, (3.31), p.~15]{HuQRH} we sum over
unit orbits, taking the continuous character trivial and
imposing no extra coprimality condition.
On $K_{S_K}=\prod_{v\in S_K}K_v$ use the trace additive
character $\mathrm e$ and self-dual measures. The different
is supported in $S_K$, so $\mathcal O$ is self-dual of
covolume one by adelic Poisson summation, as in
\cite[\S2.3, (2.3), p.~9]{ERH1922}.

Put $T_0=\ker|\cdot|_{S_K}$ in $K_{S_K}^\times$
and let $\ell_t$ have finite components $1$ and complex
components $t^{1/[K:\Q]}$. For a Schwartz--Bruhat function
$\varphi$ with $\varphi(0)=0$ put
\[
 W_\varphi(t)=\int_{T_0}\varphi(g\ell_t)\,dg,\qquad
 c_\varphi=\operatorname{vol}(T_0/\Gamma)\widehat\varphi(0).
\]
For $f$ periodic modulo $b\mathcal O$, invariant under
$\Gamma$, use
\[
 \widehat f(h)=\sum_{u\bmod b}f(u)\mathrm e(hu/b).
\]
Poisson summation on each coset of $b\mathcal O$, with
test $\varphi(u/(g\ell_Y))$, gives
\begin{equation}\label{v4tra:poisson}
 \sum_{[u]\ne0}f(u)W_\varphi(q_u/Y)
 =\frac{Y}{q_b}\left(c_\varphi\widehat f(0)+
 \sum_{[h]\ne0}\widehat f(h) W_{\widehat\varphi}(Yq_h/q_b)\right).
\end{equation}
Indeed $(b\mathcal O)^\perp=b^{-1}\mathcal O$.
Integrate over the compact quotient $T_0/\Gamma$ and unfold
the nonzero terms by the actions of $\Gamma$ and its inverse.
Here $q_u=|u|_{S_K}$ and the brackets denote these orbits.
The smooth Fourier transform uses the opposite sign.

For an upper bound on a positive sum choose $\varphi\ge0$
with $W_\varphi(t)\ge1$ on $0<t\le C_0$ for any fixed $C_0$.
Use the unit indicators at the finite places in $S_K$
(so $\varphi(0)=0$), and at infinity the
squared modulus of the inverse Fourier transform of a smooth
bump of nonzero integral. Dilate and scale at infinity, using a
fixed neighborhood of $1$ in the integral on $T_0$. Then
$\widehat\varphi$ has compact support, so $W_{\widehat\varphi}$
vanishes above a fixed endpoint.

Each fixed logarithmic
derivative of $W_{\widehat\varphi}(t)$ is bounded by a power of
$1+|\log t|$. Indeed,
divide the local norms into logarithmic intervals of length one.
Each box has bounded multiplicative measure. The local
logarithms are bounded above on the support and sum to
$\log t$, leaving only polynomially many boxes in
$1+|\log t|$. Differentiation applies fixed Euler derivatives
to the archimedean factors.

\paragraph{Complete character sums.}
For the complete correlations over the Eisenstein integers
see \cite[Lemmas~13.2--13.4, pp.~89--90]{Q}. We give the
squarefree calculation over $K$, as in
\cite[(4.6) and the following correlation, pp.~20--21]{HuQRH}.
For squarefree $a,b$ define
\[
\begin{aligned}
 G(a,h)&=q_a^{-1/2}\sum_{v\bmod a}\chi_a[v]\mathrm e(hv/a),\\
 F(a,b;l)&=\sum_{\substack{v\bmod a,\ v'\bmod b\\
                            bv-av'\equiv l\bmod ab}}
              \chi_a[v]\overline{\chi_b[v']}.
\end{aligned}
\]
By Lemma~\ref{ex:02:generators} we may choose the allowed
generators multiplicatively in each factorization. Indeed,
replacing $a,b$ by $\epsilon a,\epsilon' b$ with
$\epsilon,\epsilon'\in\Gamma$ preserves $F(a,b;l)$ by the change
$(v,v')\mapsto((\epsilon')^{-1}v,\epsilon^{-1}v')$.
The same substitution in one variable, $v\mapsto\epsilon v$,
preserves $G(a,h)$ when $a$ is replaced by $\epsilon a$.
\begin{auxlemma}[Correlation of two sextic Gauss sums]
\leavevmode\label{ex:09b:correlation}
\resultmark{Lemma}{Correlation of two sextic Gauss sums}
We have $|G(a,h)|\le1$, with $G(a,h)=0$ if $(a,h)\ne1$.
For $(a,b)=1$,
\begin{equation}\label{v4tra:crt}
 G(ab,h)=G(a,h)G(b,h)\chi_b[a]^2 .
\end{equation}
For arbitrary squarefree $a,b$,
\begin{equation}\label{v4tra:corr}
 \sum_{h\bmod ab}G(a,h)\overline{G(b,h)}\mathrm e(-lh/(ab))
        =\sqrt{q_aq_b}\,F(a,b;l).
\end{equation}

The value $F(a,b;0)$ is zero unless $a=b$, in which case
it is $\phi(a)$, the number of units modulo $a$.
Write $a=G_0a'$, $b=G_0b'$ with $G_0=(a,b)$.
Then $F(a,b;l)=0$ unless $G_0\mid l$, and
\begin{equation}\label{v4tra:split}
 F(a,b;l)=F(G_0,G_0;l)\chi_{a'}[l]\overline{\chi_{b'}[-l]} .
\end{equation}
For $G_0\mid l$ let $V=(G_0,l/G_0)$. Then
\begin{equation}\label{v4tra:gain}
             l=G_0 V h',\qquad V\mid G_0,\qquad
             |F(G_0,G_0;l)|\le q_V .
\end{equation}
\end{auxlemma}
\begin{proof}
The bound and vanishing for $G$ follow from primitivity.

For \eqref{v4tra:crt} substitute $v=bv_1+av_2$. The Chinese
remainder theorem gives the factors $\chi_a[b]$ and
$\chi_b[a]$, equal by reciprocity. If the second character
in the original sum is conjugated, the two factors cancel.
Expanding the left hand side of \eqref{v4tra:corr} and
summing over $h$ gives the congruence defining $F$ by
orthogonality. When $l=0$, invertibility of $v,v'$ modulo
$a,b$, respectively, forces $a=b$, and then $v=v'\bmod a$.

For \eqref{v4tra:split}, the congruence first gives $G_0\mid l$.
Modulo $a'$ we have $bv\equiv l$ and modulo $b'$ we have
$av'\equiv-l$. At $G_0$ change variables to $b'v,a'v'$,
whose difference is $l/G_0\bmod G_0$. The extra factor is
\[
 \overline{\chi_{a'}[G_0b']}\chi_{b'}[G_0a']
 \overline{\chi_{G_0}[b']}\chi_{G_0}[a']=1
\]
by pairwise coprimality and reciprocity. This proves
\eqref{v4tra:split}, including the zeros at primes of
$(l,a'b')$.
At $\p\mid G_0$ the two units have prescribed difference
$l/G_0$ modulo $\p$. If the difference is a unit, their
ratio runs once through the nonzero residues other than $1$,
so the sum is $-1$. Otherwise the sum is $q_\p-1$. The
product of the latter primes is $V$, giving \eqref{v4tra:gain}.
\end{proof}

\paragraph{First orbital summation.}
Fix $p$ for the moment and put $m=H-2w$. Conjugate the
whole product and its weights so that the character on a
product index $a$ is $\chi_a[u]\chi_a[p]^2$. On extracting
a divisor from any factor, we keep its fixed character on
the corresponding quotient. The central normalization of
a prescribed divisor $d$ contributes $q_d^{-1/2}$ up to
logarithms.

For an inverse sum use
\[
         \mu(dn)=\mu(d)\mu(n)\one_{(d,n)=1}.
\]
A prime index divisible by a nonunit $d$ must equal $d$.
Thus either the prime sum disappears or it retains length
$x$. We keep the zeros of each extracted character until
we take its absolute value.

Extract the full powerful part of the product of the
indices and distribute it among the factors. The remaining
product is squarefree and coprime to the extracted part.
Apply the triangle inequality in $\ell^2$ over $u$, including
in the same norm any auxiliary ideals being summed there.
At norm scale $P$ there are $O(P^{1/2})$ powerful ideals.
Indeed write each as $a^2b^3$ with $b$ squarefree. The ideal
count gives $\ll P^{1/2}\sum_b q_b^{-3/2}\ll P^{1/2}$
possibilities. Their weights $P^{-1/2}$ sum to $U^{o(1)}$
over the dyadic scales, even with divisor multiplicities
and logarithmic factors. The remaining length $X$ satisfies
$X\le D+z$.

Before expanding the square majorize the cutoff on $u$ by
$W_\varphi(q_u/T_*)$ as above. In the expanded square let
$Ca,Cb$ be the two squarefree products with gcd $C$, and write
\[
 c_0=\log_U q_C,\qquad L=X-c_0,\qquad
               (a,b)=(ab,C)=1 .
\]
The common character factor in $u$ is $\one_{(u,C)=1}$.
Expand it over $E\mid C$, put $e_0=\log_U q_E$ and
$u=E u'$. For residual product scale $X_*=U^{X+o(1)}$
and dyadic intervals $q_C\asymp C_*,\ q_E\asymp E_*$ put
\[
 A_*=\frac{X_*}{C_*},\qquad q_a,q_b\asymp A_*,
 \qquad R_0=\frac{E_* A_*^2}{T_*}.
\]

Apply \eqref{v4tra:poisson} in $u'$ at scale $T_*/q_E$
modulo $ab$. The substitution introduces $\chi_a[E]$ on
the first side. For $(a,b)=1$ the Fourier sum of
$\chi_a[u']\overline{\chi_b[u']}$ is
$\sqrt{q_aq_b}\,G(a,h)\overline{G(b,-h)}$, by the Chinese
remainder calculation in Lemma~\ref{ex:09b:correlation}.
At $h=0$ primitivity and coprimality force $a=b=1$.
The exponent is at most $m$ for each $p$, since the product
of the two central weights is $1/q_C$ on this diagonal.

For $h\ne0$ the exponent of the scalar prefactor, the
remaining length and the upper bound on the length of $h$
are respectively
\begin{equation}\label{v4tra:first}
   m-X-e_0,\qquad L=X-c_0,\qquad K_0=2L+e_0-m .
\end{equation}
Indeed the central weights and the Poisson scalar give
\[
 \frac{1}{q_C\sqrt{q_aq_b}}\frac{T_*}{q_E\sqrt{q_aq_b}}
 =\frac{T_*}{X_*E_*}\frac1{A_*}
     \frac{C_*E_*}{q_Cq_E}\frac{A_*}{q_a}\frac{A_*}{q_b}.
\]

The last three ratios are bounded on these intervals. The smooth
kernel has argument $T_* q_h/(q_E q_aq_b)$, so $q_h\ll R_0$
with one common support constant. Here $R_0=U^{K_0+o(1)}$.
Extend the expression obtained for $(a,b)=1$ to all pairs
by inserting $\sum_{D_0\mid a,b}\mu(D_0)$. Separate the
smooth weights as detailed below. Apply Cauchy--Schwarz
to the two sides in $C,E,D_0,h$ and the factorizations
of $C$. Each squared norm has the form
\begin{equation}\label{v4tra:side}
 \frac{T_*}{X_*E_*}
 \sum_{C,E,D_0,h}
 \left| A_*^{-1/2}
 \sum_{\substack{a\ {\rm squarefree}\\D_0\mid a}}
   A(a)\chi_a[E]\chi_a[p]^2G(a,h)\right|^2 .
\end{equation}

Here and below we work on fixed dyadic intervals with the
smooth weights understood. If the inner sum of squares
includes $p$, sum also over $p$ outside the absolute value
in \eqref{v4tra:side}. Take $0<q_h\ll R_0$ with a common
implied constant. The coefficient $A(a)$ is the convolution
of the remaining factors without their central weights,
subject to the previous coprimality conditions and $(a,C)=1$.
Include the bounded factor $A_*/q_a$ in the smooth weight
before separation, and likewise for $b$. The number of
factorizations of $C$ is divisor bounded.

\paragraph{Second orbital summation.}
The two applications of \eqref{v4tra:side} below replace
$K_0,L,p$ by $K_1,L',p'$, respectively. Write $D_a\mid a$
for the divisibility condition that remains and put
$f=\log_U q_{D_a}$. The scalar prefactor still has exponent
$m-X-e_0$. Use the scale $A_1=U^{L'+o(1)}$ for $q_a$ with
central factor $A_1^{-1/2}$, and $R_1=U^{K_1+o(1)}$ for
the frequencies. First fix $p'$. The sum over $h_1$,
$0<q_{h_1}\ll R_1$, is a sum of squares, with coefficients
in $a$ independent of $h_1$ except for $G(a,h_1)$.

Majorize the cutoff by $W_\varphi(q_{h_1}/R_1)$ before
expanding and use \eqref{v4tra:poisson} at scale $R_1$.
The product of Gauss sums is invariant under $\Gamma$.
Use modulus $ab$ and apply \eqref{v4tra:corr}, reversing $l$
if necessary. Including the central weights we obtain the scalar
\[
 \frac{R_1}{A_1\sqrt{q_aq_b}}F(a,b;l).
\]

At the origin the factor $\phi(a)/q_a$ is at most one.
There are $\ll A_1/q_{D_a}$ indices divisible by $D_a$ on
the annulus and the convolution coefficients are divisor
bounded up to the weights and logarithms. The exponent of
this sum of squares is at most $K_1-f$. The number of
choices of $C,E,D_a$ is $\preceq U^{c_0+f}$ since $E\mid C$.
Including the first prefactor gives the exponent at $l=0$,
\begin{equation}\label{v4tra:origin}
 m-X-e_0+c_0+f+K_1-f=L+K_1-K_0 .
\end{equation}

For $l\ne0$ use \eqref{v4tra:split}--\eqref{v4tra:gain}.
Write $g=\log_U q_{G_0}$, $\nu=\log_U q_V\le g$.
The character on the remaining ideal $a'$ is
\[
       \chi_{a'}[E]\chi_{a'}[l]\chi_{a'}[p']^2
                    =\chi_{a'}[E l(p')^2].
\]
The other side has the conjugate character since $-1$ is
a sixth power. Undo the initial conjugation in each new
sum of squares. The new twisting parameter $El$ has length
at most
\begin{equation}\label{v4tra:free}
                  m'=e_0+2L'-K_1 .
\end{equation}

Indeed the second kernel has argument $R_1 q_l/(q_aq_b)$
with $q_a,q_b\asymp A_1$. Thus
\[
             q_{El}\ll E_* A_1^2/R_1=U^{m'+o(1)} .
\]
In both summations we choose a common upper bound for the
frequency over the enlarged dyadic intervals before separating
the kernel. In particular this bound is independent of the
individual ideals in the inner sums.

There are $\preceq U^{c_0-e_0}$ choices for $C/E$, which
we now fix. For a given nonzero $El$ the ideals $E,G_0,V$
divide $(El)$, and $D_a\mid G_0$. These divisors and their
factorizations have at most divisor multiplicity.
The second Poisson summation and the central weights give
$R_1/A_1=U^{K_1-L'+o(1)}$.
The factor $(q_aq_b)^{-1/2}$ in the transform now restores
the two residual central normalizations with the extra
weight $q_{G_0}^{-1}$. Form the two remaining products
before bounding their common correlation by $q_V$.
Thus the exponent of the full prefactor is
\begin{equation}\label{v4tra:outside}
\begin{aligned}
 m-X-e_0+K_1-L'+\nu-g+c_0-e_0
   &=(K_1-K_0)+(L-L')-e_0+\nu-g\\
   &\le (K_1-K_0)+(L-L').
\end{aligned}
\end{equation}
The nonzero part is absent for a strictly negative $m'$.

\paragraph{Residual divisors and common tests.}
To apply \eqref{v4tra:outside} while summing over $p$,
observe that the symbol at $El$ already enforces coprimality
to $E,G_0$ on the remaining indices, also in inverse sums.
The exclusions at $C/E$ and the original powerful part
are fixed. Before applying Cauchy--Schwarz impose coprimality
of the remainders by a common squarefree M\"obius divisor
$B_1$.

On each side impose squarefreeness of the product $n$
by $\sum_{D_1^2\mid n}\mu(D_1)$. At each prime of
$\operatorname{lcm}(B_1,D_1^2)$ take the union over distributions
of the required exponent among the factors. Apply
inclusion-exclusion using the coordinatewise maxima on
intersections. The required exponent is at most two, so
the number of choices per prime is bounded in terms of
the fixed number of factors.

The normalization factor on each side is at most the
inverse square root of the norm of that least common multiple.
Over the polynomial range,
\[
 \sum_{D_1\ {\rm squarefree}}
   q_{\operatorname{lcm}(B_1,D_1^2)}^{-1/2}
       \preceq q_{B_1}^{-1/2}.
\]
Indeed write $D_1=d_1d_2$, $d_1\mid B_1$, $(d_2,B_1)=1$.
The summand is $q_{B_1}^{-1/2}q_{d_1}^{-1/2}q_{d_2}^{-1}$.
The product of the bounds for the two sides leaves a harmonic
sum over $B_1$.

We may therefore fix these divisors in the
subsequent estimates. After separating the products, apply
\eqref{v4tra:gain} and Cauchy--Schwarz in $El$. The resulting
geometric mean permits different lengths on the two sides.
In each sum of squares we may omit restrictions on extracted
scalars and count the divisors of $El$ as above.

In each summation first divide the norms of the outer
divisors among dyadic intervals. Use smooth cutoffs equal
to one on the resulting annuli. On slightly larger intervals
expand the other weights in Fourier series in the logarithms
of the norms of the inner indices. Include the smooth kernel,
the original tests and the bounded powers from changes of
normalization.

By the logarithmic derivative bounds following
\eqref{v4tra:poisson}, the coefficients at modes $(k_i)$
are bounded for every fixed $A_0$ by
\[
 C_{A_0}(1+\log U)^{C_{A_0}}
    \prod_i\|W_i\|_{C^{J(A_0)}}
    \prod_i(1+|k_i|)^{-A_0}.
\]
The rescaled inner variables lie on fixed annuli. For nonzero
frequencies the kernel arguments are bounded below by a fixed
negative power of $U$, since all scales are polynomial. Their
logarithms are therefore $O(1+\log U)$ in absolute value.
The product of the cutoff with a Fourier mode is independent
of the frequency, the varying divisors and $p$.

In particular
the first separation precedes any change of frequency or
application of the triangle inequality in a prime product.
The second precedes the count of divisors of $El$.
Indeed a coefficient depending on the frequency may be
bounded in absolute value outside a separated inner sum.
A test that still depends jointly on that frequency and
the summation index cannot be treated in this way.
For the bounds on finitely many derivatives compare
\cite[Lemma~4.12, p.~36]{HuQRH}.

For fixed $p$ in the inner norm over $u$, we may take a
supremum over the other extracted divisors after summing
their weights as above. These choices can impose a further
condition of coprimality to an ideal $B_2$ depending on $p$.
Let $F$ be the multiplicative character including the symbol
at the twisting parameter and the original coprimality
conditions.

In an ordinary or inverse sum of scale $Y$,
respectively, removing this further condition introduces sums
at scales $Y/q_d$ with coefficients
\[
 \begin{cases}
   \mu(d)F(d)q_d^{-1/2},&d\mid\operatorname{rad}(B_2),\\
   F(d)q_d^{-1/2},&d\mid B_2^\infty .
 \end{cases}
\]
These are the identities of Lemma~\ref{ex:02:omitted}.
The sum of absolute majorants is at most
$\prod_{\p\mid B_2}(1-q_\p^{-1/2})^{-1}=U^{o(1)}$
for $B_2$ of polynomial norm. For a prime sum subtract the
omitted primes individually. There are $O_x(1)$ on its
annulus, with total central weight $U^{-x/2+o(1)}$.
Each such term removes the corresponding prime sum.
We always retain the zeros of the twisting symbol.

For each shorter scale use a common dyadic scale and absorb
the bounded ratio into the test. If the upper bound on $q_u$
varies with the chosen divisors in a dyadic interval, enlarge
each positive sum to a common upper limit there. As in
Lemma~\ref{v4op:columns}, for a fixed dyad and mode the only
dependence on the divisors removed at this step is in a
scalar with a summable majorant. Indeed, at $q_a\asymp R$
the test $W(q_dq_a/Y)$ occurs only for $q_dR\asymp Y$.
Its Fourier coefficients in $\log(q_a/R)$ have bounds
uniform in $d$. Sum these majorants with the weights
$q_d^{-1/2}$ above, separately for each $p$. The resulting
norms have common tests and we may sum over $p$ term by term.

For a fixed number of steps choose the derivative orders
backwards, so the decay in the preceding Fourier expansion
dominates the polynomial growth of the required seminorms.
Equivalently, when every fixed seminorm is $U^{o(1)}$, first
fix $k$ and truncate the modes at $U^{1/k}$. With sufficiently
many derivatives the tails are negligible by absolute summation.
Let $k$ tend to infinity sufficiently slowly. The number of
remaining terms and all their fixed seminorms are then
$U^{o(1)}$. This justifies the use of common tests and
limiting lengths along subsequences.

\begin{lemma}[Transfer of a divisor to the frequency]\leavevmode\label{v4tra:oneblock}
\resultmark{Lemma}{Transfer of a divisor to the frequency}
Let $H\ge2w$. For each squarefree $p$ choose a factorization
$p=p_0e$ with $e$ of length $c\le w$. We may prescribe a
further factorization of $p_0$. For $j=1,2$ we have
\begin{equation}\label{v4tra:one}
\begin{aligned}
 \mathfrak e_j(H,w,D,z)\le\max\bigg\{&
 H-w,\ D+z+w+3c,\\
 &4c+\sup_{D'\le D,\ z'\le z}
      \mathfrak e_j(H-6c,w-c,D',z')\bigg\}.
\end{aligned}
\end{equation}
The auxiliary ideals in the supremum on the right are the
distinct $p_0$, with further factorizations counted at most
with divisor multiplicity. Before the first orbital summation
we group all chosen $e$ at fixed $p_0$. In the nonzero part
$e$ is absorbed into the frequency $he^4$ with divisor
multiplicity, leaving no further sum over $e$ in the supremum.

This step requires no upper bound on $z$ in terms of $H-D$.
\end{lemma}
\begin{proof}
For $\mathcal M_1$ start with Cauchy--Schwarz only in $e$,
\[
 \mathcal M_1^{1/2}
 \preceq U^{-(w-c)/2}\sum_{p_0}
                   \left(\sum_e E(p_0e)\right)^{1/2}.
\]
For $\mathcal M_2$ sum the inner squares directly over $p_0$.
Split the positive sum over $e$ into $U^{o(1)}$ dyadic
intervals $q_e\asymp P_e$. At fixed $p_0$ on one such
interval apply the first orbital summation in the joint
$\ell^2$ norm over $(u,e)$.

Thus the triangle inequality
for the powerful part applies to all these $e$ together.
The first zero frequency contributes $\preceq U^{m+c}$.
Include $e$ in the outer sum in \eqref{v4tra:side}.
Use the exact identity
\[
 \chi_a[p_0]^2\chi_a[e]^2G(a,h)
           =\chi_a[p_0]^2G(a,he^4).
\]
For $(a,e)=1$ this follows by substitution, since
$\overline{\chi_a[e]^4}=\chi_a[e]^2$. If $(a,e)\ne1$,
both sides vanish by primitivity. The restrictions on $e$
from the powerful part and $C$ are indicators outside the
absolute value and may be omitted.

For a given nonzero orbit $h_1=he^4$ one has
$e^4\mid(h_1)$. The number of choices of $e$ is bounded
by the divisor function, and each determines the orbit of $h$.
After separation the coefficients in $a$ are independent
of $e,h$. Since $q_{he^4}\ll R_0P_e^4$, enlarge the sum
of squares to the new frequency range given by
\[
 \begin{gathered}
 R_1=R_0P_e^4,\qquad A_1=A_*,\qquad E_*A_1^2/R_1=T_*/P_e^4,\\
 K_1=K_0+4c,\qquad L'=L,\qquad p'=p_0,\qquad D_a=D_0 .
 \end{gathered}
\]

By \eqref{v4tra:origin} the second zero frequency has
exponent at most $L+4c$ for each $p_0$. Including the
sum over $p_0$ in either moment, the two exponents are at most
\[
 m+c+w-c=H-w,\qquad
 D+z+4c+w-c=D+z+w+3c.
\]
For the nonzero frequencies, \eqref{v4tra:free} and
\eqref{v4tra:outside} give the length
$m-4c=H-6c-2(w-c)$ for the new parameter $El$ and at most
$4c$ for the exponent of the prefactor. The symbol of $p_0$
retains all its zeros.

Thus the contribution to a squared
norm of the form \eqref{v4tra:side} is
$\preceq U^{4c}(E'_1(p_0)E'_2(p_0))^{1/2}$, using the common
weights obtained above. Here the $E'_i$ are of the form
\eqref{v4tra:norms} with possibly different reduced lengths.
Use
\[
 \sum_{p_0}(E'_1(p_0)E'_2(p_0))^{1/4}
 \le\prod_{i=1}^2\left(\sum_{p_0} E'_i(p_0)^{1/2}\right)^{1/2}
\]
for $\mathcal M_1$, and Cauchy--Schwarz on the square roots
for $\mathcal M_2$. The same inequalities apply to the
geometric mean from the first summation. In each comparison
the larger of the two exponents therefore suffices.
\end{proof}

\begin{lemma}[The return estimate]\leavevmode\label{v4tra:back}
\resultmark{Lemma}{The return estimate}
Let $S=H-D$, $0<S\le .30H$, $0\le w\le S/6$ and
$T=S/2-w$. Suppose that each squarefree $p$ is written as
an ordered product of blocks of prescribed lengths.
For a block of length $c$ preceded by total length $r$, assume
\begin{equation}\label{v4tra:blocks}
                    4r+6c\le S-2w .
\end{equation}
For blocks of length at most $x$ it suffices that
$S-6w\ge2x$. For $j=1,2$ we have
\begin{equation}\label{v4tra:short}
 z\le T\quad\Longrightarrow\quad
            \mathfrak e_j(H,w,D,z)\le H-w+2x .
\end{equation}

For $z>T$ restrict to any class of pairs on which
$|Q_i|^2\preceq U^{(1/2-d)x}$ for all $i$, $d\ge0$.
The upper exponent of either restricted moment is at most
\begin{equation}\label{v4tra:long}
               H-w+(1/2-d)(z-T)+3x .
\end{equation}
For $z\le T+O(x)$ the unrestricted bound is $H-w+O(x)$.
\end{lemma}
\begin{proof}
The sufficient condition follows from $4r+6c\le4w+2x$.
It suffices to estimate $\mathcal M_2$. Suppose first
$z\le T$. At stage $r$ put
\[
 H_r=H-6r,\qquad y=w-r,\qquad m=H_r-2y,\qquad
 t_r=x\left\lfloor\frac{T-2r}{x}\right\rfloor .
\]

By Lemma~\ref{v4tra:oneblock}, after transferring divisors
of total length $r$ to the frequency, the nonzero terms
have these parameters and the prefactor has exponent at
most $4r$. Retain at most $t_r$ of the prime length and
bound the other prime sums pointwise. The $t_r$ are
nonnegative and nonincreasing. The cumulative length
removed by pointwise estimation is at most
$T-t_r\le 2r+x$. Indeed, the last such removal reduced
the prime length to the prescribed bound, and any
shortening during the transforms only decreases the
length to be removed.

We first bound the exceptional terms at each such step.
For each fixed character $\Phi_i$ consider the pairs
$(u,p)$ for which the inducing $L$-function has a zero in
\[
            \Real s\ge3/4+\omega,\qquad |\im s|\le2U^\tau .
\]
Here $\omega,\tau>0$ may be taken arbitrarily small, with
$\tau$ sufficiently small after $\omega$. Count the pairs
jointly, since the map $(u,p)\mapsto up^2$ has divisor
multiplicity. Write $up^2=u_*b_6^6$ with $u_*$ sixth-power-free,
including its unit, and $q_{b_6}=U^{v+o(1)}$.

At fixed unit data different
$u_*$ give distinct finite twists by the sextic parametrization.
The inducing conductor is $\ll q_{u_*}$ and omitting Euler
factors introduces no zeros in $\Real s>0$.
Apply Lemma~\ref{v4shift:twists} and take the finite union
over the $\Phi_i$. As $\omega,\tau$ and the exponent of
the additional factor in that lemma tend to zero, the
upper exponent of the count is at most
\[
                  v+(H_r-6v)/4\le H_r/4 .
\]

For a factor of length $a_0$ the limiting exponent of
the square in central normalization is at most $.71a_0$
for every twist and $.5a_0$ off the exceptional set.
Indeed apply Lemma~\ref{v4shift:buffer} to the right of
$171/200$ from Proposition~\ref{prop:v4prelim} and of
$3/4+\omega$, respectively. Use $L$ for an ordinary sum
and $1/L$ for an inverse sum. For a prime sum apply
Cauchy's formula to $\log L$ in the slightly larger
zero-free region to estimate $-L'/L$, then subtract the
higher prime powers. In central normalization their
contribution is $U^{o(1)}$. On the initial line the tails
beyond $U^\tau$ are negligible by smoothness.

If the prime length before this step is $t\le T$, the
previously removed length is at most $T-t$. Subtracting $H-w$
from the exponent of the exceptional contribution gives
\begin{equation}\label{v4tra:exception}
\begin{aligned}
 4r+(T-t)/2+H_r/4+.71(D+t)-H+w
 &\le -.04H+2.5r-.355S+.29w\\
 &\le -.04H+.11S\le-.007H .
\end{aligned}
\end{equation}

Off the exceptional set, bound the excess prime sums
pointwise before enlarging the remaining positive sum.
The total exponent from the pointwise estimates is at
most $(2r+x)/2=r+x/2$. Apart from $x/2$, the two zero
frequencies in \eqref{v4tra:one}, including all previous
factors, have exponents at most
\[
\begin{aligned}
 H_r-y+5r&=H-w,\\
 D+T-2r+y+3c+5r
    &=H-S/2+2r+3c\le H-w
\end{aligned}
\]
by \eqref{v4tra:blocks}. The first inequality in
\eqref{v4tra:exception} and the bounds just obtained
for the zero frequencies hold also for an initial segment
of the transfers, provided the cutoffs remain nonnegative
and the block conditions hold.

At $r=w$ the remaining auxiliary ideal is $1$ and
$D+2t_w\le H-6w$. With prime length $t'\le t_w$
and length $D'\le D$ for the ordinary pair or inverse sum,
Lemma~\ref{v4shift:products} at multiplier $1$ gives
\[
 H-6w+\frac{(D'+2t'-H+6w+6x)_+}{4}
                   \le H-6w+3x/2 .
\]
Including $5w+x/2$ proves \eqref{v4tra:short}.
For $z>T$, bound the prime sums in excess of
$x\lfloor T/x\rfloor$ on the prescribed class before
enlarging the sum. Their total length lies in
$[z-T,z-T+x]$, hence their exponent is at most
$(1/2-d)(z-T)+x/2$. This proves \eqref{v4tra:long}.
For an unrestricted excess of $O(x)$ the pointwise estimate
valid for every twist suffices in this first step.
\end{proof}

\begin{lemma}[Adjoining primes to the auxiliary ideal]\leavevmode\label{v4tra:forward}
\resultmark{Lemma}{Adjoining primes to the auxiliary ideal}
Suppose $H=1$, $0\le w\le1/2$, and the squarefree ideals
$p_0$ are products of primes of length $x$. Designate
prime sums of total length $b\le z$. Then
\begin{equation}\label{v4tra:for}
\begin{aligned}
 \mathfrak e_1(1,w,D,z)\le\max\bigg\{&
       1-w,\ D+z+w+b,\\
 &\sup_{\substack{0\le y\le b,\ D'\le D\\z'\le z-b}}
          \big(y+\mathfrak e_1(1,w+y,D',z')\big)\bigg\}.
\end{aligned}
\end{equation}
Here $y,z'$ are multiples of $x$. The new auxiliary ideal
is a squarefree product of $p_0$ and additional primes of
length $x$ with total length $y$.
\end{lemma}
\begin{proof}
Fix $p_0$ and put $m=1-2w$. The zero frequency in the
first orbital summation has exponent at most $m$.

In a squared norm $\mathcal H_i(p_0)$ of the form
\eqref{v4tra:side}, let $p$ be the product of those
designated prime indices which remain. It is squarefree
of length $0\le y\le b$. Take $p=1$ for the empty product.
Write the full index as $pa$. The symbol at $p_0$ requires
$(p,p_0)=1$. On $(p,a)=1$,
\[
          G(pa,h)=G(p,h)G(a,h)\chi_a[p]^2
\]
by \eqref{v4tra:crt}. With $p,a$ squarefree the right
side vanishes whenever $(p,a)\ne1$. Thus we may extend
the separated expression by zero, keeping
$\chi_a[p]^2\chi_a[p_0]^2=\chi_a[p_0p]^2$
on the remaining ideal $a$. The frequency remains $h$.

Split $D_0=D_pD_a$ with $D_p\mid p$, $D_a\mid a$, and
apply Cauchy--Schwarz over the divisors of $D_0$.
Fix the subset of designated prime sums which remain.
On a dyadic interval $q_p\asymp P$ use
$A_*^{-1/2}=P^{-1/2}(A_*/P)^{-1/2}$.
With smooth tests already separated, the
coefficient of $p$ including $G(p,h)$ has absolute
value at most $U^{-y/2+o(1)}$ by the central weights
and the divisor bound.

Let $\alpha$ index $h$, the
divisors, their factorizations and the splitting of $D_0$.
Write $F_{\alpha,p}$ for the remaining sum over $a$,
including the square root of the first prefactor.
The triangle inequality in $\ell^2$ gives
\[
 \left(\sum_\alpha
       \left|\sum_p a_{\alpha,p} F_{\alpha,p}\right|^2\right)^{1/2}
 \preceq U^{-y/2}
 \sum_{\substack{p\ {\rm squarefree}\\(p,p_0)=1}}
       \left(\sum_{\alpha:\ D_p\mid p}|F_{\alpha,p}|^2\right)^{1/2}.
\]
At fixed $p$ the number of choices of $D_p$ is thus
divisor bounded. We keep $D_a\mid a$ in the sum over $a$
and retain the other restrictions there until the divisor
expansions or the zeros of the symbol enforce them.

At fixed $p_0,p$ use the second orbital summation with
\[
 \begin{gathered}
 R_1=R_0,\qquad A_1=A_*/P,\qquad E_* A_1^2/R_1=T_*/P^2,\\
 K_1=K_0,\qquad L'=L-y,\qquad p'=p_0p .
 \end{gathered}
\]
By \eqref{v4tra:origin} the zero frequency has exponent
at most $L\le D+z$.
For nonzero frequency, \eqref{v4tra:free} and
\eqref{v4tra:outside} give
\[
 m'=m-2y=1-2(w+y),\qquad
                  \text{exponent of the prefactor}\le y .
\]
All designated prime sums have either been transferred or
reduced to single terms. Hence $D'\le D$ and $z'\le z-b$.

Let $E'_1,E'_2$ denote the two resulting sums of squares.
Use the common weights obtained above, now separating
also over $p_0,p$. For each choice of scales and weights,
\[
\begin{aligned}
 \mathcal H_i(p_0)^{1/2}
 &\preceq U^{-y/2}\sum_p
       \left(U^{(D+z)/2}
             +U^{y/2}(E'_1(p_0p)E'_2(p_0p))^{1/4}\right)\\
 &\preceq U^{(D+z+y)/2}
             +\sum_p(E'_1(p_0p)E'_2(p_0p))^{1/4}.
\end{aligned}
\]
The central factor $U^{-y/2}$ cancels $U^{y/2}$ from
the transformed square. We sum the estimate over the
smooth weights using the summable majorants described above.

Sum over $p_0$ with normalization $U^{-w/2}$ as in
$\mathcal M_1^{1/2}$. For the two zero frequencies the
exponents after squaring are at most
\[
             m+w=1-w,\qquad D+z+y+w\le D+z+b+w .
\]
For the nonzero term,
\[
 \sum_{p_0,p}(E'_1(p_0p)E'_2(p_0p))^{1/4}
 \le \prod_{j=1}^2
           \left(\sum_{p_0,p}E'_j(p_0p)^{1/2}\right)^{1/2}.
\]

The product $p_0p$ determines the pair $(p_0,p)$ up to
divisor multiplicity. For either new product this gives
\[
 U^{-w}\left(\sum_{p_0,p}E'(p_0p)^{1/2}\right)^2
             \preceq U^y\mathcal M'_1(1,w+y,D',z').
\]
For the two sides of the first summation we also use
\[
 \sum_{p_0}(\mathcal H_1(p_0)\mathcal H_2(p_0))^{1/4}
 \le\prod_{i=1}^2
         \left(\sum_{p_0}\mathcal H_i(p_0)^{1/2}\right)^{1/2}.
\]
Thus the two sides may have different values of
$y,D',z'$ and the larger exponent suffices. This proves
\eqref{v4tra:for}.
\end{proof}

\subsection{The inverse moment averaged over squarefree ideals}
\label{v4sqa:section}

The fixed-multiplier estimates \eqref{v4shift:inverse}
and~\eqref{v4shift:product} apply separately to each
twist $up^2$. When $p$ has length $\ell$ and its prime
divisors have lengths at most $x$, averaging over $p$
allows us to replace the term $\ell/2$ in these estimates
by $\ell/3+x$ whenever the latter is smaller. The essential
step is to include a divisor of $p$ in the large sieve
of Lemma~\ref{v4sieve:smooth}.

Use the results of Section~\ref{intro:inputs}. Use the field, generators,
fixed characters, coprimality conditions and weights of
Sections~\ref{v4shift:setup} and~\ref{v4tra:section}.
All lengths are bounded limiting logarithms to base $U$.
In estimates $U^A$ may denote any common scale or radius
of length $A$. In identities we use the actual scales.
Write $\preceq$ as in Section~\ref{v4tra:section}.
The fixed character in the inverse sum is $\Phi$, with
\[
 \vartheta=\Phi\bar\Lambda\overline{G_{\rm fin}},
 \qquad \mathbf m(\vartheta)\ne0 .
\]

For fixed $x>0$ let $\mathcal P_\ell$ be any collection of
squarefree exterior ideals $p$ with
\[
 q_p=U^{\ell+o(1)},\qquad
 q_\p\le U^{x+o(1)}\quad(\p\mid p),
\]
uniformly over the collection, counted at most with divisor
multiplicity. In particular $\#\mathcal P_\ell\preceq U^\ell$.
In each factor the weight and the additional set of omitted
Euler factors are independent of $(u,p)$. We allow $(u,p)\ne1$.

\begin{proposition}[Mean square with a varying square multiplier]
\leavevmode\label{v4sqa:average}
\resultmark{Proposition}{Mean square with a varying square multiplier}
Put
\[
 q_*=\min\{\ell/2,\ell/3+x\},\qquad M=m-q_*,\qquad m\ge0 .
\]
For an inverse sum of length $D$ one has
\begin{equation}\label{v4sqa:inverse}
 \sum_{p\in\mathcal P_\ell}\sum_{0<q_u\le U^m}
      |I_{up^2}(U^D)|^2
 \preceq U^{\ell+\max\{m,(m+5(D+q_*))/6\}} .
\end{equation}
Suppose in addition that the zero-free hypothesis of
Lemma~\ref{v4shift:products} holds for all the fixed characters.
Let $\mathcal Q_i$ be further sums as in that lemma, with
lengths $0\le x_i\le x$, $1\le i\le n$, $z=\sum_i x_i$,
where $n$ is fixed. If $D+z\le M$, then
\begin{equation}\label{v4sqa:product}
 \sum_{p\in\mathcal P_\ell}\sum_{0<q_u\le U^m}
   \left|I_{up^2}(U^D)\prod_{i=1}^n\mathcal Q_i(up^2)\right|^2
 \preceq U^{m+\ell+(D+2z-M+6x)_+/4}.
\end{equation}
\end{proposition}

For $q_*=\ell/2$ the assertions follow by summing
\eqref{v4shift:inverse} and \eqref{v4shift:product} at fixed $p$.
Indeed $w=p^2$ gives $q=X_2=\ell$ and $Q_1=\ell/2$ in
\eqref{v4shift:cost}. For $q_*=\ell/3+x$ we keep $x$ fixed
and include part of $p$ in the second index of the sieve
\eqref{v4sieve:smoothbound}. This gives a saving in the
range $\ell>6x$. The factor $U^\ell$ in the bound
accounts for the full range of $p$. For a single prescribed
multiplier the term in \eqref{v4shift:inverse} remains $\ell/2$.

\paragraph{The squarefree part of a cubic sum.}
For a period character $\theta$ and a twisting parameter
$kJ$ in $\mathcal O\setminus\{0\}$ put
\[
 \mathcal T_\theta(Y;kJ)=
 \sum_{c\ {\rm squarefree}}\sum_n
 \frac{\gamma_2(c)\theta(cn^3)\chi_{cn^3}[kJ]}
      {\sqrt{q_c}\,q_n}\,V(q_cq_n^3/Y).
\]
The test $V$ is smooth on a fixed compact annulus.
Write $\mathcal T^\circ_\theta$ for the restriction to $n=1$.
For an allowed generator $J$ put
\[
 Q(J)=\log_U q_{\operatorname{rad}(J)}
        -\frac12\sum_{\ord_\p J\equiv4\bmod6}\log_U q_\p .
\]
In exponents we take its limit. This is $Q_1$ in
\eqref{v4shift:cost} with $w=J^5$.

\begin{auxlemma}[Mean square of the squarefree cubic sum]
\leavevmode\label{ex:09b:cubic}
\resultmark{Lemma}{Mean square of the squarefree cubic sum}
Let $\theta$ be $\vartheta$ times a fixed finite twist
unramified outside $S_K$, and let $J$ be an allowed
generator of polynomial norm. For $H,N\ge0$ we have
\begin{equation}\label{v4sqa:column}
 \sum_{0<q_k\le U^H}|\mathcal T^\circ_\theta(U^N;kJ)|^2
       \preceq U^{\max\{H,N,(5H+N+5Q(J))/6\}} .
\end{equation}
\end{auxlemma}
\begin{proof}
Use the second orbital summation of
\cite[proof of Lemma~6.1, \S6.3, p.~18]{ERH1922},
as in the proof of \eqref{v4shift:short}, for the
squarefree sum alone. Apply \eqref{v4tra:poisson} with
the smooth majorant for the ball of
Section~\ref{v4shift:mixed}, retaining all unit sectors.
The zero frequency requires coincident squarefree indices
and contributes $\preceq U^H$.

For the other frequencies
write the indices as $D'a,D'b$ with $(a,b)=1$, and expand
the condition $(k,D')=1$ by summing over $e'\mid D'$.
The primitive modulus on the remainders is $ab$. The orbital
scale is $U^H/q_{e'}$ and $q_a,q_b\asymp U^N/q_{D'}$.
With a cutoff enlarged by $U^\eta$, $\eta>0$, the nonzero
frequency $l$ and the new twisting parameter $u'$ satisfy
\[
 q_l\ll U^{2N-H+\eta}\frac{q_{e'}}{q_{D'}^2},
 \qquad u'=le'(D'/e')^2,\qquad q_{u'}\ll U^{2N-H+\eta}.
\]

The two Gauss cross factors cancel by reciprocity. The remaining
coefficient follows from
\[
 \begin{aligned}
 \gamma_2(a)\gamma_1(a)\theta(a)
     &=\mu(a)(\theta\Lambda G_{\rm fin})(a),\\
 \chi_a[J]\chi_a[D']^{-2}\chi_a[e']\overline{\chi_a[l]}
     &=\overline{\chi_a[u'J^5]} .
 \end{aligned}
\]
For the first identity use the prime identity of
Section~\ref{ex:02:hecke} and \eqref{v4ref:crt}.
The powers from a pair of distinct primes add to $4+2=6$.
For the second identity use $u'=lD'^2/e'$ and
$\overline{\chi_a[J^5]}=\chi_a[J]$ on the retained
coprime locus. Both sides vanish at a common prime of
$a$ and $J$. The factor at $D'$ comes from
\eqref{v4ref:crt}. Open $(a,b)=1$ by the full sum over
$b'\mid(a,b)$ in the separated expression. The inverse lengths
are at most $N$, with scales $U^N/(q_{D'}q_{b'})$. The two
normalizations on $D'$, the multiplier
$U^H/(q_{e'}\sqrt{q_aq_b})$ after evaluation of the Gauss sums,
and the extraction of $b'$ give
\[
             \ll \frac{U^{H-N}}{q_{e'}q_{b'}} .
\]

Use common dyadic cutoffs and separate the smooth orbital
kernels in the logarithms of the norms by the argument
proving \eqref{v4op:decay}
before applying Cauchy--Schwarz. The tails beyond the
enlarged cutoff are negligible if the order of decay is
taken sufficiently large after $\eta$ is fixed. For each
$b'$ the ideals $e'$ and $D'/e'$ divide $(u')$, and these
divisors determine the orbit of $l$. We may omit the
factor $1/q_{e'}$ and use $\sum_{b'}1/q_{b'}\ll1+\log U$
over the polynomial range.

Imposing a further condition of coprimality to an ideal
$B$ of polynomial norm in an inverse sum gives a linear
combination of shorter inverse sums by convolution with
the geometric series at $\p\mid B$. The sum of the
absolute weights is
\begin{equation}\label{v4sqa:deletions}
 \sum_{d\mid B^\infty}q_d^{-1/2}
      =\prod_{\p\mid B}(1-q_\p^{-1/2})^{-1}=U^{o(1)} .
\end{equation}

Even when $B$ depends on $u'$, we may therefore take the
supremum over shorter scales without this additional
condition. On each dyadic interval the one-dimensional
Sobolev inequality in the logarithm of the scale bounds
the square of the supremum by a constant times the integral
of the square and the square with one Euler derivative
on the test. A one-sided interval ending at the upper
cutoff suffices.

Since the support is annular, there are
$O(1+\log U)$ nonempty intervals. Explicitly, on an interval
$I$ of length one in the logarithmic variable, for $F\in C^1(I)$
we use
\[
 \sup_{s\in I}|F(s)|^2
  \ll \int_I\bigl(|F(t)|^2+|F'(t)|^2\bigr)\,dt .
\]
This follows by averaging $F(s)=F(t)+\int_t^s F'(v)\,dv$
over $t\in I$ and applying Cauchy--Schwarz. The resulting
test is common to all $u'$ in the enlarged sum. Fourier decay
dominates the required seminorms, including the one further
derivative.

If $2N-H<0$ the nonzero part is empty for sufficiently small
$\eta$. Otherwise $\theta\Lambda G_{\rm fin}$ is $\Phi$ times
a fixed finite twist and satisfies the inverse hypotheses.
Apply \eqref{v4shift:inverse}, then let $\eta$ decrease
to zero. The exponent for the nonzero frequencies is at most
\[
 H-N+\max\{2N-H,(2N-H+5N+5Q(J))/6\}
       =\max\{N,(5H+N+5Q(J))/6\}.
\]
This proves \eqref{v4sqa:column} independently of
Proposition~\ref{v4sqa:average}.
\end{proof}

\paragraph{Regrouping an unmarked reflection.}
Before applying the cubic transformation twice, we identify
the character of the full dual ideal in
\eqref{v4ref:digits}--\eqref{v4ref:theta}. Let $\theta$ be
unitary and unramified outside $S_K$ with
$\mathbf m(\theta)\ne0$. In \eqref{v4ref:primal} take
$m=\upsilon m_0$ with $m_0$ allowed and $\upsilon\in\mathcal O^\times/\Gamma$
its unit sector. We impose no additional coprimality condition
and use no marked primes.

Fix all primes of $(m_0)$, including those of valuation one.
Let $F_0$ be the product of the active primes. Let $a'$ be
supported on $F_0$ with $e_\p=\ord_\p a'=K_\p+2$ there.
For the exponent $u_\p$ of the unit in \eqref{v4ref:digits} put
\begin{equation}\label{v4sqa:residue}
 r_\p\equiv u_\p+2K_\p=u_\p+2e_\p-4\pmod6,\quad
 1\le r_\p\le6,\qquad J'=\prod_{\p\mid F_0}\p^{r_\p}.
\end{equation}
At fixed frequency unit $\epsilon$ the remaining dependence on
$\mathfrak a=c'n'^3$ in the reflected term is
\begin{equation}\label{v4sqa:regroup}
 \frac{\gamma_2(c')\theta'(\mathfrak a)\chi_{\mathfrak a}[J']}
      {\sqrt{q_{c'}}\,q_{n'}}
 \Phi_{\upsilon,\epsilon,\theta,V}
       \left(\frac{Yq_{a'}q_{\mathfrak a}}{q_{F_0}^2}\right),
 \qquad
 \theta'=\bar\theta\,\overline{\xi_\upsilon}\,\xi_\epsilon^4 .
\end{equation}

Here $c'$ is squarefree, $n'$ is arbitrary, and the two
ideals may have common primes. The scalar omitted from
\eqref{v4sqa:regroup} depends only on the fixed prime
divisors, the units and the active local terms. Its modulus is
\[
     \prod_{\p\mid F_0}|D_\p|
       \prod_{\substack{\p\mid m_0\\\p\nmid F_0}}(1-q_\p^{-1})
\]
in the notation of \eqref{v4ref:digits}.

Indeed a free or inactive prime $\q$ has
$(K_\q,u_\q)=(a,2a)$ where $a=\ord_\q\mathfrak a$.
The pair with an active $\p$ has power
$a(u_\p+2K_\p)$, while a pair of spherical primes of
valuations $a,b$ has power $4ab$. The former gives
$\chi_{\mathfrak a}[J']$ by reciprocity, and the latter combines
the spherical scalars to give $\gamma_2(c')$ by
\eqref{v4ref:crt}, since $4ab$ depends only on $a,b\bmod3$.
The power on the frequency unit at $\q$ is $4a$, which includes
the sheet factor in \eqref{v4ref:theta}. The other period factor
at $\q$ is $(\theta(\q)\chi_\q[\upsilon])^{-a}$.

This proves \eqref{v4sqa:regroup}. In particular $r_\p=6$
retains the zero at an active prime, whereas an inactive
prime may divide the spherical index. Both unit characters
are fixed finite twists unramified outside $S_K$.
Equivalently, in the separated expansion of
\cite[Theorem~3.5, (3.27), pp.~13--14]{HuQRH} one sums
back over the class of $c'$ and groups the kernel by
$[c'][n']^3$ before the second reflection.

On a dyadic interval $q_{\mathfrak a}\asymp R$ write
$Yq_{a'}R/q_{F_0}^2=U^{-\kappa+o(1)}$, with $\kappa\ge0$.
By \eqref{v4ref:profile} the kernel and its fixed logarithmic
derivatives are $\preceq U^{-\kappa/4}$. Multiply by the
smooth dyadic cutoff and expand in a Fourier series in
$\log(q_{\mathfrak a}/R)$ on a larger fixed interval.
After insertion of a common annular cutoff, the test for
the $j$th mode has seminorms of polynomial growth in
$1+|j|$. Its coefficient for each $m$ is, for every fixed $A_0$,
\[
       \ll_{A_0} U^{-\kappa/4+o(1)}(1+|j|)^{-A_0}.
\]

Choose $A_0$ sufficiently large after specifying the
derivative orders required by the second reflection.
The same separation applies when the cube variable is
fixed and we sum over the squarefree part alone.

At each application retain whole dyadic intervals on
which the kernel argument is $\ll U^\eta$ for small fixed
$\eta>0$. For the omitted tail use two inverse powers of
the argument for the absolutely convergent majorant after
\eqref{v4ref:profile}, and arbitrarily many further powers
for decay. The majorant is bounded by a fixed power of $U$
uniformly in the scales.

Hence for any fixed $A>0$ the
tail can be made $O(U^{-A})$ before summing over $m$ and
applying a subsequent transformation.
On the retained intervals all ideal norms are polynomial
in $U$. At fixed $F_0$ the number of $a'$ there is
$U^{o(1)}$ since for every $\rho>0$ and fixed $B_0$
\[
 \#\{a'\mid F_0^\infty:q_{a'}\le U^{B_0}\}
     \le U^{B_0\rho}\prod_{\p\mid F_0}(1-q_\p^{-\rho})^{-1}
     \le U^{B_0\rho+o(1)} .
\]
Separate the bounded primes from the rest and apply the
divisor bound to see that the product is $U^{o(1)}$.
Then let $\rho$ decrease. The number of possible active
sets is also divisor bounded.

We let $\eta$ tend to zero in the length inequalities.
Indeed, if the limiting bound failed by a fixed power,
take $\eta$ tending to zero and fix the decay orders at
each step. Take $U$ sufficiently large to absorb the
constants, and pass to limits of the bounded dyadic
lengths along a sequence giving the violation. In these
limits $\kappa\ge0$, including for intervals with
argument between $1$ and $U^\eta$.

\begin{lemma}[A completed cubic sum averaged over squarefree ideals]
\leavevmode\label{v4sqa:cubic}
\resultmark{Lemma}{A completed cubic sum averaged over squarefree ideals}
Let $J_0$ be a common allowed generator with $q_{J_0}=U^{o(1)}$.
For $\Delta\ge\ell/3+x$ and $a=D-\Delta$ one has
\begin{equation}\label{v4sqa:terminal}
 \sum_{p\in\mathcal P_\ell}\sum_{0<q_k\le U^a}
     \left|\mathcal T_\vartheta(U^D;kJ_0p^{10})\right|^2
                 \preceq U^{D+\ell}.
\end{equation}
\end{lemma}

\begin{proof}
If $a<0$ the sum is empty. Write $(k)=g s d$, where $g$ is
the full powerful part, $s$ consists of the primes of valuation
one in $k$ dividing $J_0p$, and $d$ is squarefree and coprime
to $gsJ_0p$. Denote their lengths by $G,S,H$, respectively,
and put $h=a-G-S-H\ge0$. Here $S$ denotes a length and $S_K$
the fixed places. We have at most $U^{G/2+o(1)}$ choices for
$g$ by the representation as a square times a cube. At fixed
$p$ the number of choices of $s$ is divisor bounded. Fix the
unit sector of $kJ_0p^{10}$ and the frequency unit.

Apply \eqref{v4sqa:regroup}. At each prime of $d$ the
valuation class is $1$, so only the active term with
$e_\p=0$, $|D_\p|=1$ and $r_\p=3$ occurs. Thus $F_0=df$,
$f\mid\operatorname{rad}(gpJ_0)$ and $a'$ is supported on $f$.
Write $F,t$ for the lengths of $f,a'$. Denote by $s_1$ the
limiting exponent of $\prod_{\p\mid f}|D_\p|^2$, omitting zero
terms. A prime of $p$ outside $gsJ_0$ has valuation class $4$.
For these primes the table gives
\[
 \begin{array}{c|ccc}
 e_\p &0&1&\ge3\\ \hline
 r_\p &6&4&\text{as in \eqref{v4sqa:residue}}\\
 q_\p^{2-e_\p}|D_\p|^2&q_\p&\le q_\p&\le q_\p^{-2}
 \end{array}
\]
There is no term with $e_\p=2$.

For $e_\p>0$ we have
$|D_\p|\le q_\p^{-i}$ for $e_\p=1+3i$, $i\ge0$, and
$|D_\p|\le q_\p^{1/2-i}$ for $e_\p=3i$, $i\ge1$.
Let $T,L,Z_0$ be the lengths of the three products in this
table in the order $0,1,\ge3$. Then
\begin{equation}\label{v4sqa:local}
 \begin{gathered}
 F\le G/2+\ell,\qquad s_1\le-T,\qquad
 \Theta:=G+S+\ell-2F+t-s_1\ge3Z_0,\\
 T+L+Z_0\ge\ell-G/2-S,\qquad
 t\le\ell+\Theta-S-T .
 \end{gathered}
\end{equation}
For the bound on $\Theta$ use the table at these primes
and the bound $q_\p^2$ at each other active prime of $f$.
At primes dividing $g$ the powerful valuations contribute
at least two. Each prime dividing $s$ outside $J_0$ occurs
in both $s$ and $p$. The support of $J_0$ has length zero.
The last inequality follows from the definition of $\Theta$,
the bound on $F$ and $s_1\le-T$.

Partition the full dual index $c'n'^3$ smoothly into
dyadic intervals of length $C$ in the logarithmic convention. Put
\[
       \kappa=2H+2F-D-t-C\ge0 .
\]
The squared kernel contributes the exponent $-\kappa/2$.
At fixed $p,g,s,f,a'$ and $n'$ the only symbol coupling
$d$ to $c'$ is $\chi_d[c']^3$. After extracting $1/q_{n'}$,
the factor on $n'$ depending on $d$ has modulus at most one.
The coefficients of $c'$ have squared norm $\preceq1$ by
the normalization $q_{c'}^{-1/2}$. Apply \eqref{v4norm:quadratic}
and the triangle inequality in $\ell^2(d)$ to the sum over
$n'$, using $\sum_{q_{n'}\le U^{O(1)}}1/q_{n'}\ll1+\log U$.
The resulting upper exponent is
\[
          \ell+G/2+s_1-\kappa/2+\max(H,C).
\]

We may subdivide the norms of the individual products
and the absolute values of the scalars into dyadic intervals.
For each $(k,p)$ the number of choices of $f,a'$ and these
intervals is $U^{o(1)}$. Cauchy--Schwarz thus allows us to
take the largest contribution and pass to limiting lengths.
The term $H$ gives at most $D+\ell$, since
$H+G/2-D=-\Delta-G/2-S-h$. The term $C$ exceeds $D+\ell$
in exponent by
\begin{equation}\label{v4sqa:excess}
 \begin{aligned}
 E&=C+G/2+s_1-\kappa/2-D=\ell-2\Delta-R,\\
 R&=G/2+S+2h+\Theta+3\kappa/2.
 \end{aligned}
\end{equation}

It remains to treat $E>0$. In particular
\begin{equation}\label{v4sqa:room}
 R<\ell/3,\qquad E+3x\le\Delta,\qquad
 C-H=\Delta+G/2+S+h-s_1+\kappa/2+E\ge\Delta+E .
\end{equation}
At this point we choose between the following two estimates
using only $C$ and the fixed data, before subdividing by $n'$.

\paragraph{First case, $L\ge E+x/2$.}
Subdivide by the length $b$ of $n'$. Then $c'$ has length
$C_b=C-3b$ and the excess for this term is $E_b=E-3b$.
For $E_b\le0$ the quadratic estimate suffices. Otherwise
choose a divisor $p_1$ of the product of primes counted by
$L$ (those with $e_\p=1$) whose length $y$ satisfies
\[
 E_b+x/2\le y\le E_b+3x/2,\qquad
                  2y\le\Delta+E_b\le C_b-H .
\]

For the first pair of inequalities multiply the primes in
a fixed order until the lower bound is attained. At a
limiting equality take all available primes if necessary.
Each prime increases the length by at most $x$ in the limit.
For the other inequalities use \eqref{v4sqa:room}.

Fix the dyadic ranges, including that of $n'$, and make this
choice once for each available set of primes in the fixed
order, independently of the individual $c',n'$. Subdivide by
the resulting scale.
Write
\[
 p=p_0p_1,\qquad f=f_0p_1,\qquad a'=a'_0p_1 .
\]
At fixed $p_0,g$ the ideals $s,f_0$ divide $p_0J_0$ and
$\operatorname{rad}(gp_0J_0)$, respectively. The count of
$a'_0$ supported on $f_0$ is subpower.

Fix these three
ideals and $n'$. The phases between active primes, the
factors involving $n'$ alone and the interaction of $n'$
with $(d,p_1)$ all enter the coefficient of $(d,p_1)$.
After separation of the smooth weights the only factors
coupling $(d,p_1)$ to $c'$ in \eqref{v4sqa:regroup} are
\[
                 \chi_d[c']^3\chi_{p_1}[c']^4 .
\]

This includes the zeros at the varying primes. Since
$f_0$ is fixed, the remaining restrictions involve only
one of the two indices $(d,p_1)$ and $c'$ at a time.
For fixed complementary data the selection of $p_1$ may
restrict the pairs $(d,p_1)$, with at most divisor
multiplicity. We have $(d,p_1)=1$ and $H+2y\le C_b$.
In the notation of Section~\ref{v4sieve:section}, the
three scales are $U^{C_b+o(1)},U^{H+o(1)},U^{y+o(1)}$
respectively. Thus the ratio of the second scale times
the square of the third to the first is at most $U^{o(1)}$.
The prime divisors of $p_1$ have norm $\le U^{x+o(1)}$
since $p_1\mid p$. Apply \eqref{v4sieve:smoothbound} of
Lemma~\ref{v4sieve:smooth} with exponent $4$ to obtain
the squared norm bound $U^{C_b+x/2+o(1)}$.
Only $p_0$ remains to be counted, and its length is $\ell-y$.
Sum over $n'$ with the same harmonic weights in the joint
norm over $(d,p_1)$. The new excess is
\[
             E_b-y+x/2\le0 .
\]

\paragraph{Second case, $L<E+x/2$.}
By \eqref{v4sqa:local}--\eqref{v4sqa:room},
\begin{equation}\label{v4sqa:neutral}
 \begin{aligned}
 T&\ge 2\Delta+2h+2\Theta/3+3\kappa/2-x/2\ge2\ell/3,\\
 t+\kappa+G/2&\le\ell-T+R\le2\ell/3 .
 \end{aligned}
\end{equation}
Indeed $T\ge\ell-G/2-S-Z_0-L$, so substituting
$Z_0\le\Theta/3$ and $L<E+x/2$ gives the first inequality.
For the second use
\[
  t+\kappa+G/2\le\ell-T+\Theta-S+\kappa+G/2
                         \le\ell-T+R .
\]

Fix $p$. Use the smooth dyadic interval of $c'n'^3$
in \eqref{v4sqa:regroup} without separating $n'$.
Each annular Fourier mode gives another completed cubic
sum with character $\theta'$ of nonzero angular type and
twisting parameter
\[
     d^3\prod_{\p\mid f}\p^{r_\p}.
\]
Apply \eqref{v4ref:primal}--\eqref{v4ref:theta} a second
time, fixing all primes of this parameter and the new
frequency unit.

At a prime of $d$ the class is $3$, so
the unique term is active, with $e''_\p=0$, scalar of
modulus one and final exponent $8-3-4=1$. At each prime
counted by $T$ the first reflection gives exponent $6$.
In this class the inactive term allows the prime in the
spherical index. The only active term has $e''_\p=0$,
scalar of modulus $q_\p^{-1/2}$ and final exponent
$2-4\equiv4\bmod6$.

Thus the second active product is $df_2$ with $f_2\mid f$,
and the new ideal $a''$ is supported on $f_2$. Apart from
the prescribed primes of $d$ there are $U^{o(1)}$ choices
for these ideals, which can be fixed independently of $d$.
Write $F_2$ for the length of $f_2$, $T_2$ for the part
of $T$ still active, and $J''$ for the final multiplier
on $f_2$ given by \eqref{v4sqa:residue}. Then
\[
 F-F_2\ge T-T_2,\qquad
 \prod_{\p\mid df_2}|D_\p^{(2)}|^2\preceq U^{-T_2}.
\]

For a final squarefree ideal $c''$ of length $N$, the
support condition for the second kernel gives, in the limit,
\[
           C+\log_U q_{a''}+N+3\log_U q_{n''}\le2H+2F_2 .
\]
Hence
\begin{equation}\label{v4sqa:second}
 \begin{aligned}
 N&\le2H+2F_2-C\le D+t+\kappa-2(T-T_2),\\
 Q(J'')&\le F_2-T_2/2\le\ell+G/2-T+T_2/2 .
 \end{aligned}
\end{equation}
The second inequality uses the valuation $4$ on the $T_2$
primes. The final period character is $\vartheta$ times one
of finitely many finite twists by \eqref{v4sqa:regroup}.
The final symbol is $\chi_{c''n''^3}[dJ'']$.

In $\ell^2(d)$
sum over $n''$ by the triangle inequality with weights
$1/q_{n''}$. Its symbol involving $d$ has modulus at most
one. Since the second reflection has restored exponent
one at $d$, the sum over $c''$ has precisely the form
of Lemma~\ref{ex:09b:cubic}. Omit the restrictions on $d$
in the positive square only after separating the common
weights. The harmonic sum over the truncated range of $n''$
is $U^{o(1)}$.

Add $\ell+G/2+s_1-\kappa/2-T_2$ to the exponent of
\eqref{v4sqa:column}, then subtract $D+\ell$. The entry for
$H$ is nonpositive as before. By \eqref{v4sqa:second} and
$s_1\le-T$ the other two entries are at most
\[
 \begin{aligned}
 &t+\kappa+G/2-3T+T_2,\\
 &-5\Delta/6+t/6+G/12+5\ell/6-13T/6-T_2/4 .
 \end{aligned}
\]
They are bounded by $-2\ell/3$ and $-7\ell/9$ respectively by
\eqref{v4sqa:neutral}, $T_2\le T$ and $\Delta\ge\ell/3$.
This proves \eqref{v4sqa:terminal}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{v4sqa:average}]
Use $q_*=\ell/3+x$. We first show
\begin{equation}\label{v4sqa:short}
 \sum_{p\in\mathcal P_\ell}\sum_{0<q_u\le U^m}
       |I_{up^2}(U^D)|^2\preceq U^{m+\ell}
                 \qquad(D+q_*\le m) .
\end{equation}
We adapt the proof of \eqref{v4shift:short} to this sum
of squares over $(u,p)$. Lemma~\ref{v4sqa:cubic} supplies
\eqref{v4sqa:terminal} for the completed cubic sum. We specify which ideals may
be fixed before taking each mean square.

\paragraph{The two orbital summations.}
For the marked inverse moment with one family of twists
compare \cite[Theorem~4.1, p.~19]{HuQRH}. Here we keep the
sum over $p$ in both transformations.
Write $T_0=U^m$, $A=U^D$ for the actual bound on $q_u$
and the scale of the inverse sum. In the next calculation
we write ideals in place of their norms in positive real
expressions. Fix a small $\sigma_0>0$ and a smaller cutoff
exponent $\eta>0$. Induct on $\log_U A$ in steps of
$\sigma_0/2$. For $A\le U^{\sigma_0}$ the elementary
bound is $U^{m+\ell+\sigma_0+o(1)}$. Remove the additional
coprimality condition by \eqref{v4sqa:deletions} and the
supremum over scales justified there.

In the first orbital formula of
\cite[proof of Lemma~6.1, \S6.1, p.~17]{ERH1922}
take $g=p^{10}$, so $\chi_a[g]=\overline{\chi_a[p^2]}$
with the same zeros. The diagonal is $\preceq T_0U^\ell$.
For the common divisor $C$, expand coprimality to $C$ by
$e\mid C$ and coprimality of the two remainders by $t$.
The nonzero contributions are bounded by sums of
\begin{equation}\label{v4sqa:orbital}
 \frac{T_0}{eAt}\sum_{p\in\mathcal P_\ell}
    \sum_{0<q_j\ll K_1U^\eta}
       |\mathcal T^\circ_\vartheta(N;jJ_0p^{10})|^2,
 \qquad
 N=\frac A{Ct},\quad K_1=\frac{A^2e}{C^2T_0},
 \quad J_0=e^5t^4C^6 .
\end{equation}
Here and in the following orbital estimates we allow a
factor $U^{O(\eta)}$ and summable Fourier weights.
To see the multiplier in \eqref{v4sqa:orbital}, let $a$
denote a squarefree remainder after extracting $C$. The
substitution $u=eu_1$ contributes $\overline{\chi_a[e]}$.
The first orbital summation gives the normalized Gauss
factor $\bar\gamma_1(a)\chi_a[j]$ on this side. By
\eqref{v4ref:crt} and the prime identities of
Section~\ref{ex:02:hecke}, for $a=tc$ with $(t,c)=1$ we have
\[
 \mu(a)\Phi(a)\bar\gamma_1(a)=\gamma_2(a)\vartheta(a),
 \qquad
 \gamma_2(tc)=\gamma_2(t)\gamma_2(c)\chi_c[t]^4 .
\]
Thus the symbol on $c$ is
$\chi_c[je^5t^4 C^6 p^{10}]$, where $\chi_c[C]^6$
retains $(c,C)=1$. The power of $t$ likewise retains
$(c,t)=1$. By complete multiplicativity the character at
$p^{10}$ factors over the extracted divisors, even at its
zeros. Their characters and $\chi_t[j]$ have modulus at
most one in the positive square. For fixed $C,e,t$ the
annular Fourier modes are common to all $p,j$.

For $Ct<U^{\sigma_0}$ complete the sum by cubes as in
\cite[\S6.2, pp.~17--18]{ERH1922}. With
$\rho_j(b)=\vartheta(b)^3\chi_b[jJ_0p^{10}]^3$ the identity
\[
 \mathcal T^\circ_\vartheta(N;jJ_0p^{10})
    =\sum_h\frac{\mu(h)\rho_j(h)}{h}
       \mathcal T_\vartheta(N/h^3;jJ_0p^{10})
\]
uses $\sum_{h\mid n}\mu(h)=\one_{n=1}$ and retains all zeros.
After Cauchy--Schwarz with the harmonic weights, bound
$|\rho_j(h)|$ by one. At fixed $h\le U^{\sigma_0}$ we have
\[
 \begin{gathered}
 q_{J_0}\le (Ct)^{11}\le U^{11\sigma_0},\qquad
 \log_U(N/h^3)=D+O(\sigma_0),\\
 \log_U(K_1 U^\eta)\le 2D-m+\eta,\qquad
 2D-m=D-(m-D),\quad m-D\ge\ell/3+x .
 \end{gathered}
\]
For every prescribed $\eps>0$, \eqref{v4sqa:terminal}
therefore bounds the completed joint square by
$U^{D+\ell+\eps}$ if $\sigma_0,\eta$ are sufficiently small
and $U$ sufficiently large. The multiplier $T_0/(eAt)$
has exponent at most $m-D$. There are
$U^{O(\sigma_0)+o(1)}$ choices of $C,t,e,h$ in this range.

To justify uniformity under these perturbations of the
lengths, fix $\eps$. If no neighborhood of the limiting
lengths and no finite derivative order sufficed, we could
choose $\sigma_0,\eta$ tending to zero, derivative orders
tending to infinity, and violations at arbitrarily large
$U$ after normalizing those seminorms. Pass to limits of
the bounded lengths. The resulting $J_0$ has length zero
and the limiting frequency bound is at most $2D-m$,
contradicting \eqref{v4sqa:terminal}. Empty sums may be
omitted and nonempty scales below one are bounded below
by the fixed annular support.

This proves uniformity in
the fixed polynomial ranges. Each successive application
of the induction ends as soon as we use the completed
estimate, so its factor $U^\eps$ occurs only once.

For $Ct\ge U^{\sigma_0}$ take $H_0=1$. For $Ct<U^{\sigma_0}$
and $h>U^{\sigma_0}$ expand the cubes and apply
Cauchy--Schwarz with weights $1/n$. Put $H_0=hn$, with
weight $1/H_0$ per pair. The common character satisfies
$|\rho_j(H_0)|\le1$. At $K_2=K_1U^{2\eta}$ the second
orbital summation of \cite[proof of Lemma~6.1, \S6.3,
p.~18]{ERH1922} has diagonal
$\preceq A U^{\ell+O(\eta)}$ after summing with these
weights. Indeed at fixed $p,H_0$ the diagonal in
\eqref{v4sqa:orbital} is bounded up to $U^{O(\eta)}$ by
\[
             \sum_{C,t}\sum_{e\mid C}\frac{A}{C^2t}\preceq A .
\]

For the nonzero frequencies $l$, denote the common divisor
by $D'$. Use $e'\mid D'$ for coprimality to $D'$ and $b'$
for coprimality of the remainders. The parameters are
\[
 \begin{gathered}
 A'=\frac A{CtH_0^3 D'b'},\qquad
 u'=lee'(tD'/e')^2,\qquad q_{u'}\ll T_0H_0^{-6}U^{O(\eta)},\\
 \frac{T_0}{eAt}\frac{K_2}{e'(N/H_0^3)b'}
                   =\frac{H_0^3U^{2\eta}}{Ce'b'} .
 \end{gathered}
\]
The phase on the inverse remainder $a$ is
\[
 \chi_a[p^{10}]\overline{\chi_a[e]}\chi_a[tD']^{-2}
    \chi_a[e']\overline{\chi_a[l]}=\overline{\chi_a[u'p^2]}
\]
on the coprime locus. Thus $p$ is unchanged. At fixed
$C,H_0,b'$ the divisors $e,e',t,D'/e'$ of $(u')$ determine
$l$ with divisor multiplicity, independently of $p$.
After Fourier separation enlarge the squares to the
joint sum over $(u',p)$, using \eqref{v4sqa:deletions}
for any further coprimality conditions and shorter scales.
Thus no separate count of $p$ occurs in the nonzero terms.

Take $T'_0=T_0 H_0^{-3}U^{c_0\eta}$ with $c_0$ fixed large
enough. Then $A'\le AU^{-\sigma_0}$ and $T'_0/A'\ge T_0/A$,
so the same length restriction holds. The inductive
estimate gives $T'_0U^\ell$ times the additional factors
specified below, and $H_0^{-3}$ cancels $H_0^3$. Omit
$1/e'$ and sum with weights $1/C,1/b',1/H_0$ and at most
divisor multiplicity. This proves \eqref{v4sqa:short}.

More precisely, for an upper bound $B$ on $\log_U A$
there are at most $2+\lceil 2B/\sigma_0\rceil$ steps.
Choose $\eps$ in the completed estimate first, then
$\sigma_0$, then $\eta$ and the additional exponents at
each step sufficiently small for that number of steps.
In particular the total increase in the length of the
sum over $u$ from $c_0\eta$ may be kept below one.
The norms of all excluded ideals and all other scales remain
polynomially bounded.

Choose derivative orders backwards
so that the preceding Fourier decay dominates the Sobolev
derivative and all subsequent seminorms. For equality in
the initial length constraint first increase the radius
by an arbitrarily small fixed power of $U$ and then let
that power tend to zero.

\paragraph{Extension to all lengths.}
Apply the sixth-power averaging argument in
\cite[proof of (7.2), p.~19]{ERH1922}, keeping $p$ in the
sum. We resume writing $q_a$ for the norm. Put $T_0=U^m$ and
choose $R=\max(2,T_0,U^{D+q_*+2\nu})$ for $\nu>0$ and
$A_0=(R/T_0)^{1/6}$. For sixth-power-free $u$, every ideal $a$
with $q_a\le A_0$ gives
\[
 I_{up^2}(Y)=\sum_{\substack{d\mid\operatorname{rad}(a)\\(d,B)=1}}
 \frac{\mu(d)\lambda_{i,up^2}(d)}{\sqrt{q_d}}\,
                       I_{ua^6p^2}(Y/q_d),\qquad Y=U^D ,
\]
where $B$ is the original ideal of excluded primes.

Indeed $d$ is the product of precisely those prime factors
of the squarefree index which divide $a$. The map
$(u,a,p)\mapsto(ua^6,p)$ is injective by exterior valuations
and the unit sector. There are $\gg A_0$ choices of $a$
by orbital summation at modulus one, as in the cited
proof, using the unit ideal for bounded $A_0$. Average the squares over these ideals
and apply Cauchy--Schwarz with the divisor bound.

By \eqref{v4sqa:short} the result is
\[
 \preceq \frac1{A_0}\sum_{q_d\le A_0}\frac1{q_d}
       \sum_{p\in\mathcal P_\ell}\sum_{0<q_k\le R}
                      |I_{kp^2}(Y/q_d)|^2
 \preceq U^\ell R/A_0 .
\]
Let $\nu$ decrease. In $u=u_*v^6$ we again include the unit
in the sixth-power-free parameter $u_*$. Fix $v$ and omit
its prime divisors independently of $p$.
The two terms at radius $T_0/q_v^6$ sum with weights
$q_v^{-6},q_v^{-1}$, respectively. This proves
\eqref{v4sqa:inverse}.

\paragraph{Products with additional sums.}
We prove \eqref{v4sqa:product} by induction on $n$,
starting with \eqref{v4sqa:short}. Put $T=D+z\le M$
and $d_*=D+2z-M$. If $m+\ell$ is smaller than a prescribed
small constant, the elementary exponent $m+\ell+T$
suffices since $T\le m$.

Suppose first that $d_*\ge-4x$. For each fixed $p$ take
the union of the exceptional sets in the proof of
Lemma~\ref{v4shift:products}. Before summing over $p$,
its cardinality has exponent at most $(m+\ell)/4$ by
Lemma~\ref{v4shift:twists} with radical length $\ell$.
Indeed on writing $u=u_*v^6$ with $q_v=U^{b_0+o(1)}$, the
inducing conductor is $\ll U^{m+\ell-6b_0+o(1)}$.
The twists at fixed $v,p$ are distinct up to bounded unit
multiplicity, by cancellation of the common character of $p^2$.

Choose the strip width $\omega>0$ first, then the height
exponent sufficiently small in terms of $\omega$ and the
lower bound on $m+\ell$, then the derivative orders, as
in the proof of that lemma. For every twist the square
of a factor of length $a$ has exponent at most $3a/4$
by the boundary $b\le7/8$.

Thus the exceptional contribution
has exponent at most
\[
 \ell+(m+\ell)/4+3T/4\le m+\ell,\qquad 3q_*\ge\ell .
\]
Off this union the limiting exponent of the square of
the last factor is at most $x_n/2$. Enlarge the remaining
positive sum and apply the induction hypothesis, using
\[
 x_n/2+(d_*-2x_n+6x)_+/4=(d_*+6x)_+/4.
\]

For $d_*<-4x$ use the two orbital summations of
Lemma~\ref{v4shift:products}, keeping $w=p^2$ throughout.
We specify when to sum over $p$. Write $p'$ for the
remainder of the last factor, denoted by $p$ in that
proof, and $y\le x_n$ for its length. Conjugation places
$\chi_a[p^2]$ on the product index. For every factorization
$a=l a'$ the symbol on $l$ has modulus at most one and
the symbol on $a'$ retains all its zeros.

Thus the triangle
inequality over the powerful part and its factorizations
applies in the joint norm over $(u,p)$. After extracting
the powerful part, the two zero frequencies have exponents
at most $m+\ell$ and $M+\ell$. Indeed the corresponding
bounds at fixed $p$ are $m$ and $L+4y\le M$, respectively,
and we sum over $p$ afterwards.

In the first nonzero term grouping by $H=h(p')^4$
leaves the symbol at $p^2$ on the remaining index $a'$.
Indeed \eqref{v4tra:crt} and the change of frequency give
\[
 G(p'a',h)=G(p',h)G(a',h(p')^4)
\]
on the coprime locus. The right side vanishes on its
complement by primitivity of the character modulo squarefree
$a'$.

At a given orbit $H$ the choices of $p'$ are divisor
bounded and $h$ is then determined. The separated weight
on $a'$ is independent of $p'$ and $p$.
In the second nonzero term \eqref{v4shift:free} gives
$u_{\rm new}=El$ of length at most $m-6y$ with phase
$\overline{\chi_{a_1}[Elp^2]}$ after undoing conjugation.
At fixed $C/E$ the divisors $E,G_0,V,D_a$ are recovered from
$El$ up to divisor multiplicity, independently of $p$.

In particular we count $E,G_0$ at each $El$. The symbol
$\chi_{a_1}[Elp^2]$ already enforces coprimality to both.
The exponent of the prefactor, including the count of
$C/E$, is at most $5y$ as in that proof. Fix the powerful
part, the original ideal of excluded primes and the outer
divisors imposing coprimality and squarefreeness before
taking the new joint sum.

In particular the common
M\"obius divisor $B_1$ and a square divisor $D_1^2$ on one
side contribute to the norm at most
\[
 \sum_{D_1\ {\rm squarefree}}
 q_{\operatorname{lcm}(B_1,D_1^2)}^{-1/2}
          \preceq q_{B_1}^{-1/2}
\]
on the polynomial range, by splitting off $(B_1,D_1)$.
The two sides together leave a harmonic sum over $B_1$.
All coprimality conditions from these divisors in the
inverse sums are common.

At each step separate the smooth
weights on common annuli before Cauchy--Schwarz, as in
the proof of \eqref{v4shift:product}. The factors on the
extracted ideals may depend on $p$ but have modulus at most
one apart from the indicated normalizations and logarithms.
Thus after enlargement we apply the shorter estimate once
to the joint sum over $(El,p)$, with length $m-6y$ for
$El$, threshold $M-6y$ and leading exponent $m+\ell-6y$.
This exponent already includes the sum over $p$.

The shorter lengths satisfy $D'\le D$, $z'\le z-y$,
with at most $n-1$ additional factors. If the inverse
sum has been exhausted, represent it by an inverse sum
supported on the unit ideal. Since
\[
 D'+z'\le T-y\le M-4x-2y\le M-6y,\qquad
 D'+2z'-(M-6y)\le d_*+4y ,
\]
induction gives at most
\[
 5y+m+\ell-6y+(d_*+4y+6x)_+/4
                \le m+\ell+(d_*+6x)_+/4 .
\]

At each of the finitely many steps use the endpoint
argument of \eqref{v4shift:free}. Increase the bound on
$q_u$ to accommodate the enlarged frequency cutoff and
any small increase of $x$ in $q_*$. A strictly negative
limiting length for $u$ leaves no nonzero frequency.
Let these increases and the strip widths tend to zero
after the estimates. This proves \eqref{v4sqa:product}.
\end{proof}

\subsection{A partial return for the inverse moment}

Lemma~\ref{v4tra:back} transfers all prime factors of
the squarefree ideal $p$ to the frequency. For an inverse
sum we can stop earlier and average over the remaining
divisors of $p$ by Proposition~\ref{v4sqa:average}.
This allows the length $Y$ of $p$ to exceed $S'/6$.
We determine how much of $p$ to transfer so that the
remaining sum satisfies \eqref{v4sqa:product}.

\begin{lemma}[Partial return in the inverse moment]
\leavevmode\label{v4sqa:partial}
\resultmark{Lemma}{Partial return in the inverse moment}
Use the results of Section~\ref{intro:inputs}. Take $\mathcal M_2$ of
\eqref{v4tra:norms} with one inverse sum of length at most
$D$ and prime sums of common length $x>0$ and total length
$z$. Use the preliminary boundary $171/200$ of
Proposition~\ref{prop:v4prelim} for all finite twists of
each fixed character. Let
\[
 .76<H'\le1,\qquad 0<S'=H'-D\le .30H',\qquad T'=S'/2-Y .
\]

Let $p$ range over squarefree auxiliary ideals of length
$Y$ at height $H'$. Factor each $p$ into a first block of
length $c$ followed by single primes of length $x$,
omitting any empty block. Assume
\[
              6c\le S'-2Y,\qquad 3.5c\le S'-2.5Y-2x .
\]
Assume $z>T'$ and restrict to a class of pairs where the prime
sums satisfy $|Q_i|^2\preceq U^{(.5-d)x}$, $0\le d\le .0204$.
The restricted moment has upper exponent at most
\begin{equation}\label{v4sqa:return}
 H'-Y+(.5-d)(z-T')+\frac{(6Y-S')_+}{44}+4x .
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{v4tra:back} transfers all the blocks when
$w\le S/6$ and \eqref{v4tra:blocks} holds. Here we apply
Lemma~\ref{v4tra:oneblock} only up to \eqref{v4sqa:stop}
and use Proposition~\ref{v4sqa:average} for the remaining
auxiliary ideals.

On the prescribed class first bound the prime sums in
excess of $x\lfloor T'/x\rfloor$. Their squared product
has exponent at most $(.5-d)(z-T')+x/2$. Then enlarge
the positive sum. Apply \eqref{v4tra:one} along the
longest initial segment of blocks of total length $r$
satisfying
\begin{equation}\label{v4sqa:stop}
                 r\le Y,\qquad (11r+7Y)/3\le S'-2x .
\end{equation}
The initial block of length $c$ (empty when omitted) is
admissible since
$(11c+7Y)/3-(3.5c+2.5Y)=(c-Y)/6\le0$.
It satisfies \eqref{v4tra:blocks} by $6c\le S'-2Y$.
As $r\le Y$, \eqref{v4sqa:stop} implies $4r+2x\le S'-2Y$.
Hence each subsequent prime in this segment satisfies
\eqref{v4tra:blocks}, since the preceding length is at most $r-x$.
For $\ell=Y-r$, maximality gives
\begin{equation}\label{v4sqa:remainder}
              11\ell\le3(6Y-S')_++17x ,
\end{equation}
since for $\ell>0$ the failure of \eqref{v4sqa:stop} at
$r+x$ gives $11(Y-\ell+x)+7Y>3S'-6x$.

After transferring total length $j\le r$ the height is
$H'-6j$, the remaining divisor of $p$ has length $Y-j$,
and the length of the sum over $u$ is
\[
          H'-6j-2(Y-j)=D+S'-2Y-4j\ge D+2x .
\]
Retain at most $T'-2j$ of the prime length, rounded down
to a multiple of $x$. This bound is nonnegative. The
prefactor has exponent $4j$ by \eqref{v4tra:one}.
Off the exceptional sets the pointwise bounds after
the first enlargement contribute at most $j+x/2$.
Indeed the last pointwise estimate reduced the prime length
to the indicated bound, and the other shortenings can only
reduce the number of factors to be estimated pointwise.

We bound the exceptional terms also at the final reduction
of the prime length below. If the length before a reduction
is $t\le T'$, the previous pointwise estimates after
enlargement contribute at most $(T'-t)/2$ in exponent.
Continue to sum over the remaining auxiliary ideals, since
the parameter $up^2$ has divisor multiplicity at each step.

As in the proof of Lemma~\ref{v4tra:back}, the union over
the fixed characters of the exceptional sets at
$3/4+\omega$ through a sufficiently small power of $U$
has counting exponent at most $(H'-6j)/4$ by
Lemma~\ref{v4shift:twists}. For every twist, the square of
a factor of length $a$ has exponent at most $.71a$ by
Lemma~\ref{v4shift:buffer} with the preliminary bound
$171/200$. Here $2(171/200)-1=.71$. The hypothesis
$b\le7/8$ in \eqref{v4sqa:product} alone would give $.75$.
Off the exceptional set the limiting exponent is at most $.5a$.
Subtracting $H'-Y$ from the exceptional exponent gives
\[
 \begin{aligned}
 &4j+(T'-t)/2+(H'-6j)/4+.71(D+t)-H'+Y\\
 &\quad\le -.04H'+2.5j-.355S'+.29Y\\
 &\quad\le -.04H'+.11S'\le-.007H'.
 \end{aligned}
\]

Indeed $j\le\min\{Y,(3S'-7Y)/11\}$, and
$2.5\min\{Y,(3S'-7Y)/11\}+.29Y$ attains its maximum
at $Y=S'/6$. Off the exceptional set apply the pointwise
bound before the next enlargement. For a block of length
$c'$ following total length $j$, the two zero frequencies,
including the preceding factors apart from $U^{x/2}$,
have exponents at most
\[
 \begin{aligned}
 H'-6j-(Y-j)+5j&=H'-Y,\\
 D+T'-2j+Y-j+3c'+5j
       &=H'-S'/2+2j+3c'\le H'-Y ,
 \end{aligned}
\]
using \eqref{v4tra:blocks}.

At the end of this segment put
\[
 \begin{aligned}
 m&=H'-6r-2\ell,\qquad M=m-\ell/3-x,\\
 f&=(M-D)/2=T'-2r-\ell/6-x/2\ge x/2
 \end{aligned}
\]
by \eqref{v4sqa:stop}. Retain at most $x\lfloor f/x\rfloor$
of the remaining prime length. Keep the sum over the
remaining divisors of $p$ both during this reduction and
in the final moment estimate. Each divisor is a product of
primes of length $x$, since the first block was transferred.
The two orbital summations of Lemma~\ref{v4tra:oneblock}
preserve the square of this divisor in the symbol on
each remaining index, including all the zeros of the
symbol.

For the resulting lengths $D'\le D$, $z'\le f$ we have
\[
 D'+z'\le D+2f=M,\qquad
 m+\ell+\frac{(D'+2z'-M+6x)_+}{4}\le m+\ell+3x/2 .
\]
Thus \eqref{v4sqa:product} with $q_*=\ell/3+x$ gives
this last bound, including the sum over the remaining
auxiliary ideals. Taking the minimum with $\ell/2$ can
only strengthen the estimate. After the first enlargement
the pointwise estimates contribute a total exponent at most
\[
          (T'-f+x)/2=r+\ell/12+3x/4 .
\]
Since $5r+m+\ell=H'-Y$, \eqref{v4sqa:remainder} gives
\[
 \ell/12\le (6Y-S')_+/44+17x/132,\qquad
 (1/2+3/4+3/2+17/132)x<4x .
\]
Including the initial estimate for the excess prime sums
proves \eqref{v4sqa:return}.
\end{proof}

\part{Ordinary and inverse moments with prescribed primes}\label{part:moments}
\section{Successive transfers for the two ordinary sums}\label{sec:ordinary}

We bound the second moment of a product of two ordinary sums
and several prime sums with a common sextic twist. The transfers of
Section~\ref{sec:transfers} introduce auxiliary squarefree ideals $p$.
Counting the distinct $p$ after removing sixth powers determines
the length used in \eqref{v4op:full} of Section~\ref{v4op:section}.
The estimates of Section~\ref{sec:shifts} then give two restrictions
on inverse lengths, leading to the separation in Lemma~\ref{v4mix:gap}.
We adjoin primes by Lemma~\ref{v4tra:forward} and apply
Lemma~\ref{v4tra:back} to the resulting square divisor. In
Lemma~\ref{ex:10:lengths} the two inverse ranges correspond to
the two terms of \eqref{v4shift:inverse}.

\begin{lemma}[The ordinary moment]\leavevmode\label{lem:ordinaryplus20}
\resultmark{Lemma}{The ordinary moment}
Use the results of Section~\ref{intro:inputs} and the field,
generators, symbols and central normalization of
Section~\ref{v4shift:setup} with $Z=U$. In the family
of Section~\ref{mixed20} remove the global norm twists.
After conjugating the entire product if necessary, suppose that
each factor has character $(\psi_i\theta_i)\bar\chi_u$, where
$\psi_i\theta_i$ is fixed and unitary and $\theta_i$ has finite
order. Each $\psi_i$ is nontrivial on the connected norm-one
component, and its angular weight differs from that of $\Lambda$
at some complex place. The fixed conductors are supported in $S$.
Each sum may have its own omitted Euler factors at an ideal of
polynomial norm.

In each sum the smooth weight, scale and omitted
primes are independent of $u$. Choose one line of the table.
\[
 \begin{array}{c|cccc}
    &\Gamma&\Xi&a_-&a_+\\ \hline
 1 &.00100&.22750&.005907&.02980\\
 2 &.00100&.22738&.011020&.02970\\
 3 &.00090&.22750&.011020&.03000\\
 4 &.00080&.22762&.011020&.03030\\
 5 &.00060&.22780&.011020&.03065\\
 6 &.00050&.22790&.011020&.03095\\
 7 &.00044&.22800&.011020&.03120
 \end{array}
\]
Take
\[
\begin{gathered}
 s\ge.2135,\qquad 0\le\gamma\le\Gamma,\qquad s+4\gamma\le\Xi,\\
 \theta=11/204-\gamma,\qquad D_0=1-s,\qquad G_0=s/4-\theta,\\
 0<x\le\varepsilon:=10^{-10},\quad 0\le a_0\le a_-,\quad
 z_0=n_0x,\\
 |z_0-(1.5s-2G_0-.000001-2a_0)|\le 2x .
\end{gathered}
\]
For a product $B_0$ of two ordinary sums of total length $D_0$
and prime sums $Q_i$ of common length $x$, we have
\[
 \sum_{0<q_u\le U}\left|B_0(u)\prod_{i=1}^{n_0} Q_i(u)\right|^2
 \le U^{3/4+D_0/4+z_0/2-G_0+o(1)} .
\]

In particular $z_0<.336-2a_0$ and $2z_0<D_0$. Line~3
allows $\gamma=.00090$ through $s=.22390$ with
$a_0=.01102$. Lengths are logarithms to base $U$.
They may converge to the displayed values with $n_0$ fixed.
The seminorms of the smooth weights of each fixed order may be
$U^{o(1)}$. For each $\epsilon>0$ the bound with $\epsilon$
in place of $o(1)$ holds in a neighborhood of the specified
lengths for weights in a fixed finite-order smooth unit ball.
\end{lemma}

\paragraph{Pointwise estimates and fixed characters.}
We begin the proof of Lemma~\ref{lem:ordinaryplus20} by recording
the estimates needed after changing the twisting ideal.
By Proposition~\ref{prop:v4prelim} we may use the all-height
bound $171/200$ for each fixed character and all its finite
twists.

Thus the hypothesis of
Lemma~\ref{v4shift:products} holds. Lemma~\ref{v4shift:buffer}
and the analytic conductor bound in Section~\ref{v4shift:setup}
give the pointwise bound $U^{.71l+o(1)}$ for the squared modulus
of a factor of length $l$. By Lemma~\ref{v4shift:twists} and the
exceptional set estimate following it, at most $U^{H/4+o(1)}$
pairs with $q_{up^2}\ll U^H$ are exceptional. Indeed a fixed
$up^2$ has at most $U^{o(1)}$ such representations by the divisor
bound. Outside their union over the fixed characters, the
pointwise bound is $U^{l/2+o(1)}$.

We use limiting exponents throughout. Let the positive tolerances
decrease to zero, choosing the exponent in the height bound
after each tolerance and taking the scale sufficiently large for
each finite list, as in Section~\ref{mixed20}.

For the distribution of a divisor between two ordinary
sums with different fixed characters, compare
\cite[Lemma~1, (A)--(B)]{Gao}. For \eqref{v4shift:ordinary}
apply Cauchy--Schwarz to the separate
fourth moments. For \eqref{v4shift:product} and the two
transfers, the character in each product is
\[
 \overline{\chi_{\prod_i a_i}[u]}\prod_i(\psi_i\theta_i)(a_i)
\]
when the twisting ideal is $u$. With an auxiliary $p$ or a
fixed multiplier one replaces $u$ by the full twisting ideal.
The fixed characters are independent of the Poisson variable.

Writing $a_i=d_i a_i'$, the extracted factor
$(\psi_i\theta_i)(d_i)$ has modulus one and the remaining
factor has character $\psi_i\theta_i$ at $a_i'$. Both
summations use the same symbol on the product, as in
\eqref{v4shift:free}. Any conjugation in the transformations
applies to an entire side and is undone on that side. The
induction in Lemma~\ref{v4shift:products} ends in
Lemma~\ref{v4shift:base}, with the inverse estimate applied
to its own character. In \eqref{v4op:full} we include the
fixed character values in the common coefficients, as in
Lemma~\ref{v4op:columns}.

\subsection{The parameters of the transfers}
Lemma~\ref{v4tra:forward} replaces prescribed prime factors
by a square divisor of the twisting ideal. To compare the
resulting moment with the return estimate \eqref{v4tra:long}
we keep track of the lengths of the ordinary sums, the primes
and the square divisor separately.

Suppose the exponent in Lemma~\ref{lem:ordinaryplus20} is
exceeded by a fixed positive amount along a sequence of scales.
Use the moments \eqref{v4tra:norms} at $H=1$,
\[
\begin{aligned}
 E(p)&=\sum_{0<q_u\ll U^{1-2w}}
       \left|B(up^2)\prod_i Q_i(up^2)\right|^2,\\
 \mathcal M_1&=U^{-w}\left(\sum_p E(p)^{1/2}\right)^2,\qquad
 \mathcal M_2=\sum_p E(p).
\end{aligned}
\]
Here $p$ is a squarefree ideal of length $w$ formed from primes
of length $x$, initially $p=1$. The two ordinary sums in $B$
have total length $D$, and the prime sums have total length $z$.

We record the order of the operations for both types of $B$
in \eqref{v4tra:norms}. Write $\mathcal M_j(\mathcal A;F)$
for the moment of a product $F$ restricted to a set $\mathcal A$
of pairs $(u,p)$, with the same normalization $U^{-w}$ when
$j=1$. If a subproduct $R$ of prime sums of total length $r$
satisfies $|R|^2\le U^{(.5-d)r+o(1)}$ uniformly on $\mathcal A$,
then
\[
 \mathcal M_j(\mathcal A;FR)
 \le U^{(.5-d)r+o(1)}\mathcal M_j(\mathcal A;F)
 \le U^{(.5-d)r+o(1)}\mathcal M_j(F),\qquad j=1,2 .
\]
For $j=1$ apply the pointwise estimate inside each $E(p)$,
take square roots, sum over $p$ and square. The unrestricted
moment on the right has the original set of auxiliary ideals.
On a partition $\mathcal A=\coprod_\nu\mathcal A_\nu$ we have
\[
 \mathcal M_1(\mathcal A;F)^{1/2}
       \le\sum_\nu\mathcal M_1(\mathcal A_\nu;F)^{1/2}
\]
by the triangle inequality at each $p$. Hence a partition
into $U^{o(1)}$ sets preserves the lower exponent on at least
one set, even if the contributing set varies with $U$.

We use limits along subsequences at fixed $x$ and fixed numbers
of factors and steps. A lower exponent $b$ means a lower bound
$U^{b-o(1)}$. If the two terms from zero frequency in
\eqref{v4tra:for} have strictly smaller exponents, subtract
the exponent of the exterior factor there to obtain a lower
exponent for the transformed moment. The numbers of primes
and prime divisors of $p$ range over fixed finite sets, and
the other lengths lie in bounded intervals.

When a lower exponent exceeds the proposed upper bound by
$\Delta>0$, select a term of the supremum retaining an excess
of at least $\Delta/2$. Pass to a subsequence on which all its
lengths converge. The weights in this term are common to all $p$
and each fixed seminorm is $U^{o(1)}$ by
Section~\ref{v4tra:section}. At fixed $x$ there are only finitely
many transfers, so the excess remains positive.

At each step write the lower exponent for $\mathcal M_1$ as
$P-G$, where
\[
 S=1-D,\qquad P=3/4+D/4+z/2-w/2,\qquad B'=z-S/2+w .
\]
First designate a block of length $a_{\rm in}$, where
\[
\begin{gathered}
 i_0=\lfloor a_0/x\rfloor,\qquad a_{\rm in}=i_0x,\qquad
 z_c=z_0+2a_{\rm in},\\
 |z_c-(1.5s-2G_0-.000001)|\le4x .
\end{gathered}
\]
We have $z_0>a_{\rm in}$. Write
\[
 P_{\rm in}=3/4+D_0/4+z_0/2=P_c-a_{\rm in},
 \qquad P_c=3/4+D_0/4+z_c/2 .
\]

If $i_0>0$, apply Lemma~\ref{v4tra:forward} to the original
moment, designating these $i_0$ prime sums. The two zero
frequencies give exponents smaller than $P_{\rm in}-G_0$ since
\[
\begin{aligned}
 P_{\rm in}-G_0-1
  &=(z_c-s/2-2G_0)/2-a_{\rm in}>.094,\\
 P_{\rm in}-G_0-(D_0+z_0+a_{\rm in})
  &=.75s-z_c/2-G_0\ge .0000005-2x>0 .
\end{aligned}
\]
Consequently some $0\le w\le a_{\rm in}$ gives a lower exponent
$P_{\rm in}-G_0-w$ at lengths $D\le D_0$ and
$z\le z_0-a_{\rm in}=z_c-3a_{\rm in}$. For $i_0=0$ retain
the original moment with $w=0$. In either case
\[
 P-P_{\rm in}+G_0+w
 = G_0-\frac{a_{\rm in}-w}{2}-\frac{D_0-D}{4}
         -\frac{z_c-3a_{\rm in}-z}{2} .
\]

Put $\eta=10^{-8}$ and $g_c=.00238$. Start at $i=i_0$ and
write $a=ix$. The parameters and stopping point are
\[
 \begin{array}{c|ccc}
 &\tau&\bar G&a_{\rm end}\\ \hline
 G_0\le g_c&11/204-.001&g_c&.0284\\
 G_0>g_c&11/204-\Gamma&\Xi/4-11/204&a_+
 \end{array}
 \qquad a_*=x\lfloor a_{\rm end}/x\rfloor .
\]
Thus $\theta\ge\tau$, $G_0\le\bar G<.00308$. Write
\[
 T_0=4\tau-.000001-4\varepsilon,\qquad
 V=1+2\tau-.000001-4\varepsilon-3a .
\]
We shall maintain
\begin{equation}\label{eq:op20state}
\begin{aligned}
 E&=a-w\ge0,\quad y=S-s\ge0,\quad b=z_c-3a-z\ge0,\\
 I&=2x\sum_{i_0\le j<i}d_j,\qquad
 G=G_0-I-E/2-y/4-b/2,\\
 B'-2G&=z_c-s/2-2G_0-2a+2I\ge T_0-2a+2I .
\end{aligned}
\end{equation}
Here $d_j$ is the minimum of $1/2$ and the deficits per unit
length of the squared prime sums on the class chosen at step
$j$, as defined below. The preceding calculation proves
\eqref{eq:op20state} at $i_0$.

\paragraph{Lower bounds on the successive deficits.}
Let $f$ denote the proposed lower bound at step $i$. For $G_0\le g_c$
take $f=0$ before $a_*$, $f=.0151$ there and $I_*=0$
throughout. For $G_0>g_c$ take $f=I_*=0$ when $a<a_-$.
On $a_-\le a\le a_*$ use
\[
 t=\frac{a-a_-}{a_+-a_-},\qquad
 f=F(t)=10^{-7}\sum_{j=0}^4 c_jt^j .
\]
Use the same line as in the lemma.
\[
 \begin{array}{c|rrrrr}
 &c_0&c_1&c_2&c_3&c_4\\ \hline
 1&0&173544&-12249&709&-100\\
 2&36730&131629&-7212&319&-15\\
 3&36340&133891&-7461&335&-16\\
 4&35950&136159&-7715&353&-17\\
 5&35380&138920&-8030&375&-19\\
 6&35060&141194&-8295&394&-20\\
 7&34720&143069&-8516&410&-21
 \end{array}
\]
Our assertion at step $i$ is
\begin{equation}\label{eq:op20target}
 d_i\ge f .
\end{equation}

For $G_0>g_c$ one has $0\le F<.0172$ and
$0<F'(t)<a_+-a_-$. When $a\ge a_-$ we may use
\begin{equation}\label{eq:op20integral}
 I\ge I_*:=2(a_+-a_-)\int_0^t F(u)\,du-4\varepsilon
\end{equation}
provided \eqref{eq:op20target} holds at all earlier steps. The
extension by zero to $a<a_-$ is nondecreasing, so the error
of the doubled left sum is at most $2x\sup F$ even with the
jump at $a_-$. Also $a_{\rm in}\le a_-$.

\paragraph{The first return.}
We recall the rounded estimates \eqref{v4tra:short} and
\eqref{v4tra:long} of Lemma~\ref{v4tra:back}. For twisting
ideals of length at most $H$ with an auxiliary squarefree
divisor of length $Y$ whose square divides the ideal, put
$T=(H-D)/2-Y$, where $D$ is an upper bound on the length
of the ordinary pair. If $z\le T$ the upper exponent of either
moment is $H-Y+2x$.

For $z>T$, on a set of pairs where each
squared prime sum has exponent at most $(.5-d)x$, it is
\begin{equation}\label{eq:op20back}
       H-Y+(.5-d)(z-T)+3x .
\end{equation}
Indeed remove the excess prime sums pointwise before enlarging
the nonnegative sum, rounding down the retained prime length.
The intermediate roundings contribute at most $x/2$ in total
to the exponent and the last estimate adds at most $3x/2$.
We require $0<H-D\le.30H$, $Y\le(H-D)/6$
and \eqref{v4tra:blocks}, that is, $4r+6c\le H-D-2Y$ at a
block of length $c$ following total length $r$. In particular
single primes of length $x$ are allowed if $H-D-6Y\ge2x$.
All applications in this section have $H>.96$.

\begin{auxlemma}[Bounds at a transfer step]\leavevmode\label{ex:10:bounds}
\resultmark{Lemma}{Bounds at a transfer step}
Suppose \eqref{eq:op20state} holds at $a=ix\le a_*$
and $\mathcal M_1$ has lower exponent $P-G$. Then the
nonexceptional pairs give the same lower exponent, and
\[
\begin{gathered}
 G\ge-3x,\qquad E+y/2+b\le2G_0+6x,\qquad S<.241,\\
 .149<B'<.222,\qquad z>.219,\qquad D+z>1 .
\end{gathered}
\]
\end{auxlemma}

\begin{proof}
Apply the return with $H=1$, $Y=w$ and the upper length
$\bar D=\max(D,D_0-.02)$. Then
$1-\bar D\le s+.02<.30$ and $1-\bar D-6w\ge s-6a>2x$.
The exceptional exponent $1/4+.71(D+z)$ is smaller than $P-G$
since
\[
 .5-.46D-.21z-w/2-G
 \ge .5-.46\cdot.7865-.21\cdot.336-.0312/2-.00308>0 .
\]
Thus the nonexceptional pairs retain the lower exponent in
$\mathcal M_1$ by the triangle inequality on its square root
and $\mathcal M_1\preceq\mathcal M_2$ on the exceptional set.
Also $P-G=1-w+(B'-2G)/2>1-w+.074$ by
\eqref{eq:op20state}. Hence $z$ exceeds the cutoff for
$\bar D$. Taking $d=0$ in \eqref{eq:op20back} gives
\[
                P-G\le P+(\bar D-D)/4+3x .
\]

If $D<\bar D$, then $y=D_0-D=.02+\bar D-D$ and
\eqref{eq:op20state} would give $G_0\ge .005-3x$. Consequently
\[
\begin{gathered}
 G\ge-3x,\quad E+y/2+b\le2G_0+6x,\quad S<.241,\\
 .149<B'<.222,\qquad z>.219,\\
 D+z=1+2\theta-.000001-3a-y-b+O(4x)>1 .
\end{gathered}
\]
Indeed $B'\ge T_0-2a-6x$ and
$B'\le4\theta+2G_0+4x$, while
$z\ge s+2\theta-.000001-4x-3a-2G_0-6x$.
The error in $D+z$ has absolute value at most $4x$. For the
strict inequality use $y+b\le4G_0+12x$ and check in each
line
\[
 2(11/204-\Gamma)-.000001-4\varepsilon-3a_+
             -2(2\cdot .00308+6\varepsilon)>0 .
\]
For $G_0\le g_c$ the same inequality holds with
$\Gamma=.001$ and $a_+=.0284$.
\end{proof}

In particular, if $G_0<-3x$ the first return already
contradicts Lemma~\ref{ex:10:bounds}.

\subsection{The estimates on one class}
The comparison with \eqref{v4op:class} requires a bound on
the multiplicity of a fixed tuple of higher powers. We first
use Lemma~\ref{ex:10:bounds} to select a class of pairs
$(u,p)$ and count its distinct twists after removing sixth
powers.

On the nonexceptional set discard pairs with a factor of
modulus below $U^{-10}$ before taking magnitude dyads.
Indeed the other factors together have squared modulus at
most $U^{D+z+o(1)}$, $D+z<2$, and there are at most
$U^{1+o(1)}$ pairs. Use magnitude and length dyads, including
the lengths of the powers and the components in
\[
              up^2=\upsilon u_* b_6^6,\qquad
              u_*=\prod_{i=1}^5u_i^i .
\]

Here $u_*$ is sixth-power-free and the $u_i$ are pairwise
coprime squarefree ideals with prescribed generators. Keep
one unit sector $\upsilon$ at a time. It may be absorbed in
the fixed characters by the finite factor
$\overline{\chi_a[\upsilon]}$ at the summation ideal $a$.
The factor $b_6^6$ omits the Euler factors at primes dividing
$b_6$. Neither operation changes the angular condition.

Impose the simultaneous partitions by zeros described below,
before making any choices of group sizes.
Within each resulting class form the set of distinct $u_*$
occurring for any $b_6$ and group them by $(u_2,\ldots,u_5)$.
Partition these groups by dyads of their cardinalities
and keep the corresponding pairs. There are only $U^{o(1)}$
classes altogether. The triangle inequality in
$\mathcal M_1^{1/2}$ retains a class of lower exponent $P-G$
for $\mathcal M_1$. The weights and scales are common to
all $p$ as in Lemma~\ref{v4tra:forward}.

If $U^{w-L+o(1)}$ distinct $p$ occur, then
$L\ge0$ and Cauchy--Schwarz gives
\[
 \mathcal M_1\le U^{-L+o(1)}\mathcal M_2 .
\]
Thus the lower exponent for $\mathcal M_2$ is $P-G+L$.
Let $\xi_\nu$ be the limiting exponent of the squared
modulus of the $\nu$th remaining prime sum on the class.
Define
\[
 d=d_i=\min\{1/2,\ \min_\nu(1/2-\xi_\nu/x)\}.
\]
The nonexceptional pointwise estimates give $0\le d\le1/2$.
If \eqref{eq:op20target} fails, then $0\le d<f<.0172$.
On a subsequence a fixed prime sum has squared exponent
$(.5-d)x$ throughout the class.

At every such step apply \eqref{eq:op20back} again at
$H=1$, $Y=w$ on this class, removing the excess prime sums
pointwise before enlargement. Here $T=S/2-w$ and $z-T=B'>0$.
The upper exponent for $\mathcal M_2$ is
$1-w+(.5-d)B'+3x=P-dB'+3x$. Comparing with $P-G+L$ gives
\begin{equation}\label{eq:op20full}
              L+dB'\le G+3x .
\end{equation}

Write $v=\log_U q_{b_6}$ in limiting notation. For the
components of $u_*$ use
\[
\begin{gathered}
 Q=\log_U q_{u_2u_3u_4u_5},\quad q=\log_U q_{u_3u_4u_5},\quad
 h=\log_U q_{u_3u_4^2u_5^3},\qquad q\le h\le3q,\\
 m=1-6v,\quad A=m-2Q-h,\quad M=A+Q,\quad
 Q_1=(Q+q)/2,\quad N=A-Q_1 .
\end{gathered}
\]
The first component has length $A'\le A$, since
$q_{up^2}\ll U$ and $2Q+h$ is the length of the product
of the higher powers. Let $j=g+R$ be the count exponent of
the distinct $u_*$, with $g$ the count exponent of the
higher tuples and $R$ the group size exponent. The equality
follows from the group size dyad.

At fixed higher tuple
the multiplier $u_2^2u_3^3u_4^4u_5^5$ has radical length $Q$
and the length $X_2$ in \eqref{v4shift:cost} equals $Q-q$.
Thus the inverse estimate there uses precisely $Q_1$.
On enlarging the range of $u_1$ to $q_{u_1}\le U^{A+o(1)}$,
the parameters of Lemma~\ref{v4shift:products} are $(M,M)$ for the ordinary pair
and $(N,A)$ for the inverse. Put
\[
 J=.5+S/4-w/2-G+L-v,\qquad
 P-G+L=v+J+(D+z)/2 .
\]
\begin{auxlemma}[Removing sixth powers]\leavevmode\label{ex:10:sixth}
\resultmark{Lemma}{Removing sixth powers}
For the class of pairs just chosen, one has
\[
      j\ge J,\qquad g\ge w-L-v,\qquad
      v<.0055,\qquad L+3v+dB'\le G+5x .
\]
\end{auxlemma}

\begin{proof}
Given $b_6,u_*$, one recovers $p$ and then $u$ up to divisor
multiplicity. At most $U^{v+j+o(1)}$ pairs can therefore
occur. The pointwise squared exponent $(D+z)/2$ gives
$j\ge J$. Moreover each prime of $p$
divides $b_6$ or occurs with exponent at least two in $u_*$.
Thus the higher tuple and $b_6$ already determine $p$
up to divisor multiplicity, giving $g\ge w-L-v$.

Fix $b_6$ and omit the primes dividing it. Remove all prime sums
pointwise on the class, then use \eqref{v4shift:ordinary} on
the ordinary pair, enlarging to the ball of length $m$.
The upper exponent including $b_6$ is $1-5v+z/2$, whence
$5v+L\le S/4+w/2+G$. This excludes $v\ge S/12$ since
$S/6>w/2+G$. In particular $m>D$. Now retain prime
length $r=x\lfloor(m-D)/(2x)\rfloor$ before enlargement.
This many factors are available by $z>.219$ and $S<.241$.
At multiplier one, \eqref{v4shift:product} gives exponent
at most $m+3x/2$ since $D+2r\le m$. Including
$v+(z-r)/2$, the upper exponent is at most
$v+3m/4+D/4+z/2+2x$, whence
\[
       3.5v+L\le w/2+G+2x,\qquad v<.0055 .
\]

Put $Y_0=(w-v)_+$ and $p'=p/(p,b_6)$. Then $p'$ has
length at least $Y_0$, divides $u_2u_3u_4u_5$, and
$(p')^2$ divides $u_*$. Take single primes from $p'$
to form a divisor of length $Y\in[Y_0-x,Y_0]$, using
the unit ideal if necessary. For $w\ge v$ we have $m-D-6Y\ge S-6w$.
For $w<v$ use $S-6v>2x$. In both cases $m>.96$ and
$0<m-D<.30m$. For this divisor
\[
 T=(m-D)/2-Y\le S/2-w-2v+x,\qquad
 z-T=B'+3v+Y-w>0 .
\]

At fixed $b_6$ write $u_*$ as the square of this divisor
times its quotient. The original $p$ is determined up to
divisor multiplicity. Apply \eqref{eq:op20back} to $\mathcal M_2$
at $H=m$, keeping the deficit on the class before enlargement.
The upper exponent including $v$ for $b_6$ is at most
\[
 \begin{aligned}
 v+m-Y+(.5-d)(z-T)+3x
 &=P-3.5v-(Y-w)/2-d(B'+3v+Y-w)+3x\\
 &\le P-3v-dB'+5x ,
 \end{aligned}
\]
using $Y-w\ge-v-x$. Thus
\begin{equation}\label{eq:op20loss}
       L+3v+dB'\le G+5x,\qquad g\ge w-L-v .
\end{equation}
\end{proof}

\paragraph{The length in the character matrix.}
Suppose $i$ is the first step at which \eqref{eq:op20target}
fails. Then $f>0$, so in the case $G_0>g_c$ we have $a\ge a_-$
and $I\ge I_*$ by \eqref{eq:op20integral}. Otherwise $I\ge0=I_*$.
The selected prime sum attains the exponent $(.5-d)x$.
To apply Lemma~\ref{v4op:columns} we put
\[
\begin{aligned}
 \ell&=1-2d,\qquad h_+=1+2d,\qquad
 k=I-I_*+E+L+(y+b)/2,\\
 \bar n&=(1-2\tau+a-2I_*-2dV+\eta)/\ell,\qquad n=\bar n-2k,\\
 J_0&=.5+\tau-a/2+I_*+k-v .
\end{aligned}
\]

By Lemma~\ref{ex:10:sixth}, $j\ge J$. Here
$J=J_0+\theta-\tau$ and $2k\ge y+b$. Also
$I+E/2+y/4+b/2\le\bar G+3x$ and $L\le G+3x$ by
\eqref{eq:op20state}, \eqref{eq:op20full} and $G\ge-3x$.
Consequently
\[
 0\le k\le4\bar G+18\varepsilon<.0124,\qquad
 J\ge J_0,\qquad D+z\ge V-2k .
\]
Since $-4\varepsilon\le I_*\le G_0+3x$ and $1<V<1.108$,
\[
 .84<\bar n<.926,\qquad D<n<D+z .
\]
Indeed for the upper bound use
$1-2\tau+a-2I_*+\eta<.926<V$, and the lower bound follows
by $d<.0172$ and $\tau\le11/204$. Our choice gives
\begin{equation}\label{eq:op20column}
 J+d(D+z-n)+n/2
 \ge J_0+d(V-2k-n)+n/2=1-v+\eta/2 .
\end{equation}

\begin{auxlemma}[Two bounds for the higher powers]\leavevmode\label{ex:10:matrix}
\resultmark{Lemma}{Two bounds for the higher powers}
For the length $n$ chosen in \eqref{eq:op20column} we have
\[
 R\ge R_0:=1-\bar n/2+k-v-Q/2,\qquad g\le Q/2+nd .
\]
\end{auxlemma}

\begin{proof}
Retain the ordinary pair and prime length
$r=x\lfloor(n-D)/x\rfloor$. At each fixed $b_6$ this product
gives one coefficient sequence of length $n'=D+r\in[n-x,n]$
and squared norm $U^{o(1)}$ by the divisor bound. Estimate the
remaining prime sums pointwise before enlarging the sum to all
distinct $u_*$ of the class. In \eqref{v4op:class} use
the initial and retained lengths $D+z$ and $n'$, respectively,
and the upper bound $A$ in place of $A'$. The hypotheses of
Lemma~\ref{v4op:columns} hold with the actual unit sector
fixed and with the same omitted Euler factors at fixed $b_6$.

Summing over $b_6$ contributes at most $v$ to the exponent. Thus
\[
 J+n'/2+d(D+z-n')
 \le\max\{n',A+2Q,n'/2+Q/2+R\}.
\]
The first two entries are smaller since $J>.53>n'/2$ and
the left side is at least $1-v+\eta/2-x$ by
\eqref{eq:op20column}, whereas $A+2Q\le1-6v$. Hence
\begin{equation}\label{eq:op20R}
 R+Q/2\ge J+d(D+z-n)\ge1-\bar n/2+k-v .
\end{equation}

In the selected prime sum restore the primes omitted solely
because they divide $b_6$. All original coprimality conditions
remain in force. The coefficients apart from $q_a^{-1/2}$ and the
symbol are common and bounded by $U^{o(1)}$. The change is
$O_x(U^{-x/2+o(1)})$ since $b_6$ has polynomial norm.
Choose one representative of each $u_*$ in the class. The common
magnitude dyad shows that the restored sum has squared exponent
$(.5-d)x$ for every such $u_*$. Raise it to a power
of total length $n''=x\lfloor n/x\rfloor\in[n-x,n]$.

For $g>Q/2+nd$ we would have
\[
 \begin{aligned}
 j+(.5-d)n''&>R+Q/2+n''/2\\
             &\ge J+d(D+z-n)+n''/2>\max\{n'',A+2Q\}.
 \end{aligned}
\]
The last strict inequality uses the difference $(\eta-x)/2$
in \eqref{eq:op20column} and $1-v>n''$. This contradicts
the first line of \eqref{v4op:counting}, applied by
Lemma~\ref{v4op:columns} with length $n''$ and $\omega=n''d$.
This application involves no further sum over $b_6$. Thus
\begin{equation}\label{eq:op20g}
                        g\le Q/2+nd .
\end{equation}
\end{proof}

\paragraph{A larger square divisor of the reduced ideal.}
With this class fixed, put $Y_0=(w-v)_+$ as in
Lemma~\ref{ex:10:sixth} and define
\[
 W=Y_0+\frac{2}{h_+}(G-3v-L-dB'+\eta),\qquad
 c=\min\{W,(m-D-2W)/6\}-\eta .
\]
By Lemma~\ref{ex:10:sixth}, in particular \eqref{eq:op20loss},
$W-Y_0\ge2(\eta-5x)/h_+>\eta$ and
$W\le w+2G-6v+2\eta$. In particular $W>\eta$,
$m-D-2W>.10$ and $c>0$. Also
\[
 \begin{aligned}
 m-D-6W&\ge s-6a-12G_0-12\eta\\
 &\ge 12(11/204)-2\Xi-4\Gamma-6a_+-12\eta>2x .
 \end{aligned}
\]

\begin{auxlemma}[Length of the product of the higher components]\leavevmode\label{ex:10:radical}
\resultmark{Lemma}{Length of the product of the higher components}
At a first failure of \eqref{eq:op20target} we have
\[
 Q>W,\qquad Q\ge Y_0+c .
\]
\end{auxlemma}

\begin{proof}
Suppose $Q\le W$. Applying Lemmas~\ref{ex:10:sixth}
and~\ref{ex:10:matrix} gives
\[
 nd\ge w-L-v-W/2
 \ge w/2-L-(G-L-dB'+\eta)/h_+ ,
\]
where we used $Y_0\le w$ and $3/h_+-1>0$. Also
\eqref{eq:op20state} gives
\[
 -G+dB'\ge-\ell G_0+I+d(T_0-2a)+\ell(E/2+y/4+b/2).
\]
Multiply the bound on $nd$ by $h_+$, write $w=a-E$,
$n=\bar n-2k$, and use $2h_+dk\ge2d(E+L)$. Since
$G_0\le\bar G$, this yields
\begin{equation}\label{eq:op20label}
 d\big(h_+\bar n-(T_0-a+2\bar G)\big)
 \ge a/2-\bar G+I_*-\eta .
\end{equation}
The left side of \eqref{eq:op20label} increases with $d$
on $[0,.0172]$ for fixed
$a,I_*$. Indeed $U_0=1-2\tau+a-2I_*+\eta>.84$,
$\bar n>T_0+2\bar G$ and
\[
 \partial_d(h_+\bar n)=2\bar n+2h_+(U_0-V)/\ell^2>0
\]
by the bounds on $\bar n,V$. At $d=f$ the right side
less the left side, multiplied by $\ell$, exceeds
$5\cdot10^{-8}$ by Lemma~\ref{ex:10:separation} below.
This excludes $Q\le W$.

We claim $Q\ge Y_0+c$. Otherwise, at fixed $b_6$, use single
primes of $p'$ if its length is at least $W$. If it is shorter,
take the entire product of the primes of the higher tuple
outside $p'$ as first block. Its length is less than $c$ since
$p'$ has length at least $Y_0$. Together with $p'$ it gives
total length $Q>W$. Fill from $p'$ with single primes. In
both cases we obtain a divisor of length $Y\in[W-x,W]$
whose square divides $u_*$. For the first block the condition
\eqref{v4tra:blocks} follows from $6c<m-D-2W$.
For a single prime following length $r$ use
$4r+6x\le4Y+2x\le m-D-2Y$.

Split into dyads for the first block after the class selection,
with $d,L,W$ now fixed. We retain the lower bound for
$\mathcal M_2$ on the entire class and sum upper bounds over
the subpower many dyads. The strict inequalities permit the
vanishing dyadic errors. Apply \eqref{eq:op20back} at $H=m$,
retaining the deficit on the original class. The old $p$ is
determined up to divisor multiplicity. Allowing $v$ in the
exponent for the sum over $b_6$, we obtain at most
\[
 \begin{aligned}
 &P-3.5v-(Y-w)/2-d(B'+3v+Y-w)+3x\\
 &\quad\le P-3v-2dv-dB'-(.5+d)(W-Y_0)+4x\\
 &\quad=P-G+L-2dv-\eta+4x<P-G+L .
 \end{aligned}
\]
Here $Y-w\ge W-Y_0-v-x$. This contradiction proves the claim.
\end{proof}

Only the upper bound just proved uses the larger square divisor.
The lower estimate for $\mathcal M_1$ continues to involve the
original ideals $p$.

\subsection{The higher tuple and the two inverse ranges}
The lower bounds in Lemma~\ref{ex:10:radical} and an upper
bound from \eqref{v4shift:product} confine $Q$ to an interval.
We shall use the endpoints to separate the short and long
inverse lengths in Lemma~\ref{v4mix:gap}.

Take $\kappa=.4-23d$ for $G_0>g_c$, and $\kappa=0$
otherwise. Then $0\le\kappa\le2/h_+$. We shall use
\begin{equation}\label{eq:op20Q}
                   \min(Q_a,Q_b)\le Q\le Q_c ,
\end{equation}
where
\[
\begin{aligned}
 Q_a&=2a+\kappa(g_c-I_*-.222d)
          -(2+\kappa/2)k-(2+3\kappa)v-\eta,\\
 Q_b&=\frac23(a+\tau+I_*)+
     \frac{2d}{3\ell}(T_0-2a+2I_*-6\varepsilon)
     -2k/3-2v-2\eta,\\
 Q_c&=\frac{2a+4\bar G+4d(.926-T_0+3a+6\varepsilon)
                       -14v-3h+8\varepsilon}{h_+}.
\end{aligned}
\]
For $Q_a$ use $Q\ge Y_0+W-\eta$ on the first branch
of $Y_0+c$ and $Y_0\ge w-v$. When $\kappa>0$ we have
\[
 G-3v-L-dB'\ge g_c-I_*-k+E/2-3v-.222d .
\]

Indeed $G_0>g_c$ in this case and $B'<.222$.
For either choice of $\kappa$,
\[
 \frac2{h_+}(G-3v-L-dB'+\eta)
       \ge \kappa(G-3v-L-dB')
\]
by positivity of the left side and $\kappa\le2/h_+$.
Use $E\le k$ in the term
$-(2-\kappa/2)E$. For $Q_b$ on the other branch
use $Y_0\ge w-v$ and $W\le w+2(G-dB'+\eta)$, giving
\[
 Q\ge 2w/3+(S-4G)/6+2dB'/3-2v-2\eta .
\]
Here $w\ge a-k$ and
\[
 S-4G\ge4\tau+4I_*,\qquad
 \ell B'\ge T_0-2a+2I_*-6x
\]
by \eqref{eq:op20state} and \eqref{eq:op20full}.
Indeed $\ell B'=B'-2dB'\ge B'-2G-6x$.

For $Q_c$ fix $b_6$ and the higher tuple. Retain the largest
multiple $r$ of $x$ through $(M-D)_+/2$ in prime length.
This is possible since $M\le1$, $S<.241$ and $z>.219$.
Use the bound $U^{(.5-d)(z-r)+o(1)}$ on the squared modulus
of the removed factors before enlarging the sum. If $M\ge D$,
\eqref{v4shift:product} gives
$M+3x/2$ for the retained product, since $D+2r\le M$.
Otherwise use \eqref{v4shift:ordinary} and
$M\le3M/4+D/4$. Including $v$ and $g$, the upper exponent
is at most
\[
 v+g+3M/4+D/4+z/2-d(z-r)+2x.
\]

By \eqref{eq:op20g} and the lower exponent $P-G+L$,
\[
 Q+3h\le2w+4G+4nd-14v-4L-4d(z-r)+8x .
\]
For $M\ge D$ use $z-r\ge B'-w+3v+(Q+h)/2$. For $M<D$
we have $z>.219$. In either case $z-r\ge T_0-3a-6x$,
giving $Q+3h<.134$ by $a\le.0312$, $n<.926$ and
$d<.0172$. Hence $N>0$ and $M-D\ge s-6v-Q-h>0$.
Retaining $Q/2$ in the first bound for $z-r$ gives
\[
 (1+2d)Q\le 2a+4\bar G+4d(.926-T_0+3a+6\varepsilon)
                    -14v-3h+8\varepsilon ,
\]
as required for $Q_c$.

\paragraph{The two inverse alternatives.}
We need the same abscissa for the full family and for the
families with a fixed higher tuple. For each remaining
character the primitive series at $up^2$ and $\upsilon u_*$
are identical, since $b_6^6$ affects only omitted Euler factors.
Thus the partition of Lemma~\ref{v4mix:center} on the reduced
parameters can be imposed on the original pairs before grouping
the distinct $u_*$ by their higher tuples.

More precisely, for every index $\nu$ of a remaining character
and every integer $k\ge1$, use
\[
 a_{\nu,k}(u_*)=\max\Big(\{1/2\}\cup
 \{\Real\rho:L_{\nu,\upsilon u_*}(\rho)=0,\ |\im\rho|\le U^{1/k}\}\Big),
\]
where $L_{\nu,\upsilon u_*}$ is the primitive function.
Use the first $K_0$ integers and a mesh $1/K_0$ for each
entry, with $K_0\to\infty$ and $K_0\log(2K_0)=o(\log U)$.
On the selected class take subsequential limits at each
fixed $k$, then put
\[
 \sigma=\max_\nu\lim_{k\to\infty}\lim_{U\to\infty}
             a_{\nu,k}(u_*)=3/4-\delta/2 .
\]
The inner limits are uniform on the class and the limits
in $k$ exist by monotonicity. This is a partition into
$U^{o(1)}$ classes for any fixed number of characters.
The exceptional removal gives $\delta\ge0$. The upper
exponent for each squared factor of length $l$ is
$(.5-\delta)l$ by Lemma~\ref{v4shift:buffer}, including the
Euler factors omitted originally and at the primes dividing
$b_6$. For the selected prime sum the squared exponent is
$(.5-d)x$ throughout this class. Hence $0\le\delta\le d<.0172$
since $x>0$. In particular $\sigma>1/2$.
Comparing with $P-G+L$ and the upper exponent $v+j$ for the number
of pairs yields
\[
            j\ge J+\delta(D+z)\ge J+\delta .
\]

For every selected $u_*$ there is a zero $\rho$ of the primitive
series corresponding to a common maximizing index, with
$\Real\rho=\sigma+o(1)$ and $|\im\rho|\le U^{o(1)}$.
Indeed fix an index attaining the maximum of the limiting
values. Let $k$ increase sufficiently slowly along the
subsequence, so its entry is $\sigma+o(1)$ uniformly.
It exceeds $1/2$, hence is attained at a zero. This index
can differ from that of the selected prime sum. Every
remaining fixed character satisfies the angular hypothesis
for an inverse sum by Lemma~\ref{lem:ordinaryplus20}.

Use the corresponding character at $u_*$ for both
$F_1(a)=\lambda_{i,u_*}(a)$ and $I_1(a)=\mu(a)F_1(a)$,
including the fixed sector. We may restore the Euler factors
at $b_6$ in both coefficients since this does not change
the zeros. As in Section~\ref{mixed20}, use the brackets
\[
 [A_1]_{l,W}=\sum_a A_1(a)q_a^{-\sigma}W(q_a/U^l),
 \qquad A_1=F_1,I_1,\qquad 0\le l\le11 .
\]

Here $W$ denotes a smooth test supported in $[1/4,4]$,
unrelated to the real number $W$ in Lemma~\ref{ex:10:radical}.
Apply the simultaneous bracket partitions of
Lemma~\ref{v4mix:moment} to the $U^{j+o(1)}$ distinct
$u_*$. Stabilize the suprema on rational intervals
of lengths and at successive fixed derivative orders on
a diagonal subsequence, keeping count exponent $j$.
Write $\Sigma(A_1)$ for the resulting closed set of
lengths outside the intervals of uniform power saving.
This refinement is made after the class comparisons.
The remaining $u_*$ still involve at most $U^{g+o(1)}$
higher tuples. The restored prime sum has the same lower
bound for each $u_*$. No lower bound for $\mathcal M_1$
is required on this refinement.

For clarity put $\alpha=.5-d$ and $\alpha_\delta=.5-\delta$.
At $l\in\Sigma(F_1)$ use two copies of the ordinary bracket
and put $D_l=2l$. At $l\in\Sigma(I_1)$ use one inverse
bracket and put $D_l=l$. Apply Lemma~\ref{v4mix:moment}
with any required fixed number $r/x$ of copies of the
restored prime sum with its own fixed character. Changing
the bracket normalization to the central one contributes
$2(\sigma-1/2)D_l=\alpha_\delta D_l$ in the squared
exponent.

Thus the upper exponent for the moment on the
full ball of length $m$ must be at least
\[
                  j+\alpha_\delta D_l+\alpha r .
\]
At a fixed higher tuple any uniform upper exponent must be at
least $R+\alpha_\delta D_l+\alpha r$. Indeed summing over
at most $U^{g+o(1)}$ tuples adds at most $g$ to this exponent,
and $j-g=R$.

For a fixed tuple the range of $u_1$ has length
at most $A$. The fixed multiplier gives the parameters
$(M,M)$ or $(N,A)$ computed above. After selecting a scale and
a Fourier mode in Lemma~\ref{v4mix:moment}, the coefficients
are common to all $u_*$. Here and below a comparison
at limiting lengths may enlarge the free ball and the prime
length bound by a fixed arbitrarily small amount before
letting that amount tend to zero.

\begin{auxlemma}[Ordinary and inverse lengths]\leavevmode\label{ex:10:lengths}
\resultmark{Lemma}{Ordinary and inverse lengths}
Suppose $2R_0>h_+ M$ and $2R_0>A+Q_1+2dN$ as in
the first two inequalities of \eqref{eq:op20gaps} below.
Then $2l<M$ for $l\in\Sigma(F_1)$, and the lengths satisfy
\eqref{eq:op20moments}. In particular the two upper bounds
for a short inverse length are
\[
 l\le\frac{4A-\ell N-4R_0}{\ell}+12x\quad(l\le N),
 \qquad
 l\le\frac{(3+2d)m-4J_0}{h_+}+12x\quad(l\le m).
\]
\end{auxlemma}

\begin{proof}
First take $r=0$. For ordinary lengths,
\eqref{v4shift:ordinary} gives $R+\alpha\,2l\le M$.
For inverse lengths, \eqref{v4shift:inverse} gives
\[
\begin{aligned}
 R+\alpha l&\le\max\{A,(A+5(l+Q_1))/6\},\\
 j+\alpha_\delta l&\le\max\{m,(m+5l)/6\}.
\end{aligned}
\]
The first two inequalities of \eqref{eq:op20gaps} give
$R+\alpha M>M$ and $R+\alpha N>A$, respectively. Thus
$2l<M$ on the ordinary set, and the term $A$ is excluded
at $l\ge N$ on the inverse set. On the whole family
$2J_0>(1+2d)m$ since $J_0>.53$ and $d<.0172$.
For $l\le m\le1$ retain the actual $\delta$ in the inverse
bracket. Since $D+z>1$,
\[
 j+\alpha_\delta l\ge J+\delta(D+z)+(.5-\delta)l
                      \ge J_0+l/2 .
\]
At $l=m$ the right side exceeds $m$, so for all $l\ge m$
the term $m$ in the full moment bound is excluded.

Next use \eqref{v4shift:product} on each short branch.
For a remaining length $t=M-2l,N-l$ or $m-l$, respectively,
take $r=x\max(0,\lfloor t/(2x)\rfloor-1)$, so
$0\le t/2-r\le2x$. For $r>0$ both $D_l+r$ and $D_l+2r$
are strictly below the permitted length.
When $r=0$ use the base moments, also at equality of the
limiting lengths. The upper exponent increases by at most
$3x/2$, and replacing $r$ by $t/2$ on the left adds at most $x$.
We obtain
\begin{equation}\label{eq:op20moments}
\begin{aligned}
 R+\alpha(2l+(M-2l)/2)&\le M+5x/2
                          &&(l\in\Sigma(F_1)),\\
 R+\alpha(l+(N-l)/2)&\le A+5x/2 &&(l\le N),\\
 R+\alpha l&\le (A+5(l+Q_1))/6 &&(l\ge N),\\
 J_0+l/2+\alpha(m-l)/2&\le m+5x/2 &&(l\le m),\\
 J+\delta(D+z)+\alpha_\delta l&\le(m+5l)/6 &&(l\ge m).
\end{aligned}
\end{equation}
The last four lines refer to $l\in\Sigma(I_1)$.
Solving the second and fourth inequalities for $l$ and
using $R\ge R_0$ gives the two asserted short bounds, since
$\alpha/2,h_+/4>.24$.
\end{proof}

We apply Lemma~\ref{ex:10:lengths} together with
Lemma~\ref{ex:10:matrix}. The last line of
\eqref{eq:op20moments} gives
\[
 l\ge\frac{3J-m/2+3\delta(D+z)}{1+3\delta}.
\]
The right side decreases with $\delta$ since
$3J-m/2-(D+z)\ge\theta+1.5a>0$ by \eqref{eq:op20state}.
Using $J\ge J_0$, $D+z\ge V-2k$ and $R\ge R_0$, we obtain
the ordinary upper bound and the fixed and full inverse
alternatives
\[
\begin{aligned}
 B_1&=\frac{(3+2d)M-4R_0}{2\ell},\\
 r_f&=\frac{4A-\ell N-4R_0}{\ell},&
 c_f&=\frac{3R_0-A/2-5Q_1/2}{1+3d},\\
 r_a&=\frac{(3+2d)m-4J_0}{h_+},&
 c_a&=\frac{3J_0-m/2+3d(V-2k)}{1+3d}.
\end{aligned}
\]
Here $B_1,r_f,r_a$ are the three short bounds before
allowing for the $5x/2$ terms. Increase each by $12x$,
since the three length coefficients are
$\alpha,\alpha/2,h_+/4$, all exceeding $.24$. The
long bounds $c_f,c_a$ require no increase.

The four inequalities needed for the unadjusted bounds are
\begin{equation}\label{eq:op20gaps}
\begin{aligned}
 \ell(2R_0-h_+M)&>.046,\\
 \ell(2R_0-A-Q_1-2dN)&>.077,\\
 \ell^2(1+3d)(c_a-B_1-r_f)&>.000025,\\
 \ell h_+^2(1+3d)(c_f-r_a)&>.0056 .
\end{aligned}
\end{equation}

\subsection{Verification of the inequalities}
The comparison for $Q\le W$ in Lemma~\ref{ex:10:radical}
precedes the bounds \eqref{eq:op20Q} on $Q$. We verify that
comparison first, then use \eqref{eq:op20Q} to separate the
two inverse ranges in Lemma~\ref{ex:10:lengths}.

For $G_0\le g_c$, only the last step has a positive lower bound
$f$.
Put $a=.0284-\varepsilon t$, $I_*=0$, $f=.0151$.
For $G_0>g_c$ take the line of the table under consideration,
$a=a_-+(a_+-a_-)t$ and $I_*$ as in \eqref{eq:op20integral}.
Throughout $0\le t\le1$.

\begin{auxlemma}[Separation of lengths in the ordinary moment]\leavevmode\label{ex:10:separation}
\resultmark{Lemma}{Separation of lengths in the ordinary moment}
For each of the above choices of $a,f,I_*$, the difference
between the right and left sides of \eqref{eq:op20label},
multiplied by $\ell$ and evaluated at $d=f$, exceeds
$5.82\cdot10^{-8}$. This assertion is independent of $Q$.
For $0\le d\le f$, $k,v\ge0$ and $0\le q\le h$, assume
\eqref{eq:op20Q}. Then \eqref{eq:op20gaps} holds. In particular
\[
 B_1+r_f+24x<c_a,\qquad r_a+12x<c_f .
\]
\end{auxlemma}

\begin{proof}
At $d=f$ the indicated difference after multiplication is
\[
 \ell(a/2-\bar G+I_*-\eta)
   -f\big(h_+(1-2\tau+a-2I_*-2fV+\eta)
                 -\ell(T_0-a+2\bar G)\big).
\]
For \eqref{eq:op20gaps} put $d=r f$, $0\le r\le1$.
Use $q=h$, since increasing $Q_1$ weakens the last three
inequalities and leaves the first unchanged. At fixed $q$
the derivatives in $Q$ of the four expressions before
multiplication by the positive factors in \eqref{eq:op20gaps}
are, respectively,
\[
 2d,\qquad 1/2+5d,\qquad (4+6d)/\ell,\qquad -7/(4(1+3d)).
\]

Thus it suffices to substitute $Q_a,Q_b$ separately in the
first three expressions and $Q_c$ in the last. After the
multiplications in \eqref{eq:op20gaps}, we obtain polynomials
in $t,r$ that are affine in $k,v,h$. For the constant set
$k=v=h=0$. For each of the three coefficients subtract the
constant from the value at the corresponding unit vector.

For $\sum b_{ij}t^ir^j$ of bidegree $(m_1,m_2)$ use the
Bernstein coefficients
\[
 \sum_{i\le u,\,j\le v'} b_{ij}
 \frac{\binom ui\binom{v'}j}{\binom{m_1}i\binom{m_2}j}
 \qquad(0\le u\le m_1,\quad0\le v'\le m_2).
\]
The Bernstein basis functions are nonnegative and sum to one. For this
coefficient formula and the resulting range bounds see
\cite[\S3, (9)--(10)]{TitiGarloff}. For a use of the
same test on rational rectangles in a character moment
comparison see \cite[(6.32) and Appendix~A]{LiuSel}.
The coefficients of the first polynomial exceed $5.82\cdot10^{-8}$.
Those for the four constants of \eqref{eq:op20gaps} exceed,
respectively,
\[
 .04618,\qquad .07733,\qquad .00002525,\qquad .005626 .
\]

All three slopes have coefficients at least $.2$.
This proves \eqref{eq:op20gaps} since $k,v,h\ge0$.
The same computation verifies $0\le F<.0172$ and
$0<F'<a_+-a_-$ using degrees four and three. Finally
$\ell^2(1+3d)<2$ and $\ell h_+^2(1+3d)<2$, so the last
two inequalities in \eqref{eq:op20gaps} allow the stated
$24x$ and $12x$, respectively. These rational comparisons
use only the displayed coefficient formula.
\end{proof}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:ordinaryplus20}]
At a first failure of \eqref{eq:op20target},
Lemma~\ref{ex:10:radical} gives the lower estimate used in
\eqref{eq:op20Q}. Lemma~\ref{ex:10:separation} now supplies
the hypotheses of Lemma~\ref{ex:10:lengths} and gives
$r_a+12x<c_f$ and $B_1+r_f+24x<c_a$.
Intersect the two inverse alternatives. Any length above
$r_f+12x$ must be at least $c_f$, hence above $r_a+12x$,
and therefore at least $c_a$. We obtain
\[
 \Sigma(F_1)\subset[0,B_1+12x],\qquad
 \Sigma(I_1)\subset[0,r_f+12x]\cup[c_a,11].
\]
Here $.53<J_0<.57$, $V<1.108$ and $k<.0124$ give
$0<c_a<2$. Both sets contain zero, by a test equal to
one at norm one and supported below norm two at length zero.
In particular $B_1+12x$ and $r_f+12x$ are nonnegative.

We have $q_{u_*}\le U^{m+o(1)}\le U^{1+o(1)}$
and $\sigma\ge.75-.0172/2>.65$. By Lemma~\ref{v4mix:center}
the primitive series for the maximizing index has a zero
as above for every retained $u_*$. Apply
Lemma~\ref{v4mix:gap} at this fixed $x$ with
$b=B_1+12x$, $r=r_f+12x$, $C=c_a$. Then $b+r<C<10$.
Cut the inverse smoothly below $C$, equal to one through
a length strictly between $b+r$ and $C$, and cut the
ordinary sum through length $10$.

In their product at
$\rho$ the coefficients agree with the unit mass through
the former length by convolution. The terms above it
have a power saving by the length sets, since the retained
inverse lengths are at most $r$ up to an arbitrarily
small enlargement. Thus this product is $1+o(1)$.
The inverse is of subpower size. Shifting to $1/4$ gives
a power saving in the ordinary sum since $10(\sigma-1/4)>4$.
This contradicts the estimate for the product and proves
\eqref{eq:op20target}.

\paragraph{Passing to the next step.}
Before the last step estimate two prime sums pointwise
on the selected class. Their product in squared modulus is at
most $U^{x-2xd_i+o(1)}$. Enlarge the remaining nonnegative
sum to all pairs and transfer a third prime sum by
Lemma~\ref{v4tra:forward} with prime length $z-2x$
and designated length $x$. Including the two estimated factors,
the first zero frequency has exponent at most $1-w+x<P-G$.

The second has exponent at most $D+z+w$, which is smaller
than $P-G$ since
\[
 .75S-z/2-1.5w-G\ge .75s-z_c/2-G_0>0 .
\]
Writing $w'-w\in\{0,x\}$ and $D'\le D$, $z'\le z-3x$
for the transformed lengths gives
\[
 G'=G-2xd_i-(x-w'+w)/2-(D-D')/4-(z-3x-z')/2 .
\]
This proves \eqref{eq:op20state} by induction. All choices
involve a fixed finite number of steps before $U\to\infty$.

At $a_*$ write $d_*,I_{\rm end}$ for lower bounds on the
last deficit and the accumulated deficit. If $G_0\le g_c$
use $(d_*,I_{\rm end})=(.0151,0)$. Otherwise use
\[
 d_*=F(1)-\varepsilon,\qquad
 I_{\rm end}=2(a_+-a_-)\int_0^1F(t)\,dt-5\varepsilon .
\]
Indeed $a_+-a_*<x$ and $F'(t)<a_+-a_-$.
Use \eqref{eq:op20back} with $H=1$, $Y=w$ and the
actual deficit to get $d_* B'\le G+3x$. By
\eqref{eq:op20state}, $G\le\bar G-I$ and
$B'\ge T_0-2a_*+2I+2G$. Substitution in each case gives
\[
 0\le (1-2d_*)\bar G-I_{\rm end}
   -d_*(T_0-2a_{\rm end})+3\varepsilon<-4.12\cdot10^{-7},
\]
as required.

For converging lengths choose $n_0,i_0$ and the last step
index from the limiting data. Keep the same factor counts at
nearby lengths. The inequalities for the two zero frequencies
are strict even with the $4x$ error. Choose $n,W$ from the
limiting parameters of the selected class. If a cutoff is
a multiple of $x$, use the integer count at the limit. The
corresponding lengths on the sequence then differ by $o(1)$
from their limits. At equality in \eqref{v4shift:product}
use the enlargement described after \eqref{v4tra:norms}.
The strict comparisons after rounding therefore still apply.

If the local assertion failed for a fixed $\epsilon>0$, take
successively smaller neighborhoods, increasing orders of
differentiation and scales tending to infinity on which the
exponent is exceeded by $\epsilon$. Each fixed seminorm of
the resulting weights is $U^{o(1)}$. This contradicts the
limiting estimate just proved, also at the boundary of each
specified region.
\end{proof}

\section{Successive transfers for the inverse sum}\label{sec:inverse}

The prime factors attached to a single inverse sum are treated
differently from those attached to the two ordinary sums in
Section~\ref{sec:ordinary}. We shall use the number of possible
square divisors of the twisting parameter to bound a second
moment of the inverse sum. The estimates for the higher powers
in the parameter will also be used in
Section~\ref{sec:inversereturn}.

\begin{lemma}[The inverse moment]\leavevmode\label{lem:inverse20}
\resultmark{Lemma}{The inverse moment}
Use the exterior ideals, unit sectors and central normalization
of Sections~\ref{v4shift:setup} and~\ref{v4tra:section}, with
scale $U$. Suppose
\[
\begin{gathered}
 .2130\le s\le .22812,\qquad .000440\le\gamma\le\Gamma(s),\\
 \Gamma(s)=\min\left\{.0034-.19(s-.2135),\,
        .002174-.205(s-.220),\ \frac{.22988-s}{4}\right\}.
\end{gathered}
\]
Put
\[
 D_0=1-s,\quad G_0=s/4-11/204+\gamma,\quad z_c=1.5s-2G_0-.00001 .
\]
For $0<x\le10^{-10}$ take a multiple $z_0$ of $x$ within $2x$ of
$z_c$. Take any multiple $a_0$ of $x$ in $[0,.009]$.
Let $I$ be one inverse sum of length $D_0$, and $Q_j$ prime
sums of length $x$.

Put $z_{\rm in}=z_0-2a_0=n_0x$. Then
\[
 \sum_{0<q_u\le U}\left|I(u)\prod_{j=1}^{n_0}Q_j(u)\right|^2
       \le U^{3/4+D_0/4+z_{\rm in}/2-G_0+o(1)} .
\]
After orientation the varying factor in every sum is
$\overline{\chi_a[u]}$. The sums may have separate fixed unitary
characters, unramified outside the fixed set of places and
nontrivial on the connected norm-one component, and separate
fixed sets of omitted Euler factors of polynomial total norm.
For the inverse sum with fixed character $\Phi$, require that
$\Phi\bar\Lambda\bar G$ have a nonzero angular weight at some
complex place. In each sum the omitted Euler factors and
annular test function are independent of $u$.

The lengths may tend to the stated values with $n_0$ fixed,
and each fixed seminorm of the test functions may be $U^{o(1)}$.
For every $\varepsilon>0$ the estimate with $o(1)$ replaced by
$\varepsilon$ holds in a neighborhood of the stated lengths
when the derivatives of the test functions through some finite
order are bounded by one. In particular, the upper endpoint
for $\gamma$ takes the following values.
\[
\begin{array}{c|ccccc}
 s&.2130&.220&.223&.22668&.22812\\ \hline
 \Gamma(s)&.003495&.002165&.001559&.000800&.000440
\end{array}
\]
\end{lemma}

An earlier joint induction enlarges the ranges of the ordinary
and inverse moments simultaneously. For this induction, its
application to the paired unitary family and the disjoint
refinement of repeated prime factors, see
\cite[Theorem~8.21, Proposition~9.2 and Appendix~A.3]{LiuJoint}.
Here we work at fixed $x$ with Lemma~\ref{v4tra:forward}.
On the resulting set of pairs we use \eqref{v4tra:long}
with the actual exponent of the prime sums. At a fixed
higher tuple the two bounds \eqref{v4shift:inverse} and
\eqref{v4shift:product} distinguish the cases $D>M$ and
$D\le M$ of Lemma~\ref{ex:11:tuples}.

Section~\ref{ex:11:fixed} treats one prescribed square.
After grouping the twists in Section~\ref{ex:11:classes}, we
bound the number of choices for the higher powers in
Section~\ref{ex:11:power}. Summing the resulting inequalities in
Section~\ref{ex:11:sum} completes the proof.

\subsection{Stopping the return with a fixed square}
\label{ex:11:fixed}

In Lemma~\ref{v4tra:back} the length of the squarefree ideal
$p$ is at most $(H-D)/6$. For the comparison of square divisors
below we need to allow a larger $p$. We shall stop the successive
applications of \eqref{v4tra:one} and use
\eqref{v4shift:product} with the remaining square fixed.

We use the moments \eqref{v4tra:norms}. The varying character
of the product survives both summations in
Lemmas~\ref{v4tra:oneblock} and~\ref{v4tra:forward}. Each
fixed character factors multiplicatively over its own divisors,
and the coprimality conditions, including the zeros at common
primes, remain on the corresponding factors.
Proposition~\ref{prop:v4prelim} gives $171/200<7/8$ for every
finite twist, as required in Lemma~\ref{v4shift:products}.

We take the union of the exceptional sets in the proof of
Lemma~\ref{v4tra:back} over the finitely many fixed characters.
By Lemmas~\ref{v4shift:buffer} and~\ref{v4shift:twists}, for
twisting parameters of length at most $H$ the exceptional
set has upper exponent $H/4$. The squared modulus of a sum of
length $a'$ has upper exponent $.71a'$ for every parameter and
$.5a'$ outside the exceptional set. We use limiting exponents
throughout.
For a character occurring only in a prime sum,
Lemma~\ref{v4shift:twists} requires infinite order modulo norm
powers and imposes no further condition on its angular vector.

\begin{auxlemma}[A partial return with a fixed square]\leavevmode\label{ex:11:partial}
\resultmark{Lemma}{A partial return with a fixed square}
In the notation of Lemma~\ref{v4tra:back}, take one inverse
sum of length at most $D$, with the angular hypothesis of
Lemma~\ref{lem:inverse20}, and prime sums of total length $z$.
Let $H'>.9279$ and $S'=H'-D\in(0,.30H']$, allowing $Y>S'/6$.
Let the auxiliary squarefree ideals $p$ of length $Y$ occur with
at most divisor multiplicity. For each $p$ prescribe a first
factor of length $c$, followed by single primes of length $x$.
An empty first factor may be omitted. Assume
\[
 6c\le S'-2Y,\qquad 3.5c\le S'-2.5Y-2x .
\]

Write $T'=S'/2-Y$ and suppose $z>T'$. Restrict to a class
of pairs $(u,p)$ on which every prime sum has squared modulus
of upper exponent $(.5-d)x$, where $0\le d\le .0204$. Then
the restricted $\mathcal M_2$ has upper exponent
\begin{equation}\label{eq:invpartialQRH}
 H'-Y+(.5-d)(z-T')+\frac{(6Y-S')_+}{28}+4x .
\end{equation}
\end{auxlemma}

\begin{proof}
On the given class retain prime sums of total length
$x\lfloor T'/x\rfloor$. The squared product of the remaining
prime sums has upper exponent $(.5-d)(z-T')+x/2$.
Enlarge the positive sum only after applying this bound.
Apply \eqref{v4tra:one} to $\mathcal M_2$ for the longest
initial segment of factors of $p$ whose total length $r$ satisfies
\[
 r\le Y,\qquad 3.5r\le S'-2.5Y-2x .
\]
This segment contains the first factor, and $r\le Y$ gives
$4r+2x\le S'-2Y$. Thus each subsequent prime in the segment
satisfies \eqref{v4tra:blocks}, since the preceding factors
have total length at most $r-x$. For $\ell=Y-r$, maximality
gives
\[
                 3.5\ell\le (6Y-S')_++5.5x .
\]

After factors of total length $j\le r$ have been treated,
the free twisting parameter has length at most $H'-6j-2(Y-j)$.
Retain at most $T'-2j$ of the prime length, rounded down to a
multiple of $x$. This quantity is nonnegative since
$4r+2x\le S'-2Y$. Both summations preserve the character of
the remaining square and all its zeros.

The factor outside the moment has exponent $4j$. Pointwise
estimates for the prime sums contribute at most $j+x/2$ more,
since the last removal attained its prescribed length and any
shortening in either summation only decreases the total length
to be removed. For a factor of length $c'$ following the first
$j$ units of length, the two zero frequencies in
\eqref{v4tra:one} therefore have the following upper exponents
apart from the rounding term $x/2$.
\[
\begin{aligned}
 H'-6j-(Y-j)+5j&=H'-Y,\\
 D+T'-2j+Y-j+3c'+5j&=H'-S'/2+2j+3c'\le H'-Y .
\end{aligned}
\]

For the exceptional set keep the remaining factors of $p$
variable. The full twisting parameter, including their square,
then occurs with divisor multiplicity. If the prime length
at this stage is $t\le T'$, the earlier pointwise estimates
contribute at most $(T'-t)/2$ in the exponent.
The first comparison in \eqref{v4tra:exception} gives
\[
\begin{aligned}
 &4j+(T'-t)/2+(H'-6j)/4+.71(D+t)-H'+Y\\
 &\qquad\le -.04H'+2.5j-.355S'+.29Y
       \le -.04H'+.11S'\le-.007H' .
\end{aligned}
\]
Indeed $j\le\min\{Y,(S'-2.5Y)/3.5\}$ gives the maximum at
$Y=S'/6$. This includes the final pointwise estimate below.

At $r$ put $m=H'-6r-2\ell$, $M=m-\ell/2$ and
\[
 f=(M-D)/2=(S'-2.5Y-3.5r)/2=T'-2r-\ell/4\ge x .
\]
Keep the remaining squarefree ideals in the sum during all
pointwise estimates, including the final restriction to prime
length at most $x\lfloor f/x\rfloor$. Then fix the remaining
ideal. For its square as multiplier in \eqref{v4shift:cost},
both the radical and the part of valuation two have length
$\ell$. Hence $Q_1=\ell/2$.

If $D'\le D$ and $z'\le f$
are the surviving lengths, then
\[
 D'+z'\le D+2f=M,\qquad
 m+\frac{(D'+2z'-M+6x)_+}{4}\le m+3x/2 .
\]
Apply \eqref{v4shift:product} and, when there are no remaining
prime sums, \eqref{v4shift:inverse} for the fixed square.
If no inverse factor remains, represent the unit mass by a sum
supported on the unit ideal. These estimates are uniform in
the fixed square and the omitted Euler factors.

After the first enlargement the pointwise estimates contribute
at most $(T'-f+x)/2=r+\ell/8+x/2$ to the exponent.
There are at most $U^{\ell+o(1)}$ remaining ideals.
At each earlier transfer the removed factor $e$ satisfied
$e^4\mid(he^4)$, so its multiplicity was already bounded by
the divisor function of the corresponding frequency, as in
Lemma~\ref{v4tra:oneblock}. Since
\[
 5r+m+\ell=H'-Y,\qquad
 \ell/8\le (6Y-S')_+/28+5.5x/28 ,
\]
adding $(.5-d)(z-T')+x/2$ for the first restriction proves
\eqref{eq:invpartialQRH}.
\end{proof}

\subsection{Counting the higher powers of the twisting parameter}
\label{ex:11:classes}

The two moments in \eqref{v4tra:norms} distinguish how many
squarefree ideals $p$ occur and how often each occurs. We
separate these counts from the number of possible higher powers
in $up^2$, so that the fixed-multiplier estimates of
Section~\ref{v4shift:setup} can be applied to each tuple of
higher powers.

\begin{auxlemma}[Selection of a class of pairs]\leavevmode\label{ex:11:selection}
\resultmark{Lemma}{Selection of a class of pairs}
In \eqref{v4tra:norms} let $p$ be a squarefree product of primes
of length $x$, allowing $p=1$ at $w=0$. Use the inverse and
prime sums of Lemma~\ref{lem:inverse20} at the current lengths
$D$ and $z$. Put
\[
 S=H-D,\qquad B=z-S/2+w,\qquad
 P=3H/4+D/4+z/2-w/2=H-w+B/2 .
\]
Suppose that $\mathcal M_1$ has lower exponent $P-G$ along
a sequence and that
\[
\begin{gathered}
 .90<H\le1,\quad 6w+2x\le S\le.30H,\quad B>0,\quad
 w/2+G<S/8,\\
 D+z<2,\qquad H/4+.71(D+z)<P-G .
\end{gathered}
\]

Then on a subsequence there is a class of pairs retaining the
lower exponent $P-G$ for $\mathcal M_1$ with the following
properties. Write, modulo sixth powers of units,
\[
 up^2=\upsilon u_* b^6,\qquad
 u_*=\prod_{i=1}^5 u_i^i,\qquad
 u_i\ \text{squarefree and pairwise coprime}.
\]
The unit sector $\upsilon$ is fixed. The lengths $v,Q,q,h$
of $b,u_2u_3u_4u_5,u_3u_4u_5,u_3u_4^2u_5^3$, respectively,
are common to the class, and the length of $u_1$ is at most
$A=H-6v-2Q-h$. There are $U^{g+o(1)}$ distinct tuples
$(u_2,u_3,u_4,u_5)$ and $U^{R+o(1)}$ distinct $u_1$ for
each such tuple. Write $j=g+R$.

The number of distinct $p$ is $U^{w-L+o(1)}$, and the
restricted $\mathcal M_2$ has lower exponent $P-G+L$.
The squared prime sums have common limiting exponents
$\alpha_i$ on the class. Put
\[
        d=\min\left\{1/2,\ \min_i(1/2-\alpha_i/x)\right\} .
\]
Then $0\le d\le1/2$, $\alpha_i\le(.5-d)x$, and equality
holds for at least one fixed $i$ if $d<1/2$. Moreover
\begin{equation}\label{eq:invclassQRH}
\begin{gathered}
 v<.075S,\qquad 0\le L,\qquad L+dB\le G+3x,\\
 g\ge w-L-v,\qquad Q\ge w-v,\qquad
 j\ge H/2+S/4-w/2-G+L-v+dz .
\end{gathered}
\end{equation}
\end{auxlemma}

\begin{proof}
The exceptional pairs have smaller exponent even in
$\mathcal M_2$. Pairs on which one factor has modulus below
$U^{-10}$ also contribute negligibly by $D+z<2$ and the
trivial bounds for the other factors and the number of pairs.

Partition the remaining pairs into dyads according to the
squared absolute values of the factors. Use the prescribed
generators of $p,b,u_i$. Fix $\upsilon$, the norm dyads for
$b$ and every $u_i$ including $u_1$, and also the norm dyad
of the complementary divisor
$(u_2u_3u_4u_5)/(p/(p,b))$. For each tuple $(u_2,u_3,u_4,u_5)$
count the distinct $u_*$ in this set. Partition the tuples by
the dyad of that count, retaining every pair corresponding to
each selected $u_*$. There are $U^{o(1)}$ classes because the
number of factors is fixed. The triangle inequality in
$\mathcal M_1^{1/2}$ and passage to a subsequence give one
class retaining the lower exponent.

The asserted bounds for the $\alpha_i$ follow from the
pointwise bounds off the exceptional set. The number of $p$
is at most $U^{w+o(1)}$, so $L\ge0$. Cauchy--Schwarz in $p$
and \eqref{v4tra:long} give, on the class,
\[
 \mathcal M_1\le U^{-L+o(1)}\mathcal M_2,\qquad
 P-G+L\le P-dB+3x .
\]
Since $p/(p,b)$ divides $u_2u_3u_4u_5$ and $(p,b)$ divides
$b$, fixing $b$ and the higher tuple leaves at most divisor
multiplicity for $p$. This proves $g\ge w-L-v$ and $Q\ge w-v$.
For fixed $b,u_*$ there are at most divisor-many pairs, whence
\[
             P-G+L\le v+j+D/2+(.5-d)z ,
\]
which proves the last inequality.

For the bound on $v$, estimate every prime sum pointwise
before enlarging the sum. At fixed $b$ the remaining inverse
moment has twisting parameters of length at most $H-6v$, with
the additional coprimality condition at $b$.
By \eqref{v4shift:inverse} with unit multiplier,
\[
\begin{aligned}
 P-G+L&\le v+\max\{H-6v,(H-6v+5D)/6\}+z/2\\
      &=\max\{H-5v,(H+5D)/6\}+z/2 .
\end{aligned}
\]
For $v\ge.075S$ this is at most $H-3S/8+z/2<P-G$,
by $w/2+G<S/8$.
\end{proof}

\begin{auxlemma}[An inverse moment at fixed higher powers]
\leavevmode\label{ex:11:tuples}
\resultmark{Lemma}{An inverse moment at fixed higher powers}
In the class of Lemma~\ref{ex:11:selection} put
\[
                 Q_1=(Q+q)/2,\qquad M=A-Q_1 .
\]
Then
\begin{equation}\label{eq:invtupleQRH}
\begin{aligned}
 D>M\quad&\Longrightarrow\quad
     g\ge 7S/12-w/2+L-G+dz-Q/12-q/4,\\
 D\le M\quad&\Longrightarrow\quad
     g\ge 11Q/8+7v/2-w/2+L-G+d(B+w/4)-2x .
\end{aligned}
\end{equation}
\end{auxlemma}

\begin{proof}
Fix $b$ and the higher tuple, allowing $u_1$ to vary.
The free twisting parameter has length at most $A$ and includes
the prescribed unit sector. For the fixed multiplier
$u_2^2u_3^3u_4^4u_5^5$ the radical has length $Q$ and the
primes of valuation two have total length $X_2=Q-q$.
Thus \eqref{v4shift:cost} gives $Q_1=(Q+q)/2$.

If $D>M$, estimate every prime sum on the class and enlarge
the remaining positive sum over the first component, with the
extra coprimality condition at $b$. By \eqref{v4shift:inverse},
\[
 P-G+L\le v+g+A/6+5(D+Q_1)/6+z/2-dz .
\]
Substitute $A=H-6v-2Q-h$ and $h\ge q$ for the first bound.

If $D\le M$, put $f=(M-D)/2$, $f_x=x\lfloor f/x\rfloor$.
By $Q\ge w-v$,
\[
 f\le S/2-3v-5Q/4\le S/2-5w/4,\qquad z-f\ge B+w/4 .
\]
Retain prime sums of total length $f_x$, estimating the rest
on the class before enlargement. Since $D+2f_x\le M$,
\eqref{v4shift:product} with $m=A$ gives upper exponent
$A+3x/2$. Thus
\[
\begin{aligned}
 P-G+L
 &\le v+g+A+3x/2+(.5-d)(z-f_x)\\
 &\le v+g+A-M/4+D/4+z/2-d(B+w/4)+2x .
\end{aligned}
\]
The second bound follows on dropping the nonnegative term
$3h/4-q/8$ in the lower bound for $g$.
\end{proof}

\subsection{The parameters and the iteration}
\label{ex:11:iteration}

We apply Lemma~\ref{v4tra:forward} repeatedly, estimating
two prime sums pointwise before each transfer. The inequalities
of Lemma~\ref{ex:11:selection} will be used at each stage
to bound the exponent of the two prime sums. Set
\[
 \tau=.16666,\quad a_*=\tau s,\quad b_*=s-2G_0-.000011-2a_* .
\]

Divide the range of $s$ into consecutive closed intervals
starting at $.2130$. Write $[l,h_0]$ for each interval.
The table lists the right endpoints and the associated parameters,
continuing from the left half to the right.
\[
\begin{array}{c|ccc@{\qquad}c|ccc}
 h_0&d_{\circ}&r_0&\rho & h_0&d_{\circ}&r_0&\rho\\ \hline
 .214&.01704&0&.0259   & .221&.01940&.025&.0295\\
 .215&.01725&.01&.0262 & .2225&.01975&.03&.0301\\
 .216&.01760&.01&.0268 & .224&.02000&.03&p_0\\
 .217&.01800&.01&.0274 & .2255&.02020&.135&p_0\\
 .218&.01830&.02&.0278 & .226&.02030&.135&p_0\\
 .219&.01870&.02&.0285 & .2265&.02040&.135&p_0\\
 .220&.01905&.02&.0290 & .22812&.02040&.135&p_0
\end{array}
\]
Write $G_l,b_l$ for $G_0,b_*$ evaluated at $(l,\Gamma(l))$.
Define
\[
\begin{aligned}
 J&=l/4-\tau l/2-G_l,& Z&=l-4G_l-.000012,& C&=J+l/3,\\
 N&=.89217+2\Gamma(l)+\tau l,& p_0&=\tau l-2G_l,& K&=2(N-b_l).
\end{aligned}
\]
For each interval one has
\[
\begin{aligned}
 G_0&<.003549,& s-4G_0-.000011-2a_*&>.130,\\
 s/4-a_*/2-G_0&\ge J>.032,& s-4G_0-.000012&\ge Z>.2016,\\
 a_*-2G_0&\ge p_0,& .136<b_l&\le b_*<.16,\\
 .89217+2\gamma+a_*&\le N,& .930<N&<.935,\qquad a_*<.0381 .
\end{aligned}
\]
These checks are affine on each polygonal piece, with upper
edge bends at $.2206$ and $.010196/.045$.

Fix $x$ and use the indices $i_0=a_0/x$ through
$i_*=\lfloor a_*/x\rfloor$. At step $i$ put $a=ix$,
$t=a_*-a$, $H=1$, $S=1-D$, $B=z-S/2+w$. Write
\[
        P-G,\qquad P=3/4+D/4+z/2-w/2 ,
\]
for a prescribed lower exponent of $\mathcal M_1$ in terms of the
current inverse length $D$, remaining prime length $z$ and
length $w$ of the auxiliary squarefree ideal $p$. Each prime
of $p$ has length $x$.
Use the actual surviving lengths, allowing zero for a unit mass.

\begin{auxlemma}[Iteration for one inverse sum]\leavevmode\label{ex:11:iterate}
\resultmark{Lemma}{Iteration for one inverse sum}
Suppose the exponent in Lemma~\ref{lem:inverse20} is exceeded
by a fixed positive amount along a sequence. On a subsequence,
for each $i_0\le i\le i_*$ there is a class as in
Lemma~\ref{ex:11:selection} with lower exponent strictly greater
than $P-G$ for $\mathcal M_1$. At every step
\[
\begin{gathered}
 D\le D_0,\quad w\le a,\quad z\le z_0-3a,\quad
 G\le G_0-(a-w)/2-(D_0-D)/4,\\
 B-2G\ge z_0-s/2-2G_0-2a>.130 .
\end{gathered}
\]
Moreover $G\ge-3x$, $S<.25$, $z\ge Z$ and $j\ge .5+J-v$.
Write
\[
 e_i=a-w,\qquad I_i=2x\sum_{i_0\le j<i}d_j ,
\]
where $d_j$ is the value of $d$ in Lemma~\ref{ex:11:selection}
at step $j$. Then $e_i$ is nondecreasing and
\[
 G\le G_0-I_i-e_i/2,\qquad
 B-2G\ge b_*-2G_0+2t+2I_i .
\]
\end{auxlemma}

\begin{proof}
For $w=0$ take $p=1$, so $\mathcal M_1$ equals the second
moment in Lemma~\ref{lem:inverse20}. At each transfer, once
the two zero frequencies in \eqref{v4tra:for} have been
excluded, we may choose a term still strictly above the
prescribed exponent after removing the exterior factor.
Pass to subsequences at the finitely many steps for fixed
$x$, keeping the common tests and coprimality conditions of
Section~\ref{v4tra:section}.

If $a_0>0$, first transfer prime factors of total length
$a_0$ in Lemma~\ref{v4tra:forward}. The initial lower
exponent exceeds the two zero-frequency exponents
$1,D_0+z_{\rm in}+a_0$, since
\[
 (z_0-s/2-2G_0)/2>a_0,\qquad .75s-z_0/2-G_0>0 .
\]
The resulting parameters satisfy $D\le D_0$, $w\le a_0$,
$z\le z_0-3a_0$. Subtracting the exterior exponent $w$ gives
\[
 G=G_0-(a_0-w)/2-(D_0-D)/4-(z_0-3a_0-z)/2 ,
\]
which gives the bounds on $D,w,z,G$ and $B-2G$ at $i_0$.
When $a_0=0$ they hold before any transfer.

Use Lemma~\ref{v4tra:back} with
$\overline D=\max(D,D_0-.02)$ and $\overline S=1-\overline D$.
We have $\overline S\le s+.02<.25$ and
$\overline S-6w\ge .00004s>2x$. The exceptional exponent
$1/4+.71(D+z)$ is too small since
\[
 .5-.46D-.21z-w/2-G>0
\]
by $D\le1-s$, $z\le1.5s+.001-3a$, $w\le a$ and $G\le G_0$.
If $z\le\overline S/2-w$, \eqref{v4tra:short} gives at most
$1-w+2x$, whereas $P-G=1-w+(B-2G)/2>1-w+.065$.
Thus the cutoff is exceeded. On the remaining pairs apply
\eqref{v4tra:long} with $d=0$ to get
\[
                       P-G\le P+(\overline D-D)/4+3x .
\]

If $D<\overline D$ this forces $G_0\ge .005-3x$, a contradiction.
Hence $D=\overline D$ and $G_0\ge G\ge-3x$.
This excludes $G_0<-3x$ and gives
\[
 S<.25,\qquad B\ge.130-6x,\qquad
 z=B+S/2-w\ge s-4G_0-.000012\ge Z ,
\]
using $B-2G\ge z_0-s/2-2G_0-2a$ and $a\le a_*$.
Since $w/2+G\le a_*/2+.003549<s/8$ and $D+z<2$,
Lemma~\ref{ex:11:selection} gives a class satisfying
\eqref{eq:invclassQRH}. The triangle inequality there involves
only $U^{o(1)}$ classes, so the selected class retains a lower
exponent strictly greater than $P-G$ for $\mathcal M_1$ and
than $P-G+L$ for $\mathcal M_2$. In particular
$j\ge .5+J-v$ because $S/4-w/2-G\ge s/4-a_*/2-G_0\ge J$.

For $i<i_*$ choose three prime sums, possible since $z\ge Z$.
On the selected class the squared product of the first two
is at most $U^{(1-2d)x+o(1)}$. Remove them before enlarging
the positive sum, as in Section~\ref{sec:ordinary}. The
remaining first moment has lower exponent strictly greater
than $P-G-(1-2d)x$. Designate the third sum in
Lemma~\ref{v4tra:forward}, with total prime length $z-2x$
and designated length $x$. The two zero frequencies in
\eqref{v4tra:for}, including the factors just removed, give
\[
 \begin{aligned}
 1-w+(1-2d)x&\le 1-w+x,\\
 D+z-2x+w+x+(1-2d)x&\le D+z+w .
 \end{aligned}
\]
Both are excluded by $P-G>1-w+.065$ and
\[
 .75S-z/2-1.5w-G\ge .75s-z_0/2-G_0\ge.000005-x>0 .
\]

Select a term in the supremum in \eqref{v4tra:for} retaining
at least half the strict excess. The same common weights
are used for all the auxiliary ideals in that term.
On a subsequence $y=w'-w$ is either $0$ or $x$,
$D'\le D$ and $z'\le z-3x$. With the exterior exponent $y$
removed, take $P'-G'=P-G-(1-2d)x-y$. Solving for $G'$ gives
\[
 G'=G-2xd-(x-y)/2-(D-D')/4-(z-3x-z')/2 .
\]
Both $D-D'$ and $z-3x-z'$ are nonnegative, and $B-2G$
changes by $4xd-2x$. Thus $e_{i+1}-e_i=x-y\ge0$ and
$I_{i+1}-I_i=2xd_i$ with $I_{i_0}=0$. Summing gives
\[
 B-2G=z_0-s/2-2G_0-2a+2I_i
       \ge b_*-2G_0+2t+2I_i ,
\]
since $z_0\ge1.5s-2G_0-.000011$. The formula for $G'$
gives the asserted upper bounds on $G$ by dropping the
nonnegative shortenings.
\end{proof}

\subsection{The number of tuples and the length of the inverse sum}
\label{ex:11:power}

For a class chosen by Lemma~\ref{ex:11:iterate}, the
estimate \eqref{v4op:full} bounds the number of possible
first components at each higher tuple. We combine it with
\eqref{v4op:counting} for two powers of a single prime sum
to rule out the first range in Lemma~\ref{ex:11:tuples}.

\begin{auxlemma}[Bounds for the two multiplicities]\leavevmode\label{ex:11:groups}
\resultmark{Lemma}{Bounds for the two multiplicities}
At each step of Lemma~\ref{ex:11:iterate} we have
\[
 R\ge .5+J_a-v-Q/2,\qquad J_a=11/204-\gamma-a/2\ge J .
\]
If $d\le d_\circ$, then
\[
 \begin{gathered}
 g\le Q/2+(.89217+2\gamma+a-2\min(q,.135))d,\\
 D\le A-(Q+q)/2,\qquad Q+4v<.048 .
\end{gathered}
\]
\end{auxlemma}

\begin{proof}
Retain prime sums of total length $t_1=\min(z,x\lfloor S/x\rfloor)$.
Before extending the sum beyond the selected class, use
Lemma~\ref{ex:11:selection} to bound the squared modulus of the
discarded product by
\[
 U^{(.5-d)(z-t_1)+o(1)}\le U^{(z-t_1)/2+o(1)} .
\]
The weaker estimate suffices here.
For each fixed $b$ the retained product is a
Dirichlet polynomial of length $N'=D+t_1\in(.951,1]$,
since $D>.75$ and $z\ge Z>.2016$.
Its coefficients have the common varying symbol at the
product ideal, as in Lemma~\ref{v4op:columns}. The primes
of $b$ impose a further common coprimality condition.
The squared norm of the coefficients is $U^{o(1)}$ by
divisor multiplicity.

At each $b$ we may sum over the
distinct reduced parameters $u_*$ of the class, since
the pair $(u,p)$ has divisor multiplicity at fixed $b,u_*$.
The resulting lower exponent is
\[
 P-G+L-(z-t_1)/2=.5+S/4-w/2-G+L+N'/2 .
\]
Counting the choices of $b$ by $U^{v+o(1)}$, apply
\eqref{v4op:project} and \eqref{v4op:full} to obtain
\[
 .5+J-v+N'/2
 \le\max\{N',A+2Q,N'/2+R+Q/2\}.
\]
The first two entries are smaller since $J>.032$,
$v<.075S<.075\cdot.25$, $N'>.951$ and $A+2Q\le1-6v$.
Consequently
\[
 R\ge .5+J-v-Q/2 .
\]

In fact, the same argument gives the stronger bound
\[
 R\ge .5+J_a-v-Q/2,\qquad
 J_a=s/4-a/2-G_0=11/204-\gamma-a/2\ge J .
\]
Indeed $S/4-w/2-G\ge J_a$ in the product estimate above.

Suppose $d\le d_{\circ}$. Put
\[
 r=\min(q,.135),\qquad N_1=.89217+2\gamma+a-2r .
\]
Raise a prime sum attaining the minimum in the definition of
$d$ to a power of total length $N_1-.00001<n<N_1$.
Such a multiple of $x$ exists since $x\le10^{-10}$ and
$N_1>.62$. On every pair of the class the squared modulus
of the chosen sum has exponent $(.5-d)x$, since
$d\le d_{\circ}<1/2$. Its original coprimality conditions
and test function are independent of $b$.

Choose one representative of each $u_*$. Before taking the
power, restore the primes omitted on account of $b$ alone.
This changes the prime sum by $O_x(U^{-x/2+o(1)})$, negligible
on the chosen magnitude dyad. By Lemma~\ref{v4op:columns},
\eqref{v4op:counting} now applies with length $n$ and
$\omega=nd$, without a sum over $b$.
If $g>Q/2+N_1d$, then
\[
 j+(.5-d)n>R+Q/2+n/2\ge .5+J_a-v+n/2>\max(n,A+2Q).
\]
Here $A+2Q\le1-6v-r$ and
$.5+J_a+(N_1-.00001)/2+r>1$ as the terms in $a$ cancel.
This contradicts the first bound in \eqref{v4op:counting}, so
$g\le Q/2+N_1d$, where $N_1\le N-t-2r$.

\noindent\emph{The two inverse ranges.}
Put $M=A-(Q+q)/2$ as in \eqref{eq:invtupleQRH}. Suppose
$D>M$. By the first bound there and $z\ge Z$,
\[
 g\ge B_1-Q/12-q/4,\qquad B_1=C+Zd ,
\]
since $7S/12-w/2-G\ge J+l/3$ and $L\ge0$.
Write $E=B_1-(N-2r)d$ and, for this operator calculation only,
$H=.5-J$. Thus
\[
\begin{aligned}
 7Q/12+q/4&\ge E,\qquad Q\ge Q_0(d,r)=(12E-3r)/7,\\
 R-A/2&\ge J+(Q+q)/2,\qquad A-R\le H-3Q/2-q .
\end{aligned}
\]
The second bound on $Q$ follows from the first when $q=r$.
When $q>.135$ use $Q\ge q$ and $E\le C<5\cdot.135/6$,
where $N-Z-2r>0$ by the parameter bounds.

Use the same restored prime sum, now to a power of total
length $N_2-.00001<n<N_2$. In \eqref{v4op:counting}
take $\omega=nd$, where
\[
 N_2=\frac{H-Q_0(d_{\circ},r)/2-r}{.5-d_{\circ}}+.00002 .
\]
Use $k=7$ on $[0,r_0]$ and $k=8$ on $[r_0,.135]$.
Omit intervals of zero length. Since $Q_0(d_{\circ},r)\le12C/7$,
$N_2>.4$ and the interval contains a multiple of $x$.
Put $Q_0=Q_0(d,r)$.
The required four inequalities are
\[
\begin{aligned}
 .5+J-.075\cdot.25&>(.5+d)N_2,\\
 (.5-d)(N_2-.00001)+Q_0/2+r&>H,\\
 B_1/2-H/k+(1.5/k-1/24)Q_0+(1/k-1/8)r&>N_2d,\\
 (J+(Q_0+r)/2)/k&>N_2d .
\end{aligned}
\]

Each difference is affine separately in $r,d$. Substitution
at the two endpoints of each nonempty $r$ interval and
$d=0,d_{\circ}$ gives lower bounds
$.094,.000004,.000072,.000119$ for the differences,
respectively. The first two inequalities exclude the diagonal
terms since $j\ge .5+J-v$ and $A+Q-R\le H-Q/2-q$.
For the last two, use
\[
 g/2-(A-R)/k\ge B_1/2-H/k+(1.5/k-1/24)Q+(1/k-1/8)q
\]
and the bound on $R-A/2$ to give $g-h_k>nd$. Here the
coefficients of $Q,q$ are nonnegative for $k=7,8$.
The third entry in the second maximum of
\eqref{v4op:counting} is therefore also smaller than
$j+(.5-d)n$, a contradiction.

Thus $D\le M$. The second bound of \eqref{eq:invtupleQRH}
gives
\[
 g\ge 11Q/8+7v/2-w/2+L-G+d(B+w/4)-2x .
\]
Comparing with $g\le Q/2+Nd$ and using $L\ge0$, $B>0$ gives
\[
 7(Q+4v)/8\le w/2+G+Nd+2x,\qquad Q+4v<.048 .
\]
\end{proof}

\begin{auxlemma}[Two choices of square divisors]\leavevmode\label{ex:11:squares}
\resultmark{Lemma}{Two choices of square divisors}
Under the assumptions of Lemma~\ref{ex:11:groups}, suppose
$d\le d_{\circ}$. Define
\[
 \delta=G-dB,\qquad \lambda=\delta-L+10x\ge7x,\qquad
 W_\alpha=w-2v+2\alpha\lambda .
\]
Then
\begin{equation}\label{eq:invlabelQRH}
 w/2\le \alpha\delta+(.89217+2\gamma+a)d+10\alpha x
\end{equation}
for $\alpha=7/4$, and also for $\alpha=1$ whenever
$6W_1\le S-6v$.
\end{auxlemma}

\begin{proof}
Fix $b$. By Lemma~\ref{ex:11:groups},
$H'=1-6v>.9279$, so $S'=S-6v\in(0,.30H']$.
The product $p/(p,b)$ divides $u_2u_3u_4u_5$. Take its
complement in this squarefree product as a single factor
of length $c$. Then
\[
\begin{aligned}
 c+3v&\le Q+4v-w\\
 &\le(8/7)(.003549+.935\cdot.0204+2x)-3w/7
 <.0259-3w/7 .
\end{aligned}
\]
Suppose $Q>W_\alpha$. If $c\ge W_\alpha$ take $Y=c$.
Otherwise multiply the complementary factor by successive
primes of $p/(p,b)$ until the length $Y$ satisfies
$W_\alpha-x\le Y\le W_\alpha$. The available primes have
total length $Q-c>W_\alpha-c$. The square of the resulting
squarefree ideal divides $u_*$. The hypotheses of
Lemma~\ref{ex:11:partial} follow from
\[
 8c+2x<S',\quad
 6c+2W_\alpha<S',\quad
 3.5c+2.5W_\alpha+2x<S' ,
\]
using $W_\alpha\le w-2v+3.5(G_0+10x)$, the bound on $c+3v$
and $w<.0381$.

For fixed $b$ the primes of $b$ impose a common coprimality
condition. The pair $(u,p)$ is recovered from $u_*b^6$ up to
divisor multiplicity. Fix the norm dyads of the factors and
estimate the excess prime sums on the original class before
enlarging the positive sum to all twists divisible by the
new square. With $T'=S'/2-Y$ we have
$z-T'=B+3v+Y-w\ge B$ since $Y\ge W_\alpha-x$.
The extra term in \eqref{eq:invpartialQRH} satisfies
\[
           (6Y-S')_+/28\le(\alpha-1)\lambda .
\]

It vanishes for $Y=c$. Otherwise, for $\alpha=7/4$ use
$6w\le s$ and $6W_\alpha-S'\le21\lambda-6v$.
For $\alpha=1$ use $6W_1\le S'$.
Including $v$ for the choices of $b$, we obtain
\[
\begin{aligned}
 P-G+L&\le v+H'-Y+(.5-d)(z-T')+(\alpha-1)\lambda+4x\\
 &\le P-3.5v-(Y-w)/2-dB+(\alpha-1)\lambda+4x .
\end{aligned}
\]
But $3.5v+(Y-w)/2\ge2.5v+\alpha\lambda-x/2$, contradicting
the definition of $\lambda$. Thus $Q\le W_\alpha$.
Insert this in $w-L-v\le g\le Q/2+N_1d$ and drop
$(1-\alpha)L\le0$ to obtain \eqref{eq:invlabelQRH}.
\end{proof}

\subsection{Summing the estimates for the prime factors}
\label{ex:11:sum}

The two choices in Lemma~\ref{ex:11:squares} serve different
purposes. The choice $\alpha=7/4$ first bounds $G-dB$.
This permits $\alpha=1$ and gives a lower bound for $d_i$
that can be summed over the transfers in
Section~\ref{ex:11:iteration}.

For $0\le u\le p_0$ put
\[
\begin{aligned}
 F(u)&=u/K+(6p_0u-4u^2)/K^2,\\
 \Phi(u)&=u^2/K+(6p_0u^2-8u^3/3)/K^2,\\
 \Psi(u)&=\Phi(\min(u,\rho))+2(u-\rho)_+F(\rho).
\end{aligned}
\]
On each of the prescribed intervals $0<F'<1$ on $[0,\rho]$,
$F(\rho)<d_{\circ}$ and $\Psi'(u)=2F(\min(u,\rho))<.041$.
To allow for the direct transfer of length $a_0$, set
\[
 u_{\rm in}=(p_0-\tau l+.009)_+<\rho,\quad
 R_0=\Phi(u_{\rm in}),\quad I_*=\Psi(p_0)-(1+4\cdot.0381)R_0 .
\]
We shall use
\begin{equation}\label{eq:invmarginQRH}
 a_*b_*/2-N(G_0-I_*)>10^{-7},\qquad
 d_{\circ}b_*-(G_0-I_*)>10^{-7} .
\end{equation}
Indeed both differences decrease with $\gamma$. Along each
upper edge, with $m=-\Gamma'\in\{.19,.205,.25\}$, we have
$G_0'=1/4-m$ and $b_*'=1-2\tau-2G_0'$. For the first two
values of $m$ both differences decrease with $s$, by
$a_*<.0381$, $b_*<.16$, $N>.930$ and $d_{\circ}\le .0204$.
For $m=.25$ they increase. Substitution at the endpoints
of the table intervals and the two bends gives lower bounds
$369\cdot10^{-9}$ and $6083\cdot10^{-9}$, respectively.

\begin{auxlemma}[The sum of the prime exponents]\leavevmode\label{ex:11:sumd}
\resultmark{Lemma}{The sum of the prime exponents}
For every $i_0\le i\le i_*$ the quantities $I_i,e_i$ of
Lemma~\ref{ex:11:iterate} satisfy
\begin{equation}\label{eq:invcumQRH}
 I_i\ge\Psi(u_i)-(1+4a)R_0-.1ae_i-35ax,\qquad
 u_i=(p_0-t)_+ .
\end{equation}
\end{auxlemma}

\begin{proof}
At $i=i_0$ the assertion follows from $I_{i_0}=0$ and
$u_{i_0}\le u_{\rm in}$.
Assuming \eqref{eq:invcumQRH} at a step, we have
\[
 I_i\ge I_*-.041t-.004e_i-2x .
\]
For $0\le u\le .0204$, apply the two bounds of
Lemma~\ref{ex:11:iterate} to $(1-2u)G-u(B-2G)$ to obtain
\begin{equation}\label{eq:invsubQRH}
\begin{aligned}
 G-uB&\le G_0-I_i-.479e_i-u(b_*+2t)\\
     &\le G_0-I_*+.041t-.475e_i-u b_*+2x .
\end{aligned}
\end{equation}

Suppose $d\le d_{\circ}$. Combine \eqref{eq:invsubQRH} at $u=d$
with Lemma~\ref{ex:11:squares} at $\alpha=7/4$, which gives
$w/2\le1.75\delta+Nd+17.5x$. Thus
\[
\begin{aligned}
 (N-1.75b_*)\delta\le{}&
 N(G_0-I_*)-a_*b_*/2+(.041N+b_*/2)t\\
 &+(b_*/2-.475N)e_i+(2N+17.5b_*)x .
\end{aligned}
\]
Since $.930<N<.935$, $b_*<.16$ and $x\le10^{-10}$,
\eqref{eq:invmarginQRH} implies $\delta<.2t-10x$.
Consequently $W_1\le w-2v+.4t\le a_*-2v$, so
$6W_1\le S-6v$. We may now apply \eqref{eq:invlabelQRH}
with $\alpha=1$. The first bound of \eqref{eq:invsubQRH} gives
\[
 2(.89217+2\gamma+a_*-b_*-3t)d
 \ge a-2G_0+2I_i-.042e_i-20x .
\]

Put $y=\min(u_i,\rho)$. For $u_i>0$ we have
$a-2G_0\ge u_i$, $t=p_0-u_i$ and
$\Psi(u_i)\ge\Phi(y)\ge y^2/K$.
Moving $6(u_i-y)d$ to the right leaves a nonnegative
$(u_i-y)(1-6d)$. Thus \eqref{eq:invcumQRH} gives
\[
\begin{aligned}
 [K-6(p_0-y)]d\ge{}& y+2y^2/K-2(1+4a)R_0\\
                   &-(.042+.2a)e_i-(20+70a)x .
\end{aligned}
\]
Since $K-6p_0>1.38$, use $1/(K-h)\ge1/K+h/K^2$ on the
positive terms, with $h=6(p_0-y)$. This gives
\[
               d_i\ge F(y)-2R_0-.05e_i-17x .
\]
This also holds if $u_i=0$ or $d>d_{\circ}$.
Since $\Psi'(u)=2F(\min(u,\rho))$ and $0<F'<1$ on
$[0,\rho]$,
\[
 \Psi(u_{i+1})-\Psi(u_i)\le2xF(y)+x^2 .
\]
Now $I_{i+1}=I_i+2xd_i$ and $e_{i+1}\ge e_i$
prove \eqref{eq:invcumQRH} whenever $i+1\le i_*$.
\end{proof}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:inverse20}]
Suppose the asserted exponent is exceeded by a fixed positive
amount along a sequence. Apply Lemma~\ref{ex:11:iterate} and
then Lemma~\ref{ex:11:sumd} at $i_*$. Here $t<x$.
By \eqref{eq:invmarginQRH}
and \eqref{eq:invsubQRH}, $G-d_{\circ}B<-3x$, so $d<d_{\circ}$
since $G-dB\ge-3x$. But then
$\delta<.2t-10x<-3x$, a contradiction.

Finally, if the uniform assertion for finitely many derivatives
failed for some $\varepsilon>0$, take a sequence of
counterexamples with lengths approaching the stated values,
scales tending to infinity and derivatives bounded by one
through orders tending to infinity. This contradicts the
limiting estimate.
\end{proof}

\section{An excess of prime factors during the ordinary return}\label{sec:ordinaryreturn}

We estimate the ordinary moment of Lemma~\ref{lem:ordinaryplus20}
for five further ranges of lengths. During the successive applications
of Lemma~\ref{v4tra:oneblock} we retain a prime length slightly
greater than $(H-D)/2-w$. This excludes the first zero frequency
at every step. To use \eqref{v4op:class} and \eqref{v4op:counting}
at a length greater than that of the remaining product, we multiply
it by a power of one of its prime sums. The incoming transfers
use Lemma~\ref{v4tra:forward}, and Lemma~\ref{ex:12:one}
will remove a single prime at each step of the return.

\begin{lemma}[Extended ranges for the ordinary moment]\leavevmode\label{lem:newordinary}
\resultmark{Lemma}{Extended ranges for the ordinary moment}
Use the results of Section~\ref{intro:inputs}. Take the family,
central normalization, fixed unitary characters, orientation
and omitted Euler factors of Lemma~\ref{lem:ordinaryplus20},
as in Sections~\ref{v4shift:setup} and~\ref{mixed20}.
For the two ordinary sums of total length $D_0$ and prime sums
of common length $x$ in that lemma take
\[
\begin{gathered}
 s\ge.2125,\qquad 0\le\gamma\le\Gamma,\qquad s+4\gamma\le\Xi,\qquad
 0\le a_0\le a_-=.011020,\\
 \theta=11/204-\gamma,\quad D_0=1-s,\quad G_0=s/4-\theta,
 \quad 0<x\le\varepsilon=10^{-10},\\
 z_0=n_0x,\qquad |z_0-(1.5s-2G_0-.000001-2a_0)|\le2x .
\end{gathered}
\]

Use any line of the following table. The parameters $a_+$
and $c_j$ are used in the proof. Put $m_F=7$ on lines~1--3
and $m_F=8$ on lines~4--5, so that the coefficients of the
polynomial below are $10^{-m_F}c_j$.
\[
\setlength{\arraycolsep}{3.5pt}
\begin{array}{c|ccc|rrrrr}
 &\Gamma&\Xi&a_+&c_0&c_1&c_2&c_3&c_4\\ \hline
 1&.000935&.227815&.02999&35226&133873&-7457&335&-16\\
 2&.001000&.227720&.02980&35540&132431&-7298&325&-16\\
 3&.000860&.227900&.03020&34950&135466&-7635&348&-17\\
 4&.001050&.227800&.029834&352424&1326401&-73278&3446&-272\\
5&.001122&.227778&.029844&353063&1326227&-73179&3264&-152
\end{array}
\]
Then
\[
 \sum_{0<q_u\le U}\left|B_0(u)\prod_{i=1}^{n_0} Q_i(u)\right|^2
       \le U^{3/4+D_0/4+z_0/2-G_0+o(1)} .
\]
The limiting and local assertions of Lemma~\ref{lem:ordinaryplus20}
apply. In particular line~1 permits $\gamma=.000935$ through
$s=.224075$ with the full indicated range of $a_0$.
Line~4 permits $\gamma=.001050$ through $s=.223600$ with
the same range of $a_0$. Line~5 permits $\gamma=.001122$
through $s=.223290$.
\end{lemma}

\paragraph{Returning a single prime.}
In the proof of Lemma~\ref{lem:newordinary} we use
Proposition~\ref{prop:v4prelim}, which gives the bound
$171/200$ for each fixed character and all its finite twists.
Hence Lemma~\ref{v4shift:products} applies. The exceptional
count and the squared pointwise exponents $.71a$ and $.5a$
for a factor of length $a$ are those in the proof of
Lemma~\ref{v4tra:back}, using Lemmas~\ref{v4shift:twists}
and~\ref{v4shift:buffer}. We take the finite union of
exceptional sets over the fixed characters.

At height $H$ the moments of \eqref{v4tra:norms} are
\[
\begin{aligned}
 E(p)&=\sum_{0<q_u\le T_*}
       \left|B(up^2)\prod_i Q_i(up^2)\right|^2,\\
 \mathcal M_1&=U^{-w}\bigg(\sum_p E(p)^{1/2}\bigg)^2,\quad
 \mathcal M_2=\sum_p E(p).
\end{aligned}
\]
Here $T_*=U^{H-2w+o(1)}$ is common to all $p$, and $p$ is a
squarefree product of $w/x$ primes of length $x$.

\begin{auxlemma}[Removing a prime from the square divisor]\leavevmode\label{ex:12:one}
\resultmark{Lemma}{Removing a prime from the square divisor}
Suppose $H\ge2w$, $w\ge x$, and the ordinary and prime sums
have total lengths $D$ and $\widetilde z$, respectively.
Apart from the two zero frequencies, of exponents at most
\begin{equation}\label{eq:newordinaryorig}
                       H-w,\qquad D+\widetilde z+w+3x ,
\end{equation}
an upper bound for the exponent of $\mathcal M_1$ is $4x$ plus
the supremum of the exponents of the same moment with
\begin{equation}\label{eq:newordinarychild}
 H'=H-6x,\qquad w'=w-x,\qquad D'\le D,\qquad z'\le\widetilde z .
\end{equation}
The resulting smooth weights and omitted Euler factors are
independent of the remaining squarefree ideal. There is no
upper restriction on $\widetilde z$. If $H'-2w'<0$,
the nonzero frequencies contribute an empty sum.
\end{auxlemma}

\begin{proof}
Apply \eqref{v4tra:one} with $j=1$ and $c=x$. We give details
of the summation over the remaining squarefree ideals, since
we need the first moment at the next step. Enlarge the
nonnegative sum to the full range of $u$. For each $p$ choose
one decomposition $p=p_0e$, with $e$ a prime of length $x$.
Allowing divisor multiplicity and applying Cauchy--Schwarz
in $e$ alone gives
\[
 \mathcal M_1^{1/2}
 \preceq U^{-(w-x)/2}\sum_{p_0}
               \left(\sum_e E(p_0e)\right)^{1/2}.
\]

At each fixed $p_0$ use the calculation of
Lemma~\ref{v4tra:oneblock} in the joint square over
$u,e$, keeping the two zero frequencies separate.
Write $m_0=H-2w$. Including the sum over $e$, the first zero
frequency gives exponent $m_0+x$. At a nonzero frequency use
$\chi_a[e]^2G(a,h)=G(a,he^4)$ for each squarefree $a$,
including its zeros. Group the terms by $he^4$ and recover
$e$ up to divisor multiplicity. The factor $\chi_a[p_0]^2$
remains in the coefficient of $a$.

Let $L_0$ be the length of the remaining sum, $e_0$ the
length of the divisor from the first coprimality condition,
and $\nu\le g_0$ the divisor lengths at the second summation
as in Lemma~\ref{v4tra:oneblock}. The frequency length is
$K=2L_0+e_0-m_0+4x$. By \eqref{v4tra:origin} the second diagonal
gives exponent $L_0+4x\le D+\widetilde z+4x$. At nonzero
frequency the length of the free ideal and the exterior
exponent in \eqref{v4tra:free} and \eqref{v4tra:outside} are
\[
 2L_0-K+e_0=m_0-4x=H'-2w',\qquad
                    4x-e_0+\nu-g_0\le4x .
\]

To sum over $p_0$, first extract the powerful parts by the
triangle inequality in the joint norm over $(u,e)$ at fixed
$p_0$, with their summable central weights. Keep the support
conditions on $e$ until the corresponding nonnegative sums
are enlarged. Count divisors of the transformed twisting
ideal inside the sum over that ideal. Bound the other extracted
divisors by their largest contribution with the original
normalizing factors, as in Lemma~\ref{v4tra:forward}.

Keep the common coprimality conditions and the zeros of the
symbol of $p_0$. For additional excluded primes depending on
$p_0$, use inclusion--exclusion in the ordinary sums. The sum
of the absolute coefficients is $U^{o(1)}$. In a prime sum
subtract the omitted primes individually. The terms in which
that prime sum disappears have a factor
$O_x(U^{-x/2+o(1)})$.

Separate scales and smooth weights on common enlarged annuli
by norm dyads and Fourier expansion in logarithms. The
coefficient majorants are summable uniformly in $p_0$.
For each fixed $k$ truncate at $U^{1/k}$ using sufficiently
many derivatives, then let $k$ increase sufficiently slowly.
The resulting weights are independent of $p_0$ and each fixed
seminorm is $U^{o(1)}$. Apply Cauchy--Schwarz over $p_0$ to
the geometric means of the two resulting norms in the twisting
ideal. The nonzero frequencies contribute to the square root
a sum with total absolute weight $U^{o(1)}$ of terms
\[
      U^{2x-(w-x)/2}\sum_{p_0} E'(p_0)^{1/2}
\]
or geometric means of such terms. After squaring, the sum over
$p_0$ adds at most $w-x$ to each zero-frequency exponent.
This gives \eqref{eq:newordinaryorig} and \eqref{eq:newordinarychild}.

To deduce a lower bound for one transformed moment, first sum
over $p_0$, then choose a term within a constant factor of
the supremum at each scale. For a geometric mean take the
larger moment. A subsequence fixes the remaining factors and
limiting lengths. The summable majorants and the preceding
truncation contribute $o(1)$ to the exponent.
\end{proof}

\subsection{The incoming steps}
We first apply the successive transfers of
Section~\ref{sec:ordinary} to obtain a lower bound for
$\mathcal M_1$ before returning any primes. The smaller
lower endpoint of $s$ requires us to verify the ranges of
Lemmas~\ref{ex:10:bounds} and~\ref{ex:10:matrix} anew.

Write $a_{\rm in}=x\lfloor a_0/x\rfloor$,
$a_*=x\lfloor a_{\rm end}/x\rfloor$ and retain
$\eta=10^{-8}$ and $g_c=.00238$ from Section~\ref{sec:ordinary}.

For $G_0\le g_c$ take $\bar G=g_c$, $a_{\rm end}=.0284$
and $f=0$ before the last step, $f=.0151$ there.
In this case take
$\tau=11/204-.001$ on lines~1--3 and
$\tau=11/204-\Gamma$ on lines~4--5. For $G_0>g_c$ use
\[
 \tau=11/204-\Gamma,\qquad \bar G=\Xi/4-11/204,\qquad
 a_{\rm end}=a_+ ,
\]
and on $a_-\le a\le a_*$ take
\[
 F(t)=10^{-m_F}\sum_{j=0}^4 c_jt^j,\qquad
 t=\frac{a-a_-}{a_+-a_-} .
\]
As before put $f=0$ for $a<a_-$ and $f=F(t)$ thereafter
in this second case. Use $I_*$ from \eqref{eq:op20integral}
on $a_-\le a\le a_*$ in the high case and $I_*=0$ otherwise.

\begin{auxprop}[Deficits at the incoming steps]\leavevmode\label{ex:12:incoming}
\resultmark{Proposition}{Deficits at the incoming steps}
Suppose the exponent of Lemma~\ref{lem:newordinary} is
exceeded by a fixed positive amount along a sequence of scales.
Then $G_0>g_c$. On a subsequence the incoming transfers give,
at each $a=ix$ from $a_{\rm in}$ through $a_*$, a class with
lower exponent $P-G$ for $\mathcal M_1$ satisfying
\eqref{eq:op20state} and \eqref{eq:op20target}. At $a=a_*$
one has
\[
 d_i\ge F(1)-\varepsilon,\qquad
 I\ge 2(a_+-a_-)\int_0^1 F(t)\,dt-5\varepsilon .
\]
\end{auxprop}

We prepare the proof of Proposition~\ref{ex:12:incoming} by
checking the bounds of Section~\ref{sec:ordinary}. Lemmas~\ref{ex:12:wide}
and~\ref{ex:12:partial} will strengthen the lower bound on
$Q$ for lines~4 and~5.

In both cases $G_0\le\bar G<.00308$, $a\le.03020$,
$T_0=4\tau-.000001-4\varepsilon>.21119$ and
$T_0/2-a_->.094$. The exponent for the second initial
zero frequency is smaller by at least $.0000005-2x$.
For $s\ge.2125$ we have
\[
\begin{aligned}
 D&\le.7875,\qquad s-6a\ge.0313,\qquad
  s/6>a/2+\bar G,\\
 .5-.46D-.21z-w/2-G
 &\ge .5-.46\cdot.7875-.21\cdot.336-.03020/2-.00308>0 .
\end{aligned}
\]
After the first rounded return at each step,
\[
\begin{aligned}
 z&\ge .2125+2\tau-.000001-4\varepsilon
                  -3\cdot.03020-2\bar G-6\varepsilon>.219,\\
 B'&\ge T_0-2a-6x>.149,\qquad
 D+z\ge1+2\tau-.000001-4\varepsilon-3a-4\bar G-12\varepsilon>1 .
\end{aligned}
\]
Also $s-6\cdot.0055>.134$ and in each high line
$12(11/204)-2\Xi-4\Gamma-6a_+-12\eta>2x$.
For $G_0\le g_c$ use
$m-D-6W\ge s-6a-12G_0-12\eta$ with $a\le.0284$.
The bounds required in Lemmas~\ref{ex:10:sixth}
and~\ref{ex:10:matrix} before comparing the lengths follow from
\[
\begin{aligned}
 3.5v&\le a/2+\bar G+2x<3.5\cdot .0055,\\
 .5+\tau-a/2-4\varepsilon-v&>.53,\qquad
 1-2\tau+a+8\varepsilon+\eta<.926,\\
 2a+4\bar G+4\cdot .0172(.926-T_0+3a+6\varepsilon)
                         +8\varepsilon&<.134 .
\end{aligned}
\]
The last inequality gives $Q+3h<.134$ at the same point in
the proof as for Lemma~\ref{lem:ordinaryplus20}.

When $G_0>g_c$, the Bernstein coefficients of degrees four
and three, respectively, give $0\le F<.0172$ and
$0<F'<a_+-a_-$. For the lower bounds in \eqref{eq:op20Q}
we use \eqref{eq:op20full} on the entire class, which gives
$(1-2d)B'\ge B'-2G-6x$.

\subsection{A longer first block on line~4}
For $G_0>g_c$ on lines~4 and~5, the lower bound for the
radical in Lemma~\ref{ex:10:radical} must be strengthened.
We begin with line~4, allowing a longer first block by retaining
fewer prime sums in the application of \eqref{v4tra:one}.

Suppose $i$ is the first incoming step at which
\eqref{eq:op20target} fails. Then $f>0$, so $a\ge a_-$
and $I\ge I_*$ by \eqref{eq:op20integral} if $G_0>g_c$.
For $G_0\le g_c$ we have $I\ge0=I_*$.
Keep the class chosen in the proof of
Lemma~\ref{lem:ordinaryplus20}, the notation of
\eqref{eq:op20loss}, $Y_0=(w-v)_+$ and
\[
 W=Y_0+2(G-3v-L-dB'+\eta)/h_+ .
\]
On line~4 put
\[
 S_m=m-D,\quad c_0=(S_m-2W)/6,\qquad
 h_0=.36d,\qquad \xi=.48d^2 .
\]
For the next two lemmas assume $Q>W$, which we verify
independently in the proof of Proposition~\ref{ex:12:incoming}.
The second part of the proof of Lemma~\ref{ex:10:radical}
then gives $Q\ge Y_0+\min(W,c_0)-\eta$.

\begin{auxlemma}[A longer initial block]\leavevmode\label{ex:12:wide}
\resultmark{Lemma}{A longer initial block}
On line~4 with $G_0>g_c$, the above class satisfies
\begin{equation}\label{eq:newordinarywide}
                Q\ge Y_0+\min(W,c_0+\xi)-\eta .
\end{equation}
\end{auxlemma}

\begin{proof}
The increment $W-Y_0$ is positive by
\eqref{eq:op20loss}, so
$W\le w+2(G-3v-dB'+\eta)$. Thus
\[
\begin{aligned}
 S_m-6(W+h_0)
 &\ge s-6a-12G_0-12\eta+12dB'-6h_0\\
 &\ge 12(11/204)-2\Xi-4\Gamma-6a_+-12\eta
                +(12\cdot .149-6\cdot .36)d>2x ,
\end{aligned}
\]
using $d<.0172$. If \eqref{eq:newordinarywide} fails then
$c_0<W$, so $W>S_m/8$ and $c_0>S_m/12$. Since
$W-Y_0\le2\bar G+2\eta$, we have
\[
 \begin{aligned}
 Q-W&\ge c_0-(W-Y_0)-\eta\\
     &>(.2125-6\cdot.0055)/12-2\cdot.00308-3\eta
       >.36\cdot.0172 .
 \end{aligned}
\]

Hence $Q>W+h_0$. At fixed $b_6$ choose a divisor of length
$Y\in[W+h_0-x,W+h_0]$ whose square divides $u_*$. Use
single primes from $p'=p/(p,b_6)$ if its length is at least
$W+h_0$. Otherwise first take the product of the primes
in the higher tuple outside $p'$, then fill from $p'$ by
single primes. The first block in this construction has
length
\[
 c\le Q-Y_0<\min(W,c_0+\xi)-\eta .
\]
Separate the first block into dyads after choosing the class
and $W+h_0$. Retain the lower bound on the entire class.
The original $p$ is determined up to divisor multiplicity by
$b_6$ and $u_*$.

We use the following convention here and in
Lemmas~\ref{ex:12:partial} and~\ref{ex:12:matrix}.
For each new squarefree divisor, order its admissible
decompositions into a first block and the remaining primes.
Their number is $U^{o(1)}$ by the divisor bound, since $x$
and the number of factors are fixed. Separate the positive sum
according to the index in this ordering before enlarging it.
For each index the factorization now depends only on the new
divisor, as required in Lemma~\ref{v4tra:oneblock}. Summing
the upper bounds over these indices preserves the exponent.

Put $T=S_m/2-Y$. For the construction with an outside
block put $\Delta=(3c-T)_+$, and for singletons alone
put $\Delta=0$. We have
\[
 T>2Y,\qquad T-\Delta>0,\qquad
 \Delta\le h_0+3\xi
\]
since $3c_0=S_m/2-W$. On the original class discard
prime sums down to length $x\lfloor(T-\Delta)/x\rfloor$,
which is available since $T\le S_m/2<.241/2<z$.
The removed factors contribute at most
$(.5-d)(z-T+\Delta)+x/2$ to the squared exponent.
We claim that the remaining unrestricted second
moment has upper exponent at most $m-Y+3x$.

For singletons this follows from \eqref{v4tra:short}.
For the outside block apply \eqref{v4tra:one} with $j=2$.
The first zero frequency gives exponent $m-Y$, and the
second gives at most $D+T-\Delta+Y+3c\le m-Y$.
For the nonzero frequencies the
parameters are
\[
 H'=m-6c,\quad w'=Y-c,\quad D'\le D,\quad z'\le T-\Delta,
 \qquad T'=(H'-D)/2-w'=T-2c .
\]
Use $D$ as an upper length. All remaining blocks are
singletons, $H'-D-6w'=S_m-6Y>2x$, and
$0<H'-D\le .30H'$ since $S_m\le .30m$.

If $z'\le T'$, use \eqref{v4tra:short} and
$4c+H'-w'=m-Y-c$. Otherwise remove the exceptional pairs
from the new moment. Including the exterior $4c$, their
upper exponent minus $m-Y$ is at most
\[
\begin{aligned}
 4c+H'/4+.71(D+T)-m+Y
   &=-.04m+2.5c-.355S_m+.29Y\\
   &\le-.04m+.11S_m\le-.007m ,
\end{aligned}
\]
by $c\le Y\le S_m/6$. On the remaining pairs use
\eqref{v4tra:long} with zero deficit. This gives
\[
 4c+H'-w'+(z'-T')/2+3x
 \le m-Y-c+(2c-\Delta)/2+3x\le m-Y+3x .
\]
This proves the claim. Only the initial discard uses the
deficit on the selected class.

Including the sum over $b_6$ gives the upper exponent
\[
                 v+m-Y+(.5-d)(z-T+\Delta)+4x .
\]
Relative to unrounded $Y=W$ and $\Delta=0$, the change
before rounding is at most
\[
 -(.5+d)h_0+(.5-d)(h_0+3\xi)=-1.44d^3\le0 .
\]
Rounding adds at most $x$. By the formula for $W$
and $Y_0\ge w-v$ we obtain an upper exponent
\[
 \begin{aligned}
 &P-3v-2dv-dB'-(.5+d)(W-Y_0)+5x\\
 &\qquad=P-G+L-2dv-\eta+5x<P-G+L .
 \end{aligned}
\]
This contradicts the lower bound for $\mathcal M_2$ on
the class and proves \eqref{eq:newordinarywide}.
\end{proof}

In the next application of Lemma~\ref{v4tra:forward} the
auxiliary squarefree ideal in $\mathcal M_1$ remains $p$.
By Lemma~\ref{ex:12:wide} only the second lower alternative
in \eqref{eq:op20Q} changes. We may replace $Q_b$ by
$Q_b+\xi$ since $Q\ge Y_0+c_0-\eta+\xi$ on that branch.

\subsection{A partial return on line~5}
For line~5 we need a further increase in the lower bound
\eqref{eq:newordinarywide}. A partial return allows the new divisor to
have length greater than $(m-D)/6$. If any prime divisors
remain at the stopping point, we absorb their squares into
the twisting ideal and use \eqref{v4shift:ordinary}.

Use the same incoming class for $G_0>g_c$.
Keep $W,Y_0,S_m,c_0$ as above, now putting
\[
       c_*=.976,\quad h_0=c_*d,\quad
 \xi=(4c_*/3+2.5d)d^2,\quad \Delta=h_0+3\xi .
\]
\begin{auxlemma}[Partial return of the prime divisors]\leavevmode\label{ex:12:partial}
\resultmark{Lemma}{Partial return of the prime divisors}
On line~5 with $G_0>g_c$, the estimate
\eqref{eq:newordinarywide} holds with this value of $\xi$.
The choice of the new divisor also works if, besides the
single primes, $p'$ has one squarefree factor of length at
most $\varepsilon$. This observation concerns only the
choice of that divisor.
\end{auxlemma}

\begin{proof}
At a first failure of \eqref{eq:op20target}, the monotonicity
of $F$ gives
\[
    d\le F(1)=.01609223<.016094,\qquad \xi<.000349 .
\]
As on line~4 we use the conclusion $Q\ge Y_0+\min(W,c_0)-\eta$
of Lemma~\ref{ex:10:radical}. If
\eqref{eq:newordinarywide} fails, then $c_0<W$, so
$W>S_m/8$ and $c_0<S_m/8$. Since
$0<W-Y_0\le 2(G-3v-dB'+\eta)\le2(\bar G+\eta)<S_m/8$,
we have $Y_0=w-v>0$ and
\[
\begin{aligned}
 Q-W-h_0
 &\ge S_m/6-Y_0/3-4(W-Y_0)/3-\eta-h_0\\
 &\ge s/6-a/3-8\bar G/3-4\eta-h_0\\
 &\ge .2125/6-.029844/3-8\cdot.003024/3-4\eta-.976\cdot.016094
     >.001 .
\end{aligned}
\]
Here $S_m\ge s-6v$ and the contribution in $v$ discarded
in the second line is nonnegative.

At fixed $b_6$ take the entire product of the primes of
the higher tuple outside $p'=p/(p,b_6)$ as the first block,
even if $p'$ alone would suffice. Its length $c$ satisfies
\[
             c\le Q-Y_0<\min(W,c_0+\xi)-\eta .
\]
Fill from $p'$ by primes of length $x$ to form a divisor of length
$W+h_0-x\le Y\le W+h_0$. Its square divides $u_*$.

If the complementary product is the unit, take a first
singleton instead, of length $c=x<c_0+\xi$, since
$S_m-2W>.10$. A nonunit product of limiting length zero
can be kept as one block. This construction also works
if $p'$ contains one additional squarefree factor of
length $h_{\rm aux}\le\varepsilon$ besides the singletons.
Omit that factor when filling, since
\[
          Q-c-h_{\rm aux}>W+h_0-c
\]
for the complementary block.

Thus all blocks after the
first are single primes of length $x$ in either case.
Take dyads for the first block only after choosing the class
and $W+h_0$. Sum the upper bounds over these dyads, retaining
the lower bound on the whole class. Given $b_6$ and $u_*$,
the original $p$ is determined up to divisor multiplicity.

Put
\[
 T=S_m/2-Y,\qquad Z=T-\Delta,\qquad r_0=Y/2+Z/4 .
\]
We shall stop returning primes at a length determined by
\begin{equation}\label{eq:newordinarypartial}
       0<Z,\qquad 3c\le T+\Delta,\qquad 3r_0+Z/2\le2T .
\end{equation}
Indeed $S_m>.1795$, $m>.967$, $3c_0=S_m/2-W$ and
\[
\begin{aligned}
 Y&\le a_++2\bar G+2\eta+(c_*-2\cdot.149)d<.047,\\
 Z&\ge .1795/2-.047-.976\cdot.016094-3\cdot.000349>0,\\
 3c&\le S_m/2-W+3\xi\le T+\Delta .
\end{aligned}
\]
For the last inequality of \eqref{eq:newordinarypartial}, use
\eqref{eq:op20state} to keep the factor $1+2d$ in the denominator
of $W$. In fact
\[
 G-dB'\le(1-2d)G_0-d(T_0-2a_+) .
\]
Since $S_m\ge s-6v$, $Y_0=w-v$ and $s\ge4(\tau+G_0)$,
\[
 S_m-6W\ge 4(\tau+G_0)-6a_+
      -12\frac{(1-2d)G_0-d(T_0-2a_+)+\eta}{1+2d}.
\]
After multiplication by $1+2d$ the coefficient of $G_0$ is
$-8+32d<0$. Thus $Y\le W+h_0$ gives
\[
\begin{aligned}
 &(1+2d)(S_m-6Y+10\Delta/3)\\
 &\quad\ge(1+2d)\big(4(\tau+\bar G)-6a_+-8c_*d/3+10\xi\big)\\
 &\qquad\quad-12\big((1-2d)\bar G-d(T_0-2a_+)+\eta\big)>.00014 .
\end{aligned}
\]
For the last bound substitute $d=.016094t$ and use the five
Bernstein coefficients of degree four on $0\le t\le1$, as in
Proposition~\ref{ex:12:incoming}. Since
$2T-3r_0-Z/2=3(S_m-6Y+10\Delta/3)/8$, this proves
\eqref{eq:newordinarypartial}. The argument thus allows $6Y>S_m$.

On the original class discard prime sums down to length
$Z_0=x\lfloor Z/x\rfloor$, which is available since
$Z\le S_m/2<.241/2<z$. The removed sums contribute at most
$(.5-d)(z-T+\Delta)+x/2$ to the squared exponent.
Enlarge the nonnegative sum to the full second moment
$\mathcal M_2$. We prove that its upper exponent after
this removal is at most $m-Y+7x/2$.

First return the block of length $c$ by \eqref{v4tra:one}.
The two zero frequencies have exponents at most
\[
                   m-Y,\qquad D+Z+Y+3c\le m-Y
\]
by \eqref{eq:newordinarypartial}. After a total length $r$
has been returned, including the first block, the exterior
factor in the transfers is at most $U^{4r+o(1)}$.
The remaining parameters are
\[
                 H_r=m-6r,\qquad y_r=Y-r,\qquad D_r\le D .
\]
In particular $H_r\ge2y_r$ since $m>6Y$.
Stop at the first such stage with $r\ge r_0$ or $r=Y$.
Each block after $c$ has length $x$, so
$r\le\max(c,r_0)+x$. All choices involve finitely many
steps fixed by the limiting lengths.

At each such stage, including the stopping stage, let
$t\le Z_0$ be the current prime length. Remove exceptional
pairs and reduce the remaining prime length to at most
\[
                  Z_r=x\left\lfloor (Z-2r)_+/x\right\rfloor .
\]
Before this removal, pointwise estimates since the first
transfer contribute at most $(Z-t)/2$ to the exponent, since
shortenings in the transfers never increase prime length.

By the exceptional count at height $H_r$, with the remaining
squarefree ideals counted by divisor multiplicity for each
twisting ideal, the exceptional exponent minus $m-Y$ is at most
\[
\begin{aligned}
 &4r+(Z-t)/2+H_r/4+.71(D+t)-m+Y\\
 &\qquad\le -.04m+2.5r-.355S_m+.29Y-.71\Delta .
\end{aligned}
\]
For $r=c$ use $c\le S_m/8+\xi$. At every later stage use
$r\le r_0+x=S_m/8+Y/4-\Delta/4+x$. The respective bounds are
\[
\begin{aligned}
  -.04m-.0425S_m+.29Y+2.5\xi&<-.003,\\
  -.04m-.0425S_m+.915Y+2.5x&<-.003
\end{aligned}
\]
by $m>.967$, $S_m>.1795$, $Y<.047$ and $\xi<.000349$.

On the other pairs each removed prime sum has squared
exponent at most $x/2$. Enlarge the resulting nonnegative
sum. The total pointwise contribution to the exponent since
the first transfer is now at most
\[
             (Z_0-Z_r)/2\le\min\{r+x/2,Z/2\}.
\]

Indeed the cutoffs decrease, and each shortening in a transfer
can only reduce the number of primes that must be discarded.
If the stopping stage has not been reached, return the next
single prime by \eqref{v4tra:one}. Including the preceding
factors, the first zero frequency has exponent at most
$4r+r+x/2+H_r-y_r=m-Y+x/2$. The second gives at most
\[
       D+Y+3r+\min\{r+x/2,Z/2\}+(Z-2r)_++3x .
\]
For $2r\le Z$ this is at most
$D+Y+2Z+7x/2\le m-Y+7x/2$.
For $2r>Z$ it is at most $m-Y+3x$, using $r<r_0$ and
\eqref{eq:newordinarypartial}.

If $Z>2Y$ then $r_0>Y$ and the stopping stage has $r=Y$.
The whole squarefree divisor has been returned, and the
remaining prime length $t'\le Z-2Y$ satisfies
\[
             D_r+2t'\le D+2Z-4Y\le m-6Y .
\]
Use \eqref{v4shift:product} at height $m-6Y$ with trivial
multiplier. The total upper exponent is at most
$4Y+Y+x/2+m-6Y+3x/2=m-Y+2x$.

If $Z\le2Y$ then $Z/2\le r_0\le Y$, so $r\ge r_0$ at
the stopping stage. All prime sums have been exhausted.
Include the remaining squarefree ideal $p_0$ in the twisting
ideal by $(u,p_0)\mapsto up_0^2$. This map has divisor
multiplicity, the omitted Euler factors and smooth weights are
common, and the image is contained in the ball of height
$H_r$. Apply \eqref{v4shift:ordinary}
with trivial multiplier, which is valid for arbitrary bounded
ordinary lengths, including $D_r>H_r$. The total upper
exponent is at most
\[
                4r+Z/2+m-6r\le m-Y
\]
by $r\ge r_0$. This proves the claimed unrestricted bound.

Including the sum over $b_6$ and the initial pointwise
estimate gives $v+m-Y+(.5-d)(z-T+\Delta)+4x$.
Relative to $Y=W$ and $\Delta=0$, the change before rounding
is at most
\[
           -(.5+d)h_0+(.5-d)\Delta=-.154d^3-7.5d^4\le0 .
\]
Rounding $Y$ adds at most $x$. As on line~4, the upper
exponent is therefore at most
\[
\begin{aligned}
 &P-3v-2dv-dB'-(.5+d)(W-Y_0)+5x\\
 &\qquad=P-G+L-2dv-\eta+5x<P-G+L .
\end{aligned}
\]
This proves \eqref{eq:newordinarywide} for line~5.
\end{proof}

By Lemma~\ref{ex:12:partial} only $Q_b$ in \eqref{eq:op20Q}
is replaced by $Q_b+\xi$. We keep $p$ in $\mathcal M_1$
for the next transfer.

\begin{proof}[Proof of Proposition~\ref{ex:12:incoming}]
Start with Lemma~\ref{v4tra:forward} if $a_{\rm in}>0$
and with the original moment otherwise. For the initial
forward transfer the two differences of exponents computed in
Section~\ref{sec:ordinary} are at least
$T_0/2-a_->.094$ and $.0000005-2x>0$, respectively.
This gives \eqref{eq:op20state} at $a_{\rm in}$. At each step use
Lemmas~\ref{ex:10:bounds} and~\ref{ex:10:sixth} with the
bounds just verified. In particular $d_i\ge0$, so a first
failure of \eqref{eq:op20target} can occur only for $f>0$.

At such a failure the bound $I\ge I_*$ gives the length
in \eqref{eq:op20column}. Hence Lemma~\ref{ex:10:matrix}
applies. We evaluate the first polynomial in the proof of
Lemma~\ref{ex:10:separation} at $d=F(t)$ on the high branch
and at $a=.0284-\varepsilon t$, $d=.0151$ for the last
low step, with $0\le t\le1$ in both cases. A positive lower bound
excludes \eqref{eq:op20label} by the same monotonicity in
$d$ as in Lemma~\ref{ex:10:radical}. This first polynomial
does not require a bound on $Q$.

For the four left sides in \eqref{eq:op20gaps} use the
substitutions in Lemma~\ref{ex:10:separation}, with
$d=t'f$, $0\le t'\le1$.
In the second lower alternative of the first three expressions
insert $Q_b+\xi$ only for $G_0>g_c$ on lines~4 and~5,
using Lemmas~\ref{ex:12:wide} and~\ref{ex:12:partial}
with $\xi=.48d^2$ and $\xi=(4\cdot.976/3+2.5d)d^2$,
respectively.
Thus the scaled variable $\ell Q_b$ there is replaced by
\[
 \ell\left(2(a+\tau+I_*)/3-2k/3-2v-2\eta+\xi\right)
       +2d(T_0-2a+2I_*-6\varepsilon)/3 .
\]

All other substitutions and clearing factors are unchanged.
For each resulting polynomial $\sum b_{ij}t^i(t')^j$ of
bidegree $(M_1,M_2)$ use the Bernstein coefficients
\cite[\S3, (9)--(10)]{TitiGarloff}
\[
 \mathcal B_{uv'}=\sum_{i\le u,\,j\le v'}
       b_{ij}\frac{\binom ui\binom{v'}j}
                         {\binom{M_1}i\binom{M_2}j},
 \qquad 0\le u\le M_1,\quad 0\le v'\le M_2 .
\]
Use zero for the degree of an absent variable.

For each gap set $k=v=h=0$ for the constant, then subtract
the constant from the values at the three unit vectors for
the slopes. The entries below are strict lower bounds
for the coefficients of the polynomial excluding
\eqref{eq:op20label} and of the four constants, respectively.
\[
 \begin{array}{c|ccccc}
 &\eqref{eq:op20label}&1&2&3&4\\ \hline
 \text{lines 1--3 and all low cases}
 &5\cdot10^{-7}&.047&.0779&.000138&.015\\
 \text{line 4, high case}
 &7.01\cdot10^{-7}&.0478&.0781&.00000388&.0181\\
 \text{line 5, high case}
 &9\cdot10^{-8}&.0476&.0781&.000003&.0175
 \end{array}
\]
The slope coefficients are at least $.2$. For the signs
in $Q$, the derivatives of the four expressions before
clearing denominators, at fixed $q$, are respectively
\[
 2d,\qquad 1/2+5d,\qquad (4+6d)/\ell,\qquad
                      -7/(4(1+3d)).
\]

The lower bound for the first polynomial gives $Q>W$
independently of the other estimates. The proof of
Lemma~\ref{ex:10:radical} now gives
$Q\ge Y_0+\min(W,c_0)-\eta$, where $c_0=(m-D-2W)/6$.
Use Lemmas~\ref{ex:12:wide} and~\ref{ex:12:partial} where
applicable. With these lower bounds and the unchanged upper
bound $Q_c$, the first two inequalities give the hypotheses
of Lemma~\ref{ex:10:lengths}. For the other two we need only
\[
 24x\ell^2(1+3d)<.000003,\qquad
 12x\ell h_+^2(1+3d)<.015 .
\]

Both hold for $0\le d\le.0172$. We obtain
\[
 B_1+r_f+24x<c_a,\qquad r_a+12x<c_f .
\]
As in the conclusion of Lemma~\ref{lem:ordinaryplus20},
the inverse alternatives therefore imply
\[
 \Sigma(F_1)\subset[0,B_1+12x],\qquad
 \Sigma(I_1)\subset[0,r_f+12x]\cup[c_a,11].
\]
As before, both length sets contain zero, $q_{u_*}\le U^{1+o(1)}$,
$\sigma\ge.75-.0172/2>.65$ and $0<c_a<2$.
Lemma~\ref{v4mix:gap} contradicts the zeros provided by
Lemma~\ref{v4mix:center}. This proves \eqref{eq:op20target}.

For $a<a_*$ the next transfer is permitted by
$B'-2G\ge T_0-2a>.148$ and
\[
 .75S-z/2-1.5w-G\ge .75s-z_c/2-G_0
                 \ge .0000005-2x>0 .
\]
Estimating two prime sums and transferring a third by
Lemma~\ref{v4tra:forward}, as at the end of
Section~\ref{sec:ordinary}, gives \eqref{eq:op20state}
at the next step. Since $x$ is fixed, we can successively
pass to subsequences through $a_*$.

In the low case
\[
 (1-2\cdot.0151)g_c-.0151(T_0-2\cdot.0284)+3\varepsilon
 < -.000023 ,
\]
and the last comparison of Lemma~\ref{lem:ordinaryplus20}
already gives a contradiction. For $G_0>g_c$ the bounds
on $d_i,I$ at the final step follow from $a_+-a_*<x$,
$0<F'<a_+-a_-$ and \eqref{eq:op20integral}, since
$2x\sup F<\varepsilon$.
\end{proof}

\subsection{The retained excess at the last incoming step}
To apply Lemma~\ref{ex:12:one} repeatedly, we need the
prime length to remain above the cutoff in \eqref{v4tra:short}.
The last value of $d_i$ in \eqref{eq:op20target} bounds
the contribution from the prime sums removed at this point.

Suppose now that a sequence contradicts the exponent in
Lemma~\ref{lem:newordinary} by a fixed positive amount.
By Proposition~\ref{ex:12:incoming} we have $G_0>g_c$.
Write $D^*,z^*,G^*,B'_*$ for the last parameters and put
\[
\begin{gathered}
 S_0=1-D^*=s+y,\qquad w_0=a_*-E,\qquad B'_* =z^*-S_0/2+w_0,\\
 d_*=F(1)-\varepsilon,\qquad
 I_{\rm end}=2(a_+-a_-)\int_0^1 F(t)\,dt-5\varepsilon .
\end{gathered}
\]
On the last contributing class $\mathcal M_1$ has lower exponent
$3/4+D^*/4+z^*/2-w_0/2-G^*$ and each squared prime sum has
upper exponent $(.5-d_*)x$. By \eqref{eq:op20state} and
\eqref{eq:op20integral} we have, with $b_{\rm old}$ denoting
the previous $b$,
\[
\begin{aligned}
 G^*&=G_0-I-E/2-y/4-b_{\rm old}/2,\qquad I\ge I_{\rm end},\\
 B'_*&>.149,\qquad B'_*-2G^*\ge T_0-2a_*+2I .
\end{aligned}
\]

For the return fix $b_0,C$ and the terminal length
$r_{\rm end}$ from the same line of the next table.
We also list the bounds $s_l,s_h,w_l,w_h$ and the constant
$s_J$ for the number of distinct twisting ideals.
\[
\setlength{\arraycolsep}{2.5pt}
\begin{array}{c|ccc|ccc}
 & b_0&C&r_{\rm end}&s_l&s_h&s_J\\ \hline
 1\text{--}3&.00028&.000102&.0068&.22325&.229&.22325\\
 4&.000245&.00011955&.007&.223103&.228775&.223582\\
 5&.000245&.0001178&.0069&.2228011&.2287392&.2232734
\end{array}
\qquad
\begin{array}{c|cc}
 &w_l&w_h\\ \hline
 1\text{--}3&.0295&.03025\\
 4&.029585&.029834\\
 5&.029599&.029844
\end{array}
\]
\begin{auxlemma}[Parameters at the start of the return]\leavevmode\label{ex:12:entry}
\resultmark{Lemma}{Parameters at the start of the return}
On the last contributing class, one can retain prime length
\[
 z_{\rm in}=x\left\lfloor\frac{S_0/2-w_0+b_0}{x}\right\rfloor,\qquad
 b'=z_{\rm in}-S_0/2+w_0\in[b_0-x,b_0].
\]
The resulting first moment has lower exponent
$3/4+D^*/4+z_{\rm in}/2-w_0/2-G_{\rm in}$, where
$-3x\le G_{\rm in}$ and
\begin{equation}\label{eq:newordinaryentry}
\begin{aligned}
 G_{\rm in}&=G^*-d_*(B'_* -b')\\
 &\le C_i-(1-2d_*)(\bar G-G_0+E/2+y/4+b_{\rm old}/2),\\
 C_i&=(1-2d_*)\bar G-I_{\rm end}-d_*(T_0-2a_+-b_0)< C .
\end{aligned}
\end{equation}
Moreover, with $\rho_0=(C+3\varepsilon)/(1-2d_*)$ one has
\[
 \bar G-G_0+E/2+y/4\le\rho_0,\qquad
                 4(\tau+\bar G-2d_*\rho_0)>s_J .
\]
\end{auxlemma}

\begin{proof}
Since $B'_*>.149>b_0$ there are enough prime sums.
Bound the removed factors pointwise on this class before
enlargement. The squared exponent of their product is at
most $(.5-d_*)(B'_*-b')$. Substitution gives
\eqref{eq:newordinaryentry}, since $I$ has coefficient
$-(1-2d_*)-2d_*=-1$.
The respective upper bounds on $C_i$ are
$.00009878,.00009443,.00009717,.000119347,.000117779$ by
$\int_0^1F(t)\,dt=10^{-m_F}\sum_{j=0}^4c_j/(j+1)$.
On line~4 the values are $d_*=.0160872099$ and
$I_{\rm end}=.000373271367168$. On line~5 they are
$d_*=.0160922299$ and
$I_{\rm end}=23355119673/62500000000000$.
The retained class is nonexceptional.

On this same class
use \eqref{v4tra:long} at $H=1$, $Y=w_0$, with deficit zero.
Indeed $b'>0$ and the incoming block conditions still hold.
The upper exponent is $1-w_0+b'/2+3x$, so $G_{\rm in}\ge-3x$.
By \eqref{eq:newordinaryentry} and the five lines of the table,
\[
\begin{gathered}
 \bar G-G_0+E/2+y/4\le\rho_0,\qquad
 w_l<a_+-x-2\rho_0\le w_0\le a_+\le w_h,\\
 s_l<4(\tau+\bar G-\rho_0)\le s\le S_0\le\Xi+4\rho_0,\qquad
 \Xi+4\rho_0+4(C+3\varepsilon)<s_h .
\end{gathered}
\]
The bound $s_J$ allows us to use the correlation between
$s$ and $G_{\rm in}$ on lines~4--5. We have
\[
            4(\tau+\bar G-2d_*\rho_0)>s_J .
\]
For lines~1--3 this follows from $s_J=s_l$ and $2d_*<1$.
For line~4, $\rho_0<.000123525$ gives
\[
 \begin{aligned}
 a_+-\varepsilon-2\rho_0&>.0295869,&
 4(\tau+\bar G-\rho_0)&>.2231058,\\
 \Xi+4\rho_0+4(C+3\varepsilon)&<.2287724,&
 4(\tau+\bar G-2d_*\rho_0)&>.223584 .
 \end{aligned}
\]
For line~5, $\rho_0<.000121718$ gives
\[
 \begin{aligned}
 a_+-\varepsilon-2\rho_0&>.0296005,&
 4(\tau+\bar G-\rho_0)&>.2228031,\\
 \Xi+4\rho_0+4(C+3\varepsilon)&<.2287361,&
 4(\tau+\bar G-2d_*\rho_0)&>.2232743 .
 \end{aligned}
\]
\end{proof}

\subsection{The successive return steps}
Starting with Lemma~\ref{ex:12:entry}, we shall return one
prime at a time by Lemma~\ref{ex:12:one}. The two bounds
in \eqref{eq:newordinaryorig} explain why the excess $b'$
has to be retained. We next determine how large the successive
deficits must be to give a contradiction.

Let $r=ix$ for $0\le i\le i_*=\lfloor r_{\rm end}/x\rfloor$.
We maintain a lower exponent $P-G$ for $\mathcal M_1$ at
\begin{equation}\label{eq:newordinarystate}
\begin{aligned}
 H&=1-6r,\quad w=w_0-r,\quad D=D^*-\Delta_D,
                   \quad z=z_{\rm in}-2r-\Delta_z,\\
 S&=H-D=S_0+\Delta_D-6r,\quad
 T=S/2-w,\quad B'=z-T=b'-\Delta_D/2-\Delta_z,\\
 P&=3H/4+D/4+z/2-w/2=H-w+B'/2,\\
 G&=G_{\rm in}-2x\sum_{j<i}d_j-\Delta_D/4-\Delta_z/2 .
\end{aligned}
\end{equation}
Here $\Delta_D,\Delta_z\ge0$ are the additional shortenings
and $d_j$ now denotes the least deficit of the squared prime sums
on the contributing class at return step $j$, capped at $1/2$.
We first give the bounds on these parameters that are needed
to continue the return.

\begin{auxlemma}[Range during the return]\leavevmode\label{ex:12:box}
\resultmark{Lemma}{Range during the return}
If $\mathcal M_1$ has lower exponent $P-G$ with parameters
\eqref{eq:newordinarystate} at $0\le i\le i_*$, then its
nonexceptional part has the same lower exponent. Moreover
\[
 G\ge-3x,\qquad \Delta_D\le4(C+3x),\qquad 0<B'\le b_0,\qquad z>3x,
\]
and the lengths satisfy \eqref{eq:newordinarybox}.
\end{auxlemma}

\begin{proof}
From Lemma~\ref{ex:12:entry} and \eqref{eq:newordinarystate},
\[
 B'-2G\ge b_0-x-2C>.000005,\qquad B'\le b_0,\qquad
 G\le C,\qquad D+z=H-S/2-w+B'\le H .
\]
The exceptional pairs have upper exponent at most
$H/4+.71(D+z)\le .96H<H-w$. Here we count $p$ by divisor
multiplicity at fixed $up^2$, as in Lemma~\ref{v4tra:back}.
Remove these pairs and use \eqref{v4tra:short} and \eqref{v4tra:long}
with $Y=w$ and $\bar D=\max(D,D^*-.02)$. Indeed
\[
 H-\bar D\le s_h+.02<.30H,\qquad
 H-\bar D-6w\ge s_l-6w_h>2x.
\]
The rounding terms $2x,3x$ apply at every reduced height
used below. The hypotheses of Lemma~\ref{v4tra:back} are
relative to the height, and \eqref{v4tra:exception} bounds the
exceptional exponent by $H-w-.007H$ at height $H$.

If $z\le(H-\bar D)/2-w$, the upper exponent $H-w+2x$
contradicts $B'-2G>.000005$. Otherwise
\[
                       P-G\le P+(\bar D-D)/4+3x .
\]
If $D<\bar D=D^*-.02$, then $\bar D-D=\Delta_D-.02$.
Since $G\le G_{\rm in}-\Delta_D/4$ by \eqref{eq:newordinarystate},
this would give $G_{\rm in}\ge .005-3x$, impossible. We have proved
\begin{equation}\label{eq:newordinarybox}
\begin{gathered}
 G\ge-3x,\qquad \Delta_D\le4(C+3x),\qquad
 s_l-6r\le S\le s_h-6r,\qquad w_l-r\le w\le w_h-r,\\
 0<B'\le b_0,\qquad z>3x,\qquad
 V:=H-s_h/2-w_h+4r\le D+z\le H .
\end{gathered}
\end{equation}
\end{proof}

At $i<i_*$ select a contributing class by the triangle
inequality for $\mathcal M_1^{1/2}$, as in the proof of
Lemma~\ref{lem:ordinaryplus20}. Write $u=r/r_{\rm end}$
in the following inequality for the least deficit at step $i$,
where $f$ now denotes a function of the return length.
\begin{equation}\label{eq:newordinarytarget}
 d_i\ge f(r)=
 \begin{cases}
  .0152-2.20r,&\text{lines 1--3},\\
  .01573559-.01371488u-.00091681u^2,&\text{line 4},\\
  .01559814-.01352692u-.00089010u^2,&\text{line 5}.
 \end{cases}
\end{equation}
All three functions are decreasing, positive and less than $.016$
on their respective closed intervals.

\begin{auxlemma}[Iteration of the prime removal]\leavevmode\label{ex:12:iteration}
\resultmark{Lemma}{Iteration of the prime removal}
Suppose \eqref{eq:newordinarytarget} holds at every return
step $i<i_*$ reached from the class of Lemma~\ref{ex:12:entry}.
Then the lower bound for that class is impossible.
\end{auxlemma}

\begin{proof}
At each such step estimate two prime sums pointwise on the
class. Their squared contribution has exponent at most
$x-2xd_i$. Enlarge the remaining nonnegative sum to all
pairs and use Lemma~\ref{ex:12:one} with $\widetilde z=z-2x$.
The two zero frequencies in \eqref{eq:newordinaryorig},
including the pointwise estimate, give exponents at most
$H-w+x$ and $D+z+w+2x$. By Lemma~\ref{ex:12:box} both
are smaller than $P-G$, since $B'-2G>.000005$ and
\[
 P-G-(D+z+w)=T-B'/2-G
 \ge (s_l-6r_{\rm end})/2-w_h-b_0/2-C>2x .
\]

Thus \eqref{eq:newordinarychild} gives a new first moment
of lower exponent $P-G-5x+2xd_i$. Its parameter is
\[
 G'=G-2xd_i-(D-D')/4-(z-2x-z')/2 .
\]
This proves \eqref{eq:newordinarystate} exactly at $i+1$.
At $i=i_*$, Lemma~\ref{ex:12:box} and monotonicity of $f$ give
\[
 -3x\le G\le C-2x\sum_{j<i_*}f(jx)
 \le C-2\int_0^{r_{\rm end}}f(r)\,dr+2xf(0).
\]
For lines~1--3 twice the integral equals $.000104992$.
For lines~4--5 the corresponding values satisfy
\[
\begin{aligned}
 2\cdot.007(.01573559-.01371488/2-.00091681/3)
       &>.00012001565,\\
 2\cdot.0069(.01559814-.01352692/2-.00089010/3)
       &=.000117824124 .
\end{aligned}
\]
In all cases the last upper bound for $G$ is less than $-3x$.
\end{proof}

\paragraph{The class at one return step.}
It remains to prove \eqref{eq:newordinarytarget} at every
step required by Lemma~\ref{ex:12:iteration}. Use the partitions of
Lemma~\ref{lem:ordinaryplus20}. Discard pairs with a factor
smaller than $U^{-10}$ before taking magnitude dyads.
Use unit sectors and length dyads, and partition by the
abscissae for every remaining fixed character as in
Lemma~\ref{v4mix:center} before separating the group sizes
into dyads. For each prime sum the smooth weight, scale
and omitted Euler factors are common to all pairs by
Lemma~\ref{ex:12:one}. The number of classes is $U^{o(1)}$.

If the number of distinct $p$ on the chosen class is
$U^{w-L+o(1)}$, Cauchy--Schwarz gives lower exponent
$P-G+L$ for $\mathcal M_2$ there. Suppose $d=d_i<f(r)$.
A fixed prime sum then has squared exponent exactly
$(.5-d)x$ on the entire class. By
\eqref{v4tra:long} with $j=2$ on the class,
$L+dB'\le G+3x$.

Write $up^2=u_*b_6^6$, $v=\log_U q_{b_6}$ and use the
parameters $Q,q,h$ of the sixth-power-free part as in
Lemma~\ref{lem:ordinaryplus20}. Thus, suppressing the fixed
unit sector, $u_*=\prod_{i=1}^5 u_i^i$, with
\[
 Q=\log_U q_{u_2u_3u_4u_5},\qquad
 q=\log_U q_{u_3u_4u_5},\qquad
 h=\log_U q_{u_3u_4^2u_5^3},\qquad q\le h\le3q .
\]
To specify the order of the choices, within each part of
the preceding partition group the distinct $u_*$ by
$(u_2,u_3,u_4,u_5)$. Separate the cardinalities of these
groups into dyads, retaining all representatives of every
$u_*$ in its dyad. Only then choose the contributing class.

Let $U^{j+o(1)}$ be the number of its distinct $u_*$ and
$U^{g+o(1)}$ the number of higher tuples. Each tuple occurs
for $U^{R+o(1)}$ distinct $u_*$, so $j=g+R$. Put
\[
\begin{gathered}
 m=H-6v,\quad A=m-2Q-h,\quad M=m-Q-h,\quad
 Q_1=(Q+q)/2,\quad N=A-Q_1,\\
 J=H/2+S/4-w/2-G+L-v,\qquad
 J_0=H/2+s_J/4-w_h/2-C-r .
\end{gathered}
\]
Write $\lambda=\bar G-G_0\in[0,\rho_0]$. The same
$\lambda$ applies at every return step. From
\eqref{eq:newordinaryentry} and \eqref{eq:newordinarystate},
\[
 \begin{aligned}
 s/4-G&\ge \tau+\bar G-\lambda-C+(1-2d_*)\lambda\\
      &\ge \tau+\bar G-C-2d_*\rho_0>s_J/4-C .
 \end{aligned}
\]

Use $S\ge s-6r$ and $w\le w_h-r$ in $J$. Together with
\eqref{eq:newordinarybox} and the divisor bound for $p$ at
fixed $b_6$ and fixed higher tuple, this gives
\[
 P-G+L=v+J+(D+z)/2,\quad
 J\ge J_0-v,\qquad j\ge J,\qquad g\ge w-L-v .
\]
Indeed there are at most $U^{v+j+o(1)}$ pairs, and at most
$U^{v+g+o(1)}$ distinct $p$, since
$p\mid b_6u_2u_3u_4u_5$ and $up^2,p$ determine $u$.
The squared pointwise exponent on the class is at most
$(D+z)/2$.

At fixed $b_6$ all factors have the same additional
coprimality condition at $b_6$ and the common symbol at $u_*$.
Bound the prime sums pointwise on the class and apply
\eqref{v4shift:ordinary} at height $m$ with trivial
multiplier. Summing over $b_6$ gives upper exponent
$v+m+z/2=H-5v+z/2$, excluding $v\ge S/12$ since
$S/6>w/2+G$. Thus $m>D$. Apply \eqref{v4shift:product}
with prime length $t=\min(z,x\lfloor(m-D)/(2x)\rfloor)$
after bounding the discarded primes on the class.
Since $D+2t\le m$, the upper exponent is at most
$v+m+3x/2+(z-t)/2$. This gives
\[
\begin{array}{c|c|c}
 &\text{upper exponent}&\text{consequence}\\ \hline
 z\ge(m-D)/2&v+3m/4+D/4+z/2+2x&3.5v+L\le w/2+G+2x\\
 z<(m-D)/2&v+m+2x&5v+L\le w-B'/2+G+2x\le w+2x .
\end{array}
\]

Hence $v<.0061<w$, $m>.92$ and $0<m-D<.30m$.
Choose a divisor of $p'=p/(p,b_6)$ of length
$Y\in[Y_0-x,Y_0]$ with $Y_0=w-v$. Its square divides $u_*$.
Since $m-D-6Y_0=S-6w>2x$, apply \eqref{v4tra:long}
at height $m$ with this divisor of length $Y$ and the primes
dividing $b_6$ still omitted. The quotient of $u_*$ by its
square has length at most $m-2Y$. All factors are evaluated
at the same $u_*$, so the pointwise estimate with deficit $d$
applies before enlargement. The excess length is
$B'+3v+Y-w\ge B'+2v-x>0$. Summing over $b_6$ and
recovering $p$ up to divisor multiplicity gives
\begin{equation}\label{eq:newordinaryloss}
 P-G+L\le P-3v-dB'+5x,\qquad L+3v+dB'\le G+5x .
\end{equation}

\subsection{Multiplication by a power of a prime sum}
In Lemma~\ref{ex:10:matrix} the length for \eqref{v4op:class}
was obtained by removing prime sums. The return requires a
length greater than $D+z$. We obtain it by taking additional
copies of a prime sum whose size is known throughout the class.

Put $\ell=1-2d$, $h_+=1+2d$ and
\[
 n_1=2(H-J_0),\qquad n=\frac{n_1-2dV+\eta}{\ell},
 \qquad n'=D+x\lfloor(n-D)/x\rfloor .
\]
Here
\[
 n_1=1-s_J/2+w_h+2C-4r,\qquad
 n_1-V=(s_h-s_J)/2+2w_h+2C-2r .
\]
For lines~1--3 these are $.918829-4r$ and $.063579-2r$,
for line~4 they are $.9182821-4r$ and $.0625036-2r$,
and for line~5 they are $.9184429-4r$ and $.0626565-2r$.
Consequently $.88<n_1<n<.93$, since
$n-n_1=(2d(n_1-V)+\eta)/\ell$ and $0<n_1-V<.064$.
Moreover
\[
 n'-D-z\ge w_h+w_l+2C+(s_l-s_J)/2-2r-b_0+\eta-x>.0449 .
\]
Indeed $n\ge n_1+\eta$ and $D+z\le H-s_l/2-w_l+4r+b_0$.
Also
\begin{equation}\label{eq:newordinarycolumn}
 J+d(D+z-n)+n/2\ge J_0-v+d(V-n)+n/2=H-v+\eta/2 .
\end{equation}
We use two different assertions of Lemma~\ref{v4op:columns}.
For the ordinary pair multiplied by prime sums,
\eqref{v4op:project} includes the factor $U^v$ for the
possible sixth roots, as used in \eqref{v4op:class}.
For a power of the prime sum alone,
one representative per $u_*$ suffices in \eqref{v4op:prime}.

\begin{auxlemma}[Two estimates after extending the product]\leavevmode\label{ex:12:matrix}
\resultmark{Lemma}{Two estimates after extending the product}
For the class with $d<f(r)$ and the length $n$ in
\eqref{eq:newordinarycolumn} one has
\[
              R\ge H-v-n/2-Q/2,\qquad g\le Q/2+nd .
\]
\end{auxlemma}

\begin{proof}
At fixed $b_6$ append $(n'-D-z)/x$ copies of the selected
prime sum, retaining the coprimality condition at $b_6$.
Each copy has the same fixed character, smooth weight, scale
and omitted primes as that sum. The common lower bound on
the magnitude dyad adds $(.5-d)(n'-D-z)$ to the squared
exponent before enlargement.

The number of copies is fixed as $U$ tends to infinity.
Multiplication gives a single symbol at the product, with
all its zeros even when primes repeat. The squared norm of
the coefficients of the resulting sum of length $n'$ is
$U^{o(1)}$ by the divisor bound in Lemma~\ref{v4op:columns}.
Apply \eqref{v4op:class} with original length $D+z$ and
extended length $n'$, allowing $v$ for the sum over $b_6$. Thus
\[
 J+n'/2+d(D+z-n')\le\max\{n',A+2Q,n'/2+Q/2+R\}.
\]

Since $n-n'<x$, \eqref{eq:newordinarycolumn} bounds the
left side below by $H-v+(\eta-x)/2>H-v$. Also
$n'\le n<.93<H-v$ and $A+2Q\le H-6v$. Thus
\[
 R+Q/2\ge J+d(D+z-n)\ge H-v+\eta/2-n/2 .
\]
For the power of the prime sum alone, restore only the primes
omitted on account of $b_6$. The change per copy is
$O_x(U^{-x/2+o(1)})$ since the restored primes divide $b_6$.

This is negligible relative to $U^{(.25-d/2)x+o(1)}$, even
after raising to any fixed power. Retain the zeros of the
symbol at $u_*$ and all the original coprimality conditions.
Denote the resulting common sum by $\mathcal Q$. Each
$u_*$ has at least one representative, so the squared
exponent of $\mathcal Q$ is $(.5-d)x$ for every such $u_*$.
Use \eqref{v4op:prime} and the first inequality of
\eqref{v4op:counting} with $N=n''=x\lfloor n/x\rfloor$,
$\omega=dn''$. There is no count of $b_6$ in this estimate.
If $g>Q/2+nd$, then
\[
 j+(.5-d)n''>R+Q/2+n''/2
 \ge H-v+(\eta-x)/2>\max\{A+2Q,n''\} .
\]
This contradicts \eqref{v4op:counting}. Hence
\begin{equation}\label{eq:newordinaryR}
 R\ge R_0:=H-v-n/2-Q/2,\qquad g\le Q/2+nd .
\end{equation}
\end{proof}

\paragraph{A larger square divisor on the chosen class.}
Using Lemma~\ref{ex:12:matrix}, we now bound $Q$ from
both sides. Put
\[
 W=Y_0+2(G-3v-L-dB'+\eta)/h_+,\qquad
 c=\min\{W,(m-D-2W)/6\}-\eta .
\]
By \eqref{eq:newordinaryloss}, $W>Y_0+\eta$ and
$W\le w-v+2(C+\eta)$. Thus
$m-D-6W\ge s_l-6w_h-12(C+\eta)>2x$ and $c>0$.
If $Q\le W$, then by \eqref{eq:newordinaryR},
\[
 nd\ge w-L-v-W/2\ge w/2-G-\eta\ge (w_l-r)/2-C-\eta .
\]
Indeed, since $Y_0=w-v$,
\[
 w-L-v-W/2-(w/2-G-\eta)
 =5v/2+dB'+2d(G-3v-L-dB'+\eta)/h_+\ge0
\]
by \eqref{eq:newordinaryloss}. Lemma~\ref{ex:12:separation}
below gives the first inequality of \eqref{eq:newordinarychecks}
independently of $Q$, excluding $Q\le W$.

If $W<Q<Y_0+c$, use single primes of $p'$ when it has length
at least $W$. Otherwise take the product of all primes of the
higher tuple outside $p'$ as the first block, of length less
than $c$. Fill with single primes from $p'$ to form a divisor
of length $Y\in[W-x,W]$ whose square divides $u_*$. The
block conditions hold by $6c<m-D-2W$ and
$4r'+6x\le4Y+2x\le m-D-2Y$ for a singleton following length
$r'$.

Split the first block into dyads only after fixing $W$.
Sum the upper bounds over those dyads, keeping the lower
estimate for the entire class. The excess is positive as in
\eqref{eq:newordinaryloss}. The new squarefree divisor comprises
the first block, if present, and the chosen single primes.
Their order is fixed on each dyad.

Each new divisor has $U^{o(1)}$ decompositions. At fixed
$b_6$ and $u_*$ there are at most $U^{o(1)}$ original pairs,
since $p^2\mid u_*b_6^6$ and $u$ is then determined up to
the fixed unit conventions.
By \eqref{v4tra:blocks} and \eqref{v4tra:long} the
upper exponent including $b_6$ is at most
\[
\begin{aligned}
 &P-3.5v-(Y-w)/2-d(B'+3v+Y-w)+3x\\
 &\quad\le P-3v-2dv-dB'-(.5+d)(W-Y_0)+4x\\
 &\quad=P-G+L-2dv-\eta+4x<P-G+L .
\end{aligned}
\]
We conclude $Q\ge Y_0+c$. This enlargement is used only
for the upper bound. In \eqref{eq:newordinaryorig} and
\eqref{eq:newordinarychild} we retain the original $p$.

For the upper bound on $Q$ fix $b_6$ and the higher tuple.
In \eqref{v4shift:cost} sum over $u_1$ of length at most
$A$, with multiplier $u_2^2u_3^3u_4^4u_5^5$. Its radical
has length $Q$ and its exponent-two part has length $Q-q$.
Thus the ordinary exponent is $M=A+Q$ and the inverse
parameter is $Q-(Q-q)/2=Q_1$. We continue to omit the
primes dividing $b_6$.

If $M\ge D$ and $z\ge(M-D)/2$, retain prime length
$t=x\lfloor(M-D)/(2x)\rfloor$ and use \eqref{v4shift:product}.
Since $D+2t\le M$, the upper exponent is at most
$M+3x/2+(z-t)/2$ with the other prime sums bounded on the class.
For $M<D$ discard all the prime factors pointwise and use
\eqref{v4shift:ordinary}, with $M\le3M/4+D/4$.
In both cases the upper exponent is at most
$v+g+3M/4+D/4+z/2+2x$, giving
\[
              Q+3h\le2w+4G+4nd-14v-4L+8x
\]
by \eqref{eq:newordinaryR}. In the remaining case
$z<(M-D)/2$ gives $Q+h<2w-6v-2B'$ directly. Hence
\begin{equation}\label{eq:newordinaryQ}
\begin{aligned}
 \min(Q_a,Q_b)&\le Q\le\max(Q_c,Q_e),\\
 Q_a&=2(w_l-r)-2v-2\eta,\\
 Q_b&=2(w_l-r)/3+s_l/6-r-2C/3-2v-2\eta,\\
 Q_c&=2(w_h-r)+4C+4nd-14v-3h+8\varepsilon,\\
 Q_e&=2(w_h-r)-6v-h .
\end{aligned}
\end{equation}
For $Q_b$ we used $W\le w-v+2(C+\eta)$ on the second
branch of $Y_0+c$. In particular
$Q+h\le2w_h+4C+4\cdot.93\cdot.016+8\varepsilon<.13$.
It follows that $M>D$ and $N>0$.

\paragraph{The inverse alternatives at the new lengths.}
Take the simultaneous abscissa limits of
Lemma~\ref{v4mix:center} on the class already chosen.
Let $\sigma=3/4-\delta/2$ be their maximum. The selected
prime sum implies $0\le\delta\le d$. Every squared factor
of length $a$ on the original class has exponent at most
$(.5-\delta)a$, also with the primes dividing $b_6$ omitted.
Counting the representatives gives
\[
\begin{gathered}
 v+J+(D+z)/2=P-G+L\le v+j+(.5-\delta)(D+z),\\
 j\ge J+\delta(D+z)\ge J_0-v+\delta V .
\end{gathered}
\]

Use one maximizing index $i$ for both brackets, with
\[
 F_1(a)=\lambda_{i,u_*}(a),\qquad I_1(a)=\mu(a) F_1(a)
\]
in the fixed unit sector. Impose no additional coprimality
conditions on these two series. Omitting Euler factors at
$b_6$ does not affect zeros in the open strip. Every copy
of $\mathcal Q$ from the proof of Lemma~\ref{ex:12:matrix}
uses its own fixed character and common smooth weight.
Lemma~\ref{v4shift:products} permits that character to
differ from the character at index $i$.

Apply the bracket partitions of Lemma~\ref{v4mix:moment}
to the distinct $u_*$. They preserve the count exponent
$j$ and leave at most $U^{g+o(1)}$ higher tuples. Thus
for bracket length $l$ in $\Sigma(F_1)$ or $\Sigma(I_1)$
and $t$ a fixed nonnegative multiple of $x$, the required
lower exponent for the respective moment with $t/x$
copies of $\mathcal Q$ is
\[
 R+(.5-\delta)D_l+(.5-d)t,\qquad
 D_l=\begin{cases}
       2l&\text{for an ordinary pair},\\
       l&\text{for an inverse}.
     \end{cases}
\]

Here a common upper bound at each fixed tuple must cover
the exponent $j-g=R$ for the count, since summing over the
tuples adds at most $g$. For the whole family replace $R$
by $j$. All copies of $\mathcal Q$ in either estimate use
the same smooth weight. The bracket weights chosen in
Lemma~\ref{v4mix:moment} are common to all $u_*$. No lower
bound for $\mathcal M_1$ on a further subclass is required.

\begin{auxlemma}[Restrictions on lengths during the return]\leavevmode\label{ex:12:lengths}
\resultmark{Lemma}{Restrictions on lengths during the return}
Let $J_1=J_0-v-d(H-V)$. Suppose
\[
 2R_0>h_+M,\qquad 2R_0>A+Q_1+2dN,\qquad
 2J_1>h_+m,\qquad 3(J_0-v)-m/2>V .
\]
With $B_1,r_f,c_f,r_a,c_a$ as given below, one has
\[
 \begin{aligned}
 \Sigma(F_1)&\subset[0,B_1+12x],\\
 \Sigma(I_1)&\subset
 \big([0,r_f+12x]\cup[c_f,11]\big)
 \cap\big([0,r_a+12x]\cup[c_a,11]\big).
 \end{aligned}
\]
\end{auxlemma}

\begin{proof}
Write $\alpha=.5-d=\ell/2$. First use
\eqref{v4shift:ordinary} and \eqref{v4shift:inverse} at
the fixed tuple with no copies. This gives
\[
 \begin{array}{ll}
 R+2\alpha l\le M & (l\in\Sigma(F_1)),\\
 R+\alpha l\le\max\{A,(A+5(l+Q_1))/6\}
                                  & (l\in\Sigma(I_1)).
 \end{array}
\]
The first two hypotheses give $R_0+\alpha M>M$ and
$R_0+\alpha N>A$.
Hence $2l<M$ for the ordinary pair, and for $l\ge N$
only the second term in the inverse maximum can apply.

For the ordinary pair with $2l<M$ and the short inverse
with $l<N$, take prime length through $(M-2l)/2$ and
$(N-l)/2$, respectively. In each case choose $t$ below
the cutoff by at most $2x$, taking zero if the cutoff is
less than $2x$. The strict inequalities for $t>0$ hold
throughout sufficiently small neighborhoods of the lengths
in Lemma~\ref{v4mix:moment}. In \eqref{v4shift:product} the
base exponent is $M$ or $A$, and the positive part contributes
at most $3x/2$. Replacing $t$ by the unrounded length on the
lower side adds at most $x$. Thus at a fixed tuple we require
\[
\begin{aligned}
 R_0+\alpha(2l+(M-2l)/2)&\le M+5x/2
                         &&(l\in\Sigma(F_1)),\\
 R_0+\alpha(l+(N-l)/2)&\le A+5x/2
                         &&(l\in\Sigma(I_1),\ l<N),\\
 R_0+\alpha l&\le(A+5(l+Q_1))/6
                         &&(l\in\Sigma(I_1),\ l\ge N).
\end{aligned}
\]

For the full family put $J_1=J_0-v-d(H-V)$.
At inverse bracket length $l\le m$ we now have
\[
 j+(.5-\delta)l
 \ge J_0-v+l/2+\delta(V-l)\ge J_1+l/2 ,
\]
since $l\le H$, $V<H$ and $0\le\delta\le d$.
Use \eqref{v4shift:inverse} for all twisting ideals of length
at most $m$, with trivial multiplier. Since $j\ge J_1$
and $2J_1>h_+m$, the term of exponent
$m$ is excluded at $l\ge m$. On the short branch $l<m$
apply \eqref{v4shift:product} with prime length through
$(m-l)/2$, as for the fixed tuple.

This gives
\[
 \begin{array}{ll}
 J_1+l/2+\alpha(m-l)/2\le m+5x/2 &(l<m),\\
 j+(.5-\delta)l\le(m+5l)/6 &(l\ge m).
 \end{array}
\]
Consequently on the long branch $l$ is at least
\[
 \frac{3(J_0-v)-m/2+3\delta V}{1+3\delta}
 \ge\frac{3(J_0-v)-m/2+3dV}{1+3d},
\]
since $3(J_0-v)-m/2>V$. Thus before rounding the ordinary
upper bound, fixed inverse alternatives and full inverse
alternatives are
\[
\begin{aligned}
 B_1&=\frac{(3+2d)M-4R_0}{2\ell},\\
 r_f&=\frac{4A-\ell N-4R_0}{\ell},&
 c_f&=\frac{3R_0-A/2-5Q_1/2}{1+3d},\\
 r_a&=\frac{(3+2d)m-4J_1}{h_+},&
 c_a&=\frac{3(J_0-v)-m/2+3dV}{1+3d}.
\end{aligned}
\]
The terms $5x/2$ increase $B_1,r_f,r_a$ by at most
$12x$ each, since the coefficients of $l$ are respectively
$\ell/2,\ell/4,h_+/4$, all greater than $.24$.
These estimates give the stated inclusions.
\end{proof}

\subsection{Verification of the return inequalities}
We verify the hypotheses of Lemma~\ref{ex:12:lengths}
and the separation of the two inverse ranges needed in
Lemma~\ref{v4mix:gap}. The estimate excluding $Q\le W$ must
hold before we can use \eqref{eq:newordinaryQ}.

\begin{auxlemma}[Separation of lengths during the return]\leavevmode\label{ex:12:separation}
\resultmark{Lemma}{Separation of lengths during the return}
For any line in Lemma~\ref{lem:newordinary}, take
$0\le r\le r_{\rm end}$, $0\le d\le f(r)$ with $f$ from
\eqref{eq:newordinarytarget}, $v\ge0$ and $0\le q\le h$.
Use the parameters of \eqref{eq:newordinarystate},
\eqref{eq:newordinarybox}, \eqref{eq:newordinarycolumn}
and Lemma~\ref{ex:12:lengths}. The first inequality below
holds for every $Q$. The remaining four require only the
additional condition \eqref{eq:newordinaryQ}.
\begin{equation}\label{eq:newordinarychecks}
\begin{aligned}
 \ell\big((w_l-r)/2-C-\eta-nd\big)&>.000185,\\
 \ell(2R_0-h_+M)&>.048,\\
 \ell(2R_0-A-Q_1-2dN)&>.0785,\\
 \ell^2(1+3d)(c_a-B_1-r_f)&>.000016,\\
 \ell h_+(1+3d)(c_f-r_a)&>.0223 .
\end{aligned}
\end{equation}
In addition $2J_1-h_+m>.03$ and $3(J_0-v)-m/2-V>.217$.
\end{auxlemma}

\begin{proof}
For the first inequality put $r=r_{\rm end}t$, $d=f(r)t'$, $0\le t,t'\le1$,
so that $\ell n=2(H-J_0-dV)+\eta$. Use these same
substitutions for the remaining comparisons. Replace $q$
by $h$ as in Lemma~\ref{ex:10:separation}. Of the four
spectral expressions the first three are nondecreasing in $Q$
and the last is nonincreasing. Insert $Q_a,Q_b$ separately in
the first three and $Q_c,Q_e$ separately in the last using
\eqref{eq:newordinaryQ}. After the displayed clearing factors
the expressions are polynomials in $t,t'$, affine in $v,h$.

Put $p=\ell$, $q_+=h_+$, $h_3=1+3d$ and
$\mathcal N=2(H-J_0-dV)+\eta$. To evaluate the polynomials
without rational functions set $\mathcal Q_0=pQ$.
For the alternative $Q_c$ this means
\[
 \mathcal Q_0=p(2(w_h-r)+4C-14v-3h+8\varepsilon)+4d\mathcal N .
\]
In the other alternatives multiply the displayed expression
in \eqref{eq:newordinaryQ} directly by $p$. Use
\[
\begin{aligned}
 \mathcal R&=p(H-v)-\mathcal N/2-\mathcal Q_0/2,&
 \mathcal A&=p(m-h)-2\mathcal Q_0,\\
 \mathcal M&=p(m-h)-\mathcal Q_0,&
 \mathcal Q_1&=(\mathcal Q_0+ph)/2,\qquad
 \mathcal N_0=\mathcal A-\mathcal Q_1 .
\end{aligned}
\]

The five polynomials on the left in \eqref{eq:newordinarychecks}
are then, in order,
\[
\begin{aligned}
 &p((w_l-r)/2-C-\eta)-d\mathcal N,\\
 &2\mathcal R-q_+\mathcal M,\qquad
  2\mathcal R-\mathcal A-\mathcal Q_1-2d\mathcal N_0,\\
 &p^2(3(J_0-v)-m/2+3dV)\\
 &\quad-h_3\left(((3+2d)\mathcal M-4\mathcal R)/2
                  +4\mathcal A-p\mathcal N_0-4\mathcal R\right),\\
 &q_+(3\mathcal R-\mathcal A/2-5\mathcal Q_1/2)
             -p h_3((3+2d)m-4J_1).
\end{aligned}
\]

Compute the Bernstein coefficients as in the proof of
Proposition~\ref{ex:12:incoming}. The constant term is the
value at $v=h=0$. Subtract it from the values at $(1,0)$
and $(0,1)$ to obtain the slopes. The Bernstein coefficients
of the constants exceed the following entries.
\[
 \begin{array}{c|ccccc}
   &\text{bound for }nd&1&2&3&4\\ \hline
  1\text{--}3&.0006316&.04896&.07902&.000737&.02438\\
  4&.000185&.0484&.0785&.000101&.0223\\
  5&.00030&.0485&.0786&.000016&.0231
 \end{array}
\]

In the last four polynomials the slope coefficients are at
least $.5$. The signs of the $Q$ coefficients are as for
the incoming steps. Finally
\[
 \begin{aligned}
  2J_1-h_+m
   &=s_J/2-w_h-2C-2r-2d(2H-V)+(6h_+-2)v>.03,\\
  3(J_0-v)-m/2-V
   &=3s_J/4+s_h/2-w_h/2-3C-7r>.217 .
 \end{aligned}
\]
Here $2H-V\le1+s_h/2+w_h<1.145$. In the first line use
$r\le r_{\rm end}$, $d<.016$ and $6h_+-2>0$. In the
second use $r\le r_{\rm end}$ in each line of the table.
\end{proof}

For clarity, we specify the coefficient calculation for line~5.
Use rational arithmetic and take the actual bidegree of each
polynomial after collecting like terms. For a polynomial independent
of one variable, give that variable degree zero. The incoming test
uses the polynomial excluding \eqref{eq:op20label} and the seven
expressions from \eqref{eq:op20gaps}, three for each lower bound
on $Q$ and one for the upper bound. For the latter seven, form the
constant and three slopes as in Proposition~\ref{ex:12:incoming}.
The return test uses the first polynomial in
\eqref{eq:newordinarychecks} and eight expressions, three for each
lower bound on $Q$ and one for each upper bound. For the latter
eight take the constant and two slopes. Applying the displayed
Bernstein formula to each polynomial gives $124$ coefficients in
the low case, $1809$ in the high incoming case and $536$ in the
return. Compare the constants with the corresponding entries in
the two tables and the slopes with $.2$ and $.5$, respectively.

\begin{proof}[Completion of the proof of Lemma~\ref{lem:newordinary}]
By Lemma~\ref{ex:12:separation} the first inequality of
\eqref{eq:newordinarychecks} excludes $Q\le W$, giving
\eqref{eq:newordinaryQ} by the argument following
Lemma~\ref{ex:12:matrix}. The second and third inequalities,
together with the bounds for $J_1,J_0$ in
Lemma~\ref{ex:12:separation}, give the four hypotheses
of Lemma~\ref{ex:12:lengths}. The last two inequalities imply
$B_1+r_f+24x<c_a$ and $r_a+12x<c_f$. Thus
\[
 \Sigma(F_1)\subset[0,B_1+12x],\qquad
 \Sigma(I_1)\subset[0,r_f+12x]\cup[c_a,11] .
\]
Here $0<c_a<2$ by its formula and the ranges above.
Both sets contain length zero by isolating the unit,
so $B_1+12x$ and $r_f+12x$ are nonnegative.
Moreover $q_{u_*}\le U^{m+o(1)}\le U^{1+o(1)}$,
$\sigma\ge .75-.016/2>.65$, and Lemma~\ref{v4mix:center}
gives zeros for the maximizing character at each such $u_*$
with real part $\sigma+o(1)$ and height $U^{o(1)}$.

Apply Lemma~\ref{v4mix:gap} with ordinary endpoint
$B_1+12x$ and inverse endpoints $r_f+12x,c_a$.
The inverse cutoff below $c_a$ can be taken equal to one
through a length strictly between $B_1+r_f+24x$ and $c_a$.
With the ordinary cutoff through length $10$ the product
is $1+o(1)$ there. Yet the inverse is of subpower size and
shifting to $1/4$ gives a power saving in the ordinary sum.
This proves \eqref{eq:newordinarytarget}. Lemma~\ref{ex:12:iteration}
now gives the contradiction.

For converging lengths keep $x$ fixed in the limiting data.
Fix all factor counts and numbers of steps before taking
$U\to\infty$. Choose the parameters of each class on a
subsequence, then determine the numbers of repeated factors
and auxiliary blocks from the limiting lengths. The strict
inequalities in the rounding estimates allow errors tending
to zero even at mesh endpoints. The local assertion follows
by shrinking neighborhoods and increasing the orders of
differentiation as in Lemma~\ref{lem:ordinaryplus20}.
\end{proof}

\section{Retaining the first moment during the inverse return}\label{sec:inversereturn}

We extend the inverse moment of Section~\ref{sec:inverse} by
using the first moment $\mathcal M_1$ in both directions of
the transfer. Before reversing direction we retain the exponents
of the prime sums discarded in the matrix estimate of
Section~\ref{v4op:section}. This permits a larger first transfer
and shortens the product of prime sums required in
Section~\ref{exactsection20}.

\begin{lemma}[Extended range for the inverse moment]\leavevmode\label{lem:newinverse}
\resultmark{Lemma}{Extended range for the inverse moment}
The conclusion of Lemma~\ref{lem:inverse20} also holds in the range
\[
 .2130\le s,\qquad .00044\le\gamma\le.001150,\qquad
 s+4\gamma\le.23130 .
\]
Take one inverse sum of length $D_0$ and prime sums of length $x$
in \eqref{v4tra:norms} at $H=1$, $p=1$. Keep the fixed
characters, the angular condition for the inverse sum, the
separate coprimality conditions and the common annular tests
of Lemma~\ref{lem:inverse20}. Its conventions on limiting
lengths and seminorms of the test functions apply, including
the uniform assertion in a neighborhood for each fixed
$\varepsilon>0$. Put
\[
 D_0=1-s,\qquad G_0=s/4-11/204+\gamma,\qquad
 z_c=1.5s-2G_0-.00001 .
\]

For $0<x\le10^{-10}$ let $z_0,a_0$ be multiples of $x$ with
\[
 |z_0-z_c|\le2x,\qquad 0\le a_0\le
 \begin{cases}
 .009,&.2130\le s<.22497,\\
 .16666s-.02629,&s\ge.22497.
 \end{cases}
\]
At prime length $z_{\rm in}=z_0-2a_0$ the second moment has
upper exponent at most
\[
                  3/4+D_0/4+z_{\rm in}/2-G_0 .
\]
\end{lemma}

For $.2130\le s<.22497$ this follows from
Lemma~\ref{lem:inverse20}, since $\Gamma$ is decreasing and
$\Gamma(.22497)=.00115515$. Henceforth suppose $s\ge.22497$.
At each return step use
\eqref{v4tra:one} with $j=1$. This permits a fresh choice
of a class of pairs at the new height. If the class contains
$U^{w-L+o(1)}$ distinct $p$, Cauchy--Schwarz gives
\[
 U^{-w}\Big(\sum_p E(p)^{1/2}\Big)^2
       \le U^{-L+o(1)}\sum_p E(p)
\]
with the inner sums restricted to that class. Thus a lower
exponent $P-G$ for the first moment gives $P-G+L$ for the
second. We use this inequality only after the class has
been selected.

Section~\ref{ex:13:single} treats the return of one prime.
For the transfers in the other direction, the choice of a square
divisor in Section~\ref{ex:13:square} yields the cumulative
estimate of Section~\ref{ex:13:integral}. The length at which
we reverse direction in Section~\ref{ex:13:turn} determines
the intervals checked in Section~\ref{ex:13:arithmetic}.

Proposition~\ref{prop:v4prelim} applies to every finite twist,
so we may use Lemma~\ref{v4shift:products}. We use the count
and pointwise estimates from the proof of
Lemma~\ref{v4tra:back}, taking the union of exceptional sets
over all the fixed characters.

\subsection{Returning one prime in the first moment}
\label{ex:13:single}

The transfer in Lemma~\ref{v4tra:oneblock} applies to the two
moments separately. To retain the first moment we shall take
Cauchy--Schwarz in just one prime and sum the square roots
over the remaining squarefree ideals.

At height $H$ let $p$ be a squarefree product of $w/x$ primes
of length $x$, with $H\ge2w$. Write $D$ for the inverse length,
$z$ for the total prime length and $E(p)$ for the sum over $u$
in \eqref{v4tra:norms}. Put
\[
\begin{gathered}
 \mathcal M_1=U^{-w}\Big(\sum_p E(p)^{1/2}\Big)^2,\qquad
 \mathcal M_2=\sum_p E(p),\qquad m=H-2w,\qquad S=H-D,\\
 B=z-S/2+w,\qquad
 P=3H/4+D/4+z/2-w/2=H-w+B/2 .
\end{gathered}
\]
\begin{auxlemma}[A single prime in the return]\leavevmode\label{ex:13:step}
\resultmark{Lemma}{A single prime in the return}
Suppose a class of pairs gives a lower exponent strictly greater
than $P-G$ for $\mathcal M_1$. Assume that each squared prime
sum on the class has upper exponent $(.5-d)x$, $0\le d\le1/2$,
and that $w\ge x$, $z\ge2x$ and
\begin{equation}\label{eq:newinvorig}
             B-2G>2x,\qquad S/2-w-B/2-G>2x .
\end{equation}

Then there is a first moment with lower exponent strictly
greater than $P'-G'=P-G-(5-2d)x$, where
\begin{equation}\label{eq:newinvstep}
\begin{aligned}
 H'&=H-6x,\qquad w'=w-x,\qquad D'\le D,\qquad z'\le z-2x,\\
 G'&=G-2xd-(D-D')/4-(z-2x-z')/2,\\
 B'&=B-(D-D')/2-(z-2x-z'),\qquad B'-2G'=B-2G+4xd .
\end{aligned}
\end{equation}
The free twisting parameter has length at most
$H'-2w'=m-4x$ and the remaining squarefree ideal is a product
of distinct primes of length $x$.
\end{auxlemma}

\begin{proof}
Estimate two prime factors pointwise on the given class.
Their squared product has upper exponent $(1-2d)x$.
Enlarge the remaining positive sum and write $p=p_0e$ with
$e$ prime. Apply Lemma~\ref{v4tra:oneblock} with $j=1$,
$c=x$ and total prime length $z-2x$. There is no upper
restriction on this length in \eqref{v4tra:one}. We obtain
\[
\begin{aligned}
 P-G< (1-2d)x+\max\Big\{&
 H-w,\ D+z-2x+w+3x,\\
 &4x+\sup_{D'\le D,\ z'\le z-2x}
         \mathfrak e_1(H-6x,w-x,D',z')\Big\}.
\end{aligned}
\]

In the proof of Lemma~\ref{v4tra:oneblock} take
Cauchy--Schwarz in $e$ alone. Separate the shortened scales
into common dyads and expand the test functions in common
Fourier modes before summing over $p_0$. The majorants for
the coefficients are summable independently of $p_0$, by
the discussion preceding that lemma. At each mode apply
\[
 \sum_{p_0}(E'_1(p_0)E'_2(p_0))^{1/4}
 \le\prod_{j=1}^2\Big(\sum_{p_0}E'_j(p_0)^{1/2}\Big)^{1/2}.
\]
Select common dyads and test functions from the majorant
only after summing over $p_0$. Thus the normalization after
squaring is
$U^{-(w-x)}$, and each residual sum retains the symbol of $p_0^2$
with all its zeros.

Including the pointwise estimates, the two zero frequencies
have upper exponents $H-w+x$ and $D+z+w+2x$. Subtracting
$H-w$ and $D+z+w$, respectively, from $P-G$ gives $B/2-G$
and $S/2-w-B/2-G$. Both terms are excluded by
\eqref{eq:newinvorig}. The nonzero frequencies therefore give
a first moment with lower exponent strictly greater than
\[
 P'-G'=P-G-(5-2d)x .
\]
Substitution of $H'=H-6x$ and $w'=w-x$ gives
\eqref{eq:newinvstep}.
\end{proof}

Here and below, when using a supremum, start with a strict
excess over the required exponent and retain at least half
of that excess at each selection. There are finitely many
steps at fixed $x$. The common test functions, omitted Euler
factors and subsequences are chosen as in
Section~\ref{v4tra:section}. All numbers of products, powers
and transfers are fixed before $U\to\infty$.

\subsection{The two inverse ranges at a variable height}
\label{ex:13:range}

The height decreases by $6x$ in Lemma~\ref{ex:13:step}.
We verify that the selection of Lemma~\ref{ex:11:selection}
and the estimates at fixed higher powers in
Lemma~\ref{ex:11:tuples} remain valid throughout the larger
height interval needed here. We assume a lower exponent $P-G$
for $\mathcal M_1$ and the inequalities
\[
\begin{gathered}
 .78<H\le1,\quad 6w+2x\le S<.25H,\quad B>0,\quad w/2+G<S/8,\\
 D+z<2,\qquad H/4+.71(D+z)<P-G .
\end{gathered}
\]

For $.78<H\le.90$ the return estimates
\eqref{v4tra:short}--\eqref{v4tra:long} still apply.
Indeed $6w+2x\le S<.25H$ gives $0<S\le.30H$ and the
required conditions on the prime factors of $p$. The count
over all twisting parameters gives exceptional exponent at
most $H/4+.71(D+z)$. Terms with any factor of modulus
below $U^{-10}$ are negligible by $D+z<2$ and $H\le1$.
For the sixth-root cutoff the bound at fixed root, after
summing over the roots of length $v$, is
\[
   \max\{H-5v,(H+5D)/6\}+z/2
    \le H-3S/8+z/2<P-G\quad (v\ge.075S).
\]
The last strict inequality follows from $w/2+G<S/8$.
The other bounds in \eqref{eq:invclassQRH} follow as in
Lemma~\ref{ex:11:selection} by Cauchy--Schwarz over the
ideals $p$ that occur, divisor multiplicity and the two
pointwise estimates.

As there, first exclude the exceptional union for all fixed
characters. Choose the common test functions before partitioning
by magnitude. Include the unit sector, the lengths of all five
squarefree components, the norm dyad for the complementary
divisor of $u_2u_3u_4u_5$ and the number of first components
for each higher tuple. Write $d$ for the minimum of $1/2$ and
the numbers $1/2-\alpha_i/x$, where $\alpha_i$ are the
exponents of the squared prime sums. If $U^{w-L+o(1)}$ ideals
$p$ occur, Cauchy--Schwarz gives
$\mathcal M_1\le U^{-L+o(1)}\mathcal M_2$ on this class.
The respective lower exponents are therefore $P-G$ and
$P-G+L$.

Write $up^2=u_*b^6$ on ideals, absorbing the common unit
sector into the fixed characters. For $u_*=\prod_{i=1}^5u_i^i$
write $v,Q,q,h$ for the lengths of $b,u_2u_3u_4u_5,u_3u_4u_5$,
$u_3u_4^2u_5^3$, respectively. Put
\[
 A=H-6v-2Q-h,\qquad M=A-(Q+q)/2,\qquad j=g+R ,
\]
where $j$ is the count exponent of distinct $u_*$, $g$ that
of the higher tuples and $R$ that of the first components
at each tuple. By \eqref{eq:invclassQRH},
\[
\begin{gathered}
 v<.075S,\qquad 0\le L,\qquad L+dB\le G+3x,\qquad
 g\ge w-L-v,\qquad Q\ge w-v,\\
 j\ge H/2+S/4-w/2-G+L-v+dz .
\end{gathered}
\]
In particular $v<.075\cdot.25$. If $d<1/2$, a fixed prime
sum attains the minimum, with squared modulus of exponent
$(.5-d)x$ on each selected pair.

\begin{auxlemma}[A criterion for the shorter inverse range]
\leavevmode\label{ex:13:criterion}
\resultmark{Lemma}{A criterion for the shorter inverse range}
For such a class assume $0\le d\le d_\circ<1/2$ and
\begin{equation}\label{eq:newinvgroup}
\begin{gathered}
 j\ge H/2+J-v,\qquad R\ge H/2+J-v-Q/2,\\
 g\le Q/2+(N-2r)d,\qquad r=\min(q,r_{\max}),\\
 7S/12-w/2-G\ge C_1,\qquad z\ge Z,\qquad H_-\le H\le H_+ .
\end{gathered}
\end{equation}
Suppose $5r_{\max}/6\ge C_1$, $N-Z-2r_{\max}>0$. Define
\[
\begin{aligned}
 M_0&=H_+/2-J,\qquad Q_0(d,r)=(12\{C_1+(Z-N+2r)d\}-3r)/7,\\
 N_2&=(M_0-Q_0(d_{\circ},r)/2-r)/(.5-d_{\circ})+.00002 .
\end{aligned}
\]
Suppose $N_2-.00001>0$, and write $Q_0=Q_0(d,r)$.
If for some integer $1\le k\le15$ we have
\begin{equation}\label{eq:newinvtests}
\begin{aligned}
 H_-/2+J-.075\cdot.25&>(.5+d)N_2,\\
 (.5-d)(N_2-.00001)+Q_0/2+r&>M_0,\\
 (C_1+Zd)/2-M_0/k+(1.5/k-1/24)Q_0+(1/k-1/8)r&>N_2d,\\
 (J+(Q_0+r)/2)/k&>N_2d .
\end{aligned}
\end{equation}
then $D\le M$ and
\begin{equation}\label{eq:newinvshort}
                  (11N-7B-w)d\ge5w-7G-17x .
\end{equation}
\end{auxlemma}

\begin{proof}
At fixed $b$ and higher tuple the first component has length
at most $A$. In \eqref{v4shift:cost} the length
$Q_1=Q-(Q-q)/2=(Q+q)/2$ gives $M=A-Q_1$.
Suppose $D>M$. As in Lemma~\ref{ex:11:tuples}, estimate all
the prime sums on the class before applying
\eqref{v4shift:inverse}. This gives
\[
\begin{aligned}
 P-G+L&\le v+g+A/6+5(D+Q_1)/6+(.5-d)z,\\
 g&\ge 7S/12-w/2-G+L+dz-Q/12-5q/12+h/6\\
  &\ge C_1+Zd-Q/12-q/4 ,
\end{aligned}
\]
since $h\ge q$.
When $q=r$, the upper bound for $g$ in
\eqref{eq:newinvgroup} now implies $Q\ge Q_0(d,r)$.
When $q>r=r_{\max}$, the assumptions on $r_{\max}$ imply
$Q_0(d,r)\le r$, so $Q\ge q$ suffices.

Before taking a power of the selected prime sum, restore
the primes omitted on account of $b$ alone. The error is
$O_x(U^{-x/2+o(1)})$ by Lemma~\ref{v4op:columns}.
The original coprimality conditions and all zeros at $u_*$
remain, so the coefficient sequence is common to the distinct
reduced parameters. Choose a multiple $n$ of $x$ with
$N_2-.00001<n<N_2$ and apply \eqref{v4op:counting} with
$\omega=nd$, without summing over $b$.

Since $N-Z-2r>0$, we have $Q_0(d_\circ,r)\le Q_0(d,r)$.
The first two inequalities of \eqref{eq:newinvtests} give
$j>(.5+d)n$ and $(.5-d)n>A+Q-R$, using
$A+Q-R\le M_0-Q/2-q$. For the two terms defining $h_k$
in Theorem~\ref{v4op:matrix}, use
\[
 A-R\le M_0-1.5Q-q,\qquad R-A/2\ge J+(Q+q)/2 .
\]
In particular
\[
 g/2-(A-R)/k
 \ge (C_1+Zd)/2-M_0/k+(1.5/k-1/24)Q+(1/k-1/8)q .
\]
For the third inequality, if $k>8$ and $q>r=r_{\max}$, use
$Q-Q_0\ge q-r$ to obtain
\[
 (1.5/k-1/24)(Q-Q_0)+(1/k-1/8)(q-r)
               \ge (2.5/k-1/6)(q-r)\ge0
\]
since $k\le15$. When $q=r$, only the sign of
$1.5/k-1/24$ is needed. For $k\le8$ both coefficients are
nonnegative. The last two inequalities therefore give
$\min\{g/2-(A-R)/k,(R-A/2)/k\}=g-h_k>nd$.
This excludes all three entries in the second maximum of
\eqref{v4op:counting}, proving $D\le M$.

For $D\le M$ use the short estimate in \eqref{eq:invtupleQRH}.
Indeed
\[
 f=(M-D)/2\le S/2-5w/4,\qquad z-f\ge B+w/4>0
\]
by $Q\ge w-v$. After the pointwise estimates on the class,
retain prime sums of total length $x\lfloor f/x\rfloor$.
With $b$ and the tuple fixed, \eqref{v4shift:product}
applies since $D+f\le M$ and $D+2f=M$. Its positive part contributes at
most $3x/2$ to the exponent, and the rounding contributes at
most $x/2$. Therefore
\[
\begin{aligned}
 P-G+L&\le v+g+A-M/4+D/4+z/2-d(B+w/4)+2x,\\
 g&\ge11Q/8+7v/2-w/2+L-G+d(B+w/4)-2x .
\end{aligned}
\]
Add four times the last bound to seven times $g\ge w-L-v$.
Using $L\le G+3x-dB$ yields
\[
 11g\ge 11Q/2+7v+5w-7G+(7B+w)d-17x .
\]
Comparing with $g\le Q/2+Nd$ proves \eqref{eq:newinvshort}.
\end{proof}

\subsection{The forward steps}
\label{ex:13:forward}

We now begin the proof of Lemma~\ref{lem:newinverse} by
contradiction. As in Lemma~\ref{ex:11:iterate}, two
pointwise estimates precede each transfer. We shall apply
Lemma~\ref{ex:13:criterion} at height $1$ to control the
length of the complementary divisor.

Suppose the exponent in Lemma~\ref{lem:newinverse} is exceeded
by a fixed positive amount along a sequence. Put
\[
 \tau=.16666,\quad a_*=\tau s,\quad b_*=s-2G_0-.000011-2a_*,
 \quad a=ix,\quad t=a_*-a .
\]
For the resulting polygon in $(s,\gamma)$ the vertices are
\[
 (.22497,.00044),\quad(.22497,.001150),\quad
 (.22670,.001150),\quad(.22954,.00044)
\]
Substitution in the affine expressions gives, throughout the polygon,
\[
\begin{gathered}
 0<G_0<.0039035,\quad .03749<a_*<.03826,\quad
 .14303<b_*<.146,\quad b_*-2G_0>.130,\\
 s/4-a_*/2-G_0>.03388,\quad 7s/12-a_*/2-G_0>.10901,\quad
 s-4G_0-.000012>.21107,\\
 a_*-2G_0>.029974,\qquad .89217+2\gamma+a_*<.93226,\\
                 2(.89217+2\gamma+a_*-b_*)<1.57787 .
\end{gathered}
\]

At $H=1$ let $i$ range from $i_0=a_0/x$ to
$i_*=\lfloor a_*/x\rfloor$. At $w=0$ we take $p=1$,
so the two moments coincide. If $a_0>0$, transfer prime
factors of total length $a_0$ by Lemma~\ref{v4tra:forward}.
The initial lower exponent exceeds both zero-frequency
exponents $1$ and $D_0+z_{\rm in}+a_0$ since
\[
 \begin{gathered}
 (z_0-s/2-2G_0)/2
 \ge (.22497-4\cdot.0039035-.000011)/2>.10,\\
 a_0\le a_*-.03749+.0112<.012,\qquad z_0-3a_0>0,\\
 .75s-z_0/2-G_0\ge.000005-x>0 .
 \end{gathered}
\]
The resulting squarefree ideal has length $w\le a_0$.
The remaining lengths satisfy $D\le D_0$ and $z\le z_0-3a_0$.
Subtracting the exterior exponent $w$ gives $P-G$ with
\[
 G=G_0-(a_0-w)/2-(D_0-D)/4-(z_0-3a_0-z)/2 .
\]
The same formula holds for $a_0=0$ without an initial transfer.

At step $i$ put $e_i=a-w$, $I_i=2x\sum_{i_0\le j<i}d_j$.
The first moment has lower exponent strictly greater than
$P-G$. As in the proof of Lemma~\ref{ex:11:iterate}, the
number of classes is $U^{o(1)}$ and the number of transfers
is fixed for each $x$, so this strict inequality persists
on the chosen subsequences. We maintain $e_i$ nondecreasing and
\[
\begin{gathered}
 D\le D_0,\quad w\le a,\quad z\le z_0-3a,\qquad
 G\le G_0-I_i-e_i/2-(D_0-D)/4,\\
 B-2G=z_0-s/2-2G_0-2a+2I_i
       \ge b_*-2G_0+2t+2I_i>.130 .
\end{gathered}
\]
These bounds hold initially by the formula for $G$ and
$z_0\ge1.5s-2G_0-.000011$.

At a given step take $\overline D=\max(D,D_0-.02)$.
Then $6w+2x\le1-\overline D<.25$, since
$s-6a_*=.00004s>2x$ and $s+.02<.25$.
If $z\le(1-\overline D)/2-w$, \eqref{v4tra:short} gives
upper exponent $1-w+2x<P-G$. Otherwise the exceptional
contribution is smaller than $P-G$. Indeed the count and
pointwise bounds in the proof of Lemma~\ref{v4tra:back} give
$1/4+.71(D+z)$, and
\[
 .5-.46D-.21z-w/2-G
 \ge .04+.145s-.00021+.13a-.0039035>0
\]
by $z\le1.5s+.001-3a$. Here the bound on the first norm
follows from the second by Cauchy--Schwarz.

On the remaining
class \eqref{v4tra:long} at $d=0$ gives
$P-G\le P+(\overline D-D)/4+3x$. If $D<\overline D$ then
$G_0\ge.005-3x$, a contradiction. With $D=\overline D$ we get
\[
 S<.25,\qquad G\ge-3x,\qquad B>.130-6x,\qquad
 z\ge s-4G_0-.000012>.21107,\qquad w/2+G<S/8 .
\]
For the lower bound on $z$, use $z=B+S/2-w$ and
$B\ge z_0-s/2-2G_0-2a-6x$, so
$z\ge1.5s-3a_*-4G_0-.00001-8x$.
Also $w/2+G\le .03826/2+.0039035<.22497/8$ and $D+z<2$.
We may therefore make the selection of
Section~\ref{ex:13:range}. Denote the resulting minimum by
$d=d_i$.

For $i<i_*$ estimate two prime sums on this class before
enlargement. Their squared product has upper exponent
$(1-2d_i)x$. Transfer a third prime by \eqref{v4tra:for},
which is possible since $z>.21107$. Including the two
pointwise estimates, the zero frequencies have upper
exponents $1-w+x$ and $D+z+w$. Both are excluded by
$B-2G>.130$ and
\[
 .75S-z/2-1.5w-G\ge .75s-z_0/2-G_0>0 .
\]
If $y=w'-w\in\{0,x\}$ is the additional length in the
squarefree ideal, then $D'\le D$, $z'\le z-3x$ and
\[
\begin{aligned}
 G'&=G-2xd_i-(x-y)/2-(D-D')/4-(z-3x-z')/2,\\
 e_{i+1}&=e_i+x-y,\qquad B'-2G'=B-2G+4xd_i-2x .
\end{aligned}
\]
This proves the induction.

\paragraph{Bounding the complementary divisor.}
Let $c$ be the length of the complementary divisor of
$p/(p,b)$ in $u_2u_3u_4u_5$. Indeed $p/(p,b)$ has length at
least $w-v$ and its square divides $u_*$. Its complementary
divisor was included in the partition by norm dyads. Put
\[
 \delta=G-dB,\qquad \lambda=\delta-L+10x\ge7x,\qquad
 W_\alpha=w-2v+2\alpha\lambda .
\]
Here $\lambda\ge7x$ follows from \eqref{eq:invclassQRH}.
We shall use the following parameters in
Lemma~\ref{ex:13:criterion}.
\[
\begin{gathered}
 H_-=H_+=1,\qquad J=.03388,\qquad N=.93226,\qquad C_1=.10901,\\
 Z=.21107,\qquad r_{\max}=.135,\qquad d_{\circ}=.0200,\qquad k=7 .
\end{gathered}
\]
Write $r=\min(q,r_{\max})$, $J_a=11/204-\gamma-a/2$ and
$N_1=.89217+2\gamma+a-2r$.

\begin{auxlemma}[The complementary divisor in the forward transfers]
\leavevmode\label{ex:13:divisor}
\resultmark{Lemma}{The complementary divisor in the forward transfers}
At each forward step with $d\le d_\circ$ one has
\[
 \begin{gathered}
  R\ge .5+J_a-v-Q/2,\qquad g\le Q/2+N_1d,\qquad D\le M,\\
  Q+4v<.048,\qquad c+3v<.0259-3w/7 .
 \end{gathered}
\]
Moreover $H'=1-6v>.9279$, $0<S'=S-6v\le.30H'$ and
\[
 8c+2x<S',\qquad 6c+2W_\alpha<S',\qquad
 3.5c+2.5W_\alpha+2x<S',
\]
for every $1\le\alpha\le7/4$.
\end{auxlemma}

\begin{proof}
For \eqref{eq:newinvgroup} use $J_a\ge J$.
Then $S/4-w/2-G\ge J_a$, so $j\ge .5+J_a-v$.
On the selected class retain prime sums of total length
$t_1=\min(z,x\lfloor S/x\rfloor)$, bounding the squared
product of the others by $U^{(z-t_1)/2+o(1)}$.
The retained product has length $n'=D+t_1$ with
$.95<n'\le1$ by $D>.75$ and $z>.21107$.
The corresponding $\mathcal M_2$ has lower exponent at least
$.5+J_a+n'/2$. Equations~\eqref{v4op:project} and
\eqref{v4op:full} allow the fixed coprimality conditions
and all repeated factors and give
\[
 .5+J_a-v+n'/2
 \le\max\{n',A+2Q,n'/2+R+Q/2\}.
\]
The left side exceeds $n'$ since $n'\le1$ and $J_a>v$.
It exceeds $A+2Q\le1-6v$ by $.5+J_a+.95/2>1$.
Thus $R\ge .5+J_a-v-Q/2$.

Choose a multiple $N_1-.00001<n<N_1$ of $x$. We have
$N_1-.00001\ge.89217-.270-.00001>0$ and $N_1\le N-t-2r$.
If $g>Q/2+N_1d$, then
\[
 j+(.5-d)n>R+Q/2+n/2\ge .5+J_a-v+n/2>\max\{n,A+2Q\}.
\]
Indeed $n\le .93226$, $A+2Q\le1-6v-r$, and
\[
 .5+J_a+(N_1-.00001)/2+r
 =.5+11/204+(.89217-.00001)/2>1 .
\]
This contradicts the first inequality of \eqref{v4op:counting}
applied to the prime sum restored as in
Lemma~\ref{v4op:columns}.
The other bounds in \eqref{eq:newinvgroup} follow from the
vertex inequalities and $S\ge s$.

For \eqref{eq:newinvtests} take $d=0,.0200$ and $r=0,.135$.
Indeed $5\cdot.135/6>C_1$, $N-Z-2\cdot.135>0$, and each
difference is affine in each variable separately. At the
four corners compute $Q_0(d,r)$, then use $Q_0(.0200,r)$
for $N_2$ and $Q_0(d,r)$ in the inequalities. We get
$N_2-.00001>.57$, and the four differences in order have
minima
\[
 \frac{164617}{1680000},\qquad
 \frac{3}{625000},\qquad
 \frac{1784177}{2940000000},\qquad
 \frac{1111307}{2940000000}.
\]
By Lemma~\ref{ex:13:criterion}, $D\le M$ whenever
$d\le d_{\circ}$. In this range \eqref{eq:invtupleQRH}
and \eqref{eq:newinvgroup} give
\[
\begin{aligned}
 7(Q+4v)/8&\le w/2+G+Nd+2x,\qquad Q+4v<.048,\\
 c+3v&\le Q+4v-w\\
 &\le(8/7)(.0039035+.93226\cdot.0200+2x)-3w/7<.0259-3w/7 .
\end{aligned}
\]

For the inequality involving $c$ we used $c\le Q-w+v$.
For $1\le\alpha\le7/4$ we have $W_\alpha\le w-2v+3.5(.0039035+10x)$.
Hence $H'=1-6v>.9279$ by $4v<.048$ and
$0<S'=S-6v\le.30H'$ by $6v<.072<s$ and $S<.25$.
In the three expressions involving $c,W_\alpha$ substitute
the upper bounds $.0259-3w/7-3v$ and
$w-2v+3.5(.0039035+10x)$, respectively.
After adding $6v$ to each left side, the three expressions
are bounded above by
\[
\begin{gathered}
 8\cdot.0259+2x,\qquad 6\cdot.0259+7(.0039035+10x),\\
 3.5\cdot.0259+.03826+8.75(.0039035+10x)+2x ,
\end{gathered}
\]
all below $.22497\le s\le S$.
\end{proof}

\subsection{The choice of the square divisor}
\label{ex:13:square}

The comparison of Lemma~\ref{ex:11:squares} fixed the
remaining square divisor. By keeping the sum over this
divisor in Lemma~\ref{v4sqa:partial} we can reduce the
coefficient of $\delta$. We give a form that applies to both
the forward transfers and the return.

\begin{auxlemma}[Averaging over the remaining squares]\leavevmode\label{ex:13:compare}
\resultmark{Lemma}{Averaging over the remaining squares}
Use a class as in Section~\ref{ex:13:range} and the definitions
of $c,\delta,\lambda,W_\alpha$ preceding Lemma~\ref{ex:13:divisor}.
For $1\le\alpha\le11/8$ and a number $N'$ suppose that
\[
 \begin{gathered}
  0\le d\le.0200,\quad g\le Q/2+N'd,\quad H'=H-6v>.76,\quad
  0<S'=S-6v\le.30H',\\
  8c+2x<S',\qquad 6c+2W_\alpha<S',\qquad
  3.5c+2.5W_\alpha+2x<S'.
 \end{gathered}
\]
Then
\begin{equation}\label{eq:newinvlabel}
 w/2\le \alpha\delta+N'd+10\alpha x
\end{equation}
if $\alpha(8/11+2d)\ge1$, or if $\alpha=1$ and
$6W_1\le S-6v$.
\end{auxlemma}

\begin{proof}
If $Q>W_\alpha$, begin with the complementary divisor. Take
$Y=c$ when $c\ge W_\alpha$. Otherwise append single primes
of $p/(p,b)$ until $W_\alpha-x\le Y\le W_\alpha$, possible
since the available primes have total length $Q-c>W_\alpha-c$.
The square of the resulting squarefree ideal divides $u_*$.
At fixed $b,u_*$ the original pairs have divisor multiplicity.

Apply Lemma~\ref{v4sqa:partial} at height $H'$ with this
squarefree ideal. The three assumed inequalities give
$6c\le S'-2Y$ and $3.5c\le S'-2.5Y-2x$, also when $Y=c$.
For $T'=S'/2-Y$ we have
\[
 z-T'=B+3v+Y-w\ge B+v+2\alpha\lambda-x>B
\]
by $Y\ge W_\alpha-x$ and $\lambda\ge7x$. Put
$C_Y=(6Y-S')_+/44$. This is zero when $Y=c$ and also
in the stated case $\alpha=1$ with $6W_1\le S-6v$.
In all cases
\[
 C_Y\le3\alpha\lambda/11 ,
\]
since for $Y\le W_\alpha$ we have
$6Y-S'\le12\alpha\lambda-6v$ by $6w\le S$.

As in Lemma~\ref{v4sqa:partial}, keep the sum over the
remaining squarefree ideals in the estimate for their squares.
Bound the excess prime factors on the selected class before
enlarging the sum over twists. Keep the additional
coprimality condition at $b$. Counting all $b$ by $U^{v+o(1)}$
and retaining $d(z-T')$ in \eqref{v4sqa:return} gives
\[
\begin{aligned}
 P-G+L&\le v+H'-Y+(.5-d)(z-T')+C_Y+4x\\
      &=P-3.5v-(Y-w)/2-d(B+3v+Y-w)+C_Y+4x .
\end{aligned}
\]
Consequently
\[
\begin{aligned}
 \delta-L
 &\ge 3.5v+(Y-w)/2+d(3v+Y-w)-C_Y-4x\\
 &\ge (2.5+d)v+\alpha(1+2d)\lambda-C_Y-(4.5+d)x\\
 &\ge \lambda-(4.5+d)x>\lambda-10x .
\end{aligned}
\]
The last line uses either $\alpha(8/11+2d)\ge1$ or $C_Y=0$.
This contradicts the definition of $\lambda$. Thus $Q\le W_\alpha$.
In $w-L-v\le g\le Q/2+N'd$ use this bound and
$(1-\alpha)L\le0$ to obtain \eqref{eq:newinvlabel}.
\end{proof}

At a forward step with $d\le d_\circ=.0200$, take
$N'=.89217+2\gamma+a$. Lemma~\ref{ex:13:divisor} verifies
the hypotheses of Lemma~\ref{ex:13:compare}, since
$N_1=N'-2r\le N'$. Hence \eqref{eq:newinvlabel} holds
with $\alpha=11/8$ throughout this range. For
$.0193\le d\le.0200$ we may also take $\alpha=1.306$, since
\[
             1.306(8/11+2\cdot.0193)-1=6319/27500000 .
\]

\subsection{Summing over the forward transfers}
\label{ex:13:integral}

The partial sums $I_i$ in Section~\ref{ex:13:forward} determine
the exponent at which the return can begin. We use
Lemma~\ref{ex:13:compare} with $\alpha=11/8$ and, away from
the last steps, with $\alpha=1$. The smaller coefficient
$1.306$ will be used in Section~\ref{ex:13:turn}.

Put $p_0=.029974$, $K=1.57787$, $I_*=.0005952$ and
$\sigma=(.22670-s)_+$. For $0\le u\le p_0$ set
\[
\begin{aligned}
 F_3(u)&=(36p_0^2u-48p_0u^2+56u^3/3)/K^3,\\
 \Psi_3(u)&=(36p_0^2u^2-32p_0u^3+28u^4/3)/K^3,\\
 F(u)&=u/K+(6p_0u-4u^2)/K^2+F_3(u),\\
 \Psi(u)&=u^2/K+(6p_0u^2-8u^3/3)/K^2+\Psi_3(u) .
\end{aligned}
\]
We have $F_3,\Psi_3\ge0$. Indeed
$36p_0^2-48p_0u+56u^2/3$ is decreasing and positive at $p_0$.
Also $K^3F''(u)\le-8K+16p_0<0$, so checking the two endpoints
gives $0<F'<1$, $F(p_0)<.0200$ and $\Psi'=2F<.041$.
At $t=p_0-u$ the cubic and quartic terms give the identity
\begin{equation}\label{eq:newinvprofileidentity}
 u+2\Psi(u)-(K-6t)F(u)=2\Psi_3(u)+6tF_3(u)\ge0 .
\end{equation}
Set $R_0=\Psi(p_0-.03749+.0112)$, $u_i=(p_0-t)_+$.
Let $n_i$ count the earlier steps with $t_j=a_*-jx<.00161$.
Thus $xn_i\le.00161$.

\begin{auxlemma}[A lower bound for the sum of the prime exponents]
\leavevmode\label{ex:13:sumi}
\resultmark{Lemma}{A lower bound for the sum of the prime exponents}
At every step $i_0\le i\le i_*$ in
Section~\ref{ex:13:forward},
\begin{equation}\label{eq:newinvprofile}
 I_i\ge\Psi(u_i)-(1+4a)R_0-.1ae_i-35ax-.00090xn_i .
\end{equation}
If $d\le d_\circ$, then also
\[
 \delta\le.000513+.18t-.48e_i-.1\sigma .
\]
\end{auxlemma}

\begin{proof}
Since $a_0\le a_*-.03749+.0112$, we have
$u_{i_0}\le p_0-.03749+.0112$. Thus \eqref{eq:newinvprofile}
holds with $I_{i_0}=0$.
Assuming \eqref{eq:newinvprofile} at step $i$, use
\[
 \Psi(p_0)-(1+4\cdot.03826)R_0-.00090\cdot.00161>I_*+9\cdot10^{-8}
\]
to get
\[
 I_i\ge I_*-.041t-.004e_i-2x .
\]
Indeed $\Psi(p_0)-\Psi(u_i)\le .041t$, $.1a<.004$
and $35a<2$. For $0\le y\le.0200$, expand
$G-yB=(1-2y)G-y(B-2G)$. The maintained bounds at step $i$
and $1/2-y\ge.479$ give
\[
\begin{aligned}
 G-yB&\le G_0-I_i-.479e_i-y(b_*+2t)\\
     &\le G_0-I_*+.041t-.475e_i-b_*y+2x .
\end{aligned}
\]

Suppose $d\le d_{\circ}$. We record the implication for both
triples $(\alpha,N',\Delta_\alpha)$ in the table below. Assume
that at this step
\[
 w/2\le\alpha\delta+N'd+10\alpha x .
\]
With $y=d$ in the preceding estimate and $w=a_*-t-e_i$,
elimination of $d$ gives
\begin{equation}\label{eq:newinvdelta}
\begin{aligned}
 (N'-\alpha b_*)\delta
 &\le N'(G_0-I_*)-a_*b_*/2+(.041N'+b_*/2)t\\
 &\quad +(b_*/2-.475N')e_i+(2N'+10\alpha b_*)x,\\
 \delta&\le\Delta_\alpha+.18t-.48e_i-.1\sigma .
\end{aligned}
\end{equation}
To verify the second inequality put
\[
 D_\alpha=N'(G_0-I_*)-a_*b_*/2+(2N'+10\alpha b_*)10^{-10}
                     -(N'-\alpha b_*)\Delta_\alpha .
\]
The last column gives strict upper bounds at
$(s,\gamma)=(.22670,.001150)$ by substitution.
\[
\begin{array}{ccc|c}
 \alpha&N'&\Delta_\alpha&D_\alpha(.22670,.001150)\\ \hline
 11/8&.93226&.000513&<-4.40\cdot10^{-7}\\
 1.306&.929&.000494&<-5.31\cdot10^{-7}
\end{array}
\]
In both cases $N'-\alpha b_*>.731$. At $b=.14303,.146$
and hence at $b=b_*$ we have
\[
 .041N'+b/2<.18(N'-\alpha b),\qquad
 b/2-.475N'<-.48(N'-\alpha b).
\]
The derivative of $D_\alpha$ in $\gamma$ at fixed $s$ is
$N'+a_*-2\alpha\Delta_\alpha-20\alpha\cdot10^{-10}>0$.
Along $\gamma=.001150$ its derivative in $s$ is at least
\[
 N'/4-\{\tau\cdot.146+.03826(.5-2\tau)\}/2>.1N' .
\]
Along $s+4\gamma=.23130$ the derivative is
\[
 -\tau b_*/2-(a_*/2-\alpha\Delta_\alpha-10\alpha\cdot10^{-10})
                    (1-2\tau)<0 .
\]
Thus $D_\alpha\le-.1N'\sigma$, proving the second inequality
in \eqref{eq:newinvdelta}.

For the induction we use only the first triple.
Lemma~\ref{ex:13:compare} gives the required inequality for
$w/2$ since $.89217+2\gamma+a\le N=.93226$.
When $t\ge.00161$ apply \eqref{eq:newinvdelta} with $\alpha=11/8$.
It gives $2\lambda\le 2(.000513+.18t+10x)\le t$.
Thus $W_1\le w-2v+t\le a_*-2v$, so $6W_1\le S-6v$.
We use \eqref{eq:newinvlabel} at $\alpha=1$.
When $t<.00161$ use $\alpha=11/8$ and $\delta<.000805$.
In the doubled inequality the additional term is at most
$.75\cdot.000805+7.5x$.
Let $\eta_i$ be $1$ if $t<.00161$ and $0$ otherwise.
Using the first bound on $G-dB$ with $I_i$ retained and
$w=a-e_i$, we obtain
\[
\begin{aligned}
 2(.89217+2\gamma+a_*-b_*-3t)d
 &\ge a-2G_0+2I_i-.042e_i-20x\\
 &\quad-\eta_i(.75\cdot.000805+7.5x).
\end{aligned}
\]
For $u=u_i>0$ we have $a-2G_0\ge u$, $\Psi(u)\ge u^2/K$
and $xn_i\le.00161\eta_i$. Consequently \eqref{eq:newinvprofile}
implies
\[
\begin{aligned}
 (K-6t)d\ge{}&u+2\Psi(u)-2(1+4a)R_0\\
 &-(.042+.2a)e_i-(20+70a)x\\
 &-\eta_i(.75\cdot.000805+7.5x+2\cdot.00090\cdot.00161).
\end{aligned}
\]

Apply \eqref{eq:newinvprofileidentity} to the positive terms
and use $K-6t\ge K-6p_0>1.39$ for the others. Since
\[
 .75\cdot.000805+7.5x+2\cdot.00090\cdot.00161<1.39\cdot.00045,
\]
we get
\[
 d_i\ge F(u_i)-2R_0-.05e_i-17x-.00045\eta_i .
\]
This also holds for $u_i=0$ or $d_i>d_{\circ}$. Since
$0\le u_{i+1}-u_i\le x$ and $F'\le1$,
\[
 \Psi(u_{i+1})-\Psi(u_i)\le2xF(u_i)+x^2 .
\]
For $i<i_*$ this inequality together with
$e_{i+1}\ge e_i$ proves \eqref{eq:newinvprofile} at $i+1$.
Indeed $I_{i+1}-I_i=2xd_i$, $n_{i+1}-n_i=\eta_i$, and
the error $2x\cdot17x+x^2$ equals $35x^2$.
\end{proof}

\subsection{The change of direction}
\label{ex:13:turn}

At the last forward step we apply the two estimates of
Section~\ref{v4op:section} to the same class of pairs. First
we shorten the product to bound $R$ from below. Then we
take a power of a prime sum to bound $g$ from above.
These bounds allow the use of the second triple in the proof
of Lemma~\ref{ex:13:sumi}.

At $i=i_*$ we have $0\le t<x$. Write $e_{\rm t}=e_{i_*}$.
If $d\le d_{\circ}$, use $\alpha=11/8$ in
\eqref{eq:newinvlabel} and \eqref{eq:newinvdelta}. Since
$w=a_*-t-e_{\rm t}$, we obtain
\[
\begin{aligned}
 Nd&\ge w/2-1.375\delta-13.75x\\
   &\ge .03749/2-x/2-1.375(.000513+.18x)-13.75x+.16e_{\rm t}\\
   &>.0193N .
\end{aligned}
\]
\paragraph{The two estimates on the selected class.}
Continue to assume $d\le d_\circ$, so that $.0193<d\le.0200$.
The inequalities in Section~\ref{ex:13:forward} imply
\[
 \begin{aligned}
 G&\ge dB-3x>.0193(.130-6x)-3x>.0025,\\
 S&\le s+4(G_0-G),\qquad B-2G\ge s-4G_0-.000011-2a .
 \end{aligned}
\]
Since $3a\le s/2$ and $w\le a$, we get
\[
 \begin{aligned}
 D+z&=1-S/2-w+B\\
    &\ge 1+s/2-3a-6G_0+4G-.000011>N+.054 .
 \end{aligned}
\]
Retain prime sums of total length
\[
 t_1=x\left\lfloor\frac{N-D}{x}\right\rfloor,\qquad
 n'=D+t_1\in(N-x,N].
\]
We have $0<t_1<z$ since $D\le1-s\le.77503$.
On the class selected in Section~\ref{ex:13:range}, each
squared prime sum is at most $U^{(.5-d)x+o(1)}$. Apply
this bound to the discarded factors before summing over twists.
The second moment of the remaining product on this class
has lower exponent at least
\[
 \begin{aligned}
 P-G+L-(.5-d)(z-t_1)
 &=.5+n'/2+S/4-w/2-G+L+d(z-t_1)\\
 &\ge .5+n'/2+J_a+I_i+e_i+.054d\\
 &>.5+n'/2+J_a+.00163 .
 \end{aligned}
\]
Indeed, by the bound for $G$ and the estimate for $I_i$ in
the proof of Lemma~\ref{ex:13:sumi},
\[
 \begin{aligned}
 S/4-w/2-G&\ge J_a+I_i+e_i+(D_0-D)/2,\\
 I_i+e_i&\ge I_*-2.041x,\qquad
 I_*-2.041x+.054\cdot.0193>.00163 .
 \end{aligned}
\]

Apply \eqref{v4op:project} and \eqref{v4op:full} at length $n'$,
keeping the coprimality conditions at each fixed sixth root.
After subtracting $v$, the lower exponent exceeds both $n'$
and $A+2Q\le1-6v$, since
\[
 v<.01875<J_a,\qquad .5+.03388+(N-x)/2>1.
\]
It follows that
\[
                     R\ge.5+J_a+.00163-v-Q/2 .
\]

Choose one prime sum attaining $d$ on the same class and put
\[
             N'_1=.89217+2\gamma+a-.00326\le.929 .
\]
For a multiple $n$ of $x$ in $(N'_1-.00001,N'_1)$, apply
Lemma~\ref{v4op:columns} to the power $n/x$ of this sum.
As in Lemma~\ref{ex:13:divisor}, restore the primes omitted
on account of the sixth root alone. We count distinct reduced
parameters, so there is no further factor $U^v$.
If $g>Q/2+N'_1d$, then
\[
 \begin{aligned}
 j+(.5-d)n&>R+Q/2+n/2\\
 &\ge.5+J_a+.00163-v+n/2>\max\{n,A+2Q\}.
 \end{aligned}
\]
Here $n<.929$, $J_a>v$ and
\[
 .5+J_a+.00163+(N'_1-.00001)/2
 =.5+11/204+(.89217-.00001)/2>1 .
\]
This contradicts the first inequality of \eqref{v4op:counting}.
Consequently $g\le Q/2+.929d$.

All the length inequalities of Lemma~\ref{ex:13:divisor}
remain in force. Apply Lemma~\ref{ex:13:compare} with
$N'=.929$ and $\alpha=1.306$, using
$1.306(8/11+2d)>1$. Its conclusion gives the hypothesis for
the second triple in \eqref{eq:newinvdelta}. Hence
\[
             \delta\le.000494+.18t-.48e_{\rm t}-.1\sigma .
\]

\paragraph{Shortening the product for the return.}
For either range of $d$ we now use the original product
at $i=i_*$ on the selected class.
Put $T=S/2-w$ and take
\[
 z_{\rm turn}=x\left\lceil(T+.00104)/x\right\rceil,\qquad
 B_{\rm turn}=z_{\rm turn}-T\in[.00104,.00104+x].
\]
This is possible since $B>.130-6x$. On the selected
nonexceptional class bound the excess prime sums using
$\widehat d=\min(d,d_{\circ})$.

The first moment of the
shortened product on the same class has lower exponent
strictly greater than
\[
\begin{gathered}
 P_{\rm turn}-G_{\rm turn},\qquad P_{\rm turn}=1-w+B_{\rm turn}/2,\\
 G_{\rm turn}=G-\widehat d(B-B_{\rm turn}) .
\end{gathered}
\]
Each retained prime sum has squared modulus at most
$U^{x/2+o(1)}$ there. Since $6w+2x\le S<.25$ and
$B_{\rm turn}>0$, \eqref{v4tra:long} with $d=0$ on
this restricted sum gives
\[
 P_{\rm turn}-G_{\rm turn}\le P_{\rm turn}+3x,\qquad
 G_{\rm turn}\ge-3x .
\]

Only now enlarge the positive sum for the next selection.
For $d\le d_{\circ}$ the strengthened estimate gives
\[
\begin{aligned}
 G_{\rm turn}
    &\le \delta+d_{\circ}(.00104+x)\\
    &\le .000494+.18x-.48e_{\rm t}-.1\sigma+.0200(.00104+x)\\
    &<.000515-.475e_{\rm t}-.1\sigma .
\end{aligned}
\]
For $d>d_{\circ}$ the same bound follows by taking
$y=d_{\circ}$ in the estimate for $G-yB$. Indeed
$G_0\le.0039035-\sigma/4$ by the two upper bounds on $\gamma$,
so
\[
 \begin{aligned}
 G_{\rm turn}&\le .0039035-\sigma/4-I_*+.041x-.475e_{\rm t}
                      -(.14303-.00104-x)d_{\circ}+2x\\
 &<.000469-.475e_{\rm t}-.1\sigma .
 \end{aligned}
\]
Put $W=.03778$, $W_-=.03669$.
At the beginning of the return, the length $w_0=a_*-t-e_{\rm t}$ of $p$ satisfies
\begin{equation}\label{eq:newinvturn}
\begin{gathered}
 W_-<W-x-(.000515+3x)/.475<w_0<.03826,\\
 -3x\le G_{\rm turn}\le.000515-.475e_{\rm t}-.1\sigma .
\end{gathered}
\end{equation}
In fact $a_*\ge\tau\cdot.22670-\tau\sigma>W-\tau\sigma$
and $.475\tau<.1$. Thus
$(W-w_0)_+\le e_{\rm t}+\tau\sigma+x$.

\paragraph{The successive removals.}
Apply Lemma~\ref{ex:13:step} until $w\in[.00278,.00278+x)$,
decreasing $w$ by $x$ at a step. Throughout, including the
stopping height, we have
\[
\begin{gathered}
 H=1-6(w_0-w)>.78712,\qquad S-6w\ge s-6w_0\ge.00004s>2x,\\
 B\le.00104+x,\quad G\le.000515,\quad
 B-2G\ge.00104-2\cdot.000515=.000010 .
\end{gathered}
\]
In particular \eqref{eq:newinvorig} holds since $S/2-w\ge2w$.
Indeed $D$ cannot increase, $B$ and $G$ cannot increase under
\eqref{eq:newinvstep}, and $B-2G$ cannot decrease. To justify
each step, first check that the class selection applies and
there are at least two prime sums.

At each height use $\overline D=\max(D,D_0-.02)\le D_0$.
In particular
\[
 6w+2x\le H-\overline D
 \le s+.02-(1-H)\le(s+.02)H<.25H ,
\]
using $H=1-6(w_0-w)$ for the first inequality.
If $z\le(H-\overline D)/2-w$, \eqref{v4tra:short} gives
upper exponent $H-w+2x$, contradicting
$P-G\ge H-w+.000005$. Thus $z>(H-\overline D)/2-w$.

The exceptional exponent $H/4+.71(D+z)$ is smaller than $P-G$,
since $z$ is nonincreasing from the turn and
\[
 H/2-.46D-.21z-w/2-G
 \ge .04H+.46\cdot6w-.21(.25/2+.00104+x)-w/2-G>0 .
\]
After this exclusion, \eqref{v4tra:long} with $d=0$
gives $P-G\le P+(\overline D-D)/4+3x$.
By both recurrences and the pointwise removals,
$G\le G_0-(D_0-D)/4$, so again $\overline D>D$ is impossible.
Consequently
\[
 S<.25H,\quad G\ge-3x,\quad B\ge.000010-6x>0,\quad
 z\ge2w,\quad w/2+G<S/8 .
\]
In particular $D+z<2$, since $D\le H\le1$ and
$z\le.25/2+.00104+x$. This verifies the assumptions in
Section~\ref{ex:13:range} and the availability of two prime
factors for the next step. The induction begins with the
enlarged sum at $w=w_0$. At each step the triangle
inequality over $U^{o(1)}$ classes preserves the strict
lower bound needed in Lemma~\ref{ex:13:step}.

\begin{auxlemma}[The sixth power during the return]\leavevmode\label{ex:13:root}
\resultmark{Lemma}{The sixth power during the return}
At any height reached by the return, the selected class
retaining the lower exponent for $\mathcal M_1$ satisfies
\begin{equation}\label{eq:newinvroot}
              L+3v\le G+4x,\qquad g\ge w-G-4x .
\end{equation}
\end{auxlemma}

\begin{proof}
Fix $b$. In a fixed order on primes choose a divisor of
$p/(p,b)$ of length $Y=x\lfloor (w-v)_+/x\rfloor$.
The quotient has length at least $w-v$ and all its prime factors
have length $x$ in the limit. Hence it contains the required
number of primes, also for sequences of lengths as in the lemma
by taking a subsequence of fixed counts. The square of this
divisor divides $u_*$.

At $H'=H-6v$, $S'=S-6v$ we have
$0<S'\le.30H'$ by $v<.075S$ and $S<.25H$. If $w\ge v$, then
$S'-6Y\ge S-6w\ge2x$. Otherwise $Y=0$ and
$S'\ge.55S\ge.55\cdot6\cdot.00278>2x$. In both cases
\[
 z-S'/2+Y=B+3v+Y-w\ge B-x>0 .
\]
For fixed $b,u_*$ the original pairs have divisor multiplicity.
Use \eqref{v4tra:long} for the second moment on this class
with the chosen divisor, preserving the coprimality condition
at $b$. Summing over at most $U^{v+o(1)}$ choices of $b$ gives
\[
\begin{aligned}
 P-G+L&\le v+H'-Y+(.5-d)(B+3v+Y-w)+3x\\
 &\le P-3.5v-(Y-w)/2+3x\le P-3v+4x .
\end{aligned}
\]
This proves the first bound of \eqref{eq:newinvroot}, and the
second follows from $g\ge w-L-v$.
\end{proof}

\subsection{Lower bounds for the exponents of the prime sums}
\label{ex:13:intervals}

We partition the possible lengths of $p$ into intervals.
On each interval Lemma~\ref{ex:13:root} bounds $v$, and the
exponents already obtained on the preceding intervals bound
$G$ by \eqref{eq:newinvstep}. We use both bounds in estimating
the number of higher tuples at the current step.

Take $X=10^{-10}$, $\Delta=.00005$ and
\[
 l_i=W-(i+1)\Delta,\qquad I_i^{\rm ret}=(l_i,l_i+\Delta],
 \qquad 0\le i<700 .
\]
Thus $l_{699}=.00278$. Reading from left to right on each
line, the following integers are $m_0,\ldots,m_{35}$.
\[
\begin{array}{rrrrrr}
 19529&18792&17857&16960&16079&15215\\
 14368&13539&12728&11937&11165&10414\\
 9685&8978&8293&7632&6995&6382\\
 5795&5233&4697&4189&3707&3253\\
 2828&2431&2063&1724&1415&1125\\
 868&633&436&280&159&72
\end{array}
\]
For $i=20j+r$, $0\le r<20$, define
\[
 d_i^*=10^{-6}
       \left\lfloor\frac{(20-r)m_j+rm_{j+1}}{20}\right\rfloor ,
 \qquad T_i=2\sum_{h<i}(\Delta-2X)d_h^*,
 \qquad G_i=\max(0,.000515+X-T_i).
\]
We prove inductively in order of increasing $i$ that $d>d_i^*$
at every step with $w\in I_i^{\rm ret}$. For $w>W$ use $d\ge0$.

Suppose we have reached $w\in I_i^{\rm ret}$. For any $h<i$,
the number of steps in $I_h^{\rm ret}$ already taken, times $x$,
is at least
\[
                  |I_h^{\rm ret}\cap(w,w_0]|-2x ,
\]
including the case of an empty intersection. Indeed the successive
values of $w$ are spaced by $x$. The omitted lengths from
the upper ends of these intervals total at most $(W-w_0)_+$.
Thus \eqref{eq:newinvstep}, \eqref{eq:newinvturn} and
$0<d_h^*<.0200$ give
\begin{equation}\label{eq:newinvbudget}
 G\le .000515-.475e_{\rm t}-.1\sigma-T_i
               +.04(e_{\rm t}+\tau\sigma+x)\le G_i .
\end{equation}
This includes the case where $w_0$ lies below several
initial intervals.

In the current interval set $l=l_i$, $d_{\circ}=d_i^*$ and
\[
\begin{gathered}
 H_- =1-6(.03826-.00278)=.78712,\qquad
 H_+=\min\{1,1-6(W_--l-\Delta)\},\\
 J=\frac{(1-4d_{\circ})l-G_i-.00002d_{\circ}}{1-2d_{\circ}},
 \qquad C_1=3l-G_i,\qquad Z=2l,\\
 V_0=(G_i+4X)/3,\qquad M_0=H_+/2-J,\qquad N=2M_0+.00002 .
\end{gathered}
\]
By \eqref{eq:newinvturn} and \eqref{eq:newinvroot},
$H_-\le H\le H_+$ and $v\le V_0$. We shall use
\begin{equation}\label{eq:newinvlengths}
\begin{gathered}
 0<d_{\circ}<.0200,\quad
 \max\{.002,V_0+X\}<J<l,\quad 2l>.00104+X+.00002,\\
 H_--6V_0>.76,\qquad H_-/2>J,\qquad N-Z>.8M_0 .
\end{gathered}
\end{equation}
These follow by substitution. In particular
$J\ge.92\cdot.00278-.000515-X-.00002\cdot.0200>.002$.

\paragraph{Extending the product of prime sums.}
To exclude the shorter inverse range we use the quantities
\[
 c_0=\max\{0,(8/7)(G_i+Nd_{\circ}+2X)-3l/7\},\qquad
 W_0=l+\Delta+(11/4)(G_i+10X).
\]

\begin{auxlemma}[The two multiplicities during the return]
\leavevmode\label{ex:13:extend}
\resultmark{Lemma}{The two multiplicities during the return}
At a step with $w\in I_i^{\rm ret}$ assume $G\le G_i$,
$d\le d_\circ=d_i^*$ and \eqref{eq:newinvlengths}.
Then the class of Lemma~\ref{ex:13:root} satisfies
\[
 \begin{gathered}
  R\ge H/2+J-v-Q/2,\qquad 2.5q\le H/2-J,\\
  g\le Q/2+(N-2q)d .
 \end{gathered}
\]
If \eqref{eq:newinvshorttests} below holds, then $D>M$.
\end{auxlemma}

\begin{proof}
In the first application of \eqref{v4op:full} it suffices to
exceed $n'$ and $A+2Q$.
We choose the length $n'$ close to $H-2J$ to limit the
number of further copies of the prime sum attaining $d$.
Put
\[
 n'=D+z+x\left\lfloor\frac{H-2J+.00002-D-z}{x}\right\rfloor .
\]

By \eqref{eq:newinvlengths},
$H-D-z=S/2+w-B\ge4w-.00104-x>2J$.
Append copies of the prime sum attaining $d$ until the
product has length $n'$. The exponent of its squared
modulus per copy is exactly $(.5-d)x$ on the class,
by the common magnitude dyad and $d<1/2$.
Preserve all the coprimality conditions at the fixed sixth
root. Apply \eqref{v4op:class} to these pairs. Accounting
for the $U^{v+o(1)}$ possible $b$ in \eqref{v4op:project}
gives the lower bound
\[
\begin{aligned}
 &P-G+L+(.5-d)(n'-D-z)-v\\
 &\quad\ge H/2+n'/2+S/4-w/2-G-v-d(S/2+w-2J+.00002)\\
 &\quad\ge H/2+n'/2+J-v .
\end{aligned}
\]

Indeed $S\ge6w$, $w\ge l$ and
\[
 (1-4d_{\circ})l-G_i+2d_{\circ}J-.00002d_{\circ}=J .
\]
Now $H-2J+.00001<n'\le H$ and $J>v$, so the lower
bound exceeds both $n'$ and $A+2Q\le H-6v$. Hence
\begin{equation}\label{eq:newinvextend}
\begin{gathered}
 R\ge H/2+J-v-Q/2,\\
 A-R\le H/2-J-1.5Q-q,\qquad R-A/2\ge J+(Q+q)/2 .
\end{gathered}
\end{equation}
The last two inequalities use $A=H-6v-2Q-h$ and $h\ge q$.

Since $R\le A$ and $q\le Q$, we have $2.5q\le H/2-J$.
Take $N_1=H-2J+.00002-2q$ at the actual height. We may use the
full $q$ here, since $N_1-.00001>1.2(H/2-J)>0$.
Restore only the primes omitted on account of $b$ in the
chosen prime sum, as in Lemma~\ref{v4op:columns}. Raise it
to a power whose total length $n$ is a multiple of $x$ in
$(N_1-.00001,N_1)$. If $g>Q/2+N_1d$, then
\[
 j+(.5-d)n>R+Q/2+n/2\ge H/2+J-v+n/2>\max(n,A+2Q) .
\]
Indeed $H/2+J-v-n/2>2J+q-v-.00001>0$, and
$A+2Q\le H-6v-q<H/2+J-v+n/2$. The first inequality of
\eqref{v4op:counting} therefore gives
\begin{equation}\label{eq:newinvfirst}
                   g\le Q/2+(N-2q)d .
\end{equation}

Suppose now that $D\le M$. Combine the second bound of
Lemma~\ref{ex:11:tuples}, valid at this height by
Section~\ref{ex:13:range}, with \eqref{eq:newinvfirst}.
Here $c$ is the length of the complementary divisor of $p/(p,b)$
in $u_2u_3u_4u_5$. Thus
\[
\begin{aligned}
 7(Q+4v)/8&\le w/2+G+Nd+2x,\\
 c+3v&\le Q+4v-w\le (8/7)(G+Nd+2x)-3w/7 .
\end{aligned}
\]
Take $\alpha=11/8$ and use $\delta,\lambda,W_\alpha$ as
defined before Lemma~\ref{ex:13:divisor}. Then
$c+3v\le c_0$ and $W_\alpha+2v\le W_0$.
The additional hypotheses are
\begin{equation}\label{eq:newinvshorttests}
\begin{gathered}
 \max\{8c_0+2X,\ 6c_0+2W_0,\ 3.5c_0+2.5W_0+2X\}<6l,\\
                  l/2>(11/8)(G_i+10X)+Nd_{\circ}.
\end{gathered}
\end{equation}
Since $S\ge6l$, the first line gives the three inequalities
on $c,W_\alpha$ in Lemma~\ref{ex:13:compare} at $S'=S-6v$.
Also $H'=H-6v>.76$ and $0<S'\le .30H'$.
Apply that lemma with $N'=N$. Its conclusion contradicts
the second line of \eqref{eq:newinvshorttests}, since
$w\ge l$ and $\delta\le G_i$. Hence $D>M$.
\end{proof}

\subsection{The long range and the moment order}
\label{ex:13:order}

Lemma~\ref{ex:13:extend} leaves only $D>M$ when $d\le d_i^*$.
The lower bound for $g$ in Lemma~\ref{ex:11:tuples} now
restricts the possible lengths $Q,q$. We shall vary the order $k$ in
Theorem~\ref{v4op:matrix} with the combination $Q/2+q$.
This allows the second inequality of \eqref{v4op:counting}
to exclude the whole remaining range.

Assume inductively that $d>d_h^*$ on the preceding intervals
$h<i$, and suppose $d\le d_i^*$ at a step in $I_i^{\rm ret}$.
By \eqref{eq:newinvbudget}, $G\le G_i$. Use
Lemma~\ref{ex:13:extend} with \eqref{eq:newinvlengths}
and \eqref{eq:newinvshorttests}, verified in
Lemma~\ref{ex:13:verify} below. Thus $D>M$. We have
$7S/12-w/2-G\ge3w-G\ge C_1$ and $z\ge2w\ge Z$.
By \eqref{eq:invtupleQRH} and
\eqref{eq:newinvfirst},
\[
\begin{aligned}
 g&\ge C_1+Zd-Q/12-q/4,\\
 7Q/12+q/4&\ge C_1+(Z-N+2q)d\ge E+2qd_{\circ},\\
 E&=C_1+(Z-N)d_{\circ}.
\end{aligned}
\]
Indeed $2q\le .8M_0<N-Z$. Write $u=Q/2+q$, so that
$Q=2u-2q$, $q\le 2u/3$. From \eqref{eq:newinvextend},
\[
               M_0\ge1.5Q+q=3u-2q\ge5u/3 .
\]

The preceding inequalities give
\begin{equation}\label{eq:newinvq}
\begin{gathered}
 u_0=6E/7\le u\le u_3=3M_0/5,\qquad
 q\le q_*(u)=\min\{2u/3,(14u-12E)/(11+24d_{\circ})\},\\
 0\le A-R\le a(u):=M_0-3u+2q_*(u),\qquad
 R-A/2\ge b(u):=J+u-q_*(u)/2 .
\end{gathered}
\end{equation}
Here $a(u),b(u)$ denote functions only in this calculation.
Define
\[
\begin{aligned}
 n_+(u)&=(M_0-u)/(.5-d_{\circ})+.00002,\qquad
 \mu(u)=d_{\circ}n_+(u),\\
 g_*(u)&=\max\{l-G_i-4X,\ C_1+Zd_{\circ}-(2u+q_*(u))/12\},\\
 u_1&=12E/\{14-(2/3)(11+24d_{\circ})\},\qquad
 u_2=9l(1+d_{\circ})+18X .
\end{aligned}
\]
For the parameters of Section~\ref{ex:13:intervals},
Lemma~\ref{ex:13:verify} below gives
\begin{equation}\label{eq:newinvlongtests}
\begin{gathered}
 0<u_0<u_1<\min(u_2,u_3),\qquad H_-/2-J>u_3,\qquad
 .4M_0/(.5-d_{\circ})>Z/2,\\
 H_+/2+l-G_i-V_0>(.5+d_{\circ})n_+(u_0).
\end{gathered}
\end{equation}

Use a second power of the same restored prime sum. Choose
its length $n$ to be a multiple of $x$ satisfying
\[
 \frac{H/2-J-u}{.5-d_{\circ}}+.00001<n<
 \frac{H/2-J-u}{.5-d_{\circ}}+.00002 .
\]
The left endpoint is positive by \eqref{eq:newinvlongtests}.
We claim
\[
                 j>(.5+d)n,\qquad (.5-d)n>A+Q-R .
\]

For the first bound use $j\ge H/2+l-G_i-V_0$ by
\eqref{eq:invclassQRH}. Subtract $(.5+d_{\circ})$ times
the upper endpoint of the interval for $n$ from this lower bound
on $j$. The difference is nonincreasing in $H$ and increasing
in $u$. At $H=H_+$ and $u=u_0$ it is positive by
\eqref{eq:newinvlongtests}. The second bound follows from
$A+Q-R\le H/2-J-u$ by \eqref{eq:newinvextend}.
Since $n\le n_+(u)$ and $n_+(u)>Z/2$, we also have
\[
\begin{aligned}
 g/2-nd&\ge g_*(u)/2-\mu(u),\\
 t(u)&:=g_*(u)/2-\mu(u).
\end{aligned}
\]
Indeed the constant branch of $g_*$ uses \eqref{eq:newinvroot}.
For the other branch use $Q+3q=2u+q\le2u+q_*(u)$ and
\[
             Zd/2-nd\ge\{Z/2-n_+(u)\}d_{\circ} .
\]

The required order is obtained from a concave quadratic on
each of three intervals.

\begin{auxlemma}[An integer moment order]\leavevmode\label{ex:13:integer}
\resultmark{Lemma}{An integer moment order}
Use the preceding functions on $[u_0,u_3]$ with
\eqref{eq:newinvlengths} and \eqref{eq:newinvlongtests}.
Suppose that at $u_0,u_1,\min(u_2,u_3),u_3$ we have
\begin{equation}\label{eq:newinvquadratic}
\begin{gathered}
 t(u)>.00133,\qquad b(u)-\mu(u)>0,\\
             t(u)\{b(u)-\mu(u)\}-a(u)\mu(u)>0 .
\end{gathered}
\end{equation}
Then \eqref{eq:newinvquadratic} holds on all of $[u_0,u_3]$.
For each $u$ with $0\le a(u)\le1/2$ there is an integer
$1\le k\le376$ such that
\[
           a(u)/t(u)<k<b(u)/\mu(u) .
\]
\end{auxlemma}

\begin{proof}
The functions defining $q_*$ exchange at $u_1$. As
$u_2>u_1$, the decreasing branch of $g_*$ meets its constant
branch at $u_2$, obtained by setting $q_*=2u/3$.
Thus on each piece the first two differences are affine and
the last is quadratic. With
$\rho=d_{\circ}/(.5-d_{\circ})<1/24$, $m=q_*'(u)$, the
quadratic coefficient in the last expression equals
\[
          (g_*'/2+\rho)(1-m/2+\rho)+(-3+2m)\rho .
\]
While $g_*$ decreases,
$g_*'/2=-(2+m)/24$ with $2/3\le m\le14/11$, so the
coefficient is negative. When $g_*$ is constant, $m=2/3$
and the coefficient equals $\rho(\rho-1)<0$.
This proves \eqref{eq:newinvquadratic} between the listed
endpoints by concavity.

For such a $u$ take
\[
 k=\lfloor a(u)/t(u)\rfloor+1 .
\]
Since $t(u)>.00133$ and $0\le a(u)\le1/2$, we have
$1\le k\le376$. The last inequality of
\eqref{eq:newinvquadratic} gives
\[
 \frac{a(u)}{t(u)}<k\le\frac{a(u)}{t(u)}+1<\frac{b(u)}{\mu(u)} .
\]
\end{proof}

For the selected class, \eqref{eq:newinvq} gives
$0\le a(u)\le M_0\le1/2$. Use Lemma~\ref{ex:13:integer}
with the endpoint inequalities of Lemma~\ref{ex:13:verify}
below. All $376$ possible
orders can be included before selection in
Theorem~\ref{v4op:matrix}. The choice uses limiting exponents
on a subsequence, so the order and the two prime powers
are fixed when the estimates are applied as $U\to\infty$.
Since $g/2-nd\ge t(u)$ and $nd\le\mu(u)$, we obtain
\[
 g/2-(A-R)/k>nd,\qquad (R-A/2)/k>nd .
\]
Thus $g-h_k>nd$ in the notation of Theorem~\ref{v4op:matrix}.
Together with $j>(.5+d)n$ and $(.5-d)n>A+Q-R$ this contradicts
the second maximum of \eqref{v4op:counting}. The long range
is excluded, proving $d>d_i^*$ in every visited interval.

\subsection{Finite verification and total decrease}
\label{ex:13:arithmetic}

It remains to check the inequalities used in
Lemmas~\ref{ex:13:extend} and~\ref{ex:13:integer}.
The sum of the resulting bounds for $d_i^*$ will force
$G<-3x$ at the stopping height.

\begin{auxlemma}[The inequalities on the return intervals]
\leavevmode\label{ex:13:verify}
\resultmark{Lemma}{The inequalities on the return intervals}
For every $0\le i<700$, the parameters of
Sections~\ref{ex:13:intervals} and~\ref{ex:13:order} satisfy
\eqref{eq:newinvlengths}, \eqref{eq:newinvshorttests}
and \eqref{eq:newinvlongtests}. The three inequalities
\eqref{eq:newinvquadratic} hold at
$u_0,u_1,\min(u_2,u_3),u_3$ for each $i$. The total is
\[
 T_{700}=2\sum_{i=0}^{699}(\Delta-2X)d_i^*
          =.0005162508349884 .
\]
\end{auxlemma}

\begin{proof}
Use the terminating decimals as exact rational numbers.
Start at $T_0=0$. For $i=0,\ldots,699$ in order, compute
$l_i$, the integer $10^6d_i^*$ by the indicated division by
$20$ rounded down, and $G_i$ from $T_i$.
Substitute $l=l_i$ and $d_{\circ}=d_i^*$ in
$H_+,V_0,J,C_1,Z,M_0,N$, then in $c_0,W_0,E,u_0,u_1,u_2,u_3$.
Check \eqref{eq:newinvlengths}, \eqref{eq:newinvshorttests} and
\eqref{eq:newinvlongtests}. At each of the four arguments in
\eqref{eq:newinvquadratic} compute, in order,
$q_*,a,b,n_+,\mu,g_*,t$ and the three expressions there.
The differences have the following strict lower bounds.
\[
\begin{array}{lc}
 \text{expression}&\text{strict lower bound}\\ \hline
 l-J &4.24\cdot10^{-7}\\
 J-V_0-X &.00277\\
 H_--6V_0-.76 &.02608\\
 N-Z-.8M_0 &.46\\
 6l-8c_0-2X &.0166\\
 6l-6c_0-2W_0 &.0105\\
 6l-3.5c_0-2.5W_0-2X &.0090\\
 l/2-(11/8)(G_i+10X)-Nd_{\circ} &.000020\\
 u_0 &.0070\\
 u_1-u_0 &.0078\\
 \min(u_2,u_3)-u_1 &.0100\\
 H_-/2-J-u_3 &.0792\\
 .4M_0/(.5-d_{\circ})-Z/2 &.31\\
 H_+/2+l-G_i-V_0-(.5+d_{\circ})n_+(u_0) &.01252\\
 t(u)&.00133\\
 b(u)-\mu(u)&.00981\\
 t(u)\{b(u)-\mu(u)\}-a(u)\mu(u)&1.84\cdot10^{-8}
\end{array}
\]
Use $T_{i+1}=T_i+2(\Delta-2X)d_i^*$ at the next interval.
For example, $10^6d_0^*=19529$, $10^6d_{22}^*=18698$
and $10^6d_{699}^*=76$.
The smallest value in the last line occurs at $i=22$.
The integers $10^6d_i^*$ sum to $5162529$, giving
\[
 T_{700}=2(.00005-2X)\frac{5162529}{10^6}
        =\frac{1290627087471}{2500000000000000}
        =.0005162508349884 .
\]
\end{proof}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:newinverse}]
By Lemma~\ref{ex:13:verify}, the hypotheses on lengths
in Lemma~\ref{ex:13:extend} and the endpoint inequalities
of Lemma~\ref{ex:13:integer} hold on all $700$ intervals.
The induction in Section~\ref{ex:13:order} therefore gives
$d>d_i^*$ at every step in $I_i^{\rm ret}$.
In the last interval the stopping height omits less than $x$
at the lower end, already covered by the allowance $2X$.
Indeed for the intersection of any interval with
$[.00278,w_0]$, the values of $w$ at steps taken are spaced
by $x$, so at most $x$ is omitted at either endpoint.
The argument of \eqref{eq:newinvbudget} and the sum
in Lemma~\ref{ex:13:verify} now give
\[
 -3x\le G\le .000515-.475e_{\rm t}-.1\sigma-T_{700}
                +.04(e_{\rm t}+\tau\sigma+x)<-3x .
\]
This contradiction proves the limiting estimate.

For the uniform assertion fix $x$ and the number of prime
factors. Suppose that for some $\varepsilon>0$ the bound
with this exponent in place of $o(1)$ fails for every
neighborhood and every finite derivative order. For each
integer $k$ take a counterexample at arbitrarily large $U$,
with lengths within $1/k$ and derivatives bounded by one
through order $k$ on the fixed annuli. Letting $U$ increase
along this sequence gives the required limiting lengths
and bounded seminorms of every fixed order, contrary to
the estimate just proved.
\end{proof}

\part{Counting twists and the explicit zero-free half-plane}\label{part:comparison}

\section{Counting twists with a large prime sum}\label{count20}

We bound the number of sixth-power-free $u$ for which a fixed
prime sum is large. Lemma~\ref{v4mix:moment} then gives lower
bounds for two moments at lengths constrained by
Lemma~\ref{v4mix:gap}. The upper bounds of
Lemmas~\ref{lem:newordinary} and~\ref{lem:newinverse} exclude
these lengths if the number of parameters is too large.

\begin{lemma}[Twists with a large prime sum]\leavevmode\label{lem:count20}
\resultmark{Lemma}{Twists with a large prime sum}
In the family of Section~\ref{mixed20}, suppose that
$\Phi_i\bar\Lambda\bar G$ has nonzero angular vector for
$i=1,2$. Put
\[
 \alpha=\frac{113}{204},\qquad 0\le t\le1,\qquad
 c=.00062459-.000568823t,\qquad 0\le d_p\le .000056004+.002999154t .
\]
Consider distinct sixth-power-free parameters $u$ of norm at
most $U$ in one unit sector. Let $Q(u)$ be a prime sum for
$\Phi_1$, with the same smooth weight, omitted Euler factors
and scale $X=U^{x+o(1)}$ for every $u$, where $0<x\le10^{-10}$.

Suppose that, uniformly on the set under consideration,
\[
                 |Q(u)|^2\ge U^{(.5-d_p)x-o(1)} .
\]
Restrict to one class on a subsequence as in
Lemma~\ref{v4mix:center}. Write $\sigma=3/4-\delta/2$ for
the maximum of its two limiting abscissae. The upper exponent
of the cardinality of this class is strictly smaller than
\[
                         j_0=\alpha+L_*\delta-(1+3\delta)c,\qquad L_*=79/68 .
\]
\end{lemma}

The larger abscissa may be attained for $\Phi_2$ even though
the prime sum uses $\Phi_1$. Lemma~\ref{v4mix:moment} gives a
common test for the ordinary or inverse sum of the maximizing
character. Indeed given $U^{j+o(1)}$ parameters, its proof
selects, for each $l\in\Sigma(A)$, a bracket of modulus at
least $U^{-o(1)}$ on $U^{j+o(1)}$ of them. Passing to central
normalization at scale $U^{l+o(1)}$ multiplies this bracket
by $U^{(\sigma-1/2)l+o(1)}$. With $p_F=2$,
$p_I=1$, the contribution of $p_A$ copies to the squared
exponent is therefore at least $(.5-\delta)p_A l$.
On this same set $n$ copies of $Q$ contribute at least
$(.5-d_p)nx$ by hypothesis. This gives separate terms for
the two characters for every fixed $n\ge0$.

\begin{auxlemma}[Restrictions on the two lengths]\leavevmode\label{ex:14:lengths}
\resultmark{Lemma}{Restrictions on the two lengths}
Suppose under the hypotheses of Lemma~\ref{lem:count20} that
the upper exponent is at least $j_0$. On a subsequence one
can choose the sets $\Sigma(F),\Sigma(I)$ of
Lemma~\ref{v4mix:moment} so that, with
\[
 \begin{gathered}
 L=\frac{1-j_0}{1-2\delta},\qquad
 C=\frac{3j_0-.5}{1+3\delta},\\
 b=\max\Sigma(F),\qquad r=\max(\Sigma(I)\cap[0,2L]),
 \end{gathered}
\]
one has $b+r\ge C$. For each of $D=2b,r$ we have
$.52<D<.894$ and $1-D>.2130$.
\end{auxlemma}
\begin{proof}
Pass to a subsequence and take a subset of
$U^{j_0+o(1)}$ parameters if necessary. The uniform conclusions
of Lemma~\ref{v4mix:center} persist. In particular $0\le\delta\le d_p$,
and we may fix $i$ such that \eqref{v4mix:rho} holds for
the twists of $\Phi_i$ throughout the set.
Take its coefficients $F,I$ in \eqref{v4mix:bracket} and apply
Lemma~\ref{v4mix:moment} with $j=j_0$, $d=d_p$.

For $l\in\Sigma(F)$ take two copies of the same ordinary
sum, so $D=2l$. For $l\in\Sigma(I)$ take one inverse sum,
so $D=l$. For every fixed nonnegative integer $n$ put $z=nx$.
By \eqref{v4mix:lower} any upper exponent for the second
moment of the product with $Q^n$ in the central normalization
must be at least
\begin{equation}\label{necessary20}
 j_0+(.5-\delta)D+(.5-d_p)z
   \ge\alpha-c+\frac{D+z}2-d_pz+\delta(1-D).
\end{equation}
The tests and scales in \eqref{v4mix:lower} are common to all
$u$ at each stage, with lengths tending to the prescribed
limits. Positivity allows us to extend the sum to all $q_u\le U$.
The inequality follows from $L_*-1\ge3c$, which gives
$j_0\ge\alpha+\delta-c$. In particular the last term on
the right is nonnegative for $D\le1$.

Set $n=0$ and take the multiplier to be one in
Lemma~\ref{v4shift:base}. We obtain
\[
\begin{aligned}
 j_0+(.5-\delta)2l&\le 1
                                  &&(l\in\Sigma(F)),\\
 j_0+(.5-\delta)l&\le\max\{1,(1+5l)/6\}
                                  &&(l\in\Sigma(I)).
\end{aligned}
\]
The two alternatives for the inverse sum give, respectively,
$(1-2\delta)l\le2(1-j_0)$ or $(1+3\delta)l\ge3j_0-.5$.
Consequently
\[
 \begin{gathered}
 \Sigma(F)\subset[0,L],\qquad
 \Sigma(I)\subset [0,2L]\cup[C,11],\\
 L\le1-\alpha+c,\qquad C=L_*-3c,\qquad
                  2L<.894,\quad C>1.15989 .
 \end{gathered}
\]
Indeed $j_0\ge\alpha+\delta-c$, $\alpha-c>1/2$, and
$3\alpha-.5=L_*$. Both sets contain zero and are closed,
so $b,r$ exist. Since $b+r\le3L<10$, Lemma~\ref{v4mix:gap} gives
\begin{equation}\label{second20}
                              b+r\ge C .
\end{equation}

For either $D=2b$ or $D=r$ put $s=1-D$. The bounds
$2b\ge2(C-2L)$ and $r\ge C-L$ imply $.52<D<.894$.
Suppose $s\le.2130$. Choose a multiple $z$ of $x$ with
$s/2-x\le z\le s/2$. Then $z<.107$, $D+z<1$ and
$D+2z-1+6x\ge4x$. By \eqref{v4shift:product} and
\eqref{necessary20},
\[
 \alpha-c+(D+z)/2-d_p z\le 1+(D+2z-1+6x)/4 .
\]
Cancelling $z/2$ gives
\[
          s\ge 4\alpha-2-4(c+.107d_p)-6x>.21316 .
\]
For the last inequality insert the upper bounds for $d_p,x$
and evaluate the resulting affine function at $t=0,1$.
This contradicts $s\le.2130$ in both cases.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:count20}]
Suppose the upper exponent is at least $j_0$ and take $b,r$
as in Lemma~\ref{ex:14:lengths}. For $D=2b$ or $D=r$ write
$s=1-D$. The upper exponents of the two moment estimates have
the form
\[
 3/4+D/4+z/2-G=\alpha+(D+z)/2-\gamma,\qquad
 G=s/4-11/204+\gamma .
\]
Comparison with \eqref{necessary20} therefore requires
\begin{equation}\label{ineq20}
                          \gamma\le c+d_p z .
\end{equation}

For the ordinary and inverse sums, respectively, choose
\[
 \begin{aligned}
 \gamma_F&=.00068+.0003155t, &s_F&=.227720-4\gamma_F,\\
 \gamma_I&=.00068+.00033625t,&s_I&=.23060-4\gamma_I.
 \end{aligned}
\]
For $D=2b$ and $.2130<s\le s_F$, use line~2 of
Lemma~\ref{lem:newordinary} with $a_0=.011020$ and
$\gamma=\gamma_F$. For $D=r$ and $.2130<s\le s_I$, apply
Lemma~\ref{lem:newinverse} with $a_0=x\lfloor.009/x\rfloor$
and $\gamma=\gamma_I$. Indeed, for $s\ge.22497$,
\[
 .16666s-.02629\ge .16666\cdot.22497-.02629
 >.009 .
\]
Thus the same initial transfer is admissible on both
intervals.

The character $G$ in
$\Phi_i\bar\Lambda\bar G$ has finite order. Thus for each $i$
the angular weights of $\Phi_i$ and $\Lambda$ differ at some
complex place. This verifies the angular hypothesis for
every factor of the ordinary moment, including the prime
sums, and for either choice of character in the inverse sum.
Also
\[
 \gamma_F\le.0009955<.001,\qquad
 .00044<\gamma_I\le.00101625<.00104.
\]

Since $1.5s-2G=s+11/102-2\gamma$, in the ordinary case
round $s+11/102-2\gamma_F-.000001-2a_0$ down to a
multiple of $x$. In the inverse case round
$s+11/102-2\gamma_I-.00001$ down to a multiple of $x$
and then subtract $2a_0$. These choices give admissible positive
prime lengths $z_i$. With $k_F=11/102-.000001-.02204$
and $k_I=11/102-.00001-.018$ we have
\[
 z_i\le Z_i(t):=s_i+k_i-2\gamma_i+4\cdot 10^{-10},\qquad i=F,I .
\]
The last term accounts for both rounding operations.
Set $d=.000056004+.002999154t$, so $d_p\le d$. For
$M_i(t)=\gamma_i-c-dZ_i$ we have
\[
 M_i''(t)=12d'\gamma_i'>0,\qquad
 M_i'(1)=\gamma_i'-c'-d'Z_i(1)+6d(1)\gamma_i'<-.000031.
\]
Direct substitution gives
\[
 M_F(1)>1.21\cdot10^{-7},\qquad
 M_I(1)>1.37\cdot10^{-7}.
\]
Thus both $M_i$ are decreasing and positive on $[0,1]$,
and both choices contradict \eqref{ineq20}.

For each application choose the integer $n=z_i/x$ from
the limiting lengths and keep it fixed along the sequence
in \eqref{v4mix:lower}. Each fixed seminorm of the smooth
weights is $U^{o(1)}$. Since both inequalities are strict,
the local moment estimates with an arbitrarily small fixed
positive addition to the exponent suffice. It follows that
\[
 s_F+2s_I<(1-2b)+2(1-r)\le3-2C=3-2L_*+6c .
\]
But the affine difference $s_F+2s_I-3+2L_*-6c$ exceeds
$.000541$ at $t=0$ and $.00000280$ at $t=1$.
This proves the lemma.
\end{proof}

\section{A longer product of marks before reflection}\label{mark20}

The lower bound \eqref{v4high:force} and
Corollary~\ref{v4tail:conclusion} leave only the term of
\eqref{v4tail:split} with two long inverse factors. We show that
this term would require more distinct twists with a large prime
sum than Lemma~\ref{lem:count20} permits.

Both evaluations use the full ideal $b_{\rm tot}$ of
\eqref{v4ref:marks}. In the first evaluation the exponent of
$q_\p^{-w}$ before extraction of the $L$-factor is
$\ord_\p b_{\rm tot}$. Thus at a marked prime
we remove the constant coefficient as in \eqref{v4high:projection}.
For the disjoint supports $E_j$ of Section~\ref{v4high:marks},
\eqref{v4high:product} gives
\[
 H_u^{\mathcal P}=H_{E_0}\prod_{j=1}^J(H_{E_j}P_j+R_j).
\]
This projection requires no division by $H_\p(q_\p^{-w})$.
For the normalized tests of Proposition~\ref{v4high:comparison},
take $u=1$ in the third region of \eqref{v4high:corners}.
By Lemma~\ref{ex:06:prime} the error in replacing
$H_1^{\mathcal P}$ by $H_1$ at $w=1$ is $O(N^{-1/40})$
for each fixed $J$. On $\Re w=19/20$
the factor $N^{J/20}$ in \eqref{v4high:principalmark}
reduces the saving to $(y'-J\kappa)/20$ before the
displacement in $s$. As in Section~\ref{v4high:section},
the resulting integral is
\[
 O\!\left(Z^{C_x(\beta_\psi)-(y'-J\kappa)/20+(1+h)\eta_0}
          \log^J(2Z)\right).
\]

After reflection Lemma~\ref{ex:07:marks} separates the marks
on the extracted divisors from those in the remaining ordinary
sum. We retain the latter prime sums individually when selecting
the twists. Their combined length will bound the deficit of
one of them, and we count the distinct twists as the set of
fixed primes varies.

Use Section~\ref{v4ref:initial} over a field $\mathbb K$
containing $\mu_{12}$. Write $K$ for the total length of the
marks remaining in the ordinary sum. All lengths are to base
$Z$ until the change of scale below. Take
\[
 \begin{gathered}
 x=14/25,\quad y=38/275,\quad b_2=11/12-y/2,\quad
 0<\nu\le .000090,\quad \ell=11\nu/4,\quad y'=y+\nu,\\
 D'=173/275+6\nu,\qquad X'=237/275+10\nu,\qquad
 p'=y'+X'-D'=102/275+5\nu,\\
 Y=Z^{y'},\qquad N=Z^\kappa,\qquad
 J\in\Z_{\ge1},\quad 0<\kappa\le10^{-11},\quad K_0=J\kappa<y'.
 \end{gathered}
\]
By Lemma~\ref{ex:01:balance} with $e=\nu/2$ and the second
length $y'$, the difference of exponents is
\[
  \ell=\frac{11e}{2}
       =D'/3+(X'-y')/12-.27 .
\]
We write $\ell'$ for the local index denoted by $\ell$ in
\eqref{v4tail:local}.

\subsection{Marked divisors and the number of twists}

The marked prime divisors in \eqref{v4ref:marks} can divide
either the factors extracted in Proposition~\ref{v4tail:reduction}
or the remaining ideal in the ordinary sum. The distinction
bounds $K_0-K$ and determines which divisibility conditions to
keep when summing over the twists.

Let $R$ be the squarefree product of fixed primes in
Section~\ref{v4ref:merge}. For a quantity $f_\p$ attached to
each $\p\mid R$ put $[f]=\lim\sum_{\p\mid R}f_\p\log_Z q_\p$
on a selected sequence. In particular $[1]=\lim\log_Z q_R$.
Use $k,w,V,T,W$ of \eqref{v4tail:initial}, \eqref{v4tail:local},
and $\widehat q_\p,Q_\p$ of \eqref{v4tail:fixed}. Thus the
common exterior shift and its radical length are
\[
 Q_b=Q_c=\prod_{\p\mid R}\p^{\widehat q_\p},\qquad
 0\le\widehat q_\p\le5,\qquad
 Q_\p=\one_{\widehat q_\p\ne0},\qquad Q=[Q_\p].
\]
Write $C_\p=-E_3$ as in \eqref{v4tail:cost}. Let $p$ denote
the length of the twisting parameter $u$ and $b,i$ the lengths
of the ordinary and inverse sums in
Proposition~\ref{v4tail:reduction}. Write $d_0$ for the original
length of $d_*$ and $G$ for the length of $g$ in
\eqref{v4tail:gweight}. Use
$\lambda_0=-\lim\log_Z(D_3 q_{d'}/q_t)\ge0$ as in
Lemma~\ref{v4tail:shift}.

\begin{lemma}[Selection of the marked prime divisors]\leavevmode\label{v4marks:select}
\resultmark{Lemma}{Selection of the marked prime divisors}
Use the marked line of \eqref{v4tail:cases}, including
its hypothesis on finite twists when $\nu>.000082$,
and the disjoint prime tests of \eqref{v4ref:marks}. Suppose that
along a sequence $Z\to\infty$ the modulus of
$Y^{1/2}I^\dagger_{\mathcal P}$ is at least $Z^{.27+\epsilon_0}$
for some fixed $\epsilon_0>0$.
On a subsequence one can select a family of $R$'s, one block
for each $R$, and parameters $u$ in each block with the following
properties.
\begin{enumerate}
\item For each $u$ the product is $A_u F_m I_r I_s$ as in
\eqref{v4tail:split}, with $m+r+s=i$ and $p\le r+Q\le s+Q$.
For a common set $\mathcal I$ of marks remaining in the ordinary
sum, $A_u$ is the product of an ordinary sum of length $b-K$
and $|\mathcal I|$ prime sums of length $\kappa$, where
\begin{equation}\label{v4marks:support}
      K=|\mathcal I|\kappa\le b,\qquad K_0-K\le y'-b .
\end{equation}
\item The lengths and the logarithms of the individual
magnitudes have common limits, with errors $o(1)$ uniform
over the selected class. For some $\rho_R\ge0$ and $j\ge0$,
\[
 \#\{R\}=Z^{[1]-\rho_R+o(1)},\qquad
 \sum_R q_R^{-1}=Z^{-\rho_R+o(1)},\qquad
 \#\{u\text{ at each }R\}=Z^{j+o(1)}.
\]
The two root lengths and the unit class in \eqref{v4marks:roots}
below may be included in this selection.
\item Write $l_A,l_m,l_r,l_s$ for the limits of
$\log_Z|A_u|,\log_Z|F_m|,\log_Z|I_r|,\log_Z|I_s|$,
respectively. Then
\begin{equation}\label{v4marks:contribution}
 .27\le [W]-2.145G-5\lambda_0/12-p/2
              +j-\rho_R+l_A+l_m+l_r+l_s .
\end{equation}
The following quantities are nonnegative.
\[
 \begin{aligned}
 A&=D'-d_0-[w],            & B&=X'+[V]-i,\\
 \eta&=p+\lambda_0-y'+[k]-i+d_0,& \Delta_b&=y'-[k]-b,\\
 \delta_A&=b/4-l_A,&
 \delta_v&=\tfrac12\big(p/6+5(v+Q)/6-j\big)-l_v
                       \quad(v=r,s).
 \end{aligned}
\]
Each of $\delta_r,\delta_s$ is defined with the magnitude of
the corresponding inverse sum, even when $r=s$. We have
\begin{equation}\label{loss20}
 \begin{aligned}
 [C_\p]+2.145G+\lambda_0/12+A/3+B/12
 &+\eta/3+\Delta_b/4+m/6\\
 &+\delta_A+\delta_r+\delta_s+\rho_R\le\ell .
 \end{aligned}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We derive \eqref{loss20} from the two separate second moments
of Lemma~\ref{v4tail:pieces}. As in \eqref{v4tail:loss} we
must retain the factor $q_R^{-1}$ multiplying \eqref{v4tail:average}
until the sum over the selected prime sets has been taken.

Choose all auxiliary error exponents sufficiently small compared
with $\epsilon_0$. By Corollary~\ref{v4tail:conclusion} only the
last term in \eqref{v4tail:split} can account for the lower bound.
The strict bound in Lemma~\ref{ex:07:exceptional} gives
an exceptional contribution of at most $Z^{.262512+o(1)}$
along the sequence chosen below. We first let the error and
height exponents tend to zero and then let $\eta$ tend to zero,
as in that lemma. We restrict to the other twists
before maximizing for each $R$. The two inverse factors now
have lengths $r,s$ satisfying
\[
   r+Q\ge p,\qquad s+Q\ge p,\qquad m+r+s=i .
\]
Interchange the two factors if necessary to have $r\le s$.

\paragraph{Divisibility before extending the sums.}
Apply Lemma~\ref{ex:07:marks} with the factors $b'_0,b'_1,b_R$
of \eqref{v4tail:row}. In the divisor extraction
$D_b=[a_0,j_0^2]h_b$, with the bracket here denoting the
least common multiple. We have
\[
 b'_0=D_b n_b,\qquad B_{\rm ext}=b_R b'_1D_b,\qquad
 b_{\rm tot}=B_{\rm ext}n_b,\qquad q_{b_{\rm tot}}\asymp Y .
\]
For $\omega_{a,\p}=(\log q_\p)W_a^{\rm pr}(q_\p/N)$ use
\[
 \sum_{\p\mid b_{\rm tot}}\omega_{a,\p}
 =\sum_{\p\mid B_{\rm ext}}\omega_{a,\p}
  +\sum_{\substack{\p\mid n_b\\\p\nmid B_{\rm ext}}}\omega_{a,\p}.
\]

Use the second sum for $a\in\mathcal I$. The selected primes
have disjoint supports, so their product divides $n_b$.
The quotient may still contain these primes. For each
$a\notin\mathcal I$ a distinct prime in the corresponding
support must divide $B_{\rm ext}$. Hence, before extending
any of the sums,
\[
   Z^K\le q_{n_b},\qquad Z^{K_0-K}\le q_{B_{\rm ext}}
                   \ll Y/q_{n_b}.
\]
Since $n_b$ has length $b$, this gives \eqref{v4marks:support}.
The product of the weights from $B_{\rm ext}$ is
$O((1+\log Z)^J)$. We keep its support as a restriction on
the summation over $u$.

In particular $h_b$ is fixed during the signed summation in
Lemma~\ref{v4tail:signed}, and $B_{\rm ext}$ is independent
of the remaining variable $g$. For $a\in\mathcal I$ the
coprimality condition at $R$ excludes the primes of $b_R$.
The symbol in \eqref{v4tail:row} vanishes at every prime of
$b'_1$. The remaining restriction $\p\nmid D_b$ is fixed
in the block. At $b=K$ the ordinary factor has length zero
and is $O(Z^{o(1)})$ by the absolute bound.

\paragraph{Order of selection.}
First separate the smooth weights as after
\eqref{v4tail:kernel}, keeping the prime tests as multipliers.
With the Fourier variables fixed, apply
Lemma~\ref{v4tail:signed} to \eqref{v4tail:gsum} before
taking absolute values in $g$. Divide each separated test by
the maximum of one
and its required seminorm. The summable Fourier majorant
bounds the product of the factors thus removed.

At fixed $R$, factor out $q_R^{-1}$. The remaining outside
majorants sum to $Z^{o(1)}$ by Proposition~\ref{v4tail:reduction}
and the selection following Corollary~\ref{v4tail:conclusion}.
Thus we can take a block within a factor two of the supremum
of the normalized positive sum at that $R$. Fix its local
valuations, outer divisors $a_0,j_0,h_b,h_c$, characters, scales
and separated tests before selecting $u$. Keep the support
condition from $B_{\rm ext}$.

For the inner divisors of \eqref{v4tail:row} only the dyads
are common to all $u$. For given $u,s_0$ apply the divisor
bound to $b'_1,c'_1,r_0,h_0,h_1$, then use
$\sum_{s_0}q_{s_0}^{-2}<\infty$.

Partition the parameters $u$ according to the magnitudes of
all factors, including the individual prime sums and the ordinary
part of $A_u$. Values below $Z^{-10}$ give a negligible
contribution. Indeed, Lemma~\ref{v4tail:ledger} gives
$W,V\le0$ and $w\ge1$. Thus $T\le w+1\le2w$, and
\eqref{v4tail:lengths} gives
\[
 p\le p'+2(D'-.54)+.12<1,\qquad b+i\le y'+X'<1.002 .
\]
There are at most $Z^{p+o(1)}$ parameters at the given $R$.
By absolute summation the other factors have product at most
$Z^{(b+i)/2+o(1)}$. Since $\mathcal E\le0$ in
\eqref{v4tail:average}, the contribution in question, even
after summing $q_R^{-1}$, is $O(Z^{-8})$.
Include both root lengths and the unit class in the partition.

At each $R$ take a
class contributing the largest amount. Group the resulting
blocks over $R$ by these intervals, the exponent of the number
of selected $u$ at each $R$, the set $\mathcal I$, the finitely
many choices of characters, all the lengths and the bracket sums
just used. For a fixed mesh the ranges are bounded, so the number
of classes is bounded independently of $Z$. Each $R$ occurs only
once in the final selection.

More precisely, choose meshes and positive auxiliary error
exponents tending to zero. At stage $n$ fix the mesh and these
exponents first, then the height powers in the preceding
estimates and finally all required derivative orders, including
at least order $n$ for the normalized tests.

Choose $Z$ on the
given sequence sufficiently large that the constants and number
of classes together are at most $Z^{1/n}$. A subsequence gives
the simultaneous limits. The number $J$ of marks and all original
tests are fixed throughout. Every fixed seminorm of the selected
smooth weights is $Z^{o(1)}$.
The harmonic bound on the sum of $q_R^{-1}$ gives $\rho_R\ge0$,
and $q_R=Z^{[1]+o(1)}$ gives the stated count of $R$'s.

\paragraph{Contribution of the selected twists.}
For the selected class the exponent of
$\sum_u|A_u F_m I_r I_s|$ at each $R$ is
$j+l_A+l_m+l_r+l_s$. The factor $U^{-1/2}$ in
\eqref{v4tail:average} contributes $-p/2$ and summation
with $q_R^{-1}$ contributes $-\rho_R$. Since
$3-171/200=2.145$ and $a=5/12$, the lower bound for
the marked integral implies \eqref{v4marks:contribution}.
The inequalities
$A,B,\eta,\Delta_b\ge0$ follow from \eqref{v4tail:lengths}.
By \eqref{v4tail:cap} the limiting exponent of each factor of
length $v$ is at most $v/4$. Hence $\delta_A\ge0$ and $l_m\le m/4$.

At fixed $R$ apply \eqref{v4tail:moments} separately to the two
long inverse sums. Since $v+Q\ge p$ in both cases,
\[
 j+2l_v\le \max\{p,p/6+5(v+Q)/6\}
      =p/6+5(v+Q)/6\qquad(v=r,s).
\]
Thus $\delta_r,\delta_s\ge0$. Using $r+s=i-m$ gives
\[
 -p/2+j+l_m+l_r+l_s
 \le -p/3+5Q/6+5i/12-m/6-\delta_r-\delta_s.
\]
To include $l_A=b/4-\delta_A$ substitute
$p=y'-[k]+i-d_0+\eta-\lambda_0$ and
$b=y'-[k]-\Delta_b$. As in \eqref{v4tail:long} we have
\[
\begin{aligned}
 &[W]-5\lambda_0/12-p/3+5Q/6+5i/12+b/4\\
 &\quad=d_0/3+(i-y')/12+[W+k/12+5Q_\p/6]
               -\lambda_0/12-\eta/3-\Delta_b/4\\
 &\quad=D'/3+(X'-y')/12-[C_\p]-A/3-B/12\\
 &\qquad\qquad{}-\lambda_0/12-\eta/3-\Delta_b/4 .
\end{aligned}
\]
Indeed $d_0=D'-[w]-A$, $i=X'+[V]-B$, and
$W+k/12-w/3+V/12+5Q_\p/6=-C_\p$ by
\eqref{v4tail:checks}. The first two terms on the last
right hand side sum to $.27+\ell$. Substitution in
\eqref{v4marks:contribution} now gives \eqref{loss20},
including both inverse deficits and $\rho_R$.
\end{proof}

\subsection{Reduction modulo sixth powers as the fixed primes vary}

To use Lemma~\ref{lem:count20} we need distinct twists and
one prime sum common to them. The multiplier $Q_b$ is fixed
for a single $R$ in Lemma~\ref{v4marks:select}. When $R$
varies, the same twist can occur for several such multipliers.
We bound this multiplicity by keeping the sixth power removed
after multiplication by $Q_b$.

Factor each $u$ by exterior valuations with the prescribed
generators, retaining its unit class in the reduced parameter. Put
\begin{equation}\label{v4marks:roots}
 \begin{gathered}
 u=u_*v_*^6,\qquad u_*Q_b=\widetilde u\,a_6^6,\qquad
 u_*,\widetilde u\ \text{sixth-power-free},\\
 z=\lim\log_Z q_{v_*},\qquad \xi=\lim\log_Z q_{a_6},\qquad
 \tau=p-6z+[\widehat q]-6\xi .
 \end{gathered}
\end{equation}
Thus $q_{\widetilde u}=Z^{\tau+o(1)}$. The first equality
does not require $(u_*,v_*)=1$. For a given $Q_b$ the
exterior ideal of $u_*$ is determined by that of $\widetilde u$,
since at each exterior prime
\[
 \ord_\p u_*\equiv\ord_\p\widetilde u-\ord_\p Q_b\pmod6,
 \qquad 0\le\ord_\p u_*\le5 .
\]
The unit class is fixed in the selection. For varying $Q_b$
we use $\widetilde u a_6^6$ to recover the possible prime
divisors of $Q_b$.

\begin{lemma}[Multiplicity of a reduced parameter]\leavevmode\label{v4marks:pool}
\resultmark{Lemma}{Multiplicity of a reduced parameter}
On the class of Lemma~\ref{v4marks:select},
$j-z\le p-6z$ and $0\le\xi\le Q$. After fixing one common
$v_*$, the exponent $j_{\rm red}$ to base $Z$ of the number
of distinct reduced parameters satisfies, on a subsequence,
\begin{equation}\label{poolred20}
 j_{\rm red}\ge j-z+Q-\rho_R-\xi .
\end{equation}
\end{lemma}
\begin{proof}
At one $R$ the number of original parameters is at most
$Z^{z+o(1)}Z^{p-6z+o(1)}$ by counting $v_*$ and $u_*$.
Over all $R$ there are $Z^{[1]-\rho_R+j+o(1)}$ pairs $(R,u)$.
Fix a common $v_*$ of largest multiplicity, retaining at least
$Z^{[1]-\rho_R+j-z+o(1)}$ pairs. The prime valuations of
$u_*Q_b$ are at most ten. Thus $a_6$ is squarefree, and a
prime dividing $a_6$ must divide $Q_b$. This proves $\xi\le Q$.

For given $\widetilde u$ there are at most $Z^{\xi+o(1)}$
choices of $a_6$. Since
\[
 \operatorname{rad}(Q_b)\mid \operatorname{rad}(\widetilde u a_6),
 \qquad
 q_{R/\operatorname{rad}(Q_b)}=Z^{[1]-Q+o(1)},
\]
the divisor bound gives $Z^{o(1)}$ choices for
$\operatorname{rad}(Q_b)$ and the ideal count gives at most
$Z^{[1]-Q+o(1)}$ for the remaining factor of the squarefree
ideal $R$. The selected data at $R$ fix $Q_b$. We then recover
$u_*=\widetilde u a_6^6/Q_b$ and hence $u$, up to a bounded
number of unit classes. Dividing by this upper multiplicity gives
\[
 j_{\rm red}\ge [1]-\rho_R+j-z-\big(\xi+[1]-Q\big),
\]
as asserted in \eqref{poolred20}.
\end{proof}

\begin{lemma}[A common prime sum on distinct twists]\leavevmode\label{v4marks:common}
\resultmark{Lemma}{A common prime sum on distinct twists}
Assume $\tau>.14$, $j_{\rm red}/\tau>.3$ and $K>0$.
Among the prime sums indexed by $\mathcal I$ choose one with
largest limiting magnitude exponent and denote it by $Q^{\rm pr}$. Put
\[
 d_p=\tfrac12-\frac{2}{\kappa}\lim\log_Z|Q^{\rm pr}|.
\]

Then $0\le d_p\le 2\delta_A/K$. Suppose $d_p<1/2$.
On a subfamily with unchanged reduced count exponent,
take a scale $U=Z^{\tau+o(1)}$ covering all its norms and
write $x_1=\kappa/\tau$. There is one common prime sum
in the first family of Section~\ref{mixed20} with squared
modulus at least $U^{(.5-d_p)x_1-o(1)}$ for every selected
$\widetilde u$. The two abscissae can be chosen as in
Lemma~\ref{v4mix:center}, with
\[
 \sigma=3/4-\delta/2,\qquad 0\le\delta\le d_p,\qquad
 l_m+l_r+l_s\le(1/4-\delta/2)i .
\]
\end{lemma}
\begin{proof}
Write $l_0$ for the exponent of the ordinary factor in $A_u$
and $l_j^{\rm pr}$ for that of the prime sum at $j\in\mathcal I$.
By Lemma~\ref{ex:07:marks} and \eqref{v4tail:cap},
\[
 \delta_A=\left(\frac{b-K}{4}-l_0\right)
       +\sum_{j\in\mathcal I}\left(\frac{\kappa}{4}
                                      -l_j^{\rm pr}\right),
\]
where every summand is nonnegative, also when $b=K$.
Since $K>0$, the smallest prime deficit is attained at
some $j\in\mathcal I$. Fix one such index on the whole
class. Its deficit is $\kappa d_p/2$, so
$\delta_A\ge|\mathcal I|\kappa d_p/2=K d_p/2$.

\paragraph{The inducing characters and the omitted primes.}
Conjugate the ordinary sum together with its test in
\eqref{v4tail:columns}. The two fixed characters are
$\overline{\Phi_b}$ and $\Psi$, up to fixed finite twists.
At a place where the weight $l$ of $L$ is nonzero, their
angular entries satisfy
\[
 -10l,\ l_\Lambda+3l\ \notin\{0,l_\Lambda\},
          \qquad l_\Lambda=\pm1 .
\]
Thus both characters satisfy the hypotheses for inverse sums
in Section~\ref{v4shift:setup}, including the nonzero angular
vector after multiplication by $\bar\Lambda\bar G_{\rm fin}$.
Absorb any fixed norm twists into the tests.

By \eqref{v4marks:roots}, in both the ordinary and inverse
sums we have
\[
 \overline{\chi_{uQ_b}(a)}
     =\overline{\chi_{\widetilde u}(a)}\,
                          \one_{(a,v_*a_6)=1},\qquad Q_c=Q_b .
\]
Keep the restrictions at $R$ and at the extracted divisors when
making this identification.

Take one representative pair per distinct $\widetilde u$.
In the chosen prime sum restore all omitted primes except those
where the symbol of $\widetilde u$ itself vanishes. Only
$O_\kappa(1)$ primes in $(N,2N)$ can divide an ideal of polynomial
norm. The change is therefore at most $Z^{-\kappa/2+o(1)}$,
which is negligible compared with
$Z^{(1/4-d_p/2)\kappa-o(1)}$ since $d_p<1/2$.

\paragraph{Selection of one test function.}
The normalized test may depend on the representative. In
$\log(q_\p/N)$ expand it on a fixed bounded interval of length
$L_0$ containing the supports in its interior. Multiply the
expansion by a common smooth cutoff $W_*$ equal to one on their
union and zero near the endpoints.

In terms of $t=q_\p/N$ the
weights and coefficient estimates are
\[
 W_*(t)\exp(2\pi\ii n\log(t)/L_0),\qquad
 |c_n|\ll_{A_0} Z^{o(1)}(1+|n|)^{-A_0}
     \qquad(n\in\Z,\ A_0>1),
\]
uniformly for each fixed integer $A_0$. The prime sum with
any one of these weights is at most $Z^{\kappa/2+o(1)}$ by
absolute values. For fixed $\epsilon>0$ take
$A_0>2+\kappa/\epsilon$. The contribution from $|n|>Z^\epsilon$
is at most
\[
 Z^{\kappa/2+\epsilon(1-A_0)+o(1)} .
\]

Use successively smaller fixed $\epsilon$ and choose the
scales sufficiently large for each resulting order. This
leaves $Z^{o(1)}$ frequencies with $\sum_n |c_n|\le Z^{o(1)}$.
For every representative at least one of the corresponding sums
has the required magnitude up to a factor $Z^{o(1)}$. Choose a
frequency that works for the largest number of representatives.
This preserves the count exponent and gives a common test with
each fixed seminorm $U^{o(1)}$. The scale $N$ has limiting length
$x_1$ to base $U$ by Section~\ref{sec:notation}.

\paragraph{The two families of zeros.}
For either fixed character the twisting characters on these
parameters have primitive conductor norms
\[
 \N\mathfrak f_{\widetilde u}
     \ll_{\mathbb K,S} q_{\operatorname{rad}(\widetilde u)}
     \le q_{\widetilde u}\le U
\]
by \cite[Proposition~3.1(iii), (3.2)]{HuQRH}.
If two inducing characters agree, the quotient of their
parameters is a sixth power in $\mathbb K^\times$ by the same
proposition. Their exterior valuations lie between zero and
five, so they are equal at every exterior prime. With the
fixed unit class of Section~\ref{v4norm:arithmetic} this gives
the same reduced parameter. Thus the twists are distinct
within each family. Let
$n_{\mathbb K}=[\mathbb K:\Q]$ and fix an integer
$k\ge100n_{\mathbb K}$. For $0<\epsilon'<1/8$ the number of
parameters for which either family has a zero in
\[
  \Re s\ge3/4+\epsilon',\qquad |\Im s|\le4U^{1/k}
\]
is
\[
 \ll_{\epsilon',k}
  (U^{1+n_{\mathbb K}/k})^{1/4+1/100}=O_{\epsilon',k}(U^{.263})
\]
by \eqref{v4shift:twistcount}. Since $j_{\rm red}/\tau>.3$,
each fixed finite list of these exclusions leaves the count
exponent unchanged.

For every positive integer $k$ use the two maximal real
parts up to height $U^{1/k}$, with lower cutoff $1/2$, in
the partition of Lemma~\ref{v4mix:center}. Apply the preceding
zero exclusions only for $k\ge100n_{\mathbb K}$.
Impose successively more fixed $k$'s and successively smaller
positive tolerances, choosing the scales so that the discarded
counts are negligible and the number of classes is $U^{o(1)}$.
Take a largest class and pass to subsequences for each $k$.
The two resulting limits decrease with $k$ to numbers
$\sigma_1,\sigma_2\le3/4$. Put
\[
 \sigma=\max(\sigma_1,\sigma_2)=3/4-\delta/2 .
\]

For any fixed $\epsilon>0$, some fixed $k$ now gives a
zero-free box to the right of $\sigma+\epsilon/2$ through
height $U^{1/k}$ in both families. Apply
Lemma~\ref{v4shift:buffer} through height $U^{1/(2k)}$,
with all fixed shifts of ordinates absorbed by the remaining
height. Letting $\epsilon$ decrease, the common prime test
gives
\[
 (.5-d_p)x_1\le(.5-\delta)x_1,\qquad
 0\le\delta\le d_p<1/2,\qquad \sigma>1/2 .
\]
The family attaining the maximum has zeros with real part
$\sigma+o(1)$ at height $U^{o(1)}$ by taking $k$ to infinity
sufficiently slowly. This is the selection in Lemma~\ref{v4mix:center}.

For $F_m,I_r,I_s$ keep the original tests and omissions of
each representative. Lemma~\ref{v4shift:buffer} applies
pointwise, since their lengths to base $U$ are at most $X'/\tau<7$
and every omitted ideal has polynomial norm by $\tau>.14$.
Converting back to base $Z$ gives
\[
 l_m+l_r+l_s\le(\sigma-1/2)(m+r+s)=(1/4-\delta/2)i .
\]
The limiting magnitudes were common to the original class.
We may therefore apply this inequality in \eqref{v4marks:contribution}
with the original $j,\rho_R$.
\end{proof}

\subsection{The fixed-prime inequality for the reduced count}

Combine \eqref{v4marks:contribution} and the multiplicity bound
\eqref{poolred20} with the upper lengths in \eqref{v4tail:lengths}.
The resulting expression for $a\tau-j_{\rm red}$ contains one
term for each $\p\mid R$. We verify its sign uniformly in the
two parameters of the count.

\begin{lemma}[The local inequality for the reduced count]\leavevmode\label{v4marks:digit}
\resultmark{Lemma}{The local inequality for the reduced count}
Put $\alpha=113/204$, $L_*=79/68$ and
$a=\alpha+L_*\delta-\widetilde c$. On the rectangle
$0\le\delta\le .032$, $0\le\widetilde c\le .002$, every local
choice at a prime of $R$ satisfies
\begin{equation}\label{v4marks:E}
 E=W+(a-1/2)T-k/4+(1/4-\delta/2)V+a\widehat q_\p-Q_\p
       \le0 .
\end{equation}
\end{lemma}

\begin{proof}
The variables $T,V,W,k,\widehat q_\p,Q_\p$ are independent
of $\delta,\widetilde c$. Since $E$ is affine in these two
parameters and $.55<a<.592$ on the rectangle, it suffices
to check the four corners.

\paragraph{The finite choices.}
Use the first list of local terms in the proof of
Lemma~\ref{v4tail:ledger}. For types $T$ and $\mathfrak f$
take $i_d=0,e+1$, using the value of $e$ after the possible
change for $\mathfrak f$. For $\mathcal C,\mathcal D_m$ use
the restrictions in that list and take
\[
 N_0=\lfloor(L_1+2)/6\rfloor,\quad i_d=(e+1)\one_{N_0=0},
 \qquad
 L_1\in
 \begin{cases}
   \{0,1,3\}&N_0=0,\\
   \{4,6,7,9\}&N_0=1.
 \end{cases}
\]
Here $N_0$ is the integer denoted by $N$ in that proof.
After the final substitution there, write the resulting
quantities as $w,k,\ell',P,S_0,H$, with $S_0$ the new local
value of $S$.

For $t_{\rm loc}=2P+S_0\bmod6$ the second list in the same
lemma gives $(K_1,H_\theta,c_1,n_1)$ as follows.
\[
 \begin{array}{c|cc|c}
  \text{case}&K_1&H_\theta&(c_1,n_1)\\ \hline
  t_{\rm loc}=0,\ \text{inactive}&0&0&\{0,1\}^2\\
  \text{active},\ a'=0&-2&\one_{t_{\rm loc}\in\{0,4\}}/2&(0,0)\\
  t_{\rm loc}=4,\ a'=1,3,4&
     a'-2&\lfloor a'/3\rfloor-\one_{3\mid a'}/2&(0,0)
 \end{array}
\]
Compute, using least residues,
\[
 \begin{aligned}
 a_\p&=(P+K_1+c_1+3n_1\bmod6),&
 \epsilon_\p&=\one_{a_\p\ne0},\quad
 h_\p\in\{0,\ldots,1-\epsilon_\p\},\\
 \widehat q_\p&=(S_0+(a_\p-1)\epsilon_\p-h_\p\bmod6),&
 Q_\p&=\one_{\widehat q_\p\ne0},\\
 V&=-2w-K_1+\ell'-c_1-3n_1,&
 T&=-k+V+w+\epsilon_\p+h_\p,\\
 W&=1-H-H_\theta-(c_1+h_\p)/2-n_1 .
 \end{aligned}
\]
At a corner write $\delta=d/125$, $\widetilde c=f/500$,
$d=0,4$, $f=0,1$. All entries in the following calculation
are integers after scaling. Set $a_\#=25500a=14125+237d-51f$.
Then
\[
 25500 E=25500(W-k/4-Q_\p)+(a_\#-12750)T
                    +(6375-102d)V+a_\#\widehat q_\p .
\]

Taking the maximum at each corner $(d,f)$ gives
\[
 \setlength{\arraycolsep}{4pt}
 \begin{array}{c|rr|rrrr}
 \text{family}&\text{first}&\text{total}
      &(0,0)&(0,1)&(4,0)&(4,1)\\ \hline
 T&2&8&-12750&-12750&-12750&-12750\\
 \mathfrak f_{0,3}&8&40&-10875&-11181&-3963&-4269\\
 \mathfrak f_2&2&2&-31875&-31875&-31875&-31875\\
 \mathfrak f_3&8&26&-10875&-11181&-3963&-4269\\
 \mathcal C_0&5&20&-10875&-11181&-3963&-4269\\
 \mathcal C_1&8&45&-55500&-55806&-47364&-47670\\
 \mathcal D_0&6&21&-10875&-11181&-3963&-4269\\
 \mathcal D_1&4&23&-100125&-100431&-90765&-91071
 \end{array}
\]
The last four subscripts denote $N_0$. For example at $(d,f)=(4,0)$
one maximum is attained for
$(k,V,T,W,\widehat q_\p,Q_\p)=(0,-3,2,-1,4,1)$, giving
\[
 -51000+2(15073-12750)-3(6375-408)+4\cdot15073=-3963 .
\]
This handles all $185$ choices.

Fix the first tuple. Increasing an inactive $n_1$ by two or
an active index at $t_{\rm loc}=4$ by six preserves the residues
and subtracts six from $V,T$. The exponent $H_\theta+n_1$
does not decrease, including at the step from zero to six.
Since the coefficients of $V,T$ in \eqref{v4marks:E} are
positive, the inequality persists.

\paragraph{The four infinite ranges of the first tuple.}
Use the triples $(u_0,H_1,w_1)$ from Lemma~\ref{v4tail:ledger},
so that $\ell'\le w+u_0$, $H\ge H_1$, $w\ge w_1$.
For every choice in the second list, $K_1\ge-2$ and
$\epsilon_\p+h_\p\le1$.
Consequently
\[
 V\le-w_1+u_0+2<0,\qquad T\le u_0+3,\qquad W\le1-H_1.
\]
Here $u_0+3\ge0$. Also $a-1/2<.092$,
$1/4-\delta/2\ge.234$ and
$a\widehat q_\p-Q_\p\le\max(0,5\cdot .592-1)$.
Dropping $-k/4$ therefore gives
\[
 \begin{gathered}
  E\le 1-H_1+.092(u_0+3)+.234(-w_1+u_0+2)+5\cdot .592-1,\\
  \begin{array}{c|rrr|r}
   \text{family}&u_0&H_1&w_1&\text{upper bound}\\ \hline
   \mathfrak f,\ j\ge4&-3&2&9&-1.380\\
   \mathfrak f,\ j=0,\ \ell'\ge4&-3&3/2&7&-.412\\
   \mathcal C,\ N_0\ge2&3&5&12&-3.126\\
   \mathcal D_4,\ N_0\ge2&5&7&16&-5.410
  \end{array}
 \end{gathered}
\]
This exhausts the choices of the first tuple.
\end{proof}

\subsection{The rational bound}

In the range of Lemma~\ref{lem:count20} the prime sum from
Lemma~\ref{v4marks:common} imposes an upper bound on the number
of distinct twists. We first express the lower bound on that
number in terms of $\ell$ and $\delta_A$. We then choose the
marked primes so that the two bounds are incompatible.

\begin{auxlemma}[Lower bound for the number of distinct twists]\leavevmode\label{ex:15:count}
\resultmark{Lemma}{Lower bound for the number of distinct twists}
Assume the hypotheses of Lemmas~\ref{v4marks:select},
\ref{v4marks:pool} and~\ref{v4marks:common}, including $d_p<1/2$.
For the selected $\delta$ put
\[
  t=\delta_A/\ell,\qquad
  a=\frac{113}{204}+\frac{79}{68}\delta-(1+3\delta)c .
\]
If $0\le\delta\le .032$ and $0\le(1+3\delta)c\le .002$, then
\[
 a\tau-j_{\rm red}\le
      \left(\frac{56+15\delta}{51}-t\right)\ell-(1+3\delta)c p' .
\]
\end{auxlemma}
\begin{proof}
Put $\alpha=113/204$, $L_*=79/68$,
$\widetilde c=(1+3\delta)c$. Then $.55<a<.592$ by
Lemma~\ref{v4marks:digit}.
Insert the bound for $l_m+l_r+l_s$ from
Lemma~\ref{v4marks:common} into \eqref{v4marks:contribution} to obtain
\[
 .27\le [W]-2.145G-5\lambda_0/12-p/2
           +j-\rho_R+b/4-t\ell+(1/4-\delta/2)i .
\]
The multiplicity estimate \eqref{poolred20} gives
$j-\rho_R\le j_{\rm red}+z-Q+\xi$. Therefore
\[
 \begin{aligned}
 a\tau-j_{\rm red}
 &\le(a-1/2)p+b/4+(1/4-\delta/2)i-.27-t\ell\\
 &\quad+[W]+a[\widehat q]-Q-2.145G-5\lambda_0/12
                         -(6a-1)(z+\xi).
 \end{aligned}
\]
The term $\rho_R$ cancels, leaving $-Q$ from counting the
choices of $R$ for each reduced parameter.

Use the upper bounds $p\le p'+[T]+6G-\lambda_0$,
$b\le y'-[k]$ and $i\le X'+[V]$ from \eqref{v4tail:lengths}.
All three coefficients are positive. Dropping
$-(a-1/2)\lambda_0$ gives
\[
 \begin{aligned}
 a\tau-j_{\rm red}
 &\le (a-1/2)p'+y'/4+(1/4-\delta/2)X'-.27-t\ell+[E]\\
 &\quad +(6(a-1/2)-2.145)G-5\lambda_0/12-(6a-1)(z+\xi)
 \end{aligned}
\]
with $E$ as in \eqref{v4marks:E}. Lemma~\ref{v4marks:digit}
gives $[E]\le0$. Since $6(a-1/2)<.552<2.145$ and $6a>1$,
the second line is nonpositive as well.

Use
\[
 L_*(102/275)=(237/275)/2,\qquad
 (\alpha-1/2)(102/275)+(38+237)/1100=.27 .
\]
Substituting $p'=102/275+5\nu$, $X'=237/275+10\nu$,
$y'=38/275+\nu$ and $\ell=11\nu/4$ gives
\[
 \begin{aligned}
 &(a-1/2)p'+y'/4+(1/4-\delta/2)X'-.27-t\ell\\
 &\qquad=\left(\frac{56+15\delta}{51}-t\right)\ell
                    -(1+3\delta)c p' .
 \end{aligned}
\]
This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:qrh20}]
First work over $\mathbb K\supset\mu_{12}$. For finite-order
characters and their norm twists use \cite[Corollary~1.2]{E}
as in Section~\ref{qrh20} and Lemma~\ref{ex:03:descent}.
In the remaining case remove the global norm twist.
Choose $S$ as in Section~\ref{v4ref:initial}, including all
the primes required by Proposition~\ref{v4high:comparison},
before fixing generators and tests. The angular vector of
$\Lambda$ has entries $\pm1$. Hence one of $\psi,\bar\psi$
satisfies
\[
 \mathbf m(L)\ne0,\qquad L=\bar\Lambda\bar G_{\rm fin}\psi .
\]
Use this orientation, as required for the inverse moment in
Section~\ref{v4shift:setup}. Conjugation reflects the ordinates
and a norm twist translates them, preserving $\beta_\psi$.

Take
\[
 \nu=.0000768,\qquad \ell=.0002112,\qquad
 \kappa=10^{-11},\qquad J=13\,825\,800\,000,\qquad
 K_0=.138258 .
\]
Use $I^\dagger_{\mathcal P}$ of \eqref{v4ref:raw}--\eqref{v4ref:marks}
with the original norm tests of Section~\ref{v4ref:initial}.
Choose nonnegative $W_j^{\rm pr}\in C_c^\infty(1,2)$ on
pairwise disjoint compact subintervals, each of integral
one for $dt/t$. The number $J$ is finite and fixed.
The test $W_1$ of \eqref{v4ref:raw} is independent of these
prime tests. We have $y'-K_0>6\cdot10^{-7}$. If
$\Delta=\beta_\psi-b_2+\nu/2>0$, put $h=1-x$ and choose
\[
  0<\omega<\min\{\Delta/2,(y'-K_0)/40,h/1200,\kappa/80\}
\]
as in \eqref{v4high:saving}. Since
$C_x(\beta_\psi)+y'/2=.27+\Delta$, the error in
\eqref{v4high:main} after multiplication by $Y^{1/2}$ is
$O(Z^{.27+\Delta-\omega})$. Proposition~\ref{v4high:comparison}
applies the Mellin transform to the principal integral
with the marks removed. By \eqref{v4high:force} we have
on a sequence
\begin{equation}\label{force20}
 |Y^{1/2}I^\dagger_{\mathcal P}|\ge Z^{.27+\Delta/2}.
\end{equation}
From the unmarked comparison, Proposition~\ref{prop:v4prelim}
gives $\beta_{\rm in}=171/200$ for both characters in
\eqref{v4tail:columns} with every finite twist, and for
$\zeta^6$ of \eqref{v4ref:zeta}, as required by
\eqref{v4tail:cases}.
Apply Lemma~\ref{v4marks:select} with $\epsilon_0=\Delta/2$.

\paragraph{Bounds for the retained lengths.}
The definitions of $A,B,\eta$ and \eqref{v4tail:lengths} give
\[
 \begin{aligned}
 p&=p'+[V-k+w]+A-B-\lambda_0+\eta,\\
 i-m&=X'+[V]-B-m,\qquad b=y'-[k]-\Delta_b .
 \end{aligned}
\]
By \eqref{v4tail:cost} we have
\[
 k\le12C_\p,\quad -V\le48C_\p,\quad Q_\p\le12C_\p,\quad
 V-k+w+Q_\p\le3C_\p .
\]
In particular $-V+k-w\le60C_\p$. Combining with
\eqref{loss20} gives
\begin{equation}\label{v4marks:lengths}
 \begin{gathered}
 Q\le13\ell,\qquad
 p\ge p'-60\ell>.3586,\qquad p+Q\le p'+3\ell<.372,\\
 b\ge y'-12\ell>.1357,\qquad i-m\ge X'-48\ell>.8524.
 \end{gathered}
\end{equation}
For example $p+Q\le p'+3[C_\p]+A+\eta$, and
$X'-(i-m)\le48[C_\p]+B+m$. We used the slightly weaker
$Q\le13\ell$ for consistency with the later comparison.
Since $l_s\le s/4$, the definition of $\delta_s$ gives
\[
 \begin{aligned}
 j&\ge p/6+5Q/6+s/3-2\delta_s
       \ge (p+i-m)/6-2\ell>.201,\\
 p-6z&\ge(6j-p)/5>.16
 \end{aligned}
\]
by $2s\ge i-m$ and Lemma~\ref{v4marks:pool}. In particular
the norm exponent after removing the first sixth power
is bounded away from zero.

\paragraph{The size of a marked prime sum.}
Put $t=\delta_A/\ell\in[0,1]$. By \eqref{loss20} and
\eqref{v4marks:support},
\[
 K_0-K\le y'-b=[k]+\Delta_b\le12(1-t)\ell,\qquad
 K\ge K_0-12(1-t)\ell>.1357 .
\]
Thus $\mathcal I$ is nonempty. Apply Lemma~\ref{v4marks:pool}.
Since $0\le\xi\le Q$, $[\widehat q]\le5Q$, and $\rho_R\le\ell$,
\[
 \begin{aligned}
 .14&<.16-78\ell<\tau\le p+5Q<.372+52\ell<.383,\\
 j_{\rm red}/\tau&\ge(j-z-\ell)/\tau
           >(.201-.063-\ell)/.383>.3 ,
 \end{aligned}
\]
where $z\le p/6<.063$. For the prime sum of largest limiting
magnitude exponent in Lemma~\ref{v4marks:common} we have
\[
 d_p\le\frac{2t\ell}{K_0-12(1-t)\ell}
       \le .000056004+.002999154t.
\]
Indeed the middle function is concave since $K_0>12\ell$.
Writing $d_1=2\ell/K_0$, its tangent at one is
$6d_1^2(1-t)+d_1t$. Direct substitution gives
$6d_1^2<.000056004$ and $d_1<.003055158$.

By Lemma~\ref{v4marks:common} we therefore obtain a common prime
test of length $0<x_1=\kappa/\tau<10^{-10}$ and
$\sigma=3/4-\delta/2$ with $0\le\delta\le d_p$.

\paragraph{The count across the fixed prime sets.}
Use
\[
 \alpha=113/204,\qquad L_*=79/68,\qquad
 c=.00062459-.000568823t,\qquad
 a=\alpha+L_*\delta-(1+3\delta)c .
\]
Here $\widetilde c=(1+3\delta)c<.002$ and $\delta<.032$.
Lemma~\ref{ex:15:count} yields
\[
 a\tau-j_{\rm red}\le
    \left(\frac{56+15\delta}{51}-t\right)\ell
                    -(1+3\delta)c p'\le0 .
\]
For the last inequality, substitution gives
\[
 \frac{56}{51}\frac{\ell}{p'}<.00062459,\qquad
 \frac5{51}\frac{\ell}{p'}<.000055767 .
\]
Interpolating between $t=0$ and $t=1$ gives
$c\ge(56/51-t)\ell/p'$, and $15/51\le3(56/51-t)$
throughout $[0,1]$.

We have proved $j_{\rm red}/\tau\ge a$. This contradicts
Lemma~\ref{lem:count20} on the distinct reduced parameters
with $x=x_1$.
Consequently $\beta_\psi\le b_2-\nu/2$ over $\mathbb K$,
which is \eqref{eq:qrh20} since $\nu/2=3/78125$.

\paragraph{Descent, including the Gaussian case.}
Apply Lemma~\ref{ex:03:descent} with
$\mathbb K=F(\mu_{12})$ for an arbitrary number field $F$.
We recall the factorization here to specify which local factors
may be omitted. The group
$\mathcal G=\operatorname{Gal}(\mathbb K/F)$ is abelian.
Use restriction by the norm and induction of local factors
\cite[\S1, (2.3.5), (3.3.2)]{TateWeil}.

For the calculation
including the ramified factors see \cite[\S29.1]{ERH1922}.
The Euler products give
\[
 L_{\mathbb K}(s,\psi\circ N_{\mathbb K/F})
     =\prod_{\theta\in\widehat{\mathcal G}}L_F(s,\psi\theta)
\]
with all factors at places ramified for the extension or for
$\psi$ omitted on both sides. Indeed, if $\p$ is one of the
remaining primes and its Frobenius has order $f$,
then for $X=\psi(\p)q_\p^{-s}$ the product of the local
denominators on the right is
\[
 \prod_{\theta\in\widehat{\mathcal G}}
       (1-\theta(\operatorname{Frob}_\p)X)
   =(1-X^f)^{|\mathcal G|/f},
\]
which is the product over the primes above $\p$ on the left.
Continue the identity into the open strip. All factors are
holomorphic there and the omitted local factors are regular
and nonzero. The trivial $\theta$ shows that every zero of
$L_F(s,\psi)$ in the strip persists on the left.

For $F=\Q(i)$ the extension is $\mathbb K=\Q(i,\sqrt3)$
and the two factors
are $L_F(s,\psi)$ and $L_F(s,\psi\epsilon_{\mathbb K/F})$
with $\epsilon_{\mathbb K/F}$ the quadratic character.
This proves the theorem.
\end{proof}

\paragraph{Numerical comparisons.}
The moment estimates in Sections~\ref{sec:ordinary}--\ref{sec:inversereturn}
use the stated polynomial inequalities and interval endpoints.
The count in Section~\ref{count20} uses only a fixed initial
transfer for the inverse sum. In Section~\ref{exactsection20}
the dependence of that transfer on the complementary length
changes the equation for the limiting bound.

\section{The first cubic bound for the marked comparison}
\label{exactsection20}

Theorem~\ref{thm:qrh20} uses a fixed total length for the
marked primes. We now let that length approach the full
exponent $Y$ of the ordinary sum. The restriction
\eqref{second20} on the two moment lengths then determines
the cubic equation for the limiting bound.
Proposition~\ref{prop:scope20} specifies the inequalities
for which this bound is optimal.

\begin{theorem}\leavevmode\label{thm:exact20}
\resultmark{Theorem}{The explicit cubic bound}
Under the hypotheses of Theorem~\ref{thm:qrh20}, let $e_*$ be the
unique positive root of
\[
 \begin{aligned}
 P(e)={}&3264629314500-73659729167986863e\\
       &-37121892720542198800e^2-1267174272476900803125e^3 .
 \end{aligned}
\]
Then
\begin{equation}\label{eq:exact20}
 \begin{gathered}
 \beta_\psi\le B_{\rm c}:=\frac{2797}{3300}-e_*,\\
 .84753238655077338189<B_{\rm c}<.84753238655077338190 .
 \end{gathered}
\end{equation}
The number $B_{\rm c}$ has degree three over $\Q$.
\end{theorem}

\paragraph{Choice of the lengths.}
Let $P_0=102/275$, $Y_0=38/275$, $\alpha=113/204$ and
$L_*=79/68=3\alpha-1/2$. To prove the bound
$\beta_\psi\le2797/3300-e$ we take
\[
 \begin{gathered}
 \nu=2e,\qquad \ell=11e/2,\qquad Y=Y_0+2e,\qquad p'=P_0+10e,\\
 D'=173/275+12e,\qquad X'=237/275+20e .
 \end{gathered}
\]
Here $Y$ denotes the exponent $y'$ of Section~\ref{mark20}.
The marked prime divisors have total length $K_0=J\kappa$
before extraction. At the cutoff $14/25$ we have
\[
 B_1=B_2=2797/3300-e,\qquad D'/3+(X'-Y)/12=.27+\ell .
\]

\subsection{Uniform estimates for the number of twists}
Lemma~\ref{v4marks:select} gives the number of twists before
removing sixth powers. To apply Lemma~\ref{v4mix:moment} we need
a lower bound after this reduction and a common prime sum
of positive length. We derive both bounds uniformly for
\[
 .000080\le2e\le.000090,\qquad
 .13826\le K_0<Y,\qquad 0<\kappa\le10^{-11}.
\]
The numerical inequalities below also hold at $K_0=Y$.
We keep $K_0<Y$ when applying the estimates for the marked sum.

Work first over a field containing $\mu_{12}$, with the
choice of characters in the proof of Theorem~\ref{thm:qrh20}.
The finite-order theorem \cite[Theorem~1.1 and Corollary~1.2]{E}
already gives the assertion for finite-order characters and
their global norm twists, as in part~(1) of \ref{hyp:v4}.
In the remaining case suppose that
$\Delta=\beta_\psi-2797/3300+e>0$. For fixed $J,\kappa$
we shall apply Proposition~\ref{v4high:comparison} and then
Lemma~\ref{v4marks:select} with $\epsilon_0=\Delta/2$.
We verify the required estimates before specifying $J$.

\paragraph{Bounds for the exceptional terms.}
We have $\nu<1/7000$, $23(.855-2797/3300+e)<.18$,
$D'<.630$, $v'=2(14/25+Y)-1<.397$, $Y+v'<.54$ and $2Y<p'$.
In \eqref{v4high:boundary} we have $b(Y)-b_{\min}\ge37/1400000$.
The exponent for the exceptional set and the additional
exponent in the fourth moment satisfy
\[
 .105(Y+X')+D'/4<.262512,\qquad
 H_*=\frac{(2Y+2K_0-p'+6\kappa)_+}{16}<.01137 .
\]
Let $p'_\pm$ denote the values of $p'$ at the endpoints of the
$\nu$ interval, with the plus sign denoting the larger value.
Use the same convention for the other lengths. In
\eqref{v4tail:sharp} and \eqref{v4tail:short} we can take the
convex majorants
\[
 \begin{aligned}
 R_1(q)={}& A_0(q)p'_+ +qX'_+/2+.02(6A_0(q)-2.145)_+\\
 &+(1-q/.4)(D'_+-.54)/3+(4Y_+-p'_-+6\cdot10^{-11})/16,\\
 R_2(q)={}& Y_+/4+B(q)p'_+ +.244qX'_+ +.02(6B(q)-2.145)_+\\
 &+.5625(.4-q)_+(D'_+-.54).
 \end{aligned}
\]

Here $A_0$ is affine through $(0,481/882)$ and $(.4,11/42)$,
and $B(q)=.32+.36(1/12+(25/24)(.5-q))$.
Direct substitution gives
\[
 \begin{array}{c|rrrr}
 q&0&.26&.4&.5\\ \hline
 R_1(q)&<.266302&<.268507&&\\
 R_2(q)&&<.269656&<.266271&<.269796
 \end{array}
\]
Convexity bounds $R_1$ on $[0,.26]$ and $R_2$ on
$[.26,.4]$ and $[.4,.5]$ by the corresponding endpoint
maxima, all strictly below $.27$. We can use
\eqref{v4tail:sharp} throughout the indicated parameter range.
Indeed Proposition~\ref{prop:v4prelim} gives $171/200$ for
all finite twists of $\overline{\Phi_b}$, and
$\kappa\le10^{-11}$ by construction.

\paragraph{The two long inverse sums.}
Put
\[
 p_-=p'_- -60\ell_+,\quad p_+=p'_+ +3\ell_+,\quad
 i_-=X'_- -48\ell_+,\quad j_-=(p_-+i_-)/6-2\ell_+ .
\]
The local inequalities in \eqref{v4tail:cost} and
\eqref{loss20} give, as in the derivation of \eqref{v4marks:lengths},
\[
 \begin{gathered}
 Q\le12[C_\p]\le12\ell,\qquad p\ge p_->.35645,\\
 p+Q\le p_+<.37211,\qquad i-m\ge i_->.85073 .
 \end{gathered}
\]
Let $s$ be the length of the longer inverse sum.
The inequalities $l_s\le s/4$, $2s\ge i-m$ and $\delta_s\le\ell$
give
\[
 j\ge p/6+5Q/6+s/3-2\delta_s
 \ge j_->.20070,\qquad (6j_--p_+)/5>.16642 .
\]

Here $j$ is the count exponent to base $Z$ before reduction.
For the lengths $z,\xi$ of the sixth roots in \eqref{v4marks:roots},
Lemma~\ref{v4marks:pool} gives
\[
 p-6z\ge(6j-p)/5>.16,\qquad 0\le\xi\le Q,\qquad z\le p_+/6 .
\]
Since $Q\le[\widehat q]\le5Q$, we have
$[\widehat q]-6\xi\ge-5Q$. Using also $\rho_R\le\ell$ gives
\[
 \begin{aligned}
 .14&<.16-60\ell<\tau\le p+5Q\le p_++48\ell<.384,\\
 j_{\rm red}/\tau&\ge(j_--p_+/6-\ell)/.384>.3 .
 \end{aligned}
\]
In particular $X'/\tau<7$. Together with $K>0$, verified
below, these inequalities allow us to apply
Lemma~\ref{v4marks:common} and discard the exceptional
twists without changing the exponent of the count.

\paragraph{The marked prime sum.}
Put $t=\delta_A/\ell\in[0,1]$. By \eqref{v4marks:support}
and \eqref{loss20} the marked primes remaining in the ordinary
sum have total length $K$ with
\[
 K_0-K\le [k]+\Delta_b\le12(1-t)\ell,\qquad
 K\ge K_0-12\ell>.13528 .
\]
The two affine functions corresponding to those of
Lemma~\ref{lem:count20} are now
\begin{equation}\label{eq:cd20}
 c(t)=(56/51-t)\ell/p',\qquad
 d(t)=6d_1^2(1-t)+d_1t,\qquad d_1=2\ell/K_0 .
\end{equation}

Indeed, choosing the prime sum with the smallest deficit
as in Lemma~\ref{v4marks:common} gives
\[
 d_p\le 2t\ell/K\le \frac{2t\ell}{K_0-12(1-t)\ell}\le d(t),
\]
where the last inequality uses the tangent at $t=1$ to the
concave function $d_1t/(1-6d_1+6d_1t)$. The common prime
sum has length $x_1=\kappa/\tau<10^{-10}$, and the two
abscissae give $\sigma=3/4-\delta/2$ with $0\le\delta\le d_p$.
Since $\ell/p'$ increases with $e$ and $K_0\ge.13826$, we have
\[
 c(t)\le .000732(1-t)+.000066t,\qquad
 d(t)\le .000077(1-t)+.003581t .
\]

\begin{auxlemma}[The count after removing sixth powers]
\leavevmode\label{ex:16:count}
\resultmark{Lemma}{The count after removing sixth powers}
For the family obtained in Lemma~\ref{v4marks:common},
the exponent of the number of distinct reduced parameters
to base $Z^\tau$ satisfies
\[
 \frac{j_{\rm red}}{\tau}\ge j_0,\qquad
 j_0=\alpha+L_*\delta-(1+3\delta)c(t)\ge\alpha+\delta-c(t).
\]
\end{auxlemma}
\begin{proof}
The second inequality follows from $3c(t)<L_*-1$.
We have $\delta<.032$, $(1+3\delta)c(t)<.002$ and
$.55<j_0<.592$. Therefore Lemma~\ref{v4marks:digit} applies
with $a=j_0$. Inserting \eqref{poolred20} and
$l_m+l_r+l_s\le(1/4-\delta/2)i$ into
\eqref{v4marks:contribution} as in Section~\ref{mark20} gives
\[
 \begin{aligned}
 j_0\tau-j_{\rm red}
 &\le (j_0-1/2)p'+Y/4+(1/4-\delta/2)X'-.27-t\ell+[E]\\
 &\quad +(6(j_0-1/2)-2.145)G-5\lambda_0/12-(6j_0-1)(z+\xi)\\
 &\le\left(\frac{56+15\delta}{51}-t\right)\ell-(1+3\delta)c(t)p'\\
 &=\delta\ell\left(\frac{15}{51}-3\left(\frac{56}{51}-t\right)\right)
 \le0 .
 \end{aligned}
\]
Here $E$ is the local expression in \eqref{v4marks:E},
so $[E]\le0$. Also $6(j_0-1/2)<2.145$, $6j_0>1$
and $3(56/51-t)\ge15/51$. This proves the first inequality.
\end{proof}

\subsection{Endpoints of the two moment ranges}
We compare the lower bound in \eqref{v4mix:lower} with the
ordinary and inverse moment estimates of
Lemma~\ref{v4shift:base}. The argument leading to
\eqref{necessary20} applies with the functions in
\eqref{eq:cd20}, but the inverse length near $s=.2130$
requires a change of scale.

By Lemma~\ref{ex:16:count}, at the scale $U=Z^{\tau+o(1)}$
of Lemma~\ref{v4marks:common} we may restrict to
$U^{j_0+o(1)}$ distinct sixth-power-free parameters $u$
in one unit sector. The common prime sum uses $\Phi_1$.
Both $\Phi_i\bar\Lambda\bar G$ have nonzero angular vector
by the choice of characters in that lemma.

Apply Lemma~\ref{v4mix:moment} as in the proof of
Lemma~\ref{ex:14:lengths}, taking $F,I$ from the same
family attaining the larger abscissa. From now on $z$ denotes
the total length of the copies of the prime sum.
For $D=2l$ with $l\in\Sigma(F)$ or $D=l$ with $l\in\Sigma(I)$
and any fixed nonnegative integer $z/x_1$, the exponent of
the second moment is bounded below by
\[
 j_0+(.5-\delta)D+(.5-d_p)z
 \ge\alpha-c(t)+(D+z)/2-d_pz+\delta(1-D).
\]

At $z=0$ compare the ordinary and inverse bounds of
Lemma~\ref{v4shift:base} with the first expression. This gives
\[
 \begin{gathered}
 \Sigma(F)\subset[0,L],\qquad
 \Sigma(I)\subset[0,2L]\cup[C,11],\\
 L=\frac{1-j_0}{1-2\delta}\le1-\alpha+c(t),\qquad
 C=\frac{3j_0-1/2}{1+3\delta}=L_*-3c(t),\\
 2L<.893622,\qquad C>1.15956 .
 \end{gathered}
\]
Indeed the two alternatives for an inverse length come from
$j_0+(.5-\delta)l\le\max(1,(1+5l)/6)$.
Set $b=\max\Sigma(F)$ and $r=\max(\Sigma(I)\cap[0,2L])$.
Since $b+r\le3L<10$, Lemma~\ref{v4mix:gap} gives
\eqref{second20}. In particular
\[
 \begin{gathered}
 b+r\ge C,\quad 2b\ge2(C-2L),\quad r\ge C-L,\qquad
 .52<D<.894\quad (D=2b,\ r),\\
 s_F^{\rm act}=1-2b,\qquad s_I^{\rm act}=1-r,\qquad
 s_F^{\rm act}+2s_I^{\rm act}\le 3-2L_*+6c(t).
 \end{gathered}
\]

\begin{auxlemma}[Lower bounds for the complementary lengths]
\leavevmode\label{ex:16:lower}
\resultmark{Lemma}{Lower bounds for the complementary lengths}
With $s_F^{\rm act},s_I^{\rm act}$ as above, we have
\[
               s_F^{\rm act}>.212759,\qquad s_I^{\rm act}>.2130 .
\]
\end{auxlemma}
\begin{proof}
Take $D=2b$ or $D=r$.
If $s=1-D\le.2130$, take $z=x_1\lfloor s/(2x_1)\rfloor$.
Then $D+z<1$, $D+2z-1+6x_1\ge4x_1$ and $z<.107$.
By \eqref{v4shift:product},
\[
 \alpha-c(t)+(D+z)/2-d_pz\le1+(D+2z-1+6x_1)/4 .
\]
For this comparison retain the bound on $d_p$ before taking
the tangent in \eqref{eq:cd20}. Since $.214p'<K_0-12\ell$,
\[
 c(t)+.107d_p
 \le c(0)-t\ell/p'+.214t\ell/(K_0-12\ell)\le c(0).
\]
Cancelling $z/2$ therefore gives
\[
 s\ge4\alpha-2-4(c(t)+.107d_p)-6x_1
 \ge4\alpha-2-4c(0)-6\cdot10^{-10}>.212759 .
\]
The strict inequality uses $c(0)\le(56/51)\ell_+/p'_+$.
Thus the ordinary length is in the range $s\ge.2125$ of
Lemma~\ref{lem:newordinary}.

For $D=r$ suppose that $.212759<s\le.2130$. Put
\[
 H=\frac{1-s}{.787},\qquad U'=U^H,\qquad x'=x_1/H .
\]
Thus $1\le H<1.000307$, $D/H=.787$ and $0<x'\le10^{-10}$.
By positivity we can extend the sum over $q_u\le U$ to
$q_u\le U'$. Apply Lemma~\ref{lem:inverse20}
with $s'=.2130$, $\gamma'=.002<\Gamma(.2130)=.003495$,
$a'_0=x'\lfloor .009/x'\rfloor$, and
\[
 z'_0=x'\left\lfloor
       \frac{s'+11/102-2\gamma'-.00001}{x'}\right\rfloor,
 \qquad z'=z'_0-2a'_0,\qquad z=Hz' .
\]
The integer $n=z'/x'=z/x_1$ is positive. The limiting lengths
of the inverse and prime sums in base $U'$ are $D/H,x'$,
respectively.

We keep the same characters, omitted Euler
factors and smooth weights. Each fixed seminorm is
$(U')^{o(1)}$ and the norms of the ideals of excluded primes
are $(U')^{O(1)}$. Fix $n$ at the limiting lengths as in
\eqref{v4mix:lower} and apply the local estimate with an
arbitrarily small fixed positive addition to the exponent.
Returning to base $U$ gives
\[
 \begin{aligned}
 z&\le H(.2130+11/102-.00001-.018-.004+4x')<.299,\\
 H\{\alpha-\gamma'+(D/H+z')/2\}
 &<\alpha-.0018+(D+z)/2 .
 \end{aligned}
\]
Indeed $(1.000307-1)(\alpha-.002)<.0002$.
The affine function $c(t)+.299d(t)$ is less than $.00114$
at both endpoints, so this upper exponent contradicts
the lower bound in \eqref{necessary20}.
\end{proof}

By \eqref{second20} it remains to find thresholds $s_F(t),s_I(t)$
such that
\[
      s_F(t)+2s_I(t)\ge3-2L_*+6c(t)
\]
and to exclude $s_i^{\rm act}\le s_i(t)$ separately for
$i=F,I$ in the ranges of Lemma~\ref{ex:16:lower}.
For $G=s/4-11/204+\gamma$ we have
\[
       3/4+D/4+z/2-G=\alpha+(D+z)/2-\gamma .
\]
Since $D\le1$ and $d_p\le d(t)$, this upper exponent
contradicts \eqref{necessary20} if $\gamma>c(t)+d(t)z$.

\subsection{The limiting equation for the two slopes}
The ordinary and inverse estimates in
Lemmas~\ref{lem:newordinary} and~\ref{lem:newinverse} bound
$s_i+4\gamma_i$. We first determine the limiting $s_i$ for which
these estimates can contradict \eqref{ineq20}. This gives
a necessary equation for equality in the bound on
$s_F+2s_I$ at $t=1$.

Use line~5 of Lemma~\ref{lem:newordinary} and the range
$s_I\ge.22497$ of Lemma~\ref{lem:newinverse}. The largest
initial lengths before rounding are
\[
 a_F=.011020,\qquad a_I(s_I)=.0112+.16666s_I-.03749 .
\]
Since $1.5s_i-2G_i=s_i+11/102-2\gamma_i$, the required prime
lengths $z_i$ satisfy
\[
 \begin{gathered}
 s_i+4\gamma_i\le\Xi_i,\quad \gamma_i\le\Gamma_i,\qquad
 z_i=h_i s_i+k_i-2\gamma_i,\\
 \begin{array}{c|cccc}
 i&\Gamma_i&\Xi_i&h_i&k_i\\ \hline
 F&.001122&.227778&1&11/102-.000001-.02204\\
 I&.001150&.23130&.66668&11/102-.00001-.0224+.07498
 \end{array}
 \end{gathered}
\]
Here $h_I=1-2(.16666)$. The shorter inverse range will be
treated separately in Lemma~\ref{ex:16:interpolation}. Write
\[
 \begin{gathered}
 A_i=\Xi_i/4,\qquad m_i=2+4h_i,\qquad D_i(d)=(1+m_i d)/4,\\
 S_i(c,d)=\frac{A_i(1+2d)-c-d k_i}{D_i(d)} .
 \end{gathered}
\]
Solving $\gamma_i=A_i-s_i/4=c+d z_i$ gives
\[
 s_i=S_i(c,d),\qquad
 \gamma_i=\frac{c+d(h_i\Xi_i+k_i)}{1+m_i d}.
\]

At $t=1$ we set $K_0=Y$ for the numerical comparison, so
\[
 c_1=\frac{55e}{102p'},\qquad d_1=\frac{11e}{Y}.
\]
The two bounds on $s_F+2s_I$ coincide precisely when
\begin{equation}\label{eq:cubic20}
 S_F(c_1,d_1)+2S_I(c_1,d_1)=3-2L_*+6c_1 .
\end{equation}
Let $E(e)$ denote the left side minus the right side of
\eqref{eq:cubic20}. Put
\[
 H_i=Y+11m_i e,\qquad
 N_i=p'\{\Xi_i(Y+22e)-44e k_i\}-4(55e/102)Y .
\]
Then $p'H_i S_i(c_1,d_1)=N_i$. Clearing the two distinct
denominators gives
\[
 \begin{aligned}
 p'H_FH_I E(e)
 &=N_FH_I+2N_IH_F\\
 &\quad-\{(3-2L_*)p'+6(55e/102)\}H_FH_I\\
 &=P(e)/33145019531250000 .
 \end{aligned}
\]

The polynomial $P$ is strictly decreasing on $[0,\infty)$
and takes positive and negative values, respectively, at
\[
 .00004337102498419386383469,\qquad
 .00004337102498419386383470 .
\]
Modulo $23$ it is $6+2e+2e^2+11e^3$.
Its values at $0,1,\ldots,22$, in order, are
\[
 6,21,14,5,14,15,5,4,9,17,2,7,6,19,20,6,20,13,5,16,20,14,18 .
\]
Thus this cubic has no root modulo $23$, so $P$ is
irreducible over $\Q$. This proves the degree assertion
and the bounds for $B_{\rm c}$.

\paragraph{Interpolation in the deficit on the marked primes.}
First set $e=e_*$, $K_0=Y$. Write $c_*=c_1$, $d_*=d_1$,
\[
 s_i^*=S_i(c_*,d_*),\qquad
 \gamma_i^*=A_i-s_i^*/4,\qquad z_i^*=h_i s_i^*+k_i-2\gamma_i^* .
\]
The bounds for $e_*$ give the following open intervals.
\[
 \setlength{\arraycolsep}{3pt}
 \begin{array}{c|ccc}
 i&s_i^*&\gamma_i^*&z_i^*\\ \hline
 F&(.22329107,.22329108)&(.00112173,.00112174)&(.30684975,.30684976)\\
 I&(.22677868,.22677869)&(.00113032,.00113033)&(.30934129,.30934130)
 \end{array}
\]
Both $c_1,d_1$ increase with $e$. At the simultaneous
equalities defining $S_i$ we have
$\partial_c S_i=-1/D_i(d)$ and $\partial_d S_i=-z_i/D_i(d)$,
where
\[
 z_i=\frac{h_i\Xi_i+k_i-m_i c}{1+m_i d}>0
\]
throughout this interval. Thus substitution at the rational
endpoints suffices.

Choose the same slope for $\gamma_F$ and $\gamma_I$. Put
\[
 \begin{gathered}
 u=1-t,\qquad \rho=\ell/p',\qquad \lambda=11\rho/20,\qquad
 \omega_1=d_1(1-6d_1),\\
 s_i(t)=s_i^*+4\lambda u,\quad
 \gamma_i(t)=\gamma_i^*-\lambda u,\quad
 z_i(t)=h_i s_i(t)+k_i-2\gamma_i(t)=z_i^*+m_i\lambda u .
 \end{gathered}
\]

\begin{auxlemma}[Interpolation of the two moment bounds]
\leavevmode\label{ex:16:interpolation}
\resultmark{Lemma}{Interpolation of the two moment bounds}
Let $e=e_*$ and $K_0=Y$. For $0\le t\le1$ and $i=F,I$ we have
\[
 \begin{gathered}
 s_i(t)+4\gamma_i(t)=\Xi_i,\qquad .00044<\gamma_i(t)<\Gamma_i,\\
 M_i(t):=\gamma_i(t)-c(t)-d(t)z_i(t)\ge0,\qquad
 s_F(t)+2s_I(t)\ge3-2L_*+6c(t).
 \end{gathered}
\]
Equality in either of the last two inequalities occurs only at $t=1$.
For $.2130\le s\le.22497$ put
\[
 \gamma_{\rm sh}=.001155,\qquad
 z_{\rm sh}=.22497+11/102-.00001-.018-2\gamma_{\rm sh}
                 +4\cdot10^{-10}.
\]
Then
\begin{equation}\label{eq:shortinversemargin}
 \gamma_{\rm sh}\le\Gamma(s),\qquad
 \gamma_{\rm sh}-c(t)-d(t)z_{\rm sh}>.000013 ,
\end{equation}
where $\Gamma(s)$ is as in Lemma~\ref{lem:inverse20}.
\end{auxlemma}
\begin{proof}
The first line follows from the displayed intervals for
$\gamma_i^*$ and the bound $\lambda<.000367$. The definitions give
$M_i(1)=0$, and \eqref{eq:cubic20} gives equality in the last
inequality at $t=1$. Since $c(t)=c(1)+\rho u$ and
$d(t)=d_1-\omega_1u$,
\[
 \begin{aligned}
 M_i(t)-M_i(1)
 &=u\{\omega_1 z_i^*-\rho-(1+m_i d_1)\lambda\}
    +m_i\omega_1\lambda u^2,\\
 s_F(t)+2s_I(t)-3+2L_*-6c(t)
 &=(12\lambda-6\rho)u=.6\rho u .
 \end{aligned}
\]

For clarity, the enclosure for $e_*$ gives
\[
 \begin{array}{c|cc}
 &\text{lower bound}&\text{upper bound}\\ \hline
 c_*&.00006297775&.00006297776\\
 d_*&.00345039591&.00345039592\\
 \rho&.00064237312&.00064237314
 \end{array}
\]
Using the lower bounds for $d_*(1-6d_*)$ and $z_i^*$ and
the upper bounds for $d_*$ and $\rho$ gives
\[
 \omega_1 z_i^*-\rho-(1+m_i d_1)\lambda>
 \begin{cases}
 .0000338&i=F,\\
 .0000438&i=I .
 \end{cases}
\]
Here $d_1=d_*$ and $d\mapsto d(1-6d)$ is increasing in
the stated range. Since $\rho>0$, this proves the strict
inequalities for $0\le t<1$.

Finally $\Gamma(s)\ge\Gamma(.22497)=.00115515$ and
\[
 \max_{0\le t\le1}\{c(t)+d(t)z_{\rm sh}\}
 =c_*+\max\{d_* z_{\rm sh},\,\rho+6d_*^2z_{\rm sh}\}<.001142
\]
by the same upper bounds. This proves \eqref{eq:shortinversemargin}.
\end{proof}

For the ordinary sums the same $\gamma_F(t)$ is admissible
down to $s=.2125$, and $\gamma_I(t)$ is admissible down to
$s=.22497$ for the inverse sums. On each interval the required
unrounded prime length is increasing in $s$ since $h_i>0$.

\subsection{The order of the limits}
The residue calculation in Proposition~\ref{v4high:comparison}
requires $K_0<Y$. We first decrease $e$ and then choose
$K_0$ close enough to $Y$ that the inequalities of
Lemma~\ref{ex:16:interpolation} become strict for every $t$.
This permits the use of a fixed finite number of marked primes.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:exact20}]
Fix $e<e_*$ sufficiently close to $e_*$. Keep the four
interpolated functions $s_i,\gamma_i$ unchanged, including
the slope $\lambda$ at $e_*$. Choose $K_0<Y$ sufficiently
close to $Y$ that $d_1<d_*$. This is possible since
$11e/(Y_0+2e)$ is strictly increasing. Both $c,d$ in
\eqref{eq:cd20} strictly decrease at the two endpoints, hence
throughout the interval. By Lemma~\ref{ex:16:interpolation}
both $M_i$ and $s_F+2s_I-3+2L_*-6c$ now have strictly
positive minima.

Choose $J$ sufficiently large and fix $\kappa=K_0/J$ in the
stated range so that $4d(t)\kappa/.14<M_i(t)$ uniformly in $t$
for both $i$. Choose the disjoint intervals for the marked
primes and the normalized smooth weights of Section~\ref{mark20}
for this fixed $J$. If $\Delta=\beta_\psi-2797/3300+e>0$,
take in \eqref{v4high:saving}
\[
 0<\omega<\min\{\Delta/2,(Y-K_0)/40,h/1200,\kappa/80\},
 \qquad h=11/25 .
\]
This is possible since $K_0<Y$. All these choices precede
$Z\to\infty$. Apply \eqref{v4high:force} and
Lemma~\ref{v4marks:select} with $\epsilon_0=\Delta/2$.
On the resulting sequence we obtain the count of
Lemma~\ref{ex:16:count} and the two length restrictions
of Lemma~\ref{ex:16:lower}.

For $.212759<s\le s_F(t)$ take $a_0=.011020$ and
round $s+11/102-2\gamma_F(t)-.000001-2a_0$ down to
a multiple $z$ of $x_1$. For $.22497\le s\le s_I(t)$ take
\[
 a_0=x_1\left\lfloor\frac{-.02629+.16666s}{x_1}\right\rfloor,
 \qquad z_0=x_1\left\lfloor
       \frac{s+11/102-2\gamma_I(t)-.00001}{x_1}\right\rfloor ,
 \qquad z=z_0-2a_0 .
\]
Here $0<a_0<.012$. For $.2130<s<.22497$ use the latter
formula with $\gamma_{\rm sh}$ instead of $\gamma_I(t)$
and $a_0=x_1\lfloor .009/x_1\rfloor$.

Rounding changes the prime length by at most $4x_1$. The
endpoint intervals above and $0<\lambda<.000367$ give
\[
 \begin{array}{c|c|c}
 &s&\text{prime length}\\ \hline
 F&(.212759,s_F(t)]&.296<z\le z_F(t)+4x_1<.310\\
 I&[.22497,s_I(t)]&.308<z\le z_I(t)+4x_1<.312\\
 I&(.2130,.22497)&.300<z\le z_{\rm sh}<.313 .
 \end{array}
\]
For the first two ranges,
\[
 \gamma_i(t)>c(t)+d(t)(z_i(t)+4x_1)\ge c(t)+d_pz .
\]
For the third, \eqref{eq:shortinversemargin} gives the same
strict inequality with $\gamma_{\rm sh}$ and $z_{\rm sh}$,
since $c(t),d(t)$ have decreased.

Choose the integer $n=z/x_1$ from the limiting lengths and keep
it fixed in \eqref{v4mix:lower}. The smooth weights are common
to all $u$ and their seminorms of each fixed order are $U^{o(1)}$.
The local versions of Lemmas~\ref{lem:newordinary},
\ref{lem:newinverse} and~\ref{lem:inverse20} suffice, since a sufficiently small
fixed increase in the upper exponents preserves the strict
inequalities. This contradicts \eqref{necessary20} in each
of the indicated ranges. Lemma~\ref{ex:16:lower} excludes
the remaining smaller lengths. Hence
\[
 s_F^{\rm act}+2s_I^{\rm act}
   >s_F(t)+2s_I(t)>3-2L_*+6c(t),
\]
contrary to \eqref{second20}.

This proves $\beta_\psi\le2797/3300-e$ for each such fixed $e$
over fields containing $\mu_{12}$. Lemma~\ref{ex:03:descent},
as in the proof of Theorem~\ref{thm:qrh20}, gives the same
bound over every number field. Only now let $e\uparrow e_*$.
No uniformity in $J$ is required.
\end{proof}

\subsection{Optimality for the continuous comparison}
The estimate in Theorem~\ref{thm:exact20} uses the two
moment bounds separately and relates the corresponding lengths
only by \eqref{second20}. We determine the best bound obtainable
in this way when prime lengths vary continuously. The further
restriction from the convolution identity in
Section~\ref{sec:v4strict} lies outside this comparison.

\begin{proposition}[Scope of the optimum]\leavevmode\label{prop:scope20}
\resultmark{Proposition}{Scope of the optimum}
Consider the following system of scalar inequalities. Use
$B_1,B_2,B_3$ of Section~\ref{start20} on the parameter box
\[
 1/2<x<1,\qquad 0<Y\le1/2,\qquad 0<K_0\le Y,\qquad
 0\le 2\ell/K_0\le 1/2,\qquad \ell=B_3-B ,
\]
where $B$ is the proposed upper bound and $y=Y$ in those
formulas. Require $B_1,B_2\le B$. Before imposing any deficits
take the lengths of the twisting parameter and the inverse
polynomial to be
\[
             p=3x+5Y-2,\qquad X=8x+10Y-5 .
\]

For each choice of deficits exclude $s_i^{\rm act}\le s_i$
separately for $i=F,I$, combining these exclusions only by
$b+r\ge C$. Allow the thresholds to depend on all the deficits.
One may use any of the ranges of
Lemmas~\ref{lem:ordinaryplus20}, \ref{lem:inverse20},
\ref{lem:newordinary}, \ref{lem:newinverse} and the estimates
without primes or with a short product of primes in the proof
of Lemma~\ref{ex:14:lengths} used for Lemma~\ref{lem:count20}.

Take all prime lengths to be real and unrounded. Remove the
restrictions to multiples of $x$ in the transfer lemmas and
the errors due to rounding. Retain the fixed subtractions
$.000001$ and $.00001$ in the ordinary and inverse prime
lengths, respectively. Allow enlargements of the positive moments to
height $U^H$ with $H\ge1$. A threshold may be approached by
using different estimates on successive subintervals.
The assertion concerns continuous lengths only.

Require the case $t=1,\delta=0$ with
\[
 j=1/6+X/(6p),\qquad c=\alpha-j,\qquad d=2\ell/K_0,
\]
equal deficit per unit marked length and all other deficits zero.
Then the supremum of $2797/3300-B$ is $e_*$.
\end{proposition}

For an earlier optimization of a fixed collection of estimates
see the four-edge comparison of \cite[\S5.1]{LiuMixed}.
Theorem~\ref{thm:exact20} uses the moment estimates at
$x=14/25$. In Proposition~\ref{prop:scope20} we vary $x$
and $Y$ in the scalar inequalities. The case $t=1$, $\delta=0$
already gives the required upper bound on $2797/3300-B$.

\begin{proof}
Let $B=2797/3300-e$ with $e\ge e_*$. To express the
difference in Lemma~\ref{ex:01:balance} in terms of the two
lengths, put
\[
 w=Y-Y_0-2e,\qquad u=x-14/25+3w/5 .
\]
For the original cutoff $x$ the identities
\[
 B_2-(2797/3300-e)=-w/2,\qquad
 B_1-(2797/3300-e)=-5u/6
\]
give $w,u\ge0$. Thus $\ell\ge11e/2$, with equality only
at $w=u=0$. More precisely, the three expressions are
\[
 \begin{aligned}
 \ell&=11e/2+21w/20+2u,\\
 p&=3x+5Y-2=P_0+10e+16w/5+3u,\\
 X&=8x+10Y-5=237/275+20e+26w/5+8u .
 \end{aligned}
\]

Take no fixed primes or sixth powers, set $\lambda_0=m=0$,
and take the two inverse lengths equal to $X/2$. Each exceeds
$p$ since $X-2p=2x-1$. Assign the entire ordinary deficit
$\ell$ to the marked primes. Write $j$ for the count exponent
to base $Z^p$. The inverse second moment and pointwise bounds
of Section~\ref{mark20} agree when
\[
 \frac12\left(\frac p6+\frac{5X}{12}-pj\right)=\frac X8,
 \qquad j=\frac16+\frac{X}{6p}.
\]
Thus for $c=\alpha-j$ and $d=2\ell/K_0$,
\[
 pc=55e/102+19w/51-35u/204,\qquad
 d\ge(11e+21w/10+4u)/Y .
\]
For this choice the exponent on the reflected side equals
the proposed bound after normalization, since
\[
 \begin{aligned}
 -p/2+pj+Y/4-\ell+X/4
     &=-p/3+Y/4+5X/12-\ell\\
     &=B-5/6+x/3+Y/2 .
 \end{aligned}
\]

At $\delta=0$ we have $C=3j-1/2=L_*-3c$ in \eqref{second20}.
For thresholds obtained from the two transfer estimates
the limiting inequalities are
\[
 s_F+2s_I\ge3-2L_*+6c,\qquad
 \gamma_i\ge c+d z_i,\qquad z_i\ge h_i s_i+k_i-2\gamma_i .
\]
Indeed the first inequality is needed for the two exclusions
to contradict $b+r\ge C$. The second results from comparing
the upper and lower moment exponents. The third follows
since taking a smaller $a_0$ only increases the required
prime length. For Lemma~\ref{lem:inverse20} and the shorter
range of Lemma~\ref{lem:newinverse}, use
\[
 a_0\le .009<.00920858=.16666\cdot .2130-.02629
                \le .16666s_I-.02629 .
\]
The same inequality holds at the rescaled length $s'_I$
whenever we apply either estimate at a larger height, since
the estimates require $s'_I\ge .2130$.
These scalar inequalities do not require the existence of
twists with the specified exponents.

Put $\Delta c=c-c_*$ and $\Delta d=d-d_*$. Subtracting
the relations at $e=e_*,w=u=0,K_0=Y$ gives
\[
 \begin{aligned}
 p\Delta c&=(55/102-10c_*)(e-e_*)\\
          &\qquad +(19/51-16c_*/5)w-(35/204+3c_*)u,\\
 Y\Delta d&\ge(11-2d_*)(e-e_*)+(21/10-d_*)w+4u .
 \end{aligned}
\]
Since $c_*<.000066$, $d_*<.003581$, $p\ge P_0$ and $Y\le1/2$,
\[
 \Delta c\ge-u/2,\qquad \Delta d\ge8u,\qquad
 \Delta c+.07\Delta d\ge0 ,
\]
the last inequality being strict for $e>e_*$.
For each estimate subject to $s_i+4\gamma_i\le\Xi_i$,
eliminating $\gamma_i$ as above yields
\[
 s_i\le S_i(c,d),\qquad
 S_i(c,d)-s_i^*=-\frac{\Delta c+z_i^*\Delta d}{D_i(d)}\le0 .
\]
This identity uses $\gamma_i^*=c_*+d_*z_i^*$ and $z_i^*>.30$.
Both inverse estimates satisfy $s_I+4\gamma_I\le.23130$.
Each alternative in the ordinary estimates satisfies
$s_F+4\gamma_F\le.227778$ or $\gamma_F\le.001050$.
In the latter case $s_F\ge s_F^*$ would imply $z_F\ge z_F^*$
and hence
\[
 \gamma_F\ge c+d z_F^*
     =\gamma_F^*+\Delta c+z_F^*\Delta d
     \ge\gamma_F^*>.001050 .
\]
This proves $s_F\le s_F^*$ in all cases.

Enlarging a positive moment to $U^H$ with $H\ge1$ does not
improve these bounds. Indeed $s'=1-(1-s)/H\ge s$, and
with $z'=z/H$ the comparison requires
\[
 \gamma\ge c+dHz'+(H-1)(\alpha-\gamma)\ge c+d z'.
\]
Thus the same upper bounds hold first for $s'$ and then for $s$.

Use the quantitative bound on the inverse threshold and
$s_F\le s_F^*$ to obtain
\[
 \begin{aligned}
 &(s_F+2s_I-6c)-(s_F^*+2s_I^*-6c_*)\\
 &\qquad\le -(6+2/D_I(d))\Delta c
              -2z_I^*\Delta d/D_I(d)\le0 .
 \end{aligned}
\]
The last inequality is strict for $e>e_*$ since $D_I(d)\le1$
and $2z_I^*/(6D_I(d)+2)>.07$. By \eqref{eq:cubic20} this
contradicts the required lower bound for $s_F+2s_I$ when
both thresholds come from the transfer estimates.

\paragraph{Moments without prime sums or with a short prime product.}
Either threshold may also be obtained from a preliminary
estimate. For $t=1,\delta=0$ the estimate without prime sums
requires $s\ge2j-1$. By \eqref{v4shift:product} a short
product of prime sums gives the necessary condition
\[
 j+(1-s)/2+(1/2-d)z\le1+(2z-s)_+/4,\qquad 0\le z\le s.
\]

As a function of $z$ the left side minus the right side has
successive slopes $1/2-d$ and $-d$. It is maximal at $z=s/2$.
Thus
\[
 s\ge S_0:=\frac{4j-2}{1+2d}\ge2j-1 ,
\]
where $j>1/2$ by $X>2p$. At height $U^H$ the right side
of the preceding moment inequality becomes
$H+(2z+1-s-H)_+/4$. Its excess over the left side has
a minimum at $z=(H-1+s)/2$. This minimum increases with
derivative $3/4+d/2$ in $H$.

At the optimum $.21395<S_0^*<.21396<s_F^*<s_I^*$, using
$S_0^*=(4(\alpha-c_*)-2)/(1+2d_*)$. Since
\[
 \begin{gathered}
 p-(51/19)Y=(88/19)e+(49/95)w+3u\ge0,\\
 p\Delta c\ge-.172u,\qquad Y\Delta d\ge4u ,
 \end{gathered}
\]
we have $\Delta c+.02\Delta d\ge0$, strictly for $e>e_*$.
Consequently
\[
 (1+2d)(S_0-S_0^*)=-4\Delta c-2S_0^*\Delta d\le0 .
\]
This excludes a larger ordinary threshold. For the inverse
threshold we have
\[
 \begin{aligned}
 &(1+2d)(2S_0-6c-2S_0^*+6c_*)\\
 &\qquad=-\big(8+6(1+2d)\big)\Delta c-4S_0^*\Delta d\le0
 \end{aligned}
\]
since $4S_0^*/(8+6(1+2d))>.02$. Thus
$s_F\le s_F^*$ and $2s_I-6c\le2s_I^*-6c_*$ still hold,
with strict inequality for either threshold obtained from
a preliminary estimate.

These bounds hold for each estimate throughout its own
range. Fix $e>e_*,w,u,K_0$. The two upper bounds just
proved for $2s_I-6c$, one for the transfer estimates and
one for the preliminary estimates, are both strictly below
$2s_I^*-6c_*$. Their maximum bounds the supremum over all
the choices in the proposition. This contradicts the first
necessary inequality for the thresholds.

Conversely, for every $e<e_*$ sufficiently close to $e_*$,
the strict comparisons in Theorem~\ref{thm:exact20} with
$K_0<Y$ hold already at the unrounded lengths. At the lower
end take $z=s/2$ in the short product estimate with all
rounding terms set to zero. The inverse estimate at height
$U^H$ in Lemma~\ref{ex:16:lower} still has $H<1.000307$
and $z<.299$ without rounding. This proves the reverse
inequality for the supremum.
\end{proof}

\part{The convolution identity and periodicity}\label{part:strict}

\section{Strict improvement at the limiting boundary}\label{sec:v4strict}

In the comparison of Proposition~\ref{prop:scope20} the
inequality $b+r\ge C$ is the only link between the ordinary
and inverse lengths. We use the convolution identity
$F*I=\one_{\{1\}}$ to analyze the case $b+r\to C$.
At $B_{\rm c}$ the moment estimates exclude short positive
lengths from both limiting sets. We shall see that the zeros
of two Dirichlet polynomials then force the limiting ratio
$b/C$ to be rational, in contradiction with the irreducible cubic
equation of Theorem~\ref{thm:exact20}.

\begin{theorem}\leavevmode\label{thm:v4strict}
\resultmark{Theorem}{Strict improvement of the explicit bound}
Using the results in Section~\ref{intro:inputs}, we obtain an
absolute constant $\varepsilon_*>0$ such that
\[
              \beta_\psi\le B_{\rm c}-\varepsilon_*
\]
for every continuous unitary Hecke character of every number field.
\end{theorem}
\noindent
The argument gives no numerical value for $\varepsilon_*$.

\subsection{A short factor in the first transfer}

To exclude small positive lengths from both sets in
Lemma~\ref{v4mix:moment}, we multiply the ordinary pair in
Lemma~\ref{lem:newordinary} by one short ordinary or inverse
sum. We transfer this factor together with some of the marked
primes. Its remaining squarefree part must then be treated
as a single divisor when we apply Lemma~\ref{v4tra:back}.

\begin{lemma}[A further short factor]\leavevmode\label{lem:v4short}
\resultmark{Lemma}{A further short factor}
Assume the hypotheses of line~5 of Lemma~\ref{lem:newordinary}
and take $a_0=.011020$, $a=x\lfloor a_0/x\rfloor$.
Write $B$ for the product of the two ordinary sums, $D_0$ for
their total length and $z=z_0$ for the prescribed prime length.

Let $A$ be an ordinary or inverse sum of length
$0<h\le10^{-10}$, with the same orientation as the other
factors. Its smooth weight, scale and omitted Euler factors
are independent of $u$. Its fixed character may be any of
those allowed in Section~\ref{mixed20}. Put
\[
 k=\left\lfloor\frac{a-h}{x}\right\rfloor,\qquad
 \xi=a-h-kx\in[0,x),\qquad n=(z-a)/x+k .
\]
Then $h+nx=z-\xi$ and
\begin{equation}\label{v4rig:amplifier}
 \sum_{0<q_u\le U}
  \left| B(u)A(u)\prod_{j=1}^{n}Q_j(u)\right|^2
 \le U^{3/4+D_0/4+z/2-G_0+o(1)}.
\end{equation}
The conventions of Lemma~\ref{lem:newordinary} concerning
convergent lengths and the seminorms of the weights apply here.
\end{lemma}

\begin{proof}
The exponent in \eqref{v4rig:amplifier} contains $z/2$,
although the total length of $A\prod_j Q_j$ is $z-\xi$.
This allows for $\xi/2$ from rounding.

\paragraph{The first transfer.}
In Lemma~\ref{v4tra:forward} all the factors to be transferred
are prime sums. We adapt its proof to transfer $A$ and $k$
prime sums together. Their combined length and the length of
the other prime sums are
\[
             a'=h+kx=a-\xi,\qquad (n-k)x=z-a.
\]
Before the first orbital summation, extracting a prescribed
divisor $d$ of the ideal in $A$ contributes $q_d^{-1/2}$
from the central normalization. For an inverse sum the
identity
\[
     \mu(d\,l)=\mu(d)\mu(l)\one_{(d,l)=1}
\]
also imposes coprimality on the quotient.

After extracting the powerful part, the remaining product
is squarefree. On either side of \eqref{v4tra:side} let $p$
be the product of the remaining ideals from the factors to
be transferred. Besides primes of length $x$, it has at most
one squarefree factor of length $h_1\in[0,h]$ from $A$.
Choose the norm dyad of this factor together with the other
dyads.

For fixed $p$ of length $w$ the number of decompositions is
bounded by a divisor function. For the remaining ideal $l$,
\eqref{v4tra:crt} gives
\[
               G(pl,f)=G(p,f)G(l,f)\chi_l[p]^2
                           \qquad ((p,l)=1).
\]
The right hand side vanishes when $(p,l)\ne1$. Central
normalization and the divisor bound give a coefficient
$\ll U^{-w/2+o(1)}$ for $p$. The same estimates justify
the factorization $D_0=D_p D_l$, $D_p\mid p$, $D_l\mid l$,
in the notation of the proof of Lemma~\ref{v4tra:forward}.
The $D_0$ in this factorization denotes a divisor, whereas
in \eqref{v4rig:amplifier} it denotes the length of the
ordinary pair.

Apply the Hilbert space triangle inequality as in that proof.
At fixed $p$ the variable of $A$ has been fully accounted for,
so it does not occur in the second orbital sum. The dyads and
smooth weights common to that sum are chosen in the order
specified in Section~\ref{sec:transfers}.

Since the prime
length $z$ in the first transfer is replaced by $z-\xi$
and the length transferred is $a-\xi$, the exponents of the
two zero frequencies in \eqref{v4tra:for} are at most
\[
               1,\qquad D_0+z+a-2\xi .
\]
The strict inequalities for the first transfer in
Lemma~\ref{lem:newordinary} put both numbers below the exponent
in \eqref{v4rig:amplifier}.

If that estimate fails, the term
at a nonzero frequency therefore gives a sum
$\mathcal M_1$ of \eqref{v4tra:norms} with lower exponent at least
\[
             3/4+D_0/4+z/2-G_0-w,\qquad w\le a ,
\]
ordinary length at most $D_0$ and prime length at most $z-a$.
These are the parameters used at step $a/x$ of that proof.

\paragraph{Subsequent steps.}
All further applications of \eqref{v4tra:for} transfer primes
only. The previously fixed squarefree ideal occurs through
its residue symbol, including the zeros of that symbol, and
through divisor bounds. Its length need not be a multiple of
$x$. In the proof of Lemma~\ref{v4tra:forward}, the initial
squarefree ideal $p_0$ has norm $U^{w+o(1)}$. The zero
frequencies use only $\#\{p_0\}\le U^{w+o(1)}$.
At a nonzero frequency the new squarefree block $p$ is
coprime to $p_0$, and the number of decompositions of $p_0p$
is divisor bounded. Thus $p_0$ may contain the additional
squarefree factor, while the new transfer still consists of
primes of length $x$.

The difference $a-w$ has the same sign and monotonicity
as in Lemma~\ref{lem:newordinary}. Whenever a reverse step
requires the removal of a prime, $w>.019$ and
$h_1\le10^{-10}$. We can remove a prime of length $x$ and
retain the additional factor. A unit factor may be omitted.
A nonunit factor of limiting length zero is retained, using
\eqref{v4tra:one} at $c=0$.

For the full returns in \eqref{v4tra:short} and
\eqref{v4tra:long} first remove the factor of length $h_1$.
If $w\ge1.5h_1$, then
\[
                 6h_1\le4w\le S-2w
\]
by $6w\le S$. If $w<1.5h_1$ on the incoming side, use
$S\ge.2125$ instead. The subsequent prime factors satisfy
\eqref{v4tra:blocks}. At each step the cutoff is rounded
using the total length already removed, even when this
length is not an integral multiple of $x$.

In the partition into classes also fix dyads for the additional
factor and its greatest common divisor with the sixth root $b_6$.
This changes the multiplicities by at most $U^{o(1)}$.
For fixed $b_6$ the reduced ideal $p'=p/(p,b_6)$ contains
the rest of that factor, of length $h_2\le h$. The inequalities
\[
                   g\ge w-L-v,\qquad Q\ge w-v
\]
use only $p'\mid u_2u_3u_4u_5$ and the divisor bound.
In the operator estimates the sum to be repeated is chosen
among the remaining prime sums.

\paragraph{Choice of the squarefree divisor at reduced height.}
Put $Y_0=(w-v)_+$. If $h_2\le Y_0$, take the divisor of
length $h_2$ first and append primes of $p'$ of length $x$
to reach $Y_0-x\le Y\le Y_0$. For the first factor the
condition in \eqref{v4tra:blocks} follows from
\[
                 6h_2\le4Y\le m-D-2Y
                       \qquad(Y\ge1.5h_2).
\]
For $Y<1.5h_2$ use the fixed positive lower bound on $m-D$.
If $Y_0<h_2$, take $Y=h_2$ alone. This occurs only on the
incoming side, where $v<.0055$, $Y\le10^{-10}$ and
\[
 m-D\ge .2125-6(.0055)=.1795>8Y+2x.
\]
Thus $6h_2\le m-D-2Y$ in this case as well.
On the returning side $Y_0>h_2$ already.

In either case the incoming bound remains
\[
          T=(m-D)/2-Y\le S/2-w-2v+x .
\]
In the long return the coefficient of $Y$ in the upper
exponent is $-(.5+d)$. Thus \eqref{eq:op20loss} and the
corresponding return estimate still hold.

When enlarging the divisor to length $W$, we have
$W\ge\eta=10^{-8}$. If $p'$ suffices, take its additional
factor first and then primes of length $x$. Otherwise take
the same complementary divisor of length $c$ as before,
then the factor of length $h_2$, and finally primes of
length $x$. Indeed $c<W-\eta$, so for $W-x\le Y\le W$
\[
        Y-c\ge\eta-x>1.5h_2,\qquad
        4c+6h_2\le4Y\le m-D-2Y .
\]
The first inequality allows us to include the additional
factor and the second verifies \eqref{v4tra:blocks} for it.

For the stronger lower bound on line~5 when $G_0>g_c$, use
Lemma~\ref{ex:12:partial} with $h_0=.976d$.
The new squarefree divisor may omit the additional factor
entirely. In fact the lower bound there gives
\[
 \begin{aligned}
 Q-W-h_0
 &\ge s/6-a_{\rm cur}/3-(8/3)\bar G-4\eta-h_0\\
 &>.2125/6-.029844/3-(8/3)(.003024)-4\cdot10^{-8}
                            -.976(.016094)\\
 &>.0015>h_2 .
 \end{aligned}
\]
Here $a_{\rm cur}\le.029844$ is the incoming step,
$d\le F(1)<.016094$ and
$\bar G\le .227778/4-11/204<.003024$.
As in Lemma~\ref{ex:12:partial}, take the entire complementary
divisor outside $p'$ first, of length
$c<\min(W,c_0+\xi_{\rm loc})-\eta$, where
$\xi_{\rm loc}=(4\cdot.976/3+2.5d)d^2$ denotes the parameter
$\xi$ of that lemma. If this divisor is the unit, begin with
a single prime of length $x$ instead. A nonunit divisor of
limiting length zero can be kept. Since $Q-h_2>W+h_0$,
we may omit the additional factor and append primes of
length $x$ to reach $[W+h_0-x,W+h_0]$. Thus the first
block satisfies the same bound and all subsequent blocks
are single primes, giving precisely the lengths
used in \eqref{eq:newordinarypartial}. This new divisor is used
only for an upper bound. Given the sixth root and the full
reduced twisting ideal, the original $p$ still has at most
divisor multiplicity.

After the first transfer the operator, product and density
estimates involve only the ordinary pair and the remaining
prime sums. The argument of Lemma~\ref{lem:newordinary}
therefore gives the same contradiction and proves
\eqref{v4rig:amplifier}.
\end{proof}

\subsection{The product at equality in the length inequality}
\label{v4rig:normalization}

Suppose the inequality $b+r\ge C$ of Lemma~\ref{v4mix:gap}
approaches equality. For a single twist $u$ evaluate the
ordinary and inverse Dirichlet polynomials at the same
translated argument, with the same Euler factors omitted.
By $F*I=\one_{\{1\}}$ the terms of their product away from
length $C$ will be negligible after subtracting one.

\begin{lemma}[Normalization near a zero]\leavevmode\label{v4rig:normalize}
\resultmark{Lemma}{Normalization near a zero}
For each $n$ take a sequence of classes as in
Lemma~\ref{v4mix:moment}. Fix an index attaining the maximum
in Lemma~\ref{v4mix:center} for this sequence. For each twist
choose a zero as in \eqref{v4mix:rho} at that index.
Write $\Sigma_n(F),\Sigma_n(I)$
for the corresponding length sets. Suppose
\begin{equation}\label{v4rig:contact}
 \begin{gathered}
 \Sigma_n(F)\subset[0,b_n],\qquad
 \Sigma_n(I)\subset[0,r_n]\cup[C_n,11],\\
 b_n\longrightarrow b>0,\qquad r_n\longrightarrow r>0,\qquad
 C_n\longrightarrow C=b+r<2 .
 \end{gathered}
\end{equation}
Suppose further that for some $0<a<\min(b,r)/4$ and
every fixed $0<\eta<a$,
\begin{equation}\label{v4rig:gap}
        \big(\Sigma_n(F)\cup\Sigma_n(I)\big)\cap[\eta,a]
          =\varnothing\qquad\text{for all sufficiently large }n .
\end{equation}

Along some sequence $T\to\infty$ there are entire functions
$A,B$ depending on $T$ such that, with
\[
       H=AB-1,\qquad E(z)=e^{CTz}H(z),\qquad x=\Real z ,
\]
we have uniformly on $|z|\le32$
\begin{equation}\label{v4rig:bounds}
 \begin{aligned}
 |A(z)|&\le\exp\{bT(-x)_++o(T)\},\\
 |B(z)|&\le\exp\{rT(-x)_++o(T)\},\\
 |A(z)-1|+|B(z)-1|&\le\exp\{-aTx/3+o(T)\}
                                      &&(x\ge0),\\
 |E(z)|&\le e^{o(T)},\qquad E(0)=-1+o(1).
 \end{aligned}
\end{equation}
The number field and the other fixed data may vary with $n$.
For each fixed $n$ the hypotheses refer to the limit as the
bound $U$ on $q_u$ tends to infinity.
\end{lemma}

\begin{proof}
For $0<\eta<a/20$ choose $n$ so that \eqref{v4rig:gap}
holds and
\[
              |b_n-b|+|r_n-r|+|C_n-C|<\eta .
\]
For this fixed $n$ choose at each $U$ one twist $u$ in
the subclass retained in Lemma~\ref{v4mix:moment}.
Let $F,I$ be its coefficients in \eqref{v4mix:bracket},
with the same Euler factors omitted from both series, and
let $\rho$ be the specified zero.
Take $V$ smooth, equal to one on $[0,1]$ and zero on
$[2,\infty)$. For $D=F,I$ write
\[
 D_{\le l}(s)=\sum_{\mathfrak a}D(\mathfrak a)q_{\mathfrak a}^{-s}
                  V(q_{\mathfrak a}/U^l),\qquad
 F_X=F_{\le10},\quad P=I_{\le C-2\eta},\quad
 F_0=F_{\le a/2},\quad I_0=I_{\le a/2}.
\]
For a positive number $\lambda$ chosen below put
\begin{equation}\label{v4rig:translate}
 T=\lambda\log U,\qquad s=\rho+\lambda z,\qquad
 A(z)=F_X(s)I_0(s),\qquad B(z)=P(s)F_0(s).
\end{equation}

\paragraph{The ranges contributing to the products.}
The intervals
\[
 \begin{array}{c|cc}
   F &[\eta,a]&[b+2\eta,11]\\
   I &[\eta,a]&[r+2\eta,C-3\eta/2]
 \end{array}
\]
are compact subsets of the respective complements by
\eqref{v4rig:contact} and the choice of $n$.
By Lemma~\ref{v4mix:moment} the brackets on them are bounded
by $U^{-\xi}$ times a fixed test norm for some $0<\xi<1$.
Take $0<\lambda<\xi/10000$. Divide each polynomial into
smooth dyads of scale $U^l$, $l\ge0$.

We can take the first
dyad to include the unit ideal. The upper length of $P$ on
these dyads is at most $C-2\eta+O(1/\log U)$, hence less than
$C-3\eta/2$ for large $U$. The two shorter cutoffs have
upper length $a/2+O(1/\log U)<a$. On the remaining
dyads the upper lengths are
\begin{equation}\label{v4rig:lengths}
 \begin{array}{c|cccc}
   &F_X&P&F_0&I_0\\ \hline
   \text{upper length}& b+2\eta&r+2\eta&\eta&\eta .
 \end{array}
\end{equation}

We also need bounds when a smooth cutoff is applied to
the product of two ideal norms. In a dyad of length $l$
write $v=q_{\mathfrak a}/U^l$. Passing from the bracket
at $\sigma$ to \eqref{v4rig:translate} introduces the factor
\[
       U^{l(\sigma-\rho)}e^{-lTz}\,v^{\sigma-\rho-\lambda z}.
\]
By \eqref{v4mix:rho} the first factor and each fixed
derivative of the last factor on the annulus are
$U^{o(1)}$, uniformly on $|z|\le32$. Use \eqref{v4mix:cap}
with $\epsilon=\eta\lambda/100$ on every dyad and the bound
$U^{-\xi}$ from Lemma~\ref{v4mix:moment} on the indicated
intervals.

A smooth cutoff in a product norm has uniformly bounded
logarithmic derivatives on each dyad pair when its transition
is on a fixed annulus in the rescaled product norm.
Expand the resulting test in the two logarithmic variables,
with outer cutoffs supported in $[1/4,4]$ and the dyadic
partition supported in $[1/2,2]$. The coefficients at
$m_1,m_2\in\Z$ are
\[
     O_J\big(U^{o(1)}(1+|m_1|+|m_2|)^{-J}\big)
\]
for each fixed $J$, after taking out the two scale factors.

Choose $J$ larger than the sum of the two required derivative
orders plus three. The series is then absolutely summable even
after multiplication by the corresponding test norms. Only
the two original brackets occur, also on the first dyad.

For a pair of total length $l_1+l_2$ the resulting bound is
\[
           \exp\{-(l_1+l_2)Tx+O(\eta T)\}
\]
for all sufficiently large $U$, with an absolute constant in
the $O$ term. If either length lies in one of the indicated
intervals there is a further factor $U^{-\xi}$. The sum over
all such pairs is $O(U^{-\xi/2})$, even after multiplication
by $e^{CTz}$, since $32(22+C)\lambda<\xi/10$.
For fixed $\eta,n,\xi,\lambda$ take $U$ large enough to
absorb the constants, the factors $U^{o(1)}$ and the
$O((1+\log U)^2)$ dyad pairs into $\exp(O(\eta T))$.
The bounds for $A,B$ follow from \eqref{v4rig:lengths}
with error $O(\eta T)$ in the exponent.

\paragraph{Cancellation up to the shorter cutoff.}
The exact identity $F*I=\one_{\{1\}}$ holds with the common
Euler deletions. Let $\Theta$ be smooth, zero through $1/2$
and one from $1$ onwards. In
$F_{\le l} I_{\le l'}-1$, where $L=\min(l,l')>0$,
we may replace the difference by the double sum for the
product with the additional factor
\[
                    \Theta(q_{\mathfrak a}q_{\mathfrak b}/U^L).
\]

In fact the coefficients through $U^L$ vanish except at
the unit, which this factor removes. Thus the contributing
dyad pairs have total length at least $L-O(1/\log U)$.
For $A-1,B-1$ this gives the asserted estimate on $x\ge0$
with $a/2$ in place of $a/3$ and error $O(\eta T)$.
For $F_0I_0-1$ a contributing pair must contain a length
in one of the indicated intervals. Otherwise its total
length is at most $2\eta<a/2$ by \eqref{v4rig:lengths}.
Applying the estimates to all four dyads and using
$32(44+C)\lambda<\xi/5$ therefore gives
\[
       e^{CTz}F_XP(F_0I_0-1)=O(U^{-\xi/2}).
\]

For $F_XP-1$ the total length of the remaining pairs lies in
\[
           [C-2\eta-O(1/\log U),\,C+4\eta] .
\]
Consequently $e^{CTz}(F_XP-1)$ is bounded by
$\exp(O(\eta T))$ on the disk. Use
\[
             AB-1=(F_XP-1)+F_XP(F_0 I_0-1)
\]
at the common argument $s$. This proves the required upper
bound for $E$ with the same error in the exponent.

At $z=0$ the last contour shift in the proof of
Lemma~\ref{v4mix:gap} gives
\[
       |F_X(\rho)|\le U^{2+10(1/4-\sigma)+o(1)}
                      \le U^{-1/2+o(1)} .
\]
This shift uses $L_F(\rho)=0$, the conductor bound and
\eqref{v4mix:rho}. By \eqref{v4mix:cap} on single dyads,
\[
        |P(\rho)|+|F_0(\rho)|+|I_0(\rho)|\le U^{o(1)}.
\]
Hence $E(0)=-1+o(1)$.

Finally let $\eta\downarrow0$ along a sequence. At each
step increase $n$ first, fix the compact sets, $\xi$ and
$\lambda$, and only then choose $U$ in the sequence for this
$n$. Require $T\ge1/\eta$ and all the estimates just proved.
Since $O(\eta T)=o(T)$ along this sequence, we obtain
\eqref{v4rig:bounds}. Neither the derivative orders nor
$\xi$ need be uniform over the fields.
\end{proof}

\subsection{The local distribution of the zeros of the two factors}

For the two factors in \eqref{v4rig:translate}, convergence
of the normalized logarithms on a fixed disk determines the
limiting zero measures. To distinguish the zeros of the two
factors we also study disks of radius $O(1/T)$. The first
limit fixes the constant term in the logarithmic derivative
on these smaller disks. Write $D(z,R)$ for the open disk
of radius $R$ about $z$ and $D_R=D(0,R)$.

\begin{lemma}[The limiting zero measures]\leavevmode\label{v4rig:density}
\resultmark{Lemma}{The limiting zero measures}
Fix $a>0$, $b,r\ge0$ and $C=b+r>0$. For $T\to\infty$
let $A,B$ be holomorphic on a neighborhood of $|z|\le32$.
Assume \eqref{v4rig:bounds} uniformly on this disk with
\[
 z=x+\ii y,\qquad H(z)=A(z)B(z)-1,\qquad E(z)=e^{CTz}H(z).
\]
Put
\[
 p_T(z)=\frac{A'(z)}{TA(z)},\qquad
 \theta=\tfrac12,\qquad c=\frac{\log\theta}{C}.
\]
There are real functions $g=g_T$ supported on $[-9,9]$ with
$\|g\|_\infty+\operatorname{Lip}(g)=o(1)$. Put
$\gamma(t)=g(t)+\ii t$. For $|t|\le8$,
\begin{equation}\label{v4rig:graph}
 |H(\gamma(t))|\le\theta,\qquad
 |H(x+\ii t)|<\theta
 \quad\big(x>g(t),\ |x+\ii t|\le10\big).
\end{equation}
For $\lambda>0$,
\begin{equation}\label{v4rig:trace}
 \big|\{t\in[-5,5]: |p_T(\gamma(t))|>\lambda\}\big|
 \ll \lambda^{-1}.
\end{equation}
The same bound holds with $B'/(TB)$ in place of $p_T$.

Fix any countable subset $\mathcal W$ of $\{w=X+\ii Y:X>0\}$.
There are measurable $J_T\subset[-1,1]$, $|J_T|=2-o(1)$, with
the following property. Given any $t_T\in J_T$, put
$z_T=\gamma(t_T)$. On a subsequence there are a real $\phi$ and
$e_n\in\{0,1\}$ for $n\in\Z$ such that
\[
 H(z_T+w/T)\longrightarrow\theta e^{\ii\phi-Cw}
 \quad\text{locally uniformly for }w\in\C .
\]
Put $\lambda_n=(\phi+\pi+2\pi n)/C$. On the same subsequence,
for all $w=X+\ii Y\in\mathcal W$,
\begin{equation}\label{v4rig:limit}
 \lim_{T\to\infty}\Real p_T(z_T+w/T)
 =-\frac b2+
 \sum_{n\in\Z}e_n
 \frac{X-c}{(X-c)^2+(Y-\lambda_n)^2}.
\end{equation}
Here $e_n=1$ if the simple zero of $AB$ approaching
$c+\ii\lambda_n$ in the $w$ coordinate belongs to $A$, and
$e_n=0$ if it belongs to $B$.
\end{lemma}

\begin{auxlemma}[Approximation near a level curve]\leavevmode\label{ex:17:graph}
\resultmark{Lemma}{Approximation near a level curve}
Under the hypotheses of Lemma~\ref{v4rig:density} there are
real $g=g_T$ supported on $[-9,9]$ with
$\|g\|_\infty+\operatorname{Lip}(g)=o(1)$ satisfying
\eqref{v4rig:graph}. There are measurable sets
$G_T\subset[-5,5]$, $|G_T|=10-o(1)$, such that
for $t\in G_T$ and $z=\gamma(t)$,
\[
 |H(z)|=\theta,\qquad
             \frac{E(z+w/T)}{E(z)}=1+o(1)
\]
uniformly for $t\in G_T$ and $w$ in each fixed compact subset
of $\C$.
\end{auxlemma}

\begin{proof}
We use the following inequality for a finite positive measure
$\nu$ in the plane and a Lipschitz graph $\Gamma$ of slope
at most one.
\begin{equation}\label{v4rig:MM}
 \mathcal H^1\left\{z\in\Gamma:
   \sup_{\epsilon>0}
   \left|\int_{|z-\zeta|>\epsilon}
           \frac{d\nu(\zeta)}{z-\zeta}\right|>\lambda\right\}
 \ll\frac{\|\nu\|}{\lambda}\qquad(\lambda>0).
\end{equation}

This is the maximal truncation estimate of Mattila and Melnikov
\cite[Theorem~2.1, (1), p.~145]{MM}. The constant depends
only on a bound for the slope. Here $\mathcal H^1$ denotes
arclength and $\|\nu\|$ the total mass.
The $L^2$ theorem of Coifman, McIntosh and Meyer
\cite{StrictCMM} concerns functions on the graph. Since
our atoms may lie off the graph, we use the form for
arbitrary finite complex measures in the plane. For a finite
sum of atoms the full sum at any other point is a sufficiently
small truncation. The estimate is invariant under rotations
and translations.

\paragraph{Construction of the graph.}
By \eqref{v4rig:bounds},
$\sup_{D_{32}}\log|E|\le o(T)$ and $\log|E(0)|=o(1)$.
Apply the submean inequality on circles centered at zero
and Jensen's formula \cite[p.~362, (7)]{Jensen1899} to get
\[
 \|\log|E|\|_{L^1(D_{24})}=o(T),\qquad
 \#\{\zeta\in D_{16}:E(\zeta)=0\}=o(T)
\]
with zeros counted according to multiplicity. Indeed, the
circle average bounds the integral of the negative part by
that of the positive part plus $o(T)$, and each zero in
$D_{16}$ contributes at least $\log(24/16)$ to the Jensen
sum at radius $24$.

Let $\nu$ count these zeros. The harmonic
function
\[
 u(z)=\log|E(z)|-\int\log|z-\zeta|\dd\nu(\zeta)
\]
on $D_{16}$ has $L^1$ norm $o(T)$ there, since each
logarithmic kernel has bounded $L^1$ norm uniformly for
$\zeta\in D_{16}$. The interior gradient estimate gives
$\|\nabla u\|_{L^\infty(D_{12})}=o(T)$.
Choose $\eps_T,k_T>0$ tending to zero sufficiently slowly,
in that order, so that
\[
 \|\nu\|=o(\eps_T T),\qquad
 \|\nabla u\|_{L^\infty(D_{12})}\le\eps_T T,\qquad
 \eps_T=o(k_T).
\]

For $|t|\le8$ put
\begin{equation}\label{v4rig:envelope}
 g(t)=\max_{\substack{z'=x'+\ii y',\ |z'|\le10\\
                         |H(z')|\ge\theta}}
       \big(x'-k_T|y'-t|\big).
\end{equation}
For every small fixed $\eta>0$ the set of candidates meets
$\{-2\eta<x'<-\eta,\ |y'|<1\}$ eventually. Otherwise
$\log|E|\le\log\theta-C\eta T$ on this rectangle, contradicting
the $L^1$ estimate. Also $CTx'\le\log|E(z')|-\log\theta\le o(T)$
at every candidate. Thus $g=o(1)$ uniformly and its Lipschitz
constant is at most $k_T$ on $[-8,8]$. Interpolate linearly to
zero at $\pm9$ and extend by zero. The extended Lipschitz constant
is still $o(1)$. If $|H(\gamma(t))|>\theta$, a small displacement
to the right contradicts \eqref{v4rig:envelope}. This proves
\eqref{v4rig:graph}.

\paragraph{Equality on a set of asymptotically full measure.}
Let $G_T$ consist of the $t\in[-5,5]$ for which $z=\gamma(t)$
satisfies
\begin{equation}\label{v4rig:good}
 \sup_{d>0}\frac{\nu(D(z,d))}{d}\le\eps_T T,\qquad
 \sup_{d>0}\left|\int_{|z-\zeta|>d}
               \frac{d\nu(\zeta)}{z-\zeta}\right|\le\eps_T T .
\end{equation}
For the first estimate project $\nu$ onto the imaginary axis.
The first supremum is bounded by twice the centered maximal
function of this sum of point masses. After combining atoms
with the same projection apply \cite[Theorem~1, (1.6), p.~649]{StrictMelas}.
For the second estimate use \eqref{v4rig:MM} and
$\dd t\le\dd\mathcal H^1$ on the graph. Thus
\[
       |[-5,5]\setminus G_T|\ll\|\nu\|/(\eps_T T)=o(1).
\]
The first bound in \eqref{v4rig:good} excludes a zero of
$E$ at $z$.

Let $t\in G_T$, $|z'|\le10$ and $d=|z'-z|>0$. We claim
\begin{equation}\label{v4rig:increment}
 \log|E(z')|-\log|E(z)|\le O(\eps_T T)d .
\end{equation}
The harmonic part contributes at most $\eps_T Td$. For
$s=|z-\zeta|\le2d$ the increment of a logarithmic kernel is
at most $\log(1+d/s)$. On $2^{-j}d<s\le2^{1-j}d$,
$j\ge0$, use the first estimate in \eqref{v4rig:good} to bound
the total contribution by
$O(\eps_T Td\sum_{j\ge0}(1+j)2^{-j})$. For $s>2d$ use
\[
 \log|z'-\zeta|-\log|z-\zeta|
  =\Real\frac{z'-z}{z-\zeta}+O(d^2/s^2).
\]
The second bound in \eqref{v4rig:good} bounds the sum of
the linear terms by $\eps_T Td$ in modulus. By the first
bound, the sum of the remainders on
$2^j d<s\le2^{j+1}d$, $j\ge1$, is $O(2^{-j}\eps_T Td)$.
Summing proves \eqref{v4rig:increment}.

A maximizer $z'$ in \eqref{v4rig:envelope} satisfies
$x'-g(t)=k_T|y'-t|$. Hence
\[
 \log\theta\le\log|H(z')|
 \le\log|H(z)|-\big(Ck_T-O(\eps_T)\big)T|y'-t|.
\]
By \eqref{v4rig:graph} we must have $z'=z$ and
$|H(\gamma(t))|=\theta$ on $G_T$ for all large $T$.
On every fixed disk in the $w$ plane,
\eqref{v4rig:increment} gives
\[
 \left|\frac{E(z+w/T)}{E(z)}\right|
       \le \exp\{O(\eps_T|w|)\}.
\]
The quotient tends to one locally uniformly for $w\in\C$,
uniformly in $t\in G_T$. Indeed for any choice of the centers
the quotients are locally bounded for all sufficiently large
$T$. By Montel's theorem every sequence has a locally uniformly
convergent subsequence. Its limit has modulus at most one
and value one at zero, hence is identically one.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{v4rig:density}]
Use the graph and the sets $G_T$ from Lemma~\ref{ex:17:graph}.
Since $H(z)=e^{-CTz}E(z)$, we have locally uniformly in $w$
\begin{equation}\label{v4rig:localmodel}
 (AB)(z+w/T)=1+H(z)e^{-Cw}+o(1),\qquad z=\gamma(t),\quad t\in G_T .
\end{equation}

\paragraph{Zero measures on a fixed disk.}
First, $T^{-1}\log|AB|$ converges in measure on $D_{12}$
to $C(-x)_+$. On $x\ge\eta>0$ we have $H=o(1)$ uniformly.
On $x\le-\eta$ we have $|H|\ge e^{C\eta T/2}$ outside a set
of measure $o(1)$ by the $L^1$ estimate on $\log|E|$ in
the proof of Lemma~\ref{ex:17:graph}. Where this lower bound holds,
\[
 T^{-1}\log|AB|=-Cx+T^{-1}\log|E|+o(1).
\]
Now let $\eta\downarrow0$.

To pass to $L^1$, use $(AB)(1)=1+o(1)$ and
$\sup_{D(1,24)}\log|AB|=O(T)$. As in the proof of
Lemma~\ref{ex:17:graph}, the submean inequality and
Jensen's formula give an $L^1$ bound $O(T)$ and a zero
count $O(T)$ on $D(1,18)$. Subtract the logarithmic
kernels of those zeros. Their sum has $L^2$ norm $O(T)$
by the uniform $L^2$ bound for each kernel.
The harmonic remainder has $L^1$ norm $O(T)$ on $D(1,18)$, hence
supremum norm $O(T)$ on $D_{12}$.

This gives uniform
integrability of $T^{-1}\log|AB|$ on $D_{12}$. Since $b+r=C$,
the two upper bounds in \eqref{v4rig:bounds} now give
\begin{equation}\label{v4rig:logs}
 T^{-1}\log|A|\longrightarrow b(-x)_+,\qquad
 T^{-1}\log|B|\longrightarrow r(-x)_+
 \quad\text{in }L^1(D_{12}).
\end{equation}
Indeed, include the uniform $o(1)$ errors in the upper bounds.
The two nonnegative differences between those bounds and the
normalized logarithms have sum tending to zero in $L^1$.

Write $\operatorname{div} f$ for the zero counting measure
of $f$. The passage from logarithms to zero measures is the
one used by Borichev, Nishry and Sodin
\cite[\S2.1, (2.1.1)--(2.1.3)]{StrictBNS}.
Here the functions vary with $T$. Locally factoring them
at their zeros gives
\[
        \Delta\log|f|=2\pi\operatorname{div} f,\qquad
        \Delta(-x)_+=\delta_{x=0}\,dy
\]
in distributions, by $\Delta\log|z|=2\pi\delta_0$ and
integration by parts in $x$, respectively. Apply these
identities to \eqref{v4rig:logs}. Positivity gives local
weak convergence of measures in $D_{12}$,
\begin{equation}\label{v4rig:measures}
 T^{-1}\operatorname{div} A\longrightarrow
       \frac{b}{2\pi}\delta_{x=0}\,dy,\qquad
 T^{-1}\operatorname{div}(AB)\longrightarrow
       \frac{C}{2\pi}\delta_{x=0}\,dy .
\end{equation}

\paragraph{The constant in the local logarithmic derivative.}
For $R=3$ or $7$ put
\begin{equation}\label{v4rig:regularpart}
 \mu_{T,R}=T^{-1}(\operatorname{div} A)|_{D_R},\qquad
 L_{T,R}(z)=p_T(z)-\int\frac{d\mu_{T,R}(\zeta)}{z-\zeta}.
\end{equation}
The singularities of $L_{T,R}$ in $D_R$ are removable. These
holomorphic functions converge locally uniformly there. Indeed,
in distributions on $D_R$,
\[
 p_T=2\partial_z(T^{-1}\log|A|)\longrightarrow-b\one_{\{x<0\}}
\]
by \eqref{v4rig:logs}, including at the zeros by local
integrability of the simple poles. The restricted measures in
\eqref{v4rig:regularpart} converge weakly since $\partial D_R$
has zero limiting measure. The Cauchy integrals therefore converge
in distributions by convolution of the locally integrable kernel
$1/z$ with smooth tests.

To see directly that $L_{T,R}$ converges locally uniformly,
average against translates of a smooth radial function of
integral one supported in a sufficiently small disk. By
the mean value property such an average is $L_{T,R}$ at
the center. The first term in \eqref{v4rig:regularpart}
can be integrated by parts against these translates, with
uniform convergence by \eqref{v4rig:logs}. For the second,
the convolved tests form a compact family in
$C(\overline D_R)$ when the centers vary in a compact
subset of $D_R$. Weak convergence and bounded total mass
give uniform convergence on that family by a finite
approximation in the supremum norm.

Write $L_R$ for the limit. On $x>0$ in $D_R$,
\[
 L_R(z)=-\frac b{2\pi}\int_{-R}^R\frac{dy}{z-\ii y}.
\]
For $|t|<R$, continuity across the axis gives
\begin{equation}\label{v4rig:halfdensity}
 \Real L_R(\ii t)
 =-\frac b{2\pi}\lim_{x\downarrow0}\int_{-R}^R
            \frac{x\dd y}{x^2+(t-y)^2}
 =-\frac b2 .
\end{equation}
With $R=7$, \eqref{v4rig:measures} gives $\|\mu_{T,7}\|\ll1$,
and $L_{T,7}$ is bounded on $D_6$. Apply \eqref{v4rig:MM} to
\eqref{v4rig:regularpart} on $\gamma([-5,5])\subset D_6$
to get \eqref{v4rig:trace}. There are no zeros on this arc by
\eqref{v4rig:graph}. Interchanging $A$ and $B$ proves the second
trace estimate.

\paragraph{A separated set containing almost all zeros.}
We now select a set $\mathcal R_T$ of simple zeros
$\zeta_j=x_j+\ii y_j$ of $AB$ in $D_3$ satisfying
\begin{equation}\label{v4rig:separated}
 \begin{aligned}
 x_j&=g(y_j)+c/T+o(1/T),&
 |y_j-y_l|&\ge\pi/(CT)\quad(j\ne l),\\
 (\operatorname{div}(AB))(D_3)-\#\mathcal R_T&=o(T).
 \end{aligned}
\end{equation}
The location errors are uniform. For $t\in G_T$ write
$H(\gamma(t))=\theta e^{\ii\phi_t}$. The zeros of the model
in \eqref{v4rig:localmodel} are the simple points
\[
 w_n(t)=c+\ii(\phi_t+\pi+2\pi n)/C,\qquad n\in\Z .
\]

For fixed $M\ge1$, use \eqref{v4rig:localmodel} on
$|w|\le 10(M+|c|+1)$. For any fixed
$0<\epsilon<\min(1,\pi/(4C))$, each disk of radius $\epsilon$
about a model zero in $|w|\le 8(M+|c|+1)$ contains exactly
one zero of the product for large $T$. In
$|w|\le 6(M+|c|+1)$ there are no other zeros.
Indeed, outside the open disks and on their boundaries the
model has a positive lower bound on this fixed region,
uniformly in the phase by imaginary periodicity. Apply
Rouch\'e's theorem on the circles and the uniform approximation
elsewhere.

By a diagonal choice take $M=M_T\to\infty$ and matching radii
$\eps'_T\downarrow0$ with these conclusions and
$M_T(\operatorname{Lip}(g)+1/T)\to0$. Put
\[
 \eta_T=\left(\|g\|_\infty+\frac{M_T+|c|+1}{T}\right)^{1/2}.
\]
For $t\in G_T$, $|t|\le3-\eta_T$, even the large comparison
disk lies in $D_3$, since $10\eta_T^2<\eta_T$ eventually.
Let $\mathcal R_T$ consist of the zeros matched at some such $t$
to a model point with $|\im w_n(t)|\le M_T$. Every member is
simple, and
\[
 |T(x_j-g(y_j))-c|
 \le\eps'_T+\operatorname{Lip}(g)(M_T+1)=o(1).
\]

If two members have $T|y_j-y_l|\le\pi/C$, use the larger
comparison disk at a center for the first. The scaled real
parts of both zeros there are $c+o(1)$ and their scaled
imaginary parts have modulus at most $M_T+1+\pi/C$.
Hence both are matched in that disk. Distinct model points
differ in imaginary part by at least $2\pi/C$, so the two
zeros coincide.

To count the union, for every such $t$ we have
\[
 \sum_{\zeta_j\in\mathcal R_T}
  \one_{\{|y_j-t|\le(M_T+1)/T\}}\ge CM_T/\pi-O(1).
\]
The left side is measurable without a choice of the matching
as a function of $t$. Integration over
$G_T\cap[-3+\eta_T,3-\eta_T]$ gives
\[
 \frac{2(M_T+1)}{T}\#\mathcal R_T
 \ge (6-o(1))\big(CM_T/\pi-O(1)\big).
\]
The total count in $D_3$ is $(3C/\pi+o(1))T$ by
\eqref{v4rig:measures}, proving \eqref{v4rig:separated}.
In particular, for $t\in G_T\cap[-1,1]$, every zero with
$w=T(\zeta_j-\gamma(t))$ in a fixed bounded set belongs to
$\mathcal R_T$ for all sufficiently large $T$.

\paragraph{Straightening the Cauchy sum.}
Fix $w=X+\ii Y$, $X>0$. In \eqref{v4rig:regularpart} take
$R=3$ and evaluate at $\gamma(t)+w/T$, $|t|\le1$.
For all sufficiently large $T$,
\[
 g(t)+X/T-g(t+Y/T)\ge
 \big(X-\operatorname{Lip}(g)|Y|\big)/T>0 ,
\]
so \eqref{v4rig:graph} excludes zeros at the evaluation points.
The normalized counting measure of the zeros of $A$ outside
$\mathcal R_T$ in $D_3$ has mass $o(1)$ by
\eqref{v4rig:separated}. Its Cauchy integral tends to zero in
measure in $t$ by \eqref{v4rig:MM} on the translated graph.
Hereafter sum only over those $\zeta_j\in\mathcal R_T$ which
belong to $A$.

We vary the graph and the poles together. Estimating the
change in each summand separately would introduce a factor
$\operatorname{Lip}(g)\log T$, which need not tend to zero.
Choose $\kappa_T>0$ tending to zero with
$\operatorname{Lip}(g)\le\kappa_T$ on $\R$. For complex
$\eta$, $|\eta|<1/3$, put
\[
 \gamma_\eta(s)=\ii s+\eta g(s)/\kappa_T,\qquad
 v_j=y_j-Y/T,\qquad d_j=x_j-g(v_j).
\]
Consider
\begin{equation}\label{v4rig:deformation}
 Z_\eta(t)=\frac1T\sum_j
 \frac{1}{\gamma_\eta(t)-\gamma_\eta(v_j)+X/T-d_j}.
\end{equation}

At $\eta=\kappa_T$ the denominator equals
$\gamma(t)+w/T-\zeta_j$. The shift in $v_j$ makes the last
correction $X/T-d_j$ real. For $t$ outside the finite set of
$v_j$, the denominator has imaginary part of modulus at least
$(2/3)|t-v_j|$, so $Z_\eta(t)$ is holomorphic in $\eta$.
For each $\eta$ the imaginary coordinate of $\gamma_\eta$ is
increasing with differences between $2/3$ and $4/3$ times
those of the parameter, and the real coordinate has Lipschitz
constant at most $1/3$.

Thus the image is a graph of slope
at most $1/2$ and arclength dominates $(2/3)\,dt$.
The poles $\gamma_\eta(v_j)-X/T+d_j$ have total normalized
mass $O(1)$, independently of $\eta$. Integrating the
distribution bound in \eqref{v4rig:MM} gives
\[
 \sup_{|\eta|<1/3}\int_{-1}^1|Z_\eta(t)|^{1/2}\dd t\ll1.
\]
For each admissible $t$, Cauchy's derivative estimate from
$|\eta|\le1/4$ to $|\eta|\le1/8$, followed by the submean
inequality for $|Z_\eta(t)|^{1/2}$, gives
\[
 \sup_{|\eta|\le1/8}|\partial_\eta Z_\eta(t)|^{1/2}
 \ll\int_{|\eta|<1/3}|Z_\eta(t)|^{1/2}\,d^2\eta .
\]
Integration in $t$ and the estimate along $[0,\kappa_T]$ yield
\begin{equation}\label{v4rig:straight}
 \int_{-1}^1 |Z_{\kappa_T}(t)-Z_0(t)|^{1/2}\dd t
 \ll \kappa_T^{1/2}=o(1).
\end{equation}

By \eqref{v4rig:separated} and
$T|g(v_j)-g(y_j)|\le\kappa_T|Y|$ we have
$Td_j=c+o(1)$ uniformly. Hence
\begin{equation}\label{v4rig:vertical}
 \Real Z_0(t)=\sum_j
   \frac{X-c}{(X-c)^2+(Y-T(y_j-t))^2}+o(1)
\end{equation}
uniformly in $|t|\le1$. Indeed the exact kernel has $Td_j$ in
place of $c$. Since $X-c>0$, the derivative in this variable
is bounded in modulus by
$O_{X,c}((1+(Y-T(y_j-t))^2)^{-1})$. The separation in
\eqref{v4rig:separated} makes the sum of these bounds $O_{X,c,C}(1)$.
For $M>2|Y|+1$ the sum in \eqref{v4rig:vertical} over
$|T(y_j-t)|>M$ is $O_{X,c,C}(1/M)$.

\paragraph{A common set of centers.}
For each fixed $w\in\mathcal W$ we have proved in measure on
$[-1,1]$ that
\[
 \Real p_T(\gamma(t)+w/T)+\frac b2
 -\sum_j\frac{X-c}{(X-c)^2+(Y-T(y_j-t))^2}\longrightarrow0 .
\]
Here \eqref{v4rig:halfdensity} applies uniformly since
$\gamma(t)+w/T=\ii t+o(1)$, and the remaining errors are
controlled by \eqref{v4rig:straight}, \eqref{v4rig:vertical}
and the discarded mass estimate. Intersect $G_T\cap[-1,1]$ with
the conditions that the errors are small for a slowly increasing
finite list exhausting $\mathcal W$, with tolerances tending
to zero.

By finite unions followed by a diagonal choice the
resulting $J_T$ has measure $2-o(1)$. More explicitly,
for the first $k$ points require the errors to be at most
$1/k$. For each fixed $k$ the excluded set has measure
$o(1)$, so we may let $k$ increase sufficiently slowly.

Given $t_T\in J_T$, take a subsequence with
$H(\gamma(t_T))\to\theta e^{\ii\phi}$. Equation
\eqref{v4rig:localmodel} gives the asserted local convergence.
Each simple limiting zero attracts exactly one simple zero
of $AB$, hence a zero of exactly one factor. For each finite
set of indices $n$ the assignments take finitely many values.
Pass to a diagonal subsequence on which every fixed assignment
is eventually constant. The tail bound after
\eqref{v4rig:vertical} now gives \eqref{v4rig:limit}
on $\mathcal W$.
\end{proof}

\subsection{Decay on the scale of the zero spacing and periodicity}
\label{v4rig:decaysection}

Lemma~\ref{v4rig:density} assigns each limiting zero of $AB$
to one factor. For a suitable choice of centers and a subsequence
we show that this assignment is periodic.
The essential estimate is exponential decay of the logarithmic
derivative to the right of the graph on the scale $1/T$.
It forces the Fourier series of the sequence $(e_n)$ in
\eqref{v4rig:limit} to vanish on an open arc.

\begin{lemma}[Periodicity of the two sets of zeros]\leavevmode\label{v4rig:periodic}
\resultmark{Lemma}{Periodicity of the two sets of zeros}
Under the hypotheses of Lemma~\ref{v4rig:normalize},
\[
                         \frac{b}{C}\in\Q .
\]
In fact this follows from \eqref{v4rig:bounds} alone for
holomorphic $A,B$ on a neighborhood of the disk, with
$H=AB-1$, $E=e^{CTz}H$, $C=b+r>0$, $b,r\ge0$ and $a>0$.
\end{lemma}

\begin{auxlemma}[Decay at selected centers]\leavevmode\label{ex:17:decay}
\resultmark{Lemma}{Decay at selected centers}
Assume \eqref{v4rig:bounds} as in Lemma~\ref{v4rig:periodic}.
For a fixed countable dense subset $\mathcal W$ of the open
right half-plane use $p_T,\gamma,g,c,J_T$ from
Lemma~\ref{v4rig:density}. There are $t_T\in J_T$ such that
for $z_T=\gamma(t_T)$ and $d=a/24$,
\begin{equation}\label{v4rig:micro}
 \limsup_{T\to\infty}|p_T(z_T+w/T)|
       \ll (1+|Y|/X)^2e^{-dX}
       \qquad(w=X+\ii Y,\ X>0).
\end{equation}
The limit superior is taken for each fixed $w$. The centers
and the implied constant are independent of $w$.
\end{auxlemma}

\begin{proof}
At distance $O(1/T)$ from the graph, the term $o(T)$ in
the exponents in \eqref{v4rig:bounds} could exceed the
desired decay. We combine the estimates on the graph with
an estimate at fixed positive distance from it.

\paragraph{Bounds up to the graph.}
In the closed region $|y|\le2$, $g(y)\le x\le2$, we have
$|AB|\ge1/2$ by \eqref{v4rig:graph}. The function $p_T$ is
holomorphic on a neighborhood of this region and
\begin{equation}\label{v4rig:macro}
 |p_T(z)|=\frac{|A'(z)B(z)|}{T|A(z)B(z)|}
           \le\exp\{-aTx/3+o(T)\}.
\end{equation}
For $x\ge1/T$, apply Cauchy's formula to $A-1$ on a circle
of radius $1/T$ and use \eqref{v4rig:bounds}. For $x<1/T$
we have $x\ge-o(1)$ and can use the first two bounds there.
On the graph the weak estimate \eqref{v4rig:trace}, obtained
from the Mattila--Melnikov inequality \eqref{v4rig:MM}, gives
\begin{equation}\label{v4rig:half}
 \int_{-2}^2 |p_T(\gamma(t))|^{1/2}\dd t
        \ll\int_0^\infty\min(1,\lambda^{-2})\dd\lambda\ll1 .
\end{equation}

\paragraph{A conformal map with derivative estimates.}
We construct a conformal map $\Phi=\Phi_T$ of the right
half-plane onto $\{x+\ii y:x>g(y)\}$, continuous up to its
boundary, such that
\begin{equation}\label{v4rig:flat}
 \begin{aligned}
 &\sup_{\Real\xi\ge0}|\Phi(\xi)-\xi|=o(1),\\
 &\left\|\sup_{\substack{v>0\\|u'-u|\le Lv}}
         |\Phi'(v+\ii u')-1|\right\|_{L^2(\dd u)}=o(1)
                              \qquad (L\ge0\ \text{fixed}).
 \end{aligned}
\end{equation}
For the upper half-plane parametrization of a Lipschitz graph
and its boundary derivative, see Kenig
\cite[Theorems~1.1 and~1.10]{StrictKenig} as described in
\cite[\S2.2]{StrictCNS}.

We prove \eqref{v4rig:flat} for the
present family of graphs, including the change of boundary
measure, since we need estimates tending to zero as $T\to\infty$.
Let $\HH$ be the real Hilbert transform on $\R$ with
multiplier $\ii\operatorname{sgn}\omega$ for the Fourier
transform with kernel $e^{-\ii u\omega}$.

This sign gives
the harmonic conjugate on the right half-plane. Put
$k=\operatorname{Lip}(g)=o(1)$. The equation
\[
           \psi(u)=g\big(u+\HH\psi(u)\big)
\]
has a unique real $L^2$ solution for large $T$. Indeed,
$\HH$ is isometric by Plancherel since its multiplier has
modulus one almost everywhere. The map on the right sends
zero to $g$ and has Lipschitz constant at most $k<1$ on
$L^2$. The contraction principle gives
\[
             \|\psi\|_2\le (1-k)^{-1}\|g\|_2=o(1)
\]
by the support bound for $g$.

Put $t(u)=u+\HH\psi(u)$.
For $|h|\le1$ compare
$g(t(u+h))$ to $g(t(u)+h)$ and then to $g(t(u))$. The last
difference vanishes unless $|t(u)|\le10$, a set of bounded
measure by the $L^2$ bound for $\HH\psi$. Hence
\[
 \|\psi(\cdot+h)-\psi\|_2
 \le k\|\HH(\psi(\cdot+h)-\psi)\|_2+O(k|h|).
\]
Thus $\|\psi(\cdot+h)-\psi\|_2\ll k|h|$. By Plancherel
and Fatou's lemma applied to the multiplier
$(e^{\ii h\omega}-1)/h$, we get $\|\psi'\|_2\ll k=o(1)$.
Consequently $f=\psi+\ii\HH\psi$ satisfies
\[
        \|f\|_{W^{1,2}(\R)}=o(1),\qquad
        \|f\|_\infty^2\le 2\|f\|_2\|f'\|_2=o(1).
\]
The second inequality follows by integrating the derivative
of $|f|^2$ for the locally absolutely continuous representative.
With the corresponding continuous $t$, the equation
$\psi=g\circ t$ holds everywhere.

With $\mathcal P_v(u)=v/(\pi(v^2+u^2))$ put
\[
 \Phi(v+\ii u)=v+\ii u+(\mathcal P_v*f)(u),\qquad
 \Phi(\ii u)=g(t(u))+\ii t(u).
\]
The multiplier for the passage from $\psi$ to $f$ is
$1-\operatorname{sgn}\omega$. Hence $\widehat f$ is
supported on $\omega\le0$, where the Poisson multiplier is
$e^{v\omega}$. This proves holomorphy for $v>0$ and gives
\[
 \Phi'(v+\ii u)-1=-\ii(\mathcal P_v*f')(u).
\]
The right hand side converges to $-\ii f'$ in $L^2$ by
Plancherel and at every Lebesgue point of $f'$ by the
Poisson approximation to the identity.

For $|u'-u|\le Lv$ we have
$\mathcal P_v(u'-s)\ll_L\mathcal P_v(u-s)$.
Summing over $|s-u|\le v$ and the dyadic annuli about $u$
gives
\[
    |(\mathcal P_v*f')(u')|\ll_L
    \sup_{\rho>0}\frac1{2\rho}
          \int_{u-\rho}^{u+\rho}|f'(s)|\dd s.
\]
Each centered average is the mean of the two one-sided
averages. For $[u-\rho,u+\rho]\subset[-R,R]$ both are bounded
by the supremum of the averages of $|f'|$ over subintervals
of $[-R,R]$ with endpoint $u$. By Hardy and Littlewood
\cite[Theorems~7 and~10, pp.~95--96, 98]{StrictHL} with
exponent two, the $L^2([-R,R])$ norm of this supremum is
$O(\|f'\|_2)$ uniformly in $R$. Extend it by zero and let
$R\to\infty$. Monotone convergence bounds the $L^2(\R)$ norm
of the centered maximal function by $O(\|f'\|_2)=o(1)$.
Together with
$|\Phi(\xi)-\xi|\le\|f\|_\infty$ this proves
\eqref{v4rig:flat}.

For a target off the graph the number of preimages counted
with multiplicity is locally constant by the argument
principle. Indeed on a large right half-disk the image of
the diameter lies on the graph and the image of the semicircle
escapes to infinity uniformly. The principle applies by
continuity up to the boundary, or by first moving the contour
slightly into the half-plane.

For large $T$ the points
$1,-1$ lie in the two respective components of the complement.
At these points the boundary winding numbers are those for
the identity by \eqref{v4rig:flat}, namely one and zero.
If an interior point mapped to the graph, openness would give
preimages on both sides. Thus $\Phi$ is conformal onto the
specified region.

For almost every $u$, the boundary derivative is
$\Phi'(\ii u)=t'(u)-\ii\psi'(u)$ and
$|\psi'(u)|\le k|t'(u)|$, since $\psi=g\circ t$ and both
$\psi,t$ are locally absolutely continuous. At such points of
vertical convergence, integration of the derivative gives
\[
 \Phi(v+\ii u)=\Phi(\ii u)+v(t'(u)-\ii\psi'(u))+o(v).
\]
Since the image lies to the right of the graph,
\[
    v t'(u)+o(v)\ge g(t(u)-v\psi'(u)+o(v))-g(t(u))
                             \ge-kv|\psi'(u)|+o(v).
\]

It follows that $t'(u)\ge-k|\psi'(u)|\ge-k^2|t'(u)|$,
so $t'\ge0$ almost everywhere. Thus $t$ is nondecreasing
and onto, with
\begin{equation}\label{v4rig:arclength}
 |\Phi'(\ii u)|\le(1+k^2)^{1/2}t'(u),\qquad
 \|t'-1\|_2=o(1),\qquad t(u)=u+o(1)
\end{equation}
uniformly in the last assertion. We apply the one-dimensional
area formula of Haj\l asz
\cite[Theorem~2, part~2, p.~94]{StrictHaj}.
Local absolute continuity gives differentiability almost
everywhere and Lusin's condition that null sets have null
images. A value with more than one preimage is the value
on a nondegenerate interval of constancy, and the set of
such values is countable. Thus for measurable $E\subset\R$
and nonnegative Borel $h$,
\[
   \int_E h(t(u))t'(u)\dd u=\int_{t(E)}h(s)\dd s .
\]

\paragraph{Propagation from the right.}
Choose $v_+\in[.9,1]$ and $v_-\in[-1,-.9]$ with
$\sup_{v>0}|\Phi'(v+\ii v_\pm)|\le2$ by
\eqref{v4rig:flat}. For any $|u|\le1/3$ put $z_0=\Phi(\ii u)$.
On $0<\Real\xi<1$, $v_-<\im\xi<v_+$, use
\[
 \mathcal V(\xi)=|\Phi'(\xi)|
  \left|p_T(\Phi(\xi))
         \exp\{dT\xi+dT(\Phi(\xi)-z_0)^2\}\right|^{1/2}.
\]
This is subharmonic, since it is the square root of the
modulus of the holomorphic function obtained by multiplying
the expression inside the absolute value by $(\Phi')^2$.
The closed rectangle maps into the region of \eqref{v4rig:macro}.

On the right edge $\Phi'$ is bounded by Cauchy's formula
for $\Phi-\operatorname{id}$,
and the logarithm of the modulus inside the square root is
at most $(-a/3+2d+o(1))T$. On either horizontal edge write
$v=\Real\xi$. Since $|v_\pm-u|>1/2$, the same logarithm is
bounded by
\[
       \big(-av/3+dv+d(v^2-1/4)+o(1)\big)T
                        \le(-d/4+o(1))T .
\]
Hence on all three edges with $v>0$ we have
$\mathcal V\le e^{-dT/16}$ for large $T$, uniformly in $u$.

On the left edge $\Real((\Phi(\ii u')-z_0)^2)\le0$ by the
slope bound. The boundary value of $\mathcal V$ is therefore
majorized almost everywhere on that edge by
\[
 M(u')=\one_{[v_-,v_+]}(u')|\Phi'(\ii u')|\,
                   |p_T(\Phi(\ii u'))|^{1/2}.
\]
This function is independent of $u$ and has $\|M\|_1\ll1$
by \eqref{v4rig:half} and \eqref{v4rig:arclength}. We claim
that throughout the rectangle
\begin{equation}\label{v4rig:propagate}
 \mathcal V(v+\ii u')\le e^{-dT/16}+(\mathcal P_v*M)(u').
\end{equation}

At fixed $T$ first truncate at $v=\eps>0$. Extend the
values of $\mathcal V$ on this new edge by zero and take
their Poisson integral from that line, adding $e^{-dT/16}$.
This harmonic function majorizes $\mathcal V$ by the
subharmonic maximum principle. At the two corners of the
new edge the horizontal estimates already give the required
bound by the constant alone, so the jumps in the extension
cause no error.

As $\eps\downarrow0$ the extended data
converge in $L^1$ by the $L^2$ convergence of $\Phi'-1$
on the finite interval and continuity of the other factors
on the closed rectangle. At a fixed interior point the
Poisson kernels from the lines $v=\eps$ converge uniformly
on that interval as $\eps\downarrow0$. The limiting boundary
function is bounded by $M$. This proves \eqref{v4rig:propagate}.

\paragraph{A common choice of centers.}
By the weak $(1,1)$ maximal inequality
\cite[Corollary~1, (1.7), p.~649]{StrictMelas} and $\|M\|_1\ll1$,
outside a set of measure at most $1/16$ the centered
maximal function of $M$ is bounded by a fixed constant.
For every remaining $u$,
\begin{equation}\label{v4rig:poissonbound}
 (\mathcal P_v*M)(u')\ll 1+|u'-u|/v.
\end{equation}
Indeed the mass on $|s-u'|\le 2^jv$ is
$O(2^jv+|u'-u|)$ for $j\ge0$. Multiply these bounds by
$O(2^{-2j}/v)$ and sum.

By \eqref{v4rig:flat}, excluding a further set of measure
$o(1)$, we have
\[
 \sup_{\substack{v>0\\ |u'-u|\le Lv}}
       |\Phi'(v+\ii u')-1|=o(1)
\]
for every fixed $L$. For instance take $L$ an integer
tending to infinity sufficiently slowly and use Chebyshev's
inequality with a threshold tending to zero sufficiently
slowly. Let $E$ be the union of the excluded sets in
$[-1/3,1/3]$. By the area formula and \eqref{v4rig:arclength},
\[
 |t(E)|=\int_E t'(u)\dd u
   \le |E|+|E|^{1/2}\|t'-1\|_2\le1/16+o(1).
\]
The image of the full interval contains $[-1/4,1/4]$.
Since $|[-1,1]\setminus J_T|=o(1)$, we can choose a remaining
$u_T$ with $t_T=t(u_T)\in J_T\cap[-1/4,1/4]$. Make this
choice once for each $T$, using the fixed bound for the
maximal function above.

Now take $u=u_T$, $z_0=z_T$. For each fixed $w=X+\ii Y$
with $X>0$ we have
\[
 \xi=\Phi^{-1}(z_T+w/T)=\ii u_T+(w+o(1))/T,\qquad
 \Phi'(\xi)=1+o(1).
\]
Indeed integration of $\Phi'-1$ along segments from
$\ii u_T$ gives
\[
 T\big(\Phi(\ii u_T+w'/T)-z_T\big)=w'+o(1)
\]
uniformly for $w'$ on compact subsets of the right half-plane,
since each such subset is contained in a fixed cone.

On a
small circle about $w$ apply Rouch\'e's theorem after
subtracting $w$. This gives the inverse estimate, and the
same cone bound gives the derivative estimate. This $\xi$
is in the rectangle for large $T$. We have
\[
 T\Real\xi\to X,\qquad
 \frac{|\im\xi-u_T|}{\Real\xi}\to\frac{|Y|}{X},\qquad
 T(\Phi(\xi)-z_T)^2=w^2/T\to0 .
\]
Substitute in \eqref{v4rig:propagate}, use
\eqref{v4rig:poissonbound} and square. This proves
\eqref{v4rig:micro}. The aperture required for convergence
may depend on $w$, whereas the constant in
\eqref{v4rig:poissonbound} is independent of the aperture.
\end{proof}

We shall apply the following case of Helson's theorem, in
the form of Borichev, Sodin and Weiss
\cite[\S\S2.1 and~3.1, Theorem~4]{StrictBSW}, to the
sequence in \eqref{v4rig:limit}. A change of sign in the
Fourier exponent merely reflects the arc. The theorem applies
to individual sequences without any stationarity hypothesis.
We give a proof to exhibit the dependence on the arc.

\begin{auxlemma}[Periodicity from a gap in the spectrum]\leavevmode\label{ex:17:helson}
\resultmark{Lemma}{Periodicity from a gap in the spectrum}
Let $I$ be a nonempty open arc of $\R/(2\pi\Z)$. Suppose
$(e_n)_{n\in\Z}$ takes values in $\{0,1\}$ and
\[
                 \sum_{n\in\Z} e_n e^{-\ii n\omega}=0
                 \quad\text{on }I
\]
in distributions. Then $(e_n)$ is periodic with a period
bounded in terms of $I$ alone.
\end{auxlemma}
\begin{proof}
In $\{0,1\}^{\Z}$ with the product topology the family of
sequences satisfying the hypothesis for this fixed $I$
is compact. Indeed, testing against a smooth function
supported in $I$ uses absolutely summable Fourier
coefficients, so the condition is closed. The family is
invariant under shifts since these multiply the distribution
by a character.

If two members agree for all $n<0$, let $a_n$ be their
difference and let $D=\sum_n a_n e^{-\ii n\omega}$. With
bilinear distributional pairing using $\dd\omega/(2\pi)$,
\[
 \left\langle D,\frac1{1-ze^{\ii\omega}}\right\rangle
   =\begin{cases}
      \displaystyle\sum_{n\ge0}a_n z^n,& |z|<1,\\
      0,& |z|>1 .
     \end{cases}
\]
Both formulas follow from the geometric series on the
respective domains. The pairing extends holomorphically
across $e^{-\ii\omega_0}$ for any $\omega_0\in I$. Insert
a smooth cutoff equal to one near the support of $D$ and
zero near $\omega_0$, so that in a neighborhood of this
point the resulting test is holomorphic in $z$ with values
in the smooth functions on the circle. The identity theorem
now forces the power series to vanish. Thus the two
sequences coincide.

There is a fixed $N\ge1$ such that agreement at
$-N,\ldots,-1$ implies agreement at zero for all members
of this family. Otherwise take pairs agreeing at those
indices but differing at zero for arbitrarily large $N$.
By compactness a subsequence converges to two members
agreeing at all negative indices and differing at zero,
contrary to uniqueness.

By translation invariance each occurring $N$-tuple
$(e_{j-N+1},\ldots,e_j)$ determines its successor.
Among the $2^N+1$ tuples ending at $j-2^N,\ldots,j$ two
coincide. Their subsequent tuples agree at the same separation,
so the tuple ending at $j$ lies on a periodic orbit. This holds
for every integer $j$, and successive tuples must belong to
the same orbit. Thus $(e_n)$ has a period $m\le2^N$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{v4rig:periodic}]
Fix a countable dense subset $\mathcal W$ of the open right
half-plane and put $d=a/24$. Choose the centers $t_T\in J_T$
of Lemma~\ref{ex:17:decay} for this $\mathcal W$, and pass
to the subsequence in Lemma~\ref{v4rig:density} common to all
$w\in\mathcal W$. With $\lambda_n,e_n$ as in
\eqref{v4rig:limit} put
\[
 \mu=\sum_{n\in\Z}e_n\delta_{\lambda_n},\qquad
 R_X(Y)=-\frac b2+\int_{\R}
       \frac{X-c}{(X-c)^2+(Y-s)^2}\dd\mu(s).
\]
The series is locally uniformly convergent on $X>0$ since
$c<0$ and $\lambda_n=\lambda_0+2\pi n/C$. By
\eqref{v4rig:limit} and \eqref{v4rig:micro}, first on
$\mathcal W$ and then by continuity everywhere on $X>0$,
\begin{equation}\label{v4rig:localdecay}
         |R_X(Y)|\ll (1+|Y|/X)^2 e^{-dX}.
\end{equation}
All subsequent limits as $X\to\infty$ concern this limiting
function, after the subsequence in $T$ has been taken.

\paragraph{An interval on which the Fourier transform vanishes.}
For the relation between uniform exponential decay of the
Poisson integral of a bounded function and a gap in its
spectrum, see Ostrovskii and Ulanovskii
\cite[\S1, (2)--(4), p.~219]{StrictOU}. Our measure is
discrete and \eqref{v4rig:localdecay} permits polynomial
growth in $Y$. We give the distributional argument on
$(0,d)$ to separate the constant term.
Use $\widehat f(\xi)=\int_{\R} f(Y)e^{-\ii Y\xi}\dd Y$.
On $(0,d)$, in distributions,
\[
                 \widehat R_X=\pi e^{-(X-c)\xi}\widehat\mu .
\]

Indeed for finite symmetric truncations of $\mu$ this is
the Fourier transform of the Poisson kernel times $\pi$.
The constant term has transform supported at zero. For
fixed $X$ the full lattice sum of the absolute values of
the kernels is bounded uniformly in $Y$ by periodicity.
Thus one can pass to the limit against Schwartz tests on
the original side. On the transform side the truncations
of $\mu$ converge in tempered distributions and the
multiplier is smooth on the indicated interval.

For $\varphi\in C_c^\infty(0,d)$ choose $\delta>0$ with
$\operatorname{supp}\varphi\subset(0,d-\delta)$ and test
the identity by $\varphi_X(\xi)=e^{(X-c)\xi}\varphi(\xi)$.
For $X\ge1$, integration by parts gives
\[
 |\widehat{\varphi_X}(Y)|
   \ll_\varphi (1+X)^4 e^{(d-\delta)X}(1+|Y|)^{-4}.
\]
Consequently \eqref{v4rig:localdecay} gives
\[
 \pi|\langle\widehat\mu,\varphi\rangle|
 =|\langle R_X,\widehat{\varphi_X}\rangle|
 \ll_\varphi(1+X)^4e^{-\delta X}\longrightarrow0 .
\]
It follows that $\widehat\mu=0$ on $(0,d)$. Removing the
nonvanishing factor $e^{-\ii\lambda_0\xi}$ and setting
$\omega=2\pi\xi/C$, we have for some open arc $I$ of
$\R/(2\pi\Z)$
\begin{equation}\label{v4rig:arc}
                \sum_{n\in\Z}e_n e^{-\ii n\omega}=0
                         \quad\text{on }I
\end{equation}
in distributions. One may take the image of any sufficiently
short open subinterval of $(0,d)$.

\paragraph{The contribution of one period.}
By \eqref{v4rig:arc} and Lemma~\ref{ex:17:helson}, the
sequence $(e_n)_{n\in\Z}$ has a period $m\ge1$.
Suppose that $k_1$ entries in a period of length $m$ equal
one. Each such entry contributes at $Y=0$ a progression
of step $h=2\pi m/C$. For a fixed translate $\lambda$ its
contribution tends to
\[
 \lim_{X\to\infty}\frac1{X-c}\sum_{j\in\Z}
      \frac{1}{1+((\lambda+jh)/(X-c))^2}
   =\frac1h\int_{\R}\frac{\dd v}{1+v^2}
   =\frac{C}{2m}
\]
by Riemann summation, with the tails controlled by the
integral of $v^{-2}$. By \eqref{v4rig:localdecay},
\[
          0=\lim_{X\to\infty} R_X(0)
            =-\frac b2+\frac{k_1 C}{2m}.
\]
Thus $b/C=k_1/m$, as asserted.
\end{proof}

\subsection{Excluding equality in the limiting comparison}

The interpolation in Section~\ref{exactsection20} leaves
only one possible pair of limiting lengths at $B_{\rm c}$.
We use Lemma~\ref{lem:v4short} to exclude short positive
lengths there. Lemma~\ref{v4rig:periodic} will then contradict
the arithmetic of the root $e_*$ in Theorem~\ref{thm:exact20}.

\begin{auxlemma}[Irrationality of the limiting ratio]\leavevmode\label{ex:17:irrational}
\resultmark{Lemma}{Irrationality of the limiting ratio}
At $e=e_*$ and $K_0=Y$ use the parameters of
Lemma~\ref{ex:16:interpolation} at $t=1$. Put
\[
   b_*=\frac{1-s_F^*}{2},\qquad C_*=L_*-3c_* .
\]
Then $b_*/C_*\notin\Q$.
\end{auxlemma}
\begin{proof}
Write $Y=Y_0+2e$, $p'=P_0+10e$ and put
$c_1=55e/(102p')$, $d_1=11e/Y$. By the formula for
$S_F$ in Section~\ref{exactsection20},
\[
 \frac{1-S_F(c_1,d_1)}{2}
  =\frac{1/4-A_F+c_1+(3/2-2A_F+k_F)d_1}{1/2+3d_1}.
\]
Divide by $L_*-3c_1$ and multiply numerator and denominator
by $p'Y$. At $e=e_*$ this gives $b_*/C_*=N(e_*)/D(e_*)$, where
\[
 \begin{aligned}
 N(e)&=(1/4-A_F)p'Y+(55/102)eY
                 +(3/2-2A_F+k_F)11ep',\\
 D(e)&=(Y/2+33e)(L_*p'-165e/102).
 \end{aligned}
\]

Both $N$ and $D$ have degree at most two, and $D(e_*)>0$
since $L_*-3c_*>0$. To see that they are linearly independent,
take $e_0=-19/(34\cdot275)$, so $Y=-66e_0>0$ and $p'>0$.
Then $D(e_0)=0$, whereas
\[
 N(e_0)=e_0\big\{(44A_F+11k_F)p'+(55/102)Y\big\}<0
\]
by $A_F=.227778/4$ and $k_F=11/102-.022041>0$.
If $N(e_*)/D(e_*)=q\in\Q$, the nonzero polynomial $N-qD$
of degree at most two would vanish at $e_*$, contrary to
Theorem~\ref{thm:exact20}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:v4strict}]
Suppose the assertion fails. Let $e_n>e_*$ decrease to
$e_*$ in the parameter range of Section~\ref{exactsection20}.
For every $n$ choose a number field and a character such that
\[
              \beta_\psi>2797/3300-e_n .
\]
By Lemma~\ref{ex:03:descent} we may take the field to
contain $\mu_{12}$ and the character to have infinite order
modulo norm powers.

Choose the orientation as in the proof
of Theorem~\ref{thm:qrh20}.
Put $Y_n=Y_0+2e_n$ and choose $K_{0,n}$ and $J_n\in\Z_{>0}$
with
\[
 \begin{gathered}
 .13826\le K_{0,n}<Y_n,\qquad Y_n-K_{0,n}\longrightarrow0,\\
 J_n\longrightarrow\infty,\qquad \kappa_n=K_{0,n}/J_n\le10^{-11}.
 \end{gathered}
\]
After omitting finitely many $n$ these parameters satisfy the
bounds in Section~\ref{exactsection20}. The positive difference
$\Delta=\beta_\psi-2797/3300+e_n$ permits the same choice
of $\omega$ in \eqref{v4high:saving} as in the proof of
Theorem~\ref{thm:exact20}.

For each fixed $n$, take $Z\to\infty$ along the sequence
obtained in that proof. The estimate of Lemma~\ref{ex:16:count}
and the subsequent construction of the two length sets apply
throughout this parameter range.
Since $\tau>.14$ we have $x=x_1=\kappa_n/\tau\to0$ as
$n\to\infty$. Suppress $n$ on the other parameters.
Use $e_n,K_{0,n}$ in the functions $c(t),d(t)$ of
\eqref{eq:cd20}, but keep the functions $s_i(t),\gamma_i(t),z_i(t)$
at $e_*,K_0=Y$, as in Section~\ref{exactsection20}. Thus
\begin{equation}\label{v4rig:tight}
 \begin{gathered}
 j_0\ge \alpha+\delta-c(t),\qquad
 0\le\delta\le d_p\le d(t),\qquad C=L_*-3c(t),\\
 s_F^{\rm act}=1-2b,\qquad s_I^{\rm act}=1-r,\qquad
 s_F^{\rm act}+2s_I^{\rm act}\le 3-2L_*+6c(t).
 \end{gathered}
\end{equation}
Lemma~\ref{ex:16:lower} gives $s_F^{\rm act}>.2125$
and $s_I^{\rm act}>.2130$.

First exclude $s_I^{\rm act}\le.22497$ for all sufficiently
large $n$. In this range set $s=s_I^{\rm act}$,
$\gamma=.001155$ and take the lengths
\[
 \begin{aligned}
 a_0&=x\lfloor .009/x\rfloor,\\
 z&=x\left\lfloor\frac{s+11/102-.00001-2\gamma}{x}\right\rfloor-2a_0 .
 \end{aligned}
\]
By Lemma~\ref{lem:inverse20} and \eqref{necessary20},
\[
 \gamma\le c(t)+d_pz-\delta s
 \le c(t)+d(t)\big(.22497+11/102-.01801-2\gamma+4x\big).
\]
At $e=e_*,\,K_0=Y$ the last expression is less than
$\gamma-.000013$ uniformly in $t$ and $0<x\le10^{-10}$ by
\eqref{eq:shortinversemargin}. Since $c(t),d(t)$ converge
uniformly to their values there, the last expression is
less than $\gamma$ for all sufficiently large $n$, a contradiction.

Pass to a subsequence on which
$t,d_p,\delta,s_F^{\rm act},s_I^{\rm act}$ converge and
write $t_\infty=\lim t$.

\paragraph{The unique possible limiting parameters.}
Suppose for $i=F$ or $I$ that
$\lim s_i^{\rm act}<s_i(t_\infty)$. For all sufficiently
large $n$ put $s=s_i^{\rm act}$ and $\gamma=\gamma_i(t)$.
We have $s<s_i(t)$ and $s+4\gamma\le\Xi_i$. For $i=F$ use
line~5 of Lemma~\ref{lem:newordinary} with $a_0=.011020$.
For $i=I$ use Lemma~\ref{lem:newinverse} with
$a_0=x\lfloor(.16666s-.02629)/x\rfloor$. Thus the two
choices of total prime length are
\[
 z=\begin{cases}
 x\lfloor(s+k_F-2\gamma)/x\rfloor,&i=F,\\
 x\lfloor(s+11/102-.00001-2\gamma)/x\rfloor-2a_0,&i=I.
 \end{cases}
\]
Put $D=1-s$. The lower exponent in \eqref{necessary20} must
be at most $\alpha+(D+z)/2-\gamma$. Hence
\begin{equation}\label{v4rig:necessary}
 \begin{gathered}
 \gamma\le c(t)+d_p z-\delta(1-D),\\
 |z-(h_i s_i^{\rm act}+k_i-2\gamma)|\le 4x,\\
 h_F=1,\quad h_I=1-2(.16666).
 \end{gathered}
\end{equation}
Write $c_\infty=\lim c(t)$ and $d_\infty=\lim d(t)>0$.
Since $h_i>0$ and $x\to0$,
\[
 \lim z=h_i\lim s_i^{\rm act}+k_i-2\gamma_i(t_\infty)
                     <z_i(t_\infty).
\]
As $\delta\ge0$ and $d_p\le d(t)$,
\eqref{v4rig:necessary} gives
\[
 \gamma_i(t_\infty)
 \le c_\infty+d_\infty\lim z
 <c_\infty+d_\infty z_i(t_\infty)
 \le\gamma_i(t_\infty),
\]
where the last inequality is $M_i(t_\infty)\ge0$ from
Lemma~\ref{ex:16:interpolation}. Thus $\lim s_i^{\rm act}
\ge s_i(t_\infty)$ for both $i$.

At the limiting parameters, with $\rho=\ell/p'>0$,
the identity in the proof of that lemma gives
\[
 s_F(t_\infty)+2s_I(t_\infty)-3+2L_*-6c_\infty
                         =.6\rho(1-t_\infty).
\]
The left hand side is nonpositive by \eqref{v4rig:tight}.
Both lower bounds must therefore be equalities, and
\[
       t_\infty=1,\qquad s_F^{\rm act}\to s_F^*,
       \qquad s_I^{\rm act}\to s_I^* .
\]
In particular $C\to C_*=L_*-3c_*$ and
\[
 b\to b_*=(1-s_F^*)/2,\qquad r\to r_*=1-s_I^*,\qquad
 b_*+r_*=C_* .
\]

Now take
\[
          \gamma=\gamma_i^*
                    -\tfrac14(s_i^{\rm act}-s_i^*)_+ .
\]
The inequality $s_i^{\rm act}+4\gamma\le\Xi_i$ holds by
construction. Since $.00044<\gamma_i^*<\Gamma_i$ by
Lemma~\ref{ex:16:interpolation}, this choice is permitted
for all sufficiently large $n$. In particular
$s_I^{\rm act}\to s_I^*>.22497$, so the same inverse length
$a_0=x\lfloor(.16666s_I^{\rm act}-.02629)/x\rfloor$ is admissible.
With the preceding rounding we have $z\to z_i^*>0$.
Since $1-D\to s_i^*>0$, taking limits in \eqref{v4rig:necessary}
yields
\[
 c_*+d_* z_i^*=\gamma_i^*
       \le c_*+(\lim d_p)z_i^*-(\lim\delta)s_i^*
       \le c_*+d_*z_i^*.
\]
Consequently
\begin{equation}\label{v4rig:equal}
                d_p\to d_*>0,\qquad \delta\to0 .
\end{equation}

\paragraph{Exclusion of short lengths.}
Fix $a'=5\cdot10^{-11}$. Suppose that for some fixed
$0<\eta<a'$ and infinitely many $n$ one of the sets
$\Sigma_n(F),\Sigma_n(I)$ contains $h=h_n\in[\eta,a']$.
Pass to a subsequence on which the same set contains $h$.
Use the ordinary moment at $D=2b$ with the preceding choice
of $\gamma$ and one further factor of length $h$ for the
same character attaining the maximum in
Lemma~\ref{v4mix:center}.

For each fixed $n$ we need both lower bounds on the same
set of twists. Repeat the proof of Lemma~\ref{v4mix:moment}
at $b$ and at $h$. By the construction of the sets $\Sigma_n$,
for each fixed derivative order the supremum over any closed
rational neighborhood of either length is at least $U^{-o(1)}$
uniformly in $u$ on the same subclass.
For each $u$ choose a dyad and a Fourier
mode at each of these two lengths. With precision $\eta'>0$
there are
\[
                    O\big((U^{\eta'}\log U)^2\big)
\]
possible pairs of choices. Retain one pair occurring most
often, then let $\eta'\downarrow0$ sufficiently slowly as
$U\to\infty$. The two test functions and scales are now
common to $U^{j_0+o(1)}$ twists, and all fixed seminorms
are $U^{o(1)}$. Take two copies of the
ordinary sum of length $b$ and one copy of the sum of
length $h$. By Lemma~\ref{lem:v4short} the accompanying
prime sums have total length $z-\xi-h$.

The lower exponent for the second moment in
\eqref{v4rig:amplifier} is at least
\[
              j_0+(.5-\delta)(D+h)+(.5-d_p)(z-\xi-h).
\]
Since $D=1-s_F^{\rm act}$ and
$G_0=s_F^{\rm act}/4-11/204+\gamma$, the upper exponent
in \eqref{v4rig:amplifier} is $\alpha+(D+z)/2-\gamma$.
Using $j_0\ge\alpha+\delta-c(t)$ gives
\[
 \gamma\le c(t)+d_pz-(d_p-\delta)h+
              (.5-d_p)\xi-\delta(1-D).
\]
Since $\xi<x\to0$ and $h\ge\eta$, \eqref{v4rig:equal} gives
\[
       \gamma_F^*\le c_*+d_*z_F^*-d_*\eta<\gamma_F^* .
\]
This proves \eqref{v4rig:gap} with $a=a'$. At each fixed
$n$ the numbers of all factors were fixed before taking
the limit in $U$.

\paragraph{Conclusion.}
The length sets now satisfy \eqref{v4rig:contact} and
\eqref{v4rig:gap} with limiting lengths $b_*,r_*,C_*$.
In particular $a'<\min(b_*,r_*)/4$ and $0<C_*<2$ by the
bounds in Section~\ref{exactsection20}. Hence
Lemma~\ref{v4rig:periodic} gives $b_*/C_*\in\Q$, contrary
to Lemma~\ref{ex:17:irrational}. This proves the theorem.
\end{proof}

\part{A square divisor in the reduced twisting ideal}\label{v6:surviving}
\section{The ordinary moment with a surviving square divisor}
\label{VQ:pushf:sec}

In this section we bound the moment of two ordinary sums. After
removing sixth powers, a product of the transferred primes still
has its square dividing the reduced ideal. We use this divisor
in the full moment to bound the two short lengths in the bracket
argument. The estimates for the full family and for each fixed
tuple of higher powers use the same limiting real part of a zero.

\begin{lemma}\leavevmode\label{VQ:pushf:main}
\resultmark{Lemma}{An ordinary moment with a square divisor}
Assume the results in~\ref{hyp:v4}. Take the field containing $\mu_{12}$,
generators, symbols, orientation and central normalization of
Lemma~\ref{lem:ordinaryplus20}. Thus, after a possible conjugation
of the entire product and removal of norm twists, each factor has
a fixed unitary character $\psi_i\theta_i$ multiplying the same
varying sextic symbol $\bar\chi_u$. The conductors are supported in the
fixed set of places, $\theta_i$ is of finite order and $\psi_i$ is
nontrivial on the connected norm-one component, with angular
weights differing from those of $\Lambda$ at some complex place.
Each factor may omit the Euler factors at the primes of a fixed
ideal of polynomial norm. Within each factor the test, scale and
omitted primes are the same for every twisting parameter.

Take
\begin{equation}\label{VQ:pushf:input}
\begin{gathered}
 \Gamma=.001288,\qquad \Xi=.229385,\qquad a_-=.012,\\
 s\ge .2125,\qquad 0\le\gamma\le\Gamma,\qquad s+4\gamma\le\Xi,
 \qquad 0\le a_0\le a_-,\\
 \theta_0=11/204,\qquad \theta=\theta_0-\gamma,\qquad
 D_0=1-s,\qquad G_0=s/4-\theta,\\
 0<x\le\varepsilon=10^{-10},\qquad z_0=n_0x,\qquad
 |z_0-(1.5s-2G_0-.000001-2a_0)|\le2x .
\end{gathered}
\end{equation}
For two ordinary sums of total length $D_0$ with product $B_0$,
and prime sums $Q_i$ of length $x$, we have
\begin{equation}\label{VQ:pushf:moment}
 \sum_{0<q_u\le U}\left|B_0(u)\prod_{i=1}^{n_0}Q_i(u)\right|^2
 \le U^{3/4+D_0/4+z_0/2-G_0+o(1)} .
\end{equation}
One may replace $\lceil h_\circ/x\rceil$ prime sums by one
ordinary or inverse factor $A_\circ$ of length
$0<h_\circ\le\varepsilon$ with the same orientation as the other factors. Its fixed character
may be any of those allowed in Lemma~\ref{lem:v4short}.
Its test function, scale and omitted Euler factors are independent
of the twisting parameter. The upper bound retains $z_0$.
The assertions hold at converging lengths with the counts fixed
and each fixed seminorm of the weight $U^{o(1)}$. For each fixed
positive loss the corresponding neighborhood and finite-order
smooth unit ball assertion of Lemma~\ref{lem:ordinaryplus20}
also holds.
\end{lemma}

\begin{proof}
We work at fixed $x>0$. All lengths are limiting logarithms
to base $U$. We use a lower exponent $b$ to mean a lower
bound $U^{b-o(1)}$ along a subsequence. Upper exponents allow
an arbitrarily small fixed loss. We give first the comparisons
common to the two directions of transfer, including the
improved comparison on the bracket lengths.

\subsection{Twists, transfers and selection of a class}\label{VQ:pushf:setup}

In this subsection we record the two moments used in the transfers
and group the reduced twists according to their higher powers.
For a squarefree auxiliary ideal $p$ of length $w$, at height $H$, use
the moments in \eqref{v4tra:norms},
\[
 \begin{aligned}
 E(p)&=\sum_{0<q_u\le U^{H-2w+o(1)}}
        \left|B(up^2)\prod_i Q_i(up^2)\right|^2,\\
 \mathcal M_1&=U^{-w}\left(\sum_p E(p)^{1/2}\right)^2,\qquad
 \mathcal M_2=\sum_p E(p).
 \end{aligned}
\]
The radius is common, and the auxiliary ideals have at most divisor
multiplicity. Here $B$ is the surviving ordinary pair, of
total length $D$, and the remaining prime sums have total length
$z$. We allow a factor of length zero. Each auxiliary ideal is a product
of single primes of length $x$ and possibly one extra squarefree
block of length at most $\varepsilon$. We use this notation also
for restrictions to sets of pairs. Put
\begin{equation}\label{VQ:pushf:state}
 \begin{gathered}
 S=H-D,\qquad T=S/2-w,\qquad B'=z-T,\\
 P=3H/4+D/4+z/2-w/2=H-w+B'/2 .
 \end{gathered}
\end{equation}
At each step we have a lower exponent $P-G$ for $\mathcal M_1$.

By Proposition~\ref{prop:v4prelim} the preliminary boundary
$171/200$ applies to each character and all its finite twists.
In particular Lemma~\ref{v4shift:products} applies.
Lemmas~\ref{v4shift:buffer} and~\ref{v4shift:twists}, as
used in \eqref{v4tra:exception}, give squared central exponents
$.71l$ for every twist and $.5l$ off the exceptional union for a
factor of length $l$. That union has upper count exponent $H/4$.
Indeed $up^2$ determines $p$ up to divisor multiplicity and for
sixth-root length $v$ the count has upper exponent
$v+(H-6v)/4\le H/4$. Take the union over the fixed characters.
These statements use successive positive tolerances tending
to zero, with the height power sufficiently small after the
tolerance. We always remove the exceptional pairs before using
the better pointwise bound.

For clarity the rounded return of Lemma~\ref{v4tra:back}
at height $H$ and auxiliary length $Y$ has cutoff
$T_Y=(H-D)/2-Y$. Its upper exponent through $T_Y$ is
$H-Y+2x$. Beyond $T_Y$, on a class on which each squared prime
sum has upper exponent $(.5-d)x$, the upper exponent is
\begin{equation}\label{VQ:pushf:back}
 H-Y+(.5-d)(z-T_Y)+3x .
\end{equation}
The excess is discarded on the class before positive
enlargement. We check $0<H-D\le .30H$ and $H-D-6Y\ge2x$
when every block is a single prime. For a block of length $c$
after a total length $r'$ the condition is
$4r'+6c\le H-D-2Y$ by \eqref{v4tra:blocks}.
An additional block of length $h_1\le\varepsilon$ may go first
if $Y\ge1.5h_1$, since $6h_1\le4Y$. For $Y<1.5h_1$ the
heights used with such a block have $H-D>.12$. The other
blocks are single primes, for which $4r'+6x\le4Y+2x$.
The cutoff is rounded at the total length already processed,
as in the proof of Lemma~\ref{lem:v4short}. A nonunit block
of limiting length zero is retained. For a bracket moment
below we take only single primes.

We shall verify $G\ge-3x$ after the first return at each step.
When a positive target for the deficit is required we also
have $B'>4x$. Take the nonexceptional class selection in the
proofs of Lemmas~\ref{lem:ordinaryplus20} and~\ref{lem:newordinary}.
Discard a pair with any individual factor below $U^{-10}$ in
modulus, with negligible contribution since $D+z<2$ and $H\le1$.
Use magnitude dyads and length dyads, including those of the
additional block and its intersection with the sixth root.
Suppressing a fixed unit sector write
\[
 up^2=u_* b_6^6,\qquad u_*=\prod_{i=1}^5 u_i^i .
\]
The $u_i$ are pairwise coprime and squarefree. Absorb the unit
sector in the fixed characters. The sixth power leaves an
extra omission at $b_6$. Impose the zero partitions of
Lemma~\ref{v4mix:center} for all surviving characters before
grouping by multiplicity. In each class take the distinct
$u_*$ over all $b_6$, group by $(u_2,\ldots,u_5)$ and take
dyads of the group cardinalities. Retain all representatives
of the reduced ideals in a chosen dyad. There are $U^{o(1)}$ classes.
The triangle inequality for $\mathcal M_1^{1/2}$ gives one
class retaining the lower exponent. If the number of auxiliary ideals
in this class has exponent $w-L$, then $L\ge0$ and Cauchy's
inequality gives lower exponent $P-G+L$ for $\mathcal M_2$.

On this class let $d$ be the minimum of $1/2$ and
$1/2-\xi_i/x$ over the surviving prime sums, where $\xi_i$
is the limiting exponent of the squared modulus of sum $i$. Then
$0\le d\le1/2$. On failure of a target we have $d<.019$,
and one fixed sum has squared exponent $(.5-d)x$ uniformly
on the class. Use \eqref{VQ:pushf:back} with $Y=w$ there.
It gives $L+dB'\le G+3x$.

\paragraph{Sixth powers and counts.}
Write $v$ for the length of $b_6$. Use the lengths
\[
 \begin{gathered}
 Q=\log_U q_{u_2u_3u_4u_5},\qquad
 q=\log_U q_{u_3u_4u_5},\qquad h=\log_U q_{u_3u_4^2u_5^3},\\
 q\le h\le3q,\quad m=H-6v,\quad A=m-2Q-h,\quad M=A+Q,\\
 Q_1=(Q+q)/2,\qquad N=A-Q_1 .
 \end{gathered}
\]
Here and below these formulas denote limiting lengths.
The first component has length at most $A$. At fixed
higher tuple the radical of its multiplier has length $Q$
and the exponent-two part has length $Q-q$. The correction for the fixed multiplier
in \eqref{v4shift:cost} is therefore $Q_1$.

Let $g$ be the count exponent of the higher tuples and $R$
the exponent of the number of first components per tuple. The number of distinct reduced ideals
has exponent $j=g+R$. Put
\[
 J=H/2+S/4-w/2-G+L-v,\qquad
 P-G+L=v+J+(D+z)/2 .
\]
Given $u_*,b_6$, the auxiliary ideal $p$ is recovered up to divisor
multiplicity, after which the free variable is determined. In fact $b_6$
and the higher tuple determine $p$ up to divisor multiplicity
since $p\mid b_6u_2u_3u_4u_5$. Hence
\begin{equation}\label{VQ:pushf:firstcounts}
                       j\ge J,\qquad g\ge w-L-v .
\end{equation}
The first inequality used the squared pointwise exponent
$(D+z)/2$.

At fixed $b_6$ keep its omission. Remove all prime sums
pointwise on the class and use \eqref{v4shift:ordinary} at
height $m$. Including $v$, the upper exponent is
$H-5v+z/2$, whence $5v+L\le S/4+w/2+G$. This excludes
$v\ge S/12$ whenever $S/6>w/2+G$, as checked below. With
$m>D$ retain prime length $t=\min(z,x\lfloor(m-D)/(2x)\rfloor)$.
By \eqref{v4shift:product}, since $D+2t\le m$, the upper
exponent including $b_6$ is $v+m+3x/2+(z-t)/2$. Thus
\begin{equation}\label{VQ:pushf:v}
 \begin{aligned}
 3.5v+L&\le w/2+G+2x &&(z\ge(m-D)/2),\\
 5v+L&\le w-B'/2+G+2x &&(z<(m-D)/2).
 \end{aligned}
\end{equation}

Let $Y_0=(w-v)_+$ and $p'=p/(p,b_6)$. Then $p'$ has length
at least $Y_0$, it divides the higher radical and $(p')^2$
divides $u_*$. At fixed $b_6$ choose a divisor of $p'$ of
length $Y\in[Y_0-x,Y_0]$ by taking its extra block first
if present and completing the product with single primes. If the block itself
has length $h_2>Y_0$ use $Y=h_2$ alone. The case $h_2>Y_0$
can occur only on the incoming path and has $m-D>.17$.
In all cases $Y-w\ge-v-x$ and $z-T_Y=B'+3v+Y-w>0$,
where $T_Y=(m-D)/2-Y$. At height $m$ use
\eqref{VQ:pushf:back} with this new divisor. The omission at
$b_6$ stays fixed and the original auxiliary ideal is recovered
up to divisor multiplicity from $u_*,b_6$. The upper exponent
including $v$ is
\[
 \begin{aligned}
 v+m-Y+(.5-d)(B'+3v+Y-w)+3x
  &=P-3.5v-(Y-w)/2\\
  &\quad-d(B'+3v+Y-w)+3x .
 \end{aligned}
\]
This proves
\begin{equation}\label{VQ:pushf:loss}
             L+3v+dB'\le G+5x .
\end{equation}
The choices above use $m-D-6Y_0\ge\min(S-6w,S-6v)>2x$.

\paragraph{A product of prescribed length on the selected class.}
Put $\ell=1-2d,\ h_+=1+2d,\ h_3=1+3d$ and $\eta=10^{-8}$.
We shall specify $J_*\le J$, $Z_*\le D+z$ and a length $n$
such that
\begin{equation}\label{VQ:pushf:column}
 J_*+d(Z_*-n)+n/2=H-v+\eta/2,\qquad
 D<n<H-v .
\end{equation}
Take $n'=D+x\lfloor(n-D)/x\rfloor$. On the incoming path
$n<D+z$ and we discard the excess prime sums with the
pointwise saving on the class. On the return $n'>D+z$
and we append $(n'-D-z)/x$ copies of the fixed sum attaining
the least deficit. They give the additional squared exponent
$(.5-d)(n'-D-z)$ on this class, before any enlargement.
In both cases use the product of length $n'$ at fixed $b_6$
with its own extra omission. The symbols multiply including
their zeros and its squared coefficient norm is $U^{o(1)}$
by the divisor bound, also for repeated prime sums.
Lemma~\ref{v4op:columns} and \eqref{v4op:class}, allowing
$v$ for $b_6$, give
\[
 J+n'/2+d(D+z-n')
 \le \max\{n',A+2Q,n'/2+Q/2+R\}.
\]
The left side is at least $H-v+(\eta-x)/2$, whereas
$A+2Q\le H-6v$. This proves
$R+Q/2\ge J+d(D+z-n)\ge H-v+\eta/2-n/2$.

Restore the primes omitted on account of $b_6$ alone in
the selected sum. The change is $O_x(U^{-x/2+o(1)})$
since only $O_x(1)$ primes on that annulus divide $b_6$.
The resulting common sum $\mathcal Q$ has squared exponent
$(.5-d)x$ for each distinct reduced ideal by choosing one of its
representatives. For $n''=x\lfloor n/x\rfloor$, if $g>Q/2+nd$ then
\[
 j+(.5-d)n''>R+Q/2+n''/2
             \ge H-v+(\eta-x)/2>\max\{n'',A+2Q\}.
\]
Apply \eqref{v4op:prime} and the first inequality of
\eqref{v4op:counting} to $\mathcal Q^{n''/x}$ with no
factor for $b_6$. The contradiction proves the two bounds
\begin{equation}\label{VQ:pushf:operator}
       R\ge R_0:=H-v-n/2-Q/2,\qquad g\le Q/2+nd .
\end{equation}

\paragraph{Lower and upper bounds for the higher radical.}
From \eqref{VQ:pushf:firstcounts} and \eqref{VQ:pushf:operator}
we have in all cases
\begin{equation}\label{VQ:pushf:basicQ}
                  Q\ge2(w-L-v-nd).
\end{equation}
For a stronger alternative put
\[
 W=Y_0+2(G-3v-L-dB'+\eta)/h_+ .
\]
By \eqref{VQ:pushf:loss}, $W-Y_0\ge2(\eta-5x)/h_+>\eta$.
We have
\[
 W\le w+2(G-dB'+\eta)\le w+2(G+\eta).
\]
If $Q\le W$, comparison with \eqref{VQ:pushf:basicQ} gives
\begin{equation}\label{VQ:pushf:label}
 \begin{aligned}
 nd&\ge w-L-v-W/2\\
   &\ge w/2-L-(G-L-dB'+\eta)/h_+ .
 \end{aligned}
\end{equation}
Here $Y_0\le w$ and $3/h_+>1$.

Suppose now $Q>W$ and $m-D-6W>2x$. Then
\begin{equation}\label{VQ:pushf:enlarge}
             Q\ge Y_0+\min\{W,(m-D-2W)/6\}-\eta.
\end{equation}
Indeed suppose the contrary. At fixed $b_6$ take as first
block the entire higher radical outside $p'$. Its length $c$
satisfies $c<\min\{W,(m-D-2W)/6\}-\eta$, since $p'$ has
length at least $Y_0$. Take next the extra block of $p'$ if
present and then complete the product with its single primes. The available length
is $Q>W$. The new divisor has length $Y\in[W-x,W]$ and its
square divides $u_*$. The first block satisfies
$6c<m-D-2W$. For the extra block of length $h_2$ use
$Y-c>\eta-x>1.5h_2$ to give $4c+6h_2\le4Y$.
For the individual primes we have $4r'+6x\le4Y+2x<m-D-2Y$.
One omits unit blocks. All choices can be made after the
class selection, taking dyads for the first block and
summing the upper bounds over those dyads. In particular
$d,L,W$ are those of the original class. As in the proof
of \eqref{VQ:pushf:loss}, use \eqref{VQ:pushf:back} at height $m$,
recovering the old auxiliary ideal with divisor multiplicity. Since
$Y-w\ge W-Y_0-v-x$, the upper exponent including $v$ is
\[
 \begin{aligned}
 &P-3.5v-(Y-w)/2-d(B'+3v+Y-w)+3x\\
 &\qquad\le P-3v-2dv-dB'-(.5+d)(W-Y_0)+4x\\
 &\qquad=P-G+L-2dv-\eta+4x<P-G+L .
 \end{aligned}
\]
This proves \eqref{VQ:pushf:enlarge}.

For an upper bound, fix $b_6$ and the higher tuple, so that
the free length is $A$ and the ordinary moment has upper exponent $M=A+Q$.
If $z\ge(M-D)/2$ retain prime length
$t=x\lfloor (M-D)_+/(2x)\rfloor$. For $M\ge D$ use
\eqref{v4shift:product} at $D+2t\le M$, giving upper exponent $M+3x/2$.
For $M<D$ use \eqref{v4shift:ordinary} and
$M\le3M/4+D/4$. The exponent after discarding the other
prime sums on the class and allowing $v+g$ is at most
\[
               v+g+3M/4+D/4+z/2-d(z-t)+2x .
\]
Compare with $P-G+L$ and use \eqref{VQ:pushf:operator}.
If $z<(M-D)/2$ instead, use $M=m-Q-h$ directly.
We obtain
\begin{equation}\label{VQ:pushf:upper}
 \begin{aligned}
 Q+3h&\le2w+4G+4nd-14v-4L-4d(z-t)+8x
                      &&(z\ge(M-D)/2),\\
 Q+h&<2w-6v-2B'       &&(z<(M-D)/2).
 \end{aligned}
\end{equation}

\subsection{The limiting real part and the surviving square divisor}

In this subsection we compare ordinary and inverse lengths at a
common limiting real part. The resulting inequalities will exclude
a deficit below the required bound in both directions of transfer.
We use $D+z\ge Z_*$ and
$J\ge J_*$ from \eqref{VQ:pushf:column}, and further quantities
$W_*\le Y_0$, $J_{\rm pre}\le J_*$ and $0<\mu\le .206$.
Here $W_*$ may be negative. For the distinct reduced ideals the
restored prime sum satisfies \eqref{v4mix:large}. Lemma~\ref{v4mix:center}
gives the common maximum limiting abscissa
$\sigma=3/4-\delta/2$, $0\le\delta\le d$, and zeros as in
\eqref{v4mix:rho} for a single character attaining this maximum,
for every reduced ideal. The sixth power and the fixed omissions do not
change these primitive zeros. Using the pointwise bound of
that lemma on the original class, including the omission
at $b_6$, gives the stronger count
\begin{equation}\label{VQ:pushf:delta}
 j\ge J+\delta(D+z)\ge J_*+\delta(D+z).
\end{equation}
Take the ordinary coefficient $F_1$ for this character
at the reduced ideal, and $I_1(a)=\mu_{\rm Mob}(a)F_1(a)$
with $\mu_{\rm Mob}$ the ideal M\"obius function. Use no
additional omission at $b_6$ in these two coefficients.
The angular assumption applies to $I_1$ as well.
Take the simultaneous refinement for the two sets of lengths
$\Sigma(F_1),\Sigma(I_1)$ of Lemma~\ref{v4mix:moment}.
It preserves $j$ and uses at most $U^{g+o(1)}$ higher tuples.
No lower bound for $\mathcal M_1$ on the refinement is needed.

For $l$ in the ordinary set use two copies of its bracket
and put $D_l=2l$. For $l$ in the inverse set use one copy
and put $D_l=l$. Write $\alpha=.5-d$. By \eqref{v4mix:lower},
with any fixed number $t/x$ of copies of $\mathcal Q$, the
upper exponents on the full ball of length $m$ and uniformly
at fixed higher tuple must respectively be at least
\begin{equation}\label{VQ:pushf:both}
 j+(.5-\delta)D_l+\alpha t,\qquad
 R+(.5-\delta)D_l+\alpha t .
\end{equation}
Indeed the bracket contributes $2(\sigma-1/2)D_l$ after
central normalization, and summing over the higher tuples
adds at most $g=j-R$. The scales and tests may depend on
$l,t$, but they are common to all twists on this subsequence.
Every fixed seminorm of each test function has subpower growth.
The prime sum retains its own character and omitted primes.
Both bounds use the same $\delta$ fixed before this refinement.

\paragraph{Ordinary lengths and short inverse lengths.}
For every $l\in\Sigma(F_1)$, without the restriction $l\le m$,
and every $l\in\Sigma(I_1)$ with $l\le m$, the
full upper exponent at $t=0$ is at most $m$ by
\eqref{v4shift:ordinary} and \eqref{v4shift:inverse}.
We verify
\begin{equation}\label{VQ:pushf:base}
 J_*+.98\alpha m>m,\qquad 3J_*-m/2>Z_* .
\end{equation}
The first comparison gives $D_l<.98m$. We choose $J_{\rm pre}$
so that for these lengths \eqref{VQ:pushf:delta} implies
$j+(.5-\delta)D_l\ge J_{\rm pre}+D_l/2$.
For any real $u$ write
\begin{equation}\label{VQ:pushf:B}
 \begin{aligned}
 A_0(u)&=((3+2d)m-4u)/h_+ ,\\
 B_a(u)&=A_0(u)-2W_*,\qquad B_b(u)=(3A_0(u)-m)/2,\qquad
 B(u)=\max_{i=a,b}B_i(u).
 \end{aligned}
\end{equation}
Our preliminary scalar tests are
\begin{equation}\label{VQ:pushf:mu}
 B(J_{\rm pre})<Z_*-\mu-.000001,\qquad
 B_a(J_*+\mu d)>.70m .
\end{equation}

If $.70m<D_l<.98m$, set
\[
 S_l=m-D_l,\quad
 y_l=x\left\lfloor\frac{(\min\{Y_0,S_l/6\}-2\varepsilon)_+}{x}\right\rfloor,
 \qquad t=x\left\lfloor\frac{S_l/2-y_l}{x}\right\rfloor .
\]
After all refinements in \eqref{v4mix:lower}, choose for
each distinct $u_*$ one representative of the original class.
Deleting the possible extra block from $p'$ leaves single primes
of total length at least $Y_0-\varepsilon$. Choose $y_l/x$ of these
primes and denote their product by $e$, with $e=1$ allowed.
This uses fixed counts at the limiting lengths, with
$2\varepsilon$ in the floor to allow the block removal and
vanishing length errors. Since $e^2\mid u_*$ the map
\[
                      u_*\longmapsto (u_*/e^2,e)
\]
is well defined and injective. Use the quotient sector giving
the reduced product $u_*$ modulo sixth powers of units. All
sums are evaluated at this product, including the symbol
zeros. Enlarge the nonnegative moment to all these auxiliary ideals,
once apiece, with free radius $U^{m-2y_l+o(1)}$ in common.
This is $\mathcal M_2$ at height $m$.
The injection avoids a further sum over the original auxiliary
ideals, higher tuples or sixth roots. Neither $p'$ nor $b_6$ has to be common to the
reduced ideals. Now
\[
      0<S_l<.30m,\qquad S_l-6y_l\ge2x,\qquad t\le S_l/2-y_l.
\]
Thus \eqref{v4tra:short} applies with blocks consisting of single primes,
including the terminal case $e=1$. If
$j+(.5-\delta)D_l\ge u+D_l/2$, this gives
\[
 u+D_l/2+\alpha t\le m-y_l+2x
 \quad\Longrightarrow\quad D_l+2y_l\le A_0(u)+10x/h_+ .
\]
Since $y_l\ge\min\{Y_0,S_l/6\}-3\varepsilon$ and $Y_0\ge W_*$,
the two possibilities give
$D_l\le B_a(u)+16\varepsilon$ or $D_l\le B_b(u)+24\varepsilon$.

First use $u=J_{\rm pre}$. By \eqref{VQ:pushf:mu} this also
covers $D_l\le.70m$ and proves $D+z-D_l>\mu$. Hence
\eqref{VQ:pushf:delta} improves the choice to $u=J_*+\mu\delta$.
The very same moment inequality and \eqref{VQ:pushf:mu} now give
\begin{equation}\label{VQ:pushf:short}
 \begin{aligned}
 \Sigma(F_1)&\subset[0,B(J_*+\mu\delta)/2+12\varepsilon],\\
 \Sigma(I_1)\cap[0,m]&\subset[0,B(J_*+\mu\delta)+24\varepsilon].
 \end{aligned}
\end{equation}

\paragraph{The inverse alternatives at the same abscissa.}
Write
\begin{equation}\label{VQ:pushf:inv}
 r_f=\frac{4A-\ell N-4R_0}{\ell},\qquad
 c_f=\frac{3R_0-A/2-5Q_1/2}{h_3},\qquad
 c_a=\frac{3J_*-m/2+3d Z_*}{h_3}.
\end{equation}
The remaining comparisons, to be checked for $i=a,b$, are
\begin{equation}\label{VQ:pushf:gaps}
 \begin{aligned}
 2R_0&>h_+M,& 2R_0&>A+Q_1+2dN,\\
 c_a&> B_i(J_*+\mu d)/2+r_f+24\varepsilon,&
 c_f&> B_i(J_{\rm pre})+24\varepsilon .
 \end{aligned}
\end{equation}
Here $N>0$. At $t=0$ use \eqref{v4shift:ordinary} for
the ordinary pair and \eqref{v4shift:inverse} for the inverse
bracket. We obtain respectively
\[
 \begin{aligned}
 R_0+2\alpha l&\le M,\\
 R_0+\alpha l&\le\max\{A,(A+5(l+Q_1))/6\},\\
 J_*+\delta Z_*+(.5-\delta)l&\le\max\{m,(m+5l)/6\}.
 \end{aligned}
\]
The first comparison of \eqref{VQ:pushf:gaps} gives $2l<M$
for ordinary lengths. The second excludes $A$ for inverse
lengths $l\ge N$, whence $l\ge c_f$. For $l\ge m$ the
first comparison of \eqref{VQ:pushf:base} excludes the term $m$.
The second comparison there gives
\[
        l\ge\frac{3J_*-m/2+3\delta Z_*}{1+3\delta}\ge c_a
\]
by monotonicity in $\delta$.

For $l\in\Sigma(I_1)$ with $l\le N$ take
$t=x\max\{0,\lfloor (N-l)/(2x)\rfloor-1\}$, so
$0\le (N-l)/2-t\le2x$. For $t>0$ we have strict inequality
in $l+2t\le N$, allowing \eqref{v4shift:product} with upper exponent
$A+3x/2$. For $t=0$ use the base inverse estimate.
By \eqref{VQ:pushf:both},
\[
 R_0+\alpha(l+(N-l)/2)+(d-\delta)l\le A+5x/2 .
\]
Thus if $l\ge.5$ also,
\[
              l\le r_f-2(d-\delta)/\ell+12x .
\]
The term $d-\delta$ comes from the inverse bracket while
the copied prime sums have deficit $d$.

Since $c_f>B(J_{\rm pre})+24\varepsilon$ and the functions
$B_i$ decrease, a short full inverse length in \eqref{VQ:pushf:short}
cannot be on the long fixed branch. We have proved
\[
 \begin{aligned}
 \Sigma(F_1)&\subset[0,b_*],&
 b_*&=B(J_*+\mu\delta)/2+12\varepsilon,\\
 \Sigma(I_1)&\subset[0,r_*]\cup[c_a,11],&
 r_*&=\max\{.5,r_f-2(d-\delta)/\ell\}+12\varepsilon .
 \end{aligned}
\]
We check $B(J_{\rm pre})<.90$, $.95<c_a<2$ below, with
$c_a>.98$ on the incoming path and $B(J_{\rm pre})<.84$
on the return. These suffice for the alternative $.5$.
For the other alternative the derivative in $\delta$ of
$B_i(J_*+\mu\delta)/2+r_f-2(d-\delta)/\ell$ is
$2/\ell-2\mu/h_+$ or $2/\ell-3\mu/h_+$, both positive.
The third inequality of \eqref{VQ:pushf:gaps} therefore gives
$b_*+r_*<c_a<10$. Both length sets contain zero. This
contradicts Lemma~\ref{v4mix:gap} since
$\sigma\ge.75-.019/2>.65$ and the twisting parameters have length
$m\le1$. Thus a deficit below the target is impossible
whenever the indicated scalar bounds hold.

\subsection{Adjoining primes to the auxiliary ideal}\label{VQ:pushf:forward}

Suppose \eqref{VQ:pushf:moment} fails by a fixed positive power
along a sequence of scales. We first transfer the short factor
together with the chosen prime sums and then adjoin one prime at
each step. For the optional factor take
$h_\circ=0$ when absent and put
\begin{equation}\label{VQ:pushf:rounded}
 \begin{gathered}
 i_0=\max\{\lfloor a_0/x\rfloor,\lceil h_\circ/x\rceil\},\quad
 a_{\rm in}=i_0x,\quad k_\circ=i_0-\lceil h_\circ/x\rceil,\quad
 \xi=x\lceil h_\circ/x\rceil-h_\circ,\\
 n_\circ=n_0-\lceil h_\circ/x\rceil,\qquad
 h_\circ+n_\circ x=z_0-\xi,\qquad
 z_c=z_0+2a_{\rm in}.
 \end{gathered}
\end{equation}
Since $x\lceil h_\circ/x\rceil\le2\varepsilon$ we have
$0\le a_{\rm in}\le a_-$ even if $a_0<h_\circ$. Also
\[
 -4x\le z_c-(1.5s-2G_0-.000001)\le6\varepsilon,\qquad
 a_{\rm in}<z_0,\qquad z_c<.338,\qquad 2z_0<D_0 .
\]
For the upper bound use $1.5s-2G_0=s+2\theta\le\Xi+2\theta_0$.
Take
\[
 \tau=\theta_0-\Gamma,\qquad T_0=4\tau-.000001-4\varepsilon>.21048,
 \qquad P_{\rm in}=3/4+D_0/4+z_0/2 .
\]

Transfer the optional factor and $k_\circ$ prime sums in
Lemma~\ref{v4tra:forward}. The transferred and remaining lengths
are $a_{\rm in}-\xi$ and $z_0-a_{\rm in}$. To justify this
application with the extra factor, use the initial calculation
in the proof of Lemma~\ref{lem:v4short}. The weight of a divisor
$b$ extracted from that index is $q_b^{-1/2}$, with the
M\"obius factor and coprimality on the quotient for an inverse
factor. After extraction of powerful parts the product of the
remaining indices chosen for transfer is squarefree. It comprises single
primes and at most one block of length $h_1\in[0,h_\circ]$.
Take a dyad for this block. At fixed product $p$ of length $w$
its decompositions are divisor choices and the coefficient is
bounded by $U^{-w/2+o(1)}$. For the residual ideal $l$ use
$G(pl,f)=G(p,f)G(l,f)\chi_l[p]^2$ on the coprime part with
the same extension by zero as in the forward transfer.
The additional factor has been fully accounted for
before the second orbital summation. This gives \eqref{v4tra:for}
with the two zero frequencies at most $1,D_0+z_0+a_{\rm in}-2\xi$.
In fact
\[
 \begin{aligned}
 P_{\rm in}-G_0-1&\ge T_0/2-a_->.093,\\
 P_{\rm in}-G_0-(D_0+z_0+a_{\rm in})
   &=.75s-z_c/2-G_0\ge.0000005-3\varepsilon>0 .
 \end{aligned}
\]
Consequently a first moment with $H=1$, $w\le a_{\rm in}$,
$D\le D_0$, $z\le z_c-3a_{\rm in}$ has lower exponent
$P_{\rm in}-G_0-w$. For $i_0=0$ take the input itself.
The later uses of \eqref{v4tra:for} transfer only single
primes. The old squarefree auxiliary ideal enters the proof by its
symbol with zeros, the coprimality of the new part and the
divisor bound, so its optional block may remain in place.

\paragraph{Lengths and required lower bounds.}
Take $a=ix$ starting at $i_0$, and set $a_+=.034743$.
Use the following bounds and stopping point
\[
 \begin{array}{c|cc}
                    &\bar G&a_{\rm end}\\ \hline
 G_0\le .00238 & .00238&.0284\\
 G_0> .00238   & \Xi/4-\theta_0 & a_+
 \end{array}
 \qquad a_*=x\lfloor a_{\rm end}/x\rfloor .
\]
Then $G_0\le\bar G<.00345$. With $d_j$ the least deficit
on the chosen class at step $j$, maintain the lower exponent
$P-G$ for $\mathcal M_1$ with
\begin{equation}\label{VQ:pushf:incoming}
 \begin{aligned}
 E&=a-w\ge0,\qquad y=S-s\ge0,\qquad b=z_c-3a-z\ge0,\\
 I&=2x\sum_{i_0\le j<i}d_j,\qquad
 G=G_0-I-E/2-y/4-b/2,\\
 B'-2G&=z_c-s/2-2G_0-2a+2I\ge T_0-2a+2I .
 \end{aligned}
\end{equation}
At $i=i_0$ this is the preceding lower exponent.
For $G_0\le .00238$ take target $f=0$ until $a=a_*$ and
$f=.0151$ there, with $I_*=0$ throughout. For $G_0>.00238$
take $f=I_*=0$ if $a<a_-$. Thereafter use
\begin{equation}\label{VQ:pushf:F}
 \begin{gathered}
 t=(a-a_-)/(a_+-a_-),\qquad
 f=F(t)=10^{-8}\sum_{j=0}^4 c_j t^j,\\
 (c_0,c_1,c_2,c_3,c_4)=(364284,1596535,-106350,5709,-304),\\
 I_*=2(a_+-a_-)\int_0^t F(u)\,du-4\varepsilon .
 \end{gathered}
\end{equation}
One has $0<F<.019$ and $0<F'<a_+-a_-$ on $[0,1]$.
If the preceding targets hold then $I\ge I_*$. Indeed the
extension by zero below $a_-$ is nondecreasing, and even with
the jump the doubled left sum differs from the integral by at
most $2x\sup F$.

At each step first use $\bar D=\max\{D,D_0-.02\}$ as upper
length in the rounded return. We have
\[
 1-\bar D\le s+.02<.30,\qquad 1-\bar D-6w\ge s-6a>.0040.
\]
The exceptional exponent $1/4+.71(D+z)$ is below $P-G$ by
\[
 .5-.46\cdot.7875-.21\cdot.338-.034743/2-.00345>0 .
\]
Here $\mathcal M_1\le U^{o(1)}\mathcal M_2$ by Cauchy's
inequality. Remove these pairs. By \eqref{VQ:pushf:incoming},
$P-G>1-w+.070$, excluding $z\le (1-\bar D)/2-w$. Apply
\eqref{VQ:pushf:back} at $\bar D$ with deficit zero. We obtain
\[
             P-G\le P+(\bar D-D)/4+3x .
\]
If $\bar D>D$ then $y=.02+\bar D-D$ and this forces
$G_0\ge.005-3x$, impossible. Hence
\begin{equation}\label{VQ:pushf:incomingbox}
 \begin{gathered}
 G\ge-3x,\quad E+y/2+b\le2G_0+6x,\quad S<.244,\\
 .14085<B'<.223,\quad z>.206,\quad D+z>.987 .
 \end{gathered}
\end{equation}
Indeed $T_0-2a-6x\le B'\le4\theta_0+2\bar G+6\varepsilon$
and with $V=1+2\tau-.000001-4\varepsilon-3a$ we have
\[
 \begin{aligned}
 z&\ge s+2\tau-.000001-4\varepsilon-3a-2\bar G-6x,\\
 D+z&\ge V-y-b\ge V-4\bar G-12x .
 \end{aligned}
\]
If $G_0<-3x$ the first return already contradicts the lower bound.

\paragraph{Comparison for a positive lower bound.}
Select the class described above. Assume $d=d_i<f$, so
$a\ge a_-$ and $d<.019$. We have $s/6>a/2+\bar G+2x$,
$z>S/2$ and $3.5v\le a/2+\bar G+2x$ by \eqref{VQ:pushf:v}.
Thus $v<.006$, $m>.96$, $.17<m-D<.30m$ and
$m-D-6Y_0>2x$. By \eqref{VQ:pushf:loss}, $v<.00116$.
Set
\begin{equation}\label{VQ:pushf:incol}
 \begin{aligned}
 k&=I-I_*+E+L+(y+b)/2,\qquad
 \bar n=(1-2\tau+a-2I_*-2dV+\eta)/\ell,\quad n=\bar n-2k,\\
 J_*&=J_{\rm pre}=.5+\tau-a/2+I_*+k-v,\qquad
 Z_*=V-2k,\qquad W_*=a-k-v,\qquad \mu=.206 .
 \end{aligned}
\end{equation}
Since $s/4-G_0=\theta$ we have $J\ge J_*$. Also $Y_0\ge W_*$,
$D+z\ge Z_*$, and \eqref{VQ:pushf:column} holds. To see the
ranges, use $-4\varepsilon\le I_*\le I\le\bar G+3x$,
$L\le G+3x$ and \eqref{VQ:pushf:incomingbox}, giving
\[
 0\le k\le4\bar G+18\varepsilon<.0138,\quad
 .53<J_*<.572,\quad 1<V<1.108,\quad
 .84<\bar n<.930,\quad D<n<D+z .
\]
For $\bar n$ its numerator at $d=0$ is between
$1-2\theta_0-2\bar G-6x$ and $1-2\tau+a+8\varepsilon+\eta<.930<V$.
This gives the bounds using $d<.019$. For $D_l<.98m$ we have
$D+z>D_l$, justifying $J_{\rm pre}$. For \eqref{VQ:pushf:base}
use $.53+.98\cdot.481>1$ and
$3\cdot.53-.5>1.108-3a_-\ge Z_*$.
These estimates imply $.98<c_a<2$ and \eqref{VQ:pushf:mu}
gives $B(J_{\rm pre})<.90$.

The bound \eqref{VQ:pushf:upper} always uses its first branch
here, since $z>.206>S/2$. For $M\ge D$ we have
\[
 z-t\ge B'-w+3v+(Q+h)/2\ge T_0-3a-6x+Q/2 .
\]
For $M<D$ we still have $z-t=z>.206>T_0-3a-6x$.
Therefore
\[
 Q+3h\le2a+4\bar G+4d(.930-T_0+3a+6\varepsilon)+8\varepsilon<.147 .
\]
This gives $M>D$ and $N>0$ since $m-D>.17$ and
$N\ge m-2.5(Q+h)$. Restoring the $Q/2$ term gives
\begin{equation}\label{VQ:pushf:Qc}
 Q\le Q_c=
 \frac{2a+4\bar G+4d(.930-T_0+3a+6\varepsilon)-14v-3h+8\varepsilon}{h_+}.
\end{equation}

If $Q\le W$, use \eqref{VQ:pushf:label} with
\[
 -G+dB'\ge-\ell G_0+I+d(T_0-2a)+\ell(E/2+y/4+b/2)
\]
from \eqref{VQ:pushf:incoming}. Multiply \eqref{VQ:pushf:label} by
$h_+$ and use $w=a-E$, $n=\bar n-2k$ and
$2h_+dk\ge2d(E+L)$. This gives
\[
        d\big(h_+\bar n-(T_0-a+2\bar G)\big)
                     \ge a/2-\bar G+I_*-\eta .
\]
For fixed $a,I_*$ the left side increases with $d$.
Indeed $\bar n>T_0+2\bar G$, and
\[
 \partial_d(h_+\bar n)\ge 2\cdot.84
    -(1+2\cdot.019)\,2(1.108-.84)/(1-2\cdot.019)^2>0 .
\]
It thus suffices to verify positivity of
\begin{equation}\label{VQ:pushf:inlabel}
 \ell(a/2-\bar G+I_*-\eta)
 -d\{h_+(1-2\tau+a-2I_*-2dV+\eta)-\ell(T_0-a+2\bar G)\}
 \quad(d=f).
\end{equation}
The rational checks below give this, so $Q>W$.

For $m-D-6W>2x$ we can now use \eqref{VQ:pushf:enlarge}.
This condition holds on the low branch by
\[
 m-D-6W\ge s-6a-12\bar G-12\eta>2x ,
\]
where $W\le w+2G-6v+2\eta$ follows from \eqref{VQ:pushf:loss}.
On the high branch $Y_0\le a$ gives
\[
 \begin{aligned}
 h_+(m-D-6W-2x)&\ge\mathcal L(a,d),\\
 \mathcal L(a,d)&=h_+(4\tau+4\bar G-6a-2\varepsilon)
        -12\{\ell\bar G-I_*-d(T_0-2a)+\eta\}.
 \end{aligned}
\]
Indeed $S\ge4\tau+4G_0$,
$G-dB'\le\ell G_0-I_*-d(T_0-2a)$,
$36-6h_+>0$ and $4h_+-12\ell<0$.
The polynomial $\mathcal L$ increases in $d$.
Set
\[
          a_c=.031,\qquad d_c(a)=.010611(a-a_c)/(a_+-a_c).
\]
We check $\mathcal L(a,0)>0$ for $a_-\le a\le a_c$,
and $\mathcal L(a,d_c(a))>0$ for $a_c\le a\le a_+$.

Where the condition holds, \eqref{VQ:pushf:enlarge} implies
\begin{equation}\label{VQ:pushf:lowerin}
 \begin{aligned}
 Q&\ge\min(Q_a,Q_b),\\
 Q_a&=2a-2k-2v-\eta,\\
 Q_b&=\tfrac23(a+\tau+I_*-k)-2v-2\eta+
         \tfrac{2d}{3\ell}(T_0-2a+2I_*-6\varepsilon).
 \end{aligned}
\end{equation}
For $Q_a$ use $W\ge Y_0\ge a-k-v$. For the other choice in
\eqref{VQ:pushf:enlarge} use $W\le w+2(G-dB'+\eta)$ to obtain
\[
 Q\ge 2w/3+(S-4G)/6+2dB'/3-2v-2\eta .
\]
Here $w\ge a-k$, $S-4G\ge4\tau+4I_*$ and
$\ell B'\ge B'-2G-6x\ge T_0-2a+2I_*-6x$.
On the remaining part $a_c\le a\le a_+$, $0\le d\le d_c(a)$
use \eqref{VQ:pushf:basicQ} alone, which requires no enlargement.
As $k\ge E+L$ and $n\le\bar n$, it gives
\begin{equation}\label{VQ:pushf:Qd}
                     Q\ge Q_d=2(a-k-v-d\bar n).
\end{equation}
This completes the reductions for \eqref{VQ:pushf:mu} and
\eqref{VQ:pushf:gaps} on the incoming path. The rational checks
below prove both, so $d_i\ge f$ at every positive target.

\paragraph{The next transfer and the lower endpoint.}
If $a<a_*$ bound the product of two prime sums with squared exponent $x-2xd_i$
on the selected class, then enlarge the positive sum and transfer
one prime by \eqref{v4tra:for} with prime length $z-2x$.
Including the discarded factors, the two zero frequencies have upper exponents
$1-w+x$ and $D+z+w$, both below $P-G$ since
\[
 P-G>1-w+.070,\qquad
 .75S-z/2-1.5w-G\ge .75s-z_c/2-G_0>0 .
\]
The new lengths satisfy $w'-w\in\{0,x\}$, $D'\le D$,
$z'\le z-3x$ and
\[
 G'=G-2xd_i-(x-w'+w)/2-(D-D')/4-(z-3x-z')/2 .
\]
This proves \eqref{VQ:pushf:incoming} at $i+1$, with all
additional shortenings included.

If $G_0\le.00238$, at $a_*$ we have $d_i\ge d_*=.0151$.
By \eqref{VQ:pushf:back}, $d_*B'\le G+3x$. Substitution of
\eqref{VQ:pushf:incoming} gives
\[
 0\le(1-2d_*)\bar G-d_*(T_0-2\cdot.0284)+3\varepsilon
      <-.00001318 .
\]
It remains to treat $G_0>.00238$.

\subsection{Returning single primes from the auxiliary ideal}

In this subsection we return one prime at a time, keeping the
remaining square divisor in the twisting argument. The accumulated
lower bounds on the deficits give the final contradiction.

At $a_*=x\lfloor a_+/x\rfloor$ take
\begin{equation}\label{VQ:pushf:end}
 \begin{aligned}
 d_*&=F(1)-\varepsilon=.0185987399,\\
 I_{\rm end}&=2(a_+-a_-)\int_0^1 F(t)\,dt-5\varepsilon
                                      >.00051329443 .
 \end{aligned}
\end{equation}
Since $a_+-a_*<x$ and $F'<a_+-a_-$, the last class has
$d_i\ge d_*$ and $I\ge I_{\rm end}$. Use its actual lengths
$D^*,z^*$, its exponent correction $G^*$, $S_0=1-D^*=s+y$ and
$w_0=a_*-E$. Denote its prime shortening by $b_{\rm old}$.
The constants on the return are
\begin{equation}\label{VQ:pushf:returnpars}
 \begin{gathered}
 b_0=.000340,\quad C=.00016710,\quad r_{\rm end}=.00890,\\
 s_l=.22352,\qquad s_h=.23076,\qquad s_J=.22420,\qquad
 w_l=.03439,\qquad w_h=a_+ .
 \end{gathered}
\end{equation}
Keep on this class only the prime length
\[
 z_{\rm in}=x\left\lfloor\frac{S_0/2-w_0+b_0}{x}\right\rfloor,\qquad
 b'=z_{\rm in}-S_0/2+w_0\in[b_0-x,b_0] .
\]
This is possible by $B'_*:=z^*-S_0/2+w_0>.14085$. The
discarded factors contribute at most $(.5-d_*)(B'_*-b')$ before enlargement.
Using $B'_*-2G^*\ge T_0-2a_*+2I$ and
$\lambda=\bar G-G_0\ge0$, the new exponent correction satisfies
\begin{equation}\label{VQ:pushf:entry}
 \begin{aligned}
 G_{\rm in}
   &=G^*-d_*(B'_* -b')\\
   &\le C_i-(1-2d_*)(\lambda+E/2+y/4+b_{\rm old}/2),\\
 C_i&=(1-2d_*)\bar G-I_{\rm end}-d_*(T_0-2a_+-b_0)
                                           <.000167020<C .
 \end{aligned}
\end{equation}
Indeed the coefficient of $I$ is $-(1-2d_*)-2d_*=-1$.
On this same nonexceptional class \eqref{VQ:pushf:back} at
$H=1$, $Y=w_0$, with deficit zero and $b'>0$ gives
$G_{\rm in}\ge-3x$. Hence
\[
 \lambda+E/2+y/4\le\rho_0=\frac{C+3\varepsilon}{1-2d_*}<.000173557 .
\]
In particular $E<.000348$. Direct substitution gives
\begin{equation}\label{VQ:pushf:boxentry}
 \begin{gathered}
 w_l<a_+-\varepsilon-2\rho_0\le w_0\le w_h,\qquad
 s_l<4(\tau+\bar G-\rho_0)\le s\le S_0\le\Xi+4\rho_0 ,\\
 \Xi+4\rho_0+4(C+3\varepsilon)<s_h,\qquad
 s_J<4(\tau+\bar G-2d_*\rho_0).
 \end{gathered}
\end{equation}

\paragraph{Lengths and accumulated deficit during the return.}
Restart the indices at $i=0$ and write $r=ix$,
$i_*=\lfloor r_{\rm end}/x\rfloor$. For $0\le i\le i_*$
maintain a lower exponent $P-G$ for $\mathcal M_1$ with
\begin{equation}\label{VQ:pushf:rstate}
 \begin{aligned}
 H&=1-6r,\qquad w=w_0-r,\qquad D=D^*-\Delta_D,\qquad
 z=z_{\rm in}-2r-\Delta_z,\\
 S&=S_0+\Delta_D-6r,\qquad B'=b'-\Delta_D/2-\Delta_z,\\
 G&=G_{\rm in}-2x\sum_{j<i}d_j-\Delta_D/4-\Delta_z/2 .
 \end{aligned}
\end{equation}
Here $\Delta_D,\Delta_z\ge0$ denote additional shortenings
and $d_j$ are now the least deficits at return steps.
For $i<i_*$ require $d_i\ge f_R(r)$, where for
$r=r_0+(r_1-r_0)t$, $0\le t\le1$, we use
\begin{equation}\label{VQ:pushf:returnf}
 \begin{gathered}
 f_R(r)=u_0-u_1t-u_2t^2,\qquad
 I_R(r)=2\int_0^r f_R(u)\,du ,\\
 \begin{array}{cc|ccc}
 r_0&r_1&u_0&u_1&u_2\\ \hline
 0&.00140&.018555&.00061&0\\
 .00140&.00615&.017945&.01300&.00109\\
 .00615&.00890&.003855&.00375&0
 \end{array}
 \end{gathered}
\end{equation}
The function is continuous, positive and decreasing.
If the earlier targets hold, $2x\sum_{j<i}d_j\ge I_R(r)$
by the left sum, without rounding loss at this mesh point.
Set $\widehat w=w_h-\varepsilon-r$. Then
\begin{equation}\label{VQ:pushf:joint}
 \begin{aligned}
 \widehat w-E&\le w\le w_h-r-E,\qquad
 G\le C-I_R(r)-.48E,\\
 s/4-G&\ge\tau+\bar G-\lambda-C
              +(1-2d_*)(\lambda+E/2)+I_R(r)\\
       &\ge s_J/4-C+.48E+I_R(r) .
 \end{aligned}
\end{equation}
Here we used \eqref{VQ:pushf:entry}, \eqref{VQ:pushf:boxentry},
$\lambda\le\rho_0$ and $d_*<.019$.

The initial bounds at a step are
\[
 B'-2G\ge b_0-x-2C>.000005,\qquad B'\le b_0,\qquad
 D+z=H-S/2-w+B'\le H .
\]
The exceptional upper exponent is at most
$H/4+.71(D+z)\le.96H<H-w$ since $H\ge.9466$ and
$.04H>w_h$. Remove these pairs and take
$\bar D=\max\{D,D^*-.02\}$. We have
\[
 H-\bar D\le s_h+.02<.30H,\qquad
 H-\bar D-6w\ge s_l-6w_h>2x .
\]
If $z\le(H-\bar D)/2-w$ the rounded upper bound $H-w+2x$
is too small. Otherwise \eqref{VQ:pushf:back} gives
$P-G\le P+(\bar D-D)/4+3x$. If $\bar D>D$ then
$\Delta_D=.02+\bar D-D$ and $G_{\rm in}\ge.005-3x>C$.
Consequently
\begin{equation}\label{VQ:pushf:rbox}
 \begin{gathered}
 -3x\le G\le C,\quad \Delta_D\le4(C+3x),\quad
 s_l-6r\le S\le s_h-6r,\quad w_l-r\le w\le w_h-r,\\
 0<B'\le b_0,\quad z>3x,\quad
 V:=H-s_h/2-w_h+4r\le D+z\le H-s_l/2-w_l+4r+b_0\le H .
 \end{gathered}
\end{equation}
For the lower bound on $z$ use $(s_l-6r_{\rm end})/2-w_h>3x$.

\paragraph{The product length and the higher radical during the return.}
At $i<i_*$ select the contributing class as before and
assume $d=d_i<f_R(r)$. Then $0\le L\le G+3x<.000168$.
We have $S/6\ge(s_l-6r_{\rm end})/6>w_h/2+C$.
Both alternatives in \eqref{VQ:pushf:v} give $v<.007$ since
\[
 w_h/2+C+2x<3.5\cdot.007,\qquad w_h+2x<5\cdot.007 .
\]
For the second alternative we used $G-B'/2<0$.
Thus $m>.904$, $.12<m-D<.30m$,
$Y_0=w-v$ and $m-D-6Y_0=S-6w>2x$.
The reduced return with actual $Y\in[Y_0-x,Y_0]$
gives \eqref{VQ:pushf:loss}, hence $v<.000056$.
There is room for the optional block since
$w_l-r_{\rm end}=.02549$.

Take
\begin{equation}\label{VQ:pushf:rcol}
 \begin{aligned}
 J_b&=H/2+s_J/4-w_h/2-C-r+I_R(r),\qquad J_0=J_b+.98E+L,\\
 J_*&=J_0-v,\qquad J_{\rm pre}=J_*-d(H-V),\qquad
 Z_*=V,\qquad W_*=\widehat w-E-v,\qquad\mu=.04,\\
 \ell n&=2(H-J_0-dV)+\eta,\qquad n'=D+x\lfloor(n-D)/x\rfloor .
 \end{aligned}
\end{equation}
By $S\ge s-6r$ and \eqref{VQ:pushf:joint}, $J\ge J_*$.
The coefficient $.98$ is $.48$ from $s/4-G$ and $.5$
from $-w/2$. We have $Y_0\ge W_*$ and $Z_*\le D+z$.
Also $D_l<.98m$ gives $D+z-D_l\ge V-H$, as required
for $J_{\rm pre}$. The rational checks give
\[
               .88<n<.93<H-v,\qquad n'-D-z>.048 .
\]
In particular $D<n$ and \eqref{VQ:pushf:column} holds.
Here we extend the product by copies of the
selected prime. Its multiplicity
$(n'-D-z)/x$ is an integer fixed after selection of the class.

Since $Y_0=w-v$, in case $Q\le W$ the exact identity
\[
 w-L-v-W/2-(w/2-G-\eta)
   =5v/2+dB'+2d(G-3v-L-dB'+\eta)/h_+\ge0
\]
and \eqref{VQ:pushf:label} give $nd\ge w/2-G-\eta$.
By \eqref{VQ:pushf:joint} it suffices to verify
\begin{equation}\label{VQ:pushf:rlabel}
         \ell(\widehat w/2-C-\eta+I_R(r)-.02E-nd)>0 .
\end{equation}
This is checked below. Now $Q>W$ and
$m-D-6W\ge s_l-6w_h-12(C+\eta)>2x$.
On the first two intervals of \eqref{VQ:pushf:returnf} use
\eqref{VQ:pushf:enlarge} to give
\begin{equation}\label{VQ:pushf:rlower}
 \begin{aligned}
 Q&\ge\min(Q_a,Q_b),\\
 Q_a&=2(\widehat w-E)-2v-2\eta,\\
 Q_b&=2\widehat w/3+s_J/6-r-2(C-I_R(r))/3-.35E-2v-2\eta .
 \end{aligned}
\end{equation}
The first alternative uses $W\ge Y_0$. The second uses
$W\le w-v+2(G+\eta)$ and $S\ge s-6r$, giving
\[
 Q\ge 2w/3+(s-4G)/6-r-2v-2\eta .
\]
Insert \eqref{VQ:pushf:joint}. The coefficient of $E$ is
$-2/3+2\cdot.48/3=-26/75>-.35$.
On the last interval use \eqref{VQ:pushf:basicQ} directly,
\begin{equation}\label{VQ:pushf:rd}
                Q\ge Q_d=2(\widehat w-E-L-v-nd).
\end{equation}
On all three intervals \eqref{VQ:pushf:upper} gives
\begin{equation}\label{VQ:pushf:rupper}
 \begin{aligned}
 Q&\le\max(Q_c,Q_e),\\
 Q_c&=2(w_h-r)+4C+4nd-14v-3h+8\varepsilon,\qquad
 Q_e=2(w_h-r)-6v-h .
 \end{aligned}
\end{equation}
In particular
$Q+h\le2w_h+4C+4\cdot.93\cdot.018555+8\varepsilon<.140$.
This gives $M>D$ and $N>0$ since
$m-D\ge s_l-6r_{\rm end}-6\cdot.000056>.140$.
We check \eqref{VQ:pushf:base}, \eqref{VQ:pushf:mu} and
\eqref{VQ:pushf:gaps} below. Here $V<.86$, so
$B(J_{\rm pre})<.84$. Put
\[
 J_{\min}=(1-6r_{\rm end})/2+s_J/4-w_h/2-C-r_{\rm end}-.000056 .
\]
Then $J_*\ge J_{\min}$ and
$2>c_a\ge(3J_{\min}-.5)/(1+3\cdot.018555)>.95$.
The bracket argument proves $d_i\ge f_R(r)$.

\paragraph{The last transfer and the contradiction.}
At $i<i_*$ bound the product of two prime sums with squared exponent $x-2xd_i$ on this class.
Enlarge the positive sum and remove one prime $e$ from the
original auxiliary ideal, leaving any optional block in place. Such a
prime exists since $w\ge w_l-r_{\rm end}=.02549$.
Use Lemma~\ref{v4tra:oneblock} with $c=x$,
$\widetilde z=z-2x$ and $H\ge2w$. In particular its first
moment calculation averages over $e$ at fixed $p_0=p/e$,
\[
 \mathcal M_1^{1/2}
 \le U^{-(w-x)/2+o(1)}\sum_{p_0}
      \bigg(\sum_e E(p_0e)\bigg)^{1/2}.
\]
Retain the symbol of the remaining ideal, including its zeros. By
\eqref{v4tra:one}, equivalently \eqref{eq:newordinaryorig}
and \eqref{eq:newordinarychild}, the zero frequencies have upper exponents
$H-w+x$ and $D+z+w+2x$ including the initial discard.
They are smaller than $P-G$ by $B'-2G>.000005$ and
\[
 P-G-(D+z+w)=T-B'/2-G
     \ge (s_l-6r_{\rm end})/2-w_h-b_0/2-C>2x .
\]
The nonzero term has exterior exponent $4x$ in addition to
the initial discard. The next first moment therefore has
lower exponent $P-G-5x+2xd_i$ at
\[
 H'=H-6x,\qquad w'=w-x,\qquad D'\le D,\qquad z'\le z-2x .
\]
Thus $G'=G-2xd_i-(D-D')/4-(z-2x-z')/2$, proving
\eqref{VQ:pushf:rstate} at $i+1$.

At $i_*$ the doubled left sum gives by \eqref{VQ:pushf:rbox}
\[
 -3x\le G\le C-2x\sum_{j<i_*}f_R(jx)
        \le C-I_R(r_{\rm end})+2x f_R(0) .
\]
Yet by \eqref{VQ:pushf:returnf}
\[
 I_R(r_{\rm end})
  =2\sum_{[r_0,r_1]}(r_1-r_0)(u_0-u_1/2-u_2/3)
  =\frac{200719}{1200000000}>C+(3+2f_R(0))\varepsilon .
\]
This is the required contradiction.

\subsection{Rational checks and order of the choices}\label{VQ:pushf:checks}

In this subsection we verify the polynomial inequalities by exact
rational arithmetic and specify the order of the limiting operations. All terminating
decimals are exact. For a polynomial $P(t,\zeta)=\sum b_{ij}t^i\zeta^j$
of bidegree $(d_1,d_2)$ use the numbers
\begin{equation}\label{VQ:pushf:bern}
 [P]_{uv}=\sum_{i\le u,\ j\le v} b_{ij}
       \frac{\binom ui\binom vj}{\binom{d_1}i\binom{d_2}j},
 \qquad 0\le u\le d_1,\quad 0\le v\le d_2 .
\end{equation}
Their minimum is a lower bound on $[0,1]^2$ by the binomial
identity for monomials in the Bernstein basis. Take degree zero
in an absent variable. The zero polynomial has the single
coefficient zero.

\paragraph{Substitution rules.}
On the low incoming branch take $a=.0284-\varepsilon t$,
$f=.0151$, $I_*=0$. On the high branch take
$a=a_-+(a_+-a_-)t$ and \eqref{VQ:pushf:F}, using
$\int_0^t F=10^{-8}\sum c_jt^{j+1}/(j+1)$.
In both cases take $d=\zeta f$, apart from \eqref{VQ:pushf:inlabel}
where $d=f$. For \eqref{VQ:pushf:Qd} take instead
$a=a_c+(a_+-a_c)t$, $d=.010611t\zeta$, recalculating $I_*$
and $V$ at this $a$. For the two checks of $\mathcal L$
use respectively $a=a_-+(a_c-a_-)t$, $d=0$, and
$a=a_c+(a_+-a_c)t$, $d=.010611t$.
Use \eqref{VQ:pushf:incol} throughout these substitutions.

On each of the three return intervals in \eqref{VQ:pushf:returnf}
use $r=r_0+(r_1-r_0)t$, $d=\zeta f_R(r)$ and
\[
 I_R(r)=I_R(r_0)+2(r_1-r_0)(u_0t-u_1t^2/2-u_2t^3/3),
 \qquad I_R(0)=0 .
\]
Use \eqref{VQ:pushf:rcol} and $V$ from \eqref{VQ:pushf:rbox}.
Whenever a lower or upper bound has a rounding error $x$
take the adverse value $\varepsilon$.

\paragraph{Auxiliary inequalities.}
For \eqref{VQ:pushf:mu} take
\[
 h_+(Z_*-\mu-.000001-B_i(J_{\rm pre})),\qquad
 h_+(B_a(J_*+\mu d)-.70m)
\]
for $i=a,b$. They are affine in the remaining variables.
Test all corners, with pairs of endpoints as follows
\[
 \begin{array}{c|cccc}
 &k&v&E&L\\ \hline
 \text{incoming}&0,.0138&0,.00116&-&-\\
 \text{return}&-&0,.000056&0,.000348&0,.000168
 \end{array}
\]
On the return, at the indicated $E,L$ endpoints also test
\[
 \begin{gathered}
 \ell(n-.88),\qquad\ell(.93-n),\\
 \ell\{n-\varepsilon-(H-s_l/2-w_l+4r+b_0)-.048\}
 \end{gathered}
\]
and \eqref{VQ:pushf:rlabel}. For \eqref{VQ:pushf:base} test
$J_b+.98(.5-d)H-H$ and $3J_b-H/2-V$ there.
Indeed the coefficients of $v,E,L$ in the actual differences
are nonnegative. Formula \eqref{VQ:pushf:bern} gives strict
positivity in each of these tests. Some explicit lower bounds
for the minima, rounded down, are
\[
 \begin{array}{l|r}
 \text{polynomial}&\text{lower bound}\\ \hline
 \eqref{VQ:pushf:inlabel}\text{ at the low target}&.0003188\\
 \eqref{VQ:pushf:inlabel}\text{ at the high target}&.000000708\\
 \mathcal L(a,0),\ a_-\le a\le a_c&.00172\\
 \mathcal L(a,d_c(a)),\ a_c\le a\le a_+&.00000498\\
 \text{two incoming tests for }\eqref{VQ:pushf:mu}&.0005308\\
 \eqref{VQ:pushf:rlabel}\text{ over all three intervals}&.0000252
 \end{array}
\]
The assertions on $F,F'$ follow by the same formula in one
variable, applied to $F,.019-F,F',a_+-a_--F'$.

\paragraph{The four length comparisons.}
For \eqref{VQ:pushf:gaps} use the following polynomials, with
$i=a,b$ in the last two and $\nu=2$ on the incoming path,
$\nu=1$ on the return
\[
 \begin{aligned}
 P_1&=\ell(2R_0-h_+M),\\
 P_2&=\ell(2R_0-A-Q_1-2dN),\\
 P_3&=\ell^2h_+h_3\big(c_a-B_i(J_*+\mu d)/2-r_f\big),\\
 P_4&=\ell h_+^\nu h_3\big(c_f-B_i(J_{\rm pre})\big).
 \end{aligned}
\]
In $Q_1$ replace $q$ by $h$ throughout. This weakens the
last three comparisons, with coefficients of $Q_1$ before
clearing equal to $-\ell,-1,-5/(2h_3)$. In order the
coefficients of $Q$ before clearing, including its contribution
to $Q_1$, are
\[
            2d,\qquad 1/2+5d,\qquad 6/\ell-5/2,\qquad -7/(4h_3) .
\]
Thus for $P_1,P_2,P_3$ substitute $Q_a,Q_b$ separately in
\eqref{VQ:pushf:lowerin} or \eqref{VQ:pushf:rlower}, and $Q_d$
on the domains specified in \eqref{VQ:pushf:Qd} or \eqref{VQ:pushf:rd}.
For $P_4$ substitute $Q_c$ from \eqref{VQ:pushf:Qc} or each
of $Q_c,Q_e$ from \eqref{VQ:pushf:rupper}. All denominators
depending on the parameters cancel.

After substitution the expressions are affine in $k,v,h$
on the incoming path and in $v,h,E,L$ on the return.
For each polynomial compute its constant by putting these
variables equal to zero and each slope by putting one variable
equal to one, the others zero, and subtracting the constant.
Take \eqref{VQ:pushf:bern} separately for the constant and each
slope. The entries below are strict lower bounds over all the
specified choices, including both $B_i$
\[
 \begin{array}{c|ccccc}
 & P_1(0)&P_2(0)&P_3(0)&P_4(0)&\text{all slopes}\\ \hline
 \text{incoming}&.03793&.07027&.0000269&.03158&.360\\
 \text{return}&.03683&.06787&.000179&.03077&.446
 \end{array}
\]
All auxiliary variables here are nonnegative. Each clearing
factor is positive and below $2$, so the last two lower bounds
on the constants absorb $24\varepsilon$ after division.
This proves \eqref{VQ:pushf:gaps}.

\paragraph{Limits.}
All transfers above are finite in number for fixed $x>0$.
Before taking a limiting exponent use the majorants of
Section~\ref{v4tra:section} at each scale. Truncate the Fourier
modes as in the proof preceding Lemma~\ref{v4tra:oneblock}.
After summing over the remaining auxiliary ideals there are $U^{o(1)}$
choices. Select a contributing term, taking a supremum to
within a constant factor. For geometric means take the larger
moment. The common tests and exclusions in the transfer lemmas
are retained in this order. Pass to subsequences for the
surviving factors, dyads, sectors, lengths including that of the
extra block, and class
data. Choose each auxiliary count from these limits and
keep it fixed for its comparison. A fixed arbitrarily small
increase in an upper length before taking the limit absorbs
dyadic or annular errors. The comparisons that require a
strict margin have one at fixed $x$, and the bracket
subsequences are taken only after fixing the common zero
abscissa. They are used to rule out a failed target on
the original class.

For converging inputs keep the counts in \eqref{VQ:pushf:rounded}
and the stopping indices fixed from the limiting data. No
floor is recomputed on a neighboring input. If a fixed-loss
neighborhood and finite derivative order failed to exist,
take successive counterexamples with increasing scales,
lengths converging to the given data and increasing orders
of the smooth unit balls. This is a sequence of the type
just excluded. This proves both forms of \eqref{VQ:pushf:moment}.
\end{proof}

\section{The inverse moment with a longer initial transfer}
\label{VQ:pushi:section}

In this section we estimate the inverse moment by combining a count
of twists with a large prime sum and a return of part of the
auxiliary ideal. We use the field, unit sectors, sextic symbols and
central normalization of Sections~\ref{v4shift:setup},
\ref{v4op:section} and \ref{v4tra:section}.
All lengths are exponents to base $U$. We write $X_1\preceq X_2$
for $|X_1|\le U^{o(1)}X_2$, with the usual allowance of an
arbitrarily small fixed positive loss.
We extend the argument for the first moment in Lemma~\ref{lem:newinverse}.
Before returning part of the ideal we shorten the product of prime
sums. In the final comparison we allow the moment order to vary
within each interval of the return table.

\subsection{Counting twists with a common prime sum}

In this subsection we count the reduced twists for which a fixed
prime sum is large. We first bound the number of pairs of first
components with many higher tuples in common. We then use this
bound in the dual sum.

\begin{lemma}\leavevmode\label{VQ:pushi:count}
\resultmark{Lemma}{Counting twists with a common prime sum}
Take the sixth-power-free ideals of Theorem~\ref{v4op:matrix}, with the notation
\[
 u=c\prod_{i=2}^5r_i^i,\qquad c=u_1,\qquad
 \mathbf r=(r_2,r_3,r_4,r_5).
\]
All five coordinates are squarefree and pairwise coprime.
On the common dyads write $A'\le A$ for the length of $c$
and $Q$ for that of $\prod_{i=2}^5r_i$. Suppose that there
are $U^{j+o(1)}$ distinct reduced ideals in a fixed sector, with at most
$U^{g+o(1)}$ higher tuples $\mathbf r$ and at most $U^{R+o(1)}$
first components at each tuple. Assume
\[
 j=g+R,\qquad g>.002,\qquad R\ge g,\qquad
 0<x\le10^{-10},\qquad 0\le d\le.0200 .
\]
Suppose a prime sum as in \eqref{v4op:prime} has squared
modulus at least $U^{(.5-d)x-o(1)}$ on one representative
of each reduced ideal. Its coefficients, omitted primes and test are common
to all the representatives, allowing the additional omission
at the sixth root in Lemma~\ref{v4op:columns}.
For every positive integer multiple $n$ of $x$ and every
integer $k\ge1$, fixed as $U$ tends to infinity, put
\[
 h_k=\max\{g/2+(A-R)/k,\ g+(A/2-R)/k\},\qquad \rho=.364 .
\]
Then
\begin{equation}\label{VQ:pushi:thin}
 j+(.5-d)n
 \le \max\{n,\ A+Q+g,\ n/2+2g,\ n/2+R+h_k-\rho g/k\}.
\end{equation}
\end{lemma}

\begin{proof}
Restore only the primes omitted by the extra sixth root,
before taking powers. The error is $O_x(U^{-x/2+o(1)})$,
of relative order $O_x(U^{-(3/4-d/2)x+o(1)})$ by
Lemma~\ref{v4op:columns}. Retain all intrinsic zeros at the
reduced ideal and the fixed coprimality conditions. By reciprocity, up to
a common choice of conjugation, the resulting pure power is
\[
 P_n(c,\mathbf r)=\sum_a\lambda_n(a)\vartheta_c(a)
             \xi_{\mathbf r}(a),\qquad
 \xi_{\mathbf r}(a)=\prod_{i=2}^5\vartheta_{r_i}(a)^i .
\]
The common unit sector contributes a phase depending only on $a$.
The factorization
count for a fixed power on the annulus of length $n$ gives
$|\lambda_n(a)|\preceq U^{-n/2}$ and
$\sum_a|\lambda_n(a)|^2\preceq1$.
The squared modulus on each given twist is at least
$U^{(.5-d)n-o(1)}$.

\paragraph{Completion to a Cartesian product.}
The formula for $P_n$ extends to every pair $(c,\mathbf r)$.
If $c$ and $\prod_i r_i$ overlap, use the product of the
symbols with all their zeros. Each higher tuple itself is
still squarefree and disjoint in its four coordinates.
For any sets $\mathcal C,\mathcal S$ of distinct first
components and distinct higher tuples with count exponents
$r_0,h_0$ we claim
\begin{equation}\label{VQ:pushi:rectangle}
 \sum_{c\in\mathcal C,\ \mathbf r\in\mathcal S}
              |P_n(c,\mathbf r)|^2\preceq U^{r_0+h_0}
 \qquad(0<n\le\min(r_0,h_0)).
\end{equation}
Expand the square. Use the coefficient bounds, take absolute
values in the two column indices $a,b$ and apply
Cauchy--Schwarz with a common nonnegative smooth majorant
$V$ of the annulus in each variable. The first kernel has
\[
 \sum_{a,b}V(a)V(b)
 \left|\sum_{c\in\mathcal C}\vartheta_c(a)
                         \overline{\vartheta_c(b)}\right|^2
 \preceq U^{2n+r_0}+U^{n+2r_0}.
\]
Indeed distinct $c,c'$ have a prime in their symmetric
difference, so \eqref{v4op:finite} applies off the diagonal.
Likewise for $\xi_{\mathbf r}$ the bound has $h_0$ in place
of $r_0$. Two distinct tuples differ at a prime where the
exponents in $\{0,2,3,4,5\}$ differ modulo six. Canceled
primes with zeros are put in the omissions. All conductors
and omissions have polynomial norms. Multiplying the square
roots of these bounds by $U^{-n}$ proves
\eqref{VQ:pushi:rectangle}.

Dyadize the number of incident higher tuples at a first
component, keeping $U^{j+o(1)}$ pairs. If $m_1$ is the
limiting degree exponent on this dyad, the number of first
components has exponent $j-m_1\ge R\ge g$. The number of
higher tuples still has exponent $g$ by the bound on each
fiber. Use positivity to enlarge to this Cartesian product
and take $n=x\lfloor g/x\rfloor$ in \eqref{VQ:pushi:rectangle}.
It gives
\[
 j+(.5-d)n\le j-m_1+g,\qquad
 m_1\le.52g+.5x<.521g .
\]
All incidences in the rest of the proof refer to the retained
dyad. For a first component $c$ let $\mathcal S(c)$ denote its
neighbors. Call a pair $(c,\widetilde c)$ exceptional if
\[
              |\mathcal S(c)\cap\mathcal S(\widetilde c)|>U^{.271g}.
\]
For each $c$ there are at most $U^{g+o(1)}$ such partners,
uniformly in $c$. Otherwise take a subsequence with violating
$c=c(U)$ and limiting partner count exponent $r_0>g$. We
must have $m_1\ge.271g$. Apply \eqref{VQ:pushi:rectangle} to
the partners and $\mathcal S(c)$ with
$n=x\lfloor m_1/x\rfloor>0$. Positivity and the lower bound
on the incident pairs give
\[
 r_0+.271g+(.5-d)n\le r_0+m_1,\qquad
 .271g\le.52m_1+.5x<.52\cdot.521g+.5x<.271g .
\]
This is impossible. These subsidiary powers are fixed on
passage to the subsequence. There are finitely many choices
for fixed $x$ and bounded lengths.

\paragraph{The dual quadratic form on the selected twists.}
Return to the prescribed $n$ in the statement. Choose a dual
vector of squared norm one and constant modulus
$U^{-j/2+o(1)}$ on the retained set, with phases aligning
$P_n$. By the squared norm bound for $\lambda_n$, the dual
square \eqref{v4op:positive} has lower exponent at least
$j+(.5-d)n$. The contribution of equal twists has upper exponent
$n$. We describe the use of the proof of
Theorem~\ref{v4op:matrix} off this diagonal.

For two distinct reduced ideals $u,u'$ put
\[
 d_{ij}=(u_i,u'_j),\qquad c_i=u_i/\prod_jd_{ij},\qquad
 c'_j=u'_j/\prod_i d_{ij},\qquad J_0=\prod_i d_{ii}.
\]
The exponents on the nonunit blocks $c_i,c'_j,d_{ij}$
are $i,-j,i-j$. Only the diagonal blocks in $J_0$ give
pure omissions. Let $F$ be the product of the blocks with
nonzero exponents modulo six. Work in common dyads for
all these factors, distinguishing unit from nonunit blocks.
Then $f=\log_U q_F\le2(A'+Q)+o(1)$, and the character on
$F$ is primitive and nonprincipal. Expand the omission by
$\delta\mid J_0$, and put $e=\log_U q_\delta$.
By \eqref{v4op:orbit} and \eqref{v4op:decay}, at column
scale $U^{n+o(1)}$ the scalar after Gauss normalization is
$U^{n-e-f/2+o(1)}$, with frequency length at most $K_1+\eta$,
$K_1=f-n+e$, up to negligible tails. Here $\eta>0$ is arbitrary.
Use the common upper cutoff on each box from the proof of
Theorem~\ref{v4op:matrix}, taking an empty sum when the
cutoff is below one. Fix the frequency dyad and sector,
writing the frequency as a fixed unit times $t$.

By \eqref{v4op:crt} the mutual exponent of $c_1,c'_1$
is zero. Replace their mutual coprimality condition by
$\sum_{l\mid c_1,c'_1}\mu(l)$ and extend the formulas in
each summand to all pairs with $l\mid c_1,c'_1$. On the
introduced common-prime locus the sum over $l$ vanishes.
Keep all other coprimality conditions. Put
$\mathbf r'=(c_2,\ldots,c_5)$, $\mathbf s=(c'_2,\ldots,c'_5)$.
By \eqref{v4op:interaction} the factor coupling $c_1$ with
$t,\mathbf s$ is
\[
 B_{c_1}(t,\mathbf s)=
    \overline{\vartheta_{c_1}(t)}
    \prod_{i=2}^5\overline{\vartheta_{c_1}(s_i)^{i-1}} .
\]
The opposite factor is $\overline{B_{c'_1}(t,\mathbf r')}$.
As in \eqref{v4op:firstsquare}, separate the smooth test
on the logarithmic dyads before Cauchy--Schwarz. The Fourier
majorants have a sum of subpower growth by
\eqref{v4op:decay}, and the modes have modulus one on
the box. All dependence of the first coordinate on its
own twisting parameter and on the fixed divisors enters its coefficient
$\beta_{c_1,\mathbf r'}$, of modulus at most $U^{-j/2+o(1)}$
by the flat dual vector.

\paragraph{The outer divisor data.}
For $b_0=((d_{ij}),\delta,l)$ put
\[
 D_1=\sum_j\log_U q_{d_{1j}},\qquad
 D_2=\sum_i\log_U q_{d_{i1}},\qquad L_0=\log_U q_l,\qquad
 A_1=A'-D_1-L_0 .
\]
In the first square $a_1=c_1/l$ has length $A_1$.
At fixed $b_0$ the original first component is
$c=la_1\prod_jd_{1j}$ and the original higher tuple is
$(c_i\prod_jd_{ij})_{i>1}$. Both maps are injective.
Use two additional joint dyads before taking the two squares.
For the list $(d_{ij}:i>1)$ let the number of original
higher tuples divisible by the assigned factors be
$U^{g-\theta_1+o(1)}$. Use $\theta_2$ for the corresponding
list $(d_{ij}:j>1)$ on the other side.
Here $0\le\theta_1,\theta_2\le g$. Each original tuple
allows divisor-many such lists, so the first lists have
count exponent at most $\theta_1$, and the second at most
$\theta_2$. Hence
\begin{equation}\label{VQ:pushi:outer}
 \#\{b_0\}\preceq U^{\theta_1+D_1+L_0},\qquad
 \#\{b_0\}\preceq U^{\theta_2+D_2+L_0}.
\end{equation}
For the first bound the entries with first index one
contribute $D_1$, the divisor $l$ contributes $L_0$ and $\delta\mid J_0$
has divisor multiplicity. The other bound interchanges the
sides. If $M_{b_0}$ counts the supported pairs $(a_1,\mathbf r')$
in the first square, then
\[
 \sum_{b_0} M_{b_0}\preceq U^j,\qquad
 \#\{a_1\text{ at fixed }b_0,\mathbf r'\}\preceq U^R .
\]
Indeed $d_{ij}\mid u_i$, $l\mid c_1$ and $\delta\mid J_0$
give the divisor enumeration in \eqref{v4op:divisors}.
The analogous assertions hold in the second square.

\paragraph{A common kernel before summing the tuples.}
At this joint dyad Cauchy--Schwarz gives a geometric mean of
the two sums of squares as in \eqref{v4op:firstsquare}.
For each $b_0$ enlarge the first positive square to
\[
 \sum_{\mathbf r'}\sum_{t,\ \mathbf s\in\mathcal H_2(b_0)}
 V_t(q_t)\left|\sum_{a_1}\beta_{la_1,\mathbf r'}
                          B_{la_1}(t,\mathbf s)\right|^2 .
\]
Here $V_t$ is one smooth nonnegative majorant on the frequency
dyad. The set $\mathcal H_2(b_0)$ consists of the possible
opposite higher tuples at these divisors, of count exponent
at most $g-\theta_2$. Use the whole projection independently
of $\mathbf r',a_1,t$, by dropping restrictions on
$\mathbf r',\mathbf s,t$ alone in the positive square. This
enlargement precedes expansion and absolute values of the
resulting kernel. The restrictions on the first twist in $\beta$ remain,
as do all zeros in $B_{la_1}$. In particular on the support
\[
 B_{la_1}(t,\mathbf s)\overline{B_{l\widetilde a_1}(t,\mathbf s)}
 =
 \mathbf 1_{(l,t\prod_i s_i)=1}
 B_{a_1}(t,\mathbf s)\overline{B_{\widetilde a_1}(t,\mathbf s)} .
\]
For $a_1\ne\widetilde a_1$ the smooth frequency sum with this
omission at $l$ contributes $\preceq U^{(K_1+\eta)/2}$ by
\eqref{v4op:finite}. It is independent of the opposite tuple.
The remaining kernel, up to conjugation, is
\[
 \begin{aligned}
 T(a_1,\widetilde a_1)
 &=\sum_{\substack{\mathbf s\in\mathcal H_2(b_0)\\(l,\prod_i s_i)=1}}
      \xi'_{\mathbf s}(a_1)\overline{\xi'_{\mathbf s}(\widetilde a_1)},&
 \xi'_{\mathbf s}(a_1)&=\prod_{i=2}^5\vartheta_{s_i}(a_1)^{i-1}.
 \end{aligned}
\]
In particular $T$ is common to every first-side $\mathbf r'$.
Use \eqref{v4op:trace} with the indicated restricted tuple
set and length $A_1$. Extending to all ideals up to this
length by positivity gives
\begin{equation}\label{VQ:pushi:trace}
 \sum_{a_1,\widetilde a_1}|T(a_1,\widetilde a_1)|^{2k}
 \preceq U^{2A_1+k(g-\theta_2)}+U^{A_1+2k(g-\theta_2)} .
\end{equation}
The trace proof applies since $1,2,3,4$ are nonzero modulo
six and the coordinates in each tuple are disjoint and
squarefree. In a principal list each prime occurs at least
twice, giving the same divisor-pattern bound on the smaller
tuple set. For a nonprincipal list use \eqref{v4op:finite}.

Up to $O(\eta)$ the exponent of the product of the scalar and
the frequency sum is bounded above by
\[
 n-e-f/2+K_1=f/2\le A'+Q,\qquad
 n-e-f/2+K_1/2=n/2-e/2\le n/2
\]
for equal and unequal first coordinates, respectively.
The equal-coordinate contribution thus has exponent at most
$A+Q+g-\theta_2$ by the bound on $\sum M_{b_0}$ and
$|\beta_{c_1,\mathbf r'}|\le U^{-j/2+o(1)}$.
The exceptional pairs contribute at most
$n/2+2g-\theta_2$, since each first component has at most
$U^{g+o(1)}$ such partners and $|T|\preceq U^{g-\theta_2}$.

For the other pairs apply H\"older jointly over
$\mathbf r',a_1,\widetilde a_1$ at fixed $b_0$. There are at
most $M_{b_0}U^{R+o(1)}$ triples. For each pair of first
components the multiplicity in the trace is at most $U^{.271g}$,
because the same original higher tuple occurs in both retained
incidences. Apart from $U^{n/2+O(\eta)}$ we obtain the bound
\[
 U^{-j}\sum_{b_0}(M_{b_0}U^R)^{1-1/(2k)}
 \left[U^{.271g}\left(U^{2A_1+k(g-\theta_2)}
                         +U^{A_1+2k(g-\theta_2)}\right)\right]^{1/(2k)}
\]
up to subpower losses. By H\"older over $b_0$,
\eqref{VQ:pushi:outer} and $j=g+R$, the two exponents are at most
\[
 \begin{aligned}
 &R+g/2+(A-R)/k-.729g/(2k)
           +(\theta_1-D_1-L_0)/(2k)-\theta_2/2,\\
 &R+g+(A/2-R)/k-.729g/(2k)+\theta_1/(2k)-\theta_2 .
 \end{aligned}
\]
In each branch, and also for equal coordinates and exceptional
partners, the extra correction is at most
$(\theta_1-\theta_2)/(2k)$. The opposite square has the
opposite correction. Take the geometric mean at this same
joint dyad before maximizing over boxes. The corrections
cancel even when the two largest entries are different.
Sum the subpower number of dyads and the common Fourier
majorants, restore the diagonal of exponent $n$ and let
$\eta$ tend to zero. Since $.729/2>.364$ this proves
\eqref{VQ:pushi:thin}.

All further restrictions in the proof were made after the
pointwise lower bound for the prime sum. We use the count and its
original fiber bounds on the retained graph. No first-moment
lower bound on a further restriction is required.
\end{proof}

\subsection{Shortening the prime product before a partial return}

In this subsection we bound the excess prime sums on the original
class before enlarging the positive moment. This lets us use the
pointwise estimate on that class over a longer part of the product.

\begin{lemma}\leavevmode\label{VQ:pushi:partial}
\resultmark{Lemma}{A shorter return}
Use the hypotheses and notation of Lemma~\ref{v4sqa:partial},
including the common inverse and prime sums, and the
preliminary bound $171/200$ for the finite twists of every
character. Write $S'=H'-D$, $T'=S'/2-Y$. Thus
\[
 .76<H'\le1,\quad 0<S'\le.30H',\quad
 6c\le S'-2Y,\quad 3.5c\le S'-2.5Y-2x .
\]
The auxiliary squarefree ideal has length $Y$ with first block of length
$c$ followed by single primes of length $x$. Empty blocks may
be omitted. Suppose $z>T'$ and restrict to a class of pairs
on which each squared prime sum is at most $U^{(.5-d)x+o(1)}$,
where $0\le d\le.0200$. Then the second moment in
\eqref{v4tra:norms} on this class has upper exponent at most
\begin{equation}\label{VQ:pushi:partialbound}
       H'-Y+(.5-d)(z-T')+(1-2d)(6Y-S')_+/44+4x .
\end{equation}
\end{lemma}

\begin{proof}
Choose the longest initial segment of blocks of length $r$
satisfying \eqref{v4sqa:stop} before the first discard.
It depends only on the ordered block lengths and $S',Y,x$.
In detail,
\[
 r\le Y,\qquad (11r+7Y)/3\le S'-2x .
\]
The first block is included since
$(11c+7Y)/3-(3.5c+2.5Y)=(c-Y)/6\le0$.
Also $4r+2x\le S'-2Y$. Thus all subsequent processed
single primes satisfy \eqref{v4tra:blocks}.
For $\ell=Y-r$ the test at $r+x$ if $\ell>0$ gives
\[
 11\ell\le 3(6Y-S')_++17x .
\]
At the terminal height put
\[
 m=H'-6r-2\ell,\qquad M=m-\ell/3-x,\qquad
 f=(M-D)/2=T'-2r-\ell/6-x/2\ge x/2 .
\]

On the original restricted class retain prime length
$t_0=x\lfloor(T'-\ell/6)/x\rfloor$, possible by $f\ge x/2$.
The initial pointwise estimate adds at most
\[
             (.5-d)(z-T')+(1-2d)\ell/12+x/2 .
\]
Only now enlarge the positive sum. Apply \eqref{v4tra:one}
successively along the chosen segment as in the proof of
Lemma~\ref{v4sqa:partial}. At processed length $j$ the
height is $H'-6j$, the length of the auxiliary ideal is $Y-j$, the free length
is $D+S'-2Y-4j\ge D+2x$ and the accumulated exterior exponent is
$4j$. Retain at most $x\lfloor(T'-2j)/x\rfloor$ of the
remaining prime length. The cutoffs decrease, so the cumulative
length removed pointwise after enlargement through this cutoff
is at most $(2j-\ell/6)_++x$. Shortenings at intermediate
transformations can only reduce that amount. In particular no
factor needs to be appended.

We recall the exceptional comparison because the smaller first
cutoff is used throughout. At incoming length $t\le t_0$ the
previous contribution from pointwise estimates after enlargement is at most $(T'-t)/2$.
Count the exceptional pairs jointly over the remaining auxiliary
ideals. The free variable times the square of the auxiliary ideal
determines the pair up to divisor multiplicity. By Lemmas~\ref{v4shift:twists}
and~\ref{v4shift:buffer}, as in Lemma~\ref{v4tra:back},
the exceptional union at $3/4+\omega$ through a sufficiently
small power of $U$ has exponent at most $(H'-6j)/4$.
The uniform bound for a squared factor of length $a$ has exponent
$.71a$, using $2(171/200)-1=.71$. Thus, after subtracting $H'-Y$, the
exceptional exponent is at most
\[
 \begin{aligned}
 4j+(T'-t)/2+(H'-6j)/4+.71(D+t)-H'+Y
 &\le -.04H'+2.5j-.355S'+.29Y\\
 &\le -.04H'+.11S'\le-.007H' .
 \end{aligned}
\]
Here $j\le\min(Y,(3S'-7Y)/11)$ gives the maximum at $Y=S'/6$.
On the remaining pairs use the limiting squared exponent $a/2$
for pointwise removal before each enlargement. The cumulative
contribution through the cutoff at $j$ is at most $j+x/2$. At the
next block of length $c'$ the two zero frequencies, including the
earlier contributions apart from $x/2$, have bounds
\[
 \begin{aligned}
 H'-6j-(Y-j)+5j&=H'-Y,\\
 D+T'-2j+Y-j+3c'+5j&=H'-S'/2+2j+3c'\le H'-Y
 \end{aligned}
\]
by the block inequalities.

At $r$ retain at most $x\lfloor f/x\rfloor$ and keep the
remaining auxiliary ideals in the positive sum. Their prime factors
have length $x$ and their squares remain in the residual
twisting arguments, with all symbol zeros retained by Lemma~\ref{v4tra:oneblock}.
At surviving lengths $D'\le D$, $z'\le f$ one has
\[
 D'+z'\le D+2f=M,\qquad D'+2z'\le M .
\]
Apply \eqref{v4sqa:product} with
$q_*=\min(\ell/2,\ell/3+x)\le\ell/3+x$ to get upper
exponent $m+\ell+3x/2$. If no prime sum survives, use
\eqref{v4sqa:inverse} with $D'\le M\le m-q_*$.
At the last step the pointwise estimates after enlargement
add at most
\[
 \tfrac12(t_0-x\lfloor f/x\rfloor)\le r+3x/4 .
\]
Since $5r+m+\ell=H'-Y$, including the initial contribution gives
\eqref{VQ:pushi:partialbound} by $\ell/12\le(6Y-S')_+/44+17x/132$
and $1/2+3/4+3/2+17/132<4$. In particular the saving $d$
was used only on the original class.
\end{proof}

\subsection{The range of the inverse moment estimate}

In this subsection we combine the count of reduced twists with the
partial return estimate. The first moment permits a new choice of
the contributing class after each transfer.

\begin{lemma}\leavevmode\label{VQ:pushi:main}
\resultmark{Lemma}{The longer initial transfer}
Assume the results in~\ref{hyp:v4}. Use the exterior ideals and unit
sectors of Lemma~\ref{lem:inverse20}. After orientation the
varying sextic symbol is $\overline{\chi_a[u]}$ in each factor. Allow
separate fixed unitary characters unramified outside the
fixed set of places, nontrivial on the connected norm-one
component, and separate fixed omissions of polynomial norm.
For the fixed character $\Phi$ of the inverse sum require that
$\Phi\bar\Lambda\overline{G_{\rm fin}}$ have a nonzero angular
weight at some complex place. In each factor the set of omitted primes and the
annular test are common to all twists.
Take
\[
 \begin{gathered}
 s\ge.2130,\quad .00044\le\gamma\le.001296,\qquad
 s+4\gamma\le.231520,\\
 D_0=1-s,\qquad G_0=s/4-11/204+\gamma,\qquad
 z_c=1.5s-2G_0-.00001 .
 \end{gathered}
\]
For $0<x\le X=10^{-10}$ let $z_0,a_0$ be multiples of $x$
with $|z_0-z_c|\le2x$ and $0\le a_0\le.012$.
Write $z_{\rm in}=z_0-2a_0=n_0x$. For one central inverse sum
$I$ of length $D_0$ and central prime sums $Q_j$ of length $x$,
\[
 \sum_{0<q_u\le U}\left|I(u)\prod_{j=1}^{n_0}Q_j(u)\right|^2
       \le U^{3/4+D_0/4+z_{\rm in}/2-G_0+o(1)} .
\]
The lengths can tend to the indicated values with $n_0$ fixed,
and the seminorms of every fixed order may be $U^{o(1)}$.
For every fixed positive exponent loss the bound holds in
a neighborhood of the limiting lengths with test derivatives
through some finite order bounded by one.
\end{lemma}

\begin{proof}
We treat the entire range with the same initial transfer.
We retain the first moment when returning
a prime from the auxiliary squarefree ideal. This permits a new selection
of the contributing class at each step of the return.
Use Proposition~\ref{prop:v4prelim} for every finite twist, so
Lemma~\ref{v4shift:products} applies. We use the exceptional
count and pointwise bounds in the proof of
Lemma~\ref{v4tra:back} with the union over all fixed characters.

\paragraph{Returning one prime while keeping the first moment.}
At height $H$ let $p$ be a squarefree product of $w/x$ primes of
length $x$, with $H\ge2w$. Write $D$ for the inverse length,
$z$ for the total prime length and $E(p)$ for the sum over the free variable in
\eqref{v4tra:norms}. Put
\[
\begin{gathered}
 \mathcal M_1=U^{-w}\Big(\sum_p E(p)^{1/2}\Big)^2,\qquad
 \mathcal M_2=\sum_p E(p),\qquad m=H-2w,\qquad S=H-D,\\
 B=z-S/2+w,\qquad
 P=3H/4+D/4+z/2-w/2=H-w+B/2 .
\end{gathered}
\]
Suppose a class of pairs gives a lower exponent strictly greater
than $P-G$ for $\mathcal M_1$ and its squared prime sums have upper exponent
$(.5-d)x$ each, $0\le d\le1/2$. Assume $w\ge x$, $z\ge2x$ and
\begin{equation}\label{VQ:pushi:orig}
             B-2G>2x,\qquad S/2-w-B/2-G>2x .
\end{equation}
Bound the squared product of two prime sums pointwise on the
class with upper exponent $(1-2d)x$
and then enlarge the remaining positive sum. Choose a factorization
$p=p_0e$ with $e$ one prime and apply Lemma~\ref{v4tra:oneblock}
with $j=1$, $c=x$, incoming prime length $z-2x$. There is no
upper restriction on this length in \eqref{v4tra:one}. In particular
the normalized first moment gives
\[
\begin{aligned}
 P-G\le (1-2d)x+\max\Big\{&
 H-w,\ D+z-2x+w+3x,\\
 &4x+\sup_{D'\le D,\ z'\le z-2x}
         \mathfrak e_1(H-6x,w-x,D',z')\Big\}.
\end{aligned}
\]
We recall the order in this application. In the proof of
Lemma~\ref{v4tra:oneblock} take Cauchy--Schwarz in $e$ alone.
Separate the shortened scales into common dyads and expand the
weights into common Fourier modes \emph{before} the sum over
$p_0$. The coefficient majorants are summable independently of
$p_0$, by the discussion preceding that lemma. At each mode apply
\[
 \sum_{p_0}(E'_1(p_0)E'_2(p_0))^{1/4}
 \le\prod_{j=1}^2\Big(\sum_{p_0}E'_j(p_0)^{1/2}\Big)^{1/2}.
\]
Select common dyads and weights from the majorant only after
summing over $p_0$. Thus the normalization after squaring is
$U^{-(w-x)}$, and each residual sum retains the symbol of $p_0^2$
with all its zeros.

Including the two removals the zero frequencies have upper exponents $H-w+x$ and
$D+z+w+2x$. Subtracting $H-w$ and $D+z+w$, respectively, from
$P-G$ gives $B/2-G$ and $S/2-w-B/2-G$. Both zero frequencies are therefore
excluded by \eqref{VQ:pushi:orig}. A resulting first moment has
lower exponent
\[
 P'-G'=P-G-(5-2d)x .
\]
Here and below, if a supremum is used, start with a strict excess
over the required exponent and retain at least half of the excess
at each selection. The number of steps at fixed $x$ is finite.
The common tests, exclusions and subsequences are taken as in
Section~\ref{v4tra:section}, with all numbers of products, powers
and transfers fixed before $U\to\infty$. Substitution gives
\begin{equation}\label{VQ:pushi:step}
\begin{aligned}
 H'&=H-6x,\qquad w'=w-x,\qquad D'\le D,\qquad z'\le z-2x,\\
 G'&=G-2xd-(D-D')/4-(z-2x-z')/2,\\
 B'&=B-(D-D')/2-(z-2x-z'),\qquad B'-2G'=B-2G+4xd .
\end{aligned}
\end{equation}
The free length is $H'-2w'=m-4x$ and the remaining ideal is a
product of distinct primes of length $x$.

\paragraph{Operator comparisons at a variable height.}
We will use the following calculation at stages where
\[
\begin{gathered}
 .78<H\le1,\quad 6w+2x\le S<.25H,\quad B>0,\quad w/2+G<S/8,\\
 D+z<2,\qquad H/4+.71(D+z)<P-G .
\end{gathered}
\]
Here $S<.30H$. We explain why the selection giving
\eqref{eq:invclassQRH} also works in the extra interval
$.78<H\le.90$. The return bounds
\eqref{v4tra:short}--\eqref{v4tra:long} require
$0<S\le.30H$ and the block conditions, which follow here
from $6w+2x\le S<.25H$. The exceptional exponent is at most
$H/4+.71(D+z)$ by the count of all twisting parameters, and a factor of modulus
below $U^{-10}$ contributes negligibly by $D+z<2$, $H\le1$.
For the sixth-root cutoff the bound at fixed root, after
summing over the roots of length $v$, is
\[
   \max\{H-5v,(H+5D)/6\}+z/2
    \le H-3S/8+z/2<P-G\quad (v\ge.075S).
\]
The last inequality is $w/2+G<S/8$. The other bounds
in \eqref{eq:invclassQRH} follow by the same return bound,
Cauchy--Schwarz on the auxiliary ideals in this class, divisor multiplicity
and the two pointwise exponents. We may therefore make
that selection throughout the indicated range.
In particular exclude the exceptional union for all characters, choose
common tests before the magnitude dyads, and include the unit
sector, the length of the first squarefree component, the lengths of
the higher components and the dyad of
$u_2u_3u_4u_5/(p/(p,b))$ with the notation below.
Next group the higher tuples according to the number of
distinct $u_1$ over each tuple. Select the class retaining
the first moment and only then count the auxiliary ideals it contains.
Write $d$ for the least deficit
per unit length in the squared prime sums, capped at $1/2$, and
$w-L$ for the count exponent of auxiliary ideals in this class. On the selected
class the lower exponents of $\mathcal M_1,\mathcal M_2$ are
$P-G,P-G+L$ respectively, since
$\mathcal M_1\le U^{-L+o(1)}\mathcal M_2$ there.
Write $up^2=u_*b^6$ on ideals, absorbing the common unit sector
into the characters. For $u_*=\prod_{i=1}^5u_i^i$ use the lengths
$v,Q,q,h$ of $b,u_2u_3u_4u_5,u_3u_4u_5,u_3u_4^2u_5^3$, respectively.
Put
\[
 A=H-6v-2Q-h,\qquad M=A-(Q+q)/2,\qquad j=g+R ,
\]
where $j$ counts distinct $u_*$ in the exponent, $g$ counts
higher tuples and $R$ gives the group size at fixed tuple.
The bounds of \eqref{eq:invclassQRH} give
\[
\begin{gathered}
 v<.075S,\qquad 0\le L,\qquad L+dB\le G+3x,\qquad
 g\ge w-L-v,\qquad Q\ge w-v,\\
 j\ge H/2+S/4-w/2-G+L-v+dz .
\end{gathered}
\]
In particular $v<.075\cdot.25$. A small deficit $d<1/2$ is
attained on a common prime sum, so its squared modulus has
exponent $(.5-d)x$ on each selected pair.

For $d\le d_{\circ}$ the forward calculation below will verify
\begin{equation}\label{VQ:pushi:group}
\begin{gathered}
 j\ge H/2+J-v,\qquad R\ge H/2+J-v-Q/2,\\
 g\le Q/2+(N-2r)d,\qquad r=\min(q,r_{\max}),\\
 7S/12-w/2-G\ge C_1,\qquad z\ge Z,\qquad H_-\le H\le H_+ .
\end{gathered}
\end{equation}
For a fixed sixth root $b$ and higher tuple the length of the first component is at
most $A$ and the correction for the fixed multiplier in \eqref{v4shift:cost} is
$Q_1=Q-(Q-q)/2=(Q+q)/2$. Thus $M=A-Q_1$. When $D>M$ use
\eqref{eq:invtupleQRH}, bounding all prime sums on the class
before applying \eqref{v4shift:inverse}. This gives
\[
\begin{aligned}
 P-G+L&\le v+g+A/6+5(D+Q_1)/6+(.5-d)z,\\
 g&\ge 7S/12-w/2-G+L+dz-Q/12-5q/12+h/6\\
  &\ge C_1+Zd-Q/12-q/4 ,
\end{aligned}
\]
since $h\ge q$.
The next tests for $D>M$ will be used on the forward portion.
On the return we will keep the full length $q$ in place of
the truncation $r$ and allow the order $k$ to depend on the
limiting parameters of the selected class.
Set
\[
\begin{aligned}
 M_0&=H_+/2-J,\qquad Q_0(d,r)=(12\{C_1+(Z-N+2r)d\}-3r)/7,\\
 N_2&=(M_0-Q_0(d_{\circ},r)/2-r)/(.5-d_{\circ})+.00002 .
\end{aligned}
\]
Then $Q\ge Q_0(d,r)$, using \eqref{VQ:pushi:group} when $q=r$.
When $q>r=r_{\max}$ use $Q\ge q$ and $Q_0(d,r)\le r$,
since in all applications
$5r_{\max}/6\ge C_1$ and $N-Z-2r_{\max}>0$.

For the forward use $k=7$. We first check that
Lemma~\ref{VQ:pushi:count} will apply. By \eqref{VQ:pushi:group}
and $R\le A$,
\[
 1.5Q+q\le M_0,\qquad Q\le2M_0/3,\qquad
 Q/12+q/4\le (2/15)(1.5Q+q)
\]
since $q\le Q$. Thus
\begin{equation}\label{VQ:pushi:forwardcount}
 \begin{aligned}
 g&\ge C_1-2M_0/15>.04,\\
 R-g&\ge H_-/2+J-.075\cdot.25-2M_0/3-Nd_{\circ}>.04>N_2d .
 \end{aligned}
\end{equation}
The numerical tests include the strict inequalities here.
Use the assertion for prime sums of Lemma~\ref{v4op:columns}.
Restore only the primes omitted by $b$ before taking a pure
power, with an error of $O_x(U^{-x/2+o(1)})$ on the selected sum.
The fixed coprimality conditions and all zeros at the reduced parameter remain,
so this gives one common vector across the distinct reduced ideals.
Choose a multiple $n$ of $x$ with $N_2-.00001<n<N_2$.
Its lower endpoint is positive in the tests below. Apply
\eqref{VQ:pushi:thin} without a loss for $b$. Put $Q_0=Q_0(d,r)$,
$\rho=.364$ and $\zeta_0=.04\rho/k$. The four tests are
\begin{equation}\label{VQ:pushi:tests}
\begin{aligned}
 H_-/2+J-.075\cdot.25&>(.5+d)N_2,\\
 (.5-d)(N_2-.00001)+Q_0/2+r&>M_0,\\
 (C_1+Zd)/2-M_0/k+(1.5/k-1/24)Q_0+(1/k-1/8)r+\zeta_0&>N_2d,\\
 (J+(Q_0+r)/2)/k+\zeta_0&>N_2d .
\end{aligned}
\end{equation}
Indeed the first two tests imply $j>(.5+d)n$ and
$(.5-d)n>A+Q-R$ by $A+Q-R\le M_0-Q/2-q$.
For the two terms defining $h_k$ in Theorem~\ref{v4op:matrix}
use
\[
 A-R\le M_0-1.5Q-q,\qquad R-A/2\ge J+(Q+q)/2 .
\]
In particular
\[
 g/2-(A-R)/k
 \ge (C_1+Zd)/2-M_0/k+(1.5/k-1/24)Q+(1/k-1/8)q .
\]
Both coefficients of $Q,q$ in this lower bound are
nonnegative since $k=7$. Thus the last two tests yield
$g-h_k+\rho g/k>nd$. By \eqref{VQ:pushi:forwardcount},
$R-g>nd$ excludes the entry $n/2+2g$. Hence all entries
in \eqref{VQ:pushi:thin} are too small, excluding $D>M$.

For $D\le M$ use the short estimate in \eqref{eq:invtupleQRH}.
Indeed
\[
 f=(M-D)/2\le S/2-5w/4,\qquad z-f\ge B+w/4>0
\]
by $Q\ge w-v$. Retain $x\lfloor f/x\rfloor$ of the primes
after the pointwise removal on the class. With $b$ and the
tuple fixed, \eqref{v4shift:product} applies since $D+f\le M$.
Its positive part contributes at most $3x/2$ and the extra pointwise
removal contributes at most $x/2$. Therefore
\[
\begin{aligned}
 P-G+L&\le v+g+A-M/4+D/4+z/2-d(B+w/4)+2x,\\
 g&\ge11Q/8+7v/2-w/2+L-G+d(B+w/4)-2x .
\end{aligned}
\]
Add four times the last bound to seven times $g\ge w-L-v$.
Using $L\le G+3x-dB$ yields
\[
 11g\ge 11Q/2+7v+5w-7G+(7B+w)d-17x .
\]
By $g\le Q/2+Nd$ it follows that
\begin{equation}\label{VQ:pushi:short}
                  (11N-7B-w)d\ge5w-7G-17x .
\end{equation}

\paragraph{Forward steps.}
Suppose the stated bound fails. Use
\[
 \tau=.16666,\quad a_*=\tau s,\quad b_*=s-2G_0-.000011-2a_*,
 \quad a=ix,\quad t=a_*-a .
\]
At the four vertices
\[
 (.2130,.00044),\qquad (.2130,.001296),\qquad
 (.226336,.001296),\qquad (.22976,.00044)
\]
direct substitution gives the following affine bounds throughout,
\[
\begin{gathered}
 -.00024<G_0<.0039585,\quad .03549<a_*<.03830,\quad
 .14074<b_*<.146,\quad b_*-2G_0>.130,\\
 s/4-a_*/2-G_0>.03376,\quad 7s/12-a_*/2-G_0>.10587,\quad
 s-4G_0-.000012>.21049,\\
 a_*-2G_0>.029804,\qquad .89217+2\gamma+a_*<.93249,\\
                 2(.89217+2\gamma+a_*-b_*)<1.57904 .
\end{gathered}
\]
Take $H=1$ and run from $i_0=a_0/x$ to
$i_*=\lfloor a_*/x\rfloor$. At $w=0$ the two norms coincide.
If $a_0>0$, transfer prime sums of total length $a_0$ by
Lemma~\ref{v4tra:forward}, permissible since $z_0>3\cdot.012$.
At the input, subtracting the
two zero frequencies $1$ and $D_0+z_{\rm in}+a_0$ from the asserted
lower exponent gives positive differences by
\[
 (z_0-s/2-2G_0)/2>.012,\qquad .75s-z_0/2-G_0\ge.000005-x .
\]
The remaining auxiliary ideal has length $w\le a_0$, $D\le D_0$ and
$z\le z_0-3a_0$. Subtracting its exterior exponent $w$ from
the input exponent gives $P-G$ with
\[
 G=G_0-(a_0-w)/2-(D_0-D)/4-(z_0-3a_0-z)/2 .
\]
This includes $a_0=0$, with no initial transfer.

At step $i$ put $U_i=z_0-3a-z$, $e_i=a-w$, $I_i=2x\sum_{i_0\le j<i}d_j$.
We maintain $e_i$ nondecreasing and
\[
\begin{gathered}
 D\le D_0,\quad w\le a,\quad z\le z_0-3a,\qquad
 G\le G_0-I_i-e_i/2-(D_0-D)/4-U_i/2,\\
 B-2G=z_0-s/2-2G_0-2a+2I_i
       \ge b_*-2G_0+2t+2I_i>.130 .
\end{gathered}
\]
These bounds hold initially by the formula for $G$ and
$z_0\ge1.5s-2G_0-.000011$.

At a given step take $\overline D=\max(D,D_0-.02)$.
Then $6w+2x\le1-\overline D<.25$, since
$s-6a_*=.00004s>2x$ and $s+.02<.25$.
If $z\le(1-\overline D)/2-w$, \eqref{v4tra:short} gives
upper exponent $1-w+2x<P-G$. Otherwise the exceptional
contribution is smaller than $P-G$. Indeed the count and
pointwise bounds in the proof of Lemma~\ref{v4tra:back} give
$1/4+.71(D+z)$, and
\[
 .5-.46D-.21z-w/2-G
 \ge .04+.145s-.00021+.13a-.0039585>0
\]
by $z\le1.5s+.001-3a$. Here the bound on the first moment
follows from the second by Cauchy--Schwarz. On the remaining
class \eqref{v4tra:long} at $d=0$ gives
$P-G\le P+(\overline D-D)/4+3x$. If $D<\overline D$ then
$G_0\ge.005-3x$, a contradiction. With $D=\overline D$ we get
\[
 S<.25,\qquad G\ge-3x,\qquad B>.130-6x,\qquad
 z\ge s-4G_0-.000012>.21049,\qquad w/2+G<S/8 .
\]
For the lower bound on $z$, use $z=B+S/2-w$ and
$B\ge z_0-s/2-2G_0-2a-6x$, so
$z\ge1.5s-3a_*-4G_0-.00001-8x$.
If $G_0<-3x$ the first step has already given a contradiction.
No lower bound $G_0>0$ is required.
Also $w/2+G\le .03830/2+.0039585<.2130/8$ and $D+z<2$.
This verifies all the hypotheses of the preceding class
selection. Write $d=d_i$ for the selected deficit.

For $i<i_*$ bound the product of two sums on this class with squared exponent
$(1-2d_i)x$, then enlarge the positive sum and transfer a third prime by
\eqref{v4tra:for}. There are enough prime sums since $z>.21049$.
Including the discarded sums, the zero frequencies have upper exponents $1-w+x$
and $D+z+w$. They are excluded by $B-2G>.130$ and
\[
 .75S-z/2-1.5w-G\ge .75s-z_0/2-G_0>0 .
\]
If $y=w'-w\in\{0,x\}$ is the length added to the auxiliary ideal,
$D'\le D$, $z'\le z-3x$ and
\[
\begin{aligned}
 G'&=G-2xd_i-(x-y)/2-(D-D')/4-(z-3x-z')/2,\\
 e_{i+1}&=e_i+x-y,\qquad B'-2G'=B-2G+4xd_i-2x .
\end{aligned}
\]
Since $U_{i+1}-U_i=z-3x-z'$, this proves the maintained inequalities.

In \eqref{VQ:pushi:group} and \eqref{VQ:pushi:tests} take
\[
\begin{gathered}
 H_-=H_+=1,\qquad J=.03376,\qquad N=.93249,\qquad C_1=.10587,\\
 Z=.21049,\qquad r_{\max}=.135,\qquad d_{\circ}=.0200,\qquad k=7 .
\end{gathered}
\]
To check the group estimates write $J_a=11/204-\gamma-a/2\ge J$.
Then $S/4-w/2-G\ge J_a$, so $j\ge .5+J_a-v$.
Discard prime sums on the selected class down to total length
$t_1=\min(z,x\lfloor S/x\rfloor)$ with squared exponent at most
$(z-t_1)/2$. The product length $n'=D+t_1$ satisfies
$.95<n'\le1$ by $D>.75$ and $z>.21049$. Its lower exponent
in $\mathcal M_2$ is at least $.5+J_a+n'/2$. Use
\eqref{v4op:project} with \eqref{v4op:full} on this product.
This allows the fixed coprimality conditions and all repeated factors. It gives
\[
 .5+J_a-v+n'/2
 \le\max\{n',A+2Q,n'/2+R+Q/2\}.
\]
The left side exceeds $n'$ since $n'\le1$ and $J_a>v$.
It exceeds $A+2Q\le1-6v$ by $.5+J_a+.95/2>1$.
Thus $R\ge .5+J_a-v-Q/2$.

For $d\le d_{\circ}$ take $N_1=.89217+2\gamma+a-2r$
and a multiple $N_1-.00001<n<N_1$ of $x$. We have
$N_1-.00001\ge.89217-.270-.00001>0$ and $N_1\le N-t-2r$.
If $g>Q/2+N_1d$, then
\[
 j+(.5-d)n>R+Q/2+n/2\ge .5+J_a-v+n/2>\max\{n,A+2Q\}.
\]
Indeed $n\le .93249$, $A+2Q\le1-6v-r$, and
\[
 .5+J_a+(N_1-.00001)/2+r
 =.5+11/204+(.89217-.00001)/2>1 .
\]
This contradicts the first inequality of \eqref{v4op:counting}
for the restored prime sum in Lemma~\ref{v4op:columns}.
The other bounds in \eqref{VQ:pushi:group} follow from the
vertex inequalities and $S\ge s$. To verify
\eqref{VQ:pushi:tests}, take $d=0,.0200$ and $r=0,.135$.
Indeed $5\cdot.135/6>C_1$, $N-Z-2\cdot.135>0$, and each
difference is affine in each variable separately. At the
four corners compute $Q_0(d,r)$, then use $Q_0(.0200,r)$
for $N_2$ and $Q_0(d,r)$ in the tests. We get
$N_2-.00001>0$ and the four differences in order have
minima
\[
 \frac{9954583}{105000000},\qquad
 \frac{3}{625000},\qquad
 \frac{12413}{294000000},\qquad
 \frac{2846887}{1470000000}.
\]
In \eqref{VQ:pushi:forwardcount} the first lower bound for $g$
is $.10587-2(.5-.03376)/15>.04$, the second lower bound
for $R-g$ exceeds $.18$, and $N_2d<.017$ at the corners.
This excludes $D>M$.

For $d\le d_{\circ}$ the short range now gives
\[
\begin{aligned}
 7(Q+4v)/8&\le w/2+G+Nd+2x,\qquad Q+4v<.048,\\
 c+3v&\le Q+4v-w\\
 &\le(8/7)(.0039585+.93249\cdot.0200+2x)-3w/7<.0259-3w/7 .
\end{aligned}
\]
Here $c$ is the length of the complementary block in
$u_2u_3u_4u_5$ after deleting the primes in $p/(p,b)$.
That quotient divides $u_2u_3u_4u_5$ since its square divides
$u_*$. Its length is at least $w-v$. Include this dyad
in the initial class partition. Put
\[
 \delta=G-dB,\qquad \lambda=\delta-L+10x\ge7x,\qquad
 W_\alpha=w-2v+2\alpha\lambda .
\]
For $1\le\alpha\le7/4$ we have $W_\alpha\le w-2v+3.5(.0039585+10x)$.
Hence $H'=1-6v>.9279$ by $4v<.048$,
$0<S'=S-6v\le.30H'$ and
\[
 8c+2x<S',\qquad 6c+2W_\alpha<S',\qquad
 3.5c+2.5W_\alpha+2x<S',
\]
as follows. Bound $c$ by $.0259-3w/7-3v$ and $W_\alpha$
by $w-2v+3.5(.0039585+10x)$. After adding $6v$ to each
left side, the three expressions are bounded above by
\[
\begin{gathered}
 8\cdot.0259+2x,\qquad 6\cdot.0259+7(.0039585+10x),\\
 3.5\cdot.0259+.03830+8.75(.0039585+10x)+2x ,
\end{gathered}
\]
all below $.2130$.

\paragraph{Comparison using the auxiliary divisor.}
Write $N'=.89217+2\gamma+a$ at this stage, so that
$g\le Q/2+N'd$. We state the comparison for
\[
 \begin{gathered}
  0\le d\le.0200,\quad g\le Q/2+N'd,\quad H'=H-6v>.76,\quad
  0<S'=S-6v\le.30H',\\
  8c+2x<S',\qquad 6c+2W_\alpha<S',\qquad
  3.5c+2.5W_\alpha+2x<S'.
 \end{gathered}
\]
This allows another choice of $N'$ on the return.
We claim
\begin{equation}\label{VQ:pushi:label}
 w/2\le \alpha\delta+N'd+10\alpha x
\end{equation}
for $1\le\alpha\le11/8$ with
$\alpha(8+28d)/11\ge1$. In particular $\alpha=11/8$
always works. We shall use $\alpha=1.288$ at the turn when
$d\ge.01932$, since
\[
                  1.288(8+28\cdot.01932)/11>1 .
\]

If $Q>W_\alpha$, use the complementary block first. Take
$Y=c$ when $c\ge W_\alpha$. Otherwise append single primes
of $p/(p,b)$ until $W_\alpha-x\le Y\le W_\alpha$, possible
since their total length is $Q-c>W_\alpha-c$. The new
auxiliary squarefree ideal has square dividing $u_*$. For fixed $b$ the
original pairs over $u_*$ have divisor multiplicity.
Use Lemma~\ref{VQ:pushi:partial} at height $H'$ with this new divisor.
Indeed the three block inequalities above give
$6c\le S'-2Y$ and $3.5c\le S'-2.5Y-2x$, also when $Y=c$.
For $T'=S'/2-Y$ we have
\[
 z-T'=B+3v+Y-w\ge B+v+2\alpha\lambda-x>B
\]
by $Y\ge W_\alpha-x$ and $\lambda\ge7x$. Put
$C_Y=(6Y-S')_+/44$, which is zero when $Y=c$.
In all cases
\[
 C_Y\le3\alpha\lambda/11 ,
\]
since for $Y\le W_\alpha$ we have
$6Y-S'\le12\alpha\lambda-6v$ by $6w\le S$.

Keep the sum over the new auxiliary ideals in
\eqref{VQ:pushi:partialbound}. Remove the excess on the class
before enlarging the sum over the free variable, retaining the omission at $b$.
Include $v$ for the choices of $b$ and keep the full saving
$d(z-T')$. We obtain
\[
 \begin{aligned}
 P-G+L&\le v+H'-Y+(.5-d)(z-T')+(1-2d)C_Y+4x\\
 &=P-3.5v-(Y-w)/2-d(B+3v+Y-w)+(1-2d)C_Y+4x .
 \end{aligned}
\]
Consequently
\[
 \begin{aligned}
 \delta-L
 &\ge 3.5v+(Y-w)/2+d(3v+Y-w)-(1-2d)C_Y-4x\\
 &\ge (2.5+d)v+\alpha(1+2d)\lambda-(1-2d)C_Y-(4.5+d)x\\
 &\ge \lambda-(4.5+d)x>\lambda-10x .
 \end{aligned}
\]
The last step uses
$1+2d-3(1-2d)/11=(8+28d)/11$. This contradicts the
definition of $\lambda$, so $Q\le W_\alpha$. In
$w-L-v\le g\le Q/2+N'd$ use this bound and $(1-\alpha)L\le0$
to obtain \eqref{VQ:pushi:label}.

\paragraph{A variable enlargement.}
For the forward steps define
\[
 \Omega=\lambda+\tfrac38(\lambda-t/2)_+,\qquad
 W=w-2v+2\Omega .
\]
Since $1\le\Omega/\lambda\le11/8$, the same block bounds
hold. If $Q>W$, form $Y$ as above. When $Y=c\ge W$, $C_Y=0$.
Otherwise $Y\le W$ and
\[
 6Y-S'\le 6w-S-6v+12\Omega\le -6t+12\Omega,\qquad
 C_Y\le\tfrac3{11}(\Omega-t/2)_+=\Omega-\lambda
\]
by $6w\le 6(a_*-t)\le S-6t$. Again $z-T'\ge B+v+2\Omega-x>B$.
The comparison just proved gives
\[
 \delta-L\ge (2.5+d)v+(1+2d)\Omega-C_Y-(4.5+d)x
                      >\lambda-10x ,
\]
a contradiction. Hence $Q\le W$. Using
$w-L-v\le g\le Q/2+N'd$ and $L\ge0$ gives
\begin{equation}\label{VQ:pushi:triangle}
          w/2\le\delta+10x+N'd+\tfrac38(\delta+10x-t/2)_+ .
\end{equation}
Both \eqref{VQ:pushi:label} and \eqref{VQ:pushi:triangle}
are tests on the same selected class.

\paragraph{Accumulation before the return.}
Put
\[
 p_0=.029804,\quad K=1.57904,\quad I_*=.00058633,\qquad
 s_{\rm e}=.226336,\qquad \sigma=(s_{\rm e}-s)_+ .
\]
We retain $\sigma$ in the bounds on the integral and on $G$.
On $0\le u\le p_0$ set
\[
\begin{aligned}
 F_3(u)&=(36p_0^2u-48p_0u^2+56u^3/3)/K^3,\\
 \Psi_3(u)&=(36p_0^2u^2-32p_0u^3+28u^4/3)/K^3,\\
 F(u)&=u/K+(6p_0u-4u^2)/K^2+F_3(u),\\
 \Psi(u)&=u^2/K+(6p_0u^2-8u^3/3)/K^2+\Psi_3(u) .
\end{aligned}
\]
We have $F_3,\Psi_3\ge0$. Indeed
$36p_0^2-48p_0u+56u^2/3$ is decreasing and positive at $p_0$.
Also $K^3F''(u)\le-8K+16p_0<0$, so checking the two endpoints
gives $0<F'<1$, $F(p_0)<.0200$ and $\Psi'=2F<.041$.
The reason for the two added terms is the identity, at $t=p_0-u$,
\begin{equation}\label{VQ:pushi:profileidentity}
 u+2\Psi(u)-(K-6t)F(u)=2\Psi_3(u)+6tF_3(u)\ge0 .
\end{equation}
Define
\[
 \begin{gathered}
 u_i=(p_0-t)_+,\qquad R_0=\Psi(p_0-a_*+.012),\qquad
 R_{\rm e}=\Psi(p_0-\tau s_{\rm e}+.012),\\
 \eta_i=(1-t/.002)_+,\qquad n_i=\sum_{i_0\le j<i}\eta_j .
 \end{gathered}
\]
Here $0<p_0-a_*+.012<p_0$. Since the earlier arguments are
$t+x,t+2x,\ldots$, monotonicity gives
\[
 xn_i\le\int_t^\infty(1-t'/.002)_+\,dt'=.001\eta_i^2
                                                 \le.001\eta_i .
\]
Also
\[
 (1+4a)R_0\le(1+4\cdot.03830)R_{\rm e}+.008\sigma,
 \qquad (1+4\cdot.03830)\cdot.041\tau<.008 .
\]
We claim
\begin{equation}\label{VQ:pushi:profile}
 I_i\ge\Psi(u_i)-(1+4a)R_0-.1ae_i-35ax-.000668xn_i .
\end{equation}
Initially $u_{i_0}\le p_0-a_*+.012$. Assuming
\eqref{VQ:pushi:profile}, use
\[
 \Psi(p_0)-(1+4\cdot.03830)R_{\rm e}-.000668\cdot.001
                   >I_*+3.6\cdot10^{-9}
\]
to obtain
\[
 I_i\ge I_*-.041t-.004e_i-2x-.008\sigma .
\]
Here $\Psi(p_0)-\Psi(u_i)\le.041t$, $.1a<.004$ and $35a<2$.
For $0\le y\le.0200$ use $G-yB=(1-2y)G-y(B-2G)$
and the maintained bounds with $1/2-y\ge.479$ to get
\begin{equation}\label{VQ:pushi:budget}
 \begin{aligned}
 G-yB&\le G_0-I_i-.479e_i-y(b_*+2t)\\
     &\le G_0-I_*+.041t-.475e_i-b_*y+2x+.008\sigma .
 \end{aligned}
\end{equation}
Suppose $d\le d_{\circ}$. Use $y=d$ and
\eqref{VQ:pushi:label} with $\alpha=11/8$, $N'\le N_0=N$.
We include a second triple $(\alpha,N_0,\Delta_\alpha)$
which will be used only after justifying it at the turn.
Since $w=a_*-t-e_i$,
\begin{equation}\label{VQ:pushi:delta}
 \begin{aligned}
 (N_0-\alpha b_*)\delta
 &\le N_0(G_0-I_*)-a_*b_*/2+(.041N_0+b_*/2)t\\
 &\quad+(b_*/2-.475N_0)e_i+(2N_0+10\alpha b_*)x
                                          +.008N_0\sigma,\\
 \delta&\le\Delta_\alpha+.18t-.48e_i-.1\sigma .
 \end{aligned}
\end{equation}
The two triples are
\[
              (11/8,.93249,.0006089),\qquad
              (1.288,.92891,.0005854) .
\]
For each triple $N_0-\alpha b_*>.730$. At $b=.14074,.146$
the affine inequalities
\[
 .041N_0+b/2<.18(N_0-\alpha b),\qquad
 b/2-.475N_0<-.48(N_0-\alpha b)
\]
hold, so they hold at $b=b_*$. For the constant term put
\[
 D_\alpha=N_0(G_0-I_*)-a_*b_*/2+(2N_0+10\alpha b_*)X
                             -(N_0-\alpha b_*)\Delta_\alpha .
\]
Its derivative in $\gamma$ at fixed $s$ is
$N_0+a_*-2\alpha\Delta_\alpha-20\alpha X>0$.
Along $\gamma=.001296$ its derivative in $s$ is bounded below by
\[
 N_0/4-\{\tau\cdot.146+.03830(.5-2\tau)\}/2>.108N_0 .
\]
Along $s+4\gamma=.231520$ the derivative is
\[
 -\tau b_*/2-(a_*/2-\alpha\Delta_\alpha-10\alpha X)(1-2\tau)<0 .
\]
At the common endpoint $(.226336,.001296)$ direct substitution
gives $D_\alpha<-2.7\cdot10^{-8}$ for both triples. Hence
$D_\alpha+.008N_0\sigma\le-.1N_0\sigma$, proving the second
line of \eqref{VQ:pushi:delta}.

With the first triple we get
\[
 (\delta+10x-t/2)_+
   \le(.0006089+10X-.32t)_+\le.00061\eta_i .
\]
Apply \eqref{VQ:pushi:triangle} with $N'=.89217+2\gamma+a$,
retaining $I_i$ in the first line of \eqref{VQ:pushi:budget}.
Using $w=a-e_i$ gives
\[
 2(.89217+2\gamma+a_*-b_*-3t)d
 \ge a-2G_0+2I_i-.042e_i-20x-.75\cdot.00061\eta_i .
\]
For $u=u_i>0$ we have $a-2G_0\ge u$. Thus
\eqref{VQ:pushi:profile} implies
\[
 \begin{aligned}
 (K-6t)d\ge{}&u+2\Psi(u)-2(1+4a)R_0\\
 &-(.042+.2a)e_i-(20+70a)x\\
 &-\eta_i(.75\cdot.00061+2\cdot.000668\cdot.001).
 \end{aligned}
\]
Use \eqref{VQ:pushi:profileidentity} for the positive terms
and $K-6t\ge K-6p_0>1.39$ for the losses. Since
\[
 .75\cdot.00061+2\cdot.000668\cdot.001<1.39\cdot.000334 ,
\]
it follows that
\[
                 d_i\ge F(u_i)-2R_0-.05e_i-17x-.000334\eta_i .
\]
This also holds for $u_i=0$ or $d_i>d_{\circ}$. Since
$0\le u_{i+1}-u_i\le x$ and $F'\le1$,
\[
 \Psi(u_{i+1})-\Psi(u_i)\le2xF(u_i)+x^2 .
\]
For $i<i_*$ this inequality together with
$e_{i+1}\ge e_i$ proves \eqref{VQ:pushi:profile} at $i+1$.
Indeed $I_{i+1}-I_i=2xd_i$, $n_{i+1}-n_i=\eta_i$, and
the error $2x\cdot17x+x^2$ equals $35x^2$.

\paragraph{The last forward transfer.}
At $i=i_*$ write $e_{\rm t}=e_{i_*}$, so $0\le t<x$.
Through the justification of the second triple assume
$d\le d_{\circ}$. Use the first triple in
\eqref{VQ:pushi:delta} with \eqref{VQ:pushi:label}. Since
$a_*\ge\tau(s_{\rm e}-\sigma)$,
\[
 \begin{aligned}
 Nd&\ge w/2-1.375\delta-13.75X\\
   &\ge\tau s_{\rm e}/2-X/2-1.375(.0006089+.18X)-13.75X\\
   &\quad+.16e_{\rm t}+(1.375\cdot.1-\tau/2)\sigma>.01932N .
 \end{aligned}
\]
Hence $1.288(8+28d)/11>1$. To shorten the pure power we first
improve the mixed moment. Take the actual length
\[
 n'=D+x\left\lfloor\frac{.92950-D}{x}\right\rfloor,\qquad
 .92950-x<n'\le.92950 .
\]
This is between $D$ and $D+z$ by $D\le.787$ and
$D+z>.75+.21049$. On the selected class bound the discarded prime sums with
squared exponent $(.5-d)(D+z-n')$. Apply \eqref{v4op:project}
and \eqref{v4op:full} to this product with all coprimality conditions retained.
After subtracting the exponent $v$, the lower exponent is at least
\[
 \begin{aligned}
 .5+n'/2+J_a-v+\mathcal E,\qquad
 \mathcal E&=I_i+e_{\rm t}+(D_0-D)/2+U_i/2+d(D+z-n')\\
           &\ge I_i+e_{\rm t}+d(D_0+z_0-3a-n').
 \end{aligned}
\]
Indeed $S/4-w/2-G\ge J_a+I_i+e_{\rm t}+(D_0-D)/2+U_i/2$
by the forward induction, and the last inequality drops
$(.5-d)(D_0-D+U_i)\ge0$. Since
$G_0<.0039585-\sigma/4$ and $.5-3\tau>0$,
\[
 D_0+z_0-3a\ge1+(.5-3\tau)s-2G_0-.000011>.99207+\sigma/2 .
\]
Thus the bound for $I_i$ gives
\[
 \mathcal E\ge I_*-(.041+2)X+.01932(.99207-.92950)
                        +(.01932/2-.008)\sigma>.00179 .
\]
The mixed lower exponent exceeds $n'$ and $A+2Q\le1-6v$,
since $J_a\ge J>v$ and $.5+J+.00179+(.92950-X)/2>1$.
Consequently
\[
 R\ge.5+J_a+.00179-v-Q/2 .
\]
Repeat the pure-power argument at the shorter length
$N_1=.89217+2\gamma+a-.00358-2r$. It is positive with
the same $.00001$ tolerance. The saving $.00179$ cancels
the decrease $.00358/2$ in the comparison with
$1-6v-r$, so the same strict inequality holds. Thus
$g\le Q/2+(.93249-.00358)d$, proving applicability of
the second triple in \eqref{VQ:pushi:delta}.

For either range of $d$ put $T=S/2-w$ and take
\[
 z_{\rm turn}=x\left\lceil(T+.0012302)/x\right\rceil,\qquad
 B_{\rm turn}=z_{\rm turn}-T\in[.0012302,.0012302+x].
\]
This is possible since $B>.130-6x$. On the selected
nonexceptional class remove the remaining excess using deficit
$\widehat d=\min(d,d_{\circ})$. The first moment of the shortened
product on this same class has lower exponent
\[
\begin{gathered}
 P_{\rm turn}-G_{\rm turn},\qquad P_{\rm turn}=1-w+B_{\rm turn}/2,\\
 G_{\rm turn}=G-\widehat d(B-B_{\rm turn}) .
\end{gathered}
\]
Each retained prime square is bounded there by $U^{x/2+o(1)}$.
Since $6w+2x\le S<.25$ and $B_{\rm turn}>0$, apply
\eqref{v4tra:long} with deficit zero to this restricted sum.
It gives
\[
 P_{\rm turn}-G_{\rm turn}\le P_{\rm turn}+3x,\qquad
 G_{\rm turn}\ge-3x .
\]
Only now enlarge the positive sum for the next selection.
For $d\le d_{\circ}$ the second triple gives
\[
 \begin{aligned}
 G_{\rm turn}&\le\delta+d_{\circ}(.0012302+X)\\
 &\le.0005854+.18X-.48e_{\rm t}-.1\sigma+.0200(.0012302+X)\\
 &<.0006101-.475e_{\rm t}-.1\sigma .
 \end{aligned}
\]
For $d>d_{\circ}$ take $y=d_{\circ}$ in
\eqref{VQ:pushi:budget}. Indeed $G_0<.0039585-\sigma/4$, so
\[
 \begin{aligned}
 G_{\rm turn}
 &\le .0039585-I_*+(.041+2)X-.0200(.14074-.0012302-X)\\
 &\quad-.475e_{\rm t}-(.25-.008)\sigma
       <.0006101-.475e_{\rm t}-.1\sigma .
 \end{aligned}
\]
Put $W=.03772$. The initial auxiliary length $w_0=a_*-t-e_{\rm t}$
for the return satisfies
\begin{equation}\label{VQ:pushi:turn}
 \begin{gathered}
 .03643<W-x-(.0006101+3x)/.475<w_0<.03830,\\
 -3x\le G_{\rm turn}\le.0006101-.475e_{\rm t}-.1\sigma,\qquad
 (W-w_0)_+\le e_{\rm t}+\tau\sigma+x .
 \end{gathered}
\end{equation}
Indeed $\tau s_{\rm e}>W$ and $.475\tau<.1$.

\paragraph{The second accumulation.}
Use \eqref{VQ:pushi:step} until $w\in[.00272,.00272+x)$,
decreasing $w$ by $x$ at a step. Throughout, including the
stopping height, we have
\[
\begin{gathered}
 H=1-6(w_0-w)>.78652,\qquad S-6w\ge s-6w_0\ge.00004s>2x,\\
 B\le.0012302+x,\quad G\le.0006101,\quad
 B-2G\ge.0012302-2\cdot.0006101=.000010 .
\end{gathered}
\]
In particular \eqref{VQ:pushi:orig} holds since $S/2-w\ge2w$.
Indeed $D$ cannot increase, $B$ and $G$ cannot increase under
\eqref{VQ:pushi:step}, and $B-2G$ cannot decrease. To justify
each step, first check that the class selection applies and
there are enough prime sums, as follows.

At each height use $\overline D=\max(D,D_0-.02)\le D_0$.
In particular
\[
 6w+2x\le H-\overline D
 \le s+.02-(1-H)\le(s+.02)H<.25H ,
\]
using $H=1-6(w_0-w)$ for the first inequality.
If $z\le(H-\overline D)/2-w$, \eqref{v4tra:short} gives
upper exponent $H-w+2x$, contradicting
$P-G\ge H-w+.000005$. Thus the truncated cutoff is exceeded.
The exceptional exponent $H/4+.71(D+z)$ is smaller than $P-G$,
since $z$ is nonincreasing from the turn and
\[
 H/2-.46D-.21z-w/2-G
 \ge .04H+.46\cdot6w-.21(.25/2+.0012302+x)-w/2-G>0 .
\]
After this exclusion, \eqref{v4tra:long} with deficit zero
gives $P-G\le P+(\overline D-D)/4+3x$.
By both recurrences and the pointwise removals,
$G\le G_0-(D_0-D)/4$, so again $\overline D>D$ is impossible.
Consequently
\[
 S<.25H,\quad G\ge-3x,\quad B\ge.000010-6x>0,\quad
 z\ge2w,\quad w/2+G<S/8 .
\]
The hypotheses used at the current height and the availability
of two prime factors for the next step are therefore justified.
In particular $D+z<2$ since $D\le H\le1$ and
$z\le.25/2+.0012302+x$. This proves the induction starting
with the enlarged sum at the turn.

\paragraph{The sixth root on a return class.}
At each height use the new class retaining the first moment.
We strengthen the sixth-root cutoff to
\begin{equation}\label{VQ:pushi:root}
              L+3v\le G+4x,\qquad g\ge w-G-4x .
\end{equation}
Fix the sixth root $b$. From $p/(p,b)$ take a divisor of length
$Y=x\lfloor (w-v)_+/x\rfloor$, using a fixed order on primes.
The quotient has length at least $w-v$ and all its prime factors
have length $x$ in the limit. Hence it contains the required
number of primes, also for sequences of lengths as in the lemma
by taking a subsequence of fixed counts. The square of this
divisor divides $u_*$. At $H'=H-6v$, $S'=S-6v$ we have
$0<S'\le.30H'$ by $v<.075S$ and $S<.25H$. If $w\ge v$, then
$S'-6Y\ge S-6w\ge2x$. Otherwise $Y=0$ and
$S'\ge.55S\ge.55\cdot6\cdot.00272>2x$. In both cases
\[
 z-S'/2+Y=B+3v+Y-w\ge B-x>0 .
\]
For fixed $b,u_*$ the original pairs have divisor multiplicity.
Apply the return \eqref{v4tra:long} with the inverse
base to the second moment
on this class with the new auxiliary ideal, keeping the omission at $b$.
Including all $b$ with exponent $v$ gives
\[
\begin{aligned}
 P-G+L&\le v+H'-Y+(.5-d)(B+3v+Y-w)+3x\\
 &\le P-3.5v-(Y-w)/2+3x\le P-3v+4x .
\end{aligned}
\]
This proves the first bound of \eqref{VQ:pushi:root}, and the
second follows from $g\ge w-L-v$.

\paragraph{Two cases for the return.}
Take $\Delta=.00005$ and put
\[
 l_i=W-(i+1)\Delta,\qquad I_i^{\rm ret}=(l_i,l_i+\Delta],
             \qquad 0\le i<700 .
\]
Thus $l_{699}=.00272$. Select one of the following two cases
once, according to the limiting length of the initial auxiliary ideal.
\[
 \begin{array}{c|ccc}
 &W_-&C&\text{case}\\ \hline
 w_0\ge W-.00005&.03767&.0006101&1\\
 w_0<W-.00005&.03643&.000590&2
 \end{array}
\]
We give the entire return table by the following consecutive
pairs of integer indices and values $(j,m_j)$, in order from
left to right and from top to bottom.
\[
 \begin{array}{rrrr}
 (0,19348)&(157,16119)&(175,15681)&(190,14672)\\
 (210,14143)&(239,12351)&(254,11985)&(281,10503)\\
 (292,10257)&(316,9059)&(324,8889)&(347,7864)\\
 (352,7774)&(373,6920)&(378,6803)&(402,5902)\\
 (417,5407)&(419,5287)&(459,4020)&(501,2875)\\
 (566,1455)&(613,721)&(669,201)&(699,76)
 \end{array}
\]
For consecutive listed indices $j,k$ and $j\le i\le k$, put
\[
 \begin{gathered}
 m_i'=\left\lfloor\frac{(k-i)m_j+(i-j)m_k}{k-j}\right\rfloor,
 \qquad
 10^6d_i^*=
 \begin{cases}
 m_i'&\text{in case 1},\\
 \lfloor39m_i'/40\rfloor&\text{in case 2},
 \end{cases}\\
 T_i=2\sum_{h<i}(\Delta-2X)d_h^*,\qquad
 G_i=\max(0,C+X-T_i).
 \end{gathered}
\]
We prove inductively in order of increasing $i$ that $d>d_i^*$
at every step with $w\in I_i^{\rm ret}$. For $w>W$ use $d\ge0$.

Suppose we have reached $w\in I_i^{\rm ret}$. For any $h<i$,
the number of steps in $I_h^{\rm ret}$ already taken, times $x$,
is at least
\[
                  |I_h^{\rm ret}\cap(w,w_0]|-2x ,
\]
including the case of an empty intersection. Indeed the successive
values of $w$ are spaced by $x$. The omitted lengths from
the upper ends of these intervals total at most $(W-w_0)_+$.
Write $E_{\rm t}=e_{\rm t}+\tau\sigma$. By
\eqref{VQ:pushi:step}, \eqref{VQ:pushi:turn} and
$0<d_h^*<.0200$, the exponent correction on entering interval $i$ satisfies
\begin{equation}\label{VQ:pushi:retbudget}
 \begin{aligned}
 G&\le .0006101-.475E_{\rm t}-T_i+.04(E_{\rm t}+x)\\
  &=.0006101-.435E_{\rm t}+.04x-T_i
          \le C+.04x-T_i\le G_i .
 \end{aligned}
\end{equation}
Indeed in case 2, $E_{\rm t}\ge.00005-x$ and
$.0006101-.435(.00005-X)<.000590$.
This argument includes any intervals skipped at the top.
In both cases $w_0\ge W_-$.

In the current interval set $l=l_i$, $d_{\circ}=d_i^*$ and
\[
\begin{gathered}
 H_- =1-6(.03830-.00272)=.78652,\qquad
 H_+=\min\{1,1-6(W_--l-\Delta)\},\\
 J=\frac{(1-4d_{\circ})l-G_i-.00002d_{\circ}}{1-2d_{\circ}},
 \qquad C_1=3l-G_i,\qquad Z=2l,\\
 V_0=(G_i+4X)/3,\qquad M_0=H_+/2-J,\qquad N=2M_0+.00002 .
\end{gathered}
\]
By \eqref{VQ:pushi:turn} and \eqref{VQ:pushi:root},
$H_-\le H\le H_+$ and $v\le V_0$. We shall use
\begin{equation}\label{VQ:pushi:lengths}
\begin{gathered}
 0<d_{\circ}<.0200,\quad
 \max\{.002,V_0+X\}<J<l,\quad 2l>.0012302+X+.00002,\\
 H_--6V_0>.76,\qquad H_-/2>J,\qquad N-Z>.8M_0 .
\end{gathered}
\end{equation}
These are direct substitutions in the two tables. We give the
complete list of numerical checks and verification procedure
below.

\paragraph{Increasing the length of the product.}
Suppose that $d\le d_{\circ}$. In the first application of the
full matrix the lower exponent only needs to exceed the two
entries $n'$ and $A+2Q$. We therefore append only the copies of the prime sum needed
for these two comparisons.
Use
\[
 n'=D+z+x\left\lfloor\frac{H-2J+.00002-D-z}{x}\right\rfloor .
\]
This is possible by $H-D-z=S/2+w-B\ge4w-.0012302-x>2J$
and \eqref{VQ:pushi:lengths}. Append copies of the prime sum attaining the minimum
to attain total length $n'$ on the class. Its squared exponent
per copy is exactly $(.5-d)x$, by the common magnitude dyad
and $d<1/2$. Keep all omissions at the fixed sixth root. Use
\eqref{v4op:class} on the selected pairs. The lower exponent
after subtracting the exponent $v$ of \eqref{v4op:project} is
\[
\begin{aligned}
 &P-G+L+(.5-d)(n'-D-z)-v\\
 &\quad\ge H/2+n'/2+S/4-w/2-G-v-d(S/2+w-2J+.00002)\\
 &\quad\ge H/2+n'/2+J-v .
\end{aligned}
\]
Indeed $S\ge6w$, $w\ge l$ and
\[
 (1-4d_{\circ})l-G_i+2d_{\circ}J-.00002d_{\circ}=J .
\]
Now $H-2J+.00001<n'\le H$ and $J>v$, so the lower
bound exceeds both $n'$ and $A+2Q\le H-6v$. Hence
\begin{equation}\label{VQ:pushi:extend}
\begin{gathered}
 R\ge H/2+J-v-Q/2,\\
 A-R\le H/2-J-1.5Q-q,\qquad R-A/2\ge J+(Q+q)/2 .
\end{gathered}
\end{equation}
The last two inequalities use $A=H-6v-2Q-h$ and $h\ge q$.

Since $R\le A$ and $q\le Q$, we have $2.5q\le H/2-J$.
Take $N_1=H-2J+.00002-2q$ at the actual height. We may use the
full $q$ here, since $N_1-.00001>1.2(H/2-J)>0$.
Use Lemma~\ref{v4op:columns} with the prime sum attaining the minimum restored,
and take its pure power of length a multiple $n$ of $x$ in
$(N_1-.00001,N_1)$. If $g>Q/2+N_1d$, then
\[
 j+(.5-d)n>R+Q/2+n/2\ge H/2+J-v+n/2>\max(n,A+2Q) .
\]
Indeed $H/2+J-v-n/2>2J+q-v-.00001>0$, and
$A+2Q\le H-6v-q<H/2+J-v+n/2$. The first inequality of
\eqref{v4op:counting} therefore gives
\begin{equation}\label{VQ:pushi:first}
                   g\le Q/2+(N-2q)d .
\end{equation}
We will exclude $D\le M$ and $D>M$ separately.

\paragraph{The short range on the return.}
If $D\le M$, combine \eqref{eq:invtupleQRH} with
\eqref{VQ:pushi:first}. As above let $c$ be the length of the
complement after removing $p/(p,b)$ in the higher radical.
Then
\[
\begin{aligned}
 7(Q+4v)/8&\le w/2+G+Nd+2x,\\
 c+3v&\le Q+4v-w\le (8/7)(G+Nd+2x)-3w/7 .
\end{aligned}
\]
For $\alpha=11/8$ use $\delta,\lambda,W_\alpha$ from the comparison
using the auxiliary divisor and put
\[
 c_0=\max\{0,(8/7)(G_i+Nd_{\circ}+2X)-3l/7\},\qquad
 W_0=l+\Delta+(11/4)(G_i+10X).
\]
Thus $c+3v\le c_0$ and $W_\alpha+2v\le W_0$.
For each interval in the table we have
\begin{equation}\label{VQ:pushi:shorttests}
\begin{gathered}
 \max\{8c_0+2X,\ 6c_0+2W_0,\ 3.5c_0+2.5W_0+2X\}<6l,\\
                  l/2>(11/8)(G_i+10X)+Nd_{\circ}.
\end{gathered}
\end{equation}
Since $S\ge6l$, the first line gives the three block bounds
before \eqref{VQ:pushi:label} at $S'=S-6v$. Also
$H'=H-6v>.76$ and $0<S'\le .30H'$. Apply
\eqref{VQ:pushi:label} with $N'=N$. It contradicts the second
line of \eqref{VQ:pushi:shorttests}, since $w\ge l$ and
$\delta\le G_i$.

\paragraph{The long range and the moment order.}
Suppose $D>M$. We have
$7S/12-w/2-G\ge3w-G\ge C_1$ and $z\ge2w\ge Z$. By
\eqref{eq:invtupleQRH} and \eqref{VQ:pushi:first},
\[
\begin{aligned}
 g&\ge C_1+Zd-Q/12-q/4,\\
 7Q/12+q/4&\ge C_1+(Z-N+2q)d\ge E+2qd_{\circ},\\
 E&=C_1+(Z-N)d_{\circ}.
\end{aligned}
\]
Indeed $2q\le .8M_0<N-Z$. Write $u=Q/2+q$, so that
$Q=2u-2q$, $q\le 2u/3$. From \eqref{VQ:pushi:extend},
\[
               M_0\ge1.5Q+q=3u-2q\ge5u/3 .
\]
The preceding inequalities give
\begin{equation}\label{VQ:pushi:q}
\begin{gathered}
 u_0=6E/7\le u\le u_3=3M_0/5,\qquad
 q\le q_*(u)=\min\{2u/3,(14u-12E)/(11+24d_{\circ})\},\\
 0\le A-R\le a(u):=M_0-3u+2q_*(u),\qquad
 R-A/2\ge b(u):=J+u-q_*(u)/2 .
\end{gathered}
\end{equation}
Here $a(u),b(u)$ denote functions only in this calculation.
Define
\[
\begin{aligned}
 n_+(u)&=(M_0-u)/(.5-d_{\circ})+.00002,\qquad
 \mu(u)=d_{\circ}n_+(u),\\
 g_*(u)&=\max\{l-G_i-4X,\ C_1+Zd_{\circ}-(2u+q_*(u))/12\},\\
 u_1&=12E/\{14-(2/3)(11+24d_{\circ})\},\qquad
 u_2=9l(1+d_{\circ})+18X .
\end{aligned}
\]
Our table satisfies
\begin{equation}\label{VQ:pushi:longtests}
\begin{gathered}
 0<u_0<u_1<\min(u_2,u_3),\qquad H_-/2-J>u_3,\qquad
 .4M_0/(.5-d_{\circ})>Z/2,\\
 H_+/2+l-G_i-V_0>(.5+d_{\circ})n_+(u_0).
\end{gathered}
\end{equation}

Use a second pure power of the restored prime sum attaining the minimum, of length
$n$ a multiple of $x$ with
\[
 \frac{H/2-J-u}{.5-d_{\circ}}+.00001<n<
 \frac{H/2-J-u}{.5-d_{\circ}}+.00002 .
\]
The left endpoint is positive by \eqref{VQ:pushi:longtests}.
We claim
\[
                 j>(.5+d)n,\qquad (.5-d)n>A+Q-R .
\]
For the first bound use $j\ge H/2+l-G_i-V_0$ by
\eqref{eq:invclassQRH}. Subtract $(.5+d_{\circ})$ times
the upper endpoint of the interval for $n$ from this lower bound
on $j$. The difference is nonincreasing in $H$ and increasing
in $u$. At $H=H_+$ and $u=u_0$ it is positive by
\eqref{VQ:pushi:longtests}. The second bound follows from
$A+Q-R\le H/2-J-u$ by \eqref{VQ:pushi:extend}.
We also need to exclude the extra entry in \eqref{VQ:pushi:thin}.
Since $R\le A$ implies $Q\le2M_0/3$, we have
\[
 \begin{gathered}
 g\ge l-G_i-4X>.002,\qquad g\le g_{\max}:=M_0/3+Nd_\circ,\\
 R\ge R_{\min}:=H_-/2+J-V_0-M_0/3 .
 \end{gathered}
\]
Recall $\rho=.364$ and put $t(u)=g_*(u)/2-\mu(u)$.
At $u_0,u_1,\min(u_2,u_3),u_3$ the tests are
\begin{equation}\label{VQ:pushi:ends}
 \begin{gathered}
 R_{\min}-g_{\max}-\mu(u)>.02,\qquad
 n_+(u)>(.5+\rho)Z,\\
 t(u)>.00119,\qquad b(u)-\mu(u)>.0087 .
 \end{gathered}
\end{equation}
The two branches of $q_*$ exchange at $u_1$. Since
$u_2>u_1$, the decreasing branch of $g_*$ meets its constant
branch at $u_2$, obtained using $q_*=2u/3$. Thus all
differences in \eqref{VQ:pushi:ends} are affine on each piece
between consecutive distinct test points and remain positive
throughout. We have $n<n_+(u)$, so $R-g>nd$. In particular
$R\ge g$ as required for Lemma~\ref{VQ:pushi:count}, and
$j+(.5-d)n>n/2+2g$.

\paragraph{An integer between two varying bounds.}
Set
\[
 L_1(u)=a(u)-\rho g_*(u),\qquad R_1(u)=b(u)+\rho g_*(u),\qquad
 V_1(u)=R_1(u)/\mu(u)>1 .
\]
We seek an integer strictly between $L_1/t$ and $V_1$.
On each nonempty piece $L_1,R_1,t,\mu$ are affine. Since
$\mu'<0$ and $R_1'\ge1-7/11-\rho(3/11)>0$, the function
$V_1$ is strictly increasing. Our first test at each endpoint is
\begin{equation}\label{VQ:pushi:endpoint}
                    (\lceil V_1\rceil-1)t-L_1>0 .
\end{equation}
In each closed piece $[u_-,u_+]$ let
\[
          h_-=\lceil V_1(u_-)\rceil,\qquad
          h_+=\lfloor V_1(u_+)\rfloor .
\]
If $h_-\le h_+$, for $h=h_-,h_+$ test at $V_1(u)=h$ that
\begin{equation}\label{VQ:pushi:crossing}
                   (h-1)t(u)-L_1(u)>0 .
\end{equation}
The value here is the weighted average of the endpoint
values of $(h-1)t-L_1$, with respective weights
$R_1(u_+)-h\mu(u_+)$ and $h\mu(u_-)-R_1(u_-)$.
Both weights are nonnegative and their sum is positive.

To prove sufficiency form the quadratic
\[
 \mathcal P=t(R_1-\mu)-L_1\mu
            =t(b-\mu)-a\mu+\rho g_*^2/2 .
\]
With $\rho'=d_\circ/(.5-d_\circ)<1/24$ and $m'=q_*'(u)$,
its quadratic coefficient is
\[
 (g_*'/2+\rho')(1-m'/2+\rho')+(-3+2m')\rho'
                                 +\rho(g_*')^2/2 .
\]
While $g_*$ decreases, $g_*'=-(2+m')/12$ with
$2/3\le m'\le14/11$. The coefficient is bounded above by
\[
       -(1/9-1/24)(1-7/11)+\rho(3/11)^2/2<0 .
\]
When $g_*$ is constant, $m'=2/3$ and the coefficient is
$\rho'(\rho'-1)<0$. At each integer crossing $V_1=h$,
$\mathcal P=\mu((h-1)t-L_1)$. By \eqref{VQ:pushi:crossing}
this is positive at the first and last crossing. Concavity
gives positivity at every intermediate crossing. A single
crossing is covered by its own test.

We have therefore proved \eqref{VQ:pushi:endpoint} at every
crossing. Between consecutive crossings or endpoints,
$\lceil V_1\rceil-1$ is constant on the interval open at
the left and closed at the right. This constant is at least
the value at the left endpoint. Since $t>0$, the affine
difference in \eqref{VQ:pushi:endpoint} with that constant
is positive throughout. This also covers a piece with no
integer crossing. Thus we can take
\[
 k=\max\{1,\lfloor L_1/t\rfloor+1\},\qquad
 L_1/t<k<V_1,\qquad 1\le k\le421 ,
\]
the last bound by $a\le1/2$ and $t>.00119$. Only these
$421$ possible moment orders are needed. They can be included
before the selection. The two pure powers and the order are
chosen from the limiting exponents and are fixed when the
estimates are applied along the subsequence.

For the actual deficit, \eqref{VQ:pushi:root} and
$g\ge C_1+Zd-Q/12-q/4$ imply
\[
 g\ge g_*(u)-Z(d_{\circ}-d),\qquad
 nd\le\mu(u)-n_+(u)(d_{\circ}-d) ,
\]
since $Q+3q=2u+q\le2u+q_*(u)$. By
$n_+>(.5+\rho)Z$ and $k\ge1$,
\[
 \begin{aligned}
 k(g/2-nd)+\rho g&\ge kt+\rho g_*>a\ge A-R,\\
 \rho g-knd&\ge \rho g_*-k\mu>-b\ge A/2-R .
 \end{aligned}
\]
This excludes both remaining branches of \eqref{VQ:pushi:thin}
on the original class of distinct reduced ideals with the
restored prime sum. In particular the extra incidence dyad
internal to Lemma~\ref{VQ:pushi:count} requires no reselection
of the first moment. The long range is excluded, proving
$d>d_i^*$ in every visited interval.

\paragraph{Finite verification and total decrease.}
Here are details for reproducing the two tables with rational
operations. All terminating decimals denote exact rational
numbers. For each case start with $T_0=0$. For
$i=0,\ldots,699$ in order, calculate $l_i$, $m_i'$, $d_i^*$
and $G_i$. Use the two floors in the stated order in case 2.
Write $l=l_i$, $d_\circ=d_i^*$. Substitute first in
$H_+,V_0,J,C_1,Z,M_0,N$, then in
$c_0,W_0,E,u_0,u_1,u_2,u_3$. Check
\eqref{VQ:pushi:lengths}, \eqref{VQ:pushi:shorttests},
\eqref{VQ:pushi:longtests} and $l-G_i-4X>.002$.
At the distinct points $u_0,u_1,\min(u_2,u_3),u_3$ in
increasing order compute
$q_*,a,b,n_+,\mu,g_*,t,L_1,R_1,V_1$ and check
\eqref{VQ:pushi:ends}, \eqref{VQ:pushi:endpoint}. For each consecutive
pair test the increase of $V_1$ and, when $h_-\le h_+$,
use the two weighted averages in \eqref{VQ:pushi:crossing}.
Then set $T_{i+1}=T_i+2(\Delta-2X)d_i^*$.
For example the following lower bounds hold over both cases.
\[
 \begin{array}{c|c}
 \text{quantity}&\text{strict lower bound}\\\hline
 l/2-(11/8)(G_i+10X)-Nd_\circ &.0000074\\
 R_{\min}-g_{\max}-\mu&.085\\
 t&.00130\\
 b-\mu&.00960\\
 (\lceil V_1\rceil-1)t-L_1\ \text{at endpoints}&.000357\\
 (h-1)t-L_1\ \text{at the tested crossings}&.000175
 \end{array}
\]
The resulting totals are
\[
 \begin{array}{c|cc}
 \text{case}&T_{700}&C\\ \hline
 1&1526163645321/2500000000000000=.0006104654581284&.0006101\\
 2&743961274143/1250000000000000=.0005951690193144&.000590
 \end{array}
\]
In the last interval the stopping height omits less than
$x$ at the lower end. This is included in the allowance
$2X$ per interval since the step spacing is $x$ and
the loss of length at either endpoint is at most $x$.
The argument of \eqref{VQ:pushi:retbudget} with $i=700$
now gives
\[
               -3x\le G\le C+.04x-T_{700}<-3x .
\]
This contradiction proves the bound.

For the neighborhood assertion fix the prime length $x$ and the number of factors. If a
given positive exponent loss admitted no neighborhood and finite
test order as stated, for every integer $k$ one could take a
counterexample at arbitrarily large $U$, with lengths within
$1/k$ and derivative bounds through order $k$ on the fixed
annuli. Choosing $U$ increasing along this sequence gives the
prescribed limiting lengths and bounded seminorms of every
fixed order, contradicting the bound just proved.
\end{proof}

\section{The first quadratic comparison}
\label{VQ:pushc:section}

In this section we combine the ordinary and inverse moment bounds
to obtain a common zero-free half-plane over number fields. The
starred parameters and $B^{(1)}$ in this section refer to
the new comparison. We use the notation of
Sections~\ref{mark20}, \ref{exactsection20} and
\ref{sec:v4strict}.

\begin{theorem}\leavevmode\label{VQ:pushc:main}
\resultmark{Theorem}{The first quadratic bound}
Assume the results in~\ref{hyp:v4}. Let $e_*$ be the unique positive
root of
\begin{equation}\label{VQ:pushc:poly}
 P(e)=10512681-209836169081e-8194867870750e^2 .
\end{equation}
Put $B^{(1)}=2797/3300-e_*$. Then
\begin{equation}\label{VQ:pushc:bound}
 \begin{gathered}
 e_*>\frac1{20000},\qquad B^{(1)}<\frac{559367}{660000},\\
 .847525755746344336835814<B^{(1)}
       <.847525755746344336835815 .
 \end{gathered}
\end{equation}
The number $B^{(1)}$ has degree two over $\mathbb Q$.
For every unitary Hecke character $\psi$ of every number field,
\[
 \beta_\psi=\sup\{\Re\rho:L(\rho,\psi)=0,\ 0<\Re\rho<1\}\le B^{(1)}.
\]
In fact there is an absolute $\varepsilon_*>0$ such that
$\beta_\psi\le B^{(1)}-\varepsilon_*$ for all these characters.
\end{theorem}

We first prove the bound with $B^{(1)}$. Proposition~\ref{VQ:pushc:scope}
specifies the optimization problem in which this boundary occurs. The last
part uses the additional factor in the ordinary moment estimate
and the periodicity assertion of Lemma~\ref{v4rig:periodic}.

\subsection{Range of the initial estimates}

In this subsection we check the ranges of the estimates before and
after reflection. We keep the terms depending on the radical of the
fixed multiplier in the reflected moment.\label{VQ:pushc:range}

Set
\[
 \begin{gathered}
 x_c=14/25,\qquad P_0=102/275,\qquad Y_0=38/275,\\
 \alpha=113/204,\qquad L_*=79/68=3\alpha-1/2,\qquad T_*=3-2L_*,\\
 B(e)=2797/3300-e,\qquad \nu=2e,\qquad \ell=11e/2,\\
 Y=Y_0+2e,\quad p'=P_0+10e,\quad
 D'=173/275+12e,\quad X'=237/275+20e .
 \end{gathered}
\]
Here $Y$ denotes the exponent $y'$ in \eqref{v4ref:scales}.
Thus the norm scale of the first column before extraction is
$Z^Y$. Write $K_0=J\kappa$ for the initial total length of the
external marks. We will use
\begin{equation}\label{VQ:pushc:box}
 .000080\le\nu\le.000102,\qquad
 .13826\le K_0<Y,\qquad J\in\mathbb Z_{\ge1},\qquad
 0<\kappa\le10^{-11}.
\end{equation}
The numerical estimates will also be used with $K_0=Y$.
The upper end of the range of $\nu$ in \eqref{v4ref:scales} is
$.000090$. We verify the extension of the estimates used here.

\paragraph{The comparison before reflection.}
At $x_c$ the first two bounds of the initial comparison equal
$B(e)=11/12-Y/2$, and
\[
 D'/3+(X'-Y)/12=.27+\ell .
\]
Use subscripts $-$ and $+$ for the values of the increasing
lengths at the two endpoints of the interval for $\nu$.
Direct substitution gives
\[
 \begin{gathered}
 Y_+=.138284-1/5500000,\qquad
 B(e)-b_{\min}=1/14000-\nu/2\ge143/7000000,\\
 D'<.630,\quad v'=2(x_c+Y)-1<.397,\quad Y+v'<.54,\quad
 2Y+2\cdot10^{-5}<P_0,\\
 \nu<1/7000,\qquad 23(.855-B(e))<.18 .
 \end{gathered}
\]
In particular the length bounds of \eqref{v4ref:scales},
\eqref{v4tail:initial} and \eqref{v4tail:kernel} persist.
In the proof of Proposition~\ref{v4high:comparison} the local
majorants are valid down to $b_{\min}$ in \eqref{v4high:boundary}.
For the nonprincipal frequencies the coefficient of the displaced
norm line in \eqref{v4high:power} is $Y$. The length of the twisting parameter there
is bounded by $1-x_c+\eta$, so the errors from shifting the lines of integration remain
$O(\eta)$ uniformly for these $Y$. With $h_c=1-x_c=11/25$,
the three limiting arguments of $C_{x_c}$ in the estimates for
\eqref{v4high:nonprincipalbound} are
\[
 11/12-Y/2,\qquad 5/6+h_c/12-Y/2,\qquad
 11/20+5h_c/6-Y/2 .
\]
Each is at most $B(e)$. For the principal frequency the
savings in \eqref{v4high:saving} use only the strict inequalities
$\Delta=\beta_\psi-B(e)>0$, $Y>K_0$, $1-x_c>0$ and $\kappa>0$.
Indeed the auxiliary displacement may be chosen smaller than
\[
 \min\{\Delta/4,\ (Y-K_0)/(40(2-x_c)),\ (1-x_c)/1200,\ \kappa/80\}.
\]
This gives the same two principal residues and the same
replacement of the projected Euler product as in
Section~\ref{v4high:principal}. By the first display above,
the half-plane of nonvanishing of the numerator in
Lemma~\ref{ex:06:mellin} contains $\Re s\ge B(e)$.
Thus \eqref{v4high:main} and the Mellin inversion giving
\eqref{v4high:force} apply in \eqref{VQ:pushc:box}.

\paragraph{The reflected estimates.}
Use the marked line of \eqref{v4tail:cases}.
Proposition~\ref{prop:v4prelim}, proved from the unmarked
comparison, supplies the preliminary bound $171/200$ for both
families, for the sixth power in \eqref{v4ref:zeta}, and for
all finite twists needed below, including those of
$\overline{\Phi_b}$. We use the sharper fourth moment on the
whole interval. Thus the additional requirements for
$\nu>.000082$ hold throughout.
The initial short estimate uses $Y+v'<.54$.
Lemma~\ref{v4tail:cut} still applies since
\[
 D'-.54<.090,\qquad 1.08-v'>.683,\qquad 2Y<.54-.12 .
\]
In the reduction of Proposition~\ref{v4tail:reduction}
the remaining local signs are independent of $Y$.
In particular $p'=5Y-.32$ and
$p'-2Y-(D'-.54)/2=.05$. The exceptional count with
the upper bound $.355$ gives
\[
 D'/4+.105(Y+X')<.262544 .
\]
For the sharp fourth moment in \eqref{v4tail:sharp} the
length of the twisting parameter may be enlarged to $\max(p,p'-2[k]-Q)$.
With $b$ the retained ordinary length and $K$ its remaining
prime length, the two copies of each factor have total length
\[
 2(b-K)+2K=2b\le2Y-2[k]<p'-2[k].
\]
This verifies the length hypothesis of \eqref{v4shift:product}
including the radical length $Q$ of the fixed shift.
The additional exponent after taking the fourth root is bounded by
\[
 H_*=\frac{(2Y+2K_0-p'+6\kappa)_+}{16}
 \le \frac{.32-Y+6\kappa}{16}<.01136 .
\]
The increment $(\max(p,p'-2[k]-Q)-p)/4$ is allowed by
$E_j-(T+2k+Q_\p)/4\le0$, $j=1,2$, in Lemma~\ref{v4tail:ledger}.

Let $A_0$ be affine through $(0,481/882)$ and $(.4,11/42)$,
and $B_0(q)=.32+.36(1/12+(25/24)(.5-q))$. Majorants for
\eqref{v4tail:sharp} and \eqref{v4tail:short}, respectively,
are
\[
 \begin{aligned}
 R_1(q)={}&A_0(q)p'_++qX'_+/2+.02(6A_0(q)-2.145)_+\\
    &+(1-q/.4)(D'_+-.54)/3+(4Y_+-p'_-+6\cdot10^{-11})/16,\\
 R_2(q)={}&Y_+/4+B_0(q)p'_++ .244qX'_+
                  +.02(6B_0(q)-2.145)_+\\
    &+.5625(.4-q)_+(D'_+-.54).
 \end{aligned}
\]
Substitution at the indicated endpoints gives
\[
 \begin{array}{c|rrrr}
 q&0&.26&.4&.5\\ \hline
 R_1(q)&<.266362&<.268556&&\\
 R_2(q)&&<.269698&<.266309&<.269834
 \end{array}
\]
and convexity gives the strict bound $.27$ between them.
These estimates use separate endpoints for the correction in
$R_1$. Using $(.32-Y+6\kappa)/16$ together with the other terms
at $\nu_+$ gives the sharper bounds $.266355,.268549$ since
$5A_0(q)+5q+2(1-q/.4)-1/16>0$ at $0,.26$.
For the last term of \eqref{v4tail:split}, the moment
exponents of \eqref{v4tail:moments} give \eqref{v4tail:long}
with unchanged local coefficients and constant $.27+\ell$.
This proves the requisite extension of
Corollary~\ref{v4tail:conclusion}. In particular the selection
of Lemma~\ref{v4marks:select} applies. After the preceding
exclusions its proof uses the individual length inequalities,
the two long factors and the local signs, with no further
restriction at the old upper endpoint.

\subsection{Counting the reduced twists}

In this subsection we pass from the lower bound for the marked
integral to a count of distinct sixth-power-free parameters. We
keep track of the lengths of both inverse sums.\label{VQ:pushc:counting}

First work over $\mathbb K\supset\mu_{12}$. The finite-order
assertion in~\ref{hyp:v4} also covers global norm twists of
finite-order characters by translation in the imaginary direction.
Otherwise remove the global norm twist, include all required primes
in the finite set before choosing generators and tests, and use
the orientation of Lemma~\ref{v4norm:orientation}.
At a complex place the angular
entry of $\Lambda$ is $\pm1$. One of $\psi,\bar\psi$ therefore
has $\mathbf m(\bar\Lambda\bar G_{\rm fin}\psi)\ne0$ after this
choice. Conjugation and norm twists preserve the supremum of
the real parts.

For fixed parameters in \eqref{VQ:pushc:box} choose the original
norm tests and $J$ nonnegative smooth weights for the prime sums with compact
supports in pairwise disjoint subintervals of $(1,2)$, each of
integral one for $dt/t$, as in \eqref{v4ref:raw} and
\eqref{v4ref:marks}. If $\Delta>0$, choose
\[
 0<\omega<\min\{\Delta/2,\ (Y-K_0)/40,\ (1-x_c)/1200,\ \kappa/80\}.
\]
By \eqref{v4high:force} we obtain on a sequence
\[
 \big|Z^{Y/2} I^\dagger_{\mathcal P}\big|
         \ge Z^{.27+\Delta/2}.
\]
Apply Lemma~\ref{v4marks:select} with $\epsilon_0=\Delta/2$.
We record the inequalities used from this point.

Write $p$ for the length of the twisting parameter, $j$ for its count exponent at
each fixed $R$, $b_{\rm o}$ for the retained first length,
and $m,r_1,r_2$ for the second column lengths, with
$i=m+r_1+r_2$, $p\le r_1+Q\le r_2+Q$.
All exponents here are to base $Z$. Use brackets for the sum
over the primes of $R$ weighted by $\log_Z q_{\mathfrak p}$
in the limit, with $Q=[Q_{\mathfrak p}]$ as in
\eqref{v4tail:fixed}. The exponent of the sum of $q_R^{-1}$
over the retained sets is $-\rho_R$. With the remaining
notation of \eqref{loss20}, write
\[
 \begin{gathered}
 A=D'-d_0-[w],\quad B=X'+[V]-i,\quad
 \Delta_b=Y-[k]-b_{\rm o},\\
 \eta=p+\lambda_0-Y+[k]-i+d_0,\\
 \delta_A=b_{\rm o}/4-l_A,\qquad
 \delta_v=\tfrac12\{p/6+5(v+Q)/6-j\}-l_v\quad(v=r_1,r_2).
 \end{gathered}
\]
Here $l_A,l_m,l_{r_1},l_{r_2}$ are the limiting logarithms
of the absolute values of the four factors. All losses in
\begin{equation}\label{VQ:pushc:loss}
 \begin{aligned}
 [C_{\mathfrak p}]+2.145G+\lambda_0/12+A/3+B/12
  &+\eta/3+\Delta_b/4+m/6\\
  &+\delta_A+\delta_{r_1}+\delta_{r_2}+\rho_R\le\ell
 \end{aligned}
\end{equation}
are nonnegative. Both inverse deficits occur even if their
lengths coincide.

By \eqref{v4tail:cost},
\[
 \begin{gathered}
 p=p'+[V-k+w]+A-B-\lambda_0+\eta,\qquad
 i-m=X'+[V]-B-m,\\
 Q\le12[C_{\mathfrak p}]\le12\ell,\qquad
 p\ge p'-60\ell,\qquad p+Q\le p'+3\ell,\qquad i-m\ge X'-48\ell.
 \end{gathered}
\]
Indeed $-V+k-w\le60C_{\mathfrak p}$,
$V-k+w+Q_{\mathfrak p}\le3C_{\mathfrak p}$ and
$-V\le48C_{\mathfrak p}$, and the other terms are bounded
by \eqref{VQ:pushc:loss}. Set
\[
 \begin{aligned}
 p_-&=p'_--60\ell_+>.35447,&
 p_+&=p'_++3\ell_+<.37227,\\
 i_-&=X'_--48\ell_+>.84915,&
 j_-&=(p_-+i_-)/6-2\ell_+>.20004 .
 \end{aligned}
\]
Since $l_{r_2}\le r_2/4$ and $2r_2\ge i-m$, we have
\[
 j\ge p/6+5Q/6+r_2/3-2\delta_{r_2}\ge j_-,
 \qquad (6j_--p_+)/5>.16560 .
\]

Denote the two sixth-root lengths of \eqref{v4marks:roots}
by $z_6,\xi_6$. By Lemma~\ref{v4marks:pool},
\[
 \begin{gathered}
 \tau=p-6z_6+[\widehat q]-6\xi_6,\qquad
 j_{\rm red}\ge j-z_6+Q-\rho_R-\xi_6,\\
 p-6z_6\ge(6j-p)/5>.16,\qquad \xi_6\le Q,\qquad z_6\le p_+/6 .
 \end{gathered}
\]
Since $Q\le[\widehat q]\le5Q$, also
\[
 .14<.16-60\ell<\tau\le p_++48\ell<.386,\qquad
 \frac{j_{\rm red}}{\tau}\ge
      \frac{j_--p_+/6-\ell}{.386}>.3,\qquad X'/\tau<7 .
\]

\paragraph{The prime loss and the count after reduction.}
Write $t=\delta_A/\ell\in[0,1]$. By \eqref{v4marks:support}
and \eqref{VQ:pushc:loss},
\begin{equation}\label{VQ:pushc:survive}
 K_0-K\le[k]+\Delta_b\le12(1-t)\ell,\qquad
 K\ge K_m:=.13826-12\ell_+=.134894 .
\end{equation}
For the count and the loss set
\begin{equation}\label{VQ:pushc:cd}
 c(t)=(56/51-t)\ell/p',\qquad
 d_1=2\ell/K_0,\qquad d(t)=6d_1^2(1-t)+d_1t .
\end{equation}
For the best surviving position of
Lemma~\ref{v4marks:common} its deficit per unit length
in the squared prime sum satisfies
\begin{equation}\label{VQ:pushc:dp}
 0\le d_p\le\frac{2t\ell}{K}
       \le\frac{2t\ell}{K_0-12(1-t)\ell}\le d(t) .
\end{equation}
The last majorant is the tangent at $1$ to a concave function.
As $\ell/p'$ increases with $e$ and $K_0\ge.13826$,
\[
 c(t)<.000830(1-t)+.000075t,\qquad
 d(t)<.000099(1-t)+.004058t .
\]
Thus $d_p<1/2$. The lemma supplies a common prime test at
scale $U=Z^{\tau+o(1)}$ with length
$x=\kappa/\tau<10^{-10}$, and squared modulus at least
$U^{(1/2-d_p)x-o(1)}$ for each retained twist. The larger of
the two limiting zero abscissae gives
\[
 \sigma=3/4-\delta/2,\qquad 0\le\delta\le d_p,\qquad
 l_m+l_{r_1}+l_{r_2}\le(1/4-\delta/2)i .
\]
In particular the same $\delta$ is used for both inverse
factors. Their magnitudes had common limiting exponents on the
class before restricting the set of reduced ideals.

Put
\[
 j_0=\alpha+L_*\delta-(1+3\delta)c(t).
\]
We have $\delta<.032$, $(1+3\delta)c(t)<.002$ and
$.55<j_0<.592$. With $T,V,W,k$ the local data of
\eqref{v4tail:local}, Lemma~\ref{v4marks:digit} gives
\[
 E=W+(j_0-1/2)T-k/4+(1/4-\delta/2)V
        +j_0\widehat q_{\mathfrak p}-Q_{\mathfrak p}\le0 .
\]
Indeed the parameter $\widetilde c$ of that lemma is
$(1+3\delta)c(t)$. From \eqref{v4marks:contribution} we have
\[
 .27\le[W]-2.145G-5\lambda_0/12-p/2+j-\rho_R
             +b_{\rm o}/4-t\ell+(1/4-\delta/2)i .
\]
Substitute $j-\rho_R\le j_{\rm red}+z_6-Q+\xi_6$ first.
Then insert $p\le p'+[T]+6G-\lambda_0$,
$b_{\rm o}\le Y-[k]$, $i\le X'+[V]$ from
\eqref{v4tail:lengths}. This gives
\[
 \begin{aligned}
 j_0\tau-j_{\rm red}
 &\le (j_0-1/2)p'+Y/4+(1/4-\delta/2)X'-.27-t\ell+[E]\\
 &\quad +(6(j_0-1/2)-2.145)G-5\lambda_0/12
                             -(6j_0-1)(z_6+\xi_6)\\
 &\le \left(\frac{56+15\delta}{51}-t\right)\ell
                                -(1+3\delta)c(t)p'\\
 &=\delta\ell\left(\frac{15}{51}-3\left(\frac{56}{51}-t\right)\right)
 \le0 .
 \end{aligned}
\]
The second line is nonpositive. The constants in the third
line follow by expansion using
$L_*P_0=(237/275)/2$ and
$(\alpha-1/2)P_0+(38+237)/1100=.27$.
We have proved
\begin{equation}\label{VQ:pushc:count}
 j_{\rm red}/\tau\ge j_0,\qquad
 j_0\ge\alpha-c(t)+\delta ,
\end{equation}
the second inequality following from $3c(t)<L_*-1$.

\subsection{Length sets and their lower endpoints}

In this subsection we bound the ordinary and inverse lengths at the
limiting real part selected above. Increasing the radius of a positive
moment will allow both transfer estimates to be applied.\label{VQ:pushc:lengths}

Retain $U^{j_0+o(1)}$ distinct sixth-power-free ideals in one
unit sector. Use a single character attaining the maximum for the ordinary
coefficients $F$ and their convolution inverse $I$.
In the orientation of Lemma~\ref{v4marks:common} the angular
entries of the two possible characters, at a place where the
chosen entry $l$ of $\mathbf m(\bar\Lambda\bar G_{\rm fin}\psi)$
is nonzero, are $-10l$ and $l_\Lambda+3l$ with
$l_\Lambda=\pm1$. Neither entry equals zero or $l_\Lambda$.
Thus either maximizing choice satisfies the inverse angular
condition, and the prime test can remain in the first family.

Keep the abscissa partition of Lemma~\ref{v4mix:center}
already chosen in Lemma~\ref{v4marks:common}. Its uniform
bounds and the zeros of \eqref{v4mix:rho} persist on the
retained twists, with the same $\sigma,\delta$ as in
\eqref{VQ:pushc:count}. Lemma~\ref{v4mix:moment} gives closed sets
$\Sigma(F),\Sigma(I)\subset[0,11]$
containing zero. For $D=2l$ with $l\in\Sigma(F)$ or $D=l$
with $l\in\Sigma(I)$, and every fixed nonnegative integer $n$,
put $z=nx$. By \eqref{v4mix:lower} the second moment with
$n$ copies of the prime test has lower exponent
\begin{equation}\label{VQ:pushc:lower}
 \begin{aligned}
 j_0+(.5-\delta)D+(.5-d_p)z
 &\ge\alpha-c(t)+(D+z)/2-d_pz+\delta(1-D).
 \end{aligned}
\end{equation}
Within each factor, all twists have the same scale, omitted primes
and test function. Every fixed seminorm of the test function is $U^{o(1)}$. The moment
uses two equal ordinary factors or one inverse factor,
respectively.

At $z=0$, Lemma~\ref{v4shift:base} bounds these moments
by exponents $1$ and $\max\{1,(1+5D)/6\}$. Consequently
\[
 \begin{gathered}
 \Sigma(F)\subset[0,L],\qquad \Sigma(I)\subset[0,2L]\cup[C,11],\\
 L=\frac{1-j_0}{1-2\delta}\le1-\alpha+c(t),\qquad
 C=\frac{3j_0-1/2}{1+3\delta}=L_*-3c(t),\\
 2L<.89382,\qquad C>1.15927 .
 \end{gathered}
\]
Here $L_*-3c(t)>2(1-\alpha+c(t))$ proves the bound for $L$.
For the last two decimal inequalities use
$c(t)\le (56/51)\ell_+/p'_+$ before rounding.
With $b=\max\Sigma(F)$, $r=\max(\Sigma(I)\cap[0,2L])$,
we have $b+r\le3L<10$. Lemma~\ref{v4mix:gap} now implies
\begin{equation}\label{VQ:pushc:couple}
 \begin{gathered}
 b+r\ge C,\qquad 2b\ge2(C-2L),\quad r\ge C-L,\qquad
 .52<D<.894\quad (D=2b,\ r),\\
 s_F^{\rm act}=1-2b,\qquad s_I^{\rm act}=1-r,\qquad
 s_F^{\rm act}+2s_I^{\rm act}\le T_*+6c(t).
 \end{gathered}
\end{equation}

\paragraph{Retaining the prime loss in the short product test.}
Write $s=1-D$ for either endpoint. If $s\le.2130$, set
$z=x\lfloor s/(2x)\rfloor$. Then
$D+z<1$, $D+2z-1+6x\ge4x$ and $z<.107$.
The preliminary bound $171/200$ permits
Lemma~\ref{v4shift:products} with trivial fixed shift.
By \eqref{v4shift:product} and \eqref{VQ:pushc:lower},
\[
 \alpha-c(t)+(D+z)/2-d_pz\le1+(D+2z-1+6x)/4 .
\]
Before using the affine upper bound for $d_p$, keep
$2t\ell\ge K_m d_p$ from \eqref{VQ:pushc:survive} and
\eqref{VQ:pushc:dp}. Cancelling $z/2$
gives
\begin{equation}\label{VQ:pushc:small}
 \begin{aligned}
 s&\ge4\alpha-2-4c(0)-6x+4t\ell/p'-.428d_p\\
  &\ge4\alpha-2-4(56/51)\ell_+/p'_+-6\cdot10^{-10}
                      +2(K_m/p'_+-.214)d_p\\
  &>.212369+.298d_p .
 \end{aligned}
\end{equation}
Indeed the constant exceeds $.21236926$ and the coefficient
exceeds $.29837$. This extra term will be used only for the
ordinary endpoint.

\paragraph{Two increases of the height.}
A transfer estimate at scale $U'=U^H$, $H\ge1$, with
$s'=1-D/H$, $x'=x/H$, $\gamma'$ and prime length $z'=nx'$
has upper exponent in base $U$
\begin{equation}\label{VQ:pushc:height}
 \begin{aligned}
 H\{\alpha-\gamma'+(D/H+z')/2\}
 &=\alpha+(D+z)/2-g_H,\\
 z&=Hz',\qquad g_H=\gamma'-(H-1)(\alpha-\gamma').
 \end{aligned}
\end{equation}
In fact $G'=s'/4-11/204+\gamma'$ gives
$3/4+(D/H)/4+z'/2-G'=\alpha-\gamma'+(D/H+z')/2$.
Apply \eqref{VQ:pushc:lower} on the selected twists and enlarge
the positive moment to the full sum up to $U'$. The original
lengths divided by $H$ are the limiting lengths at this scale,
$0<x'\le10^{-10}$, the ideals of omitted primes have polynomial norm and the
seminorms remain subpower. In each application choose the
integer $n$ at the limiting lengths and keep it fixed. The
neighborhood version of the upper bound with any prescribed
positive loss suffices. Since $D<1$, it is enough to have
$g_H>c(t)+d_p z$.

If $s=s_F^{\rm act}\le.2125$, then \eqref{VQ:pushc:small} implies
$d_p<.000440$. Use
\[
 H=\frac{1-s}{.7875}<1.000167,\qquad
 s'=.2125,\qquad\gamma'=.001115,\qquad a_0=.011020,
\]
and take
\[
 z'=x'\left\lfloor
          \frac{s'+11/102-.000001-2a_0-2\gamma'}{x'}
                  \right\rfloor .
\]
These parameters are allowed by Lemma~\ref{VQ:pushf:main} and also
by line~5 of Lemma~\ref{lem:newordinary}, since
$s'+4\gamma'=.21696$. We have
\[
 0<z<.297,\qquad g_H>.00102,\qquad
 c(t)+d_p z<.000830+.297\cdot.000440<.000961 .
\]
This excludes the stated ordinary interval.

If $s=s_I^{\rm act}\le.2130$, take
\[
 H=\frac{1-s}{.787}<1.000802,\qquad s'=.2130,\qquad
 \gamma'=.002,\qquad a_0=x'\lfloor .009/x'\rfloor,
\]
\[
 z'=x'\left\lfloor
          \frac{s'+11/102-.00001-2\gamma'}{x'}
                  \right\rfloor-2a_0 .
\]
Here use Lemma~\ref{lem:inverse20}, whose upper bound at $.2130$
is $.003495$. The length transferred initially in this application is at most
$.009$. We obtain
\[
 \begin{gathered}
 0<z\le H(.2130+11/102-.00001-.004-.018+4x')<.300,\qquad
 g_H>.00155,\\
 c(t)+.300d_p\le c(t)+.300d(t)<.00130 .
 \end{gathered}
\]
The last bound follows at $t=0,1$ from the affine upper
bounds after \eqref{VQ:pushc:dp}. This also contradicts
\eqref{VQ:pushc:lower}. Hence on the whole
range \eqref{VQ:pushc:box} we have proved
\begin{equation}\label{VQ:pushc:starts}
                 s_F^{\rm act}>.2125,\qquad s_I^{\rm act}>.2130 .
\end{equation}

\subsection{The contact and the all-height bound}\label{VQ:pushc:contact}

In this subsection we determine the point of equality in the
limiting comparison and derive the all-height bound. For the
remaining ordinary and inverse intervals we use
Lemmas~\ref{VQ:pushf:main} and \ref{VQ:pushi:main}.
The last column gives the length correction $k_i$ after the
largest permitted initial transfer.
\[
 \begin{array}{c|ccc}
 i&\Gamma_i&\Xi_i& k_i\\ \hline
 F&.001288&.229385&11/102-.024001\\
 I&.001296&.231520&11/102-.024010
 \end{array}
\]
The largest initial length in either estimate is $.012$.
The two parameters on each side satisfy
$\gamma\le\Gamma_i,\ s+4\gamma\le\Xi_i$.
With $G=s/4-11/204+\gamma$, the unrounded prime length
and upper exponent are
\[
 z=s+k_i-2\gamma,\qquad
 3/4+D/4+z/2-G=\alpha+(D+z)/2-\gamma .
\]
For a test at an actual endpoint, with its prescribed rounded
length $z$, comparison with \eqref{VQ:pushc:lower} thus requires
\begin{equation}\label{VQ:pushc:necessary}
              \gamma\le c(t)+d_p z-\delta(1-D).
\end{equation}
We will violate this inequality on intervals whose two
right endpoints, weighted by $1,2$, reach the upper bound
in \eqref{VQ:pushc:couple}.

\paragraph{The two sloping constraints.}
Write
\[
 A_i=\Xi_i/4,\qquad D_*(d)=1/4+3d/2,\qquad
 S_i(c,d)=\frac{A_i(1+2d)-c-dk_i}{D_*(d)} .
\]
Simultaneous equality $\gamma=A_i-s/4=c+d(s+k_i-2\gamma)$
gives
\[
 s=S_i(c,d),\qquad
 \gamma=\frac{c+d(\Xi_i+k_i)}{1+6d},\qquad
 z=\frac{\Xi_i+k_i-6c}{1+6d}.
\]
At $t=1$ and formally $K_0=Y$ put
\[
 c_1=\frac{55e}{102p'},\qquad d_1=\frac{11e}{Y},\qquad
 E(e)=S_F(c_1,d_1)+2S_I(c_1,d_1)-T_*-6c_1 .
\]
Multiplication by the common denominator gives
\begin{equation}\label{VQ:pushc:identity}
 \begin{aligned}
 p'Y D_*(d_1)E(e)
 &=p'\{(A_F+2A_I)(Y+22e)-11e(k_F+2k_I)\}\\
 &\quad-3(55e/102)Y\\
 &\quad-\{T_*p'+6(55e/102)\}(Y/4+33e/2)\\
 &=P(e)/51425000000 .
 \end{aligned}
\end{equation}
The polynomial \eqref{VQ:pushc:poly} is strictly decreasing
on $[0,\infty)$,
$P(1/20000)=616602037/1600000>0$ and $P(e)\to-\infty$.
The positive root satisfies
\begin{equation}\label{VQ:pushc:interval}
 .000050001829413238921761302196<e_*<
 .000050001829413238921761302197 ,
\end{equation}
by direct substitution with signs $+,-$.
This proves \eqref{VQ:pushc:bound}. We have
\[
 \operatorname{disc}(P)=44375817981639396307561\equiv8\bmod29 .
\]
Since
$8^{14}\equiv-1\bmod29$, $P$ is irreducible over $\mathbb Q$.

\paragraph{The endpoints at contact.}
Evaluate $c_1,d_1$ at $e=e_*$ and write the results as
$c_*,d_*$. Put
\[
 s_i^*=S_i(c_*,d_*),\qquad
 \gamma_i^*=A_i-s_i^*/4,\qquad
 z_i^*=s_i^*+k_i-2\gamma_i^* .
\]
Then
\begin{equation}\label{VQ:pushc:equalities}
 \gamma_i^*=c_*+d_*z_i^*,\qquad
 s_F^*+2s_I^*=T_*+6c_* .
\end{equation}
For the numerical checks one can use
$\partial_c S_i=-1/D_*(d)$ and
$\partial_d S_i=-z/D_*(d)$, where $z$ in the formula above
is positive on the enclosing interval. Both $c_1,d_1$
increase with $e$. Substitution at the two rational endpoints
of \eqref{VQ:pushc:interval} yields the following open intervals.
\[
 \setlength{\arraycolsep}{1.5pt}
 \begin{array}{c|ccc}
 i&s_i^*&\gamma_i^*&z_i^*\\ \hline
 F&(.224234073,.224234074)&(.001287731,.001287732)
       &(.305500747,.305500748)\\
 I&(.226336036,.226336037)&(.001295990,.001295991)
       &(.307577192,.307577193)
 \end{array}
\]
In particular both savings are below their upper bounds by more than
$9\cdot10^{-9}$, so neither constant upper bound has altered
\eqref{VQ:pushc:identity}.

\paragraph{Interpolation over the loss in the ordinary factors.}
For now use $e=e_*$ and $K_0=Y$. Define
\[
 \begin{gathered}
 u=1-t,\qquad \rho=\ell/p',\qquad
 \lambda=11\rho/20,\qquad \omega_1=d_*(1-6d_*),\\
 s_i(t)=s_i^*+4\lambda u,\qquad
 \gamma_i(t)=\gamma_i^*-\lambda u,\qquad
 z_i(t)=s_i(t)+k_i-2\gamma_i(t)=z_i^*+6\lambda u .
 \end{gathered}
\]
We have $\lambda<.00040725$, $.6\rho>.0004442$ and
\[
 s_i(t)+4\gamma_i(t)=\Xi_i,\qquad
 .00088<\gamma_i(t)\le\gamma_i^*<\Gamma_i .
\]
For the same $\gamma_i(t)$, decreasing $s$ preserves the
constraints and decreases the required length. At the lower
ends in \eqref{VQ:pushc:starts} these lengths are still positive.

Let $M_i(t)=\gamma_i(t)-c(t)-d(t)z_i(t)$.
Here $c(t)=c_*+\rho u$, $d(t)=d_*-\omega_1u$, so
\begin{equation}\label{VQ:pushc:margins}
 \begin{aligned}
 M_i(t)
   &=u\{\omega_1z_i^*-\rho-(1+6d_*)\lambda\}
                                  +6\omega_1\lambda u^2,\\
 s_F(t)+2s_I(t)-T_*-6c(t)&=(12\lambda-6\rho)u=.6\rho u .
 \end{aligned}
\end{equation}
Both linear coefficients of the first line are positive.
Indeed $z_i^*>.30$ and throughout \eqref{VQ:pushc:box},
including the limiting $K_0=Y$,
\[
 2p'\cdot.30(1-6d_1)-K_0(1.55+3.30d_1)>.00117 .
\]
Use $p'_-,Y_+,2\ell_+/.13826$ in place of $p',K_0,d_1$
for a lower bound. At contact multiply the left hand side by
$\rho/K_0$ to obtain a lower bound for the linear coefficient.
More precisely,
\[
 \begin{array}{c|cc}
 i&M_i(0)&-M_i'(1)\\ \hline
 F&>.0000382&>.0000287\\
 I&>.0000462&>.0000367
 \end{array}
\]
by \eqref{VQ:pushc:interval}. For example, use its lower endpoint
in $d_*(1-6d_*)$ and in the positive product
$6\omega_1\lambda$, and its upper endpoint in $z_i^*$,
$\rho$ and $(1+6d_*)\lambda$. All three margins in
\eqref{VQ:pushc:margins} vanish only at $t=1$.

\paragraph{Finite choices before the scale limit.}
Fix $e<e_*$ sufficiently close to $e_*$. Keep
$s_i(t),\gamma_i(t),z_i(t)$ and $\lambda$ at the values
just defined. Choose $.13826\le K_0<Y$ sufficiently close
to $Y$ that $11e/K_0<d_*$. This is possible since
$11e/(Y_0+2e)$ is strictly increasing. The two endpoint
values of each of $c(t),d(t)$ in \eqref{VQ:pushc:cd} have
strictly decreased. Thus both $M_i$ and the coupling margin,
now evaluated with the new $c,d$, have strictly positive minima.
Choose $J$ sufficiently large and fix $\kappa=K_0/J$ with
\[
       0<\kappa\le10^{-11},\qquad
       4d(t)\kappa/.14<M_i(t)\quad (i=F,I,\ 0\le t\le1).
\]
Only now choose the weights with disjoint supports and apply the initial
comparison if $\Delta>0$. All these choices precede
$Z\to\infty$. The reduction gives \eqref{VQ:pushc:couple} and
\eqref{VQ:pushc:starts}, with $x=\kappa/\tau<\kappa/.14$.

Suppose $s=s_i^{\rm act}\le s_i(t)$ on one side.
Take $\gamma=\gamma_i(t)$. For the ordinary pair in
Lemma~\ref{VQ:pushf:main} use $a_0=.012$ and
\[
 z=x\left\lfloor\frac{s+11/102-2\gamma-.000001-.024}{x}
              \right\rfloor .
\]
For the single inverse in Lemma~\ref{VQ:pushi:main} use
$a_0=x\lfloor .012/x\rfloor$ and
\[
 z=x\left\lfloor\frac{s+11/102-2\gamma-.000010}{x}
              \right\rfloor-2a_0 .
\]
In each case $0<z\le z_i(t)+4x$ and $2z<1-s$ by the
endpoint bounds. Take $n=z/x$ from the limiting lengths in
\eqref{VQ:pushc:lower}. For these fixed choices,
\[
 \gamma_i(t)>c(t)+d(t)(z_i(t)+4x)\ge c(t)+d_pz.
\]
This contradicts \eqref{VQ:pushc:necessary}. It suffices to use
the estimates on a neighborhood of the limiting parameters
for a fixed loss smaller than the strict margin. No integer
part is taken at varying lengths along the sequence.
Consequently
\[
 s_F^{\rm act}+2s_I^{\rm act}>s_F(t)+2s_I(t)>T_*+6c(t),
\]
contrary to \eqref{VQ:pushc:couple}. We have proved
$\beta_\psi\le B(e)$ over every field containing $\mu_{12}$.

\paragraph{Descent.}
For a field $F$ let $\mathbb K=F(\mu_{12})$ and
$\mathcal G=\operatorname{Gal}(\mathbb K/F)$. This group is
abelian. Up to the finitely many omitted Euler factors,
\[
 L_{\mathbb K}(s,\psi\circ N_{\mathbb K/F})
     =\prod_{\theta\in\widehat{\mathcal G}} L_F(s,\psi\theta).
\]
At an unramified prime with Frobenius of order $f$, the
denominators on the right multiply to
$(1-X^f)^{|\mathcal G|/f}$ with
$X=\psi(\mathfrak p)q_{\mathfrak p}^{-s}$. These are the
local factors on the left. Continue into the open strip,
where all functions are holomorphic and the omitted factors
are regular and nonzero. The trivial $\theta$ shows that
every zero under consideration persists over $\mathbb K$.
This proves the bound $B(e)$ for every field. Letting
$e\uparrow e_*$ gives $B^{(1)}$, with no required uniformity
in the fixed number of marks.

\subsection{Optimum of the unrounded comparison}

In this subsection we determine the optimum of the continuous
comparison. We allow the two moment estimates to be chosen
independently and omit the rounding errors.

\begin{proposition}\leavevmode\label{VQ:pushc:scope}
\resultmark{Proposition}{Range of the first quadratic comparison}
Consider the following continuous comparison, with separate
thresholds for the ordinary and inverse length sets.
For an original cutoff $x_c$ and exponent $Y$ put
\[
 B_1=\frac{83}{60}-\frac56 x_c-\frac Y2,\qquad
 B_2=\frac{11}{12}-\frac Y2,\qquad
 B_3=2x_c+\frac94Y-\frac7{12}.
\]
For the proposed bound $B$ require
\[
 \begin{gathered}
 1/2<x_c<1,\quad 0<Y\le1/2,\quad 0<K_0\le Y,\qquad B_1,B_2\le B,\\
 \ell=B_3-B,\qquad 0\le2\ell/K_0\le1/2,\qquad
 p=3x_c+5Y-2,\quad X=8x_c+10Y-5 .
 \end{gathered}
\]
Use the count, prime loss and length comparisons just given,
retaining the two fixed shifts $.000001$ and $.000010$
and setting all rounding errors and tolerances to zero. The
thresholds may depend on the deficits and use different
tests on successive subintervals. Allow the estimates of
Lemmas~\ref{VQ:pushf:main} and \ref{VQ:pushi:main}, all the estimates in
Lemmas~\ref{lem:ordinaryplus20}, \ref{lem:inverse20},
\ref{lem:newordinary} and \ref{lem:newinverse}, and the base
and short product tests of Lemma~\ref{lem:count20}. Allow
enlargement of positive moments to $U^H$ for any $H\ge1$.
Combine the two endpoint exclusions only by $b+r\ge C$.

Require the case $t=1,\delta=0$ with equal inverse lengths
$X/2$, equal deficit per unit marked length and no other
losses, using
\[
 j=1/6+X/(6p),\qquad c=\alpha-j,\qquad d=2\ell/K_0
\]
in base $Z^p$. Then the supremum of $2797/3300-B$ is $e_*$.
\end{proposition}

\begin{proof}
The tests just proved suffice for $e<e_*$ sufficiently
close to $e_*$. At the lower end use $z=s/2$ for the short
product and the same two enlarged heights in \eqref{VQ:pushc:height}.
Their length bounds remain valid without rounding, and
the strict margins persist. This proves the lower bound for
the supremum.

For the upper bound we treat all formulas as scalar
inequalities on the stated box. Let $e=2797/3300-B\ge e_*$
and set
\[
 w=Y-Y_0-2e,\qquad u=x_c-14/25+3w/5 .
\]
Thus $B_2-B=-w/2$ and $B_1-B=-5u/6$, so $w,u\ge0$.
Expansion gives
\begin{equation}\label{VQ:pushc:variation}
 \begin{aligned}
 \ell&=11e/2+21w/20+2u,\\
 p&=P_0+10e+16w/5+3u,\\
 X&=237/275+20e+26w/5+8u .
 \end{aligned}
\end{equation}

\paragraph{The required case.}
Set the fixed prime sets and sixth roots trivial, take
$m=G=\lambda_0=0$, and place the full loss $\ell$ on the
marks. This is compatible with $\ell\le K_0/4$.
Since $X-2p=2x_c-1>0$, each inverse length is $X/2>p$.
For each factor the second moment in \eqref{v4tail:moments}
and the pointwise bound meet when
\[
 \frac12\left(\frac p6+\frac{5X}{12}-pj\right)=\frac X8,
       \qquad j=\frac16+\frac{X}{6p}>\frac12 .
\]
Substituting these scalar data gives the identity
\[
 -p/2+pj+Y/4-\ell+X/4
   =-p/3+Y/4+5X/12-\ell=B-5/6+x_c/3+Y/2 .
\]
The coupling constant is $C=3j-1/2=L_*-3c$. To contradict
$b+r\ge C$ by separate exclusions the limiting thresholds
must satisfy
\begin{equation}\label{VQ:pushc:needcouple}
                   s_F+2s_I\ge T_*+6c .
\end{equation}
For a transfer test capable of excluding an endpoint $s$
one needs, in the closure of the inequalities,
\[
 \gamma\ge c+dz,\qquad z\ge s+k_i-2\gamma.
\]
This follows by comparing the two moment exponents at
$\delta=0$. Each admissible estimate shortens the product by no more
than the selected maximum on its side. At an enlarged
height first use its divided prime length $z'$ and
$s'=1-(1-s)/H\ge s$. By \eqref{VQ:pushc:height} the required
inequality is
\[
 \gamma\ge c+dHz'+(H-1)(\alpha-\gamma)\ge c+dz' .
\]
Thus an upper bound on $s'$ also bounds $s$.

\paragraph{Change of the count and the loss.}
Substituting \eqref{VQ:pushc:variation} into the formulas
for $j,d$ gives
\[
 pc=55e/102+19w/51-35u/204,\qquad
 Yd\ge11e+21w/10+4u .
\]
Subtract the values at $e_*,w=u=0,K_0=Y$ and write
$\Delta c=c-c_*$, $\Delta d=d-d_*$. We obtain
\[
 \begin{aligned}
 p\Delta c&=(55/102-10c_*)(e-e_*)\\
           &\quad+(19/51-16c_*/5)w-(35/204+3c_*)u,\\
 Y\Delta d&\ge(11-2d_*)(e-e_*)+(21/10-d_*)w+4u .
 \end{aligned}
\]
By $c_*<.000075$, $d_*<.004058$ we have
$p\Delta c\ge-.172u$, $Y\Delta d\ge4u$, and
\[
 p-(51/19)Y=(88/19)e+(49/95)w+3u\ge0 .
\]
It follows that
\begin{equation}\label{VQ:pushc:direction}
 \Delta d\ge0,\qquad \Delta c+.02\Delta d\ge0 ,
\end{equation}
the second inequality being strict if $e>e_*$, since
$.08\cdot51/19>.172$.

\paragraph{Upper bounds for the transfer parameters.}
Consider a transfer estimate with length correction $k$ and
any upper bound $\gamma\le A-B' s$, $0\le B'\le1/4$.
Put $D_{B'}=B'(1+2d)+d$ and
\[
 \begin{aligned}
 L_{\rm m}
   &=(1+2d_*)\{A-B's_i^*-\gamma_i^*\}-d_*(k-k_i),\\
 z_{\rm m}&=s_i^*+k-2(A-B's_i^*).
 \end{aligned}
\]
Using $\gamma\ge c+d(s+k-2\gamma)$ and then
\eqref{VQ:pushc:equalities}, we get
\begin{equation}\label{VQ:pushc:rival}
 D_{B'}(s-s_i^*)\le L_{\rm m}-\Delta c-z_{\rm m}\Delta d .
\end{equation}
For both selected estimates take $A=\Xi_i/4,\ B'=1/4$.
For the older ordinary estimates the intercept of
$s+4\gamma$ is at most $.22800$ and $a_0\le.011020$.
For the older inverse estimates the corresponding intercept
is at most $.23130$ and $a_0\le.012$. Indeed the variable
upper bound in Lemma~\ref{lem:newinverse} applies only with
$s'\le.23130-4(.00044)=.22954$, whence
$.16666s'-.02629<.012$. In particular the
variable upper bound in Lemma~\ref{lem:inverse20} includes
$\gamma\le(.22988-s)/4$. With the old shifts $.000001$
and $.000010$ respectively, all these bounds satisfy
$L_{\rm m}\le0$ and $z_{\rm m}\ge z_i^*>.30$.
The same holds for any smaller initial transfer.

More generally the argument allows any additional estimate having
an upper bound with $L_{\rm m}\le0$ and $z_{\rm m}>.14$.
Indeed for $s',z'\ge0$ this upper bound and $d\ge d_*$ give
\[
 \begin{aligned}
 \gamma-dz'&\le (1+2d_*)\gamma-d_*(s'+k)\\
 &\le c_*+\{B'(1+2d_*)+d_*\}(s_i^*-s')<.06<\alpha .
 \end{aligned}
\]
Thus the extra term $(H-1)(\alpha-\gamma+dz')$ in the
enlarged comparison is nonnegative for these estimates as well.
For $e>e_*$ we have $0<D_{B'}\le1$ and
$z_{\rm m}/(1+6D_{B'})>.02$. Hence \eqref{VQ:pushc:direction}
and \eqref{VQ:pushc:rival} imply
\[
 s_I\le s_I^*,\qquad
 D_{B'}(s_F-s_F^*-6\Delta c)
 \le -(1+6D_{B'})\Delta c-z_{\rm m}\Delta d<0
\]
on the corresponding sides. These bounds apply also after
any allowed enlargement of height, by the preceding comparison
with $s'$.

\paragraph{The preliminary tests.}
The base test gives the threshold $2j-1$. For a short
product of real length $0\le z\le s$ the necessary moment
inequality on a surviving class of twists is
\[
 j+(1-s)/2+(.5-d)z\le1+(2z-s)_+/4 .
\]
The left side minus the right side has slopes $.5-d$ and
$-d$. Its maximum occurs at $z=s/2$, giving the threshold
\[
 S_0=\frac{4j-2}{1+2d}\ge2j-1 .
\]
At height $U^H$ the right side becomes
$H+(2z+1-s-H)_+/4$ for $0\le z\le H-1+s$.
At $z=(H-1+s)/2$ its excess over the left side increases
with derivative $3/4+d/2$ in $H$. Enlarging the base moment
also weakens its threshold.

At contact
\[
 .21369<S_0^*=\frac{4(\alpha-c_*)-2}{1+2d_*}
       <.21370<s_F^*<s_I^* .
\]
We have
\[
 \begin{aligned}
 (1+2d)(S_0-S_0^*)&=-4\Delta c-2S_0^*\Delta d\le0,\\
 (1+2d)(S_0-S_0^*-6\Delta c)
     &=-\{4+6(1+2d)\}\Delta c-2S_0^*\Delta d<0
 \end{aligned}
\]
for $e>e_*$ by \eqref{VQ:pushc:direction} and
$2S_0^*/16>.02$. Thus the same upper bounds hold if either
threshold comes from a preliminary test. For fixed
$e>e_*,w,u,K_0$ the gap in the ordinary bound is uniform.
In the transfer case it is at least
$\Delta c+.02\Delta d$, and in the preliminary case one
also has $S_0^*<s_F^*$. Taking suprema over all tests on their
admissible subintervals therefore gives
\[
 s_F+2s_I-6c<s_F^*+2s_I^*-6c_*=T_*,
\]
contradicting \eqref{VQ:pushc:needcouple}.
In fact the scalar pair $s_F=s_F^*+6\Delta c$, $s_I=s_I^*$
satisfies $b+r=C$ and escapes the strict exclusions.
Both lengths are admissible, since $u\le Y/8$,
$p\ge(51/19)Y$ and $j>1/2$ give $\Delta c>-.0081$ and
$c<.054$, and the preliminary inequalities give
$s_i\ge S_0\ge2j-1$.
\end{proof}

The proposition concerns the continuous system of inequalities.
It makes no assertion about optimality at a finite mesh size.
The required scalar data in its proof do not assert existence
of twisting parameters realizing them.

\subsection{Excluding equality at the limiting boundary}

In this subsection we use the additional short factor in the ordinary
moment. At equality it forces a gap in both length sets near zero.
The periodicity argument then contradicts the irrationality of the
limiting ratio.\label{VQ:pushc:strict}

\begin{proof}[Proof of the strict bound in Theorem~\ref{VQ:pushc:main}]
Suppose that no uniform positive improvement is possible. Choose
$e_n>e_*$ decreasing to $e_*$ inside \eqref{VQ:pushc:box}.
For each $n$ take a field and a character with
$\beta_\psi>B(e_n)$. The descent identity above lets us
assume the field contains $\mu_{12}$. Take
$K_{0,n}<Y_n$ with $Y_n-K_{0,n}\to0$ and $J_n\to\infty$
with $\kappa_n=K_{0,n}/J_n\le10^{-11}$, discarding finitely
many initial terms if necessary. For each fixed $n$ the
strict excess permits the earlier choice of $\omega$.
Apply the comparison through \eqref{VQ:pushc:starts}, taking the
scale limit for this $n$ first. In particular the count,
the selected zeros of \eqref{v4mix:rho} and both length
sets are those of Lemma~\ref{v4mix:moment} on a common
class. No uniformity in the fields or in the number of
prime positions is required.

Suppress the index $n$ on the parameters. The length
$x=\kappa_n/\tau$ tends to zero since $\tau>.14$.
Use $c(t),d(t)$ at $e_n,K_{0,n}$, and keep
$s_i(t),\gamma_i(t),z_i(t)$ at the limiting interpolation
of \eqref{VQ:pushc:margins}. Pass to a subsequence along which
$t,d_p,\delta,s_F^{\rm act},s_I^{\rm act}$ converge.
Write $t_\infty$ for the limit of $t$.

\paragraph{The limiting parameters.}
Suppose the limit of $s_i^{\rm act}$ is less than
$s_i(t_\infty)$. For large $n$ take the saving $\gamma_i(t)$
and round the prime length exactly as in the proof of the
bound $B^{(1)}$. The saving and the length are admissible
by \eqref{VQ:pushc:starts}, and
\[
 z=s_i^{\rm act}+k_i-2\gamma_i(t)+O(x),\qquad
 \gamma_i(t)\le c(t)+d_p z-\delta(1-D)
\]
by \eqref{VQ:pushc:necessary}. The limit of $z$ is strictly
less than $z_i(t_\infty)$. Since the limit of $d(t)$ is
positive even at $t_\infty=0$, the bound $d_p\le d(t)$
contradicts the nonnegative limiting margin
$M_i(t_\infty)$. Thus both limiting actual endpoints are at
least the corresponding interpolated ones. By
\eqref{VQ:pushc:couple} and the coupling margin
$.6\rho(1-t_\infty)$ in \eqref{VQ:pushc:margins}, necessarily
\[
 t_\infty=1,\qquad s_F^{\rm act}\to s_F^*,\qquad
 s_I^{\rm act}\to s_I^* .
\]
Consequently
\begin{equation}\label{VQ:pushc:limits}
 b\to b_*=(1-s_F^*)/2,\qquad r\to r_*=1-s_I^*,\qquad
 C\to C_*=L_*-3c_*=b_*+r_* .
\end{equation}
On either side use now
\begin{equation}\label{VQ:pushc:near}
       \gamma=\gamma_i^*-\tfrac14(s_i^{\rm act}-s_i^*)_+ .
\end{equation}
This respects $s_i^{\rm act}+4\gamma\le\Xi_i$ and the upper bound,
and exceeds $.00044$ for large $n$. We have $z\to z_i^*$.
Comparing \eqref{VQ:pushc:necessary} with
$\gamma_i^*=c_*+d_*z_i^*$ gives
\begin{equation}\label{VQ:pushc:deficits}
                    d_p\to d_*>0,\qquad \delta\to0 ,
\end{equation}
since $d_p\le d(t)\to d_*$, $z_i^*>0$ and $1-D\to s_i^*>0$.

\paragraph{A gap at zero length.}
Set $a'=5\cdot10^{-11}$. If for a fixed $0<\eta<a'$
infinitely many classes have a length
$h\in[\eta,a']$ in either set, take such a subsequence and
fix which set supplies $h$. Apply the ordinary estimate at
$D=2b$ with the choice \eqref{VQ:pushc:near} for $i=F$.
Take the additional factor at length $h$ from the
same character attaining the maximum, ordinary or inverse according
to the set. With $z$ the original rounded ordinary prime
length, put
\[
 \begin{gathered}
 a=x\lfloor .012/x\rfloor,\quad k=\lfloor .012/x\rfloor
                                      -\lceil h/x\rceil,\quad
 \xi=x\lceil h/x\rceil-h\in[0,x),\\
 N=z/x-\lceil h/x\rceil=(z-a)/x+k,\qquad h+Nx=z-\xi .
 \end{gathered}
\]
The integers $k,N$ are nonnegative for all large $n$,
since $z\to z_F^*>.30$ and $h\le a'$.
The additional-factor assertion of Lemma~\ref{VQ:pushf:main},
with the rounding in \eqref{VQ:pushf:rounded}, allows this
choice and bounds the squared moment with
$N$ remaining prime copies by the exponent
$\alpha+(D+z)/2-\gamma$ at the original $z$.

For the lower bound we need large brackets at both $b$ and
$h$ for the same twisting parameters. For each fixed $n$, before passing to
a common test, take the supremum of each bracket for each twist as in the proof
of Lemma~\ref{v4mix:moment} at both lengths. For fixed
$0<\eta'<1/4$ take rational neighborhoods of diameter
less than $\eta'$ and tests in the indicated unit balls of
order $k'>1+20/\eta'$. At each length a dyad and a Fourier
mode of index at most $U^{\eta'}$ in absolute value give
modulus $\gg U^{-\eta'}$ for the bracket. Indeed the tail is
$O_{k'}(U^{11+(1-k')\eta'})$ and the absolute coefficient
sum is bounded. Choose a common pair of dyads and Fourier modes
from the $O((U^{\eta'}\log U)^2)$ pairs, then let $\eta'$ tend
to zero sufficiently slowly. This preserves the count exponent
$j_0$ and gives two common test functions with all fixed seminorms
$U^{o(1)}$. Returning to central normalization multiplies
each bracket by the corresponding scale to the power
$\sigma-1/2$. Use the factor at $b$ twice and that at $h$
once. The common prime test already has the lower bound on
each retained twist. Thus the second moment has lower exponent
\[
       j_0+(.5-\delta)(D+h)+(.5-d_p)(z-\xi-h).
\]
The numbers of factors are fixed before the scale limit
for the given $n$. The upper bound and \eqref{VQ:pushc:count}
therefore imply
\[
 \gamma\le c(t)+d_p z-(d_p-\delta)h
                 +(.5-d_p)\xi-\delta(1-D).
\]
By \eqref{VQ:pushc:deficits}, $\xi<x\to0$ and $h\ge\eta$,
we get $\gamma_F^*\le c_*+d_*z_F^*-d_*\eta<\gamma_F^*$.
This contradiction proves
\[
  \big(\Sigma_n(F)\cup\Sigma_n(I)\big)\cap[\eta,a']
                   =\varnothing
\]
eventually for each fixed $\eta\in(0,a')$.

\paragraph{Irrationality of the limiting ratio.}
The inclusions for the length sets, \eqref{VQ:pushc:limits}
and the gap just proved give \eqref{v4rig:contact} and
\eqref{v4rig:gap}, with $0<a'<\min(b_*,r_*)/4$ and
$0<C_*<2$. Hence Lemma~\ref{v4rig:periodic}, under the
hypotheses of Lemma~\ref{v4rig:normalize}, implies
$b_*/C_*\in\mathbb Q$.

On the other hand the formula for $S_F$ gives
$b_*/C_*=\mathcal N(e_*)/\mathcal D(e_*)$, where for
$Y=Y_0+2e$ and $p'=P_0+10e$,
\[
 \begin{aligned}
 \mathcal N(e)&=(1/4-A_F)p'Y+(55/102)eY
                    +(3/2-2A_F+k_F)11ep',\\
 \mathcal D(e)&=(Y/2+33e)(L_*p'-165e/102).
 \end{aligned}
\]
These polynomials result from multiplying $1-S_F$ and
$2(L_*-3c_1)$ by $p'Y D_*(d_1)$. The denominator is
positive at $e_*$. All coefficient denominators and the
leading coefficient of $P$ are units at $29$. Reducing modulo
$29$ and taking the remainders on division by $P$ gives
\[
 P\equiv7+20e+14e^2,\qquad
 \mathcal N\bmod P\equiv5+8e,\qquad
 \mathcal D\bmod P\equiv20 .
\]
The determinant $-8\cdot20\equiv14\bmod29$ is nonzero,
so the two remainders are linearly independent over
$\mathbb Q$. Since $e_*$ has degree two, their values have
irrational ratio. This contradiction proves the uniform
strict improvement in Theorem~\ref{VQ:pushc:main}. Applying the
same bound to $\bar\psi$ and using the functional equation
gives $1-B^{(1)}+\varepsilon_*\le\Re\rho\le
B^{(1)}-\varepsilon_*$ for every zero in the open strip.
\end{proof}

\part{Complementary divisors and the inverse sum}\label{v6:complementary}
\section{The ordinary moment and square divisors of the twisting ideal}
\label{VC:n20:ordinary}

In this section we estimate the ordinary moment used in
Section~\ref{VC:n20:compare}. The product consists of two ordinary
sums and several short prime sums. We extend Lemma~\ref{VQ:pushf:main}
by removing some prime factors earlier in the transfer. We retain
the dependence of the ordinary length on the real part of the zero.
We then apply both estimates of \eqref{v4op:counting}
once the square divisor is sufficiently small.

\subsection{The moment and the transferred sums}\label{VC:n20f:setup}

We state the ordinary moment estimate under the hypotheses on the
characters in Lemma~\ref{VQ:pushf:main}.
In particular, the character selected in Section~\ref{VC:n20f:lengths}
can be used in the inverse moment of \eqref{v4shift:inverse}.

Let $K\supset\mu_{12}$. Use the set of places $S_K$, prescribed generators,
unit sectors and sextic symbols of Section~\ref{v4shift:setup} and Section~\ref{v4tra:section}.
Write $q_a=\N a$ for an exterior ideal $a$ and use nonzero
$S_K$-integers $u$ modulo sixth powers of units. We extend all
symbols by zero on nonunits. After a possible conjugation of the
whole product and removal of norm twists, the sums have the form
\begin{equation}\label{VC:n20f:sum}
 \sum_{(a,\mathfrak d_i)=1}
 \frac{\alpha_i(a)\Phi_i(a)\overline{\chi_a[u]}}{\sqrt{q_a}}\,
                  W_i(q_a/Y_i).
\end{equation}
The three choices for $\alpha_i$ are $1$, $\mu(a)$ and
$\one_{a\ {\rm prime}}\log q_a$, giving the ordinary, inverse
and prime sums. The fixed unitary Hecke characters $\Phi_i$ are
unramified outside $S_K$, nontrivial on the connected norm-one
component, and differ in angular weight from $\Lambda$ at some
complex place. They may include fixed finite twists. For each
factor the omission ideal $\mathfrak d_i$ of polynomial norm,
scale $Y_i$ and smooth test on a fixed compact annulus are common
to all twisting arguments. They may differ between factors.
The length is the limiting logarithm of the scale to base $U$.

\begin{lemma}[Ordinary moment]\leavevmode\label{VC:n20:F}
\resultmark{Lemma}{Ordinary moment}
Assume the results listed in~\ref{hyp:v4}. Put
\begin{equation}\label{VC:n20f:data}
 \begin{gathered}
 \Xi_F=.229700,\qquad \Gamma_F=.001450,\qquad a_F=.012,\\
 s\ge.2125,\qquad 0\le\gamma\le\Gamma_F,\qquad
 s+4\gamma\le\Xi_F,\qquad 0\le a_0\le a_F,\\
 \theta_0=11/204,\qquad \theta=\theta_0-\gamma,\qquad
 D_0=1-s,\qquad G_0=s/4-\theta,\\
 0<x\le\varepsilon=10^{-10},\qquad z_0=n_0x,\quad n_0\in\Z_{\ge0},\\
 |z_0-(1.5s-2G_0-.000001-2a_0)|\le2x .
 \end{gathered}
\end{equation}
For a product $B_0$ of two ordinary sums of total length $D_0$
and prime sums $Q_i$ of length $x$ we have
\begin{equation}\label{VC:n20f:moment}
 \sum_{0<q_u\le U}\left|B_0(u)\prod_{i=1}^{n_0}Q_i(u)\right|^2
       \le U^{3/4+D_0/4+z_0/2-G_0+o(1)} .
\end{equation}
We may replace $\lceil h_\circ/x\rceil$ prime factors by one
ordinary or inverse sum of length $0<h_\circ\le\varepsilon$
with the same orientation as the other factors. Its fixed character
may be any of those allowed in Lemma~\ref{lem:v4short}.
Its test function, scale and omitted Euler factors are independent
of the twisting parameter. The upper bound retains $z_0$.

The bounds hold for lengths converging to the stated data, with
the counts fixed and every fixed test seminorm $U^{o(1)}$.
For each fixed $\epsilon>0$ the bound with $o(1)$ replaced by
$\epsilon$ holds in a neighborhood of the limiting lengths for
tests in a fixed $C^k$ unit ball, for some finite $k$.
\end{lemma}

A lower exponent $b$ means a lower bound
$U^{b-o(1)}$ on a subsequence. An upper exponent $b$ means a bound by
$U^{b+\epsilon}$ for every fixed $\epsilon>0$. We use
\eqref{v4tra:norms} and \eqref{VQ:pushf:state} with an auxiliary squarefree
ideal $p$ of length $w$, counted with at most divisor multiplicity.
At height $H$ put
\begin{equation}\label{VC:n20f:norms}
 \begin{aligned}
 E(p)&=\sum_{0<q_u\le U^{H-2w+o(1)}}
              \left|B(up^2)\prod_i Q_i(up^2)\right|^2,\\
 \mathcal M_1&=U^{-w}\left(\sum_p E(p)^{1/2}\right)^2,
 &\mathcal M_2&=\sum_p E(p).
 \end{aligned}
\end{equation}
Here $B$ denotes the product of the two remaining ordinary sums,
of total length $D$, and $z$ is the total length of the remaining
prime sums. The radius is common to all terms. We may restrict
either moment to a subset of the pairs $(u,p)$.
The ideal $p$ consists of primes of length $x$ and at most one
further squarefree factor of length at most $\varepsilon$. Write
\begin{equation}\label{VC:n20f:state}
 S=H-D,\quad T=S/2-w,\quad B'=z-T,\qquad
 P=H-w+B'/2=3H/4+D/4+z/2-w/2 .
\end{equation}
We shall have a lower exponent $P-G$
for $\mathcal M_1$ and $H\le1$, $D+z<2$.

By Proposition~\ref{prop:v4prelim} and Lemmas~\ref{v4shift:buffer}, \ref{v4shift:twists}, \ref{v4shift:products} the
zero bound $171/200$ applies to each fixed character and all its
finite twists. The squared pointwise exponent at length $l$ is
$.71l$ everywhere and $.5l$ off an exceptional set of pairs of
count exponent at most $H/4$. Indeed $up^2$ determines $p$ up
to divisor multiplicity and a sixth root of length $v$ gives
$v+(H-6v)/4\le H/4$. Take the union over the fixed list of
backgrounds, with the successive height and tolerance choices
of \eqref{v4mix:exclude}, \eqref{v4tra:exception}. The same bounds hold at each
subsequent transfer. The symbols multiply with their zeros, and
each extracted divisor contributes its own character value,
as in the proof of Lemma~\ref{lem:ordinaryplus20}.

We recall the return estimate of Lemma~\ref{v4tra:back}. For an
auxiliary ideal of length $Y$ write $T_Y=(H-D)/2-Y$. Suppose
$0<H-D\le.30H$, $6Y\le H-D$, and in an ordered factorization
of this ideal each factor of length $c$ after total length $r$
satisfies
\begin{equation}\label{VC:n20f:parts}
                  4r+6c\le H-D-2Y .
\end{equation}
The upper exponent of either moment is at most
\begin{equation}\label{VC:n20f:back}
 \begin{cases}
 H-Y+2x,&z\le T_Y,\\
 H-Y+(.5-d)(z-T_Y)+3x,&z>T_Y
 \end{cases}
\end{equation}
where in the second case we restrict to pairs on which each
$|Q_i|^2$ has upper exponent $(.5-d)x$, $d\ge0$.
The excess factors are removed on that set before enlarging
the positive sum. For single primes $H-D-6Y\ge2x$ suffices.
The additional factor of length $c\le\varepsilon$ may go first
if $Y\ge1.5c$, since $6c\le4Y$. In the uses with smaller $Y$
we have $H-D>.16$. A nonunit factor of limiting length zero
is kept. The cutoffs are rounded at the total length already
processed, as in the proof of Lemma~\ref{lem:v4short}.

\subsection{Counting reduced twists}\label{VC:n20f:counts}

For Lemma~\ref{VC:n20f:radical} we apply the estimates for prime sums in
\eqref{VQ:pushf:firstcounts}--\eqref{VQ:pushf:upper} twice.
We first estimate the product with the sixth root fixed. We then
count the distinct twists after removing the sixth power. In the
first estimate we allow the length of the product to increase
or decrease.

Once the exceptional pairs are excluded, choose a contributing
class as in Section~\ref{VQ:pushf:setup}. In a fixed unit sector write
\[
 up^2=\upsilon u_*b_6^6,\qquad
 u_*=\prod_{i=1}^5u_i^i
\]
with $u_i$ squarefree and pairwise coprime. Absorb the sector
into the characters. There remains a common deletion at fixed
$b_6$. Discard pairs on which an individual factor has modulus
below $U^{-10}$, which contribute negligibly by $D+z<2$.
Take dyads of the magnitudes and norms, including the norm of
the additional factor and of its intersection with $b_6$.
Use the partitions of Lemma~\ref{v4mix:center} before grouping by
multiplicities. In each class first project over all $b_6$ to
distinct $u_*$, then group by $(u_2,\ldots,u_5)$ and take dyads
of the group sizes. Retain all representatives in the selected
dyad. There are $U^{o(1)}$ choices, so the triangle inequality
for $\mathcal M_1^{1/2}$ preserves the lower exponent on one class.

Suppose the number of ideals $p$ occurring has exponent $w-L$.
Let $g$ be the count exponent of the tuples, $R$ that of each
group, $j=g+R$ that of the distinct $u_*$. Use $v$ for the length
of $b_6$, and set
\begin{equation}\label{VC:n20f:tuple}
 \begin{gathered}
 Q=\log_U q_{u_2u_3u_4u_5},\quad q=\log_U q_{u_3u_4u_5},\quad
 h=\log_U q_{u_3u_4^2u_5^3},\qquad q\le h\le3q,\\
 m=H-6v,\qquad A=m-2Q-h,\qquad M=A+Q,\qquad
 Q_1=(Q+q)/2,\quad N=A-Q_1,\\
 J=H/2+S/4-w/2-G+L-v,\qquad Y_0=(w-v)_+ .
 \end{gathered}
\end{equation}
The logarithms here denote limits. The length of $u_1$ is at
most $A$. Define $d$ as the minimum of $.5$ and the numbers
$.5-\xi_i/x$, where $\xi_i$ is the limiting exponent of
$|Q_i|^2$ on the class. Then $0\le d\le.5$. If $d<.020$ one
fixed prime sum attains the exponent $(.5-d)x$ throughout.
Write
\[
 \ell=1-2d,\qquad h_+=1+2d,\qquad h_3=1+3d,\qquad \eta=10^{-8}.
\]

\begin{lemma}[Counts and the radical]\leavevmode\label{VC:n20f:radical}
\resultmark{Lemma}{Counts and the radical}
Suppose \eqref{VC:n20f:back} applies at $Y=w$, $B'>4x$ and
$S/6>w/2+G$. Then
\begin{equation}\label{VC:n20f:basic}
 \begin{gathered}
 L\ge0,\quad L+dB'\le G+3x,\qquad
 j\ge J,\qquad w-L-v\le g\le Q,\\
 \begin{cases}
 3.5v+L\le w/2+G+2x,& z\ge(m-D)/2,\\
 5v+L\le w-B'/2+G+2x,& z<(m-D)/2.
 \end{cases}
 \end{gathered}
\end{equation}
If $.03<m-D\le.30m$, $m-D-6Y_0>2x$ and either
$m-D>.16$ or $Y_0>.004$, then
\begin{equation}\label{VC:n20f:loss}
                         L+3v+dB'\le G+5x .
\end{equation}
Suppose also $d<.020$ and choose $J_*\le J$, $Z_*\le D+z$ and $n$
such that
\begin{equation}\label{VC:n20f:choice}
 J_*+d(Z_*-n)+n/2=H-v+\eta/2,\qquad D<n<H-v .
\end{equation}
Then
\begin{equation}\label{VC:n20f:op}
 R\ge R_0=H-v-n/2-Q/2,\quad
 g\le Q/2+nd,\quad Q\ge2(w-L-v-nd).
\end{equation}
Put $W=Y_0+2(G-3v-L-dB'+\eta)/h_+$. We have
\begin{equation}\label{VC:n20f:enlarge}
 \begin{gathered}
 Q\le W\ \Longrightarrow\
 nd\ge w-L-v-W/2\ge w/2-L-(G-L-dB'+\eta)/h_+,\\
 Q>W,\ m-D-6W>2x\ \Longrightarrow\
 Q\ge Y_0+\min\{W,(m-D-2W)/6\}-\eta .
 \end{gathered}
\end{equation}
Finally,
\begin{equation}\label{VC:n20f:upper}
 \begin{aligned}
 Q+3h&\le2w+4G+4nd-14v-4L+8x&& (z\ge(M-D)/2),\\
 Q+h&<2w-6v-2B' && (z<(M-D)/2).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Cauchy's inequality gives lower exponent $P-G+L$ for
$\mathcal M_2$. Apply \eqref{VC:n20f:back} and use
$P-G+L=v+J+(D+z)/2$. At fixed $b_6$ the tuple determines $p$
up to divisor multiplicity since $p\mid b_6u_2u_3u_4u_5$.
Together with $u_1$ it determines $u$ once $p$ is given.
The pointwise estimates give the counts in \eqref{VC:n20f:basic}.
At fixed $b_6$ remove the prime sums and apply \eqref{v4shift:ordinary}
at height $m$. This gives $5v+L\le S/4+w/2+G$, so $v<S/12$.
Retain prime length $\min(z,x\lfloor(m-D)/(2x)\rfloor)$ instead
and apply \eqref{v4shift:product}, giving the last two inequalities of
\eqref{VC:n20f:basic} as in \eqref{VQ:pushf:v}.

Write $p'=p/(p,b_6)$. It divides the higher radical
$u_2u_3u_4u_5$, has length at least $Y_0$ and satisfies
$(p')^2\mid u_*$. At fixed $b_6$ denote by $c$ the length
of the additional factor of $p'$, with $c=0$ if it is absent.
If $c\le Y_0$, take that factor first and adjoin primes of length
$x$ until the product has length $Y\in[Y_0-x,Y_0]$.
If $c>Y_0$, take this factor alone, so $Y=c$. In the second
case $Y_0<c\le10^{-10}$ forces $m-D>.16>8c+2x$.
In both cases the hypotheses give \eqref{VC:n20f:parts} at height
$m$, and $z-(m-D)/2+Y=B'+3v+Y-w>0$.
Counting $b_6$ and using \eqref{VC:n20f:back} gives
\[
 P-G+L\le P-3.5v-(Y-w)/2-d(B'+3v+Y-w)+3x .
\]
Since $Y-w\ge-v-x$, this proves \eqref{VC:n20f:loss}.

Take $n'=D+x\lfloor(n-D)/x\rfloor$. If $n'\le D+z$ discard
prime sums of length $D+z-n'$ using the bound on the class.
Otherwise append $(n'-D-z)/x$ copies of the prime sum attaining
$d$. In both cases retain the omission at $b_6$.
By Lemma~\ref{v4op:columns} and \eqref{v4op:class},
\[
 J+n'/2+d(D+z-n')\le\max\{n',A+2Q,n'/2+Q/2+R\}.
\]
The left side is at least $H-v+(\eta-x)/2$, larger than
$n'$ and $A+2Q$. Cancelling $n'/2$ before rounding gives
\[
 R+Q/2\ge J+d(D+z-n')\ge J_*+d(Z_*-n)=H-v+\eta/2-n/2 .
\]
In the chosen prime sum now restore the primes omitted by
$b_6$ alone. The change is $O_x(U^{-x/2+o(1)})$ on each
representative. For $n''=x\lfloor n/x\rfloor$, if $g>Q/2+nd$,
then
\[
 j+(.5-d)n''>R+Q/2+n''/2>\max\{n'',A+2Q\}.
\]
This contradicts the first inequality of \eqref{v4op:counting}, \eqref{v4op:prime}
for $n''/x$ copies of the restored prime sum. The fixed omissions
remain and there is no factor for $b_6$. This proves \eqref{VC:n20f:op}.

The first implication of \eqref{VC:n20f:enlarge} follows from
\eqref{VC:n20f:op}. For the second use \eqref{VQ:pushf:enlarge}.
Indeed $W-Y_0>\eta$ by \eqref{VC:n20f:loss}. If the conclusion
fails, the part of the higher radical outside $p'$ has length
$c<\min\{W,(m-D-2W)/6\}-\eta$. Take this part first, then
the additional factor of $p'$ if present, and fill to
$Y\in[W-x,W]$. This is possible since $Q>W$. The first factor
has $6c<m-D-2W$ and the next has length at most $\varepsilon$
with $Y-c>\eta-x$. Thus \eqref{VC:n20f:parts} holds.
The last upper estimate for $P-G+L$, now with
$Y-w\ge W-Y_0-v-x$, gives at most $P-G+L-\eta+4x$,
a contradiction. The choices of divisors in these applications
of \eqref{VC:n20f:back} have only divisor multiplicity at fixed
$u_*,b_6$ and the norms may first be divided into dyads.

For \eqref{VC:n20f:upper} use \eqref{VQ:pushf:upper}. At fixed $b_6$
and tuple the ordinary moment has exponent $M$ by
\eqref{v4shift:ordinary}. If $z\ge(M-D)/2$ retain length
$t=x\lfloor(M-D)_+/(2x)\rfloor$ and for $M\ge D$ apply
\eqref{v4shift:product}. Including $v+g$ gives at most
$v+g+3M/4+D/4+z/2-d(z-t)+2x$ in either case.
Use \eqref{VC:n20f:op} and omit $-d(z-t)$. For the second
alternative substitute $M=m-Q-h$ directly.
\end{proof}

\subsection{The length bounds at a common real part}\label{VC:n20f:lengths}

We strengthen the third comparison of \eqref{VQ:pushf:gaps}.
We fix the real part of the zero before choosing the test
functions. The square in \eqref{VC:n20f:norms} may include
primes of the higher radical outside $p'$.

Use the class and notation of Lemma~\ref{VC:n20f:radical} with
$d<.020$. For the restored prime sum and the distinct $u_*$
apply Lemmas~\ref{v4mix:center} and \ref{v4mix:moment}. The common limiting real
part is $\sigma=3/4-\delta/2$, $0\le\delta\le d$. In one
maximizing background each twist has a zero as in
\eqref{v4mix:rho}. On the original class the improved pointwise
estimate includes the omission at $b_6$. Thus
\begin{equation}\label{VC:n20f:delta}
                    j\ge J+\delta(D+z)
\end{equation}
by \eqref{VQ:pushf:delta}. In this background denote the ordinary
coefficient by $F$ and its inverse by $I=\mu F$, omitting the
additional restriction at $b_6$ in both. Take the two closed
length sets $\Sigma(F),\Sigma(I)\subset[0,11]$ of
Lemma~\ref{v4mix:moment} simultaneously, after fixing $\sigma$.
This preserves $j$ and leaves at most $U^{g+o(1)}$ tuples.

For $l\in\Sigma(F)$ take two copies of the corresponding
ordinary sum with $D_l=2l$, and for $l\in\Sigma(I)$ one inverse
sum with $D_l=l$. For any fixed nonnegative integer $t/x$
include that many copies of the restored prime sum. Write
$\alpha=.5-d$. By \eqref{v4mix:lower} and \eqref{VQ:pushf:both} the
upper exponents at height $m$ and uniformly at fixed tuple,
respectively, must be at least
\begin{equation}\label{VC:n20f:both}
 j+(.5-\delta)D_l+\alpha t,\qquad
 R+(.5-\delta)D_l+\alpha t .
\end{equation}
The latter follows by summing the upper estimates over the
tuples. The new common test and scale may depend on $l,t$.

For real $u$ and $W_*\le Y_0$ write
\begin{equation}\label{VC:n20f:B}
 \begin{gathered}
 A_0(u)=((3+2d)m-4u)/h_+,\qquad
 B_a(u)=A_0(u)-2W_*,\\
 B_b(u)=(3A_0(u)-m)/2,\qquad B(u)=\max(B_a(u),B_b(u)).
 \end{gathered}
\end{equation}
We allow $W_*<0$. For $0\le y\le d$ put
\begin{equation}\label{VC:n20f:psi}
 \begin{aligned}
 P_y&=(3+2d)m-4J_*-4yZ_*,\\
 \Psi_a(y;X)&=\frac{P_y-2h_+X}{h_+-4y},&
 \Psi_b(y)&=\frac{3P_y-h_+m}{2(h_+-6y)} .
 \end{aligned}
\end{equation}

\begin{lemma}[A square in the reduced twist]\leavevmode\label{VC:n20f:square}
\resultmark{Lemma}{A square in the reduced twist}
Suppose $m>.942$, $.70m<D_l<.98m$. If
$j+(.5-\delta)D_l\ge u+D_l/2$, then
\begin{equation}\label{VC:n20f:Bs}
       D_l\le B_a(u)+16\varepsilon\quad\text{or}\quad
       D_l\le B_b(u)+24\varepsilon .
\end{equation}
For an ordinary length, using \eqref{VC:n20f:choice} and
\eqref{VC:n20f:delta}, we obtain
\begin{equation}\label{VC:n20f:sharp}
 D_l\le\Psi_a(\delta;X)+40\varepsilon\quad\text{or}\quad
 D_l\le\Psi_b(\delta)+40\varepsilon
\end{equation}
with $X=W_*$. We can instead take $X=Q$ if for each reduced
twist there is a representative for which the length $P'$ of
$p'$ and $c=Q-P'$ satisfy
\begin{equation}\label{VC:n20f:comp}
 9c<m-D_l,\qquad \min\{P',(m-D_l)/6-c\}>.010 .
\end{equation}
\end{lemma}

\begin{proof}
Put $S_l=m-D_l$. For \eqref{VC:n20f:Bs} take
\[
 Y=x\left\lfloor\frac{(\min\{Y_0,S_l/6\}-2\varepsilon)_+}{x}
             \right\rfloor,\qquad
 t=x\left\lfloor\frac{S_l/2-Y}{x}\right\rfloor .
\]
Use \eqref{VC:n20f:both} with this count. For each $u_*$ choose a
representative and take $e\mid p'$ from the single primes alone,
of length $Y$. These primes have total length at least
$Y_0-\varepsilon$. The injection
\[
                    u_*\longmapsto (u_*/e^2,e)
\]
preserves the full twisting argument modulo sixth powers of
units and all its symbol zeros. Enlarge the nonnegative moment
to $\mathcal M_2$ with a common radius $U^{m-2Y+o(1)}$.
No count of sixth roots or original divisors is needed.
We have $0<S_l<.30m$, $S_l-6Y\ge2x$ and $t\le S_l/2-Y$.
By \eqref{VC:n20f:back}, also for $e=1$,
\[
 u+D_l/2+\alpha t\le m-Y+2x
   \quad\Longrightarrow\quad D_l+2Y\le A_0(u)+10x/h_+ .
\]
Since $Y\ge\min\{Y_0,S_l/6\}-3\varepsilon$ this proves
\eqref{VC:n20f:Bs}, as in the proof of \eqref{VQ:pushf:short}.

Now take $u=J_*+\delta(Z_*-D_l)$, justified by
\eqref{VC:n20f:delta} even when $D_l>Z_*$. Substitution and
division by $1-4\delta/h_+$ or $1-6\delta/h_+$ gives
\eqref{VC:n20f:sharp} with $X=W_*$.

For $X=Q$ put $Y_t=\min\{Q,S_l/6\}$ and fix
$t=x\lfloor(S_l/2-Y_t)/x\rfloor$ before choosing the common
test and dyad in \eqref{v4mix:lower}. In the resulting positive
sum take one representative for each $u_*$. First take the
factor of length $c$ consisting of the entire higher radical
outside $p'$. Its square divides $u_*$. Since $Y_t-c>.010$,
fill from the single primes of $p'$, omitting the additional
factor, to obtain a divisor $e$ with
\[
          Y_t-3\varepsilon\le Y\le Y_t-2\varepsilon .
\]
The available length is at least $Q-\varepsilon$ and the mesh
is at most $\varepsilon$. These choices can be made at limiting
lengths. Divide the positive sum by norm dyads of the first
factor and the remaining part of $p'$ and keep a contributing
subsequence. The number of dyads is $U^{o(1)}$ and the number
of single primes is bounded at fixed $x$. A nonunit first
factor of limiting length zero is retained. This procedure
keeps the common tests and the lower exponent. Now
\[
 6c<2S_l/3\le S_l-2Y,\quad S_l-6Y>2x,\quad t\le S_l/2-Y .
\]
Use the same injection and \eqref{VC:n20f:parts}--\eqref{VC:n20f:back}.
Since $t\ge S_l/2-Y_t-x$ and $Y\ge Y_t-3\varepsilon$,
\[
                    D_l+2Y_t\le A_0(u)+22\varepsilon/h_+ .
\]
Substitution of $u$ gives error numerators at most
$22\varepsilon,33\varepsilon$ with denominators
$h_+-4\delta,h_+-6\delta$, both greater than $.92$.
This proves the last assertion.
\end{proof}

We use the quantities of \eqref{VQ:pushf:inv},
\begin{equation}\label{VC:n20f:inv}
 r_f=\frac{4A-\ell N-4R_0}{\ell},\quad
 c_f=\frac{3R_0-A/2-5Q_1/2}{h_3},\quad
 c_a=\frac{3J_*-m/2+3dZ_*}{h_3}.
\end{equation}

\begin{lemma}[Incompatible ordinary and inverse lengths]\leavevmode\label{VC:n20f:gap}
\resultmark{Lemma}{Incompatible ordinary and inverse lengths}
Under the hypotheses of Lemma~\ref{VC:n20f:radical} including
\eqref{VC:n20f:choice}, suppose $d<.020$, $m>.942$, $Z_*\le1.108$,
$N>0$ and
\begin{equation}\label{VC:n20f:base}
 J_*+.98\alpha m>m,\qquad 3J_*-m/2>Z_* .
\end{equation}
Suppose $J_{\rm p}\le J_*$ is such that
\[
 j+(.5-\delta)D_l\ge J_{\rm p}+D_l/2\qquad(D_l<.98m),
\]
and
\begin{equation}\label{VC:n20f:prem}
 B_a(J_{\rm p})>.70m,\qquad
 B(J_{\rm p})/2+.5+24\varepsilon<c_a<2 .
\end{equation}
Choose $X=W_*$, or $X=Q$ when \eqref{VC:n20f:comp} holds at all
ordinary lengths with $.70m<D_l<.98m$. Let
$\mathcal D=\{\Psi_a(d;X),\Psi_b(d),.70m\}$.
Then at least one of the following inequalities fails.
\begin{equation}\label{VC:n20f:gaps}
 \begin{aligned}
 2R_0&>h_+ M, &2R_0&>A+Q_1+2dN,\\
 c_a&>Y/2+r_f+40\varepsilon\quad(Y\in\mathcal D),&
 c_f&> B(J_{\rm p})+24\varepsilon .
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
For all $l\in\Sigma(F)$ and for $l\in\Sigma(I)$ with $l\le m$
the full upper exponent at $t=0$ is at most $m$ by
\eqref{v4shift:ordinary}--\eqref{v4shift:inverse}. By \eqref{VC:n20f:base} and
\eqref{VC:n20f:both}, $D_l<.98m$. For $D_l>.70m$ apply
Lemma~\ref{VC:n20f:square} with $u=J_{\rm p}$. By
\eqref{VC:n20f:Bs} and \eqref{VC:n20f:prem} we have
$D_l\le B(J_{\rm p})+24\varepsilon$ in either range.

Suppose all four comparisons hold. For the inverse lengths
use \eqref{VQ:pushf:inv}--\eqref{VQ:pushf:gaps} and their proof with
\[
 \begin{aligned}
 R_0+\alpha l&\le\max\{A,(A+5(l+Q_1))/6\},\\
 J_*+\delta Z_*+(.5-\delta)l&\le\max\{m,(m+5l)/6\}.
 \end{aligned}
\]
For $l\ge N$ the second comparison of \eqref{VC:n20f:gaps}
excludes $A$, so $l\ge c_f$. This is impossible for $l\le m$
by the last comparison. For $l\ge m$ the first comparison of \eqref{VC:n20f:base}
excludes $m$, so $l\ge(3J_*-m/2+3\delta Z_*)/(1+3\delta)
\ge c_a$ by the second. Likewise the first inequality of
\eqref{VC:n20f:gaps} gives $2l<M$ for ordinary lengths from
$R_0+2\alpha l\le M$.

For an inverse length $l\le N$ put
$t=x\max\{0,\lfloor(N-l)/(2x)\rfloor-1\}$.
At fixed tuple \eqref{v4shift:product} applies for $t>0$, since
$l+2t\le N$. For $t=0$ use \eqref{v4shift:inverse}. By
\eqref{VC:n20f:both} and $(N-l)/2-t\le2x$,
\[
 R_0+\alpha(l+(N-l)/2)+(d-\delta)l\le A+5x/2 .
\]
Thus
\[
 \Sigma(I)\subset [0,r_*]\cup[c_a,11],\qquad
 r_*=\max\{.5,r_f-2(d-\delta)/\ell\}+12\varepsilon .
\]

Take $b_*=\max\Sigma(F)$. The alternative $.5$ gives
$b_*+r_*<c_a$ by \eqref{VC:n20f:prem}. For the other alternative,
if $2b_*\le.70m$ use $Y=.70m$ in \eqref{VC:n20f:gaps}.
Otherwise take the branch of \eqref{VC:n20f:sharp} which holds
at $b_*$. Denote it by $\Psi_i$ with $p_a=4,p_b=6$.
For $\delta\le y\le d$ we have
\[
 \begin{aligned}
 Z_*-\Psi_i(y)
    &=(Z_*-\Psi_i(\delta))\frac{h_+-p_i\delta}{h_+-p_i y}\\
    &\le(1.108-.70\cdot.942+40\varepsilon)\frac{1.04}{.92}<.509,\\
 \frac2\ell+\frac12\Psi_i'(y)
    &=\frac2\ell-\frac{p_i(Z_*-\Psi_i(y))}{2(h_+-p_i y)}
       >2-3\cdot.509/.92>0.
 \end{aligned}
\]
Consequently
\[
 b_*+r_*\le\Psi_i(d)/2+r_f+32\varepsilon<c_a .
\]
This contradicts Lemma~\ref{v4mix:gap}, since $c_a<2<10$
and $\sigma\ge.75-.020/2>.65$.
\end{proof}

\subsection{Transferring primes to the square divisor}\label{VC:n20f:forward}

We apply Lemma~\ref{VC:n20f:gap} as $w$ increases. The number of
prime sums removed varies from step to step. This changes
the integral in \eqref{VQ:pushf:incoming}--\eqref{VQ:pushf:F}.

Suppose \eqref{VC:n20f:moment} fails by a fixed positive power of
$U$ on a sequence. Take $h_\circ=0$ if there is no additional
factor. Use the rounding of \eqref{VQ:pushf:rounded},
\begin{equation}\label{VC:n20f:init}
 \begin{gathered}
 i_0=\max\{\lfloor a_0/x\rfloor,\lceil h_\circ/x\rceil\},\quad
 a_{\rm in}=i_0x,\quad \xi=x\lceil h_\circ/x\rceil-h_\circ,\\
 z_c=z_0+2a_{\rm in},\quad
 \tau=\theta_0-\Gamma_F,\quad T_0=4\tau-.000001-4\varepsilon,
 \quad P_{\rm in}=3/4+D_0/4+z_0/2 .
 \end{gathered}
\end{equation}
Since $x\lceil h_\circ/x\rceil\le2\varepsilon$ we have
$a_{\rm in}\le a_F$, even for $a_0<h_\circ$. Directly
\[
 \begin{gathered}
 -4x\le z_c-(1.5s-2G_0-.000001)\le6\varepsilon,\qquad
 a_{\rm in}<z_0,\quad z_c<.338,\quad 2z_0<D_0,\\
 P_{\rm in}-G_0-1\ge T_0/2-a_F>.0929,\qquad T_0>.20988,\\
 P_{\rm in}-G_0-(D_0+z_0+a_{\rm in})
 =.75s-z_c/2-G_0\ge.0000005-3\varepsilon .
 \end{gathered}
\]
In the proof of \eqref{v4tra:for} designate the additional sum, if present,
and $i_0-\lceil h_\circ/x\rceil$ prime sums. Their total length is
$a_{\rm in}-\xi$ and the remaining prime length is $z_0-a_{\rm in}$.
For the additional factor use the initial calculation in
the proof of Lemma~\ref{lem:v4short} exactly as in Section~\ref{VQ:pushf:forward}.
Extracting a divisor $b$ gives $q_b^{-1/2}$ and for an inverse
sum also the M\"obius factor and coprimality on the quotient.
After removing the powerful parts the surviving product $p$
is squarefree. Its decompositions are divisor choices, with at
most one further factor of length $\le h_\circ$. This sum is
exhausted or transferred before the second orbital summation.
The origins have exponents at most $1,D_0+z_0+a_{\rm in}-2\xi$.
We obtain $\mathcal M_1$ with lower exponent
$P_{\rm in}-G_0-w$ at $H=1$, $w\le a_{\rm in}$,
$D\le D_0$, $z\le z_c-3a_{\rm in}$. For $i_0=0$ this is
the original moment.

\paragraph{Choice of lengths.}
For $a=ix$, starting at $i_0$, stop at
$a_*=x\lfloor a_{\rm end}/x\rfloor$. Use
\[
 \begin{array}{c|cc}
    &\bar G&a_{\rm end}\\ \hline
 G_0\le .00238&.00238&.0284\\
 G_0>.00238&\Xi_F/4-\theta_0&a_+=.036881 .
 \end{array}
\]
Thus $G_0\le\bar G<.00353$. We prove a lower bound $f(a)$
for the least deficit $d_i$ at each step. For the first case
take $\beta=I_*=0$, $f=0$ until $a_*$ and $f(a_*)=.0151$.
In the second case put $f=\beta=I_*=0$ below $a_F$.
Set $a_1=.034528$. On the two remaining intervals put
\begin{equation}\label{VC:n20f:forwardpoly}
 \begin{gathered}
 \begin{array}{c|cc}
  a &\beta(a)&f(a)\\ \hline
  a_F+(a_1-a_F)t&0&F_1(t)\\
  a_1+(a_+-a_1)t&.1225t+.0165t^2&F_2(t)
 \end{array}
 \qquad(0\le t\le1),\\
 10^8 F_1(t)=352903+1580369t-104176t^2+5538t^3-293t^4,\\
 10^8 F_2(t)=1834341+144928t-12460t^2+497t^3,\\
 I_*(a)=\int_{a_F}^a f(y)(2+\beta'(y))\dd y-5\varepsilon .
 \end{gathered}
\end{equation}
Here $F_1(1)=F_2(0)$, $0<f<.020$, $0<f'<1$ and
$0\le\beta'<67$ on the two pieces, using one-sided
derivatives at $a_1$. In particular with
$\widehat\beta_i=x\lfloor\beta(ix)/x\rfloor$ the length
$t_i=2x+\widehat\beta_{i+1}-\widehat\beta_i$ satisfies
$2x\le t_i\le69x$ before the last step. Put
$I_i=\sum_{i_0\le j<i}t_jd_j$. If the earlier estimates hold,
$I_i\ge I_*(a)$. Indeed the error of the left sum for $2\dd y$
is at most $2x\sup f$, including the first jump. The error for
$\dd\beta$ is at most $x\beta(a)$ by the derivative bound since
$\beta$ is constant near that jump. Rounding the increments
by taking the differences of $\widehat\beta$ subtracts at most
$x\sup f$ by summation by parts.

\begin{lemma}[Increasing the square divisor]\leavevmode\label{VC:n20f:in}
\resultmark{Lemma}{Increasing the square divisor}
At each $a=ix$ up to $a_*$ there is a moment of lower exponent
$P-G$ at $H=1$ with
\begin{equation}\label{VC:n20f:incoming}
 \begin{aligned}
 E&=a-w\ge0,\quad y=S-s\ge0,\quad b=z_c-3a-\widehat\beta_i-z\ge0,\\
 G&=G_0-I_i-E/2-y/4-b/2,\\
 B'-2G&=z_c-s/2-2G_0-2a-\widehat\beta_i+2I_i\\
       &\ge T_0-2a-\beta(a)+2I_i .
 \end{aligned}
\end{equation}
The nonexceptional class can be chosen with $d_i\ge f(a)$.
The case $G_0\le.00238$ is impossible.
\end{lemma}

\begin{proof}
The first moment just constructed gives \eqref{VC:n20f:incoming}
at $i_0$. We prove the assertion by induction. The polynomial
bounds used in this proof are verified in
Section~\ref{VC:n20f:arithmetic}.

First $s-6a>2x$ up to $a_1$ by $.2125-6a_1>2x$.
On the last interval the previous step already gave
$G_{\rm old}\ge-3x$, so
\[
 G_0\ge I_{i-1}-3x\ge I_*(a)-38x,\qquad
 s-6a\ge4\tau+4I_*(a)-6a-152x>2x
\]
by $t_{i-1}d_{i-1}\le69x/2$ and
$4\tau+4I_*(a)-6a>300\varepsilon$.
The exceptional exponent $1/4+.71(D+z)$ is smaller than $P-G$
by $.5-.46\cdot.7875-.21\cdot.338-a_+/2-.00353>0$.
After excluding these pairs use \eqref{VC:n20f:back} with
$\bar D=\max(D,D_0-.02)$. We have
$1-\bar D\le s+.02<.30$ and
$1-\bar D-6w\ge s-6a>2x$. Also
\[
 B'-2G\ge T_0-2a-\beta(a)+2I_*(a)>.002 .
\]
The short alternative is therefore impossible. The other with
$d=0$ gives $P-G\le P+(\bar D-D)/4+3x$. If $\bar D>D$ then
$y=.02+\bar D-D$ and $G_0\ge.005-3x$, impossible. Hence
\begin{equation}\label{VC:n20f:inrange}
 \begin{gathered}
 -3x\le G\le\bar G-I_*,\qquad
 E+y/2+b\le2(\bar G-I_*+3x),\\
 S<.245,\qquad B'>.002-6x .
 \end{gathered}
\end{equation}
Put $V=1+2\tau-.000001-4\varepsilon-3a-\beta(a)$.
Then $D+z\ge V-y-b\ge V-4(\bar G-I_*+3x)$.
This exceeds $.98$ through $a_1$ and $.84$ afterwards.
On the last interval also
$z\ge V-1+.2125-2(\bar G-I_*+3x)>.061$.
Before the first positive bound these inequalities follow
directly from $a\le.0284$, $\beta=0$ and
$E+y/2+b\le.00706+6x$. Thus the required primes are available.

Choose the class of Section~\ref{VC:n20f:counts} and suppose
$d=d_i<f(a)$. Since $s/6>a/2+\bar G$, \eqref{VC:n20f:basic}
gives $v<.0075$ by
\[
 w/2+\bar G+2x<3.5\cdot.0075,\qquad
 w-B'/2+G+2x\le w+2x<5\cdot.0075 .
\]
Thus $.16<m-D<.30m$, $m-D-6Y_0\ge\min(S-6w,S-6v)>2x$,
and \eqref{VC:n20f:loss} gives $v<.00118$.
Take
\begin{equation}\label{VC:n20f:incol}
 \begin{aligned}
 k&=I_i-I_*+E+L+(y+b)/2,\\
 \ell\bar n&=1-2\tau+a-2I_*-2dV+\eta,\qquad n=\bar n-2k,\\
 J_*&=.5+\tau-a/2+I_*+k-v,\qquad
 Z_*=V-2k,\quad W_*=a-k-v .
 \end{aligned}
\end{equation}
Then $J-J_*=\theta-\tau$, $D+z\ge Z_*$, $Y_0\ge W_*$
and \eqref{VC:n20f:choice} holds. In fact
\[
 0\le k\le4\bar G+20\varepsilon<.0142,\quad
 .53<J_*<.574,\quad .84<\bar n<.94,\quad D<n<1-v
\]
by \eqref{VC:n20f:inrange}, $L\le G+3x$ and the bounds on
$\bar n$ below. Apply Lemma~\ref{VC:n20f:radical}. From
\eqref{VC:n20f:upper} we get $Q\le\max(Q_c,Q_e)$, with
\begin{equation}\label{VC:n20f:inupper}
 \begin{aligned}
 Q_c&=2a+4(\bar G-I_*)+4\cdot.94d-14v-3h+8\varepsilon,\\
 Q_e&=2a-6v-h .
 \end{aligned}
\end{equation}
Thus $Q+h<.164$ and $M>D$, $N>0$ by
$m-D\ge.2125-6\cdot.00118>.164$ and $N\ge m-2.5(Q+h)$.

For the lower bound on $Q$ use
\[
 -G+dB'\ge-\ell G_0+I_i+d(T_0-2a-\beta)+\ell(E/2+y/4+b/2).
\]
If $Q\le W$, multiply the first implication of
\eqref{VC:n20f:enlarge} by $h_+$, insert $w=a-E$, $n=\bar n-2k$
and use $2h_+dk\ge2d(E+L)$. This yields
\[
 d\{h_+\bar n-(T_0-a-\beta+2\bar G)\}\ge a/2-\bar G+I_*-\eta .
\]
The left side increases in $d$, since $\bar n>.84$ and
\[
 \partial_d(h_+\bar n)
 \ge2\cdot.84-1.04\cdot2(1.108-.84)/.96^2>0 .
\]
The inequality fails already at $d=f$ by the calculation below.
Therefore $Q>W$.

We have $h_+(m-D-6W-2x)\ge\mathcal L(a,d)$ where
\begin{equation}\label{VC:n20f:room}
 \begin{aligned}
 \mathcal L(a,d)={}&h_+(4\tau+4\bar G-6a-2\varepsilon)\\
                  &-12\{\ell\bar G-I_*-d(T_0-2a-\beta)+\eta\}.
 \end{aligned}
\end{equation}
Indeed $S\ge4\tau+4G_0$, $Y_0\le a$, $36-6h_+>0$ and
$4h_+-12\ell<0$. The derivative in $d$ is positive. On the
last interval it is at least
\[
 2(4\tau+4\bar G-6a_+-2\varepsilon)+24\bar G+12(T_0-2a_+-.139)>0.
\]
The lower limit $d=0$ suffices for $a\le.031$. For $a\ge.031$
we have $\mathcal L(a,d_c)>0$ with
\begin{equation}\label{VC:n20f:cut}
 d_c=\begin{cases}
 .010693(a-.031)/(a_1-.031),&.031\le a\le a_1,\\
 .010693+.001525t,&a=a_1+(a_+-a_1)t .
 \end{cases}
\end{equation}
Whenever $\mathcal L>0$, \eqref{VC:n20f:enlarge} gives
$Q\ge\min(Q_a,Q_b)$ with
\begin{equation}\label{VC:n20f:inlower}
 \begin{aligned}
 Q_a&=2a-2k-2v-\eta,\\
 Q_b&=\tfrac23(a+\tau+I_*-k)-2v-2\eta
     +\tfrac{2d}{3\ell}(T_0-2a-\beta+2I_*-6\varepsilon).
 \end{aligned}
\end{equation}
For $Q_a$ use $W\ge Y_0\ge a-k-v$. For $Q_b$ use
$W\le w+2(G-dB'+\eta)$, $w\ge a-k$,
$S-4G\ge4\tau+4I_*$ and $\ell B'\ge B'-2G-6x$, as in
\eqref{VQ:pushf:lowerin}. For $a\ge.031$ and $d\le d_c$ we may
always use \eqref{VC:n20f:op} to give
\begin{equation}\label{VC:n20f:ind}
                 Q\ge Q_d=2(a-k-v-d\bar n).
\end{equation}

We now verify the hypotheses of Lemma~\ref{VC:n20f:gap}.
Equation \eqref{VC:n20f:base} follows from
$.53+.98\cdot.48>1$ and
$3\cdot.53-.5>1+2\theta_0-3a_F\ge Z_*$.
Take $J_{\rm p}=J_*$. Through $a_1$ this follows from
\eqref{VC:n20f:delta} since $D+z>.98$ and $D_l<.98m$.
On the last interval $D+z>.84$, so first take
$u_0=J_*-.16d$. The tests in Section~\ref{VC:n20f:arithmetic}
give for $i=a,b$
\[
 B_i(u_0)\le B_i(J_*)+6\cdot.16d/h_+<Z_*-.000001,\qquad
 B_a(J_*)>.70m .
\]
By \eqref{VC:n20f:Bs} this implies $D_l<Z_*\le D+z$ for
$D_l<.98m$, including $D_l\le.70m$. Thus \eqref{VC:n20f:delta}
justifies $J_{\rm p}=J_*$ throughout. The bounds
$B(J_{\rm p})<.90$ and $.98<c_a<2$ give \eqref{VC:n20f:prem}.

Ordinarily use $X=W_*$. In the range of \eqref{VC:n20f:ind}
with $d>.0095$ we distinguish two cases. If
$Q\ge Q_d+.00125$ keep $X=W_*$ and use this stronger bound.
Otherwise take $X=Q$. To justify it, in this range the arithmetic
below gives $\bar n>.90$, $B(J_*)<.8000$.
Thus $D_l<.8001$ by \eqref{VC:n20f:Bs} and for each representative
\[
 \begin{aligned}
 P'&\ge a-k-v\ge.01562,\\
 c&=Q-P'<a-k-v-2d\bar n+.00125
         \le a_+-2\cdot.0095\cdot.90+.00125=.021031,\\
 m-D_l&>.99292-.8001=.19282 .
 \end{aligned}
\]
This proves \eqref{VC:n20f:comp}. For all these choices
\eqref{VC:n20f:gaps} holds by Lemma~\ref{VC:n20f:checks} below.
The contradiction proves $d_i\ge f(a)$.

For $a<a_*$ discard prime length $t_i$ at squared exponent
$(.5-d_i)t_i$ on this class. Enlarge positively and transfer
one further prime by \eqref{v4tra:for}. The old ideal occurs
through its symbol, coprimality and divisor multiplicity, so
its additional factor may remain in place as in
the proof of Lemma~\ref{lem:v4short}. Including the discard the origins
are at most $1-w+t_i/2$ and $D+z+w+x-t_i/2\le D+z+w$.
They are smaller than $P-G$ by $B'-2G>.002$ and
\[
 .75S-z/2-1.5w-G\ge.75s-z_c/2-G_0>0 .
\]
We obtain $w'-w\in\{0,x\}$, $D'\le D$, $z'\le z-t_i-x$ and
\[
 G'=G-t_id_i-(x-w'+w)/2-(D-D')/4-(z-t_i-x-z')/2 .
\]
This is \eqref{VC:n20f:incoming} at the next step. The copies of
prime sums used in estimating a class do not enter the transfer.

Finally if $G_0\le.00238$, at $a_*$ use $d_i\ge.0151$ in
\eqref{VC:n20f:basic} and \eqref{VC:n20f:incoming}. This gives
\[
 0\le(1-2\cdot.0151)\bar G-.0151(T_0-2\cdot.0284)+3\varepsilon
      <-.00000346 ,
\]
which is impossible.
\end{proof}

\subsection{Returning prime divisors}\label{VC:n20f:return}

On the last class in Lemma~\ref{VC:n20f:in} we remove all but a
prescribed small excess of prime sums. We first use the relation
between the changes in $S$ and $G$ given by \eqref{VC:n20f:choice}.
For the remaining prime divisors, the two estimates of
\eqref{v4op:counting} suffice without further use of the length sets.

\paragraph{Starting the return.}
We now have $G_0>.00238$. At $a_*=x\lfloor a_+/x\rfloor$ the
bounds for $d_i,I_i$ are at least
\[
 \begin{aligned}
 d_*&=F_2(1)-\varepsilon=.0196730599,\\
 I_{\rm end}&=I_*(a_+)-2\varepsilon
            =9714116054617/3000000000000000 .
 \end{aligned}
\]
Indeed $f'<1$ and $(2+\beta')f<1.38$ on the last interval.
Denote the lengths there by $D^*,z^*$, put
$S_0=1-D^*=s+y$, $w_0=a_*-E$, and write $G^*,b_{\rm old}$
for $G,b$ there. Use the constants
\begin{equation}\label{VC:n20f:rpars}
 \begin{gathered}
 b_0=.000393,\quad C=.0001922,\quad
 s_*=4(\tau+\bar G)=.223900,\\
 s_l=.22308,\quad s_h=.23131,\quad s_J=.223868,\qquad
 w_l=.03647,\quad w_h=a_+=.036881 .
 \end{gathered}
\end{equation}
Keep prime length $z_{\rm in}=x\lfloor(S_0/2-w_0+b_0)/x\rfloor$,
so $b'=z_{\rm in}-S_0/2+w_0\in[b_0-x,b_0]$.
This is possible since $B'_*:=z^*-S_0/2+w_0>.002-6x$.
Discard the other primes on the class with squared exponent
$(.5-d_*)(B'_*-b')$ before enlargement. For
$\lambda=\bar G-G_0$ this gives, as in \eqref{VQ:pushf:entry},
\begin{equation}\label{VC:n20f:entry}
 \begin{aligned}
 G_{\rm in}&=G^*-d_*(B'_*-b')\\
 &\le C_i-(1-2d_*)(\lambda+E/2+y/4+b_{\rm old}/2),\\
 C_i&=(1-2d_*)\bar G-I_{\rm end}-d_*(T_0-2a_+-.139-b_0)
      <.000191872<C .
 \end{aligned}
\end{equation}
Here $\beta(a_+)=.139$ and the coefficient of $I_i$ is
$-(1-2d_*)-2d_*=-1$. On that same class \eqref{VC:n20f:back}
with $d=0$ gives $G_{\rm in}\ge-3x$. Consequently
\begin{equation}\label{VC:n20f:box}
 \begin{gathered}
 \lambda+E/2+y/4\le\rho_0=(C+3\varepsilon)/(1-2d_*)<.000200073,
 \qquad E<.00041,\\
 w_l<a_+-\varepsilon-2\rho_0\le w_0\le w_h,\qquad
 s_l<s_*-4\rho_0\le s\le S_0\le\Xi_F+4\rho_0,\\
 \Xi_F+4\rho_0+4(C+3\varepsilon)<s_h,\qquad
 s_J<s_*-8d_*\rho_0 .
 \end{gathered}
\end{equation}

\paragraph{The sequence of return estimates.}
Restart the index at $i=0$ with $r=ix$ and stop at
$i_*=\lfloor.024/x\rfloor$. Following \eqref{VQ:pushf:rstate},
maintain a lower exponent $P-G$ with
\begin{equation}\label{VC:n20f:rstate}
 \begin{aligned}
 H&=1-6r,\quad w=w_0-r,\quad D=D^*-\Delta_D,\quad
 z=z_{\rm in}-2r-\Delta_z,\\
 S&=S_0+\Delta_D-6r,\qquad B'=b'-\Delta_D/2-\Delta_z,\\
 G&=G_{\rm in}-2x\sum_{j<i}d_j-\Delta_D/4-\Delta_z/2 .
 \end{aligned}
\end{equation}
Here $\Delta_D,\Delta_z\ge0$ are the additional shortenings,
and $d_j$ now denotes the least deficit at a return step.

For $r<.008$ put $f_R(r)=u_0-u_1t-u_2t^2$ with
$r=r_0+(r_1-r_0)t$, $0\le t<1$, using
\begin{equation}\label{VC:n20f:returnpoly}
 \begin{array}{cc|ccc}
 r_0&r_1&u_0&u_1&u_2\\ \hline
 0&.0008&.01960&.00045&0\\
 .0008&.0024&.01915&.00448&.00012\\
 .0024&.0054&.01455&.00883&.00032\\
 .0054&.008&.00540&.00335&.00012
 \end{array}
\end{equation}
For $.008\le r<.024$ take $f_R$ constant on
$[r_0,r_0+.002)$, with the integer $k$ for the matrix estimate
as follows.
\begin{equation}\label{VC:n20f:matrixpars}
 \begin{array}{c|rrrrrrrr}
 r_0&.008&.010&.012&.014&.016&.018&.020&.022\\ \hline
 k&32&35&38&41&45&51&57&66\\
 10^6 f_R&1660&1430&1230&1050&880&710&560&430
 \end{array}
\end{equation}
This function is decreasing, with only downward jumps. Write
$I_R(r)=2\int_0^r f_R(t)\dd t$.
If all earlier estimates hold, $2x\sum_{j<i}d_j\ge I_R(r)$
by the left sum. With $\widehat w=w_h-\varepsilon-r$,
\eqref{VC:n20f:entry}--\eqref{VC:n20f:rstate} give
\begin{equation}\label{VC:n20f:joint}
 \begin{aligned}
 \widehat w-E&\le w\le w_h-r-E,\qquad G\le C-I_R(r)-.48E,\\
 s/4-G&\ge s_*/4-2d_*\lambda-C+.48E+I_R(r)\\
      &\ge s_J/4-C+.48E+I_R(r).
 \end{aligned}
\end{equation}

\begin{lemma}[Bounds throughout the return]\leavevmode\label{VC:n20f:ranges}
\resultmark{Lemma}{Bounds throughout the return}
Assume \eqref{VC:n20f:rstate} at $0\le i\le i_*$ and the bounds
$d_j\ge f_R(jx)$ at earlier steps. Then
\begin{equation}\label{VC:n20f:rbox}
 \begin{gathered}
 -3x\le G\le C,\qquad \Delta_D/4+\Delta_z/2\le C+3x,\qquad
 s_l-6r\le S\le s_h-6r,\\
 w_l-r\le w\le w_h-r,\qquad
 0<B'\le b_0,\quad B'-2G>.000005,\quad z>3x,\\
 D+z\le H-s_l/2-w_l+4r+b_0\le H .
 \end{gathered}
\end{equation}
For $i<i_*$ choose a nonexceptional class as in
Section~\ref{VC:n20f:counts}. If $d_i<f_R(r)$, then
$L<.000194$ and $v<.000065$.
\end{lemma}
\begin{proof}
Write $S_-=s_l-6r$, $w_-=w_l-r$, $w_+=w_h-r$ and $v_0=.0075$.
By substitution at $r=0,.024$ the following affine inequalities
hold throughout.
\begin{equation}\label{VC:n20f:affine}
 \begin{gathered}
 .04H>w_+,\qquad s_h-6r+.02<.30H,\qquad S_--6w_+>2x,\\
 S_-/2-w_+-b_0/2-C>3x,\qquad w_--v_0>.004,\\
 S_-/6>w_+/2+C,\qquad w_+/2+C+2x<3.5v_0,\qquad w_++2x<5v_0,\\
 S_--6v_0>.03,\qquad s_h-6r<.30(H-6v_0).
 \end{gathered}
\end{equation}
Already $B'-2G\ge b_0-x-2C>.000005$ since the shortenings
cancel, and $B'\le b_0$. The upper bound for $D+z$ follows
from $H-S/2-w+B'$. Thus the exceptional exponent is at most
$.96H<H-w$. Remove these pairs before taking
$\bar D=\max(D,D^*-.02)$ in \eqref{VC:n20f:back}. We have
$6w+2x<H-\bar D<.30H$ by \eqref{VC:n20f:affine}.
The short alternative is too small and the long alternative
gives $P-G\le P+(\bar D-D)/4+3x$. If $\bar D>D$ then
$\Delta_D=.02+\bar D-D$ and $G_{\rm in}\ge.005-3x>C$.
This proves the lower bound for $G$, hence the bounds on the
shortenings, $S$ and $B'$. Also $z=S/2-w+B'>3x$.

At a failed estimate use \eqref{VC:n20f:basic} and
\eqref{VC:n20f:affine} to give $L\le C+3x$ and $v<v_0$.
Then $.03<m-D<.30m$, $Y_0=w-v>.004$ and
$m-D-6Y_0=S-6w>2x$. Thus \eqref{VC:n20f:loss} gives
$L+3v\le C+5x$, as required.
\end{proof}

\begin{lemma}[The first part of the return]\leavevmode\label{VC:n20f:early}
\resultmark{Lemma}{The first part of the return}
Under Lemma~\ref{VC:n20f:ranges} for $i<i_*$ and $r<.008$ we have
$d_i\ge f_R(r)$.
\end{lemma}
\begin{proof}
Suppose $d=d_i<f_R(r)$. Retain the dependence of the two
estimates in \eqref{VC:n20f:choice} on the same quantity $k_R$.
Put
\begin{equation}\label{VC:n20f:rcol}
 \begin{aligned}
 k_R&=\theta-\tau+y/4+(\Delta_D+\Delta_z)/2,\\
 V&=H-s_*/2-w_h+4r+b_0-\varepsilon,\qquad Z_*=V-2k_R,\\
 J_b&=H/2+s_J/4-w_h/2-C-r+I_R(r),\\
 J_0&=J_b+.98E+L+k_R,\qquad J_*=J_0-v,\\
 J_{\rm p}&=J_*-d(H-Z_*),\qquad W_*=\widehat w-E-v,\\
 \ell n&=2(H-J_0-dZ_*)+\eta .
 \end{aligned}
\end{equation}
We have $0\le k_R\le\Gamma_F+\rho_0+2(C+3\varepsilon)<.00205$
by \eqref{VC:n20f:box} and \eqref{VC:n20f:rbox}. Since
\[
 S=s_*+4(\theta-\tau)-4\lambda+y+\Delta_D-6r,\qquad
 B'=b'-\Delta_D/2-\Delta_z,
\]
we obtain $D+z=H-S/2-w+B'\ge Z_*$. In the other direction
\eqref{VC:n20f:entry} and \eqref{VC:n20f:rstate} give
\[
 \begin{aligned}
 S/4-G\ge{}&s_*/4-2d_*\lambda-C+I_R(r)-3r/2+.48E\\
           &+k_R+(1-2d_*)(y/4+b_{\rm old}/2)\\
 \ge{}&s_J/4-C+I_R(r)-3r/2+.48E+k_R .
 \end{aligned}
\]
Thus $J\ge J_*$ and $Y_0\ge W_*$. The arithmetic below gives
\[
 .875<n<.94<H-v,\qquad n'-D-z>.046,\qquad
 n'=D+x\lfloor(n-D)/x\rfloor .
\]
In particular $D<n$ and \eqref{VC:n20f:choice} holds.

If $Q\le W$, use \eqref{VC:n20f:enlarge} with $Y_0=w-v$.
Since
\[
 w-L-v-W/2-(w/2-G-\eta)
    =5v/2+dB'+2d(G-3v-L-dB'+\eta)/h_+\ge0 ,
\]
we would have $nd\ge w/2-G-\eta$. By \eqref{VC:n20f:joint}
this contradicts the inequality
\begin{equation}\label{VC:n20f:rlabel}
       \ell(\widehat w/2-C-\eta+I_R(r)-.02E-nd)>0
\end{equation}
verified below. Thus $Q>W$. For the next bound we use the last
inequality in \eqref{VC:n20f:joint}. Indeed
$W\le w-v+2(G+\eta)$, whence
\[
 \begin{aligned}
 m-D-6W&\ge s-6w_h-12(G+\eta)\\
        &\ge s_J-4C-8G-6w_h-12\eta\\
        &\ge s_J-6w_h-12(C+\eta)=.00027548>2x .
 \end{aligned}
\]
For $r<.0054$ use \eqref{VC:n20f:enlarge} to obtain
$Q\ge\min(Q_a,Q_b)$, and for $.0054\le r<.008$ use
\eqref{VC:n20f:op} to obtain $Q\ge Q_d$, where
\begin{equation}\label{VC:n20f:rlower}
 \begin{aligned}
 Q_a&=2(\widehat w-E)-2v-2\eta,\\
 Q_b&=2\widehat w/3+s_J/6-r-2(C-I_R(r))/3-.35E-2v-2\eta,\\
 Q_d&=2(\widehat w-E-L-v-nd).
 \end{aligned}
\end{equation}
For $Q_b$ use $Q\ge 2w/3+(s-4G)/6-r-2v-2\eta$ and
$-2/3+2\cdot.48/3>-.35$, as in \eqref{VQ:pushf:rlower}.
For the upper bounds \eqref{VC:n20f:upper} gives
$Q\le\max(Q_c,Q_e)$ with
\begin{equation}\label{VC:n20f:rupper}
 \begin{aligned}
 Q_c&=2(w_h-r)+4C+4nd-14v-3h+8\varepsilon,\\
 Q_e&=2(w_h-r)-6v-h .
 \end{aligned}
\end{equation}
In particular $Q+h<.151$ by $n<.94$ and $d<.020$.
Since $m-D\ge s_l-6\cdot.008-6\cdot.000065>.151$,
we have $M>D$ and $N>0$.

Here $H\ge.952$ and $m>.95161$. For $D_l<.98m$ the inequality
$D_l\le H$ justifies $J_{\rm p}$ by \eqref{VC:n20f:delta}.
The checks below give \eqref{VC:n20f:base},
$B_a(J_{\rm p})>.70m$ and $B(J_{\rm p})<.84$. Also
\[
 2>c_a\ge\frac{3J_{\min}-.5}{1.06}>.94,\qquad
 J_{\min}=.952/2+s_J/4-w_h/2-C-.008-.000065 .
\]
Thus \eqref{VC:n20f:prem} holds. Finally Lemma~\ref{VC:n20f:checks}
gives \eqref{VC:n20f:gaps} with $X=W_*$. This contradicts
Lemma~\ref{VC:n20f:gap}.
\end{proof}

\begin{lemma}[The second part of the return]\leavevmode\label{VC:n20f:late}
\resultmark{Lemma}{The second part of the return}
Under Lemma~\ref{VC:n20f:ranges} for $i<i_*$ and $r\ge.008$ we
have $d_i\ge f_R(r)$.
\end{lemma}
\begin{proof}
Suppose $d=d_i<f_R(r)$ and put
\[
 T_c=s_J/4-w_h/2-C-r,\qquad g_0=w_l-r-C-5\varepsilon,\qquad
 u_0=Hf_R(r).
\]
By \eqref{VC:n20f:basic}, \eqref{VC:n20f:loss} and \eqref{VC:n20f:joint},
\[
     j=g+R\ge H/2+T_c-v,\qquad g\ge w-L-v\ge g_0 .
\]
Use the restored prime sum on each distinct $u_*$ as in
Lemma~\ref{VC:n20f:radical}, now with $N_c/x$ copies for
$N_c=x\lfloor H/x\rfloor$. By Theorem~\ref{v4op:matrix}, Lemma~\ref{v4op:columns} and \eqref{v4op:counting} both matrix estimates apply with $\omega=N_cd\le u_0$.
On each interval of \eqref{VC:n20f:matrixpars} the following
differences are affine in $r$. Substitution at the two ends
using that interval's values gives
\begin{equation}\label{VC:n20f:tail}
 \begin{aligned}
 T_c-.000065-u_0-\varepsilon&>.01290,\\
 T_c+g_0-(k+2)u_0&>.00049769,\\
 (k/2+3)g_0+T_c-H/2-(k+4)u_0&>.00043809 .
 \end{aligned}
\end{equation}
In particular
\[
 j+N_c/2-N_cd>H\ge\max(N_c,A+2Q,A+Q+g),
\]
since $g\le Q$. The first matrix estimate gives $Q\ge2(g-u_0)$.
Consequently
\[
 R-A/2\ge T_c+Q-g+2v\ge T_c+g-2u_0,\qquad
 A-R\le H/2-T_c-3g+4u_0 .
\]
The second estimate requires
\[
 g-u_0\le\max\{g/2+(A-R)/k,\ g+(A/2-R)/k\}.
\]
The two alternatives contradict the last and the second
inequalities of \eqref{VC:n20f:tail}, respectively.
\end{proof}

\subsection{Rational inequalities and conclusion}\label{VC:n20f:arithmetic}

We verify the inequalities used in Lemmas~\ref{VC:n20f:in}
and~\ref{VC:n20f:early}. The lower bounds for the radical come from
\eqref{VC:n20f:inlower}, \eqref{VC:n20f:ind} and \eqref{VC:n20f:rlower}.
When an additional square divisor occurs, we treat separately
the case $Q<Q_d+.00125$.

\begin{lemma}[Verification of the inequalities]\leavevmode\label{VC:n20f:checks}
\resultmark{Lemma}{Verification of the inequalities}
Use \eqref{VC:n20f:incol} and \eqref{VC:n20f:rcol} on their respective
intervals with $0\le d\le f$ or $0\le d\le f_R$. The auxiliary
scalar bounds in the proofs of Lemmas~\ref{VC:n20f:in}
and~\ref{VC:n20f:early} hold on the ranges specified there.
With the corresponding lower and upper bounds on $Q$ and the
indicated choice of $X$, they imply \eqref{VC:n20f:gaps}.
\end{lemma}
\begin{proof}
We compute the lower bounds using Bernstein coefficients.
All terminating decimals denote rational numbers.
For a polynomial $P$ in $t,u\in[0,1]$ with power coefficients
$p_{ij}$ and bidegree at most $(m_1,m_2)$ its Bernstein
coefficients are
\begin{equation}\label{VC:n20f:bern}
 b_{ab}=\sum_{i\le a,\ j\le b}p_{ij}
 \frac{\binom ai\binom bj}{\binom{m_1}i\binom{m_2}j}
 \quad(0\le a\le m_1,\ 0\le b\le m_2).
\end{equation}
As in \eqref{VQ:pushf:bern}, $P\ge\min b_{ab}$ by the binomial
theorem. Equivalently multiply the arrays
$b_{ab}\binom{m_1}a\binom{m_2}b$ by convolution and add them
after increasing degrees by powers of $t+(1-t)$ and $u+(1-u)$.
Either calculation uses rational arithmetic only.

Use the two intervals in \eqref{VC:n20f:forwardpoly} and the
single interval $[.0284-\varepsilon,.0284]$ with $f=.0151$,
$I_*=\beta=0$. On the return take the four intervals of
\eqref{VC:n20f:returnpoly}. Interpolate each interval affinely in
$t$ and set $d=uf$ or $d=uf_R$. Integrate \eqref{VC:n20f:forwardpoly}
by multiplying $F_i(t)$ by $2\Delta a+d\beta/dt$ before
integration in $t$, where $\Delta a$ is the interval length.
Use $2\Delta r$ as multiplier for $I_R$. Carry the preceding
integral to each new interval.

\paragraph{Auxiliary inequalities.}
For the incoming estimates put $k,v$ at the corners of
$[0,.0142]\times[0,.00118]$. On the return put $E,L,k_R,v$
at the corners of
\[
 [0,.00041]\times[0,.000194]\times[0,.00205]\times[0,.000065].
\]
The expressions below are affine in these variables. Clear
denominators $h_+$ in $B_i$, and $\ell$ in $n,\bar n$.
For $f,f'$ use $F_i,.020-F_i,F_i',\Delta a-F_i'$.
On the incoming intervals test the differences in
\[
 \begin{gathered}
 4\tau+4I_*-6a>300\varepsilon,\quad
 T_0-2a-\beta+2I_*>.002,\quad .84<\bar n<.94,\\
 V-4(\bar G-I_*+4\varepsilon)>
 \begin{cases}.98,&a\le a_1,\\ .84,&a\ge a_1,\end{cases}\\
 V-1+.2125-2(\bar G-I_*+4\varepsilon)>.061\quad(a\ge a_1).
 \end{gathered}
\]
For the test excluding $Q\le W$ use
\[
 \ell\{a/2-\bar G+I_*-\eta+d(T_0-a-\beta+2\bar G)\}
       -dh_+(\ell\bar n)\qquad(d=f).
\]
For $\mathcal L$ in \eqref{VC:n20f:room} test $d=0$ in the
low case and on $[a_F,.031]$, then $d=d_c$ on
$[.031,a_1]$ and $[a_1,a_+]$.
On the return test $.875<n<.94$,
$n>H-s_l/2-w_l+4r+b_0+.046+\varepsilon$ and
\eqref{VC:n20f:rlabel}. On both paths use
\[
 \begin{gathered}
 J_*+.98\alpha m>m,\qquad 3J_*-m/2>Z_*,\\
 B_a(J_{\rm p})>.70m,\quad
 B_i(J_{\rm p})<\begin{cases}.90&\text{incoming},\\ .84&\text{returning},\end{cases}
 \qquad\Psi_a(d;W_*)>.70m .
 \end{gathered}
\]
For the last inequality multiply by $h_+-4d$.
Also test $B_i(J_*)+6\cdot.16d/h_+<Z_*-.000001$ on the
incoming intervals, multiplying by $h_+$. On the two intervals
with $d=ud_c$ test $\bar n>.90$ and $B_i(J_*)<.8000$.

\paragraph{The four length inequalities.}
In \eqref{VC:n20f:gaps} replace $q$ by $h$ in $Q_1$. This weakens
the last three comparisons, with coefficients of $Q_1$ in the
differences before clearing equal to $-\ell,-1,-5/(2h_3)$.
For the third comparison write $Y=Y_1/Y_2$ as in
\eqref{VC:n20f:psi}, with $Y_2=h_+-4d$ or $h_+-6d$, respectively,
and $Y_2=1$ for $.70m$. Test the polynomials
\begin{equation}\label{VC:n20f:cleared}
 \begin{aligned}
 P_1&=\ell(2R_0-h_+M),\\
 P_2&=\ell(2R_0-A-Q_1-2dN),\\
 P_3&=\ell^2h_3Y_2(c_a-Y/2-r_f),\\
 P_4&=\ell h_+h_3(c_f-B_i(J_{\rm p}))\qquad(i=a,b).
 \end{aligned}
\end{equation}
The first three differences before clearing have coefficients
$2d,\ 1/2+5d,\ 6/\ell-5/2$ in $Q$, with a further
$h_+/(h_+-4d)$ in the third for $Y=\Psi_a(d;Q)$.
The last coefficient is $-7/(4h_3)$. Hence for $P_4$ substitute
$Q_c,Q_e$ separately from \eqref{VC:n20f:inupper} or
\eqref{VC:n20f:rupper}. For $P_1,P_2,P_3$ take the following
lower bounds.

\begin{itemize}
\item On all incoming intervals use both $Q_a,Q_b$ of
\eqref{VC:n20f:inlower} with $X=W_*$. On the return use both
$Q_a,Q_b$ of \eqref{VC:n20f:rlower} on the first three intervals
and $Q_d$ on the fourth, with $X=W_*$.
\item For $.031\le a\le a_+$ take $d=ud_c$ on the two pieces
of \eqref{VC:n20f:cut}. Test $Q_d+.00125$ with $X=W_*$ and
$Q_d$ with $X=Q$, using \eqref{VC:n20f:ind}.
\item Also use $Q_d$ of \eqref{VC:n20f:ind} with $X=W_*$
and $d=u\min(.0095,d_c)$. Split $[.031,a_1]$ at
$.031+(a_1-.031)\cdot.0095/.010693$ to do this.
\end{itemize}
For $X=W_*$ the test at $.70m$ follows from
$\Psi_a(d;W_*)>.70m$. For $X=Q$ include it separately.

After these substitutions the polynomials are affine in
$k,v,h$ or in $v,h,E,L,k_R$, respectively. Test each constant
and slope by setting all variables to zero, then one in turn
to one and subtracting the constant. In the case $X=Q$ use
the four incoming corners in $k,v$ with $h=0$ instead. The
three coefficients of $h$ before clearing are $h_+$,
$1/2+3d$ and $4/\ell-3/2$, all positive.

For precision, the following lower bounds for the minima are
rounded down. In \eqref{VC:n20f:bern} the sums range over both
variables, including for each constant and slope just described.
\[
 \begin{array}{lr}
 \text{polynomials tested}&\text{lower bound}\\ \hline
 F_i,\ .020-F_i,\ F_i',\ \Delta a-F_i' &.0003269\\
 \text{incoming scale differences and bounds for }\bar n&.00155\\
 \text{test excluding }Q\le W\text{ on the incoming path}&.00000009355\\
 \mathcal L(a,0)\text{ on the low interval and }[a_F,.031]&.0003979\\
 \mathcal L(a,d_c)&.00001804\\
 \text{return scale differences and bounds for }n&.00532\\
 \eqref{VC:n20f:rlabel}&.00005073\\
 \eqref{VC:n20f:base},\ B_a(J_{\rm p})>.70m,\ \Psi_a(d;W_*)>.70m&.00767\\
 \text{upper bounds } .90,\ .84\text{ for } B_i(J_{\rm p})&.04027\\
 Z_*-.000001-B_i(J_*)-6\cdot.16d/h_+\text{ after clearing}&.05422\\
 \bar n>.90,\ B_i(J_*)<.8000\text{ for }d\le d_c&.0000056\\
 \eqref{VC:n20f:cleared}\text{ on the incoming path}&.00004706\\
 \eqref{VC:n20f:cleared}\text{ on the return}&.00022686
 \end{array}
\]
The factors used to clear $P_3,P_4$ are positive and below
two. The last two bounds therefore imply
\eqref{VC:n20f:gaps} with the stated multiples of $\varepsilon$.
\end{proof}

\begin{proof}[Completion of the proof of Lemma~\ref{VC:n20:F}]
By Lemma~\ref{VC:n20f:in} we may start the return at
\eqref{VC:n20f:entry}. At each $i<i_*$ Lemmas~\ref{VC:n20f:early}
and~\ref{VC:n20f:late} give $d_i\ge f_R(r)$. Discard two prime
sums on the class at squared exponent $x-2xd_i$ and enlarge
positively. Since $w\ge w_l-.024=.01247$ a prime of length
$x$ can be removed from $p$ without disturbing its additional
factor. Apply Lemma~\ref{v4tra:oneblock}, \eqref{v4tra:one} at $H\ge2w$ and
prime length $z-2x$. This estimate applies to $\mathcal M_1$
by Cauchy's inequality over the removed prime at fixed remaining
divisor, as in the proof of \eqref{VQ:pushf:rstate}. The two origins including
the discard have upper exponents $H-w+x$ and $D+z+w+2x$.
Both are strictly smaller than $P-G$ by \eqref{VC:n20f:rbox} and
\[
 P-G-(D+z+w)=T-B'/2-G\ge (s_l-6r)/2-(w_h-r)-b_0/2-C>3x .
\]
The remaining term has exterior exponent $4x$ in addition
to the initial discard, so the next moment has lower exponent $P-G-5x+2xd_i$
at $H'=H-6x$, $w'=w-x$, $D'\le D$ and $z'\le z-2x$.
Thus
\[
 G'=G-2xd_i-(D-D')/4-(z-2x-z')/2 ,
\]
which proves \eqref{VC:n20f:rstate} at $i+1$.

At $i_*$ use Lemma~\ref{VC:n20f:ranges} again. The left sum
dominates the integral also at downward jumps. Since
\[
 I_R(.008)=41079/250000000,\qquad I_R(.024)=49029/250000000 ,
\]
we obtain
\[
 -3x\le G\le C-I_R(.024)+2xf_R(0)<-3x .
\]
This proves the contradiction.

We take the limits in the order of Section~\ref{VQ:pushf:checks}.
Fix $x$ and the original counts before taking the sequence of
scales. The numbers of transfers and possible repetitions are
then bounded independently of $U$. At each scale use the
majorants in Section~\ref{v4tra:section}. Truncate the Fourier expansions
and sum over the remaining divisors before selecting common
dyads and tests. There are $U^{o(1)}$ remaining choices.
For a geometric mean take the larger moment. Pass to
subsequences for the surviving factors, lengths, sectors and
class data. Fix each auxiliary integer from the limiting data
before applying its moment estimate. At equality in a length
constraint first allow an arbitrarily small fixed increase of
the upper lengths and then decrease it to zero. The common
real part is fixed before the length sets are refined. Such
refinements serve only to rule out failure on the original class.

For converging lengths use the counts in \eqref{VC:n20f:init} and
the stopping indices of the limiting problem. If the local
estimate with exponent increased by $\epsilon$ were false,
successive counterexamples in shrinking neighborhoods with
increasing derivative orders and scales would give a sequence
of the type just excluded. This proves both uniformity
assertions of Lemma~\ref{VC:n20:F}.
\end{proof}

\section{The inverse moment with complementary square divisors}\label{VC:n20:inverse}

In this section we prove the inverse estimate used in
Section~\ref{VC:n20:compare}. We treat a central inverse sum multiplied by
several short prime sums. To extend the range of Lemma~\ref{VQ:pushi:main},
we retain the set of square divisors throughout the first part
of the proof. When the higher powers supply a complementary
divisor, we may return it immediately and continue at a smaller height.
At the last such operation we change the exponent of the outer sum.

\begin{lemma}[Inverse moment]\leavevmode\label{VC:n20:I}
\resultmark{Lemma}{Inverse moment}
Assume the results listed in~\ref{hyp:v4}. Let
$K\supset\mu_{12}$ and use the exterior ideals, prescribed
generators, unit sectors and orientation of Section~\ref{v4shift:setup}, Section~\ref{v4tra:section} and Lemma~\ref{lem:inverse20}, with varying factor $\overline{\chi_a[u]}$
throughout, extended by zero on nonunits. The fixed unitary Hecke
characters may differ or repeat. Each is unramified outside $S_K$
and nontrivial on the connected norm-one component. For the
inverse character $\Phi$ assume that
$\Phi\bar\Lambda\overline{G_{\rm fin}}$ has nonzero angular weight
at some complex place. In each sum the scale, smooth test on a
fixed compact annulus and omitted primes are common to all $u$,
with the product of the omitted primes of polynomial norm.
The constants and lengths satisfy
\begin{equation}\label{VC:n20i:range}
\begin{gathered}
 \Xi_I=.232330,\qquad \Gamma_I=.001450,\qquad a_I=.012,\\
 s\ge .213,\qquad .00044\le\gamma\le\Gamma_I,\qquad
 s+4\gamma\le\Xi_I,\\
 D_0=1-s,\qquad G_0=s/4-11/204+\gamma,\qquad
 z_c=1.5s-2G_0-.00001 .
\end{gathered}
\end{equation}
Fix $0<x\le X=10^{-10}$. Take multiples $z_0,a_0$ of $x$ with
$|z_0-z_c|\le2x$, $0\le a_0\le a_I$, and put
$z_{\rm in}=z_0-2a_0=n_0x$. For a central inverse sum $I$ of
length $D_0$ and central prime sums $Q_j$ of length $x$ we have
\begin{equation}\label{VC:n20i:goal}
 \sum_{0<q_u\le U}\left|I(u)\prod_{j=1}^{n_0} Q_j(u)\right|^2
 \le U^{3/4+D_0/4+z_{\rm in}/2-G_0+o(1)} .
\end{equation}
The lengths may tend to the indicated values with $n_0$ fixed,
and the seminorms of each fixed order may be $U^{o(1)}$. With
any fixed positive addition to the exponent the bound holds in
a neighborhood of the limiting lengths, for test functions with
derivatives bounded by one through some finite order.
\end{lemma}

\subsection{Two operations on square divisors}

For the proof of \eqref{VC:n20i:goal} we vary the outer exponent in
\eqref{v4tra:norms}, \eqref{v4tra:one}. For an auxiliary squarefree ideal $p$ of
length $w$ at height $H\ge 2w$, let $E(p)$ be the sum of squares
in \eqref{v4tra:norms}, with argument $up^2$, $q_u\le U^{H-2w+o(1)}$,
one inverse sum of length $D$ and prime sums of total length $z$.
We can restrict to a set of pairs $(u,p)$. Put
\begin{equation}\label{VC:n20i:norm}
\begin{aligned}
 \mathcal R_\theta&=U^{-\theta w}
        \left(\sum_p E(p)^\kappa\right)^{1/\kappa},
 &\kappa&=1/(1+\theta),\qquad 0\le\theta\le1,\\
 S&=H-D,\qquad T=S/2-w,\qquad B=z-T,
 &P&=H-w+B/2 .
\end{aligned}
\end{equation}
Thus $\mathcal R_1=\mathcal M_1$ and $\mathcal R_0=\mathcal M_2$.
If the set of $p$ occurring has cardinality $U^{w-L+o(1)}$, then
$L\ge0$ and H\"older gives
\begin{equation}\label{VC:n20i:holder}
 \mathcal R_1\al U^{-(1-\theta)L}\mathcal R_\theta,\qquad
 \mathcal R_\theta\al U^{-\theta L}\mathcal M_2 .
\end{equation}
Here and below $\al$ allows a factor $U^{o(1)}$. All lengths and
exponents are limiting logarithms to base $U$.

Suppose \eqref{VC:n20i:goal} fails. At the start $H=1$, $w=0$, $p=1$,
$D=D_0$, $z=z_{\rm in}$ and $G=G_0$. Along a subsequence the
exponent of $\mathcal R_1$ strictly exceeds $P-G$. We maintain
such a strict inequality for the indicated $\mathcal R_\theta$.
At a supremum retain at least half the current excess. For fixed $x$
there are boundedly many operations, as proved below. Fix bounds for
their numbers, for the powers of the prime sums and for the moment
orders before letting $U$ tend to infinity. At each selection take
subsequences for the limiting exponents and choices from the finite
lists. In particular an order chosen from a limiting exponent is
fixed on the subsequence to which its estimate is applied. We use
Lemma~\ref{lem:two20} and Section~\ref{v4tra:section} for the common tests, including
the case of distinct fixed characters. Use the actual dyadic
scales in the transformations. At equality in a length condition
of \eqref{v4shift:product} first enlarge the free length and the upper
bound for the prime lengths by arbitrarily small fixed amounts
and then let these amounts tend to zero, as in Section~\ref{v4tra:section}.
A factor reduced to a unit may be represented by a unit mass.
A nonzero integral index of strictly negative limiting length
gives an empty sum.

\begin{lemma}[Returning a divisor]\leavevmode\label{VC:n20i:operations}
\resultmark{Lemma}{Returning a divisor}
For $p=p_0 f$ with one prescribed decomposition per $p$ and $f$ of
length $c$, \eqref{v4tra:one} holds for $\mathcal R_\theta$. The
two origin exponents are at most $H-w$ and $D+z+w+3c$. The
remaining term has exterior exponent $4c$, height $H-6c$, and
auxiliary ideal $p_0$ of length $w-c$, with $D'\le D$, $z'\le z$.

There is a second form. On a set of pairs write, on ideals,
\[
 up^2=u_*b^6,\qquad u_*=\prod_{i=1}^5u_i^i,\qquad
 p'=p/(p,b),\quad f=(u_2u_3u_4u_5)/p' ,
\]
where the $u_i$ are squarefree and pairwise coprime. Write $v,y,c$
for the lengths of $b,(p,b),f$, respectively, and $h=c+v$.
Assume $m=H-6v-2(w-y)-2c\ge0$. From a strict lower exponent
$P-G$ for $\mathcal R_\theta$ one obtains a strict lower exponent
\begin{equation}\label{VC:n20i:inner}
                   P-G-(1+\theta)v+\theta y
\end{equation}
at some fixed $b$, with outer ideal $p'$ and joint inner sum
over $u',f$ where $u_*=u'(p'f)^2$. The two origin exponents
there are at most
\begin{equation}\label{VC:n20i:comporig}
 H-6v-(w-y)-c,\qquad D+z+w-y+4c .
\end{equation}
If both are excluded, the remaining term has exterior exponent
$4c$, height $H-6h$, outer ideal $p'$ of length $w-y$, and
$D'\le D$, $z'\le z$. The set of $p'$ can be restricted to the
projection of the original pairs at this $b$.
\end{lemma}

\begin{proof}
For the first form use
\[
 \sum_f E(p_0f)^\kappa\al
 U^{(1-\kappa)c}\left(\sum_f E(p_0f)\right)^\kappa
\]
at each $p_0$. After taking the outer power, $U^{\theta c}$
changes the normalization to $U^{-\theta(w-c)}$.
For the second form, $(p')^2\mid u_*$, so $p'$ divides
$u_2u_3u_4u_5$. Partition the positive inner sum by $b$.
The inequality $(\sum_b E_b)^\kappa\le\sum_b E_b^\kappa$
and the bound $U^{v+o(1)}$ for the number of $b$ give the
subtraction $v/\kappa$ in \eqref{VC:n20i:inner}. With $b$ fixed,
the possibilities for $p$ over $p'$ have divisor multiplicity,
since $(p,b)\mid b$. For fixed $b,p,u_*$ the ideal $u$ is
determined. Fix the unit sector and retain the extra omitted
primes at $b$. We may therefore enlarge at each $p'$ to the joint
positive sum over $u',f$ with $q_{u'}\le U^{m+o(1)}$.
Rewriting the normalization at $w-y$ gives the term $\theta y$.

In both forms apply the inner transformation in
Lemma~\ref{v4tra:oneblock} before summing over the remaining
ideal, say $p'$. For free length $m$ the origin bounds are $m+c$
and $D+z+4c$. For the nonzero frequencies the change from the
frequency $a'$ to $a'f^4$ has divisor multiplicity, with the
symbol of $(p')^2$ still present including all its zeros.
By \eqref{v4tra:origin}--\eqref{v4tra:outside} the free length becomes $m-4c$
and the exterior exponent is $4c$. Summing either origin with
the outer normalization adds at most the length of $p'$. This
gives the asserted bounds, also for $c=0$ in the limiting sense.

Separate shortened scales and common Fourier modes before the
outer sum, as in Section~\ref{v4tra:section}. For the two resulting
products use
\[
 \sum_{p'}(E'_1(p')E'_2(p'))^{\kappa/2}
 \le\prod_{i=1}^2\left(\sum_{p'} E'_i(p')^\kappa\right)^{1/2}.
\]
For divisor sums use the triangle inequality in the inner Hilbert
norm followed by Minkowski in the outer exponent $2\kappa\ge1$
on square roots. The Fourier majorants have arbitrarily high fixed
decay, hence summable $\kappa$-powers. Thus common tests can be
selected after summing over $p'$. No further summation over $f$
is needed.
\end{proof}

\subsection{Reduced ideals and their higher powers}

The lower bound for $\mathcal M_2$ in \eqref{VC:n20i:holder} depends
on the number of auxiliary ideals, even when we transform
$\mathcal R_\theta$. We compare this bound with the moment at fixed
higher powers and with the partial return estimate of
Lemma~\ref{v4sqa:partial}.

\paragraph{Choice of the set of pairs.}
At each selection $p$ is a product of $w/x$ distinct primes
of limiting length $x$, with $p=1$ for $w=0$. At least one
prime sum remains. The auxiliary divisor $f$ in the inner sum
need only be squarefree. At each use we shall have
\begin{equation}\label{VC:n20i:selection}
\begin{gathered}
 .78<H\le1,\qquad 0<S<.25H,\qquad B>0,\qquad
 w/2+G<S/8,\qquad D+z<2,\\
 H/4+.71(D+z)<P-G .
\end{gathered}
\end{equation}
Use Proposition~\ref{prop:v4prelim} for all finite twists of each
character, hence Lemmas~\ref{v4shift:buffer}, \ref{v4shift:twists} and \ref{v4shift:products}.
The exceptional union has exponent at most $H/4+.71(D+z)$
in $\mathcal M_2$ by the argument for \eqref{v4tra:exception}, with
$.71=2(171/200)-1$. Discard it and terms having a factor
of modulus below $U^{-10}$ by \eqref{VC:n20i:holder}.
Off this union each squared prime sum has limiting exponent
at most $x/2$. As in \eqref{v4mix:exclude}, first fix
$\eta>0$ and then a sufficiently small positive height exponent
depending on $\eta$. Let the errors tend to zero in this order.
Remove the primes pointwise before applying
\eqref{v4shift:inverse} at fixed sixth root with its omitted primes.
Summing over the roots of length $v$ excludes $v\ge .075S$ by
\[
 \max\{H-5v,(H+5D)/6\}+z/2
 \le H-3S/8+z/2<P-G .
\]

After fixing common tests, partition by size dyads for the sums,
the sector, the lengths of $b,(p,b),f$ of Lemma~\ref{VC:n20i:operations}
and the lengths of all $u_i$. Group the distinct tuples
$(u_2,u_3,u_4,u_5)$ by the number of distinct $u_1$ over each tuple.
Only now select a class retaining the strict lower exponent of
$\mathcal R_\theta$, using subadditivity of the $\kappa$-power
and the $U^{o(1)}$ classes. Count the $p$ on this class, writing
$w-L$ for their count exponent. The exponent of $\mathcal M_2$
here strictly exceeds $P-G+\theta L$.

Let $g$ be the count exponent of tuples and $R$ that of the number
of first components per tuple. Thus $j=g+R$ counts distinct $u_*$
in the exponent. Write $Q,q,q^\sharp$ for the lengths of
$u_2u_3u_4u_5,u_3u_4u_5,u_3u_4^2u_5^3$ and put
\[
 A=H-6v-2Q-q^\sharp,\qquad M=A-(Q+q)/2,\qquad c=Q-w+y .
\]
We use $A$ as an upper bound on the length of $u_1$.
Let $d$ be the least deficit per unit length from $x/2$ in the
squared prime exponents, truncated above at $1/2$. Thus each such
exponent is at most $(.5-d)x$, with equality for a common prime
sum if $d<1/2$. The calculation of \eqref{eq:invclassQRH} gives
\begin{equation}\label{VC:n20i:point}
\begin{gathered}
 0\le y\le v<.075S,\qquad Q\ge w-v,\qquad
 g\ge w-L-v,\qquad R\le A,\\
 j\ge H/2+S/4-w/2-G+\theta L-v+dz .
\end{gathered}
\end{equation}
Indeed the tuple and $b$ determine $p$ up to divisors. For fixed
$b$ and $u_*$ there is again only divisor multiplicity. Use
$D/2$ and $(.5-d)z$ for the pointwise squared exponents on this
class. Neither this count nor the sixth-root exclusion uses $6w\le S$.

\begin{lemma}[Comparison at a fixed tuple]\leavevmode\label{VC:n20i:tuple}
\resultmark{Lemma}{Comparison at a fixed tuple}
On this class we have
\begin{equation}\label{VC:n20i:fixed}
\begin{aligned}
 D>M\quad&\Longrightarrow\quad
 g\ge 7S/12-w/2-G+\theta L+dz-Q/12-q/4,\\
 D\le M\quad&\Longrightarrow\quad
 g\ge 11Q/8+7v/2-w/2+\theta L-G+d(B+w/4)-2x .
\end{aligned}
\end{equation}
In particular, if $D\le M$ and $g\le Q/2+Nd$, then
\begin{equation}\label{VC:n20i:short}
 \frac78(Q+4v)\le w/2+G+Nd+2x,\qquad
 c+3v\le\frac87(G+Nd+2x)-3w/7 .
\end{equation}
\end{lemma}

\begin{proof}
At a fixed sixth root and tuple the shift in \eqref{v4shift:cost} is
$(Q+q)/2$. Use \eqref{eq:invtupleQRH} as in the argument from
\eqref{VQ:pushi:group} to \eqref{VQ:pushi:short}.
For $D>M$ remove the prime sums pointwise and apply
\eqref{v4shift:inverse}, obtaining
\[
 P-G+\theta L\le v+g+A/6+5(D+(Q+q)/2)/6+(.5-d)z .
\]
Use $q^\sharp\ge q$. For $D\le M$ put
$f_1=(M-D)/2\le S/2-5w/4$, by $Q\ge w-v$. Thus
$z-f_1\ge B+w/4>0$. Retain prime length
$x\lfloor f_1/x\rfloor$ after pointwise removal.
Since $D+f_1\le M$, \eqref{v4shift:product} gives
\[
 P-G+\theta L
 \le v+g+A-M/4+D/4+z/2-d(B+w/4)+2x
\]
including $3x/2$ for the positive part and $x/2$ for rounding.
This gives \eqref{VC:n20i:fixed}. Use $c+3v\le Q+4v-w$ for
\eqref{VC:n20i:short}.
\end{proof}

\begin{lemma}[A complementary square divisor]\leavevmode\label{VC:n20i:comp}
\resultmark{Lemma}{A complementary square divisor}
Suppose $\theta\ge3/4$, $d\le.0204$, $S\ge6(w-\omega)$ with
$\omega\ge0$, and put
\[
 \alpha=11/8,\quad \beta=3/22,\quad
 \mathcal G=G+\beta\omega,\quad
 \lambda=\mathcal G-dB-\theta L+10x,\quad W_\alpha=w-2v+2\alpha\lambda .
\]
Assume $\lambda\ge6x$, $H'=H-6v>.76$, $0<S'=S-6v\le.30H'$ and
\begin{equation}\label{VC:n20i:blocks}
 \max\{8c+2x,\ 6c+2W_\alpha,\ 3.5c+2.5W_\alpha+2x\}<S' .
\end{equation}
Then
\begin{equation}\label{VC:n20i:comptest}
 Q\le W_\alpha,\qquad
 g\le Q/2+Nd\quad\Longrightarrow\quad
 w/2\le\alpha(\mathcal G+10x)+Nd .
\end{equation}
\end{lemma}

\begin{proof}
Adapt \eqref{VQ:pushi:label} using \eqref{v4sqa:return} throughout.
If $Q>W_\alpha$, start with $f$ of length $c$ and take $Y=c$
if $c\ge W_\alpha$. Otherwise append primes of $p/(p,b)$ to
obtain $W_\alpha-x\le Y\le W_\alpha$, possible by $Q>W_\alpha$.
The square of the resulting ideal divides $u_*$. At fixed $b$
the original pairs over $u_*$ have divisor multiplicity. Now
\[
 6c\le S'-2Y,\quad 3.5c\le S'-2.5Y-2x,\quad
 z-(S'/2-Y)=B+3v+Y-w>B .
\]
For $Y=c$ one has $6Y<S'$. Otherwise
$6Y-S'\le 6\omega-6v+12\alpha\lambda$. Thus
$(6Y-S')_+/44\le\beta\omega+3\alpha\lambda/11$.
Apply \eqref{v4sqa:return} with the additional omitted primes at $b$,
removing the excess before enlarging the positive sum. Including
the choices of $b$ gives
\[
 P-G+\theta L\le
 P-3.5v-(Y-w)/2-d(B+3v+Y-w)+\beta\omega+3\alpha\lambda/11+4x .
\]
Hence
\[
 \lambda-10x\ge(2.5+d)v+(1+2d-3/11)\alpha\lambda-(4.5+d)x
 >\lambda-10x ,
\]
a contradiction. Combine $Q\le W_\alpha$ with
$w-L-v\le g\le Q/2+Nd$ and $1-\alpha\theta\le0$.
\end{proof}

\subsection{Moment order in the case of a long inverse sum}

In this subsection we exclude $D>M$ under the hypotheses of
Lemma~\ref{VC:n20i:order}. We compare the first inequality of
Lemma~\ref{VC:n20i:tuple} with the estimate for incident pairs.
The argument applies both when we designate primes and when
we return them. In \eqref{VQ:pushi:group} we take $r=q$.

\paragraph{The incident pairs.}
We use Lemma~\ref{VQ:pushi:count} up to $d=.0204$. More explicitly, if
$g>.002$, $R\ge g$ and $0\le d\le.0204$, for every fixed
positive integer multiple $n$ of $x$ and integer $k\ge1$,
\begin{equation}\label{VC:n20i:incidence}
\begin{gathered}
 j+(.5-d)n\le
 \max\{n,\ A+Q+g,\ n/2+2g,\ n/2+R+h_k-\rho g/k\},\\
 h_k=\max\{g/2+(A-R)/k,\ g+(A/2-R)/k\},\qquad \rho=.364 .
\end{gathered}
\end{equation}
To see this, choose one representative of each reduced ideal.
Before taking powers restore only the primes omitted at the
current sixth root, leaving every fixed omission and every zero
of the reduced symbol in place. By Lemma~\ref{v4op:columns} the error
in that prime sum is $O_x(U^{-x/2+o(1)})$, of relative order
$O_x(U^{-(3/4-d/2)x+o(1)})$. Thus the powers have common
coefficients and squared modulus at least $U^{(.5-d)n-o(1)}$.

The only numerical change in the proof of \eqref{VQ:pushi:thin} is in
the two applications of \eqref{VQ:pushi:rectangle}. The dyad of degrees
of first components retains $U^{j+o(1)}$ incident pairs and
$U^{g+o(1)}$ tuples, by the original upper bound $U^{R+o(1)}$
over each tuple. With degree exponent $m_1$ the number of first
components has exponent $j-m_1\ge R\ge g$. Using length
$x\lfloor g/x\rfloor$ gives
\[
 m_1\le .5204g+x/2<.5205g .
\]
If a first component had partners of count exponent greater
than $g$ with more than $U^{.271g}$ common neighbors, then
$m_1\ge.271g$. Use length $x\lfloor m_1/x\rfloor$ on those
partners and its neighbors. This gives
\[
 .271g\le .5204m_1+x/2<.5204\cdot.5205g+x/2<.271g .
\]
The remaining argument of \eqref{VQ:pushi:outer}--\eqref{VQ:pushi:trace}
is unchanged. The count of common neighbors remains valid
after fixing the divisor data, and the two corrections from
the tuple projections cancel by taking the geometric mean at
the same dyad. Thus $(1-.271)/2>.364$ gives
\eqref{VC:n20i:incidence}. The degree dyad uses only the pointwise
lower bound, so the earlier lower bound for the moment need
not hold on this further subset.

\begin{lemma}[Choice of the moment order]\leavevmode\label{VC:n20i:order}
\resultmark{Lemma}{Choice of the moment order}
Suppose $D>M$, $0\le d\le d_\circ\le.0204$, $d_\circ>0$, and
\begin{equation}\label{VC:n20i:group}
\begin{gathered}
 H_-\le H\le H_+,\qquad v\le V_0<J,\qquad
 7S/12-w/2-G\ge C_1,\qquad z\ge Z>0,\\
 j\ge H/2+J-v,\qquad R\ge H/2+J-v-Q/2,\qquad
 g\le Q/2+(N-2q)d .
\end{gathered}
\end{equation}
Optionally impose $g\ge g_0$. Put
\[
 \begin{gathered}
 M_0=H_+/2-J,\qquad E_0=C_1+(Z-N)d_\circ,\qquad
 u_0=6E_0/7,\qquad u_3=3M_0/5,\\
 u_1=\frac{12E_0}{14-(2/3)(11+24d_\circ)},\qquad
 u_2=\tfrac92(C_1+Zd_\circ-g_0)
 \quad\text{if $g_0$ is used}.
 \end{gathered}
\]
On $[u_0,u_3]$ define
\begin{equation}\label{VC:n20i:piece}
\begin{aligned}
 q_*(u)&=\min\{2u/3,(14u-12E_0)/(11+24d_\circ)\},\\
 g_*(u)&=\max\{g_0,C_1+Zd_\circ-(2u+q_*(u))/12\},\\
 a(u)&=M_0-3u+2q_*(u),\qquad b(u)=J+u-q_*(u)/2,\\
 n_+(u)&=(M_0-u)/(.5-d_\circ)+.00002,\qquad \mu(u)=d_\circ n_+(u),\\
 t_1(u)&=g_*(u)/2-\mu(u),\qquad L_1(u)=a(u)-\rho g_*(u),\\
 R_1(u)&=b(u)+\rho g_*(u),\qquad V_1(u)=R_1(u)/\mu(u).
\end{aligned}
\end{equation}
Omit the constant alternative for $g_*$ if $g_0$ is unused.
Assume
\begin{equation}\label{VC:n20i:hyp}
\begin{gathered}
 0<u_0<u_1<u_3<H_-/2-J,\quad M_0<.5,\quad N-Z>.8M_0,\\
 u_2>u_1,\quad g_0>.002\quad\text{if $g_0$ is used},
 \qquad C_1-2M_0/15>.002\quad\text{otherwise},\\
 H_+/2+J-V_0>(.5+d_\circ)n_+(u_0).
\end{gathered}
\end{equation}
Subdivide the interval at $u_1$ and also at $u_2$ when the latter
is defined and lies in the interior.
At the endpoints of each piece require
\begin{equation}\label{VC:n20i:ends}
\begin{gathered}
 H_-/2+J-V_0-2M_0/3-Nd_\circ>\mu,\qquad n_+>(.5+\rho)Z,\\
 t_1>.00119,\quad b>\mu,\quad
 (\lceil V_1\rceil-1)t_1>L_1 .
\end{gathered}
\end{equation}
Require also $(m-1)t_1>L_1$ at every $V_1=m\in\Z$ on the piece.
Then the hypotheses are incompatible.
\end{lemma}

\begin{proof}
Use \eqref{VQ:pushi:q}--\eqref{VQ:pushi:crossing} with the following substitutions.
Write $u=Q/2+q$. By $R\le A$ and \eqref{VC:n20i:group},
\[
 M_0\ge 1.5Q+q=3u-2q\ge 5u/3,\qquad 2q\le .8M_0 .
\]
Comparing \eqref{VC:n20i:fixed} with the upper bound on $g$ gives
\[
 7Q/12+q/4\ge C_1+(Z-N+2q)d\ge E_0+2qd_\circ .
\]
Hence $u_0\le u\le u_3$, $q\le q_*(u)$ and
\[
 A-R\le a(u),\quad R-A/2\ge b(u),\quad
 g\ge g_*(u)-Z(d_\circ-d).
\]
In particular $g>.002$ by \eqref{VC:n20i:hyp}, using
$Q/12+q/4\le 2M_0/15$ when $g_0$ is absent.

All expressions in \eqref{VC:n20i:ends} except the last comparison
are affine on each piece, since the two branches of $q_*$
exchange at $u_1$ and $u_2>u_1$ when present. Choose a positive
multiple $n$ of $x$ with
\[
 .00001<n-\frac{H/2-J-u}{.5-d_\circ}<.00002 .
\]
It exists by \eqref{VC:n20i:hyp} and $x\le X$. Then $n<n_+(u)$ and
\[
 j>(.5+d)n,\qquad (.5-d)n>A+Q-R,\qquad R-g>nd .
\]
For the first comparison subtract $(.5+d_\circ)$ times the upper
endpoint for $n$ from $H/2+J-V_0$. Its minimum occurs at
$H=H_+$ and $u=u_0$. The second uses $A+Q-R\le H/2-J-u$.
For the third use $Q\le2M_0/3$ in \eqref{VC:n20i:group} and the first
inequality of \eqref{VC:n20i:ends}. These comparisons exclude the
first three alternatives in \eqref{VC:n20i:incidence}.

On each piece $V_1>1$ increases strictly, since $\mu$ decreases
and $R_1'\ge1-7/11-\rho(3/11)>0$. For endpoints denoted by
$-,+$ and an integer $m$ in the closed image, set
\[
 A_m=R_{1,+}-m\mu_+,\qquad B_m=m\mu_- - R_{1,-}.
\]
The comparison at $V_1=m$ is precisely
\begin{equation}\label{VC:n20i:integer}
 (m-1)(A_m t_{1,-}+B_m t_{1,+})>A_m L_{1,-}+B_m L_{1,+}.
\end{equation}
Indeed $A_m,B_m$ are nonnegative with positive sum and give
the interpolation weights. Between consecutive endpoints or
integer values, $\lceil V_1\rceil-1$ is constant on the interval
open at the left and closed at the right. Its value there is at
least the value at the left endpoint. Thus the last comparison
of \eqref{VC:n20i:ends} holds everywhere by affinity and $t_1>0$.
Consequently
\[
 k=\max\{1,\lfloor L_1/t_1\rfloor+1\},\qquad
 L_1/t_1<k<V_1,\qquad 1\le k\le421 ,
\]
using $L_1\le M_0<.5$. Since $nd\le\mu-n_+(d_\circ-d)$ and
$n_+>(.5+\rho)Z$, we have
\[
 \begin{aligned}
 k(g/2-nd)+\rho g&\ge kt_1+\rho g_*>a\ge A-R,\\
 \rho g-knd&\ge\rho g_*-k\mu>-b\ge A/2-R .
 \end{aligned}
\]
This excludes both terms of $h_k$ in \eqref{VC:n20i:incidence}.
\end{proof}

\subsection{Successive designations of primes}

We apply Lemma~\ref{VC:n20i:order} as we transfer primes to the
auxiliary ideal. When the least prime deficit is small,
Lemma~\ref{VC:n20i:comp} bounds the length of a complementary divisor.
The second operation of Lemma~\ref{VC:n20i:operations} then allows
us to select the pairs again at a smaller height.

Put
\[
 \tau=.16666,\qquad a_*=\tau s,\qquad
 b_*=s-2G_0-.000011-2a_*,\qquad N_0=.93284 .
\]
At the four vertices
\[
 (.213,.00044),\quad (.213,.001450),\quad
 (.22653,.001450),\quad (.23057,.00044)
\]
of \eqref{VC:n20i:range}, use both endpoint values $z_c\pm2X$.
Affine comparison yields
\begin{equation}\label{VC:n20i:vertices}
\begin{gathered}
 .03549<a_*<.03843,\qquad G_0<.004161,\qquad
 .14043<b_*<.146,\qquad b_*-2G_0>.13436,\\
 s/4-a_*/2-G_0>.03348,\qquad 7s/12-a_*/2-2G_0>.104943,\\
 z_0-3a_*-2G_0-6X>.20987,\qquad D_0+z_0-3a_* >.99166,\\
 .89217+2\gamma+a_*<N_0,\qquad a_*-2G_0-7X>.02942,\\
 (z_0-s/2-2G_0)/2>.012,\qquad 3s/4-z_0/2-G_0>0 .
\end{gathered}
\end{equation}

\paragraph{Initial designation and parameters.}
When $a_0>0$, designate prime length $a_0$ in \eqref{VC:n20i:goal}
by \eqref{v4tra:for}, as in the proof of Lemma~\ref{VQ:pushi:main}. We have
$z_0>3a_0$, and the last line of \eqref{VC:n20i:vertices}
excludes the two origins $1,D_0+z_{\rm in}+a_0$. The surviving
outer ideal has length $w\le a_0$ and comprises distinct primes
of length $x$. We have $D\le D_0$, $z\le z_0-3a_0$ and, after
subtracting the exterior exponent $w$,
\[
 G=G_0-(a_0-w)/2-(D_0-D)/4-(z_0-3a_0-z)/2 .
\]
This includes $a_0=0$ without a transformation.

After $i$ further designations of one prime each, put
\[
 \begin{gathered}
 a=a_0+ix,\qquad e=a-w,\qquad H=1-6r,\qquad t=a_*-a-r,\\
 U_1=z_0-3a-\nu-z,\qquad \mathcal I=2x\sum_{j<i}d_j .
 \end{gathered}
\]
Here $d_j$ is the deficit at the $j$th single designation,
numbered from zero. The variable $\nu$ is the total prime length
removed pointwise at complementary operations only. Initially
$r=\nu=\mathcal I=0$. We keep $\theta=1$ and maintain
\begin{equation}\label{VC:n20i:maintain}
\begin{aligned}
 &e,t,U_1\ge0,\qquad 8r\le\nu\le9r,\qquad D\le D_0,\\
 &G\le G_0-\mathcal I-e/2-r/2-(D_0-D)/4-U_1/2,\\
 &B-2G\ge b_*-2G_0+2t-3r+2\mathcal I,\\
 &F:=3S/4-z/2-1.5w-G\ge3s/4-z_0/2-G_0>0 .
\end{aligned}
\end{equation}
The last two lines follow from the first two, since
\[
 B=z_0-s/2-2a+3r-\nu-e-(D_0-D)/2-U_1
\]
and the additional terms from $r,\nu$ in $F$ are bounded below
by $-4r+\nu/2\ge0$.

\paragraph{Bounds before choosing the next class.}
We shall only increase $r$ by amounts less than $.0103$ from
values below $.00833$. Provisionally $r<.01863$ and
$B-2G>.074$. Set $\bar D=\max(D,D_0-.019)$. By $t\ge0$,
\[
 6w+2x\le H-\bar D\le (s+.019)H<.25H
\]
since $s-6a_*=.00004s>2x$. If $z\le(H-\bar D)/2-w$,
\eqref{v4tra:short} gives upper exponent $H-w+2x<P-G$.
Otherwise the exceptional exponent is smaller than $P-G$, since
$z\le1.5s+.001-3a$ and
\[
 P-G-H/4-.71(D+z)
 \ge .04-3r+.145s-.00021-.004161>0
\]
even at $r=.01863$. Apply \eqref{v4tra:long} off the exceptional
union at deficit zero and with inverse upper length $\bar D$.
Then $G\ge-(\bar D-D)/4-3x$. If $\bar D>D$, this contradicts
\eqref{VC:n20i:maintain} since $.019/4>.004161+3X$. Thus
\begin{equation}\label{VC:n20i:forwardcut}
\begin{gathered}
 \bar D=D,\quad G\ge-3x,\quad e+r\le2(G_0+3x)<.00833,\quad H>.95,\\
 B-2G>.108,\quad z>.20987-5r,\qquad w/2+G<S/8 .
\end{gathered}
\end{equation}
Indeed $U_1\le2G_0-r+6x$ and $a\le a_*-r$ give the bound on
$z$, and $S/8-w/2-G\ge s/8-a_*/2-G_0+r/4>0$.
If $G_0<-3x$ we already have a contradiction. As $D+z<2$,
\eqref{VC:n20i:selection} holds. Make the selection described there,
with $p$ still restricted to the ideals retained so far.
By \eqref{v4tra:long} on this class and \eqref{VC:n20i:holder},
\begin{equation}\label{VC:n20i:fclass}
                          L+dB\le G+3x .
\end{equation}

\begin{lemma}[The forward comparison]\leavevmode\label{VC:n20i:forward}
\resultmark{Lemma}{The forward comparison}
Under \eqref{VC:n20i:maintain} and \eqref{VC:n20i:forwardcut} put
\[
 d_c=.0204-.55r,\qquad J_a=11/204-\gamma-a/2,\qquad
 \mathcal E=\mathcal I+e+d(.0586-r).
\]
If $d\le d_c$, then $D\le M$ and
\begin{equation}\label{VC:n20i:frontbounds}
\begin{aligned}
 g&\le Q/2+(N_0-5r-t-2\mathcal E-2q)d,\\
 c+3v&\le(8/7)(G+(N_0-5r)d+2x)-3w/7,\\
 h=c+v&\le P_c:=c+2v-y\le(11/4)(G-dB-L+10x).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Retain prime sums so that the total product length is
\[
 n'=D+x\left\lfloor (N_0-5r-D)/x\right\rfloor .
\]
Indeed $N_0-5r-x>D_0$ and
\[
 D_0+z_0-3a-\nu>.99166-6r,\qquad
 D_0-D+U_1\le4G_0+12x .
\]
Remove the excess pointwise on the class at squared exponent
$(.5-d)(D+z-n')$. Use \eqref{v4op:full}, \eqref{v4op:project}--\eqref{v4op:class} on the
remaining product, with all omissions, including those at the
sixth root. Subtracting $v$ for the roots, the lower exponent is
at least
\begin{equation}\label{VC:n20i:mixed}
 H/2+n'/2+J_a-r-v+\mathcal E
 \le\max\{n',A+2Q,n'/2+R+Q/2\}.
\end{equation}
In fact
\[
 S/4-w/2-G\ge J_a-r+\mathcal I+e+(D_0-D+U_1)/2 ,
\]
and $D+z-n'\ge .0586-r-(D_0-D+U_1)$. This proves
\eqref{VC:n20i:mixed} since $d<1/2$.
Now $J_a-r\ge.03348-r/2>v$ and $n'\le H$.
Also $.89217+2\gamma+a-4r<N_0-5r$ and
\[
 1/2+11/204+(.89217-.00001)/2-1=1/637500>0 .
\]
Thus the lower bound exceeds both $n'$ and $A+2Q\le H-6v$.
We obtain
\[
 R\ge H/2+J_a-r-v-Q/2+\mathcal E,\qquad
 2.5q\le H/2-J_a+r\le1/2
\]
using $R\le A$ and $q\le Q$.

For the first pure power take a multiple $n$ of $x$ in
$(N_1-.00001,N_1)$, where
\[
 N_1=.89217+2\gamma+a-4r-2\mathcal E-2q
       \le N_0-5r-t-2\mathcal E-2q .
\]
Here $\mathcal E<.02$ by \eqref{VC:n20i:maintain} and
\eqref{VC:n20i:forwardcut}, so $N_1-.00001>0$.
Use the common prime sum after restoration as in
\eqref{VC:n20i:incidence}. If $g>Q/2+N_1d$, then
\[
 j+(.5-d)n>R+Q/2+n/2
 \ge H/2+J_a-r-v+\mathcal E+n/2>\max\{n,A+2Q\}.
\]
For the second entry use $A+2Q\le H-6v-q$ and the same
difference $1/637500$ above. This contradicts \eqref{v4op:counting}
and proves the first bound of \eqref{VC:n20i:frontbounds}.

Suppose $D>M$. For $r_0=i/1000$, $r_1=(i+1)/1000$,
$0\le i\le8$, take $r_0\le r\le r_1$ and use
Lemma~\ref{VC:n20i:order} without $g_0$, with
\begin{equation}\label{VC:n20i:strips}
\begin{gathered}
 H_+=1-6r_0,\quad H_-=1-6r_1,\quad V_0=.01875,\qquad
 J=.03348-r_1/2,\quad C_1=.10494-2r_1,\\
 N=N_0-5r_0,\qquad Z=.20987-5r_1,\qquad d_\circ=.0204-.55r_0 .
\end{gathered}
\end{equation}
These give \eqref{VC:n20i:group} by \eqref{VC:n20i:point},
\eqref{VC:n20i:forwardcut} and the preceding estimates. For $C_1$
use \eqref{VC:n20i:vertices} and $G_0\ge r/2-3X$, giving
\[
 7S/12-w/2-G\ge7s/12-a_*/2-G_0-2.5r
 >.104943+G_0-2.5r\ge C_1 .
\]
The finite comparisons \eqref{VC:n20i:hyp}--\eqref{VC:n20i:integer}
are verified in Section~\ref{VC:n20i:arithmetic} below. This excludes $D>M$.

By \eqref{VC:n20i:short}, $Q+4v<.0487$, and the second bound of
\eqref{VC:n20i:frontbounds} follows. In particular $H-6v>.76$ and
$c+3v\le c_0-3w/7$, where $c_0=.0266-1.24r$, since
\[
 (8/7)\{.5+5\cdot.0204+.55(N_0-5\cdot.00833)\}>1.24 .
\]
Apply Lemma~\ref{VC:n20i:comp} with $\omega=0$.
By \eqref{VC:n20i:fclass}, $\lambda\ge7x$. Since
$W_\alpha\le w-2v+3.5(.004161+10X)$, adding $6v$ to the
three expressions in \eqref{VC:n20i:blocks} bounds them by
\[
 \max\{8c_0+2X,\ 6c_0+7(.004161+10X),\
      3.5c_0+.03843+8.75(.004161+10X)+2X\}<.213-6r .
\]
Check $r=0,.00833$ by affinity. Also $0<S-6v\le.30(H-6v)$.
Now $Q\le W_\alpha$ gives the last bound of
\eqref{VC:n20i:frontbounds} since $P_c=Q-w+2v$.
\end{proof}

\subsection{The last designation and change of exponent}

The inequalities in Lemma~\ref{VC:n20i:forward} determine whether we
designate another prime or return a complementary divisor.
To sum the deficits we restrict the outer sum to the auxiliary
ideals already selected. The resulting estimate for $\mathcal R_{3/4}$
follows from \eqref{VC:n20i:holder}.

\paragraph{The choice at each stage.}
If $t<x$, end the designations. Otherwise test the three inequalities
\begin{equation}\label{VC:n20i:choice}
                 d\le d_c,\qquad N_0d<w/2-L,\qquad h\ge x .
\end{equation}
If they all hold, then
\[
 h\le(8/7)(G+2x)+w/7<.0103
\]
by \eqref{VC:n20i:frontbounds}. In this case return the complementary
divisor if $h\le t$, and end the designations if $h>t$. If any
test fails, designate one further prime. We verify the two
operations explicitly.

For a single designation remove two prime sums pointwise on the
selected class at squared exponent $(1-2d)x$. Then enlarge the
positive sum in $u$ and designate one more prime by \eqref{v4tra:for}
with $U^H$ as base and lengths divided by $H$. The origin
exponents including the removals are at most $H-w+x,D+z+w$,
excluded by \eqref{VC:n20i:maintain} and \eqref{VC:n20i:forwardcut}.
With $\Delta w=w'-w\in\{0,x\}$, $a'=a+x$, $D'\le D$,
$z'\le z-3x$, one has
\[
 G'=G-2xd-(x-\Delta w)/2-(D-D')/4-(z-3x-z')/2 .
\]
This preserves \eqref{VC:n20i:maintain} with $r,\nu$ unchanged and
$\mathcal I'=\mathcal I+2xd$. In Lemma~\ref{v4tra:forward} the old
ideal is fixed through the inner transformation. Thus it suffices
to retain its products with at most one further prime, at most
$U^{\Delta w+o(1)}$ possibilities per old ideal, with divisor
multiplicity. Consequently $L'\ge L$ on the next class.

For the complementary operation remove prime length
$\ell=x\lfloor9h/x\rfloor\in[8h,9h]$ on the class at squared
exponent at most $\ell/2$. There are enough primes for either
operation by \eqref{VC:n20i:forwardcut}. Use the second form of
Lemma~\ref{VC:n20i:operations} at $\theta=1$. Its free length
$H-6v-2(w-y)-2c$ is positive since $H>.95$, $w<.03843$ and
$h<.0103$. The lower exponent is $P-G-\ell/2-2v+y$.
Subtracting the two origins of \eqref{VC:n20i:comporig} with
$z-\ell$ in place of $z$ gives respectively
\[
 (B-2G-\ell)/2+4v+c,\qquad F+\ell/2-2v+2y-4c .
\]
Both are positive by $B-2G>.108$, $9h<.0927$, $\ell/2\ge4h$.
After the exterior exponent $4c$ the parameters satisfy
\begin{equation}\label{VC:n20i:additional}
\begin{aligned}
 &a'=a,\quad r'=r+h,\quad \nu'=\nu+\ell,\quad
 w'=w-y,\quad e'=e+y,\quad D'\le D,\quad z'\le z-\ell,\\
 &G'=G-2.5v-c/2-y/2-(D-D')/4-(z-\ell-z')/2 .
\end{aligned}
\end{equation}
Indeed before shortening $P'=P-4.5h+y/2-\ell/2$.
This preserves \eqref{VC:n20i:maintain} with $\mathcal I$ unchanged.
The projection to $p'$ has at most $U^{w-L+o(1)}$ elements, so
$L'\ge L-y$. In both operations we have
\begin{equation}\label{VC:n20i:monotone}
 L'+e'\ge L+e,\qquad a'+r'\ge a+r+x .
\end{equation}
Thus the number of operations is bounded by $a_*/x$. This
also justifies the provisional restriction on $r$ used in
\eqref{VC:n20i:forwardcut} by induction.

\begin{lemma}[Sum of the prime deficits]\leavevmode\label{VC:n20i:accumulate}
\resultmark{Lemma}{Sum of the prime deficits}
At the end of the designations,
\begin{equation}\label{VC:n20i:integral}
 \mathcal I\ge I_*-.0413(r+t)-.0825(L+e)-.00000025,\qquad
 I_*=\frac{a_*^2-.012^2}{2N_0}>.000598 .
\end{equation}
If $d\le d_c$ on the final class, then
\begin{equation}\label{VC:n20i:tangent}
 .927d\ge w/2-1.004L-P_c/2-.000048 .
\end{equation}
\end{lemma}

\begin{proof}
At a single designation with $d_i\le d_c$ we have
$N_0d_i\ge w_i/2-L_i-x$. Indeed, if the second inequality in
\eqref{VC:n20i:choice} holds then $h_i<x$, and the first bound in
\eqref{VC:n20i:frontbounds} with $g\ge w_i-L_i-v_i$ gives this
since $P_{c,i}/2\le h_i$. Write $a,r,L,e$ for the final values.
By \eqref{VC:n20i:monotone}, $r_i\le r$ and $a_i=a_0+ix$, so
in all cases
\[
 d_i\ge a_i/(2N_0)-(L+e+x)/N_0
           -(a_i/(2N_0)-.0204+.55r)_+ .
\]
The positive part is increasing and at $a\le.03843-r$ it is
less than $.00033$ for $0\le r\le.00833$. Its left sum times
$2x$ is at most twice its integral, hence at most
$2N_0(.00033)^2$, since the slope on its positive interval is
$1/(2N_0)$. The first term contributes
$(a^2-a_0^2-x(a-a_0))/(2N_0)$. Now $a=a_*-r-t$,
$a_*/N_0<.0413$, $2a_*/N_0<.0825$ and
\[
 2N_0(.00033)^2+2.5a_*X/N_0<.00000025 .
\]
These give \eqref{VC:n20i:integral}.

If $d\le d_c$, combine $g\ge w-L-v$ with the first line of
\eqref{VC:n20i:frontbounds}. Insert \eqref{VC:n20i:integral} into
$\mathcal E$ and use $2(.000598-.00000025)>.001194$.
Since $5>.0826+2d$, $1>.0826$, $2>.165$, we can omit the
nonpositive terms in $r,t,e,q$, obtaining
\[
 w/2-L-P_c/2\le(N_0-.001194)d+.165dL-.1172d^2 .
\]
Take the tangent to the quadratic at $.0202$. We have
$N_0-.001194-.2344\cdot.0202=.92691112<.927$,
$.1172\cdot.0202^2<.000048$ and $.165d<.004$.
\end{proof}

\paragraph{Changing the outer exponent.}
Set $b_0=.00122$, $\widehat d=\min(d,d_c)$. Retain
\[
 z_t=x\lceil(T+b_0)/x\rceil,\qquad B_t=z_t-T\in[b_0,b_0+x],
 \qquad G_t=G-\widehat d(B-B_t) .
\]
This is possible by \eqref{VC:n20i:forwardcut}. The removal is made
on the selected class before enlargement. Write $P_t=H-w+B_t/2$.
By \eqref{VC:n20i:holder} the exponent of $\mathcal R_{3/4}$ exceeds
$P_t-G_t+L/4$.

For $d\le d_c$ use the complementary divisor of this class.
For $d>d_c$ change only the outer exponent, and for the following
operation set $c=v=y=h=P_c=0$ independently of the actual sixth
root. In the latter case $t<x$. In either case $t\le h+x$.
The prospective parameters before shortening are
\begin{equation}\label{VC:n20i:turn}
\begin{aligned}
 H_0&=1-6(r+h), &w_0&=w-y, &B^+&=B_t+3h-y,\\
 P^+&=H_0-w_0+B^+/2, &&
 G^+&=G_t-L/4-2.75v-y/4-c/2 .
\end{aligned}
\end{equation}
In fact $P^+=P_t-4.5h+y/2$, and the lower exponent in
\eqref{VC:n20i:inner} is
\[
 P_t-G_t+L/4-1.75v+.75y=P^+-G^++4c .
\]
We next justify \eqref{VC:n20i:turn} by excluding both origins,
without assuming a lower bound on $G^+$.

\begin{lemma}[Parameters at the start of the return]\leavevmode\label{VC:n20i:start}
\resultmark{Lemma}{Parameters at the start of the return}
Write $s_e=.22653$, $\sigma=(s_e-s)_+$,
$E=e+r+y+\tau\sigma$ and $h_e=(h-t)_+$. The parameters in
\eqref{VC:n20i:turn} satisfy
\begin{equation}\label{VC:n20i:apex}
 \mathcal G^+:=G^++\beta h_e\le.000603-.29E-.28h,\qquad
 w_0\ge.03775-E-t .
\end{equation}
The operation gives the strict lower exponent $P^+-G^+$ for
$\mathcal R_{3/4}$, possibly with shortened $D,z_t$. A
shortening $D-D',z_t-z'$ subtracts $(D-D')/4+(z_t-z')/2$
from both $P^+$ and $G^+$. Moreover
\[
 w_0>.028,\qquad h<.00377,\qquad H_0>.95,\qquad
 H_0-D\ge6(w_0-h_e).
\]
\end{lemma}

\begin{proof}
The length bound in \eqref{VC:n20i:apex} follows from
$\tau s_e>.03775$. To apply Lemma~\ref{VC:n20i:accumulate},
we first use \eqref{VC:n20i:maintain} and $\nu\le9r$ to obtain
\begin{equation}\label{VC:n20i:turnupper}
 G_t\le G_0-\mathcal I-(.5-\widehat d)e-(.5-4\widehat d)r
                    -\widehat d(b_*+2t-b_0-X).
\end{equation}
For $d'=(a_*/2-.000048)/.927$ or $d'=.0204$, respectively,
\[
 G_0-I_*+.00000025+.29\tau\sigma-d'(b_*-b_0-X)
       <.000600925,\quad\text{respectively } .000588403 .
\]
Indeed the expression is increasing in $\gamma$. On the upper
edge up to $s_e$ the derivative in $s$ is bounded below by
\[
 1/4-(.0413+.29)\tau-
 \max\left\{\frac{\tau\cdot.146+.03843(.5-2\tau)}{2\cdot.927},
                   .0204(.5-2\tau)\right\}>0 .
\]
After $s_e$, $G_0$ is constant and $I_*,b_*$ increase.
Substituting $s=s_e$, $\gamma=.001450$ gives the two bounds.

Use \eqref{VC:n20i:integral} in \eqref{VC:n20i:turnupper}. For
$d\le d_c$ use \eqref{VC:n20i:tangent} on $b_*-b_0-X>0$, writing
$w=a_*-r-t-e$. Otherwise use $\widehat d=.0204-.55r$.
Both comparisons give
\begin{equation}\label{VC:n20i:before}
 G_t\le .000602-.29(e+r+\tau\sigma)+.120t+.24L+.079P_c .
\end{equation}
For clarity, with $m_*=1.004(.146-b_0)/.927<.157$ we use
\[
 \begin{gathered}
 .0413+m_*/2<.120,\qquad .0825+m_*<.24,\qquad m_*/2<.079,\\
 .5-.0204-.0825-m_*/2>.29,\qquad
 .5-4\cdot.0204-.0413-\max\{m_*/2,.55\cdot.146\}>.29 .
 \end{gathered}
\]
Insert \eqref{VC:n20i:before} into \eqref{VC:n20i:turn}. The coefficient
of $c$ is $-.421$, and $-2.75+2\cdot.079+.29<-.421$ allows
the additional subtraction $.29y$ since $y\le v$. As
$.120t+\beta(h-t)_+\le\max\{.120,\beta\}h+.120x$ and
$.421-\max\{.120,\beta\}>.28$, this proves \eqref{VC:n20i:apex}.

When $d\le d_c$, \eqref{VC:n20i:frontbounds}, $G-dB\le G_t$ and
$t\le P_c+x$ imply
\[
 .29(e+r+\tau\sigma)+(4/11-.079-.120)P_c+.76L
       \le.000602+10.120x .
\]
Thus $e+r+\tau\sigma<.00209$, $h\le P_c<.00377$, $w_0>.028$
and $H_0>.95$. The free length in Lemma~\ref{VC:n20i:operations}
is positive. Subtract from $P^+-G^++4c$ the two origins in
\eqref{VC:n20i:comporig} with $z=z_t$. The first difference is
$B_t/2+(3v-y+c)/2-G^+>0$. For the second use
\[
 H_0-D-6w_0+6h_e\ge s-6a_*+6(e+t+y-h+h_e)>0 .
\]
The difference is $(H_0-D)/2-w_0-B^+/2-G^+$, at least
\[
 2\cdot.028-3\cdot.00377-(b_0+3\cdot.00377+X)/2-.000604>0 .
\]
This proves the asserted transformation and the shortening rule.
When $d>d_c$ there are no origins to exclude. In that case
$H_0=H>.95$ and $w_0\ge a_*-2G_0-7X>.02942$ by $t<x$ and
\eqref{VC:n20i:forwardcut}. The same inequality for $H_0-D$ holds.
\end{proof}

\subsection{Returning one prime at a time}

Starting with Lemma~\ref{VC:n20i:start}, we apply the first
operation of Lemma~\ref{VC:n20i:operations} repeatedly. Since $6w\le S$
may fail, we retain the value of $h_e$ from the last complementary
operation and apply \eqref{v4sqa:return} to bound the contribution
of the excess $6w-S$.

Throughout this part put $\theta=3/4$ and $\mathcal G=G+\beta h_e$,
with $\beta=3/22$. At each step select a new class and remove two
prime sums at squared exponent $(1-2d)x$, before enlargement.
Apply Lemma~\ref{VC:n20i:operations} with $p=p_0\p$ and $c=x$.
As in \eqref{VQ:pushi:orig}--\eqref{VQ:pushi:step} the sufficient comparisons are
\begin{equation}\label{VC:n20i:origins}
 B-2G>2x,\qquad S/2-w-B/2-G>2x .
\end{equation}
Indeed the two origins including the removals are at most
$H-w+x$ and $D+z+w+2x$. Subtracting $(5-2d)x$ for the nonzero
term gives
\begin{equation}\label{VC:n20i:step}
\begin{aligned}
 &H'=H-6x,\quad w'=w-x,\quad D'\le D,\quad z'\le z-2x,\\
 &\mathcal G'=\mathcal G-2xd-(D-D')/4-(z-2x-z')/2,\\
 &B'=B-(D-D')/2-(z-2x-z'),\qquad
 B'-2\mathcal G'=B-2\mathcal G+4xd .
\end{aligned}
\end{equation}
Consequently the following inequalities hold initially and after
each justified step, including any shortenings,
\begin{equation}\label{VC:n20i:reverse}
\begin{gathered}
 H=1-6(r+h+w_0-w)\ge1-6(.03843+h-w),\qquad H-D_0\ge6(w-h_e),\\
 B\le b_0+3h+x,\qquad B-2\mathcal G\ge b_0-2\cdot.000603=.000014,\\
 \mathcal G\le.000603-.29E-.28h,\qquad G\le G_0-(D_0-D)/4 .
\end{gathered}
\end{equation}
Here $r,h,w_0,E$ refer to the last designation. The first line
uses $r+w_0=a_*-t-e-y$ and $h_e=(h-t)_+$.

\paragraph{Initial and subsequent cutoffs.}
Let $W=.03775$, $\Delta=.00005$. After verifying the initial
cutoff, take the first applicable case in
\begin{equation}\label{VC:n20i:cases}
\begin{array}{c|cccc}
 &w_0\ge W_-&h\le h_+&C&m\\ \hline
 1&.03767&.00004&.000604&680\\
 2&.03750&.00020&.000595&673\\
 3&.03558&.00075&.000557&630\\
 4&.03558&.00220&.000425&440 .
\end{array}
\end{equation}
Stop at the first $w\in[W-m\Delta,W-m\Delta+x)$.
For the initial cutoff use only $w=w_0>.028$, $h<.00377$ and
$H=H_0>.95$. For subsequent cutoffs, including the stopping
point, substitute $w\ge W-m\Delta$ and $h\le h_+$ into
\eqref{VC:n20i:reverse}. Both sets of bounds give
\begin{equation}\label{VC:n20i:cutoffs}
\begin{gathered}
 H>.781,\qquad 3.5\cdot.55w>6h+5.5x,\qquad w/4>.75h+.000604,\\
 2w-3h>(b_0+3h+x)/2+.000604+2x,\\
 .04H+.46\cdot6(w-h)-.21(.125+b_0+3h+x)-w/2-.000604>0 .
\end{gathered}
\end{equation}

Again take $\bar D=\max(D,D_0-.019)$. We have
$6(w-h_e)\le\bar S=H-\bar D\le(s+.019)H<.25H$.
For a product of single primes as auxiliary ideal, the block
conditions of Lemma~\ref{v4sqa:partial} with first block empty hold
by \eqref{VC:n20i:cutoffs}. We also need the following short form
of its proof, with upper exponent $\mathfrak e_2$ for $\mathcal M_2$,
\[
 z\le\bar S/2-w\quad\Longrightarrow\quad
 \mathfrak e_2\le H-w+(6w-\bar S)_+/44+4x .
\]
Indeed, if the initial prime length already satisfies the cutoff,
omit the first removal in the proof of Lemma~\ref{v4sqa:partial}.
All subsequent cutoffs are upper bounds. Thus the pointwise
bounds and the estimate on the exceptional set still apply.
At the stopping length of
\eqref{v4sqa:stop}--\eqref{v4sqa:remainder} use \eqref{v4sqa:product} if primes remain,
and \eqref{v4sqa:inverse} otherwise, since the inverse length is at
most the terminal cutoff there. This proves the short form.

It follows that $z>\bar S/2-w\ge2w-3h>2x$, since
$P-G\ge H-w+\beta h_e+.000007$.
Also $z\le .125+b_0+3h+x$, by the choice of $z_t$ and subsequent
shortenings. Thus the last inequality of \eqref{VC:n20i:cutoffs}
excludes the exceptional exponent. Off that union apply
\eqref{v4sqa:return} with deficit zero and upper length $\bar D$.
It gives
\[
 G\ge-\beta h_e-(\bar D-D)/4-4x .
\]
As $.019/4>.004161+\beta\cdot.00377+4X$, the last inequality
of \eqref{VC:n20i:reverse} forces $\bar D=D$. Consequently
\begin{equation}\label{VC:n20i:reversecut}
 S<.25H,\qquad \mathcal G\ge-4x,\qquad
 B\ge.000014-8x>0,\qquad w/2+G<S/8 .
\end{equation}
The last assertion follows from the bound on $w/4$ in
\eqref{VC:n20i:cutoffs}. This establishes \eqref{VC:n20i:selection}
and \eqref{VC:n20i:origins}. At the initial cutoff in particular,
\[
 h+E\le(.000603+4X)/.28,\qquad h<.0022,\qquad
 w_0\ge W-E-h-x>.03558
\]
by \eqref{VC:n20i:apex}. The cases in \eqref{VC:n20i:cases} therefore
cover all possibilities. This proves by induction that
\eqref{VC:n20i:step} is available up to the indicated stopping point.

\begin{lemma}[The sixth root on a return class]\leavevmode\label{VC:n20i:root}
\resultmark{Lemma}{The sixth root on a return class}
For the class selected by \eqref{VC:n20i:selection} at each of these steps,
\begin{equation}\label{VC:n20i:rootbounds}
 \theta L+3v\le\mathcal G+5x,\qquad
 g\ge w-\mathcal G/\theta-7x .
\end{equation}
If $d\le.0200$, then $\theta L+dB\le\mathcal G+4x$.
\end{lemma}

\begin{proof}
Following \eqref{VQ:pushi:root}, fix the new sixth root $b$ and
take a divisor of $p/(p,b)$ of length
$Y=x\lfloor(w-v)_+/x\rfloor$ in a fixed order of its primes.
This is possible by $y\le v$, also for limiting lengths by
passing to fixed prime counts. Its square divides $u_*$.
Since $v<.075S$, at $H'=H-6v$ and $S'=S-6v$ we have
\[
 H'>.55H+.45D>.76,\qquad .55S<S'\le.30H',
\]
using $D\ge1-.23057-.019$. If $S\ge6w$, then $S'\ge6Y$
and $S'>2x$ by \eqref{VC:n20i:cases}. Otherwise $v<.45w$ and
$S'-2.5Y\ge3.5\cdot.55w-6h>2x$.
In both cases $(6Y-S')_+\le6h_e$, including $w<v$ when $Y=0$.
Also $B+3v+Y-w\ge B-x>0$. Apply \eqref{v4sqa:return} with deficit
zero to this auxiliary divisor and the additional omitted primes
at $b$. The original pairs have divisor multiplicity over each
fixed $b,u_*$. Including the sum over $b$ gives
\[
 P-G+\theta L\le P-3.5v-(Y-w)/2+\beta h_e+4x
                 \le P-3v+\beta h_e+5x .
\]
Use $g\ge w-L-v$ and $5/\theta<7$. Finally apply
\eqref{v4sqa:return} directly on the original class with $Y=w$
and the actual deficit for $d\le.0200$.
\end{proof}

\subsection{Lower bounds for the successive prime deficits}

In each case of \eqref{VC:n20i:cases}, Lemma~\ref{VC:n20i:root} and
the two moment estimates give a lower bound for $d$ on
each interval of length $\Delta$. Summing these bounds gives
a contradiction to \eqref{VC:n20i:reversecut}.

For $0\le i<m$ put $l_i=W-(i+1)\Delta$. The following pairs
$(j,m_j)$ determine a sequence by interpolation between each
two successive indices $j,k$. For $j\le i\le k$ put
\begin{equation}\label{VC:n20i:interpolate}
 \begin{gathered}
 d_i^*=10^{-6}\left\lfloor
      \frac{(k-i)m_j+(i-j)m_k}{k-j}\right\rfloor,\qquad
 T_i=2\sum_{a<i}(\Delta-2X)d_a^*,\\
 G_i=\max(0,C+X-T_i),\qquad T_0=0 ,
 \end{gathered}
\end{equation}
where the formula for $T_i$ includes $i=m$.
\noindent Case $1$.
\[
 \begin{array}{rrrrr}
  (0,19370)&(173,15777)&(189,14692)&(209,14172)&(224,13230)\\
  (238,12389)&(239,12345)&(253,12012)&(268,11173)&(280,10535)\\
  (290,10318)&(315,9089)&(323,8912)&(345,7921)&(371,6967)\\
  (418,5316)&(442,4528)&(473,3611)&(498,2953)&(525,2323)\\
  (561,1566)&(584,1155)&(608,806)&(632,529)&(654,332)\\
  (679,167)
 \end{array}
\]
\noindent Case $2$.
\[
 \begin{array}{rrrrr}
  (0,19373)&(5,19244)&(165,15938)&(184,14664)&(204,14148)\\
  (219,13209)&(233,12371)&(248,11997)&(263,11161)&(275,10527)\\
  (285,10310)&(310,9084)&(318,8909)&(340,7919)&(366,6970)\\
  (413,5322)&(438,4506)&(459,3876)&(486,3143)&(508,2605)\\
  (549,1731)&(571,1312)&(595,934)&(621,610)&(647,362)\\
  (672,188)
 \end{array}
\]
\noindent Case $3$.
\[
 \begin{array}{rrrrr}
  (0,19395)&(43,18286)&(133,16441)&(145,15617)&(160,14631)\\
  (180,14138)&(194,13278)&(210,12338)&(225,11981)&(252,10533)\\
  (263,10284)&(288,9078)&(296,8910)&(319,7901)&(346,6936)\\
  (394,5292)&(419,4493)&(440,3875)&(468,3131)&(490,2604)\\
  (515,2069)&(552,1383)&(573,1047)&(600,693)&(629,406)
 \end{array}
\]
\noindent Case $4$.
\[
 \begin{array}{rrrrr}
  (0,19501)&(46,18336)&(57,17557)&(85,16830)&(102,15667)\\
  (119,14561)&(139,14076)&(170,12260)&(185,11916)&(201,11058)\\
  (213,10444)&(224,10206)&(249,9016)&(257,8855)&(280,7861)\\
  (307,6911)&(356,5259)&(369,4840)&(392,4143)&(403,3833)\\
  (422,3326)&(439,2907)
 \end{array}
\]

\begin{lemma}[Successive lower bounds]\leavevmode\label{VC:n20i:induction}
\resultmark{Lemma}{Successive lower bounds}
At each step before stopping with $l_i<w\le l_i+\Delta$,
we have $d>d_i^*$.
\end{lemma}

\begin{proof}
Proceed in order of increasing $i$. Above $W$ use $d\ge0$.
For a completed interval, the steps of size $x$ account
for at least $\Delta-2X$ in length, apart from any portion
above $w_0$. Indeed one may omit at most one incomplete step
at each end. These omitted top portions have total length at
most $(W-w_0)_+\le E+t\le E+h+x$. Since $0<d_i^*<.0200$,
\eqref{VC:n20i:step} and the previous intervals give, as in
\eqref{VQ:pushi:retbudget},
\begin{equation}\label{VC:n20i:partialsum}
 \mathcal G\le.000603-.25E-.24h+.04x-T_i
                   \le C+.04x-T_i\le G_i .
\end{equation}
For the second inequality, failure of the preceding case of
\eqref{VC:n20i:cases} gives $h>h_{+,\rm prev}$ or
$E+h>W-W_{-,\rm prev}-x$. Substitution gives the stated bound.
The argument also covers intervals skipped entirely above $w_0$.

Write $l=l_i$ and suppose $d\le d_\circ=d_i^*$. Use
\begin{equation}\label{VC:n20i:subst}
\begin{aligned}
 H_-&=.781,\qquad H_+=\min\{1,1-6(W_--l-\Delta)\},\\
 J&=\frac{(1-4d_\circ)l-G_i-1.5h_+-.00002d_\circ}{1-2d_\circ},
 &V_0&=(G_i+5X)/3,\\
 g_0&=l-G_i/\theta-7X,\qquad C_1=3l-3.5h_+-G_i,
 &Z&=2l-3h_+,\\
 M_0&=H_+/2-J, &N&=2M_0+.00002 .
\end{aligned}
\end{equation}
We have $H_-\le H\le H_+$, $v\le V_0$, $g\ge g_0$ by
\eqref{VC:n20i:reverse} and \eqref{VC:n20i:rootbounds}.
The numerical hypotheses used next are
\begin{equation}\label{VC:n20i:lengths}
\begin{gathered}
 0<d_\circ<.0200,\qquad \max\{.002,V_0+X\}<J<l,\\
 2l>b_0+6h_++X+.00002,\qquad H_--6V_0>.76 .
\end{gathered}
\end{equation}
We verify these and the comparisons below in
Section~\ref{VC:n20i:arithmetic}.

\paragraph{Extending the product.}
Adapt \eqref{VQ:pushi:lengths}--\eqref{VQ:pushi:first}. Since
$S\ge6(w-h_e)\ge6(w-h_+)$,
\[
 H-D-z=S/2+w-B\ge4w-6h_+-b_0-x>2J+.00002 .
\]
Append copies of the common prime sum attaining $(.5-d)x$
to reach length
\[
 n'=D+z+x\left\lfloor\frac{H-2J+.00002-D-z}{x}\right\rfloor
       \in(H-2J+.00001,H-2J+.00002].
\]
In this product retain the omitted primes at the sixth root.
By \eqref{v4op:project}--\eqref{v4op:class}, subtracting $v$ for the roots
as in \eqref{VC:n20i:mixed}, the lower exponent is at least
\[
 \begin{aligned}
 &H/2+n'/2+S/4-w/2-G-v-d(S/2+w-2J+.00002)\\
 &\qquad\ge H/2+n'/2+J-v .
 \end{aligned}
\]
Indeed use $d\le d_\circ$ on the nonnegative parenthesis,
$1/4-d_\circ/2>0$, $w\ge l$, $G\le G_i$ and
\[
 (1-4d_\circ)l-G_i-1.5h_++2d_\circ J-.00002d_\circ=J .
\]
This also gives $j\ge H/2+J-v$ by \eqref{VC:n20i:point}.
Since $n'\le H$ and $J>v$, the lower exponent exceeds both
$n'$ and $A+2Q\le H-6v$. Thus $R\ge H/2+J-v-Q/2$.

As $R\le A$, we get $2.5q\le H/2-J$. Take
$N_1=H-2J+.00002-2q$, so $N_1-.00001>1.2(H/2-J)>0$.
Use a pure power of the restored prime sum of length a multiple
$n$ of $x$ in $(N_1-.00001,N_1)$. If $g>Q/2+N_1d$,
\[
 j+(.5-d)n>R+Q/2+n/2\ge H/2+J-v+n/2>\max\{n,A+2Q\} ,
\]
by $2J+q-v-.00001>0$ and $A+2Q\le H-6v-q$.
As in \eqref{VQ:pushi:first}, this contradicts \eqref{v4op:counting}.
Hence $g\le Q/2+(N-2q)d$.

\paragraph{The two possible inverse lengths.}
If $D>M$, the remaining bounds of \eqref{VC:n20i:group} follow from
$7S/12-w/2-G\ge C_1$ and $z\ge2w-3h_+\ge Z$. The comparisons
\eqref{VC:n20i:hyp}--\eqref{VC:n20i:integer} with \eqref{VC:n20i:subst}
give the contradiction of Lemma~\ref{VC:n20i:order}.

If $D\le M$, let $c$ be the new complementary length and put
\[
 c_0=\max\{0,(8/7)(G_i+Nd_\circ+2X)-3l/7\},\qquad
 W_0=l+\Delta+(11/4)(G_i+10X) .
\]
By \eqref{VC:n20i:short}, $c+3v\le c_0$. In
Lemma~\ref{VC:n20i:comp} take $\omega=h_e$.
Then $\lambda\ge6x$ by Lemma~\ref{VC:n20i:root}, and
$W_\alpha+2v\le W_0$. The following comparisons replace
\eqref{VQ:pushi:shorttests},
\begin{equation}\label{VC:n20i:shorttests}
\begin{gathered}
 \max\{8c_0+2X,\ 6c_0+2W_0,\ 3.5c_0+2.5W_0+2X\}<6(l-h_+),\\
 l/2>(11/8)(G_i+10X)+Nd_\circ .
\end{gathered}
\end{equation}
The first gives \eqref{VC:n20i:blocks} since $S\ge6(l-h_+)$.
We have $H-6v>.76$ and $0<S-6v\le.30(H-6v)$ as above.
Now \eqref{VC:n20i:comptest} contradicts the second comparison.
\end{proof}

\subsection{Finite comparisons and conclusion}\label{VC:n20i:arithmetic}

We verify the strict inequalities in Lemmas~\ref{VC:n20i:forward} and~\ref{VC:n20i:induction}
using rational arithmetic, floors and ceilings. We specify the order
of evaluation because equality at an integer can affect the choice
of the moment order.

Use the nine intervals of \eqref{VC:n20i:strips} and the
$680+673+630+440$ intervals of \eqref{VC:n20i:cases}. For each
of the latter, read the adjacent pairs in \eqref{VC:n20i:interpolate}
with the left index included and the right index excluded, then
include the last specified value once. Starting with $T_0=0$,
compute $G_i$ before adding $2(\Delta-2X)d_i^*$ to $T_i$.
Substitute \eqref{VC:n20i:subst} in \eqref{VC:n20i:lengths} and
\eqref{VC:n20i:shorttests}. The least difference between the two
sides in the first comparison of \eqref{VC:n20i:shorttests} exceeds
$.01275$ and in the second exceeds $.00001075$. All differences
in \eqref{VC:n20i:lengths} exceed $.000061$.

For each of the resulting $2432$ sets of parameters perform
the following calculation.
\begin{enumerate}
\item Compute $M_0,E_0,u_0,u_1,u_3$ as in Lemma~\ref{VC:n20i:order}.
For \eqref{VC:n20i:subst} compute also $u_2$. The comparisons of
\eqref{VC:n20i:hyp} hold by substitution. In particular the last
difference exceeds $.01652$. List $u_0,u_1,u_3$, inserting
$u_2$ between the last two entries if $u_2<u_3$.
\item At each listed point compute \eqref{VC:n20i:piece} in the
displayed order. The following are strict lower bounds.
\[
 \begin{array}{c|r}
 H_-/2+J-V_0-2M_0/3-Nd_\circ-\mu &.07519094\\
 n_+-(.5+\rho)Z &.21252\\
 t_1&.00175418\\
 b-\mu&.01297090\\
 (\lceil V_1\rceil-1)t_1-L_1&.00036363
 \end{array}
\]
\item For each consecutive pair of listed points evaluate
\eqref{VC:n20i:integer} for
$\lceil R_{1,-}/\mu_-\rceil\le m\le\lfloor R_{1,+}/\mu_+\rfloor$.
Equivalently multiply $t_1,L_1,R_1,\mu$ at both endpoints by
their common denominator $D_*$, then form $A_m,B_m$ with
these integers. The integer difference in \eqref{VC:n20i:integer}
divided by $D_*(A_m+B_m)$ exceeds $.00023914$. There are
$6766$ pieces and $423548$ comparisons of this kind, including
$18$ pieces and $215$ comparisons for \eqref{VC:n20i:strips}.
Both ends of a closed piece are included even if an integer
value has already occurred in the adjacent piece.
\end{enumerate}
Finally, the four sums in the order of \eqref{VC:n20i:cases} are
\begin{equation}\label{VC:n20i:sums}
\begin{array}{c|c|c}
 m&T_m&T_m-C\\ \hline
 680&.0006094219623024&.0000054219623024\\
 673&.0006014069943624&.0000064069943624\\
 630&.0005646681413184&.0000076681413184\\
 440&.0004730891076360&.0000480891076360
\end{array}
\end{equation}

\begin{proof}[Completion of the proof of Lemma~\ref{VC:n20:I}]
At the stopping point, the same count of complete steps as in
\eqref{VC:n20i:partialsum} applies with $i=m$, since at most $x$
of the last interval remains. By Lemma~\ref{VC:n20i:induction}
and \eqref{VC:n20i:sums},
\[
 -4x\le\mathcal G\le C+.04x-T_m<-4x ,
\]
contrary to \eqref{VC:n20i:reversecut}. This proves
\eqref{VC:n20i:goal}. The argument uses only limiting lengths
and fixed prime counts, with at most $a_*/x$ forward operations
after the initial designation and at most $w_0/x$ single returns.
For fixed $x$ all powers have bounded orders and the auxiliary
moment order is at most $421$. Thus the common test convention
of Section~\ref{v4tra:section} applies at every selection. If the last
uniform assertion failed for a fixed positive addition to the
exponent, take violations at unbounded $U$, with lengths within
$1/j$ of their limits and derivatives bounded by one through
order $j$, with $j\to\infty$. This sequence satisfies every
fixed seminorm condition and contradicts the bound just proved.
\end{proof}

\section{Comparison with complementary divisors}
\label{VC:n20:compare}

In this section we apply Lemmas~\ref{VC:n20:F} and~\ref{VC:n20:I} of
Sections~\ref{VC:n20:ordinary} and~\ref{VC:n20:inverse} to a common family of twists.
At the limiting parameters the ordinary estimate gives
$s_F+4\gamma_F=.229700$ and the inverse estimate gives $\gamma_I=.001450$.
These two equalities replace the quadratic equation of
Theorem~\ref{VQ:pushc:main} by a cubic.

\begin{theorem}\leavevmode\label{VC:n20:main}
\resultmark{Theorem}{The cubic bound with complementary divisors}
Assume the results listed in~\ref{hyp:v4}.
Let $e_*$ be the unique positive root of the primitive polynomial
\begin{equation}\label{VC:n20:cubic}
 \begin{aligned}
 P(e)={}&108919476-1870822251760e\\
        &-1339585033002975e^2-46033507175184375e^3 .
 \end{aligned}
\end{equation}
The number $B^{(2)}=2797/3300-e_*$ has degree three over
$\Q$ and satisfies
\begin{equation}\label{VC:n20c:bound}
 \begin{gathered}
 .847519785079991538605808851751<B^{(2)}\\
 {}<.847519785079991538605808851753<.84752 .
 \end{gathered}
\end{equation}
There is an absolute $\varepsilon_*>0$ such that, for every
number field $F$ and every unitary Hecke character $\psi$ of $F$,
\[
 \beta_\psi=\sup\{\Re\rho:0<\Re\rho<1,\ L_F(\rho,\psi)=0\}
                   \le B^{(2)}-\varepsilon_* .
\]
\end{theorem}

\subsection{Range of the marked comparison}\label{VC:n20c:range}

To apply the inverse estimate of Section~\ref{VC:n20:inverse} near
the root of \eqref{VC:n20:cubic}, we extend both evaluations of
the marked integral to an interval slightly larger than the one
in \eqref{VQ:pushc:box}. We first justify the estimates needed
to select the two long inverse sums.

Use the notation of Sections~\ref{VQ:pushc:range}--\ref{VQ:pushc:lengths}. Write $Y$ for
the exponent $y'$ of \eqref{v4ref:scales}, so the corresponding norm
scale is $Z^Y$. Put
\[
 \begin{gathered}
 x_c=14/25,\quad h_c=1-x_c,\quad Y_0=38/275,\quad P_0=102/275,\\
 B(e)=2797/3300-e,\quad \nu=2e,\quad \ell=11e/2,\quad
 Y=Y_0+2e,\quad v'=2(x_c+Y)-1,\\
 D'=173/275+12e,\qquad X'=237/275+20e,\qquad
 p'=Y+X'-D'=P_0+10e .
 \end{gathered}
\]
Thus
\[
 B(e)=11/12-Y/2,\qquad
 D'/3+(X'-Y)/12=.27+\ell .
\]
Our range is
\begin{equation}\label{VC:n20c:box}
 .000080\le\nu\le.000112,\qquad
 .13826\le K_0=J\kappa<Y,\qquad
 J\in\Z_{\ge1},\quad 0<\kappa\le10^{-11}.
\end{equation}
Subscripts $-,+$ on $Y,p',D',X',\ell$ refer to the two
endpoints of the interval for $\nu$.

\begin{lemma}[Selection of the two long inverse sums]\leavevmode\label{VC:n20c:select}
\resultmark{Lemma}{Selection of the two long inverse sums}
Let $\mathbb K$ contain $\mu_{12}$ and suppose that $\psi$ is
nontrivial on the connected component of the norm-one idele
classes. Use the orientation and tests of
Lemma~\ref{v4norm:orientation}, \eqref{v4ref:raw}, \eqref{v4ref:marks}. In particular use
the two norm tests of Lemma~\ref{ex:05:tests},
so that
\[
  \widehat W_0(0)=0,\qquad
  \mathcal M(1/6)\int_0^\infty W_1(t)\,\dd t\ne0 .
\]
For fixed parameters
in \eqref{VC:n20c:box}, if $\Delta=\beta_\psi-B(e)>0$,
there exists a sequence $Z\to\infty$ on which
\[
 \big|Z^{Y/2}I^\dagger_{\mathcal P}\big|\ge Z^{.27+\Delta/2}.
\]
On a subsequence all the conclusions of Lemma~\ref{v4marks:select}
hold with these parameters, including \eqref{v4marks:support}--\eqref{loss20}.
\end{lemma}

\begin{proof}
Remove the global norm twist and conjugate if necessary so that
$\bar\Lambda\bar G_{\rm fin}\psi$ has angular weight $l\ne0$
at some complex place. This is possible since the weight of
$\Lambda$ there is $l_\Lambda=\pm1$. Both operations preserve
$\beta_\psi$. Fix the exceptional places, including all primes
of sufficiently small norm, before choosing generators and tests.
Take nonnegative smooth prime weights supported in pairwise
disjoint compact subintervals of $(1,2)$, each of integral one
for $dt/t$. Keep the ordinary norm test separate.

\paragraph{The preliminary half-plane.}
We use Proposition~\ref{prop:v4prelim} before marking primes. The
inverse moment at the unit ideal, as in \eqref{v4shift:inverse} and the proof of \eqref{v4shift:tail}, gives the
initial boundary $11/12$ by summing the dyadic differences
of reciprocal polynomials. The two cases $J=0$ of
\eqref{v4tail:cases}, Corollary~\ref{v4tail:conclusion} then give
\[
 \begin{array}{c|c|c}
 \beta_{\rm in}&Y&11/12-Y/2\\ \hline
 11/12&.13&511/600\\
 7/8&38/275&2797/3300
 \end{array}
\]
in this order. Indeed $511/600<171/200<7/8$. The first case
alone suffices for the bound $171/200$ on both families in
\eqref{v4tail:columns}, on $\zeta^6$ of \eqref{v4tail:gsum} and on
every finite twist of $\overline{\Phi_b}$. In particular
$\zeta^6$ has angular weight $48l\ne0$. Apply the assertion
to each fixed character separately. For families of growing
conductor the uniform estimates used below are those of
Lemmas~\ref{v4shift:buffer}--\ref{v4shift:twists}, Proposition~\ref{v4shift:density}.

\paragraph{Before reflection.}
At the upper endpoint $Y_+=38/275+.000112$. Throughout
\eqref{VC:n20c:box},
\[
 \begin{gathered}
 B(e)-b_{\min}=1/14000-e\ge27/1750000,\qquad
 23(.855-B(e))<.18,\\
 D'<.630,\qquad v'<.397,\qquad Y+v'<.54,\qquad
 2Y+.00002<P_0 .
 \end{gathered}
\]
Here $b_{\min}$ is as in \eqref{v4high:boundary}. In the proof of
Proposition~\ref{v4high:comparison} the three local regions
\eqref{v4high:corners} are fixed. In particular the one for the
principal frequency extends to $b_{\min}$. For the other
frequencies, the coefficient of the displaced norm line in
\eqref{v4high:power} is $Y$, and the length of the variable ideal
is at most $h_c+\eta$. Thus the changes from the limiting
exponents are $O(\eta)$ uniformly in $Y$. The three arguments
of $C_{x_c}(s)=s-5/6+x_c/3$ in \eqref{v4high:nonprincipalbound} are, in the
limit,
\[
 11/12-Y/2,\qquad 5/6+h_c/12-Y/2,\qquad
 11/20+5h_c/6-Y/2 .
\]
Each is at most $B(e)$. As in Section~\ref{v4high:nonprincipal}, fix the
displacements first, then the height exponent and then the
orders of decay of the transforms.

For the principal term choose
\[
 0<\eta_0<\min\{\Delta/4,(Y-K_0)/(40(1+h_c)),h_c/1200,\kappa/80\}.
\]
On taking the residues at $w=1$, $z=1/6$ and removing the
prime projections from the double residue, the three decreases
in the exponent relative to $C_{x_c}(\beta_\psi)$ are at least
\[
 (Y-K_0)/20-(1+h_c)\eta_0,\qquad h_c/600-\eta_0,\qquad
 \kappa/40-\eta_0
\]
up to logarithms, by \eqref{v4high:principalmark}, Section~\ref{v4high:principal}. One may therefore
use \eqref{v4high:main} with any
\[
 0<\omega<\min\{\Delta/2,(Y-K_0)/40,h_c/1200,\kappa/80\}.
\]
Only the unmarked main term is Mellin transformed. Its numerator
is nonvanishing on $\Re s\ge b_{\min}$. Since
$C_{x_c}(B(e))+Y/2=.27$, the argument of \eqref{v4high:force}
gives the asserted sequence.

\paragraph{After reflection.}
The short sums in \eqref{v4ref:reduction} have exponent at most
$.27$ since $Y+v'<.54$. In \eqref{v4tail:kernel}, Lemma~\ref{v4tail:cut}
one still has
\[
 D'-.54<.090,\qquad 1.08-v'>.683,\qquad 2Y<.54-.12 .
\]
In particular the estimates for the two discarded ranges use
\[
 \begin{aligned}
 &\max\{.630/2,.630/4+.33/2\}+(.33-.683+.090)/4<.257,\\
 &\max\{(.630-.12)/2-.04,\,
          .630-.06-.08-.33/2+(.33-.683+.090)/4\}<.260.
 \end{aligned}
\]
In Proposition~\ref{v4tail:reduction} take $\beta_{\rm in}=171/200$ and
$a=5/12$. At fixed exterior divisors and Fourier variables use
the signed sum \eqref{v4tail:gsum} before taking absolute values
in $g$. The supports of the marked prime divisors are imposed
before enlarging positive sums. The local inequalities in
Lemma~\ref{v4tail:ledger} have no dependence on $Y$, and
\[
 p'=5Y-.32,\qquad p'-2Y-(D'-.54)/2=.05 .
\]

For a fixed set of primes with product $R$, use $p$ for the
length of $u$, $Q$ for the length of the radical of the common
multiplier $Q_b=Q_c$, and $b_{\rm o},i$ for the lengths of the
two remaining sums in \eqref{v4tail:average}--\eqref{v4tail:lengths}. The lengths
are logarithms to base $Z$. Use brackets for sums of local
quantities weighted by $\log_Z q_\p$ over $\p\mid R$, with
limits taken on a subsequence. At fixed sixth root and unit
sector the sixth-power-free part of $u$ determines a distinct
finite twist. The fixed multiplier cancels in a quotient.
As in the proof of Lemma~\ref{ex:07:exceptional}, for $u=u_*v_*^6$ the conductor
norm is $\ll Z^{p+Q+o(1)}/q_{v_*}^6$. For either family the
count reaching abscissa $3/4+\eta$ through height $4Z^\xi$ has
limiting upper exponent $(p+Q)/4$ by \eqref{v4shift:twistcount}.
Indeed, fix $0<\eta<1/12$ and take the error in the exponent
of that estimate smaller than $\eta$. The sum over the sixth
roots is bounded by
\[
              \sum_{v_*}q_{v_*}^{-6(1/4-\eta)}<\infty .
\]
After fixing the error in the exponent, choose $\xi$ sufficiently
small. Then let the errors tend to zero, as in the proof of Lemma~\ref{ex:07:exceptional}.
This includes $p+Q=0$. The pointwise exponent $.355(b_{\rm o}+i)$ then gives the bound
\[
 D'/4+.105(Y+X')<.262571 .
\]
We exclude these twists before choosing a contributing sum
at each $R$.

For the remaining twists use the partition by abscissae of
\eqref{v4tail:cap}--\eqref{v4tail:holder}. Write $q=2\sigma_0-1$ for its
limiting parameter, $0\le q\le.5$. For $0\le q\le.26$ apply
Lemma~\ref{v4shift:products} as in \eqref{v4tail:sharp} to the conjugate
of the first sum, with two copies of each factor. If $K$ is
the total length of the remaining prime sums, use
\[
 p_*=\max(p,p'-2[k]-Q),\qquad M=p_*+Q,\qquad
 2(b_{\rm o}-K)+2K=2b_{\rm o}\le 2Y-2[k]<p'-2[k]\le M .
\]
The enlarged sum includes the full radical of the multiplier.
The increment $(p_*-p)/4$ is allowed by the two inequalities
$E_j-(T+2k+Q_\p)/4\le0$, $j=1,2$, in Lemma~\ref{v4tail:ledger}.
The other increment is bounded by
\[
 (2Y+2K_0-p'+6\kappa)_+/16\le(.32-Y+6\kappa)/16<.01136 .
\]
For $.26\le q\le.5$ apply the inverse convolution identity
\eqref{v4tail:split} and use \eqref{v4tail:short} on its first two terms.

More explicitly, let $A_0$ be affine through $(0,481/882)$
and $(.4,11/42)$, and $B_0(q)=.32+.36(1/12+(25/24)(.5-q))$.
The respective upper bounds, separating the endpoints in
the fourth moment as in Section~\ref{VQ:pushc:range}, are
\[
 \begin{aligned}
 R_1(q)={}& A_0(q)p'_++qX'_+/2+.02(6A_0(q)-2.145)_+\\
 &+(1-q/.4)(D'_+-.54)/3+(4Y_+-p'_-+6\cdot10^{-11})/16,\\
 R_2(q)={}&Y_+/4+B_0(q)p'_++.244qX'_+
                   +.02(6B_0(q)-2.145)_+\\
 &+.5625(.4-q)_+(D'_+-.54).
 \end{aligned}
\]
Each is convex on its interval. Direct substitution gives
\[
 \begin{array}{c|cccc}
 q&0&.26&.4&.5\\ \hline
 R_1(q)&<.266411&<.268596&&\\
 R_2(q)&&<.269734&<.266341&<.269867
 \end{array}
\]
so all these exponents are strictly below $.27$.

Only the last term of \eqref{v4tail:split} remains. It has the
form $A_u F_m I_{r_1}I_{r_2}$, with
$m+r_1+r_2=i$ and $p\le r_1+Q\le r_2+Q$ after interchanging
the inverse factors if necessary. By \eqref{v4tail:moments}, \eqref{v4tail:long}
the leading exponent is $D'/3+(X'-Y)/12=.27+\ell$.
This extends the required part of Corollary~\ref{v4tail:conclusion}.

We can now apply the proof of Lemma~\ref{v4marks:select} with
$\epsilon_0=\Delta/2$. Indeed the disjoint prime supports give
$K\le b_{\rm o}$ and $K_0-K\le Y-b_{\rm o}$ by divisibility
before any enlargement. With the weight $q_R^{-1}$ kept in
the sum over $R$, first select one sum at each $R$ within a
factor two of the supremum of the normalized positive majorant.
Fix the outer divisors, weights and dyadic scales at that $R$.
Partition by all individual magnitudes, the two sixth-root
lengths and the unit sector. Keep one contributing class per
$R$ before grouping the sets $R$ by these exponents, the
logarithmic count at each $R$, all the bracket sums including
$[1]$, the lengths, the fixed characters and the remaining
marked positions. For each fixed mesh the
number of classes is bounded independently of $Z$. Take
successively finer meshes, fixing the height exponents and
all needed orders of differentiation before each scale limit.
The class count is then $Z^{o(1)}$ and each fixed seminorm of
the chosen weights is $Z^{o(1)}$. The last calculation in
Lemma~\ref{v4marks:select} uses only the preceding estimates,
so it gives \eqref{v4marks:contribution}--\eqref{loss20} with the present $\ell$.
\end{proof}

\subsection{The count of distinct twists}\label{VC:n20c:families}

In Lemma~\ref{VC:n20c:select} a twist may occur for several values
of $R$. We use Lemmas~\ref{v4marks:pool}--\ref{v4marks:digit} to count the distinct twists
and to choose one prime sum common to the moments of
Sections~\ref{VC:n20:ordinary} and~\ref{VC:n20:inverse}.

Put
\[
 \begin{gathered}
 \alpha=113/204,\quad L_*=79/68=3\alpha-1/2,\quad T_*=3-2L_*,\\
 c(t)=(56/51-t)\ell/p',\qquad d_1=2\ell/K_0,\qquad
 d(t)=6d_1^2(1-t)+d_1t .
 \end{gathered}
\]

\begin{lemma}[A common family of twists]\leavevmode\label{VC:n20c:count}
\resultmark{Lemma}{A common family of twists}
Under the hypotheses of Lemma~\ref{VC:n20c:select}, with
$\Delta>0$, there exist limiting parameters
\[
 .14643<\tau<.38718,\qquad 0\le t\le1,\qquad
 0\le\delta\le d_p\le d(t),\qquad .134564d_p\le2t\ell .
\]
At scales $U=Z^{\tau+o(1)}$ one can retain in one unit sector
$U^{j_0+o(1)}$ distinct sixth-power-free ideals of norm at
most $U$, where
\begin{equation}\label{VC:n20c:j}
 j_0=\alpha+L_*\delta-(1+3\delta)c(t)
       \ge\alpha-c(t)+\delta .
\end{equation}
They satisfy Lemmas~\ref{v4mix:center}--\ref{v4mix:moment}, with
$\sigma=3/4-\delta/2$, the zeros of \eqref{v4mix:rho}
in one maximizing family and a common prime sum of length
$x=\kappa/\tau$ whose squared modulus at each ideal is at least
$U^{(.5-d_p)x-o(1)}$.
\end{lemma}

\begin{proof}
We give the inequalities of Section~\ref{VQ:pushc:counting} with the new
endpoints. Write $j$ for the count exponent at each $R$ and
$-\rho_R$ for the exponent of $\sum_R q_R^{-1}$ on the
selected class. Denote the exponents of the four absolute
values by $l_A,l_m,l_{r_1},l_{r_2}$. In the notation of
\eqref{v4tail:local}, \eqref{v4tail:lengths}, \eqref{loss20} put
\[
 \begin{aligned}
 A&=D'-d_0-[w],\quad B=X'+[V]-i,\quad
 \Delta_b=Y-[k]-b_{\rm o},\\
 \eta&=p+\lambda_0-Y+[k]-i+d_0,\qquad
 \delta_A=b_{\rm o}/4-l_A,\\
 \delta_v&=\tfrac12\{p/6+5(v+Q)/6-j\}-l_v\qquad(v=r_1,r_2).
 \end{aligned}
\]
By Lemma~\ref{VC:n20c:select} we have
\begin{equation}\label{VC:n20c:total}
 \begin{aligned}
 [C_\p]+2.145G+\lambda_0/12+A/3+B/12
  &+\eta/3+\Delta_b/4+m/6\\
  &+\delta_A+\delta_{r_1}+\delta_{r_2}+\rho_R\le\ell .
 \end{aligned}
\end{equation}
All terms are nonnegative and both inverse terms occur even
if the two lengths agree. Using \eqref{v4tail:cost}, we obtain
\[
 \begin{gathered}
 p=p'+[V-k+w]+A-B-\lambda_0+\eta,\qquad i-m=X'+[V]-B-m,\\
 Q\le12[C_\p]\le12\ell,\quad p\ge p'-60\ell,\quad
 p+Q\le p'+3\ell,\quad i-m\ge X'-48\ell .
 \end{gathered}
\]
Indeed $-V+k-w\le36C_\p$, $V-k+w+Q_\p\le3C_\p$ and
$-V\le48C_\p$. Define
\[
 p_-=p'_--60\ell_+,\quad p_+=p'_++3\ell_+,\quad
 i_-=X'_--48\ell_+,\quad j_-=(p_-+i_-)/6-2\ell_+ .
\]
Since $l_{r_2}\le r_2/4$,
\[
 j\ge p/6+5Q/6+r_2/3-2\delta_{r_2}\ge j_- .
\]

Factor $u=u_*v_*^6$ and $u_*Q_b=\widetilde u\,a_6^6$ as
in \eqref{v4marks:roots}, with sixth-root lengths $z_6,\xi_6$
respectively. For the count exponent $j_{\rm red}$ of distinct
$\widetilde u$ at one fixed $v_*$, Lemma~\ref{v4marks:pool} gives
\[
 \begin{gathered}
 \tau=p-6z_6+[\widehat q]-6\xi_6,\qquad
 j_{\rm red}\ge j-z_6+Q-\rho_R-\xi_6,\\
 p-6z_6\ge(6j-p)/5,\qquad
 0\le\xi_6\le Q,\qquad Q\le[\widehat q]\le5Q .
 \end{gathered}
\]
The inequality for $p-6z_6$ follows from $j-z_6\le p-6z_6$.
In the multiplicity bound, $\operatorname{rad}(Q_b)$ divides
$\operatorname{rad}(\widetilde u a_6)$, and the other prime
divisors of $R$ have product of length $[1]-Q$. Thus the
argument also applies when the multiplier varies with $R$.
Since $\ell_+=.000308$,
\[
 \begin{aligned}
 .14643&<(6j_--p_+)/5-60\ell_+\le\tau\le p_++48\ell_+<.38718,\\
 j_{\rm red}/\tau&\ge
 \frac{j_--p_+/6-\ell_+}{p_++48\ell_+}>.35415,\qquad X'/\tau<7 .
 \end{aligned}
\]

Put $t=\delta_A/\ell$. By \eqref{VC:n20c:total} and
\eqref{v4tail:cost}, \eqref{v4marks:support},
\[
 K_0-K\le[k]+\Delta_b\le12(1-t)\ell,\qquad
 K\ge K_m:=.13826-12\ell_+=.134564 .
\]
Choose a remaining prime sum of greatest limiting magnitude.
If its exponent is $l_{\rm pr}$, each prime sum in $A_u$
contributes at least $\kappa/4-l_{\rm pr}$ to $\delta_A$.
Consequently
\begin{equation}\label{VC:n20c:dp}
 0\le d_p:=1/2-2l_{\rm pr}/\kappa
 \le 2t\ell/K\le\frac{2t\ell}{K_0-12(1-t)\ell}\le d(t) .
\end{equation}
The last inequality uses the tangent at $t=1$ to the
concave fraction. In particular $d_p\le d_1<.004456$ and
$x=\kappa/\tau<10^{-10}$.

These bounds verify the hypotheses used in the proof of
Lemma~\ref{v4marks:common}. Keep one representative per reduced
ideal, take $U=Z^{\tau+o(1)}$ covering their norms and
conjugate the ordinary sum together with its weight. The
common moving character is now $\overline{\chi_{\widetilde u}}$.
Extra omissions of primes of polynomial norm in the chosen
prime sum change it by $O(Z^{-\kappa/2+o(1)})$ on restoring
those primes, since only $O_\kappa(1)$ such divisors can lie
in the annulus. Keep the zeros of the moving symbol.
The Fourier expansion in the proof of Lemma~\ref{v4marks:common} then gives
one common weight on a class of the same count exponent.

The two backgrounds have angular entries $-10l$ and
$l_\Lambda+3l$ by \eqref{v4tail:fixed}--\eqref{v4tail:columns}. Both entries
differ from zero and from $l_\Lambda$. The finite twists
are distinct in a fixed unit sector by the exterior valuations
modulo six, and their conductor norms are $O(U)$. For fixed
$k'\ge100[\mathbb K:\Q]$ and $0<\epsilon'<1/8$, \eqref{v4shift:twistcount}
bounds the number with a zero of real part at least
$3/4+\epsilon'$ through height $4U^{1/k'}$ by
$O_{\epsilon',k'}(U^{.263})$, since $1.01\cdot.26<.263$.
For any fixed finite list of such exclusions the count
exponent is unchanged. Apply the successive partitions of
Lemmas~\ref{v4mix:center} and~\ref{v4marks:common}, taking $k'$ to infinity
sufficiently slowly. The common prime sum gives $\delta\le d_p$,
and the estimate at the larger limiting abscissa gives
\[
 l_m+l_{r_1}+l_{r_2}\le(1/4-\delta/2)i .
\]
Here we keep the original weights and omissions for each
representative. The limiting magnitudes were common before
reduction, so this last inequality holds for the original
exponents in \eqref{v4marks:contribution}.

It remains to check the count in \eqref{VC:n20c:j}. We have
\[
 c(t)\le(56/51)\ell_+/p'_+<.000911,\qquad
 \delta<.032,\quad (1+3\delta)c(t)<.002,\quad .55<j_0<.592 .
\]
Apply Lemma~\ref{v4marks:digit} with $\widetilde c=(1+3\delta)c(t)$.
For every choice at a prime in $R$,
\[
 E=W+(j_0-1/2)T-k/4+(1/4-\delta/2)V+j_0\widehat q_\p-Q_\p\le0 .
\]
By \eqref{v4marks:contribution},
\[
 .27\le [W]-2.145G-5\lambda_0/12-p/2+j-\rho_R
               +b_{\rm o}/4-t\ell+(1/4-\delta/2)i .
\]
First substitute $j-\rho_R\le j_{\rm red}+z_6-Q+\xi_6$.
Then use $p\le p'+[T]+6G-\lambda_0$, $b_{\rm o}\le Y-[k]$,
$i\le X'+[V]$ from \eqref{v4tail:lengths}. As $j_0>1/2$, this gives
\[
 \begin{aligned}
 j_0\tau-j_{\rm red}
 &\le (j_0-1/2)p'+Y/4+(1/4-\delta/2)X'-.27-t\ell+[E]\\
 &\quad +(6(j_0-1/2)-2.145)G-5\lambda_0/12
                      -(6j_0-1)(z_6+\xi_6)\\
 &\le \left(\frac{56+15\delta}{51}-t\right)\ell
                           -(1+3\delta)c(t)p'\\
 &=-3\delta(1-t)\ell\le0 .
 \end{aligned}
\]
The constant terms use $L_*P_0=(237/275)/2$ and
$(\alpha-1/2)P_0+(38+237)/1100=.27$. Now retain
$U^{j_0+o(1)}$ distinct ideals. Since $L_*-3c(t)>1$,
\eqref{VC:n20c:j} follows.
\end{proof}

\subsection{The two length sets and the lower endpoints}\label{VC:n20c:lengths}

We apply Lemma~\ref{v4mix:moment} to the class in Lemma~\ref{VC:n20c:count}.
We take the ordinary coefficients $F$ and the convolution inverse
$I$ from the same maximizing family. The common prime sum may
remain in the first family. When increasing the height, we retain
the dependence of $c(t)$ and both lower endpoints on $d_p$.

Let $\Sigma(F),\Sigma(I)\subset[0,11]$ be the resulting closed
sets of lengths. Both contain zero. For $D=2l$, $l\in\Sigma(F)$,
or $D=l$, $l\in\Sigma(I)$, and any fixed number $n\ge0$ of
copies of the common prime sum, put $z=nx$. By \eqref{v4mix:lower}
the lower exponent of the second moment is at least
\begin{equation}\label{VC:n20c:lower}
 j_0+(.5-\delta)D+(.5-d_p)z
 \ge \alpha-c(t)+(D+z)/2-d_pz+\delta(1-D).
\end{equation}
The sums have central normalization. In each factor the
scale, the weight and any extra omitted Euler factors are
common to all twists, and every fixed seminorm is $U^{o(1)}$.
The angular conditions in Lemmas~\ref{VC:n20:F} and~\ref{VC:n20:I}
hold by the two entries computed in Lemma~\ref{VC:n20c:count}.

\begin{lemma}[Bounds for the endpoints]\leavevmode\label{VC:n20c:starts}
\resultmark{Lemma}{Bounds for the endpoints}
Put
\[
 L=\frac{1-j_0}{1-2\delta},\qquad C=L_*-3c(t),\qquad
 b=\max\Sigma(F),\qquad r=\max(\Sigma(I)\cap[0,2L]).
\]
Then
\[
 \begin{gathered}
 \Sigma(F)\subset[0,L],\qquad\Sigma(I)\subset[0,r]\cup[C,11],\\
 b+r\ge C,\qquad .52<D<.894\quad(D=2b,\ r).
 \end{gathered}
\]
In particular, writing $s_F=1-2b$, $s_I=1-r$, we have
\begin{equation}\label{VC:n20c:couple}
 s_F>.2125,\qquad s_I>.2130,\qquad s_F+2s_I\le T_*+6c(t).
\end{equation}
\end{lemma}

\begin{proof}
At $z=0$ the upper exponents are $1$ for the ordinary pair
and $\max\{1,(1+5D)/6\}$ for the inverse by
Lemma~\ref{v4shift:base}. Using the left side of
\eqref{VC:n20c:lower} gives $\Sigma(F)\subset[0,L]$ and
$\Sigma(I)\subset[0,2L]\cup[C,11]$, where
\[
 C=(3j_0-1/2)/(1+3\delta)=L_*-3c(t),\qquad
 L\le1-\alpha+c(t)
\]
since $C>2(1-\alpha+c(t))$. Using
$c(t)\le(56/51)\ell_+/p'_+$ before rounding yields
\[
 2L<.894,\qquad C>1.159,\qquad
 \min\{2(C-2L),C-L\}>.52 .
\]
We have $b+r\le3L<10$, so Lemma~\ref{v4mix:gap} gives
$b+r\ge C$. This proves the stated bounds on $D$ and
the last inequality in \eqref{VC:n20c:couple}.

Write $s=1-D$ and suppose $s\le.2130$. Take
$z=x\lfloor s/(2x)\rfloor$. Then $D+z<1$, $z<.107$ and
$D+2z-1+6x\ge4x$. Use Lemma~\ref{v4shift:products} with trivial
multiplier and the preliminary half-plane $171/200$,
as in \eqref{VQ:pushc:small}. Comparing with \eqref{VC:n20c:lower},
\[
 \alpha-c(t)+(D+z)/2-d_pz\le1+(D+2z-1+6x)/4 .
\]
Put
\[
 c_0=\frac{56\ell_+}{51p'_+},\qquad m_0=\frac{K_m}{2p'_+},
 \qquad s_0=4\alpha-2-4c_0-6\cdot10^{-10}.
\]
Using $2t\ell\ge K_m d_p$ from \eqref{VC:n20c:dp} and cancelling
$z/2$, we obtain simultaneously
\begin{equation}\label{VC:n20c:small}
 c(t)\le c_0-m_0d_p,\qquad
 s\ge s_0+(4m_0-.428)d_p .
\end{equation}
Here $s_0>.2120445$ and $.18112<m_0<.18113$.

Suppose $s$ is at most the respective $s'$ in the table
\[
 \begin{array}{c|cccc}
  &s'&\gamma'&a'&\epsilon_i\\ \hline
 F&.2125&.001450&.012&.000001\\
 I&.2130&.002000&.009&.000010
 \end{array}
\]
and put $H=(1-s)/(1-s')\ge1$, $x'=x/H$. Enlarge the positive
moment to the sum over all ideals of norm at most $U^H$.
For the ordinary sum use Lemma~\ref{VC:n20:F} with $a_0=a'$,
since $s'+4\gamma'=.2183$. For the inverse use
Lemma~\ref{lem:inverse20} with $a_0=x'\lfloor a'/x'\rfloor$,
since its upper bound for $\gamma'$ at $.2130$ is $.003495$.
Take the respective prime lengths at this scale to be
\[
 z'=
 \begin{cases}
 x'\lfloor(s'+11/102-\epsilon_F-2\gamma'-2a_0)/x'\rfloor,&F,\\
 x'\lfloor(s'+11/102-\epsilon_I-2\gamma')/x'\rfloor-2a_0,&I .
 \end{cases}
\]
Choose the integer $n=z'/x'$ at the limiting lengths and
keep it fixed. The scales now have lengths divided by $H$,
the seminorms remain of subpower size and the excluded primes
still have product of polynomial norm. Thus the estimates
apply at the converging lengths. In base $U$, as in
\eqref{VQ:pushc:height}, the upper exponent becomes
\begin{equation}\label{VC:n20c:height}
 \alpha+(D+z)/2-g_H,\qquad z=Hz',\qquad
 g_H=\gamma'-(H-1)(\alpha-\gamma').
\end{equation}
In both cases
\[
 0<z\le\frac{1-s_0}{1-s'}
 (s'+11/102-\epsilon_i-2a'-2\gamma'+4\cdot10^{-10})<.300 .
\]
By \eqref{VC:n20c:small},
\[
 g_H-c(t)-d_pz\ge
 \gamma'-c_0-\frac{(\alpha-\gamma')(s'-s)}{1-s'}
 -\frac{(.300-m_0)(s-s_0)}{4m_0-.428}.
\]
The right side has slope greater than $.30$ in $s$ in each
case. At $s=s_0$ its values exceed $.00022005$ and
$.00041952$, respectively. This contradicts \eqref{VC:n20c:lower}
and proves both strict inequalities in \eqref{VC:n20c:couple}.
\end{proof}

\subsection{The cubic equation and the all-height bound}\label{VC:n20c:contactsection}

Lemma~\ref{VC:n20c:starts} allows us to apply Lemmas~\ref{VC:n20:F} and~\ref{VC:n20:I}
to both endpoints at height $U$. In \eqref{VC:n20f:data} and
\eqref{VC:n20i:range} we take the largest permitted initial length
$a_0=.012$ before rounding. The parameters are
\[
 \begin{array}{c|ccc}
 i&\Xi_i&\Gamma_i& k_i\\ \hline
 F&.229700&.001450&11/102-.024001\\
 I&.232330&.001450&11/102-.024010
 \end{array}
\]
where $z=s+k_i-2\gamma$ before rounding. Write
$\Gamma=.001450$. For $s=1-D$, $G=s/4-11/204+\gamma$,
the upper exponent at the actual rounded length $z$ is
\[
 3/4+D/4+z/2-G=\alpha+(D+z)/2-\gamma .
\]
Consequently \eqref{VC:n20c:lower} requires
\begin{equation}\label{VC:n20c:necessary}
 \gamma\le c(t)+d_pz-\delta(1-D)
\end{equation}
whenever the parameters satisfy the hypotheses of the
corresponding lemma.

\begin{lemma}[Limiting endpoints]\leavevmode\label{VC:n20c:contact}
\resultmark{Lemma}{Limiting endpoints}
At $t=1$ and formally $K_0=Y$, put
\[
 \begin{gathered}
 c_1=\frac{55e}{102p'},\qquad d_1=\frac{11e}{Y},\\
 S_F=\frac{\Xi_F(1+2d_1)-4c_1-4d_1 k_F}{1+6d_1},\qquad
 S_I=\frac{\Gamma(1+2d_1)-c_1}{d_1}-k_I .
 \end{gathered}
\]
Then $S_F+2S_I=T_*+6c_1$ has the unique positive solution
$e=e_*$ of \eqref{VC:n20:cubic}. At this solution denote
$c_1,d_1,S_F,S_I$ by $c_*,d_*,s_F^*,s_I^*$ and put
\[
 \gamma_F^*=(\Xi_F-s_F^*)/4,\qquad
 \gamma_I^*=\Gamma,\qquad z_i^*=s_i^*+k_i-2\gamma_i^* .
\]
We have
\begin{equation}\label{VC:n20c:equalities}
 \begin{gathered}
 \gamma_i^*=c_*+d_*z_i^*,\qquad
 s_F^*+2s_I^*=T_*+6c_*,\\
 \Gamma-\gamma_F^*>.00001126,\qquad
 \Xi_I-s_I^*-4\gamma_I^*>.00002348 .
 \end{gathered}
\end{equation}
Moreover $B^{(2)}$ has degree three and satisfies
\eqref{VC:n20c:bound}.
\end{lemma}

\begin{proof}
The equations $\gamma=c_1+d_1(s+k_i-2\gamma)$ with
$\gamma=(\Xi_F-s)/4$ or $\gamma=\Gamma$ give $S_F$ or $S_I$,
respectively. For $a=55/102$ define
\[
 \begin{aligned}
 N_F(e)&=\Xi_Fp'(Y+22e)-4aeY-44ep'k_F,\\
 N_I(e)&=\Gamma p'(Y+22e)-aeY-11ep'k_I .
 \end{aligned}
\]
Thus $S_F=N_F/(p'(Y+66e))$ and $S_I=N_I/(11ep')$. Expanding,
\begin{equation}\label{VC:n20c:polynomial}
 \begin{aligned}
 &11ep'(Y+66e)(S_F+2S_I-T_*-6c_1)\\
 &\quad=11eN_F+2(Y+66e)N_I-11e(Y+66e)(T_*p'+6ae)\\
 &\quad=P(e)/5303203125000 .
 \end{aligned}
\end{equation}
The coefficients of $P$ have greatest common divisor one.
Since $P(0)>0$ and all its other coefficients are negative,
it has exactly one positive zero. Substitution at the two
endpoints gives signs $+,-$ in
\begin{equation}\label{VC:n20c:root}
 .000055972495766037151766905823<e_*<
 .000055972495766037151766905824 .
\end{equation}
This proves \eqref{VC:n20c:bound}. Modulo $43$ the polynomial
is $3+e+10e^2+5e^3$. The remainder of $e^{43}-e$ modulo
this cubic is $21+37e+15e^2$. The next two Euclidean
remainders are $12+16e$ and $42$. Hence the reduction has
no root and $P$ is irreducible over $\Q$.

For the remaining comparisons, $c_1,d_1$ are increasing in
$e$. For either $S_i$ the derivatives in $c_1,d_1$ are
$-1/D_i$ and $-z_i/D_i$, where
\[
 D_F=(1+6d_1)/4,\quad D_I=d_1,\qquad
 z_F=\frac{\Xi_F+k_F-6c_1}{1+6d_1},\quad
 z_I=\frac{\Gamma-c_1}{d_1}.
\]
Both lengths are positive throughout \eqref{VC:n20c:root}.
Substitution at the two endpoints therefore gives
\[
 \setlength{\arraycolsep}{2pt}
 \begin{array}{c|ccc}
 i&s_i^*&\gamma_i^*&z_i^*\\ \hline
 F&(.223945054,.223945055)&(.001438736,.001438737)&
       (.304909718,.304909719)\\
 I&(.226506512,.226506513)&.001450&(.307439649,.307439650)
 \end{array}
\]
and \eqref{VC:n20c:equalities} follows.
\end{proof}

\begin{lemma}[Interpolation between the two endpoint tests]\leavevmode\label{VC:n20c:interpolate}
\resultmark{Lemma}{Interpolation between the two endpoint tests}
Temporarily let $e=e_*$ and $K_0=Y$. Write
\[
 \rho_*=\ell/p',\qquad \lambda=11\rho_*/20,\qquad
 u=1-t,\qquad \omega_1=d_*(1-6d_*).
\]
For $0\le t\le1$ set
\[
 s_i(t)=s_i^*+4\lambda u,\qquad
 \gamma_i(t)=\gamma_i^*-\lambda u,\qquad
 z_i(t)=z_i^*+6\lambda u .
\]
Then
\begin{equation}\label{VC:n20c:margins}
 \begin{aligned}
 &.000982<\gamma_i(t)\le\Gamma,\quad
      s_i(t)+4\gamma_i(t)\le\Xi_i,\quad
      z_i(t)=s_i(t)+k_i-2\gamma_i(t),\\
 &\gamma_i(t)-c(t)-d(t)z_i(t)\ge0,\qquad
 s_F(t)+2s_I(t)-T_*-6c(t)=.6\rho_*u .
 \end{aligned}
\end{equation}
For $t<1$ we have $\gamma_i(t)>c(t)+d(t)z_i(t)$ on both sides.
For every $.000040\le e<e_*$ one can fix $K_0<Y$ and
$\kappa=K_0/J$ as in \eqref{VC:n20c:box} so that, keeping the
functions $s_i(t),\gamma_i(t),z_i(t)$ just defined,
\begin{equation}\label{VC:n20c:finite}
 \begin{gathered}
 \gamma_i(t)>c(t)+d(t)(z_i(t)+4\kappa/.14),\\
 s_F(t)+2s_I(t)>T_*+6c(t)
 \end{gathered}
\end{equation}
for all $t$ at the new $e,K_0$.
\end{lemma}

\begin{proof}
The bounds for $\gamma_i(t)$ follow from Lemma~\ref{VC:n20c:contact}
and \eqref{VC:n20c:root}. The sums $s_i(t)+4\gamma_i(t)$ are
constant. In particular on the inverse side their distance
from $\Xi_I$ remains positive. At the limiting parameters
$c(t)=c_*+\rho_*u$ and $d(t)=d_*-\omega_1u$. Hence
\[
 \begin{aligned}
 \gamma_i(t)-c(t)-d(t)z_i(t)
  &=\{\omega_1z_i^*-\rho_*-(1+6d_*)\lambda\}u
                   +6\omega_1\lambda u^2,\\
 s_F(t)+2s_I(t)-T_*-6c(t)&=(12\lambda-6\rho_*)u .
 \end{aligned}
\]
The linear coefficients on the first line exceed $.00002451$
and $.00003547$, respectively. For these lower bounds use the
left endpoint of \eqref{VC:n20c:root} in $d_*(1-6d_*)$ and
the right endpoint in $z_i^*,\rho_*,(1+6d_*)\lambda$.
Indeed $d_*<.004456$ and $d(1-6d)$ is increasing there.
Also $.6\rho_*>.000497$. This proves \eqref{VC:n20c:margins}.

For the smaller $e$, take
\[
 \max(.13826,11e/d_*)<K_0<Y .
\]
Such a choice exists because $11e/(Y_0+2e)$ increases with
$e$ and $.13826<Y_-$. The two endpoint values of each of
$c(t),d(t)$ have strictly decreased. Both are affine in $t$
and $z_i(t)>0$. Thus the two differences in the second line
of \eqref{VC:n20c:margins}, evaluated with the new $c,d$, have
positive minima. Take an integer $J$ sufficiently large that
$\kappa=K_0/J\le10^{-11}$ and the extra $4d(t)\kappa/.14$
is smaller than the corresponding minimum for each $i$.
\end{proof}

\begin{proof}[Proof of the bound $\beta_\psi\le B^{(2)}$ in Theorem~\ref{VC:n20:main}]
First let $\mathbb K$ contain $\mu_{12}$. The case of finite
order, including global norm twists of finite-order characters,
is covered by~\ref{hyp:v4} and Section~\ref{qrh20}. Otherwise fix
$.000040\le e<e_*$ and the parameters of
Lemma~\ref{VC:n20c:interpolate} before choosing the prime tests.
If $\beta_\psi>B(e)$, Lemmas~\ref{VC:n20c:select}--\ref{VC:n20c:starts}
give the two actual endpoints $s_F,s_I$ in \eqref{VC:n20c:couple}
and $x=\kappa/\tau<\kappa/.14$.

Suppose $s=s_i\le s_i(t)$ on either side. Use
$\gamma=\gamma_i(t)$ and take the prime length
\begin{equation}\label{VC:n20c:rounded}
 z=
 \begin{cases}
 x\lfloor(s+k_F-2\gamma)/x\rfloor,&i=F,\\
 x\lfloor(s+11/102-.000010-2\gamma)/x\rfloor
                  -2x\lfloor .012/x\rfloor,&i=I .
 \end{cases}
\end{equation}
These choices use $a_0=.012$ in Lemma~\ref{VC:n20:F} and
$a_0=x\lfloor .012/x\rfloor$ in Lemma~\ref{VC:n20:I}. In both
cases $|z-(s+k_i-2\gamma)|\le 2x$, $0<z\le z_i(t)+4x$
and $2z<1-s$ by the intervals in Lemma~\ref{VC:n20c:contact}.
The hypotheses on $s,\gamma$ hold by \eqref{VC:n20c:couple}
and \eqref{VC:n20c:margins}. Use $n=z/x$ fixed at the limiting
lengths in \eqref{VC:n20c:lower}. The estimates at converging
lengths with an arbitrarily small fixed error in the exponent
suffice, since
\[
 \gamma_i(t)>c(t)+d(t)(z_i(t)+4x)\ge c(t)+d_pz
\]
by \eqref{VC:n20c:finite}. This contradicts
\eqref{VC:n20c:necessary}. Thus
\[
 s_F+2s_I>s_F(t)+2s_I(t)>T_*+6c(t),
\]
contrary to \eqref{VC:n20c:couple}. This proves $\beta_\psi\le B(e)$.

For a general field $F$ take $\mathbb K=F(\mu_{12})$ and
$\mathcal G=\operatorname{Gal}(\mathbb K/F)$, an abelian group.
As in Section~\ref{VQ:pushc:contact}, up to finitely many Euler factors,
\[
 L_{\mathbb K}(s,\psi\circ\N_{\mathbb K/F})
       =\prod_{\theta\in\widehat{\mathcal G}}L_F(s,\psi\theta).
\]
Indeed at an unramified prime with Frobenius of order $f$,
put $X=\psi(\p)q_\p^{-s}$. The local denominators on the right
multiply to $(1-X^f)^{|\mathcal G|/f}$, the denominator on the
left. Continue the identity into the open critical strip, where
all factors are holomorphic and the finitely many omitted Euler
factors are regular and nonzero. The trivial $\theta$ shows
that each zero in question persists over $\mathbb K$.
Let $e\uparrow e_*$ to obtain the asserted bound. Each scale
limit was taken at fixed field, character and $J$.
\end{proof}

\subsection{Optimality for the two separate moment comparisons}
\label{VC:n20c:optimality}

The equality in Lemma~\ref{VC:n20c:contact} limits the improvement
obtainable from the separate moment estimates of
Section~\ref{VC:n20c:contactsection}. To determine this limit, we allow
the original cutoffs to vary as in Proposition~\ref{VQ:pushc:scope}
and solve the resulting continuous optimization problem.

\begin{proposition}\leavevmode\label{VC:n20:scope}
\resultmark{Proposition}{Range of the complementary divisor comparison}
For a proposed boundary $B$ take $1/2<x_c<1$, $0<Y\le1/2$,
$0<K_0\le Y$ and require
\[
 \begin{aligned}
 B_1&=83/60-5x_c/6-Y/2\le B,\qquad B_2=11/12-Y/2\le B,\\
 \ell&=2x_c+9Y/4-7/12-B,\qquad 0\le2\ell/K_0\le1/2,\\
 p&=3x_c+5Y-2,\qquad X=8x_c+10Y-5 .
 \end{aligned}
\]
Consider the unrounded comparison of Proposition~\ref{VQ:pushc:scope},
also allowing Lemmas~\ref{VC:n20:F} and~\ref{VC:n20:I} for the
ordinary pair and the single inverse sum respectively.
Retain the shifts $.000001,.000010$, set all rounding errors
and tolerances to zero and allow any initial lengths in the
stated ranges. Allow separate thresholds for the two sums,
depending on the deficits, with different tests on successive
intervals. These may use Lemmas~\ref{VQ:pushf:main} and~\ref{VQ:pushi:main},
Lemmas~\ref{lem:ordinaryplus20}, \ref{lem:inverse20}, \ref{lem:newordinary} and~\ref{lem:newinverse} and the base and short product
tests in Lemma~\ref{lem:count20}, enlarging any positive moment
to height $U^H$, $H\ge1$. Combine the two exclusions only
through $b+r\ge C$. The separate tests can use zero
and the prescribed endpoints. They cannot assume the existence
of another short positive length.

Require in particular the case $t=1,\ \delta=0$, with equal
inverse lengths $X/2$, equal deficit per unit marked length
and all other deficits zero. Use in this case
\[
 j=1/6+X/(6p),\qquad c=\alpha-j,\qquad d=2\ell/K_0
\]
in base $Z^p$. Then the supremum of $2797/3300-B$ in this
comparison is $e_*$.
\end{proposition}

\begin{proof}
For $.000040\le e<e_*$ the proof above applies with $z=s/2$
in the short product test and without the integer parts in
\eqref{VC:n20c:height} and \eqref{VC:n20c:rounded}. The strict
inequalities in Lemmas~\ref{VC:n20c:starts} and
\ref{VC:n20c:interpolate} persist. This proves the lower bound
for the supremum.

Suppose $e=2797/3300-B>e_*$. Set
\[
 w=Y-Y_0-2e,\qquad u=x_c-14/25+3w/5 .
\]
Then $w,u\ge0$, since $B_2-B=-w/2$ and $B_1-B=-5u/6$.
As in \eqref{VQ:pushc:variation},
\[
 \begin{aligned}
 \ell&=11e/2+21w/20+2u,\\
 p&=P_0+10e+16w/5+3u,\\
 X&=237/275+20e+26w/5+8u .
 \end{aligned}
\]
In particular $p>0$ and $X-2p=2x_c-1>0$, so $j>1/2$.
The required case has trivial fixed prime sets and sixth
roots, $m=G=\lambda_0=0$, and the full deficit $\ell$
on the marked primes, permissible since $\ell\le K_0/4$.
Each inverse length $X/2$ exceeds $p$. At the stated $j$,
\[
 \frac12\left(\frac p6+\frac{5X}{12}-pj\right)=\frac X8,
 \qquad
 -p/2+pj+Y/4-\ell+X/4=B-5/6+x_c/3+Y/2 .
\]
Thus the second moment and the pointwise estimate agree on
each inverse sum. In this scalar comparison $C=3j-1/2=L_*-3c$.
For separate exclusions to contradict $b+r\ge C$, the
thresholds must therefore satisfy
\begin{equation}\label{VC:n20c:need}
                     s_F+2s_I\ge T_*+6c .
\end{equation}

\paragraph{Variation of the cutoffs.}
Write $\Delta c=c-c_*$, $\Delta d=d-d_*$. Expanding as in
\eqref{VQ:pushc:direction} gives
\[
 \begin{aligned}
 p\Delta c&=(55/102-10c_*)(e-e_*)\\
 &\quad +(19/51-16c_*/5)w-(35/204+3c_*)u,\\
 Y\Delta d&\ge (11-2d_*)(e-e_*)+(21/10-d_*)w+4u .
 \end{aligned}
\]
Since $c_*<.000082$ and $d_*<.004456$ by \eqref{VC:n20c:root},
$p\Delta c>-.172u$ and $Y\Delta d>4u$. Also
\[
 p-(51/19)Y=(88/19)e+(49/95)w+3u\ge0,\qquad
 .08\cdot51/19>.172 .
\]
It follows that
\begin{equation}\label{VC:n20c:direction}
               \Delta d\ge0,\qquad \Delta c+.02\Delta d>0 .
\end{equation}

\paragraph{The moment inequalities.}
To exclude $s$ by a transfer estimate at height $U^H$,
set $s'=1-(1-s)/H$ and use $z'$ for the prime length in
base $U^H$. Equation \eqref{VC:n20c:height} requires, in the
closure of the inequalities,
\[
 \gamma\ge c+dHz'+(H-1)(\alpha-\gamma)\ge c+dz',\qquad
 z'=s'+k-2\gamma,\qquad k\ge k_i .
\]
All the permitted $\gamma$ are less than $\alpha$.
An upper bound on $s'$ therefore bounds $s\le s'$.
Use one inequality $\gamma\le A-B's'$ of the estimate in
question, with $0\le B'\le1/4$, and put
\[
 \begin{aligned}
 D_{B'}&=B'(1+2d)+d,\qquad z_0=s_i^*+k-2(A-B's_i^*),\\
 R_0&=(1+2d_*)(A-B's_i^*-\gamma_i^*)-d_*(k-k_i).
 \end{aligned}
\]
By \eqref{VC:n20c:equalities},
\begin{equation}\label{VC:n20c:variation}
 D_{B'}(s'-s_i^*)\le R_0-\Delta c-z_0\Delta d .
\end{equation}
For Lemma~\ref{VC:n20:F} take $(A,B')=(\Xi_F/4,1/4)$.
For Lemma~\ref{VC:n20:I} take $(A,B')=(\Gamma,0)$.
In both cases $R_0\le0$ and $z_0\ge z_i^*>.30$.
For the older ordinary estimates the intercept of
$s+4\gamma$ is at most $.229385<\Xi_F$. For the older
inverse estimates it is at most
$.231520<s_I^*+4\Gamma$, including the restriction
$s+4\gamma\le.22988$ of Lemma~\ref{lem:inverse20}.
The initial lengths allowed by these estimates are at most
$.012$ on both sides. Taking $B'=1/4$ and $4A$ equal to
the respective intercept gives the same bounds for $R_0,z_0$.

Since $0<D_{B'}\le1$ and $z_0>.14$,
$z_0/(1+6D_{B'})>.02$. Equations \eqref{VC:n20c:direction}
and \eqref{VC:n20c:variation} imply on the respective sides
\[
 s_I\le s_I^*,\qquad
 D_{B'}(s_F-s_F^*-6\Delta c)
 \le -(1+6D_{B'})\Delta c-z_0\Delta d<0 .
\]
For fixed $e,w,u,K_0$ the difference from the upper bound
on $s_F$ is at least $\Delta c+.02\Delta d$.

\paragraph{The shorter products.}
At $H=1$ the base test gives the threshold $2j-1$.
The short product test compares
\[
 j+(1-s)/2+(.5-d)z\quad\text{and}\quad 1+(2z-s)_+/4
                        \qquad(0\le z\le s).
\]
The difference of the first and second expressions has slopes
$.5-d$ and $-d$, so its maximum is at $z=s/2$. The threshold
is $S_0=(4j-2)/(1+2d)\ge 2j-1$. At height $U^H$ the second
expression becomes $H+(2z+1-s-H)_+/4$ and the maximum
difference occurs at $z=(H-1+s)/2$. It decreases in $H$
with derivative $-3/4-d/2$. The base test also weakens with $H$.

At the limiting parameters,
\[
 .21346<S_0^*=\frac{4(\alpha-c_*)-2}{1+2d_*}
          <.21347<s_F^*<s_I^* .
\]
Since $2S_0^*/16>.02$ and $d\le1/2$, \eqref{VC:n20c:direction}
gives
\[
 \begin{aligned}
 (1+2d)(S_0-S_0^*)&=-4\Delta c-2S_0^*\Delta d\le0,\\
 (1+2d)(S_0-S_0^*-6\Delta c)
 &=-(4+6(1+2d))\Delta c-2S_0^*\Delta d<0 .
 \end{aligned}
\]
Thus the same upper bounds for the thresholds hold on
taking suprema over all the allowed tests. We conclude that
\[
 s_F+2s_I-6c<s_F^*+2s_I^*-6c_*=T_*,
\]
contrary to \eqref{VC:n20c:need}. In fact the pair
$s_F=s_F^*+6\Delta c$, $s_I=s_I^*$ gives $b+r=C$ and
escapes the strict exclusions. Both $s_i$ lie in $(0,1)$,
since $u\le Y/8$, $p\ge(51/19)Y$ give $\Delta c>-.0081$,
and $j>1/2$ gives $c<.054$. The shorter product inequalities
also give $s_i\ge S_0\ge2j-1$.
\end{proof}

Proposition~\ref{VC:n20:scope} is a statement about the continuous
inequalities. It requires neither the existence of arithmetic
families realizing the limiting data nor a conclusion about
optimality for a fixed positive mesh.

\subsection{Excluding equality at the limiting boundary}
\label{VC:n20c:strict}

The additional short factor in Lemma~\ref{VC:n20:F} excludes
small positive lengths from both sets in Section~\ref{VC:n20c:lengths}.
By the periodicity argument of Lemma~\ref{v4rig:periodic},
equality would then imply a rationality condition contradicting
Lemma~\ref{VC:n20c:contact}.

\begin{proof}[Completion of the proof of Theorem~\ref{VC:n20:main}]
If there were no absolute positive improvement, take
$e_n>e_*$ decreasing to $e_*$ in \eqref{VC:n20c:box}. For each
$n$ choose a field and a character with $\beta_\psi>B(e_n)$.
By the factorization in Section~\ref{VC:n20c:contactsection}
the field may be taken to contain $\mu_{12}$. Choose
$K_{0,n}<Y_n$ with $Y_n-K_{0,n}\to0$ and $J_n\to\infty$
so that \eqref{VC:n20c:box} holds. For each fixed $n$ use
Lemmas~\ref{VC:n20c:select}--\ref{VC:n20c:starts}, taking the
scale limit first. The zero in \eqref{v4mix:rho}, the two
length sets and the prime sum refer to the same class.

\paragraph{Limits of the two lengths.}
Suppress the index $n$. We have $x=\kappa_n/\tau\to0$.
Use $c(t),d(t)$ at $e_n,K_{0,n}$ and keep the functions
$s_i(t),\gamma_i(t),z_i(t)$ of Lemma~\ref{VC:n20c:interpolate}
fixed. Pass to a subsequence on which
$t,d_p,\delta,s_F,s_I$ converge, with $t\to t_\infty$.
If the limit of $s_i$ were less than $s_i(t_\infty)$,
use $\gamma=\gamma_i(t)$ and \eqref{VC:n20c:rounded} on that
side. The hypotheses hold for all large $n$ by
\eqref{VC:n20c:couple} and \eqref{VC:n20c:margins}.
Then $z=s_i+k_i-2\gamma_i(t)+O(x)$ has limit strictly
less than $z_i(t_\infty)$. In \eqref{VC:n20c:necessary} use
$d_p\le d(t)$ and $1-D=s_i>0$. The limit of $d(t)$ is
positive even at $t_\infty=0$. The resulting inequality
contradicts \eqref{VC:n20c:margins}. Hence the two limiting
endpoints are at least $s_i(t_\infty)$. By \eqref{VC:n20c:couple}
and the term $.6\rho_*(1-t_\infty)$ in \eqref{VC:n20c:margins},
\[
 t_\infty=1,\quad s_F\to s_F^*,\quad s_I\to s_I^*,\quad
 b\to b_*=(1-s_F^*)/2,\quad r\to r_*=1-s_I^* .
\]
In particular $C\to C_*=L_*-3c_*=b_*+r_*$.

On either side we can now take
\begin{equation}\label{VC:n20c:near}
              \gamma=\gamma_i^*-\tfrac14(s_i-s_i^*)_+ .
\end{equation}
This respects both $\gamma\le\Gamma$ and $s_i+4\gamma\le\Xi_i$,
and $\gamma>.00044$ for all large $n$. The rounded lengths
tend to $z_i^*$. From \eqref{VC:n20c:necessary} and
$\gamma_i^*=c_*+d_*z_i^*$ we deduce
\begin{equation}\label{VC:n20c:deficits}
                     d_p\longrightarrow d_*>0,\qquad
                     \delta\longrightarrow0 ,
\end{equation}
since $d_p\le d(t)\to d_*$ and $s_i^*,z_i^*>0$.

\paragraph{A gap above zero in both length sets.}
Take $a'=5\cdot10^{-11}$. Suppose that for some fixed
$0<\eta<a'$ infinitely many of these classes have a length
$h\in[\eta,a']$ in either set. Pass to that subsequence and
fix which set supplies $h$. Take $D=2b$, $\gamma$ as in
\eqref{VC:n20c:near} for $i=F$, and $z$ as in
\eqref{VC:n20c:rounded}. Put
\[
 N=z/x-\lceil h/x\rceil,\qquad
 \xi=x\lceil h/x\rceil-h\in[0,x),\qquad h+Nx=z-\xi .
\]
As $z\to z_F^*>.30$ and $h\le a'$, both $N$ and
$\lfloor .012/x\rfloor-\lceil h/x\rceil$ are nonnegative
for large $n$. Lemma~\ref{VC:n20:F} permits one ordinary or
inverse factor of length $h$ in place of $\lceil h/x\rceil$
prime sums. It gives upper exponent $\alpha+(D+z)/2-\gamma$
at the original $z$.

To obtain the lower bound, make both choices of weights on
the same twists as in Section~\ref{VQ:pushc:strict}. For each fixed $n$,
use the suprema over the smooth weights in the proof of
Lemma~\ref{v4mix:moment} for both $b$ and $h$.
For $0<\eta'<1/4$ take closed rational neighborhoods of
diameter less than $\eta'$ and smooth unit balls of order
$k'>1+20/\eta'$. For each twist the suprema at both lengths
are at least $U^{-o(1)}$. Choose dyadic scales and expand the
weights in the logarithmic variable. The tails beyond
$|m|=U^{\eta'}$ are $O_{k'}(U^{11+(1-k')\eta'})$ and the
sums of the absolute coefficients are bounded. Thus at each
length some dyad and frequency give modulus $\gg U^{-\eta'}$
for the sum in \eqref{v4mix:bracket}. There are
$O((U^{\eta'}\log U)^2)$ pairs of choices. Keep the most
frequent pair and let $\eta'$ decrease sufficiently slowly.
This retains count exponent $j_0$ and gives both common
weights with every fixed seminorm $U^{o(1)}$. The coefficients
of the two sums come from the same maximizing family, with
the same omitted Euler factors in $F$ and $I$.

Return to central normalization by multiplying each sum by
its scale to the power $\sigma-1/2$ and absorbing the
normalized power in the weight. Use the sum at $b$ twice,
that at $h$ once and the common prime sum $N$ times. These
multiplicities are fixed at the limiting lengths for the
given $n$. The lower exponent is
\[
 j_0+(.5-\delta)(D+h)+(.5-d_p)(z-\xi-h).
\]
By \eqref{VC:n20c:j} and the upper exponent just proved,
\[
 \gamma\le c(t)+d_pz-(d_p-\delta)h
                 +(.5-d_p)\xi-\delta(1-D).
\]
With \eqref{VC:n20c:deficits} and $\xi<x\to0$ this implies
$\gamma_F^*\le c_*+d_*z_F^*-d_*\eta<\gamma_F^*$.
Thus, for every fixed $0<\eta<a'$,
\[
 (\Sigma_n(F)\cup\Sigma_n(I))\cap[\eta,a']=\varnothing
                         \qquad\text{for all sufficiently large }n .
\]

\paragraph{The limiting ratio.}
The inclusions of Lemma~\ref{VC:n20c:starts}, the limits just
obtained and the gap show that \eqref{v4rig:contact}--\eqref{v4rig:gap} hold,
with $0<a'<\min(b_*,r_*)/4$ and $0<C_*<2$. Hence
Lemmas~\ref{v4rig:normalize} and~\ref{v4rig:periodic} imply $b_*/C_*\in\Q$.
These lemmas allow the fields to vary with $n$.

By Lemma~\ref{VC:n20c:contact} the same ratio equals
$\mathcal N(e_*)/\mathcal D(e_*)$. With $Y=Y_0+2e$ and
$p'=P_0+10e$ these polynomials are
\[
 \begin{aligned}
 \mathcal N(e)&=\{p'(Y+66e)-N_F(e)\}/4,\\
 \mathcal D(e)&=(Y+66e)(L_*p'-165e/102)/2 .
 \end{aligned}
\]
These are polynomials of degree at most two, and
$\mathcal D(e_*)>0$. The denominators of their coefficients
are prime to $43$. Direct reduction gives
\[
 \mathcal N(e)\equiv4+19e+35e^2,\qquad
 \mathcal D(e)\equiv22+18e+39e^2\pmod{43}.
\]
The minor $4\cdot18-19\cdot22\equiv41\bmod43$ is nonzero.
Thus the polynomials are linearly independent over $\Q$.
A rational value of the ratio would give a nonzero
polynomial of degree at most two over $\Q$ vanishing at
$e_*$. This contradicts the irreducibility of \eqref{VC:n20:cubic}
and proves the theorem.
\end{proof}

\part{Longer ordinary and inverse moments}\label{v6:newmoments}
\section{The ordinary moment with two square divisors}\label{qr21:ordinary}

In this section we increase the upper bounds on $s+4\gamma$
and $\gamma$ in Lemma~\ref{VC:n20:F} while shortening the
permitted initial transfer.
A square divisor of the twisting argument can supply several
new prime factors at once. We allow the last such divisor to
extend beyond the prescribed length. Section~\ref{qr21:Freturn}
returns these factors together. In the subsequent returns
we use two different choices of the divisor for orbital summation.
Lemma~\ref{qr21:Fcomplement} uses the complementary divisor of the
higher radical. Lemma~\ref{qr21:Fpartial} uses a prescribed number
of single primes and retains the complementary divisor until
after summation. This second choice gives the larger lower bound
for the radical needed in Section~\ref{qr21:Fsingle}. For small values of the
prime-sum parameter near the end of the return we use the
incidence inequality \eqref{qr21:Iincidence} of
Section~\ref{qr21:inverse}. Its proof is independent of
the ordinary moment.

\subsection{Statement and notation}\label{qr21:Fsetup}
We use the hypotheses of Section~\ref{VC:n20f:setup}. In particular, let
$K\supset\mu_{12}$ and take the places $S_K$, prescribed
generators, unit sectors and sextic symbols of
Section~\ref{v4shift:setup} and Section~\ref{v4tra:section}. For an exterior ideal $a$ let
$q_a=\N a$. Sum over nonzero $S_K$-integers modulo sixth
powers of units. After conjugation if necessary and removal
of norm twists, every factor has the form
\[
 \sum_{(a,\mathfrak d_i)=1}
 \frac{\alpha_i(a)}{\sqrt{q_a}}\,
 \Phi_i(a)\overline{\chi_a[u]}\, W_i(q_a/Y_i).
\]
An ordinary factor has $\alpha_i=1$, an inverse factor has
$\alpha_i=\mu$ and a prime sum has
$\alpha_i(a)=\one_{a\ {\rm prime}}\log q_a$.
Symbols vanish on nonunits. Each fixed unitary character
$\Phi_i$ is unramified outside $S_K$, nontrivial on the
connected norm-one component and differs in angular weight
from $\Lambda$ at some complex place. We allow fixed finite
twists. The omission ideal $\mathfrak d_i$ has polynomial
norm. In each factor the omissions, the scale $Y_i$, and the
smooth weight on a fixed compact annulus are common to all
twisting arguments. Lengths are limiting logarithms to base $U$.

\begin{lemma}[Ordinary moment]\leavevmode\label{qr21:F}
\resultmark{Lemma}{Ordinary moment}
Assume the results in~\ref{hyp:v4}. Put
\begin{equation}\label{qr21:Fpolygon}
 \begin{gathered}
 \Xi_F=.231018,\quad \Gamma_F=.00163456,\quad a_F=.00915,\qquad
 s\ge .2120,\quad 0\le\gamma\le\Gamma_F,\quad s+4\gamma\le\Xi_F,\\
 \theta_0=11/204,\quad \theta=\theta_0-\gamma,\quad
 D_0=1-s,\quad G_0=s/4-\theta,\\
 0<x\le\varepsilon=10^{-10},\quad 0\le a_0\le a_F,\quad
 z_0=n_0x,\quad n_0\in\Z_{\ge0},\\
 |z_0-(1.5s-2G_0-10^{-8}-2a_0)|\le2x .
 \end{gathered}
\end{equation}
Let $B_0$ be a product of two ordinary factors of total length
$D_0$. For prime sums $Q_i$ of length $x$ we have
\begin{equation}\label{qr21:Fmoment}
 \sum_{0<q_u\le U}\left|B_0(u)\prod_{i=1}^{n_0}Q_i(u)\right|^2
 \le U^{3/4+D_0/4+z_0/2-G_0+o(1)} .
\end{equation}
We may replace $\lceil h_\circ/x\rceil$ prime sums by one
ordinary or inverse factor of length $0<h_\circ\le\varepsilon$
with the orientation and character conditions above. Its
scale, weight and omitted Euler factors are common to all
twists. Retain $z_0$ on the right of \eqref{qr21:Fmoment}.

The lengths may tend to the stated values with fixed counts
and all fixed test seminorms $U^{o(1)}$. For any fixed
$\epsilon>0$, the bound with $\epsilon$ in place of $o(1)$
holds in a neighborhood of the limiting lengths on a fixed
$C^k$ unit ball, for some finite $k$.
\end{lemma}

We prove the lemma by contradiction in the following subsections.
We use the analytic estimates and the length inequalities of
Lemmas~\ref{VC:n20f:radical}--\ref{VC:n20f:gap}, with the changes in the selection
of divisors justified below. The scalar verifications for this
section are in Lemma~\ref{qr21:Fchecks}. All terminating decimals
denote exact rational numbers.

At height $H$ let $p$ be an auxiliary squarefree ideal of length
$w$, and let $B$ have total length $D$. Write $z$ for the sum
of the lengths of the remaining prime sums. As in
\eqref{VC:n20f:norms}--\eqref{VC:n20f:state}, \eqref{VC:n20i:norm}--\eqref{VC:n20i:holder}, put
\begin{equation}\label{qr21:Fnorm}
\begin{aligned}
 E(p)&=\sum_{0<q_u\le U^{H-2w+o(1)}}
       \left|B(up^2)\prod_iQ_i(up^2)\right|^2,\\
 \mathcal R_\zeta&=U^{-\zeta w}\Big(\sum_p E(p)^\kappa\Big)^{1/\kappa},
 \qquad \kappa=1/(1+\zeta),\quad 0\le\zeta\le1,\\
 S&=H-D,\quad T=S/2-w,\quad B'=z-T,\quad P=H-w+B'/2.
\end{aligned}
\end{equation}
We allow restrictions on the pairs $(u,p)$.
If the number of $p$ occurring is $U^{w-L+o(1)}$, then
\[
 \mathcal M_1=\mathcal R_1\al U^{-(1-\zeta)L}\mathcal R_\zeta,
 \qquad\mathcal R_\zeta\al U^{-\zeta L}\mathcal M_2,
 \qquad\mathcal M_2=\mathcal R_0,
\]
where $\al$ allows a factor $U^{o(1)}$.

Suppose \eqref{qr21:Fmoment} fails by a fixed positive power of
$U$ on a sequence. We keep a strict lower exponent $P-G$ on a
subsequence. Thus a bound $\le U^{P-G+o(1)}$ suffices for a
contradiction. The number of steps is bounded at fixed $x$.
Use the partitions of Lemma~\ref{v4mix:center} and
Section~\ref{VC:n20f:counts}, separating the common tests and Fourier modes
before selecting a contributing class. On dividing into
$U^{o(1)}$ classes we apply the triangle inequality to the square
root of \eqref{qr21:Fnorm}, since $2\kappa\ge1$.

\subsection{Three operations on the auxiliary divisor}\label{qr21:Fdiv}
In this subsection we describe the operations used in
Lemma~\ref{qr21:Fincrease}. The first two can increase the
auxiliary divisor. In the third we remove a part of it
supported on the sixth root. All three apply to \(\mathcal M_1\).

Take $h_\circ=0$ if the additional sum is absent. As in
\eqref{VC:n20f:init}, put
\[
\begin{gathered}
 i_0=\max\{\lfloor a_0/x\rfloor,\lceil h_\circ/x\rceil\},
 \quad a_{\rm in}=i_0x,\quad \xi=x\lceil h_\circ/x\rceil-h_\circ,
 \quad z_c=z_0+2a_{\rm in},\\
 \tau=\theta_0-\Gamma_F,\quad T_0=4\tau-10^{-8}-4\varepsilon,\quad
 P_{\rm in}=3/4+D_0/4+z_0/2.
\end{gathered}
\]
The first transfer uses the argument in
the proof of Lemma~\ref{lem:v4short}. Here the
transferred length is $a_{\rm in}-\xi$ and the total length
beyond $B_0$ is $z_0-\xi$. The remaining squarefree part
of the extra factor has length at most $\varepsilon$.
Keep this part even when its length tends to zero.
The zero frequencies have upper exponents $1$ and
$D_0+z_0+a_{\rm in}-2\xi$, with
\[
\begin{aligned}
 P_{\rm in}-G_0-1&\ge T_0/2-a_F>.0928,\\
 P_{\rm in}-G_0-D_0-z_0-a_{\rm in}+2\xi
 &=3s/4-G_0-z_c/2+2\xi\ge 5\cdot10^{-9}-3\varepsilon .
\end{aligned}
\]
Only this first transfer is needed from that proof.
In Section~\ref{qr21:contact} we take $h_\circ=0$.

Start with \(\rho=\pi=0\). These quantities will record the
third operations. At \(a=ix\) put
\[
 \begin{gathered}
 H=1-6\rho,\quad E=a-w-\rho,\quad y=D_0-D,\quad S=s+y-6\rho,\\
 L_1=L+\rho,\quad b=z_c-3a-\widehat\beta_i-z,\qquad
 \widehat\beta_i=x\lfloor\beta(a)/x\rfloor .
 \end{gathered}
\]
The function \(\beta\) is specified below. We retain the strict
lower exponent \(P-G+2\pi\) for \(\mathcal M_1\). The ideal \(p\)
may have the optional factor of length at most \(\varepsilon\),
single primes of length \(x\) and a distinguished squarefree divisor,
initially the unit ideal. All factors are pairwise coprime.
The restrictions on earlier ideals are retained up to divisor
multiplicity.

\textit{Choice of factorizations.}
For the applications of Lemmas~\ref{v4tra:oneblock}--\ref{v4tra:back}, the
factorization prescribed for an outer ideal must be fixed before
the positive sum is enlarged. We specify the order of the
choices. First fix the norm dyads of the required factors,
including any extra factor from the first transfer. For each
new squarefree ideal $e$ order the permitted factorizations
of $e$. At fixed $x$ the number of factors is bounded, so
the divisor estimate gives $U^{o(1)}$ possibilities uniformly
in $e$. Partition the sum according to the position of the
chosen factorization in this ordering. For each index the
factorization is now a function of $e$ alone. Indeed
\[
 \mathcal R_\zeta^{1/2}
 = U^{-\zeta w/2}\left\|(E(p)^{1/2})_p\right\|_{2\kappa},
 \qquad 2\kappa=2/(1+\zeta)\ge1 .
\]
The triangle inequality, first for the inner square sum
and then for this norm, permits the partition with a factor
$U^{o(1)}$. We may therefore retain one part in a lower
bound and sum the estimates over all indices in an upper
bound.

In the complementary choice, prescribe the factorization
of the surviving ideal $p'$ first. For $p'=ed$ the map
$(u,p')\mapsto(ud^2,e)$ has divisor multiplicity since
$d^2\mid(ud^2)$. Repeat the ordering for $e$, with the
omitted sixth root fixed and with the common radius in
\eqref{qr21:Fnorm}.

On a contributing class write $up^2=\upsilon u_* b_6^6$
with $\upsilon$ a unit and $u_*=\prod_{j=1}^5u_j^j$,
the $u_j$ squarefree and pairwise coprime.
If $\xi_j$ is the limiting exponent of $|Q_j(up^2)|^2$,
put $d_i=\min(.5,\min_j(.5-\xi_j/x))$.
We work off the exceptional sets of Section~\ref{VC:n20f:setup}, so $d_i\ge0$.
Let $I_i$ be the sum of $t_j d_j$ over the preceding steps,
where $t_j$ is the length removed at step $j$.
When $G_0\le .002365$ we use $0$ in place of $d_j$ in
every preceding discard, weakening the resulting lower bound.
Thus $I_i=0$ in this case, while $d_i$ on the current class
is still defined by the minimum above.

\textit{A single prime.}
Provided the two origins are excluded, discard
\(t_i=2x+\widehat\beta_{i+1}-\widehat\beta_i\)
and transfer one prime by \eqref{v4tra:for}, increasing \(a\) by \(x\).
Use the proof of Lemma~\ref{VC:n20f:in}.
In the proof of \eqref{v4tra:for}, the old ideal is fixed,
with its entire symbol retained, until the last summation.
The only requirement on its decomposition is divisor multiplicity.
In particular the argument applies to our enlarged ideals. After each decrease
of \(H\) apply \eqref{v4tra:for} at base \(U^H\). Its proof works
for the fixed prime length \(x/H\) and the free length
\((H-2w)/H\) in that normalization. Multiply the exponents
by \(H\) to return to base \(U\).
For each origin the sum of square roots over old ideals has
at most \(U^{w-L+o(1)}\) terms, so its squared exponent decreases
by \(2L\). Since the new ideal is the old one with at most one
prime added, the number of ideals increases by at most
\(U^{w'-w+o(1)}\), where \(w'\) is the new length.
Thus the next value of \(L\) is at least the present one.

\textit{A divisor of the twisting argument.}
On the selected class put
\[
 f=\frac{u_2u_3u_4u_5}{(p,u_2u_3u_4u_5)},\qquad c=\log_U q_f .
\]
Fix its norm dyad in the preliminary partitions. Thus \((f,p)=1\) and
\(f^2\mid u\). This operation will be used only for \(c\ge10^{-6}\). Replace
\((u,p)\) by \((u/f^2,pf)\) and record \(f\) in the distinguished divisor. The
twisting argument does not change, including its unit class and every zero of
a symbol. The new radius is \(U^{H-2(w+c)+o(1)}\). Use
\[
 c'=x\lceil c/x\rceil,\qquad 0\le c'-c\le .0001c,
 \qquad a'=a+c',\qquad w'=w+c .
\]
Discard
\[
 t_i=3c'+\Delta\widehat\beta,\qquad
 \Delta\widehat\beta=\widehat\beta(a+c')-\widehat\beta(a)
\]
at squared exponent at most \((.5-d_i)t_i\) before enlarging the positive
moment, and add \(d_it_i\) to \(I_i\). In particular the change in
\(\widehat\beta\) uses the value of \(d_i\) on the present class even if
\(a<a_1<a+c'\).

To compare the sums over the old and new outer ideals, decompose the inner
square \(E(p)\) before the discard into squares \(E(p,f)\). Take dyads of
\(E(p,f)\) and of the number of contributing \(f\)'s per \(p\) in a dyad. The
original lower exponent persists on a choice of dyads by the triangle
inequality in \(\mathcal M_1^{1/2}\). After the individual truncations in
Section~\ref{VC:n20f:counts} there are only \(U^{o(1)}\) dyads, since the number of
prime factors is fixed. If the count exponent per old \(p\) is \(\nu\), put
\(D_c=c-\nu\ge0\). At this dyad
\[
 \sum_{p,f} E(p,f)^{1/2}
 =U^{\nu/2+o(1)}\sum_p\left(\sum_f E(p,f)\right)^{1/2}.
\]
The loss from the change of norm is exactly \(D_c\), including \(U^{-w}\) in
the definition of the norm. The new lower exponent is at least
\[
 P-G+2\pi-D_c-(.5-d_i)t_i,\qquad G'=G-c/2+D_c-d_i t_i .
\]
Indeed \(P'=P-c/2-t_i/2\). In collecting the pairs at a given \(pf\) there are
only divisor-many decompositions. The next deficit in the number of outer
ideals is at least \(L+D_c\).

\textit{A factor of the sixth root.}
In the initial partitions, before projection onto distinct
\(u_*\), fix the limiting length \(\delta\) given by
\begin{equation}\label{qr21:Fremoved}
 R_2=u_2u_3u_4u_5,\qquad e=p/(p,R_2),\qquad
 \delta=\log_U q_e .
\end{equation}
We have \(e\mid b_6\) since \(p\) is squarefree and \(p^2\mid up^2\).
Take the third operation only if \(\delta\ge10^{-7}\).
For a fixed \(e\) substitute
\[
 p'=p/e,\quad u'=u/e^4,\qquad H'=H-6\delta,\quad
 w'=w-\delta,\quad S'=S-6\delta .
\]
Indeed \(e^6\mid up^2\) implies \(e^4\mid u\) and
\[
 u'(p')^2=up^2/e^6,\qquad H'-2w'=H-2w-4\delta.
\]
Take the actual quotient with the prescribed generators to
preserve the unit class. The only change to the sums is the
common extra omission at \(e\), since
\(\chi_a[e^6]=\one_{(a,e)=1}\). A single prime is either retained
or removed. The optional factor and the distinguished divisor
may shorten.

To make this choice write \(E(p,e)\) for the inner square
restricted to the pairs giving \(e\). We have
\[
 \sum_p E(p)^{1/2}\le\sum_e\sum_p E(p,e)^{1/2}.
\]
Group the \(e\)'s by dyads of the number of distinct \(p\)'s
over each \(e\). One of the \(U^{o(1)}\) dyads retains the
lower exponent in this inequality. Let \(\nu\le\delta\) be the
count exponent of the \(e\)'s in it. Each \(p\) has only
divisor-many \(e\)'s, so for any such \(e\) the support in \(p\)
has exponent at most \(w-L-\nu\), where \(L\) refers to the
class before taking these further dyads. Choose a single \(e\)
by the same inequality. The exponent of the sum of square
roots decreases by at most \(\nu\). At fixed \(e\) the maps
\(p\mapsto p/e,\ u\mapsto u/e^4\) are injective.
The normalization changes from \(U^{-w}\) to \(U^{-w+\delta}\).

Use \(a'=a,\ \rho'=\rho+\delta,\ \pi'=\pi+\delta-\nu\).
Since the new value of \(B'\) is the old one plus \(2\delta\),
we have \(P'=P-4\delta\). The next lower exponent is
\[
 P-G+2\pi-2\nu+\delta=P'-(G-3\delta)+2\pi'.
\]
Hence \(G'=G-3\delta,\ L'\ge L-(\delta-\nu)\), the latter by the
bound on the support over \(e\). No prime sum has been removed.
Repeat the partitions at this new height.

Let \(C_f=\sum c,\ D_f=\sum D_c,\ \xi_f=\sum(c'-c)\)
over all second operations so far, including the contributions of
factors subsequently removed. Then
\begin{equation}\label{qr21:Ftransfer}
 \begin{gathered}
 0\le\pi\le\rho,\quad
 0\le D_f\le\min(C_f,L+\pi),\quad
 0\le \xi_f\le .0001 C_f,\quad E,y,b\ge0,\\
 G=G_0-I_i-E/2-y/4-b/2-C_f/2+D_f+\xi_f/2-3\rho .
 \end{gathered}
\end{equation}
Both \(E\) and the successive lower bounds on \(L+\pi,L_1\)
are nondecreasing. Let \(F_0\) be the current distinguished divisor.
For each prescribed remaining outer ideal \(p/F_0\),
\begin{equation}\label{qr21:Fcount}
 C_f-\rho\le\log_U q_{F_0}\le C_f,\qquad
 \#\{F_0\}\le U^{C_f-D_f+o(1)} .
\end{equation}
Let \(A_0\) be the product of the initial ideal and all
single primes transferred, \(B_0\) the product of the factors
from the second operation and \(e_j\) the factors removed in the
third operation. The identity
\[
 A_0(B_0/F_0)=(p/F_0)\prod_j e_j
\]
has fixed right side. Thus \(A_0\), its decomposition and the
assignment of removed factors to earlier steps admit at most
divisor multiplicity. This remains true for repeated primes.
For any such assignment recover the single primes transferred
and the original outer ideal in their prescribed order. At
each successive second operation there are at most
\(U^{c-D_c+o(1)}\) choices for the whole new factor. Its
remaining part is determined. Subsequent restrictions preserve
this estimate. We use \eqref{qr21:Fcount} in Section~\ref{qr21:Freturn}.

\subsection{The increase of the auxiliary divisor}\label{qr21:Fforward}
We now prescribe how many prime sums to remove. The induction
below uses the radical estimates in Sections~\ref{qr21:Frad}
and~\ref{qr21:Fchoice}.

From \eqref{qr21:Fpolygon} we obtain
\[
 \begin{gathered}
 a_{\rm in}\le a_F,\quad
 -4x\le z_c-(1.5s-2G_0-10^{-8})\le6\varepsilon,\\
 a_{\rm in}<z_0,\quad z_c<.33892,\quad 2z_0<D_0,\qquad
 .75s-z_c/2-G_0\ge5\cdot10^{-9}-3\varepsilon .
 \end{gathered}
\]
In particular the first origin is excluded since
\[
 P_{\rm in}-G_0-1\ge T_0/2-a_F>.0928,\qquad T_0>.2091 .
\]
For the initial transfer, take the additional sum, if present,
and \(i_0-\lceil h_\circ/x\rceil\) prime sums. The two origins have upper
exponents \(1\) and \(D_0+z_0+a_{\rm in}-2\xi\), both strictly below
\(P_{\rm in}-G_0\). Thus \eqref{v4tra:for} and the proof of Lemma~\ref{lem:v4short},
as in Section~\ref{VC:n20f:forward}, gives a first moment with lower exponent
\(P_{\rm in}-G_0-w\), where \(w\le a_{\rm in}\),
\(D\le D_0\) and \(z\le z_c-3a_{\rm in}\).
This is \eqref{qr21:Ftransfer} at the initial step.
For \(i_0=0\) use the original moment.
For \(G_0\le .002365\) put \(\bar G=.002365\),
\(a_*=x\lfloor.0284/x\rfloor\), \(\beta=I_*=0\),
\(f(a)=0\) for \(a<a_*\) and \(f(a_*)=.0151\).
Use only single primes after the initial transfer in this case. We will exclude the last
class by the inequality
\[
 (1-2\cdot.0151)\cdot.002365-.0151(T_0-2\cdot.0284)+3\varepsilon<0 .
\]
For \(G_0>.002365\) let \(\bar G=\Xi_F/4-\theta_0<.003834\) and put
\[
 a_1=.034569,\quad a_T=.035866,\quad a_t=.035880,\quad
 a_+=.036691,\quad a_*=x\lfloor a_+/x\rfloor .
\]
Use \(f=\beta=0\) up to \(a_F\), then the following pieces, with \(t\)
increasing linearly from 0 to 1 on each. Put
\[
 v=\frac{a-a_1}{a_+-a_1},\qquad q(v)=.082v+.0171v^2+.0399v^3 .
\]
The last column uses the same \(v\) on the last two pieces. The numerical
entries are the coefficients of \(10^8 f\) in ascending powers of \(t\).
\[
\setlength{\arraycolsep}{3pt}\begin{array}{c|rrrrrr|c}
 {[a_F,a_1]} &506679&1395980&-33710&-2543&122&11&0\\
 {[a_1,a_t]} &1866539&68156&-173&-26&-1&0&q(v)\\
 {[a_t,a_+]} &1934495&41898&-98&-7&0&0&q(v)
\end{array}
\]
The last column gives \(\beta\). Take right-hand values at the joins. Let
\[
 I_*=\int_{a_F}^a f(v)(2+\beta'(v))\,dv-10\varepsilon,\qquad
 \widehat\beta=x\lfloor\beta(a)/x\rfloor
\]
on the positive part and \(I_*=0\) on the zero part. At a single-prime
transfer on the positive part we require
\begin{equation}\label{qr21:Fmin}
 d_i\ge f(a)-1.321L_1-.562E .
\end{equation}
At \(a=a_*\) we shall instead use
\begin{equation}\label{qr21:Fendmin}
 d_i\ge f(a)-.000470-1.20L_1-.17E .
\end{equation}
Below \(a_F\) the bound zero suffices. Use the second and third
operations only for \(a_F\le a<a_*\) when \eqref{qr21:Fmin} fails.
For the second operation starting at \(a<.03316\) we have
\(a+c'<a_1\). For \(.03316\le a<a_*\), Lemma~\ref{qr21:Fselection}
gives
\[
 f(a)>f_l,\qquad
 d_i\ge f(a)-\Delta-.17E-1.20L_1,\qquad c'\le c_{\max}.
\]
The next two constants give bounds for the mean of \(\beta'\)
and its first moment. For each interval in \eqref{qr21:Fblocks},
with \(a\) in that interval and \(0<h\le\min(c_{\max},a_+-a)\),
we have
\begin{equation}\label{qr21:Framp}
 \frac{1}{h}\int_0^h\beta'(a+y)\,dy\le m_0,\qquad
 \frac{2}{h^2}\int_0^h y\,\beta'(a+y)\,dy\le m_1 .
\end{equation}
Write \(d_\beta=a_+-a_1\).
The derivative of \(\beta\) is increasing after \(a_1\) and
vanishes below \(a_1\). At each \(t\in[0,1]\) we have
\[
 a+th\le a+t\min(c_{\max},a_+-a)
 \le a_{\rm right}+t\min(c_{\max},a_+-a_{\rm right}).
\]
Consequently both maxima in \eqref{qr21:Framp} are bounded by
the integrals at \(a=a_{\rm right}\) with \(h\) as large as
possible. If \(a_{\rm right}=a_+\), take right sides by a
limit from below. Write
\[
 v=(a_{\rm right}-a_1)/d_\beta,\qquad
 H=\min(c_{\max},a_+-a_{\rm right})/d_\beta .
\]
For intervals beginning before \(a_1\) we bound both
left sides by \(q'(\max(0,v+H))/d_\beta\).
On the other intervals integrating \(q'(v+tH)\) against
\(dt\) and \(2t\,dt\) gives the respective upper bounds
\[
 \frac{q'(v+H/2)+.0399H^2/4}{d_\beta},
 \qquad
 \frac{q'(v+2H/3)+.0399H^2/6}{d_\beta}.
\]
Substitution gives the last two comparisons with \(m_0,m_1\) below.
\begingroup\small
\begin{equation}\label{qr21:Fblocks}
 \setlength{\arraycolsep}{3pt}\begin{array}{cc|rrrrr}
 a_{\rm left}&a_{\rm right}&\Delta&c_{\max}&m_1&m_0& f_l\\ \hline
 .033160&.033400&.0007212&.0013305&40.197&40.197&.0179314\\
 .033400&.033700&.0006969&.0012861&43.991&43.991&.0180565\\
 .033700&.034000&.0006667&.0012309&49.159&49.159&.0182129\\
 .034000&.034200&.0006368&.0011761&52.934&52.934&.0183691\\
 .034200&.034350&.0006170&.0011397&56.255&56.255&.0184732\\
 .034350&.034460&.0006022&.0011126&58.884&58.884&.0185513\\
 .034460&.034530&.0005914&.0010928&60.559&60.559&.0186085\\
 .034530&a_1&.0005845&.0010802&61.465&61.465&.0186449\\
 a_1&.034800&.0005807&.0010732&57.855&53.057&.0186651\\
 .034800&.035000&.0005523&.0010214&63.303&57.994&.0187852\\
 .035000&.035200&.0005291&.0009791&69.705&63.885&.0188890\\
 .035200&.035350&.0005071&.0009391&74.746&68.653&.0189928\\
 .035350&.035500&.0004914&.0009105&80.534&74.111&.0190705\\
 .035500&.035600&.0004765&.0008833&84.361&77.811&.0191482\\
 .035600&.035700&.0004669&.0008659&88.697&81.946&.0191999\\
 .035700&.035750&.0004576&.0008490&90.647&83.881&.0192517\\
 .035750&.035800&.0004531&.0008409&92.954&86.090&.0192775\\
 .035800&.035850&.0004487&.0008329&95.313&88.355&.0193034\\
 .035850&a_T&.0004444&.0008250&95.881&88.948&.0193292\\
 a_T&a_t&.0004430&.0008225&96.117&89.277&.0193375\\
 a_t&.035925&.0004418&.0008204&96.880&90.348&.0193447\\
 .035925&.035970&.0004380&.0008136&97.652&91.436&.0193679\\
 .035970&.036120&.0004343&.0008069&100.285&95.183&.0193912\\
 .036120&.036260&.0004226&.0007856&102.828&98.851&.0194686\\
 .036260&.036400&.0004124&.0007672&105.452&102.682&.0195408\\
 .036400&.036530&.0004030&.0007504&107.963&106.386&.0196129\\
 .036530&.036620&.0003951&.0007362&109.742&109.033&.0196798\\
 .036620&a_+&.0003900&.0007272&111.169&111.169&.0197261
 \end{array}
\end{equation}
\endgroup
Use the interval containing the starting point, taking
right-hand values at the joins. For \(a<a_T\) we have \(a+c'\le a_*\).
If \(a+c'>a_*\), stop at the current class and use a modified
last transfer in Section~\ref{qr21:Freturn}.

\begin{lemma}[Increase of the divisor]\leavevmode\label{qr21:Fincrease}
\resultmark{Lemma}{Increase of the divisor}
The case \(G_0\le.002365\) is impossible. Otherwise the three
operations in Section~\ref{qr21:Fdiv} lead to a class of lower
exponent \(P-G+2\pi\) for \(\mathcal M_1\), with either
\(a=a_*\) and \eqref{qr21:Fendmin}, or \(a_T\le a<a_*\) and
a divisor for the second operation satisfying
\[
 a_*<a+c\le a_++ .000722,\quad
 s-6a_*>2x,\quad C_f+c+4\rho<.0076669
\]
and the bounds of \eqref{qr21:Fblocks}. At every class visited,
\eqref{qr21:Ftransfer} holds and
\begin{equation}\label{qr21:Fintegral}
 I_i\ge I_*-.110E-.2567L_1-.0431C_f.
\end{equation}
\end{lemma}

\begin{proof}
We prove the assertions by induction. For each previous class
use \eqref{qr21:Fmin} if a single prime was transferred, and
the stated alternative for a second operation. The third
operation contributes zero to both the sum and the integral. At the current class
we will apply Lemma~\ref{qr21:Fselection} below. Its hypotheses
depend only on the preceding steps and the coarse bounds derived
here. Here is the estimate for the longer steps in \eqref{qr21:Fintegral}. For
a step with \(a<.03316\) and \(a'=a+c'\) one has \(\beta(a')=0\), so the
omitted integral is at most \(.04c'<.0431c\). Otherwise put
\(b_i=\Delta\widehat\beta\) and \(B_1=.524(m_1+2)/2\), with the
constants in \eqref{qr21:Fblocks}. We have
\(0\le b_i\le(m_0+.0001)c'\) since \(x\le.0001c'\).
Indeed, for a completed step \(c'\le h_1:=\min(c_{\max},
a_+-a_{\rm left})\), so \eqref{qr21:Framp} applies with \(h=c'\).
On \([.03316,a_+]\) the function \(f\) is continuous and has derivative
at most .524 on each open piece. The second bound of
\eqref{qr21:Framp} then gives
\[
 \int_a^{a+c'}(f(v)-f(a))(2+\beta'(v))\,dv\le B_1(c')^2.
\]
We claim that
\[
 (2c'+b_i)f(a)+B_1(c')^2-(3c'+b_i)d_i
 \le(.255E+1.321L_1)(2c'+b_i)+.0431c.
\]
If \(b_i\le8c'\), use only \((2c'+b_i)d_i\) and
\(10\Delta+B_1 h_1<.0431/1.0001\). Otherwise
\[
 \begin{aligned}
 1.20(3c'+b_i)&\le1.321(2c'+b_i),\\
  .17E(3c'+b_i)&\le .255E(2c'+b_i),\\
  (m_0+3.0001)\Delta-f_l+B_1 h_1
   &<.0431/1.0001 .
 \end{aligned}
\]
The coefficients of \(E,L_1\) from ordinary and longer steps
together are at most
\[
 .562\,T_*<.110,\qquad 1.321\,T_*<.2567,\qquad
 T_*=2(a_+-a_F)+.139+2\varepsilon .
\]

The rounding error in replacing \(\sum f(a)\Delta\beta\) by \(\sum
f(a)\Delta\widehat\beta\) is at most \(x\) times the total variation and the
terminal value of \(f\), by summation by parts over the actual steps.
This is less than \(.04x\) since \(0\le f<.020\) is increasing
on the positive part. For ordinary steps the one-sided integral
error is at most \(x\{2(a_+-a_F)+.139\}\). A starting step
meeting \(a_F\) adds at most \(2x\cdot.02\). The total is
less than \(2\varepsilon\).
Thus on the positive part one may retain \(8\varepsilon\)
on the right of \eqref{qr21:Fintegral}.

Write \(\widehat G=G-L\) for the effective loss in the full positive sum,
ignoring \(2\pi\) except where specified. One may use the inherited
lower bound on \(L+\pi\) before choosing the next class. Set
\[
 k=I_i-I_*+E+L_1+(y+b)/2+C_f/2-D_f-\xi_f/2 .
\]
By \eqref{qr21:Ftransfer}--\eqref{qr21:Fintegral},
\begin{equation}\label{qr21:Fbalance}
 \begin{aligned}
 k&\ge .890E+.200\max(L_1,C_f)+(y+b)/2,\\
 \widehat G&=G_0-I_*+E/2+y/4-k-2\rho\le\bar G-I_*-2\rho,\\
 B'-2\widehat G
 &\ge T_0-2a-\beta+2I_*-.22E+6\rho.
 \end{aligned}
\end{equation}
For direct estimates of \(E,y,b\), use \(\widehat G\le G_0-I_i-E/2-y/4-b/2-.49995 C_f-2\rho\). For the last line
use the coefficient .890 of \(E\) in the first line. In the case
\(G_0\le.002365\) take \(\bar G=.002365\), \(I_i=I_*=C_f=D_f=0\) and
\(k=E+L+(y+b)/2\), so \eqref{qr21:Fbalance} still holds.

As in the proof of Lemma~\ref{VC:n20f:in}, we first check the coarse bounds. At a
prior class \(\widehat G\ge-3x\) implies \(E\le 2(G_0+3x)\). At the next step
\(E\) increases by at most \(x\). Also
\[
 C_f\le.007667,\quad C_f\le a-a_F\ \text{if }C_f>0,\quad
 B'-2\widehat G>.001+6\rho
\]
by \eqref{qr21:Fbalance} and \(T_0-2a-\beta+2I_*>.0028\) on the nonzero
pieces. The bounds on a newly added factor in Section~\ref{qr21:Fchoice} use
only the preceding class. Through \(a_1\) one has \(s-6a>2x\). Afterwards, at
an ordinary step the preceding class gives \(G_0\ge I_*(a-x)-3x\) by
\eqref{qr21:Fbalance}. Use \(\beta'<112\) and \(114f<2.26\) on the last two pieces and
\(4\tau+4I_*(a)-6a>300\varepsilon\) as in Section~\ref{VC:n20:ordinary}. For a longer step
completed before the last transfer and ending after \(a_1\) the proof below gives \(s-6(a+c')>2x\) directly. At a third operation \(S-6w\) is unchanged. Also
\(3\delta\le3v\le\widehat G+5x\) at the preceding class
by Section~\ref{qr21:Frad}, with \(v=\log_U q_{b_6}\).
Thus \(2(\rho+\delta)\le\bar G+5x\).
It follows by induction that \(\rho<.00192\), even before
the coarse bound at the new class.

The two origins at every single-prime transfer are excluded by \(B'-2\widehat
G >.001\) and
\[
 .75S-z/2-1.5w-\widehat G+2\pi\ge .75s-z_c/2-G_0>0
\]
because both origins save \(2L\). In the second difference
the contribution \(-3\rho\) from \(.75S-1.5w\) cancels
that in \(G\), and \(L+2\pi-D_f+(C_f-\xi_f)/2\ge0\)
by \eqref{qr21:Ftransfer}. The exceptional pairs are negligible with
\(G\le2\cdot.003834\). Indeed Section~\ref{qr21:Fchoice} gives \(C_f\le 2(\bar
G+\eta)+.0001\cdot.007667<.0076669\), so \eqref{qr21:Ftransfer} gives \(G\le\bar
G+.50005 C_f<2\cdot.003834\). Therefore
\[
 P-G-H/4-.71(D+z)
 =H/2-.46D-.21z-w/2-G>0
\]
by \(H\ge1-6\cdot.00192,\ D\le.7880,\ z\le .33892\).
For the coarse return bound put all factors other than the single
primes first as a single block. Its length is at most
\(C_f+\varepsilon\). Put \(\bar D=\max(D,D_0-.02)\).
Then \(H-\bar D<.30H\),
\(6(C_f+\varepsilon)<H-\bar D-2w\), and
\(H-\bar D-6w\ge s-6a>2x\).
Cauchy's inequality on the restricted outer ideals gives
\(\mathcal M_2\) lower exponent \(P-\widehat G\). The argument of
the proof of Lemma~\ref{VC:n20f:in} with \(\widehat G\) in place of \(G\)
excludes \(\bar D>D\) and gives
\[
 -3x\le\widehat G,\quad E+y/2+b\le2(\bar G-I_i+3x),\quad
 s+y<.24635,\quad B' >.001+6\rho-6x .
\]
Also \(\widehat G\le\bar G-I_*-.390E-y/4-b/2\) by \eqref{qr21:Fbalance}, so
\(y+b\le4(\bar G-I_*+3x)\). In particular \(E+C_f+4\rho<.007667\),
by \(\widehat G\le G_0-I_i-E/2-.49995 C_f-2\rho\) and \(I_i\ge0\).
For a longer step before .03316 we have \(D+z>.98\),
\(D\le.7880\), so the length \(3c'\le3\cdot1.0001\cdot.007667\)
is available. For the longer steps of \eqref{qr21:Fblocks}
the length to be removed is at most \((3+m_0)c'+x\) when
\(a+c'\le a_*\). Before \(a_1\), this is less than
\(.192<z\). After \(a_1\) write \(\lambda=\bar G-G_0\).
The proof of Lemma~\ref{qr21:Fselection} gives
\(c'\le C_0(a)+\varepsilon-1.84\lambda<c_{\max}-1.84\lambda\).
From \eqref{qr21:Fbalance} and \(\widehat G\ge-3x\)
we have \(B'+E>.0028+6\rho-6x\). Consequently
\[
 z=s/2-a+E+y/2-2\rho+B'>
     s/2-a_++ .0028-6x .
\]
If \(a_1\le a<.03597\), use \(1.84(3+m_0)>2\)
and \eqref{qr21:Fblocks} to get
\[
 (3+m_0)c'+x<.07825-2\lambda
 <2(\tau+\bar G)-a_++ .0028-6x-2\lambda\le z.
\]
If \(a\ge.03597\), then at a completed step
\[
 (3+m_0)c'+x\le(3+m_0)(a_+-a_{\rm left})+x
 <.072<.2120/2-a_++ .0028-6x<z .
\]
At this point Lemma~\ref{qr21:Fselection} either gives
\eqref{qr21:Fmin}, supplies a divisor for the longer step, or permits
the third operation. At \(a=a_*\) we use \eqref{qr21:Fendmin}
instead of \eqref{qr21:Fmin} when \(G_0>.002365\). Below
\(a_F\) the nonnegative lower bound suffices. Stop before a
second operation if \(a+c'>a_*\), since in this case the
whole divisor will be used with the final change of outer
exponent. In the other cases
the three transitions in Section~\ref{qr21:Fdiv}
preserve \eqref{qr21:Ftransfer}. At \(a_*\) in
the case \(G_0\le.002365\), Lemma~\ref{qr21:Fselection} gives
\(d_i\ge.0151\). By the first inequality of
\eqref{VC:n20f:basic} and \eqref{qr21:Fbalance},
\[
 0\le\widehat G-.0151B'+3x
 \le(1-2\cdot.0151)\cdot.002365-.0151(T_0-2\cdot.0284)
       +3\varepsilon<0 .
\]
Each first or second operation increases \(a\) by at least \(x\),
and each third operation increases \(\rho\) by at least
\(10^{-7}\). This concludes the induction.
\end{proof}

\subsection{The higher radical}\label{qr21:Frad}
In this subsection and the next we work on the current class
in the proof of Lemma~\ref{qr21:Fincrease}. We need the following
estimates only when \(a\ge a_F\) in the second case, or at the last
step of the first case. Suppose the required lower bound on
\(d=d_i\) fails. Then \(d<f(a)<.020\).
For the notation of \eqref{VC:n20f:tuple}--\eqref{VC:n20f:upper}, put
\[
 \begin{gathered}
 v=\log_U q_{b_6},\quad Q=\log_U q_{u_2u_3u_4u_5},
 \quad q=\log_U q_{u_3u_4u_5},\qquad
 h=\log_U q_{u_3u_4^2u_5^3},\\
 m=H-6v,\quad A=m-2Q-h,\quad M=A+Q,\quad
 Q_1=(Q+q)/2,\quad N=A-Q_1,\\
 J=H/2+S/4-w/2-\widehat G-v,\qquad Y_0=(w-v)_+.
 \end{gathered}
\]
After projection to distinct \(u_*\), the number of tuples
\((u_2,u_3,u_4,u_5)\) has exponent \(g\), and each tuple has
\(U^{R+o(1)}\) first components on the selected dyad.
Thus \(j=g+R\ge J\) and \(w-L-v\le g\le Q\).
We use the same notation during the return with the corresponding
\(H\) and effective value of \(\widehat G\).

Use the counts and matrix argument in Lemma~\ref{VC:n20f:radical} with the same class
loss \(L\), so every occurrence of \(G-L\) there means \(\widehat G\).
In the partitions before the projection include both \(\delta\)
of \eqref{qr21:Fremoved} and the length of the intersection
of the distinguished divisor with the sixth root. We use \(L\)
for the support in \(p\) on this same contributing class.
Each tuple determines \((p,R_2)\) up to divisor multiplicity.
Over all sixth roots and first components together there are
at most \(U^{\delta+o(1)}\) choices for \(p/(p,R_2)\).
Since all representatives are retained, we obtain the sharper bound
\begin{equation}\label{qr21:Fproject}
 w-L\le g+\delta,\qquad Q=w-\delta+c .
\end{equation}
Here \(c=\log_U q_{R_2/(p,R_2)}\) is the length in the second
operation of Section~\ref{qr21:Fdiv}.
By \eqref{VC:n20f:basic} we first have \(v<.0075\) and
\(\rho+v<.008\), since the two alternatives there give, respectively,
\[
 3.5(\rho+v)\le a_+/2+\bar G+\rho+2x,\qquad
 5(\rho+v)\le a_++\rho+2x ,
\]
using \eqref{qr21:Fbalance}. Thus \(m-D>.16\) and
\[
 3v+dB'\le\widehat G+5x,\qquad v<.00128,\qquad m>.942.
\]
For the last display use \eqref{VC:n20f:loss}. Take
\(p'=p/(p,b_6)\) and include its part other than the single primes first,
filling with single primes to \(Y_0=(w-v)_+\) from below within \(x\) or
taking just the first block if it is larger. This is allowed since \(m-D>.16\)
and \(8(C_f+\varepsilon)<.16\) in the latter case. In the former case
\(6(C_f+\varepsilon)\le m-D-2Y\) follows from \(m-D>.16\), \(Y\le
w\le.036691\). The multiplicities and the omission at \(b_6\) are exactly as
in the proof of Lemma~\ref{VC:n20f:radical}.

Under the assumed failure put \(V=1+2\tau-10^{-8}-4\varepsilon-3a-\beta\).
The quantities corresponding to \eqref{VC:n20f:incol} are
\[
 \begin{gathered}
 \ell=1-2d,\qquad h_+=1+2d,\qquad \eta=10^{-8},\\
 \ell\bar n=1-2\tau+a-2I_*-2dV+\eta,\qquad
 n=\bar n-2k-8\rho/\ell,\\
 J_*=\tfrac12+\tau-a/2+I_*+k-2\rho-v,\qquad
 Z_*=V-2k,\qquad W_*=a-1.124k-\rho-v.
 \end{gathered}
\]
Indeed \(J-J_*=\theta-\tau,\ Z_*\le D+z,\ W_*\le w-v\)
by \(1.124\cdot.890>1\), and
\[
 J_*+d(Z_*-n)+n/2=H-v+\eta/2.
\]
By \eqref{qr21:Fbalance} and the coarse bounds \(0\le k<.01534\).
The calculation gives \(.90<\bar n<.93\) and \(D<n<H-v\).
Consequently \eqref{VC:n20f:choice}--\eqref{VC:n20f:op} apply. The two alternatives
of \eqref{VC:n20f:upper} give, respectively,
\begin{equation}\label{qr21:Fupper}
 \begin{aligned}
 Q&\le Q_c=2a+4(\bar G-I_*)-10\rho+4(.94)d-14v-3h+8\varepsilon,\\
 Q&\le Q_e=2a-6v-h-2\rho.
 \end{aligned}
\end{equation}
Thus \(Q+h<.1651<m-D\), so \(M>D\) and
\(N\ge m-2.5(Q+h)>0\).

Let \(W=Y_0+2(\widehat G-3v-dB'+\eta)/h_+\) as in \eqref{VC:n20f:enlarge}. For \(a\ge
.00915\) we have \(Y_0=w-v>0\). In the case \(G_0\le.002365\) at \(a_*\) this
also holds.

Suppose first that \(Q>W\) and \(m-D-6W>2x\). Set \(S'=m-D\) and let \(c_1\)
be the length of the higher radical outside \(p'\). Let \(C_1\) be the length
of the part other than the single primes of \(p'\), so \(C_1\le
C_f+\varepsilon\). Then either
\begin{equation}\label{qr21:Falternative}
 c_1\ge(S'-2W)/6-\eta
 \quad\text{or}\quad
 c_1+C_1\ge\max(W,S'/8).
\end{equation}
Indeed suppose the first alternative fails. If \(c_1+C_1\le W\), use the
outside part first, then the part other than the single primes, and fill from
\(p'\) to \(Y\in[W-x,W]\). The second block satisfies \(4c_1+6C_1\le S'-2W\),
since \(S'-2W\ge 2S'/3>18(C_f+\varepsilon)\).
For the last inequality combine
\(3v+dB'\le\widehat G+5x\) with \eqref{qr21:Ftransfer} to get
\[
 \begin{aligned}
 C_f+4\rho+6v
   &\le 2\bar G+.0001C_f+10\varepsilon<.007667,\\
 2S'/3-18(C_f+\varepsilon)
   &\ge 2(.2120)/3-18(.007667+\varepsilon)>0 .
 \end{aligned}
\]
Here \(\bar G\le\Xi_F/4-\theta_0\). The remaining blocks obey
\eqref{VC:n20f:parts}. The contradiction at the end of the proof of Lemma~\ref{VC:n20f:radical} follows by applying the same bound at \(Y\). If
\(W<c_1+C_1<S'/8\), take the two blocks together as one of length
\(Y=c_1+C_1\). Now \(8Y\le S'\), and the same contradiction holds since
\(Y>W\). This proves \eqref{qr21:Falternative}.

The first alternative gives the following modification of \eqref{VC:n20f:inlower},
\begin{equation}\label{qr21:Fqb}
 Q_b=\tfrac23(a+\tau+I_*-1.124k)-\rho-2v-2\eta+
            \frac{2d}{3\ell}(T_0-2a-\beta+2I_*-6\varepsilon).
\end{equation}
In fact \(Q\ge Y_0+c_1\), \(W\le w+2(\widehat G-dB'+\eta)\),
\(S-4\widehat G=4\theta+4I_*+4k-2E+2\rho\), and
\(\ell B'\ge B'-2\widehat G-6x\). In using these formulas one can keep the
cancellation of \(E\) exactly. More explicitly,
\[
 B'-2\widehat G\ge T_0-2a-\beta+2I_*+2k-2E-y-b+6\rho .
\]
Thus the expression for \(Q\) from the first alternative is at least the right
side of \eqref{qr21:Fqb}, since after multiplication by \(3/2\) the remaining
terms are bounded below by
\[
 (1+1.124)k-1.5E+\frac d\ell(2k-2E-y-b)\ge0
\]
by \eqref{qr21:Fbalance}. The second alternative of \eqref{qr21:Falternative}
gives either of the following two lower bounds. Use the first for
\(a\le.0266\) for \(G_0>.002365\) and the second otherwise.
\begin{equation}\label{qr21:Fqa}
 Q_a=
 \begin{cases}
 a-E+.2120/8-1.75(v+\rho)-C_f-2\eta,\\
 2a-2E-2(v+\rho)-C_f-2\eta .
 \end{cases}
\end{equation}

For later reference, the sharper length estimate in Lemma~\ref{VC:n20f:square} still
holds. For \(G_0>.002365\) use the estimate with \(Y=0\) first for
\(D_l\in(.70m,.98m)\), with \(u=J_*-.16d\) since \(D+z>.84\). It gives
\[
 D_l\le A_0(u)+10x/h_+<.911+10x ,
 \qquad m-D_l>9(C_f+\varepsilon).
\]
The bound for \(A_0\) uses \(J_*>.528\), \(m\le1\) and \(d\le.02\). Moreover, \(m=1-6(\rho+v)>1-6(.00192+.00128)=.9808\)
by the bounds above, and
\(.9808-.911-10\varepsilon>9(.007667+\varepsilon)\). Also
\(Y_0-C_f\ge a_F-(E+C_f+4\rho)-v>.00005\) by \(E+C_f+4\rho<.007667\).
Fix the limiting length \(c_{\rm ns}\) of the
part other than the single primes of \(p'\), including any optional factor, in
the partitions above. In \eqref{VC:n20f:Bs} use \(S_l=m-D_l\) and fix
\[
 Y=c_{\rm ns}+x\left\lfloor\frac{\min(Y_0,S_l/6)-2\varepsilon-c_{\rm ns}}x\right\rfloor,
 \qquad t=x\left\lfloor\frac{S_l/2-Y}{x}\right\rfloor
\]
before applying \eqref{v4mix:lower}. For each representative take the whole part
other than the single primes first and fill with single primes to \(Y\),
leaving \(m-D_l-6Y\ge2x\). The discrepancy in \(Y\) is at most
\(3\varepsilon\) as in Section~\ref{VC:n20:ordinary}. Its first block condition follows from
\(6(C_f+\varepsilon)\le2(m-D_l)/3\). In all uses of
\eqref{VC:n20f:sharp} we take \(X=W_*\).
Keep a nonunit first block even at limiting length zero.
The injection and dyadic partitions are those of
the proof of Lemma~\ref{VC:n20f:square}. In the case \(G_0\le.002365\)
and during the return only the optional factor remains apart
from the single primes.

\subsection{A complementary divisor}\label{qr21:Fcompl}
Here we return the part of the higher radical outside the
auxiliary divisor, after removing a suitable number of prime
sums. The same estimate applies both before and after the
change of outer exponent. We state it for the full positive sum
after the application of H\"older's inequality.

Use the notation of Section~\ref{qr21:Frad} at height \(H\),
with lower exponent \(P-\widehat G\) for \(\mathcal M_2\)
on a contributing class. Write
\[
 \begin{gathered}
 p'=p/(p,b_6),\qquad f_1=(u_2u_3u_4u_5)/p',\qquad
 \omega=\log_U q_{(p,b_6)},\\
 c=\log_U q_{f_1}=Q-w+\omega,\qquad
 \gamma_1=\widehat G-dB',\qquad
 W=w-v+2(\gamma_1-3v+\eta)/h_+ .
 \end{gathered}
\]
Here \(p'\) uses the sixth root, whereas the divisor \(e\)
of \eqref{qr21:Fremoved} uses \(R_2\). Since \(e\mid(p,b_6)\)
and \((p,b_6)\mid b_6\), we have \(\delta\le\omega\le v\).
Consequently the length \(c\) in this paragraph equals the
length \(Q-w+\delta\) of \eqref{qr21:Fproject} plus
\(\omega-\delta\).

As before \(\eta=10^{-8}\). Fix the lengths of the intersections
with \(b_6\) in the original partitions. Let \(K_1\) bound the
length of the part of \(p'\) other than the single primes of
length \(x\).

\begin{lemma}[Returning the complement]\leavevmode\label{qr21:Fcomplement}
\resultmark{Lemma}{Returning the complement}
Suppose \(d<.020\), \(0\le\omega\le v<.00128\),
\(3v-5\varepsilon\le\gamma_1\le.003834\), \(B'>0\),
\(6w<S\le.24635\), \(H-S>.75\), \(w>.023\),
and \(T>.05\). Take \(\sigma=0\) or \(.027\), with
\[
 9K_1<2w-6\sigma d,\qquad
 \tfrac43(T-5\gamma_1)>3\sigma .
\]
If
\[
 W<Q<w+T/3-2\gamma_1/3-2v-2\eta+\sigma d ,
\]
then
\begin{equation}\label{qr21:Fcomptest}
 \ell(S-6w)-12\gamma_1+24dc+(36+24d)v\le2000\varepsilon .
\end{equation}
\end{lemma}

\begin{proof}
From the bounds for \(Q\) we have
\[
 h_+c>2(\gamma_1-3v+\eta)+h_+(\omega-v),\qquad
 c<T/3-2\gamma_1/3-v-2\eta+\sigma d .
\]
Remove the prime length
\[
 t=x\left\lfloor
       \frac{2c+B'-2\widehat G+8v-\eta/2}{\ell x}\right\rfloor,
 \qquad
 \ell t=2c+B'-2\widehat G+8v-\delta ,
\]
where \(\eta/2\le\delta\le\eta/2+x\).
This is possible since
\[
 \begin{aligned}
 \ell(t-B'-c)&=h_+c-2\gamma_1+8v-\delta\\
     &>h_+\omega+\ell v+2\eta-\delta>\ell v,\\
 \ell(t-B')&=2c-2\gamma_1+8v-\delta\\
     &<2T/3-10\gamma_1/3+6v-4\eta+2\sigma d<\ell T .
 \end{aligned}
\]
In particular \(B'+c+v<t<z\).
The removed factors have squared exponent at most
\((.5-d)t\) on the class.

Fix \(b_6\) and the unit sector. At this \(b_6\) the choices for
\(p\) over \(p'\) have divisor multiplicity. We retain the
omission at \(b_6\). Since \(u_*=u'(p'f_1)^2\), the second form
of Lemma~\ref{VC:n20i:operations}, \eqref{VC:n20i:inner}--\eqref{VC:n20i:comporig} at outer exponent zero
gives a joint inner sum over \(u',f_1\) of strict lower exponent
\[
 P-\widehat G-v-(.5-d)t.
\]
Indeed the passage to a single \(b_6\) subtracts at most \(v\),
and the proof there uses only the two positive sums and
\eqref{v4tra:one}. That formula applies to our ordinary pair.
The free length at this stage is \(H-6v-2(w-\omega)-2c>0\)
by the bound on \(c\).

After enlarging the positive sum apply \eqref{v4tra:one} to
\(f_1\), retaining the symbol of \(p'\) with its zeros.
The origins have upper exponents
\[
 H-6v-w+\omega-c,\qquad D+z-t+w-\omega+4c .
\]
The difference between the lower exponent and the first
origin is \(v-\omega+\delta/2>0\).
The difference for the second, multiplied by \(\ell\), is
\[
 \begin{aligned}
 &\ell T-2\gamma_1+(3+10d)v+\ell\omega-(3-10d)c-h_+\delta/2\\
 &>d\{\tfrac43(T-5\gamma_1)-3\sigma\}
    +6v+\ell\omega+(6-20d)\eta-h_+\delta/2>0.
 \end{aligned}
\]
The terms with nonzero frequency have exterior exponent \(4c\),
height \(H'=H-6(c+v)\), ordinary length at most \(D\),
prime length at most \(z-t\), and auxiliary ideal \(p'\).
With \(S'=H'-D\), we have
\[
 \begin{gathered}
 .30H'>S'>2w+4\gamma_1+12\eta-6\sigma d>9K_1,\qquad
 H'>.75,\qquad c<.042 .
 \end{gathered}
\]
Here \(H'-S'=H-S>.75\), \(S'\le.24635\), and
\(4\gamma_1+12\eta>0\).

In each transformed positive sum choose anew a divisor of
\(p'\) of length \(Y\) using only \(p'\) and its prescribed
decomposition. Take the entire first block of length at most
\(K_1\) and fill with single primes to
\[
 Y_*-3\varepsilon\le Y\le Y_*-2\varepsilon,\qquad
 Y_*=\min(w-\omega,S'/6).
\]
Indeed \(w-\omega\ge w-.00128\), \(K_1<2w/9\), and
\(S'/6-K_1>S'/18>3\varepsilon\).
Absorb the omitted part of \(p'\) as a square into the free
variable. This has divisor multiplicity. Since
\(6K_1<2S'/3\le S'-2Y\) and \(S'-6Y>2x\),
\eqref{VC:n20f:parts}--\eqref{VC:n20f:back} give the upper exponent
\begin{equation}\label{qr21:Freduced}
 H'-Y_*+\tfrac12(z-t-S'/2+Y_*)_++6\varepsilon
\end{equation}
before the exterior exponent.

To see this also for the shortened products, use \(D\)
as the upper length in Lemma~\ref{v4tra:back}.
If the remaining prime length exceeds \(T_Y'=S'/2-Y\),
use the exceptional-set estimate of Section~\ref{VC:n20f:setup} first,
and then the bound \(.5x\) on the other pairs to remove
the excess. The exceptional exponent is at most
\(H'/4+.71(D+z-t)\). The difference below the proposed
bound with \(Y\) in place of \(Y_*\) is at least
\[
 .04H'+.355 S'-.29Y-.21(z-t-T_Y')_+>0 ,
\]
since \(Y\le S'/6\) and \(z-t-T_Y'<2c+3v\).
The change from \(Y\) to \(Y_*\) adds at most \(3\varepsilon\)
to the existing \(3x\) error.

Compare \eqref{qr21:Freduced} with
\(P-\widehat G-v-(.5-d)t-4c\).
When \(z-t\le S'/2-Y_*\), the difference before the
\(6\varepsilon\) error is
\[
 2c+5v+Y_*-w+B'/2-\widehat G-(.5-d)t
 =c+v+Y_*-w+\delta/2\ge\delta/2 ,
\]
using \(v\ge\omega\) or \(S>6w\). This is impossible.
Otherwise the difference is
\[
 \tfrac12(c+Y_*-w)+3.5v-\widehat G+dt .
\]
For \(Y_*=w-\omega\) it exceeds
\(\eta-d(v-\omega)+d(t-B'-c)\ge\eta\).
Thus \(Y_*=S'/6\). Multiplying the difference by \(12\ell\)
gives
\[
 \ell(S-6w)-12\gamma_1+24dc+(36+24d)v-12d\delta .
\]
Since \(12d\delta+72\ell\varepsilon<2000\varepsilon\),
the assertion follows.
\end{proof}

\subsection{Selection of the divisor}\label{qr21:Fchoice}
We use the estimates of Section~\ref{qr21:Frad} to complete the
step invoked in Lemma~\ref{qr21:Fincrease}.

\begin{lemma}[Selection]\leavevmode\label{qr21:Fselection}
\resultmark{Lemma}{Selection}
Suppose the coarse bounds in Lemma~\ref{qr21:Fincrease} hold.
For \(G_0\le.002365\) we have \(d_i\ge.0151\) at \(a=a_*\).
Otherwise \eqref{qr21:Fendmin} holds at \(a=a_*\).
If \(a_F\le a<a_*\) in this latter case and \eqref{qr21:Fmin}
fails, then \(Q\le W\) and the second or third operation is
possible, with the bounds preceding Lemma~\ref{qr21:Fincrease}
and the stated alternative when \(a+c'>a_*\).
\end{lemma}

\begin{proof}
\textit{Small values of the radical.}

If \(Q\le W\), \eqref{VC:n20f:op} and the first implication
of \eqref{VC:n20f:enlarge} give
\[
 nd\ge w-L-v-W/2\ge w/2-L-(\widehat G-dB'+\eta)/h_+ .
\]
For \(a\ge.02690\), insert \eqref{qr21:Ftransfer}. Putting
\[
 F_a(d)=a/2-\bar G+I_*-\eta+d(T_0-a-\beta+2\bar G)-dh_+\bar n
\]
gives
\[
 \begin{aligned}
 F_a(d)&\le I_*-I_i+D_f-C_f/2+\xi_f/2+2d(E+L-h_+k)\\
     &\qquad -(2.5+d+8dh_+/\ell)\rho\\
     &\le .1144E+.840L_1 .
 \end{aligned}
\]
Here \(D_f-.45685C_f\le .54315L_1\) and
\(.110+.04(1-.890)=.1144\),
\(.2567+.54315+.04=.83985<.840\). On \(0\le d\le f(a)\) we have
\(F_a'(d)<-.71\). The derivative follows from \(\bar n>.90\),
\(.90-T_0+.02690-2\bar G>.71\) and the derivative estimate in the proof of Lemma~\ref{VC:n20f:in}. In the case \(G_0\le.002365\),
\(C_f=D_f=I_i=I_*=\rho=0,\ k\ge E+L\), so \(F_a(d)\le0\)
directly from the first line, whereas \(F_a(.0151)>0\).
In the other case, at \(a=a_*\) we have
\(F_a(f(a)-.000470)>F_a(f(a)-.000390)>0\) by Lemma~\ref{qr21:Fchecks}.
Since \(.71\cdot.17>.1144\) and \(.71\cdot1.20>.840\), the
derivative estimate proves \eqref{qr21:Fendmin}.

For \(a_F\le a<a_*\) first suppose \(c<10^{-6}\). If
\(\delta\ge10^{-7}\) we use the third operation in
Section~\ref{qr21:Fdiv}. Otherwise \eqref{qr21:Fproject} and
\(g\le Q/2+nd\) give
\[
 \begin{aligned}
 d\bar n&\ge w/2-L-(\delta+c)/2\\
        &\ge a/2-E/2-L_1-.00000055.
 \end{aligned}
\]
But by Lemma~\ref{qr21:Fchecks},
\[
 A_a(d)=a/2-.00000055-d\bar n,\qquad
 A_a(f)>0,\qquad A_a'(d)<-.89\quad(0\le d\le f(a)).
\]
Since \(.89\cdot.562>.5\) and \(.89\cdot1.321>1\), this
excludes failure of \eqref{qr21:Fmin}.

If \(c\ge10^{-6}\), the second operation of Section~\ref{qr21:Fdiv} is possible. Indeed \(c\le Q-Y_0\) by \eqref{qr21:Fproject}, so
\[
 c\le W-Y_0\le2(\widehat G+\eta)
       \le2(\bar G+\eta)-.9999C_f-4\rho ,
\]
so \(C_f+c+4\rho<.0076669\). When \(a\le .02690\) the estimate \(a+c'\le
.02690+1.0001\cdot.007667<a_1\) suffices.

For \(.02690\le a<a_*\) require a better bound. Put
\[
 \begin{aligned}
 d_0&=\begin{cases}
 .01706+.616(a-.03316),& .02690\le a<.03316,\\
 f(a)-\Delta,&.03316\le a<a_* ,
 \end{cases}\\
 B_0&=T_0+2\bar G-2a-\beta,\qquad
 P_0=2(\bar G-I_*-d_0B_0+\eta),\\
 C_0(a)&=P_0/(1+2d_0).
 \end{aligned}
\]
Here \(B_0\) is a scalar, distinct from the original product. The check in
Section~\ref{qr21:Farithmetic} gives
\[
 \begin{gathered}
 0<d_0<f(a),\qquad F_a(d_0)>0,\qquad B_0>0,\\
 a+C_0(a)+\varepsilon<a_1\quad(a<.03316),\\
 f(a)>f_l,\quad C_0(a)+\varepsilon<c_{\max}
          \quad(.03316\le a\le a_+),\\
 a+C_0(a)+\varepsilon<a_+\quad(.03316\le a<a_T),\\
 a+C_0(a)+\varepsilon<a_++ .000722\quad(a_T\le a\le a_+).
 \end{gathered}
\]
Use \(\Delta,c_{\max}\) from \eqref{qr21:Fblocks}.
If \(d\le d_0\), then
\[
 .71(d_0-d)\le .1144E+.840L_1
 \quad\Longrightarrow\quad d\ge d_0-.17E-1.20L_1 .
\]
The same lower bound holds for \(d>d_0\). Write \(\lambda=\bar G-G_0\)
and put \(K=k-(.5+d)E-(.25+d/2)y-db\). By \(Q\le W\) and
\eqref{qr21:Fproject},
\[
 \begin{aligned}
 h_+c&\le 2(\widehat G-dB'+\eta)\\
     &\le P_0-2\ell\lambda-2K+2(d_0-d)B_0 .
 \end{aligned}
\]
For both \(X=B_0\) and \(X=B_0+P_0\), the checks in
Section~\ref{qr21:Farithmetic} give
\(
 .52+.17X<.890,\ 1.20 X<.200.
\)
For \(X=B_0\) we get \((d_0-d)X\le K\)
by \eqref{qr21:Fbalance}. Hence \(c\le P_0\). We now have
\((d_0-d)(B_0+c)\le K\) by the same inequalities.
Thus
\[
 (1+2d_0)c\le P_0-2\ell\lambda,\qquad
 c\le C_0(a)-1.84\lambda
\]
since \(2\ell/(1+2d_0)\ge1.92/1.04>1.84\).
This proves the required bounds for the longer steps.
We also need \(s-6(a+c')>2x\) for each longer step which
is completed before the return. For \(a<.02690\), use
\(a+c'<a_1\) as above. For \(.02690\le a<a_T\) the bound
\(a+C_0(a)+\varepsilon<a_+\) gives \(a+c'\le a_*\)
and
\[
 s-6(a+c')>4(\tau+\bar G)-6a_++(6\cdot1.84-4)\lambda>2x .
\]
For \(a\ge a_T\), use
\[
 \min(a+c',a_*)\le a_++\min(0,.000722-1.84\lambda).
\]
It follows by taking the minimum at \(\lambda=.000722/1.84\)
that
\[
 s-6\min(a+c',a_*)\ge
 4(\tau+\bar G)-6a_+-4\cdot.000722/1.84>2x.
\]
If \(a+c'>a_*\), the fact that \(a_*-a\) is a multiple of
\(x\) gives \(a+c>a_*\). The last assertion does not
require \(s>6(a+c)\).

\textit{Large values of the radical.}
For \(a=a_*\) and \(G_0>.002365\), the coarse bounds give
\[
 .390E+.200L_1\le \bar G-I_*(a_*)+3\varepsilon<.0004601,\qquad
 .392E+.121L_1<.000470.
\]
Thus \eqref{qr21:Fmin} implies \eqref{qr21:Fendmin} at this point.
It remains to exclude \(Q>W\) when the required lower bound on \(d_i\)
fails. As in \eqref{VC:n20f:room}, put
\[
 \mathcal L(a,d)=h_+(4\tau+4\bar G-6a-2\varepsilon)
    -12\{\ell\bar G-I_*-d(T_0-2a-\beta)+\eta\}.
\]
We have \(\partial_d\mathcal L>0\) and
\(\mathcal L(a,0)>0\) for \(a\le.03067\) and in the case
\(G_0\le.002365\). We keep the dependence on \(L_1\) in the form
\begin{equation}\label{qr21:Froom}
 \begin{aligned}
 h_+(m-D-6W-2x)
 &\ge\mathcal L(a,d)+12k-2h_+y-12db+24(1+d)\rho\\
 &\ge\mathcal L(a,d)+12\{.890E+.200\max(L_1,C_f)\}+24(1+d)\rho .
 \end{aligned}
\end{equation}
For the first line use \(Y_0=w-v,\ S=s+y-6\rho\) and
\[
 \begin{aligned}
 \widehat G-dB'&\le\ell G_0-I_*-d(T_0-2a-\beta)-k-2(1+d)\rho\\
 &\qquad+(.5+d)E+(.25+d/2)y+db .
 \end{aligned}
\]
Keep \(G_0\) until combining the \(s\)-term. The
coefficient \(4h_+-12\ell\) is negative.

If the left side of \eqref{qr21:Froom} is positive use
\eqref{qr21:Fqb} and \eqref{qr21:Fqa}. Otherwise
\(a>.03067\), and we only need to treat \(Q<Q_b\).
We show that Lemma~\ref{qr21:Fcomplement} applies with
\(K_1=C_f+\varepsilon\) and \(\sigma=0\).

First \(9(C_f+\varepsilon)<2w\). Indeed the opposite inequality
would give
\[
 a=w+E+\rho\le4.5(C_f+E+\rho+\varepsilon)<.03451,\qquad
 E+C_f+\rho\ge2a/9-\varepsilon .
\]
By \eqref{qr21:Ftransfer},
\(\widehat G\le\bar G-E/2-.49995C_f-2\rho\). Since
\(0<\widehat G-3v-dB'+\eta\), we obtain
\[
 \begin{aligned}
 m-D-6W&\ge s-6a+6E-12(\widehat G+\eta)\\
 &\ge .2120-6a-12(\bar G+\eta)+12(.49995)(2a/9-\varepsilon)\\
 &\ge .2120-6(.03451)-12(\bar G+\eta)
       +12(.49995)(2(.03451)/9-\varepsilon)>2x ,
 \end{aligned}
\]
contrary to \(m-D-6W\le2x\).
Since \(s+y<.24635\), we have \(H-S=1-s-y>.75365\).
By \(E+C_f+4\rho<.007667\), we also have
\(w\ge .03067-.007667>.023\), \(T\ge.2120/2-a_+-2\rho>.06\),
and \(3v-5\varepsilon\le\gamma_1\le .003834\).
The calculation following \eqref{qr21:Fqb} gives
\[
 Q_b\le w+T/3-2\gamma_1/3-2v-2\eta .
\]
Thus \eqref{qr21:Fcomptest} holds.

In Lemma~\ref{qr21:Fcomplement} the complement has length
\(c_1=Q-w+\omega\). Apply \eqref{qr21:Fcomptest} with \(c_1\)
in place of \(c\). By \eqref{VC:n20f:op},
\[
 c_1\ge a-E-\rho-2(L+v+dn)\ge a-E-2(L_1+v+dn).
\]
Put \(s_*=4(\tau+\bar G)=.22447976\) and define
\[
 \begin{aligned}
 S_b&=s_*-6a,\qquad T_b=T_0-2a-\beta,\\
 b_1&=12T_b+24\bar G-2S_b+24a,\\
 \mathcal L_1(a,d)&=S_b-12(\bar G-I_*+\eta)+d b_1-48d^2\bar n(d),\\
 N_0&=1-2\tau+a-2I_*+\eta,\quad
 \bar n(d)=V+(N_0-V)/(1-2d).
 \end{aligned}
\]
Substituting \(n\le\bar n(d)\) in \eqref{qr21:Fcomptest} gives
\begin{equation}\label{qr21:Froomnew}
 \begin{aligned}
 2000\varepsilon
 &\ge\mathcal L_1(a,d)+12k-48d(E+L_1)-(2+8d)y-12db\\
 &\ge\mathcal L_1(a,d)+(12\cdot.200-48d)(E+\max(L_1,C_f)).
 \end{aligned}
\end{equation}
Indeed use the upper bound for \(\gamma_1\) in the proof of
\eqref{qr21:Froom} and
\(S-6w\ge S_b-4(\bar G-G_0)+y+6E\).
The coefficient of \(\bar G-G_0\) in the resulting difference
is \(8\ell\), and the remaining coefficient of \(v\) is \(36-24d\).

Put
\[
 d_c=\begin{cases}
 .010329(a-.03067)/(a_1-.03067),&.03067\le a\le a_1,\\
 .010329+.00148(a-a_1)/(a_+-a_1),&a_1\le a\le a_+ .
 \end{cases}
\]
Write
\[
 D_c(d)=V(d_c+d)+(N_0-V)
              \frac{d_c+d-2d_cd}{(1-2d_c)(1-2d)} .
\]
This is the divided difference of \(d^2\bar n(d)\) between
\(d\) and \(d_c\), extended continuously at \(d=d_c\).
By Lemma~\ref{qr21:Fchecks},
\begin{equation}\label{qr21:Finterpolation}
 \begin{gathered}
 \mathcal L(a,.01936)>0,\qquad
 \min\{\mathcal L_1(a,d_c),\mathcal L_1(a,.01936)\}>2000\varepsilon,\\
 b_1-48D_c(d)<1.08(12\cdot.200-48d)
 \qquad (0\le d\le d_c).
 \end{gathered}
\end{equation}
The first inequality excludes \(d\ge.01936\) by \eqref{qr21:Froom}
and monotonicity. For \(0\le d\le.01936\) we have
\[
 (d^2\bar n(d))''=2V+2(N_0-V)/(1-2d)^3>0
\]
because \(V>0\) and \(N_0-V+V(1-2\cdot.01936)^3>0\).
Thus the second inequality excludes \(d_c\le d\le.01936\)
in \eqref{qr21:Froomnew} by concavity in \(d\).
For \(d<d_c\) the last inequality bounds the difference quotient
of \(\mathcal L_1\), giving
\[
 E+\max(L_1,C_f)\le1.08(d_c-d).
\]
By \eqref{VC:n20f:op} with \(n\le\bar n\),
\begin{equation}\label{qr21:Fqd}
 Q\ge Q_d=2\{a-v-1.08(d_c-d)-d\bar n\}.
\end{equation}

Use \eqref{VC:n20f:base}--\eqref{VC:n20f:gaps} with \(J_{\rm p}=J_*\).
The lower estimates for \(Q\) are \eqref{qr21:Fqb}, \eqref{qr21:Fqa}
and \eqref{qr21:Fqd}, always with \(X=W_*\). Use \eqref{qr21:Fupper} for the
upper estimates. Lemma~\ref{qr21:Fchecks} gives all four
strict comparisons of \eqref{VC:n20f:gaps}. The proof of
Lemma~\ref{VC:n20f:gap}, with the choice of divisors justified
in Section~\ref{qr21:Frad}, therefore excludes \(Q>W\).
\end{proof}
\subsection{Returning prescribed primes in the presence of another square divisor}
\label{qr21:Fpartialsection}

We strengthen the estimate for \(Q\) on the first part of the
return. The divisor used in the orbital summation will consist of
prescribed primes. We retain the complementary divisor until
\emph{after} the two summations. This order increases the difference
at the first zero frequency and leaves a short product.

\begin{lemma}\leavevmode\label{qr21:Fpartial}
\resultmark{Lemma}{The ordinary sum with a complementary divisor}
Use the hypotheses on the sums in Lemma~\ref{qr21:Fcomplement}.
Suppose the full positive sum \(\mathcal M_2\) on a contributing
class has strict lower exponent \(P-\widehat G\). Put
\[
 \begin{gathered}
  T=S/2-w,\quad B'=z-T,\quad P=H-w+B'/2,\quad
  \gamma_1=\widehat G-dB',\quad \ell=1-2d,\\
  p'=p/(p,b_6),\qquad f_1=(u_2u_3u_4u_5)/p',\\
  \omega=\log_U q_{(p,b_6)},\quad
  v=\log_U q_{b_6},\quad \nu=\log_U q_{f_1}=Q-w+\omega.
 \end{gathered}
\]
Let \(g\) be the exponent of the number of distinct tuples
\((u_2,u_3,u_4,u_5)\) on this class. All lengths in the lemma
are limiting lengths. Assume
\[
 \begin{gathered}
  H\le1,\quad D=H-S>.75,\quad T>.04,\quad B'>0,\quad 0<d<.020,\\
  0\le\omega\le v<.00124,\quad 3v-5\varepsilon\le\gamma_1,\\
  S-6w\ge6(v-\omega)+2x.
 \end{gathered}
\]
Let \(c>0\) be a multiple of \(x\) with \(c\le .35T\), and suppose
that \(p'\) contains a prescribed product of single primes of
length \(c\). Suppose the remaining part of \(p'\) also consists
of single primes of length \(x\), apart from at most one factor of
length at most \(\varepsilon\). If
\begin{equation}\label{qr21:Fcutcondition}
                  \nu\ge c,\qquad 4dc\ge 2\gamma_1+13\varepsilon ,
\end{equation}
then
\begin{equation}\label{qr21:Fcutbound}
 Q>S/2-2c,\qquad
 H-6v-2Q\ge4c\quad\Longrightarrow\quad g>S/2-3c .
\end{equation}
\end{lemma}

\begin{proof}
Fix the lengths of the intersections with \(b_6\) and the
surviving prescribed primes in the original partitions. Write
\(p'=p_1e\) with \(e\) the indicated product of length \(c\).
Keep the fixed omission at \(b_6\) after choosing this sixth
root. As in the proof of Lemma~\ref{VC:n20i:operations}, the choice of
\(b_6\) and the unit sector subtracts at most \(v\) from the
lower exponent. Indeed there are \(U^{v+o(1)}\) choices of the
root, and \((p,b_6)\) is then a divisor of a fixed ideal.

For the reduced parameter write
\[
 u_*=\widetilde u\,(p'f_1)^2,\qquad
 p'f_1=p_1f_1e,\qquad W_0=w-\omega+\nu .
\]
The auxiliary ideal \(p'f_1\) is squarefree and
\(H-6v-2W_0\ge0\) by the norm of \(u_*\). Before enlarging the
positive sum, prescribe the decomposition \(p_1f_1e\) and the
individual factors of \(p_1\). At each product the number of
such decompositions is \(U^{o(1)}\), since the number of steps is
fixed at fixed \(x\). Order the decompositions at each product
independently of \(\widetilde u\). Partition by the index in this
ordering and retain a contributing part. The generators are
taken in the original unit sector, so this change of variables
preserves the symbol, including its zeros. In particular, all
the information about \(f_1\) that is needed after the
transformation is fixed before the summations.

Discard prime sums of total length
\[
 t=x\left\lfloor
        \frac{2c+B'-2\widehat G+8v-12\varepsilon}{\ell x}
       \right\rfloor,\qquad
 \ell t=2c+B'-2\widehat G+8v-\delta,\qquad
 12\varepsilon\le\delta<13\varepsilon .
\]
On this class their squared exponent is at most \((.5-d)t\).
Such a choice is possible, since \eqref{qr21:Fcutcondition} gives
\[
 \begin{aligned}
 \ell(t-B'-2c)&=4dc-2\gamma_1+8v-\delta\ge8v,\\
 \ell(t-B')&\le2c+2v+10\varepsilon
      \le .70T+.00248+10\varepsilon<.96T<\ell T.
 \end{aligned}
\]
Thus \(0<t<z\). The resulting strict lower exponent is
\begin{equation}\label{qr21:Fcutlower}
 P-\widehat G-v-(.5-d)t=H-w-c-5v+\delta/2=:\mathcal B .
\end{equation}

Write \(g_1=\min(g,Q-c)\). At fixed \(b_6\) the number of
outer ideals \(p_1f_1\) occurring on the retained class is at most
\(U^{g_1+o(1)}\). Indeed their length is \(Q-c\), and for
each tuple every such ideal divides \(u_2u_3u_4u_5\). Keep
this set of outer ideals fixed and enlarge only the positive
inner sum over \(e\) and \(\widetilde u\).

If the first assertion of \eqref{qr21:Fcutbound} fails then
\(H-6v-2Q-4c\ge D-6v>0\). Thus if either assertion fails,
\(H-6v-2Q\ge4c\) and \(g_1\le S/2-3c\).
Apply Lemma~\ref{v4tra:oneblock}, \eqref{v4tra:one} at height \(H-6v\) with
auxiliary ideal \(p'f_1\). Group the \(e\)'s at fixed
\(p_1f_1\) before the first orbital summation. Return \(e\),
retaining \(p_1f_1\). Use the ordinary sum of the inner squares
in that proof. Per outer ideal the two zero frequencies have
exponents at most \(H-6v-2Q+c\) and \(D+z-t+4c\).
Using \(g_1\le Q-c\) for the first, the differences after summation
are at least
\[
 \begin{aligned}
 \mathcal B-(H-6v-Q)&=\nu-c+v-\omega+\delta/2>0,\\
 \mathcal B-(D+z-t+4c+g_1)
    &=S/2-g_1-5c+t-B'-5v+\delta/2\\
    &\ge S/2-g_1-3c+3v+\delta/2>0 .
 \end{aligned}
\]

In each remaining positive sum the exterior exponent is \(4c\)
and the new height is \(H'=H-6v-6c\). Put
\[
                Y=w-\omega-c,\qquad S'=H'-D .
\]
After bounding the geometric mean by the two positive sums,
absorb \(f_1^2\) into the new free variable in each. For a prescribed
\(p_1\) this map has divisor multiplicity since \(f_1^2\) divides
the image. The new free length is
\(H'-2(W_0-c)+2\nu=H'-2Y\). In this step we keep the full
symbol of \(p_1 f_1\) in \eqref{v4tra:one} until it becomes
the symbol of the new argument with auxiliary ideal \(p_1\).
The common tests and omissions in each separated sum are those
of Section~\ref{v4tra:section}.

Now
\[
 \begin{aligned}
 S'-6Y &=S-6w-6(v-\omega)\ge2x,\qquad
             0<S'\le .30H',\\
 z-t &\le T-2c-8v\le T-2c-3v+\omega=S'/2-Y .
 \end{aligned}
\]
The upper bound on \(S'\) follows from \(D>.75\) and \(H'\le1\).
Use Lemma~\ref{v4tra:back} with the upper length \(D\), also if
the product has shortened. Take the optional factor first, retaining a
nonunit even if its limiting length is zero. Its length is at
most \(\varepsilon\), and
\[
  (S'-2Y)/2=T-2c-3v+\omega
     \ge .30T-3v>.0082>3\varepsilon .
\]
For a subsequent prime preceded by length \(r\le Y-x\),
we have \(4r+6x\le4Y+2x\le S'-2Y\). These are exactly the
block conditions of that lemma. In its proof the
successive bounds \(x\lfloor(S'/2-Y-2r)/x\rfloor\) after
transferring length \(r\) use only the upper length \(D\).
Including the exterior exponent gives at most
\[
 4c+H'-Y+2x=H-w-c-6v+\omega+2x
       \le\mathcal B-4\varepsilon .
\]
This contradicts \eqref{qr21:Fcutlower} and proves
\eqref{qr21:Fcutbound}.
\end{proof}

In particular, if \(d\ge .001\), \(\gamma_1\le C_1\), one can take
\(c=x\lfloor c_*/x\rfloor\) with
\[
                C_1/(2d)+10^{-6}\le c_*\le T/3
\]
whenever the specified factors are available and \(\nu\ge c\).
Indeed \(4d(10^{-6}-x)>13\varepsilon\). The conclusion then gives
\(Q>S/2-2c_*\).

\begin{lemma}\leavevmode\label{qr21:Fkeep}
\resultmark{Lemma}{Retaining a square divisor after summation}
Retain the hypotheses and notation of Lemma~\ref{qr21:Fpartial}
apart from \eqref{qr21:Fcutcondition}.
In place of \eqref{qr21:Fcutcondition} assume
\[
 \begin{gathered}
 H-6v-2Q\ge4c,\qquad .019<c<.0205,\qquad
 \nu>.022,\qquad b=.0046,\\
 0<d<d_+<.0043,\qquad 3v-5\varepsilon\le\gamma_1<.0004,\\
  2dc\ge\gamma_1+\eta-(d_+-d)b-2dx .
 \end{gathered}
\]
Suppose also that \(H_1=H-6v-6c,\ S_1=H_1-D,\ Y=w-\omega-c\)
satisfy
\begin{equation}\label{qr21:Fkeepdata}
 \begin{gathered}
 .008<Y<.011,\qquad S_1<.076,\qquad S_1-6Y>.002,\quad H_1-2Y<.822,\\
 \nu-Y>4d_+(.822+b)+20\varepsilon .
 \end{gathered}
\end{equation}
Then \(g>S/2-3c-(.5+d_+)b\).
\end{lemma}

\begin{proof}
Make the same selections as in the proof of Lemma~\ref{qr21:Fpartial},
now discarding prime sums of length
\[
 t=x\left\lfloor\frac{B'+2c+3v-\omega-b}{x}\right\rfloor,
 \qquad \widetilde b=B'+2c+3v-\omega-t\in[b,b+x).
\]
We have \(0<t<z\) by \(2c>b+x\) and \(2c+3v-b\le.70T+3v<T\).
The lower exponent is
\[
 \mathcal B=H-w-c-v-\gamma_1+2dc+(.5-d)(\widetilde b-3v+\omega).
\]
In the first zero frequency the difference
\[
 \mathcal B-(H-6v-Q)
   =\nu-\omega-c+5v-\gamma_1+2dc+(.5-d)(\widetilde b-3v+\omega)
\]
is positive. For the second zero frequency keep the original
outer support as in the proof of Lemma~\ref{qr21:Fpartial}.
The difference is at least
\[
 \begin{aligned}
 \mathcal B-(D+z-t+4c+g)
 &=S/2-3c-g-v-\gamma_1+2dc-(.5+d)(\widetilde b-3v+\omega)\\
 &\ge S/2-3c-g-(.5+d_+)b+\eta-2x .
 \end{aligned}
\]
Assume \(g\le S/2-3c-(.5+d_+)b\). Both zero frequencies
are excluded.

In the remaining terms absorb \(f_1^2\) as before, after
separation into positive sums. Retain the image condition
\[
               f_1^2\mid u,\qquad (f_1,p_1)=1,\qquad
               q_{f_1}=U^{\nu+o(1)},\quad f_1\ \text{squarefree}
\]
on the new free variable \(u\). The existence of one such divisor
suffices. The common tests and the divisor multiplicity are the
same as in Lemma~\ref{qr21:Fpartial}.
The remaining prime length has upper bound
\(z-t=S_1/2-Y+\widetilde b\). Subtracting \(4c\) gives
the lower exponent \(H_1-Y+\widetilde b/2-G_1\), where
\[
 \begin{aligned}
 G_1&=\gamma_1-2dc+d\widetilde b-3.5v+\omega/2-d(3v-\omega)\\
    &\le d_+ b-\eta+3x .
 \end{aligned}
\]
Use the upper length \(D\) throughout. If the prime length
has decreased by \(\Delta\ge0\), put
\(B_2=\widetilde b-\Delta,\ G_2=G_1-\Delta/2\).
First remove exceptional pairs as in Section~\ref{VC:n20f:setup}.
Since \(D+z-t=H_1-S_1/2-Y+\widetilde b<H_1\),
the resulting upper exponent is at most \(.96H_1<H_1-Y\).
Now \eqref{VC:n20f:parts}--\eqref{VC:n20f:back} give the upper exponent
\(H_1-Y+(B_2)_+/2+3x\). Indeed the optional factor is
taken first, \(S_1-6Y>.002\), and \(S_1<.30H_1\).
It follows that
\[
 B_2\ge \widetilde b-2G_1-6x>.0039,\qquad
 -3x\le G_2\le G_1 .
\]

Use a contributing class of this new positive sum, with primed
letters \(v',Q',h',d',J'\) as in \eqref{VC:n20f:tuple}.
The argument \(up_1^2\) is divisible by \((f_1p_1)^2\).
Hence \(Q'\ge Y+\nu-v'\), by removing the sixth root and
using squarefreeness. The estimates \eqref{VC:n20f:basic}--\eqref{VC:n20f:upper}
apply with \(L=0\) in the upper comparisons, \(G=G_2\) and
\(B'=B_2\). In fact they start with the lower exponent
\(H_1-Y+B_2/2-G_2\) of the positive sum. Perform the
partitions on its image, with all representatives of the
selected points retained. Neither the count of auxiliary
ideals nor a lower bound for \(g'\) is needed here.
In particular \eqref{VC:n20f:basic} gives
\[
 3.5v'\le Y/2+G_2+2x\quad\text{or}\quad
 5v'\le Y-B_2/2+G_2+2x.
\]
Thus \(v'<.0023,\ Y-v'>.004\) and
\[
 .03<S_1-6v'<.30(H_1-6v'),\qquad
 S_1-6v'-6(Y-v')>.002.
\]
By \eqref{VC:n20f:loss},
\[
 3v'+d' B_2\le G_2+5x,\qquad
 d'\widetilde b\le G_1+5x,\qquad
 d'<d_+,\quad v'<.000007 .
\]
Here \(0\le d'\le.5\) by definition.

Take \(n_1=H_1-2Y\). We have \(D<n_1<H_1-v'\).
With \(J'=H_1/2+S_1/4-Y/2-G_2-v'\) one has
\[
 \begin{aligned}
 &J'+d'(D+S_1/2-Y+B_2-n_1)+n_1/2-H_1+v'\\
 &\qquad=(S_1-6Y)/4-G_2-d'(S_1/2-Y-B_2)
   >.0005-.000020-.0043\cdot.038>\eta/2 .
 \end{aligned}
\]
Decrease \(J'\) to equality in \eqref{VC:n20f:choice}.
Put \(z'=S_1/2-Y+B_2\). For ordinary length \(D'\le D\)
round at \(n'=D+x\lfloor(n_1-D)/x\rfloor\). The appended
sums have total length \(n'-D-z'>0\), since
\(n_1-D-z'=S_1/2-Y-B_2>x\). The total length is
\(D'+n'-D\le n'\), and the upper bound is nondecreasing in
this length. Thus \eqref{VC:n20f:op} and \eqref{VC:n20f:upper}
give
\[
 Y+\nu-v'\le Q'
 \le \max\{2Y+4G_2+4n_1d'-14v'+8x,\,2Y-6v'-2B_2\}.
\]
It follows that \(\nu-Y\le4d_+(.822+b)+8x\), contrary to
\eqref{qr21:Fkeepdata}.
\end{proof}

\subsection{Returning the distinguished divisor}\label{qr21:Freturn}
In this subsection we use the last class of Lemma~\ref{qr21:Fincrease}
to pass to a moment with only single primes and the optional factor
in the auxiliary ideal. We change the outer exponent to
\(\zeta=.724\), with \(\kappa=1/(1+\zeta)\) in \eqref{qr21:Fnorm},
as in the proof of Lemma~\ref{VC:n20i:operations}.

\textit{The final length.}
For \(a=a_*\) put \(c_t=0\). Otherwise put \(c_t=c\) for the
last divisor of Lemma~\ref{qr21:Fincrease}. Set
\[
 \begin{aligned}
 h_t&=a_*-a,\quad \omega_t=c_t-h_t,\quad
 b_t=\widehat\beta(a_*)-\widehat\beta(a),\\
 t_0&=3h_t+b_t,\qquad I'=I_i+d_i t_0 .
 \end{aligned}
\]
We have \(0\le\omega_t<.000722\), by \(a+C_0(a)+\varepsilon
<a_++ .000722\) when \(c_t>0\).
In estimating \(I'\) we integrate only as far as \(a_*\).
If \(h_t>0\), use the interval containing \(a\) in
\eqref{qr21:Fblocks}. Since \(x\le h_t<c'\le c_{\max}\) and
\(h_t\le a_+-a_{\rm left}\), the first bound in
\eqref{qr21:Framp} gives
\[
 b_t\le m_0h_t+x,\qquad
 \frac{\beta(a_*)-\beta(a)}{h_t}\le m_0 .
\]
Repeat the proof of \eqref{qr21:Fintegral} with \(h_t\)
in place of \(c'\), \(B_1=.262(m_1+2)\), and the corresponding
\(\Delta\). For \(b_t\le8h_t\) and \(b_t>8h_t\), respectively, use
\[
 \begin{aligned}
 10\Delta+B_1(a_+-a_{\rm left})&<.0431,\\
 (m_0+3)\Delta-f_l+B_1(a_+-a_{\rm left})&<.0431.
 \end{aligned}
\]
The extra error is at most \(.0431h_t+\Delta x\), apart from the
terms in \(E,L_1\) already bounded using \(T_*\).
Here \(.17(3h_t+b_t)\le .255(2h_t+b_t)\).
Include this interval in summation by parts. Since \(\Delta x<\varepsilon\) and
\(I_*(a_+)-I_*(a_*)<2.26\varepsilon\), the strengthened
bound with \(8\varepsilon\) after \eqref{qr21:Fintegral}
and the bounds on \(d_i\) give
\[
 \begin{aligned}
 I'&\ge I_e-.110E-.2567L_1-.0431(C_f+h_t),\\
 d_i&\ge d_*-.62h_t-.17E-1.20L_1,\\
 I_e&=I_*(a_+)-2\varepsilon
       =\frac{16114414881675089107467}{4777559924000000000000000},\\
 d_*&=f(a_+)-.000470-\varepsilon=.0192928799 .
 \end{aligned}
\]

Put
\[
 \begin{gathered}
 s_*=.22447976,\quad w_h=.036691,\quad b_0=.000786,\quad C=.0003899,\\
 \lambda=\bar G-G_0,\quad w_0=a_*-E,\quad S_0=s+y,\quad
 p_R=.07985,\quad q_R=.896,\quad \sigma(r)=p_Rr-q_Rr^2,\\
 \alpha=2+p_R-q_R\omega_t,\quad m_t=x\lfloor\alpha\omega_t/x\rfloor,\\
 z_t=x\lfloor(S_0/2-w_0+b_0)/x\rfloor,\quad b'=z_t-S_0/2+w_0,\\
 B_t=z_c-3a_*-\widehat\beta(a_*)-b-S_0/2+w_0,\qquad
 \mathcal D=B_t-b'+m_t .
 \end{gathered}
\]
On the last class remove \(t_0+\mathcal D\) at squared exponent
at most \((.5-d_i)(t_0+\mathcal D)\), leaving \(z_t-m_t>0\).
In fact \(B_t=B'-2\rho-2h_t-b_t\), so by \eqref{qr21:Fbalance},
\[
 \begin{aligned}
 t_0+\mathcal D&=B'-2\rho+h_t-b'+m_t\\
 &\ge .0028-.22\cdot.007667-7\varepsilon-b_0>0 .
 \end{aligned}
\]
Here \(I_*(a)\ge I_e-2.26h_t-.26\varepsilon\).
By \eqref{qr21:Fbalance}, \(E\le(\bar G-I_*(a)+3x)/.39\).
Using \(\beta(a)+b_t\le .139+x\) we obtain
\[
 \begin{aligned}
 \mathcal D&\ge T_0-2a_+-.139+2I_*(a)-.22E-7\varepsilon-b_0\\
 &\ge T_0-2a_+-.139+2I_e
      -.22(\bar G-I_e+3\varepsilon)/.39-12\varepsilon-b_0-6h_t\\
 &>-6h_t .
 \end{aligned}
\]
Indeed \(2.26(2+.22/.39)<6\). For the upper bound
use \(\widehat\beta(a_*)\ge.139-114\varepsilon\) to obtain
\[
 \begin{aligned}
 B_t-b'&\le 2\theta_0+\Xi_F/2-10^{-8}+6\varepsilon\\
       &\qquad-2(a_+-\varepsilon)-.139+114\varepsilon-b_0+\varepsilon<.012,\\
 \mathcal D&<.013 .
 \end{aligned}
\]

\textit{Change of exponent.}
If \(c_t>0\), use the second operation of Section~\ref{qr21:Fdiv}
with the full factor of length \(c_t\), using the removal just
specified in place of its usual removal. As there, take dyads of
the inner squares and counts before removing any prime sums.
Let \(D_t=c_t-\nu\) for the count exponent \(\nu\) over each
old outer ideal, and take \(D_t=0\) if \(c_t=0\). The new length
is \(w_0+\omega_t-\rho\) and the deficit is at least \(L+D_t\).
Ignoring \(2\pi\), we have lower exponent for \(\mathcal M_1\)
\[
 1-w_0+b'/2-4\rho-(\omega_t+m_t)/2
   -\{G-c_t/2+D_t-d_i(t_0+\mathcal D)\}.
\]
The change to \(\mathcal R_\zeta\) adds at least
\((1-\zeta)(L+D_t)\) by \eqref{qr21:Fnorm}.

Write the new ideal as \(p_0 F\), with \(F\) the remaining
distinguished divisor including the last factor. Put
\(\phi=\log_U q_F,\ r_0=\rho+\phi\). By \eqref{qr21:Fcount}
and the same reconstruction with the last factor appended,
\[
 C_f+c_t\le r_0\le C_f+c_t+\rho\le.007667,\qquad
 \#\{F\text{ at fixed }p_0\}\le U^{C_f+c_t-D_f-D_t+o(1)} .
\]
Hence
\[
 \sum_F E(p_0F)^\kappa
 \le U^{(1-\kappa)(C_f+c_t-D_f-D_t)+o(1)}
                \Big(\sum_F E(p_0F)\Big)^\kappa.
\]
After normalization at \(w_0+\omega_t-r_0\) the change
in lower exponent is at least
\(\zeta(\phi-C_f-c_t+D_f+D_t)\ge\zeta(D_f+D_t-\rho)\).
Keep the joint sum over \(F,u\). The terms in \(D_t\)
cancel and the lower exponent becomes
\[
 1-w_0+b'/2-4\rho-(\omega_t+m_t)/2-G_{\rm in},
\]
where
\begin{equation}\label{qr21:Fentry}
 \begin{aligned}
 G_{\rm in}
 &=G-c_t/2-d_i(t_0+\mathcal D)-(1-\zeta)L-\zeta(D_f-\rho)\\
 &\le C_i+\varepsilon-(1-2d_*)(\lambda+y/4+b/2)-.367E\\
 &\qquad-.18(r_0-\omega_t)-(.5+\alpha d_*)\omega_t,\\
 C_i&=(1-2d_*)\bar G-I_e-d_*(T_0-2a_+-.139-b_0)<.0003897 .
 \end{aligned}
\end{equation}
Indeed use \eqref{qr21:Ftransfer} and
\[
 B_t\ge T_0+2G_0-2a_+-.139-E-y/2-b,\qquad
 m_t\ge\alpha\omega_t-\varepsilon .
\]
Throughout this final operation we may replace \(d_i\) by
\(\min(d_i,.020)\), including in the definition of \(I'\).
All lower bounds on \(d_i\) used here are at most \(.020\).
By separating the two signs of \(\mathcal D\) we obtain
\[
 (d_*-d_i)\mathcal D
 \le (.62h_t+.17E+1.20L_1)\cdot.013+.020\cdot6h_t .
\]
Hence the coefficients of \(E,h_t\) are bounded by
\[
 -.5+.110+d_*+.17\cdot.013<-.367,\qquad
 -.5+.0431+.62\cdot.013+.020\cdot6<-.18 .
\]
The terms in \(L_1,D_f,C_f,\rho\) contribute at most
\[
 \begin{aligned}
 &(.2567+.013\cdot1.321-.276)L_1+.276D_f-(.5-.00005-.0431)C_f-2\rho\\
 &\qquad\le-.18C_f-2\rho
 \end{aligned}
\]
by \(D_f\le\min(C_f,L_1)\). Use \(r_0-\omega_t\le C_f+h_t+\rho\).

\textit{Return of the divisor.}
If \(F\) is the unit ideal there is no distinguished divisor
to return. Otherwise return the entire \(F\) in one application
of \eqref{v4tra:one}, even for a nonunit of limiting length
zero. The outer application follows the proof of Lemma~\ref{VC:n20i:operations}.
The inner sum is already joint with its restricted set of \(F\)'s.
Enlarge that positive sum before the orbital summation.
At each \(p_0\) the free length is \(1-2w_0-2\omega_t-4\rho\).
The origins have upper exponents
\[
 1-2w_0-2\omega_t-4\rho+\phi,\qquad D+z_t-m_t+4\phi .
\]
The outer norm adds at most \(w_0+\omega_t-r_0\). By
\eqref{qr21:Fentry} the respective differences are at least
\[
 \begin{aligned}
 (b_0-x)/2-C+\rho+(2-\alpha+2\alpha d_*)\omega_t/2&>0,\\
 .2120/2-w_h-b_0/2-C-3r_0-1.5\omega_t&>0 .
 \end{aligned}
\]
Here \(2\le\alpha\le2+p_R\), so \(2-\alpha+2\alpha d_*>0\).
The remaining term has exterior exponent \(4\phi\), height
\(1-6r_0\), and surviving outer ideal \(p_0\). The count
in \eqref{qr21:Fcount} was used before this estimate.
We assume no sparsity of the transformed frequency.

\subsection{Returning single primes}\label{qr21:Fsingle}
In this subsection we use Lemma~\ref{qr21:Fpartial} to return
one prime at a time. We discard a third prime sum at selected steps
in addition to the first two, using the increments of \(\sigma\).

Begin at \(r=r_0\) and increase \(r\) by \(x\) to the last
value at most \(.01115\). Number the steps from \(j=1\).
At \(r=r_0+Nx\), after \(N\) completed steps, put
\[
 \begin{gathered}
 r_j=r_0+(j-1)x,\quad
 \sigma_j=x\left\lfloor\frac{\sigma(r_0+jx)-\sigma(r_0)}{x}\right\rfloor,\\
 t_j=2x+\sigma_j-\sigma_{j-1}\in\{2x,3x\}\qquad(0<\sigma'<1).
 \end{gathered}
\]
With the shortenings \(\Delta_D,\Delta_z\) of \eqref{VC:n20f:rstate}
the formulas are
\begin{equation}\label{qr21:Fstate}
 \begin{aligned}
 H&=1-6r,\quad w=w_0+\omega_t-r,\quad S=S_0+\Delta_D-6r,\\
 z&=z_t-m_t-2(r-r_0)-\sigma_N-\Delta_z,\\
 B'&=b'+\omega_t-m_t+2r_0-\sigma_N-\Delta_D/2-\Delta_z,\\
 G&=G_{\rm in}-\sum_jt_jd_j-\Delta_D/4-\Delta_z/2 .
 \end{aligned}
\end{equation}
At \(r=r_0\) the new \(P\) is \(1-w_0+b'/2-4r_0-(\omega_t+m_t)/2\)
before shortenings. For each
following step discard the chosen sums on the selected class at squared
exponent \((.5-d_j)t_j\). Then enlarge the positive sum and use the first form
of Lemma~\ref{VC:n20i:operations} with an ordinary pair as in the proof of Lemma~\ref{VC:n20:F}. Subtracting \(4x\) for the exterior multiplier gives exactly
\eqref{qr21:Fstate}. At the next step the increment in \(B'-2G\) equals
\[
 2x-(1-2d_j)t_j .
\]
By \eqref{qr21:Fentry}, at \(r=r_0\) we have
\[
 B'-2G\ge b_0-x-2C+2r_0>.000005+2r_0 .
\]
The upper estimate \(B'\le b_0+2r_0+x\) holds throughout.
We will control \(B'-2G\) for \(r>r_0\) by summing over the
completed steps.
\textit{A shorter divisor in the upper estimates.}
At each return, let \(e=x\lceil\omega_t/x\rceil\), and for
each outer ideal \(p\) take a prescribed product \(b_e\) of
\(e/x\) single primes in \(p\). These primes are available
initially since
\(w_0+\omega_t-r_0\ge a_*-.007667-.007667>.0213\).
The corresponding bound at subsequent steps is given below.
Prescribe \(b_e\) before the partitions on the class,
including the norm dyads of \((p/b_e,b_6)\), the surviving
part other than single primes, and the indices of the
chosen factorizations. Before projecting to distinct \(u_*\)
fix these data. Retain all representatives and use the exact
image under
\[
 (u,p)\longmapsto(u^\dagger,p^\dagger)=(ub_e^2,p/b_e)
\]
only for the upper estimates of \(\mathcal M_2\). The
argument \(up^2\) stays fixed and \(b_e^2\mid ub_e^2\)
gives divisor multiplicity. Thus \(j,g,R,d_i\) are unchanged. The radius becomes
\(U^{H-2w^\dagger+o(1)}\) with
\begin{equation}\label{qr21:Fshort}
 \begin{gathered}
 w^\dagger=w-e,\quad B^\dagger=B'-e,\quad
 P^\dagger=P+e/2,\quad G^\dagger=G+e/2,\\
 w_0-r-x<w^\dagger\le w_0-r,\qquad
 B^\dagger-2G^\dagger=B'-2G-2e .
 \end{gathered}
\end{equation}
At \(r=r_0\) this difference is greater than \(.000005\) since
\(e\le r_0+x\) and \(b_0-3x-2C>.000005\). A lower exponent
\(P-G+\zeta L\) of \(\mathcal M_2\) therefore gives
\(P^\dagger-G^\dagger+\zeta L\) after passing to the
shorter divisor. Here \(L\) is always computed before this
operation on the same contributing class. The higher tuples
are unchanged and still satisfy
\(g\ge w-L-v\ge w^\dagger-L-v\). For the transfer itself
we keep the original moment \(\mathcal R_\zeta\).

At \(r=r_0\), \(D+z\le H\) by \(S_0\ge.2120\)
and \(r_0\le.007667\). The exceptional exponent is at most
\(.96H<H-w\). For \(\bar D=\max(D,1-S_0-.02)\) use
the truncation of the proof of Lemma~\ref{VC:n20f:ranges} at \(w^\dagger\).
Indeed, since \(S_0<.24635\) and \(s-6a_*>2x\),
\[
 H-\bar D-6w^\dagger\ge S_0-6w_0>2x,\qquad
 H-\bar D\le S_0+.02-6r<.30H.
\]
This gives \(G^\dagger\ge-3x\). Apply \eqref{qr21:Fentry} with
\(C_i+2\varepsilon<C\), using \(0\le e-\omega_t<x\).
Put \(\rho_0=(C+3\varepsilon)/(1-2d_*)<.000407\).
Then
\[
 \begin{gathered}
 \lambda+y/4\le\rho_0,\qquad E<.001064,\qquad
 \Delta_D/4+\Delta_z/2\le C+3\varepsilon,\\
 .18(r_0-\omega_t)+\alpha d_*\omega_t\le C+3\varepsilon .
 \end{gathered}
\]
In particular
\[
 \begin{aligned}
 0<B^\dagger
 &\le b_0+2r_0-m_t\\
 &\le b_0+2(C+3\varepsilon)/.18+
       (2-\alpha-2\alpha d_*/.18)\omega_t+x<.00515 .
 \end{aligned}
\]
Use \(s_l=.22284,\ s_h=.2343,\ s_J=.224412,\ w_l=.035624\). The replacements
for \eqref{VC:n20f:box} are
\[
 w_l+x\le w_0\le w_h,\quad s_l<s_*-4\rho_0,\quad
 \Xi_F+4\rho_0+4(C+3\varepsilon)<s_h,\quad s_J<s_*-8d_*\rho_0 .
\]

For \(0\le r\le.01115\), take
\[
 \begin{aligned}
 f_R(r)&=.019221-.3956r-2.63r^2,\\
 I_R(r)&=\int_0^r (2+\sigma'(u))f_R(u)\,du .
 \end{aligned}
\]
For the preceding steps suppose \(d_j\ge f_R(r_j)\).
Each partial sum of the differences
\(t_j-2x-\sigma(r_j+x)+\sigma(r_j)\) lies in \((-x,0]\).
By summation by parts and the monotonicity of \(f_R\),
\[
 \begin{aligned}
 \sum_{j=1}^N t_j d_j
 &\ge\sum_{j=1}^N \{2x+\sigma(r_j+x)-\sigma(r_j)\}f_R(r_j)-xf_R(0)\\
 &\ge I_R(r)-I_R(r_0)-.02x .
 \end{aligned}
\]
As \(\omega_t\le r_0,\ d_*>f_R(0)\) and \(I_R'<.04\),
\[
 \begin{aligned}
 I_R(r_0)&\le .18(r_0-\omega_t)+f_R(0)(2\omega_t+\sigma(\omega_t))\\
 &\le .18(r_0-\omega_t)+\alpha d_*\omega_t .
 \end{aligned}
\]
Consequently \eqref{qr21:Fentry}, \(C_i+5\varepsilon<C\)
and \(0\le e-\omega_t<x\) give
\[
 \begin{aligned}
 G^\dagger&\le C-I_R(r)-.367E-(1-2d_*)\lambda-\Delta_D/4-\Delta_z/2,\\
 s-4G^\dagger&\ge s_J-4C+4I_R(r)+4\cdot.367E\\
 &\qquad+4(\theta-\tau)+\Delta_D+2\Delta_z .
 \end{aligned}
\]
For the second inequality keep \(-(1-2d_*)\lambda\) in
\eqref{qr21:Fentry}, use \(s=s_*+4(\theta-\tau)-4\lambda\),
and \(s_J<s_*-8d_*\rho_0\).

The two shortenings satisfy
\[
 m_t+\sigma_N\le 2\omega_t+\sigma(\omega_t)+\sigma(r)-\sigma(r_0)
 \le 2r_0+\sigma(r).
\]
Consequently
\[
 \begin{aligned}
 B^\dagger&\ge b_0-2x-\Delta_D/2-\Delta_z-\sigma(r),\\
 B^\dagger-2G^\dagger&>.000005+2I_R(r)-\sigma(r)\ge .000005,
 \end{aligned}
\]
since \(2I_R(r)\ge\sigma(r)\) by Lemma~\ref{qr21:Fchecks}.
These estimates use only the bounds at preceding steps.

At each new class first use the preceding bounds for \(E,r_0\).
Since \(w^\dagger\ge w_l-.01115>.02447\), there are enough
single primes for \eqref{qr21:Fshort} and for the actual return.
As in \eqref{VC:n20f:rbox} and its proof, \(D+z\le H\)
by the upper bound \(B^\dagger\le.00515\), which persists
by \eqref{qr21:Fstate}. The same truncation by \(\bar D\) still
applies at \(w^\dagger\), giving \(G^\dagger\ge-3x\).
Hence \(B^\dagger>.000005-6x\) and \(z=S/2-w^\dagger+B^\dagger>3x\).
For the single-prime return on the original ideal, including
each discard, the two origins have
upper exponents
\[
 H-w+(.5-d_j)t_j,\qquad D+z+w+3x-(.5+d_j)t_j
 \le D+z+w+2x
\]
where the second inequality applies to the second origin. Both are smaller
than \(P-G\) by \(2x\le t_j\le3x\), \(B'-2G>.000005\) and
\[
 \begin{aligned}
 S/2-w-B'/2-G&=S/2-w-B^\dagger/2-G^\dagger\\
 &\ge (s_l-6r)/2-(w_h+.000722-r)-.00515/2-C>3x .
 \end{aligned}
\]

In Lemma~\ref{qr21:Fearly}, abbreviate
\((u^\dagger,p^\dagger,w^\dagger,B^\dagger,P^\dagger,G^\dagger)\)
by \((u,p,w,B',P,G)\). In particular the length \(\omega\)
in Lemma~\ref{qr21:Fcomplement} is now that of
\((p^\dagger,b_6)\), still at most \(v\).
The deficit \(L\) refers to the original class as in \eqref{qr21:Fshort}.

\begin{lemma}[Successive returns]\leavevmode\label{qr21:Fearly}
\resultmark{Lemma}{Successive returns}
Suppose that the preceding steps satisfy \(d_j\ge f_R(r_j)\),
where \(r_j\) is the value of \(r\) at the start of the step.
For \(r<.01115\) one has \(d_i\ge f_R(r)\).
\end{lemma}

\begin{proof}
Suppose \(d=d_i<f_R(r)\). By \eqref{qr21:Fnorm} the full positive
sum has lower exponent \(P-G+\zeta L\). Thus use
\(\widehat G=G-\zeta L\) in \eqref{VC:n20f:tuple}--\eqref{VC:n20f:upper} for the
effective loss. The count still gives \(g\ge w-L-v\).
By \eqref{VC:n20f:basic}, first \(v<.0075\), using
\(w\le w_h-r\), \(G\le C\), and \(B'>2G\).
Thus
\[
 \begin{gathered}
 .10<s_l-6r-6(.0075)\le m-D\le s_h-6r<.30m,\\
 w-v\ge w_l-r-.0075>.004,\qquad
 m-D-6(w-v)=S-6w\ge s_l-6w_h>2x .
 \end{gathered}
\]
Hence \eqref{VC:n20f:loss} gives
\[
 \begin{gathered}
 .367E+\zeta L+3v+dB'\le C-I_R(r)+5x,\qquad
 L+v<.00054,\quad v<.000131,\quad m>.92 .
 \end{gathered}
\]
Write \(\widehat w=w_h-r-2\varepsilon\).
The analogues of \eqref{VC:n20f:rcol} are
\[
 \begin{aligned}
 k_R&=\theta-\tau+y/4+(\Delta_D+\Delta_z)/2,\quad 0\le k_R<.00283,\\
 V&=H-s_*/2-w_h+4r+b_0-\varepsilon-\sigma(r),\qquad Z_*=V-2k_R,\\
 J_b&=H/2+s_J/4-w_h/2-C-r+I_R(r),\\
 J_0&=J_b+.867E+.724L+k_R,\qquad J_*=J_0-v,\\
 J_{\rm p}&=J_*-d(H-Z_*),\qquad W_*=\widehat w-E-v,\\
 \ell n&=2(H-J_0-dZ_*)+\eta,\quad n'=D+x\lfloor(n-D)/x\rfloor .
 \end{aligned}
\]
The term \(b_0-\varepsilon-\sigma(r)\) is a lower bound for
\(b'+2r_0-m_t-\sigma_N\) by \eqref{qr21:Fstate}, since
\(2r_0-m_t-\sigma_N\ge-\sigma(r)\). In \(J\), use \(w\le w_h-E-r\)
and the preceding inequality for \(s-4G^\dagger\).
Thus \(J_*\le J\), \(Z_*\le D+z\), \(.850<n<.931<H-v\)
and \(n'-D-z>.025\). Put
\[
 \chi=G-\zeta L-3v-d B'+\eta,\qquad
 \kappa_d=\ell/\zeta-2d,\qquad
 \bar n_R=\frac{2(H-J_b-dV)+\eta}{\ell}.
\]
Suppose \(Q\le W\). We have \(\chi>0\) by \eqref{VC:n20f:loss}. Since \(B'-2G>.000005>2\eta\),
\[
 \ell B'>2(\chi+\zeta L+3v),\qquad
 .367 E+\frac{\chi+\zeta L+3v}{\ell}\le C-I_R+\eta.
\]
By \eqref{VC:n20f:op}, \(Q\le w-v+2\chi/h_+\) implies
\(w/2\le nd+L+v/2+\chi/h_+\). In the expression for \(n\) keep
the terms involving \(E,L\), obtaining
\[
 \begin{aligned}
 \widehat w/2
 &\le d\bar n_R+
  \left(\tfrac12-\frac{2\cdot.867d}{\ell}\right)E+
  \left(1-\frac{2\zeta d}{\ell}\right)L+v/2+\chi/h_+\\
 &\le d\bar n_R+\kappa_d(C-I_R+\eta)
 < \widehat w/2.
 \end{aligned}
\]
Here \(1<\kappa_d<2\) and
\(.367\kappa_d>\tfrac12-2\cdot.867d/\ell\)
by Lemma~\ref{qr21:Fchecks}.
Thus \(Q>W\). On the intervals
\[
 \mathcal J_1=[.00725,.007356),\qquad
 \mathcal J_2=[.007356,.00762),\qquad
 \mathcal J=\mathcal J_1\cup\mathcal J_2
\]
we distinguish the cases \(E+L\le.000023\) and \(E+L>.000023\).
In the first case the lower bound on \(g\) will allow a smaller
integer \(k\) in \eqref{qr21:Iincidence}. In the second case
we can increase the lower bound on \(Q\). Put
\[
 \begin{aligned}
 \mu_R&=
 \begin{cases}
  .00000785,&r\in\mathcal J,\ E+L>.000023,\\
  0,&\text{otherwise},
 \end{cases}
 &\Lambda_R&=C-I_R(r)+\eta-\mu_R .
 \end{aligned}
\]
Use
\[
 d_R=
 \begin{cases}
 .011834-1.215r,&0\le r<.00725,\\
 .002908-1.33(r-.00735),&r\in\mathcal J_1,\ E+L\le .000023,\\
 .002902-1.33(r-.00735),&r\in\mathcal J_1,\ E+L>.000023,\\
 .002894-.588(r-.007356),&r\in\mathcal J_2,\ E+L\le .000023,\\
 .002760,&r\in\mathcal J_2,\ E+L>.000023,\\
 .002768-.472(r-.00762),&.00762\le r\le.01115 .
 \end{cases}
\]
In particular \((3-10d)\cdot.367(E+L)\ge3\mu_R\).
For \(d\le d_R\) and \(r<.007356\), \eqref{VC:n20f:op} gives
\[
 Q\ge Q_d=2(\widehat w-E-L-v-nd).
\]
By the definitions of \(J_0,Z_*,\bar n_R\) we have \(n\le\bar n_R\).
For the interval where some of the square divisor will be retained put
\[
 d_T=d_R+
 \begin{cases}
 .000054,&.00725\le r<.00762,\ \mu_R=0,\\
 0,&\text{otherwise}.
 \end{cases}
\]
We first treat \(d_T<d<f_R(r)\). We claim
\begin{equation}\label{qr21:Fearlybound}
 Q\ge Q_s=s_*-6r+6C+.000015-3\sigma(r)-2d\bar n_R-3\Lambda_R/d .
\end{equation}
Put
\[
 \gamma_1=\widehat G-dB',\qquad
 c_*=(\gamma_1+\eta)/(2d),\qquad c=x\lfloor c_*/x\rfloor ,
\]
with \(\widehat G=G-\zeta L\) as above, and let
\(\nu=Q-w+\omega\) as in Lemma~\ref{qr21:Fpartial}.
We have
\[
 \begin{gathered}
 3v-5\varepsilon\le\gamma_1
 \le C-I_R(r)-.367E-\zeta L\le\Lambda_R-\eta,\\
 S-6w\ge s_l-6w_h>6v+2x,\qquad H-S\ge1-s_h>.75,\\
 w\ge w_l-r>.02447,\qquad
 T\ge s_l/2-w_h-2r-.000722>.05 .
 \end{gathered}
\]
From \(S-4G\ge s_J-6r-4(C-I_R)\), \(w\le w_h-r\) one obtains
\[
 T\ge s_J/2-w_h-2r-2(C-I_R)+2G .
\]
Since \(G\ge-3x,\ \gamma_1\le G,\ 3v\le C-I_R+5x\), it follows that
\[
 \min(T,T-2\gamma_1-6v-6\eta)
 \ge s_J/2-w_h-2r-4(C-I_R)-12\varepsilon-6\eta.
\]
Put \(\mathcal K=[.0065,.00770)\). Lemma~\ref{qr21:Fchecks}
gives \(c\le c_*\le\Lambda_R/(2d_R)<w_l-r-v-2\varepsilon\).
If \(r\notin\mathcal K\) or \(d\ge.004\), it gives
\[
 c_*<\min\{T/3,T/3-2\gamma_1/3-2v-2\eta\}.
\]
If \(r\in\mathcal K\) and \(d<.004\), then
\(c_*<.0205<.35T\). By \eqref{VC:n20f:op} and \(n<.931\),
\[
 \begin{aligned}
 \nu&\ge\widehat w-E-2L-2v-2nd\\
    &\ge\widehat w-(C-I_R+5\varepsilon)/.362-1.862\cdot.004
      >.0205>c .
 \end{aligned}
\]
Indeed \(.362(E+2L+2v)\le.367E+.724L+3v\).
In all cases \(c\le .35T\).
Also \(\gamma_1+\eta\ge\eta-5\varepsilon\) gives \(c\ge x\), and
\[
 4dc\ge2(\gamma_1+\eta)-4dx>2\gamma_1+13\varepsilon .
\]
The distinguished divisor has already been returned. Apart from
the optional factor, each factor of \(p'=p/(p,b_6)\) is a single
prime of length \(x\). Prescribe an ordering before selecting the
class and take the first \(c/x\) surviving primes in this ordering.
This uses only the partitions for the upper estimates on the
projected class.

If \(\nu\ge c\), the upper bounds \eqref{VC:n20f:rupper} used below give
\(Q<.151\), whence \(H-6v-2Q>.92-2(.151)>4c\) by \(c\le.175s_h\).
Lemma~\ref{qr21:Fpartial} gives \(g>S/2-3c\). In the present
notation the estimate after projection gives
\(B'-2G>.000005+2I_R(r)-\sigma(r)\).
Apply \eqref{VC:n20f:op} with \(n\le\bar n_R\).
Use \(S\ge s_*-6r-4\lambda\),
\(G\le C-I_R(r)-.367E-(1-2d_*)\lambda\),
and \((3-6d)(1-2d_*)>4d\). Then
\[
 \begin{aligned}
 Q&\ge 2(g-nd)> S+3B'-3(G-\zeta L+\eta)/d-2d\bar n_R\\
  &\ge s_*-6r+6C+.000015-3\sigma(r)-2d\bar n_R\\
  &\quad{}+\{(3-6d)\cdot.367E+3\zeta L-3(C-I_R(r)+\eta)\}/d\\
  &\ge Q_s .
 \end{aligned}
\]

If \(\nu<c\), then \(Q<w+T/3-2\gamma_1/3-2v-2\eta\).
Use Lemma~\ref{qr21:Fcomplement} with \(K_1=\varepsilon\) and
\(\sigma=0\), taking the full complement of length \(\nu\) in
place of \(c\) in \eqref{qr21:Fcomptest}. By \eqref{VC:n20f:op},
\[
 \nu\ge w-2(L+v+nd)\ge\widehat w-E-2(L+v+.931d).
\]
Use \(B'-2G>.000005\), \(S\ge s_*-4\lambda-6r\), and
\(G\le C-I_R-.367E-(1-2d_*)\lambda\). As \(12(1-2d_*)>4\),
we have
\[
 S-6w-12G\ge s_*-6w_h-12C+12I_R(r)+(6+12\cdot.367)E .
\]
It follows that
\[
 \begin{aligned}
 &\ell(S-6w)-12\gamma_1+24d\nu+(36+24d)v\\
 &\quad\ge\ell(S-6w-12G)+12\zeta L+24d\nu+(36+24d)v\\
 &\quad\ge\ell(s_*-6w_h-12C+12I_R(r))
      +24d(w_h-r-2\varepsilon-1.862d)\\
 &\quad>2000\varepsilon .
 \end{aligned}
\]
In the second inequality the discarded coefficients of
\(E,L,v\) are at least
\(\ell(6+12\cdot.367)-24d,\ 12\zeta-48d,\ 36-24d\),
respectively, and are positive. The last comparison follows
by concavity in \(d\), checking the two endpoints
\(d_R,f_R(r)\) by Lemma~\ref{qr21:Fchecks}.
This contradicts \eqref{qr21:Fcomptest} and proves
\eqref{qr21:Fearlybound}.

\textit{Retaining a square divisor.}
Suppose \(d_R<d\le d_T\), so that \(\mu_R=0\) and
\(.00725\le r<.00762\). Write \(b=.0046\) for the excess
in Lemma~\ref{qr21:Fkeep}. As before,
\(\gamma_1=\widehat G-dB'\) and \(\nu=Q-w+\omega\). With
\[
  (\xi_1,\xi_2)=
  \begin{cases}
      (.80,.60),&r\in\mathcal J_1,\\
      (1,-.05),&r\in\mathcal J_2 ,
  \end{cases}
\]
take
\[
 \begin{aligned}
 c_f&=.019405-\xi_1(r-.00735)-1.9(d-d_R),\\
 d_+&=.004251+\xi_2(r-.00735)-1.25(d-d_R),\\
 \rho_R&=(C-I_R(r)+3\varepsilon)/.961,\\
 c&=x\left\lfloor\frac{1}{x}
    \max\left\{c_f,\frac{\gamma_1+\eta-(d_+-d)b}{2d}\right\}
      \right\rfloor .
 \end{aligned}
\]
Use the same order of single primes as before. Lemma~\ref{qr21:Fchecks}
gives \(0<d<d_+\), \(n\le\bar n_R<.897\) and
\(.019<c_f-\varepsilon\le c<.0205<.35T\).
As above \(H-6v-2Q>4c\). Further,
\[
 \begin{aligned}
 v&\le v_m=(C-I_R+5\varepsilon)/3,\quad
 E\le E_m=(C-I_R+5\varepsilon)/.367,\\
 \nu&\ge\widehat w-(C-I_R+5\varepsilon)/.362-2\cdot.897d>.022,\\
 \nu-Y&\ge c-2(L+v)-2nd\\
 &\ge c_f-\varepsilon-2(.000023+v_m)-2\cdot.897d
 >4d_+(.822+b)+20\varepsilon .
 \end{aligned}
\]
Indeed \(Q\ge2(w-L-v-nd)\), \(\nu-Y=Q-2w+2\omega+c\)
and \(E+L\le.000023\) in this case.
The other conditions in \eqref{qr21:Fkeepdata} follow from
\[
 \begin{aligned}
 .008&<\widehat w-E_m-v_m-.0205\le Y\le w_h-r-c_f+\varepsilon<.011,\\
 H_1-2Y&\le H-2\widehat w+2E_m-4(c_f-\varepsilon)<.822,\\
 S_1&\le s_h-6r-6(c_f-\varepsilon)<.076,\qquad
 S_1-6Y\ge s_l-6w_h-6v_m>.002 .
 \end{aligned}
\]
In particular \(w-\omega>c+\varepsilon\), as required to choose the
single primes. By Lemma~\ref{qr21:Fkeep},
\[
 Q\ge 2(g-nd)>S-6c-(1+2d_+)b-2d\bar n_R .
\]
If the second entry of the maximum defines \(c\), repeat the calculation
of \eqref{qr21:Fearlybound}. If the first entry defines \(c\),
use \(\lambda\le \rho_R\), since \(G\ge-3x\) and
\(1-2d_*>.961\). The resulting inequalities are, respectively,
\begin{equation}\label{qr21:Fresbounds}
 \begin{aligned}
 Q&\ge Q_s+(3d_+/d-4-2d_+)b,\\
 Q&\ge s_*-6r-4\rho_R-6c_f-(1+2d_+)b-2d\bar n_R .
 \end{aligned}
\end{equation}

\textit{Exclusion by the four comparisons.}
Suppose \(d>d_R\) or \(r<.007356\).
Use the two upper bounds in \eqref{VC:n20f:rupper}.
For \(Q_c\) use \(2w+4G\le2(w_h-r)+4C\), and
for \(Q_e\) use \(B'>0\). In particular
\[
 Q+h\le 2(w_h-r)+4C+4(.931)f_R(r)+8\varepsilon
        <\min(.151,m-D) .
\]
Thus \(M>D\) and \(N\ge m-2.5(Q+h)>0\).
Lemma~\ref{qr21:Fchecks} gives the four comparisons of
\eqref{VC:n20f:gaps}. Here we use the proof of Lemma~\ref{VC:n20f:gap}
with \(m>.92\), \(Z_*<.86\), and \(B(J_{\rm p})<.84\).
Indeed \(c_a<2\) by \(J_*<.6\), and
\[
 3J_*-m/2\ge 3(J_b-.000131)-H/2>.921(1+3f_R(r))
 \quad\Longrightarrow\quad c_a>.921 .
\]
In the derivative estimate of that proof one uses
\[
 Z_*-\Psi_i(y)
 \le(.86-.70\cdot.92+40\varepsilon)\frac{1.04}{.92}<.509,\qquad
 2-3\cdot.509/.92>0.
\]
This gives the same contradiction.
On the return the proof of Lemma~\ref{VC:n20f:square} for
\(X=W_*\) applies also for \(m>.92\).
Indeed \(S_l=m-D_l>.02m>.0184\), so the choice of \(Y\)
in that proof still gives \(S_l-6Y\ge2x\), including when
\(Y=0\). Only the optional factor is excluded when filling
from the single primes of \(p'\).

\textit{Exclusion by the incidence estimate.}
It remains to treat \(r\ge.007356\) and \(d\le d_R\).
Put
\[
 \begin{gathered}
 T_c=s_J/4-w_h/2-C-r+I_R(r),\qquad p_2=.84790,\\
 n_2=x\lfloor p_2/x\rfloor,\quad
 U_1=.896d_R,\quad U_2=p_2d_R,\\
 (k,g_0)=
 \begin{cases}
 (29,\widehat w-.000064),&r\in\mathcal J_2,\ E+L\le .000023,\\
 (30,\widehat w-(C-I_R(r)+10\varepsilon)/.367),&\text{otherwise}.
 \end{cases}
 \end{gathered}
\]
For \(r\in\mathcal J_2\) we have \(3v\le C-I_R+5x<3(.000041)\).
Thus \(E+L+v<.000064\) in the first case. In general use
\(.367E+.724L+3v\le C-I_R+5x\).
Since \(J_*\le j\), \(g\ge w-L-v\), we obtain
\[
 j\ge H/2+T_c-v,\qquad
 g\ge\widehat w-E-L-v\ge g_0>.002,\qquad T_c>v .
\]
With \(\ell=1-2d\) we have
\[
 \begin{aligned}
 n-Z_*&=\{2(H-J_b)-V+\eta-2(.867E+.724L)\}/\ell\\
 &\le\{2(H-J_b)-V+\eta\}/(1-2d_R)<.060,\\
 n&\le\{2(H-J_b)-2d_RV+\eta\}/(1-2d_R)<.896.
 \end{aligned}
\]
Here \(2(H-J_b)>V\), and the last inequalities are checked in
Lemma~\ref{qr21:Fchecks}. Thus \eqref{VC:n20f:op} gives
\(Q\ge2(g-nd)\ge2(g-U_1)\).
Since \(R\le A\le H-6v-2Q\) and \(j=g+R\),
\[
 3g\le H-6v-j+4U_1,\qquad
 j-2g\ge H/6-8U_1/3>U_2 .
\]
Thus \(R\ge g\) and \(j+(.5-d)n_2>n_2/2+2g\).
We also retain the lower bound for \(R\) from \eqref{VC:n20f:op}.
Using \(n-Z_*<.060\), it gives
\[
 \begin{aligned}
 R&\ge H-v-n/2-Q/2=J_*+d(Z_*-n)-\eta/2-Q/2\\
  &\ge H/2+T_c-v-\delta_R-Q/2,\qquad
 \delta_R=.060d_R+\eta/2 .
 \end{aligned}
\]
Consequently
\[
 \begin{aligned}
 j-(A+Q+g)&=R-A-Q\\
 &\ge-H/2+T_c+5v+Q/2-\delta_R\\
 &\ge-H/2+T_c+g-U_1-\delta_R .
 \end{aligned}
\]
The scalar comparisons give
\[
 \begin{aligned}
 H/2+T_c-.000131+(.5-d_R)(p_2-\varepsilon)&>H-g_0+U_1+\delta_R,\\
 H/2+T_c-.000131&>(.5+d_R)p_2 .
 \end{aligned}
\]
It follows that
\[
 j+(.5-d)n_2>\max(n_2,A+Q+g)
\]
by the preceding lower bounds on \(j\) and \(j-(A+Q+g)\).

Use \eqref{qr21:Iincidence} for \(n_2/x\) copies of the fixed
prime sum attaining \(d\), with the omissions at the current
sixth root restored as in the proof of Lemma~\ref{VC:n20f:late}.
Every fixed omission and every zero of the reduced symbol is retained.
The representatives are chosen on the same class. We have
\[
 x<10^{-6}g,\qquad d\le d_R\le d_\circ=.002894,\qquad
 \rho_\circ=.4999995-d_\circ>.497 .
\]
Only the last term of \eqref{qr21:Iincidence} remains, giving
\[
 g-U_2\le\max\{g/2+(A-R)/k,\ g+(A/2-R)/k\}-.497g/k .
\]
But
\[
 R-A/2\ge T_c+g-U_1-\delta_R,\qquad A-R\le H/2-T_c-3g+3U_1+\delta_R ,
\]
and Lemma~\ref{qr21:Fchecks} gives
\begin{equation}\label{qr21:Ftail}
 \begin{aligned}
 T_c+1.497g_0&>kU_2+U_1+\delta_R,\\
 (k/2+3.497)g_0+T_c-H/2&>kU_2+3U_1+\delta_R .
 \end{aligned}
\end{equation}
These two inequalities exclude both alternatives.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{qr21:F}]
Lemma~\ref{qr21:Fincrease} gives one of the two terminal
cases. Apply the change of exponent in
Section~\ref{qr21:Freturn} and the successive returns in
Section~\ref{qr21:Fsingle}. Apply Lemma~\ref{qr21:Fearly}
successively, starting with an empty list of preceding prime
returns. At the last grid point \(r\ge .01115-x\),
\[
 -3x\le G^\dagger\le C-I_R(.01115)+(2+p_R)xf_R(0)<-3x ,
 \qquad I_R(.01115)>.00039027 .
\]
This contradiction proves the stated moment.

For the selections and uniformity we use the conclusion of Section~\ref{VC:n20:ordinary}. In particular \(x\) and the counts are fixed before the
limiting scale, the dyadic logarithmic lengths are limits along subsequences,
and the grid choices are fixed from those limits. The first two operations of
Section~\ref{qr21:Fdiv} increase the grid variable by at least \(x\), and the
second one by at least \(10^{-6}\). Every third operation increases
\(\rho\) by at least \(10^{-7}\), with \(\rho<.00192\). Thus the
number of operations and new common omissions along a branch
is bounded at each fixed \(x\). The transformations first separate common
Fourier modes and tests, then select lower moments. All new ideal subdivisions
have divisor multiplicity with bounded counts at this stage. The auxiliary
length-set tests are used only to exclude failure on the current class,
without passing their factors to later transformations. The original limit and
neighborhood conclusions follow by the same subsequence argument as in
Section~\ref{VC:n20:ordinary}.
\end{proof}
\subsection{Verification of the rational inequalities}\label{qr21:Farithmetic}
We give the polynomial calculations used in the preceding
subsections. In particular the change in \(\beta\) when a new
divisor is transferred is included in the integration.

\begin{lemma}\leavevmode\label{qr21:Fchecks}
\resultmark{Lemma}{Inequalities for the ordinary sum}
With the parameters specified above, the scalar inequalities
used in Lemmas~\ref{qr21:Fincrease}, \ref{qr21:Fselection}
and~\ref{qr21:Fearly} hold on the stated
intervals. In particular the bounds on \(Q\) imply the four
comparisons of \eqref{VC:n20f:gaps} whenever invoked.
\end{lemma}

\begin{proof}
On each interval let \(t\) be the affine parameter from 0 to 1.
Set \(d=u f(a)\) or \(d=u f_R(r)\), with \(0\le u\le1\), except
where the smaller ranges are specified below. For \(I_*\)
multiply the polynomial for \(f\) by \(2\Delta a+d\beta/dt\);
for \(I_R\) use \((2+\sigma'(r))\Delta r\). Integrate in \(t\) term by
term, carrying the endpoint value to the next interval.
On the full return interval verify \(2I_R(r)/r>p_R-q_Rr\)
after cancelling \(r\), with the quotient interpreted continuously at zero.
Use the unnormalized Bernstein basis
\[
 t^i(1-t)^{m_1-i}u^j(1-u)^{m_2-j}.
\]
For addition raise to the larger degree in each variable by
powers of \(t+(1-t)\) and \(u+(1-u)\). For multiplication
convolve coefficients. After division by
\(\binom{m_1}i\binom{m_2}j\), a positive minimum is a lower
bound on the square by the binomial theorem.

\textit{Preliminary comparisons.}
Use the differences in the proof of Lemma~\ref{VC:n20f:checks}.
The incoming ranges to test, after clearing \(\ell\), are
\[
 \begin{gathered}
 4\tau+4I_*-6a>300\varepsilon,\quad
 T_0-2a-\beta+2I_*>.0028,\quad .90<\bar n<.93,\\
 V-4(\bar G-I_*+4\varepsilon)>
 \begin{cases}.98,&a\le a_1,\\ .84,&a\ge a_1,\end{cases}\\
 V-1+.2120-2(\bar G-I_*+4\varepsilon)>.061\qquad(a\ge a_1).
 \end{gathered}
\]
Test \(f,.020-f,f_t',.62\Delta a-f_t'\) on each positive piece.
For \(F_a(d_0)\) split at .02690 and at the endpoints in
\eqref{qr21:Fblocks}, and multiply by \(1-2d_0\).
On each interval beginning at or after .03316, test
\(.524\Delta a-f_t'>0\). For the derivative terms use
\eqref{qr21:Framp}. In the integral comparisons for a completed
step use \(h_1=\min(c_{\max},a_+-a_{\rm left})\).
For the available length after a step beginning at or above \(a_1\)
test
\[
 \begin{cases}
 (3+m_0)c_{\max}+\varepsilon<.07825
 <2(\tau+\bar G)-a_++ .0028-6\varepsilon,& a_{\rm left}<.03597,\\
 (3+m_0)(a_+-a_{\rm left})+\varepsilon<.072,&a_{\rm left}\ge.03597.
 \end{cases}
\]
On the intervals with \(a_F\le a\le a_+\)
test \(A_a(f)>0\) after multiplication by \(\ell\) at \(d=f\)
and \(A'_a(d)<-.89\) after multiplication by \(\ell^2\).
Only on the interval ending at .0284 test \(\ell F_a(f)\).
For the terminal value \(a=a_*\) use \(F_a(d_0)\) on
the last interval of \eqref{qr21:Fblocks}, where
\(d_0=f(a)-.000390\) as above. For \(\mathcal L\) use \(d=0\) up to .03067
and on the interval ending at .0284. On the remaining intervals
use \(\mathcal L(a,.01936)\) and the two tests for
\(\mathcal L_1\) in \eqref{qr21:Finterpolation}. For the early return check
\[
 \begin{gathered}
 Z_*>.810,\quad .850<n<.931,\qquad
 n>H-s_l/2-w_l+4r+.00515+.025+\varepsilon,\\
 d\bar n_R+\kappa_d(C-I_R+5\varepsilon)+2\eta<\widehat w/2,\quad
 .367\kappa_d>\tfrac12-2\cdot.867d/\ell .
 \end{gathered}
\]
Use \eqref{VC:n20f:B}--\eqref{VC:n20f:psi}, \eqref{VC:n20f:base}--\eqref{VC:n20f:prem} for the
preliminary length bounds, multiplying by \(h_+\) in \(B_i\)
and by \(h_+-4d\) in \(\Psi_a\). In particular, check
\[
 \begin{gathered}
 B_a(J_{\rm p})>.70m,\qquad \Psi_a(d;W_*)>.70m,\\
 B_i(J_{\rm p})<
 \begin{cases}.90&\text{while increasing the divisor},\\
 .84&\text{during the return},\end{cases}\\
 B_i(J_*)+6\cdot.16d/h_+< Z_*-.000001
 \quad\text{while increasing the divisor}.
 \end{gathered}
\]
In the additional comparisons for \(d\le d_c\) use
\(B_i(J_*)<.80\). The parameters occurring affinely in
these tests are evaluated at the corners of their intervals. For
the increase of the auxiliary divisor include the two ends
of \(0\le\rho\le.00192\), with \(H=1-6\rho\).
Take \(0\le k\le.01534,\ 0\le v\le.00128\).

\textit{The four comparisons.}
Use \eqref{VC:n20f:inv}, \eqref{VC:n20f:gaps}, \eqref{VC:n20f:cleared}. Replace \(q\) by \(h\)
in \(Q_1\) and write \(Y=Y_1/Y_2\) with
\(Y_2=h_+-4d,h_+-6d,1\) for
\(\Psi_a(d;X),\Psi_b(d),.70m\), respectively. Test
\[
 \begin{aligned}
 &\ell(2R_0-h_+M),\qquad \ell(2R_0-A-Q_1-2dN),\\
 &\ell^2h_3Y_2(c_a-Y/2-r_f),\qquad
 \ell h_+h_3(c_f-B_i(J_{\rm p}))\quad(i=a,b),
 \end{aligned}
\]
where \(R_0=H-v-(n+Q)/2,\ h_3=1+3d\).
The first three differences are nondecreasing in \(Q\);
the last decreases. Substitute the two upper bounds separately
in the last difference. For the first three use the following
lower bounds. With \(X=W_*\) the comparison at \(.70m\)
follows from that at \(\Psi_a\).

\begin{itemize}

\item For the main incoming checks put \(d=u f(a)\), with \(a\) affine on the
displayed pieces. In the first polynomial interval split also at .016817 and
.0266. Use the bounds \eqref{qr21:Fqb} and \eqref{qr21:Fqa} separately. For
\eqref{qr21:Fqa} write \(k=k'+.2 C_f\), bound \(E\le1.124 k'\) by
\eqref{qr21:Fbalance}, and check both endpoints of \(0\le k'\le.01534\) as well
as \(C_f=0,\min(a-a_F,.007667)\). The expressions are affine in \(C_f,k',v,h,\rho\)
before inserting the endpoint for \(C_f\). The low terminal interval uses
\(a\in[.0284-\varepsilon,.0284]\) and \(C_f=0\). For the three
bounds \eqref{qr21:Fqb}, \eqref{qr21:Fqa}, \eqref{qr21:Fupper}
test the constant terms and slopes in \(v,h,\rho\) by subtraction
as in the proof of Lemma~\ref{VC:n20f:checks}. For \eqref{qr21:Fqb} and \eqref{qr21:Fupper}
do the same in \(k\).
\item For \eqref{qr21:Fqd} use \(d=u d_c\) with \(X=W_*\)
and test both endpoints of the interval in \(k\), keeping the tests
in \(v,h,\rho\) by subtraction.
Use the intervals \([.03067,a_1],[a_1,a_t],[a_t,a_+]\)
with the middle one divided into eight equal parts.
The same substitution and subdivision apply to the last
inequality of \eqref{qr21:Finterpolation}. For the two comparisons
involving \(\mathcal L_1\) at \(z=d_c,.01936\), multiply by
\(1-2z\). For the divided difference multiply by
\((1-2d)(1-2d_c)\).
\item For the return divide at
\[
 0,\; .004,\; .0065,\; .00725,\; .007356,\; .00762,\; .00770,\; .0087,\; .01115 .
\]
Test each closed interval, using the formula for \(d_R\) from
its interior. For the closure of \(\mathcal J\) repeat the tests
with both choices of \(d_R,\mu_R\). Check
\(C-I_R+\eta>.00000785\) on \(\mathcal J\), and
\(C-I_R+5\varepsilon<3(.000041)\) on \(\mathcal J_2\).
On each interval verify \(0<d_R<f_R\). Put \(d_K=.004\)
on the intervals interior to \(\mathcal K\), and \(d_K=d_R\)
elsewhere. Verify
\[
 \begin{aligned}
 2d_R(w_l-r-.000131-2\varepsilon)&>\Lambda_R,\\
 2d_K(s_J/2-w_h-2r-4(C-I_R)-12\varepsilon-6\eta)&>3\Lambda_R .
 \end{aligned}
\]
On the intervals interior to \(\mathcal K\) check also
\[
 \begin{aligned}
  .35(s_l/2-w_h-2r-.000722)&>.0205,\\
  2d_T\cdot.0205&>\Lambda_R,\\
  \widehat w-(C-I_R+5\varepsilon)/.362-1.862\cdot.004&>.0205 .
 \end{aligned}
\]
At \(d=d_R,f_R(r)\) test
\[
 \ell(s_*-6w_h-12C+12I_R)
      +24d(w_h-r-2\varepsilon-1.862d)>2100\varepsilon .
\]
In the preliminary calculations take \(d=u f_R(r)\) and the
corners of the ranges \(0\le E\le.001064,\ 0\le L\le.00054,\
0\le k_R\le.00283,\ 0\le v\le.000131\).
For the upper bounds on \(Q\) retain this range of \(d\).
For \(Q_s\) take
\[
 d=d_T+u(f_R-d_T),\qquad Q_0=s_*-6r+6C+.000015-3\sigma(r)-2d\bar n_R .
\]
Since the cleared differences \(P(Q)\) are affine in \(\ell Q\),
substitute \(\ell\bar n_R=2(H-J_b-dV)+\eta\) and use the polynomial
\[
 dP(Q_s)=dP(Q_0)-3\Lambda_R\{P(Q_0+1)-P(Q_0)\}.
\]
Where \(d_T>d_R\), take \(d=d_R+u(d_T-d_R)\). Test the
four inequalities involving \(Y,H_1,S_1\), the two bounds
involving \(\nu\), and
\[
 \begin{gathered}
 \bar n_R<.897,\quad .0027<d<d_+,\quad
 v_m<.000043,\quad E_m<.00036,\\
 .019+\varepsilon<c_f<.0205,\quad
 \Lambda_R-(d_+-d)b<2d\cdot.0205 .
 \end{gathered}
\]
Use the bounds for \(Y,H_1,S_1,\nu\) in terms of \(r,d\)
displayed before \eqref{qr21:Fresbounds}. For the first choice
in \eqref{qr21:Fresbounds} replace \(Q_0\) by
\(Q_0-(4+2d_+)b\) and \(\Lambda_R\) by \(\Lambda_R-d_+b\) in
the formula for \(dP(Q_s)\). For the second choice use \(P\)
directly.
For these upper and lower comparisons test both endpoints of
the \(E\) interval, checking the slopes in \(v,h,L,k_R\)
by subtraction as in the proof of Lemma~\ref{VC:n20f:checks}.

\item For \(Q_d\) take \(r\le.007356\) and \(d=u d_R\).
Use the vertices of the triangle \(E,L\ge0\),
\[
 .367E+.724L\le C-I_R+5\varepsilon .
\]
On \(\mathcal J_1\) with \(\mu_R=0\) use instead the vertices
of the triangle \(E,L\ge0,\ E+L\le.000023\).
Check the slopes in \(v,h,k_R\)
as above. On the four intervals beginning at or above .007356
check
\[
 2(H-J_b)-V+\eta
 <(1-2d_R)\min\{.060,.896-V\},
\]
as well as \(g_0>.002,\ T_c>.000131,\ H/6-8U_1/3>U_2\), the
two comparisons involving \(p_2\), and \eqref{qr21:Ftail}
as polynomials in \(r\).
\end{itemize}

The cleared incoming comparisons exceed .000020. In the return
the corresponding minima exceed .00495 for the upper bounds,
.0000052 for \(Q_d\), .0000040 for \(dP(Q_s)\), .0000022 and
.000156 for the two cases of \eqref{qr21:Fresbounds}, and
.000026 for the nine incidence inequalities. The small-\(G_0\)
terminal check for \(F_a\) exceeds .00030 and the lower bound
for \(A_a(f)\) exceeds .000000037. The comparisons involving
\(\mathcal L_1\) and its difference quotient exceed .0000032.
The factors used to clear denominators in \eqref{VC:n20f:cleared} are positive and at most two. In particular the margins allow
the required multiples of \(\varepsilon\). All 197,023 coefficient or scalar
comparisons are strict.
\end{proof}

\section{The inverse moment with a varying square divisor}\label{qr21:inverse}

In this section we prove an inverse estimate on a second
range of lengths. Relative to Lemma~\ref{VC:n20:I}, we take
a smaller initial square divisor and allow larger values of
$s+4\gamma$. The argument has two parts. During the
designation of prime divisors we choose between removing one
and two prime sums. The choice in \eqref{qr21:IchooseY} increases
the lower bound for the accumulated deficits. In
\eqref{qr21:Icoarse} we first bound the sum of earlier deficits
and then insert this bound in the next designation. In
Lemma~\ref{qr21:Ifree} we move the factors beyond the second
power into the variable of summation. A second application on
returning the primes also moves the prescribed square divisor.
The resulting bounds depend on $Q$ alone among the lengths
$Q,q,q^\sharp$ of the higher powers.
For the common first components of
two tuples we use the weighted second moment of
Lemma~\ref{qr21:Icommon}. Lemma~\ref{qr21:Iorder} uses it to
choose the moment order. In this choice we retain both lower
bounds for the number of first components in each tuple. For the shorter inverse sums, at each
return we can now choose either a single prime or a complementary
divisor. In the first operation a change in the outer exponent
accounts for the actual number of auxiliary ideals. In the second
we use the excess in \eqref{qr21:Iinner} to control the lengths of
all the complementary divisors used in the returns.
\begin{lemma}[Inverse moment]\leavevmode\label{qr21:I}
\resultmark{Lemma}{Inverse moment}
Assume the results listed in~\ref{hyp:v4}. Let
$K\supset\mu_{12}$ and use the exterior ideals, prescribed
generators, unit sectors and orientation of Section~\ref{v4shift:setup}, Section~\ref{v4tra:section} and Lemma~\ref{lem:inverse20}, with varying factor $\overline{\chi_a[u]}$
throughout, extended by zero on nonunits. The fixed unitary Hecke
characters may differ or repeat. Each is unramified outside $S_K$
and nontrivial on the connected norm-one component. For the
inverse character $\Phi$ assume that
$\Phi\bar\Lambda\overline{G_{\rm fin}}$ has nonzero angular weight
at some complex place. In each sum the scale, smooth test on a
fixed compact annulus and omitted primes are common to all $u$,
with the product of the omitted primes of polynomial norm.
The constants and lengths satisfy
\begin{equation}\label{qr21:Irange}
\begin{gathered}
 \Xi_I=.2328567,\qquad \Gamma_I=.00164745,\qquad a_I=.00865,\\
 s\ge .213,\qquad .001\le\gamma\le\Gamma_I,\qquad
 s+4\gamma\le\Xi_I,\\
 D_0=1-s,\qquad G_0=s/4-11/204+\gamma,\qquad
 z_c=1.5s-2G_0-.00000001 .
\end{gathered}
\end{equation}
Fix $0<x\le X=10^{-10}$. Take multiples $z_0,a_0$ of $x$ with
$|z_0-z_c|\le2x$, $0\le a_0\le a_I$, and put
$z_{\rm in}=z_0-2a_0=n_0x$. For a central inverse sum $I$ of
length $D_0$ and central prime sums $Q_j$ of length $x$ we have
\begin{equation}\label{qr21:Igoal}
 \sum_{0<q_u\le U}\left|I(u)\prod_{j=1}^{n_0} Q_j(u)\right|^2
 \le U^{3/4+D_0/4+z_{\rm in}/2-G_0+o(1)} .
\end{equation}
The lengths may tend to the indicated values with $n_0$ fixed,
and the seminorms of each fixed order may be $U^{o(1)}$. With
any fixed positive addition to the exponent the bound holds in
a neighborhood of the limiting lengths, for test functions with
derivatives bounded by one through some finite order.
\end{lemma}

\subsection{Two operations on square divisors}

To prove \eqref{qr21:Igoal} we shall use the following variant of
\eqref{v4tra:norms}, \eqref{v4tra:one}. For an auxiliary squarefree ideal $p$ of
length $w$ at height $H\ge 2w$, let $E(p)$ be the sum of squares
in \eqref{v4tra:norms}, with argument $up^2$, $q_u\le U^{H-2w+o(1)}$,
one inverse sum of length $D$ and prime sums of total length $z$.
We can restrict to a set of pairs $(u,p)$. Put
\begin{equation}\label{qr21:Inorm}
\begin{aligned}
 \mathcal R_\theta&=U^{-\theta w}
        \left(\sum_p E(p)^\kappa\right)^{1/\kappa},
 &\kappa&=1/(1+\theta),\qquad 0\le\theta\le1,\\
 S&=H-D,\qquad T=S/2-w,\qquad B=z-T,
 &P&=H-w+B/2 .
\end{aligned}
\end{equation}
Thus $\mathcal R_1=\mathcal M_1$ and $\mathcal R_0=\mathcal M_2$.
If the set of $p$ occurring has cardinality $U^{w-L+o(1)}$, then
$L\ge0$ and H\"older gives
\begin{equation}\label{qr21:Iholder}
 \mathcal R_1\al U^{-(1-\theta)L}\mathcal R_\theta,\qquad
 \mathcal R_\theta\al U^{-\theta L}\mathcal M_2 .
\end{equation}
Here and below $\al$ allows a factor $U^{o(1)}$. All lengths and
exponents are limiting logarithms to base $U$.

Suppose \eqref{qr21:Igoal} fails. At the start $H=1$, $w=0$, $p=1$,
$D=D_0$, $z=z_{\rm in}$ and $G=G_0$. Along a subsequence the
exponent of $\mathcal R_1$ strictly exceeds $P-G$. We maintain
such a strict inequality for the indicated $\mathcal R_\theta$.
At a supremum retain at least half the current excess. For fixed $x$
there are boundedly many operations, as proved below. Fix bounds for
their numbers, for the powers of the prime sums and for the moment
orders before letting $U$ tend to infinity. At each selection take
subsequences for the limiting exponents and choices from the finite
lists. In particular an order chosen from a limiting exponent is
fixed on the subsequence to which its estimate is applied. We use
Lemma~\ref{lem:two20} and Section~\ref{v4tra:section} for the common tests, including
the case of distinct fixed characters. Use the actual dyadic
scales in the transformations. At equality in a length condition
of \eqref{v4shift:product} first enlarge the free length and the upper
bound for the prime lengths by arbitrarily small fixed amounts
and then let these amounts tend to zero, as in Section~\ref{v4tra:section}.
A factor reduced to a unit may be represented by a unit mass.
A nonzero integral index of strictly negative limiting length
gives an empty sum.

\begin{lemma}[Returning a divisor, cf.\ Lemma~\ref{VC:n20i:operations}]\leavevmode\label{qr21:Ioperations}
\resultmark{Lemma}{Returning a divisor}
For $p=p_0 f$ with one prescribed decomposition per $p$ and $f$ of
length $c$, \eqref{v4tra:one} holds for $\mathcal R_\theta$. The
two origin exponents are at most $H-w$ and $D+z+w+3c$. The
remaining term has exterior exponent $4c$, height $H-6c$, and
auxiliary ideal $p_0$ of length $w-c$, with $D'\le D$, $z'\le z$.

There is a second form. On a set of pairs write, on ideals,
\[
 up^2=u_*b^6,\qquad u_*=\prod_{i=1}^5u_i^i,\qquad
 p'=p/(p,b),\quad f=(u_2u_3u_4u_5)/p' ,
\]
where the $u_i$ are squarefree and pairwise coprime. Write $v,y,c$
for the lengths of $b,(p,b),f$, respectively, and $h=c+v$.
Assume $m=H-6v-2(w-y)-2c\ge0$. From a strict lower exponent
$P-G$ for $\mathcal R_\theta$ one obtains a strict lower exponent
\begin{equation}\label{qr21:Iinner}
                   P-G-(1+\theta)v+\theta y
\end{equation}
at some fixed $b$, with outer ideal $p'$ and joint inner sum
over $u',f$ where $u_*=u'(p'f)^2$. The two origin exponents
there are at most
\begin{equation}\label{qr21:Icomporig}
 H-6v-(w-y)-c,\qquad D+z+w-y+4c .
\end{equation}
If both are excluded, the remaining term has exterior exponent
$4c$, height $H-6h$, outer ideal $p'$ of length $w-y$, and
$D'\le D$, $z'\le z$. The set of $p'$ can be restricted to the
projection of the original pairs at this $b$.
\end{lemma}

\begin{proof}
For the first form use
\[
 \sum_f E(p_0f)^\kappa\al
 U^{(1-\kappa)c}\left(\sum_f E(p_0f)\right)^\kappa
\]
at each $p_0$. After taking the outer power, $U^{\theta c}$
changes the normalization to $U^{-\theta(w-c)}$.
For the second form, $(p')^2\mid u_*$, so $p'$ divides
$u_2u_3u_4u_5$. Partition the positive inner sum by $b$.
The inequality $(\sum_b E_b)^\kappa\le\sum_b E_b^\kappa$
and the bound $U^{v+o(1)}$ for the number of $b$ give the
subtraction $v/\kappa$ in \eqref{qr21:Iinner}. With $b$ fixed,
the possibilities for $p$ over $p'$ have divisor multiplicity,
since $(p,b)\mid b$. For fixed $b,p,u_*$ the ideal $u$ is
determined. Fix the unit sector and retain the extra omitted
primes at $b$. We may therefore enlarge at each $p'$ to the joint
positive sum over $u',f$ with $q_{u'}\le U^{m+o(1)}$.
Rewriting the normalization at $w-y$ gives the term $\theta y$.

In both forms apply the inner transformation in
Lemma~\ref{v4tra:oneblock} before summing over the remaining
ideal, say $p'$. For free length $m$ the origin bounds are $m+c$
and $D+z+4c$. For the nonzero frequencies the change from the
frequency $a'$ to $a'f^4$ has divisor multiplicity, with the
symbol of $(p')^2$ still present including all its zeros.
By \eqref{v4tra:origin}--\eqref{v4tra:outside} the free length becomes $m-4c$
and the exterior exponent is $4c$. Summing either origin with
the outer normalization adds at most the length of $p'$. This
gives the asserted bounds, also for $c=0$ in the limiting sense.

Separate shortened scales and common Fourier modes before the
outer sum, as in Section~\ref{v4tra:section}. For the two resulting
products use
\[
 \sum_{p'}(E'_1(p')E'_2(p'))^{\kappa/2}
 \le\prod_{i=1}^2\left(\sum_{p'} E'_i(p')^\kappa\right)^{1/2}.
\]
For divisor sums use the triangle inequality in the inner Hilbert
norm followed by Minkowski in the outer exponent $2\kappa\ge1$
on square roots. The Fourier majorants have arbitrarily high fixed
decay, hence summable $\kappa$-powers. Thus common tests can be
selected after summing over $p'$. No further summation over $f$
is needed.
\end{proof}

\subsection{Reduced ideals and their higher powers}

The lower bound for $\mathcal M_2$ in \eqref{qr21:Iholder} records
the number of auxiliary ideals even when the moment undergoing
transformation is $\mathcal R_\theta$. We compare it with a
moment at fixed higher powers and with the partial return in
Lemma~\ref{v4sqa:partial}.

\paragraph{Choice of the set of pairs.}
At each selection $p$ is a product of $w/x$ distinct primes
of limiting length $x$, with $p=1$ for $w=0$. At least one
prime sum remains. The auxiliary divisor $f$ in the inner sum
need only be squarefree. Set $\nu_6=.075$ during the
designation of primes and $\nu_6=1/12$ on their return.
At each use we shall have
\begin{equation}\label{qr21:Iselection}
\begin{gathered}
 .78<H\le1,\qquad 0<S<.25H,\qquad B>0,\qquad
 w/2+G<(5\nu_6-1/4)S,\qquad D+z<2,\\
 H/4+.71(D+z)<P-G .
\end{gathered}
\end{equation}
Use Proposition~\ref{prop:v4prelim} for all finite twists of each
character, hence Lemmas~\ref{v4shift:buffer}, \ref{v4shift:twists} and \ref{v4shift:products}.
The exceptional union has exponent at most $H/4+.71(D+z)$
in $\mathcal M_2$ by the argument for \eqref{v4tra:exception}, with
$.71=2(171/200)-1$. Discard it and terms having a factor
of modulus below $U^{-10}$ by \eqref{qr21:Iholder}.
Off this union each squared prime sum has limiting exponent
at most $x/2$. As in \eqref{v4mix:exclude}, first fix
$\eta>0$ and then a sufficiently small positive height exponent
depending on $\eta$. Let the errors tend to zero in this order.
Remove the primes pointwise before applying
\eqref{v4shift:inverse} at fixed sixth root with its omitted primes.
Summing over the roots of length $v$ excludes $v\ge\nu_6S$ by
\[
 \max\{H-5v,(H+5D)/6\}+z/2
 \le H-5\nu_6 S+z/2<P-G .
\]

After fixing common tests, partition by size dyads for the sums,
the sector, the lengths of $b,(p,b),f$ of Lemma~\ref{qr21:Ioperations}
and the lengths of all $u_i$. Group the distinct tuples
$(u_2,u_3,u_4,u_5)$ by the number of distinct $u_1$ over each tuple.
Only now select a class retaining the strict lower exponent of
$\mathcal R_\theta$, using subadditivity of the $\kappa$-power
and the $U^{o(1)}$ classes. Count the $p$ on this class, writing
$w-L$ for their count exponent. The exponent of $\mathcal M_2$
here strictly exceeds $P-G+\theta L$.

Let $g$ be the count exponent of tuples and $R$ that of the number
of first components per tuple. Thus $j=g+R$ counts distinct $u_*$
in the exponent. Write $Q,q,q^\sharp$ for the lengths of
$u_2u_3u_4u_5,u_3u_4u_5,u_3u_4^2u_5^3$ and put
\[
 A=H-6v-2Q-q^\sharp,\qquad M=A-(Q+q)/2,\qquad c=Q-w+y .
\]
We use $A$ as an upper bound on the length of $u_1$.
Let $d$ be the least deficit per unit length from $x/2$ in the
squared prime exponents, truncated above at $1/2$. Thus each such
exponent is at most $(.5-d)x$, with equality for a common prime
sum if $d<1/2$. The calculation of \eqref{eq:invclassQRH} gives
\begin{equation}\label{qr21:Ipoint}
\begin{gathered}
 0\le y\le v<\nu_6 S,\qquad Q\ge w-v,\qquad
 g\ge w-L-v,\qquad R\le A,\\
 j\ge H/2+S/4-w/2-G+\theta L-v+dz .
\end{gathered}
\end{equation}
Indeed the tuple and $b$ determine $p$ up to divisors. For fixed
$b$ and $u_*$ there is again only divisor multiplicity. Use
$D/2$ and $(.5-d)z$ for the pointwise squared exponents on this
class. Neither this count nor the sixth-root exclusion uses $6w\le S$.

\begin{lemma}[Fixed higher powers, cf.\ Lemma~\ref{VC:n20i:tuple}]\leavevmode\label{qr21:Ituple}
\resultmark{Lemma}{Fixed higher powers}
On this class we have
\begin{equation}\label{qr21:Ifixed}
\begin{aligned}
 D>M\quad&\Longrightarrow\quad
 g\ge 7S/12-w/2-G+\theta L+dz-Q/12-q/4,\\
 D\le M\quad&\Longrightarrow\quad
 g\ge 11Q/8+7v/2-w/2+\theta L-G+d(B+w/4)-2x .
\end{aligned}
\end{equation}
In particular, if $D\le M$ and $g\le Q/2+Nd$, then
\begin{equation}\label{qr21:Ishort}
 \frac78(Q+4v)\le w/2+G+Nd+2x,\qquad
 c+3v\le\frac87(G+Nd+2x)-3w/7 .
\end{equation}
\end{lemma}

\begin{proof}
At a fixed sixth root and tuple the shift in \eqref{v4shift:cost} is
$(Q+q)/2$. Use \eqref{eq:invtupleQRH} as in the argument from
\eqref{VQ:pushi:group} to \eqref{VQ:pushi:short}.
For $D>M$ remove the prime sums pointwise and apply
\eqref{v4shift:inverse}, obtaining
\[
 P-G+\theta L\le v+g+A/6+5(D+(Q+q)/2)/6+(.5-d)z .
\]
Use $q^\sharp\ge q$. For $D\le M$ put
$f_1=(M-D)/2\le S/2-5w/4$, by $Q\ge w-v$. Thus
$z-f_1\ge B+w/4>0$. Retain prime length
$x\lfloor f_1/x\rfloor$ after pointwise removal.
Since $D+f_1\le M$, \eqref{v4shift:product} gives
\[
 P-G+\theta L
 \le v+g+A-M/4+D/4+z/2-d(B+w/4)+2x
\]
including $3x/2$ for the positive part and $x/2$ for rounding.
This gives \eqref{qr21:Ifixed}. Use $c+3v\le Q+4v-w$ for
\eqref{qr21:Ishort}.
\end{proof}

\begin{lemma}[The complementary divisor]\leavevmode\label{qr21:Icomp}
\resultmark{Lemma}{The complementary divisor}
Suppose $0\le\theta\le1$, $d\le.0204$, $S\ge6(w-\omega)$ with
$\omega\ge0$. Let $\zeta=1$, allowing also $\zeta=1-2d$
when $d\le.0200$. Take $1.28\le\alpha\le11/8$ with
$(1+2d-3\zeta/11)\alpha\ge1$ and put
\[
 \beta=3/22,\quad
 \mathcal G=G+\beta\omega,\quad
 \lambda=\mathcal G-dB-\theta L+10x,\quad W_\alpha=w-2v+2\alpha\lambda .
\]
Assume $\lambda\ge6x$, $H'=H-6v>.76$, $0<S'=S-6v\le.30H'$ and
\begin{equation}\label{qr21:Iblocks}
 \max\{8c+2x,\ 6c+2W_\alpha,\ 3.5c+2.5W_\alpha+2x\}<S' .
\end{equation}
Then
\begin{equation}\label{qr21:Icomptest}
 \begin{gathered}
 Q\le W_\alpha,\\
 g\le Q/2+Nd\quad\Longrightarrow\quad w/2\le\alpha(\mathcal G+10x)+(N-\alpha B)d+(1-\alpha\theta)L .
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
We vary $\alpha$ in Lemma~\ref{VC:n20i:comp}. The argument
uses \eqref{VQ:pushi:partialbound}, \eqref{VQ:pushi:label} and \eqref{v4sqa:return}.
If $Q>W_\alpha$, start with $f$ of length $c$ and take $Y=c$
if $c\ge W_\alpha$. Otherwise append primes of $p/(p,b)$ to
obtain $W_\alpha-x\le Y\le W_\alpha$, possible by $Q>W_\alpha$.
The square of the resulting ideal divides $u_*$. At fixed $b$
the original pairs over $u_*$ have divisor multiplicity. Now
\[
 6c\le S'-2Y,\quad 3.5c\le S'-2.5Y-2x,\quad
 z-(S'/2-Y)=B+3v+Y-w>B .
\]
For $Y=c$ one has $6Y<S'$. Otherwise
$6Y-S'\le 6\omega-6v+12\alpha\lambda$. Thus
$\zeta(6Y-S')_+/44\le\beta\omega+3\zeta\alpha\lambda/11$.
Apply \eqref{v4sqa:return} for $\zeta=1$ and \eqref{VQ:pushi:partialbound}
for $\zeta=1-2d$, with the additional omitted primes at $b$,
removing the excess before enlarging the positive sum. Including
the choices of $b$ gives
\[
 P-G+\theta L\le
 P-3.5v-(Y-w)/2-d(B+3v+Y-w)+\beta\omega+3\zeta\alpha\lambda/11+4x .
\]
Hence
\[
 \lambda-10x\ge(2.5+d)v+(1+2d-3\zeta/11)\alpha\lambda-(4.5+d)x
 >\lambda-10x ,
\]
a contradiction. The remaining assertion follows from
$w-L-v\le g\le Q/2+Nd$ and $Q\le W_\alpha$.
\end{proof}

\begin{lemma}[Moving a square divisor]\leavevmode\label{qr21:Ifree}
\resultmark{Lemma}{Moving a square divisor}
Suppose $D>M$. For each $a\in\{0,w-y\}$ at least one of the
following inequalities holds,
\begin{equation}\label{qr21:Inewlong}
\begin{aligned}
 g&\ge 2(Q-a)+5v-S/4-w/2-G+\theta L+dz,\\
 g&\ge 7S/12-w/2-G+\theta L+dz-(Q-a)/12 .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Set $p_a=1$ for $a=0$, and $p_a=p'=p/(p,b)$ for $a=w-y$.
By Lemma~\ref{qr21:Ioperations}, $p_a\mid u_2u_3u_4u_5$.
Write
\[
\begin{aligned}
 W'&=(u_2u_3u_4u_5/p_a)^2,\
 n&=u_1u_3u_4^2u_5^3p_a^2,\
 up^2&=nW'b^6,\
 m&=A+q^\sharp+2a=H-6v-2(Q-a).
\end{aligned}
\]
Here $m$ bounds the length of $n$. For fixed $b$ there are
at most $U^{g+o(1)}$ possible $W'$, since each original tuple
permits only divisor-many $p_a$. For fixed $b,W',n$ the ideal
$up^2$ is determined. Hence the number of pairs $(u,p)$ is
$U^{o(1)}$ by the divisor bound and the prescribed sector.

Remove the prime sums pointwise at squared exponent $(.5-d)z$.
At fixed $b,W'$ the remaining inverse sum has variable $n$ and
multiplier $W'$, with common scale, test and sector twist.
Keep the fixed omissions and all primes at $b$, including
those dividing $nW'$. The multiplier $W'$ is the square of
a squarefree ideal. In Section~\ref{v4shift:setup}, \eqref{v4shift:cost}--\eqref{v4shift:inverse} the
variable may have primes in common with the multiplier. In
particular the zeros of the symbol at primes of $nW'$ are
retained. The shift in that estimate is $Q'_1=(Q-a)/2$.
Enlarge the positive sum over $n$ to all elements of length
at most $m$. It follows that
\begin{equation}\label{qr21:Ifreeestimate}
 P-G+\theta L\le v+g+(.5-d)z+
       \max\{m,(m+5(D+Q'_1))/6\}.
\end{equation}
Inserting $P-z/2=H-S/4-w/2$ and $D=H-S$ gives
\eqref{qr21:Inewlong}.
\end{proof}

\begin{corollary}\leavevmode\label{qr21:Ishift}
\resultmark{Corollary}{The shift of the inverse moment}
Suppose $D>M$, $0\le d\le d_\circ$ and
\[
 7S/12-w/2-G\ge C_1,\qquad z\ge Z,\qquad
 g\le Q/2+Nd,\qquad N>Z.
\]
Set $E_0=C_1+(Z-N)d_\circ$. Then
\begin{align}
 .96E_0>w/2+G+Nd_\circ
 &\implies g\ge C_1+Zd-Q/12,\label{qr21:Ifirstshift}\\
 1.5E_0>1.9w+G+Nd_\circ
 &\implies g\ge C_1+Zd-(Q-w+y)/12\label{qr21:Isecondshift}
\end{align}
where the second implication assumes also the hypothesis of
the first.
\end{corollary}
\begin{proof}
By \eqref{qr21:Ifixed} and $q\le Q$,
\[
 5Q/6\ge7Q/12+q/4\ge E_0 .
\]
Take the first bound in \eqref{qr21:Inewlong} for $a=0$
and the first bound in \eqref{qr21:Ifixed} with respective
weights $7/10$ and $3/10$. They imply
\[
 g\ge 11Q/8-3q/40-w/2-G\ge1.3Q-w/2-G .
\]
This gives $.96E_0\le .8Q\le w/2+G+Nd_\circ$.
Thus under the hypothesis of \eqref{qr21:Ifirstshift}
the second bound in \eqref{qr21:Inewlong} holds for $a=0$,
giving \eqref{qr21:Ifirstshift} and $7Q/12\ge E_0$.
Next take the first bound in \eqref{qr21:Inewlong}
for $a=w-y$ and its second bound for $a=0$, with the same
weights. They imply
\[
 g\ge11Q/8-1.9w-G,\qquad
 1.5E_0\le7Q/8\le1.9w+G+Nd_\circ.
\]
This proves \eqref{qr21:Isecondshift}.
\end{proof}

\subsection{The order of the moment for a long inverse sum}

Corollary~\ref{qr21:Ishift} allows us to use $(Q+v)/2$ alone
as the variable in the choice of the moment order. We first
give a weighted estimate for the incidence relation in
Lemma~\ref{VQ:pushi:count} and then give the required inequalities
in Lemma~\ref{qr21:Iorder}.

\paragraph{The incident pairs.}
We strengthen Lemma~\ref{VQ:pushi:count} by estimating the second moment of
the number of common neighbors. Assume
\[
 g>.00164,\qquad R\ge g,\qquad 0<x\le10^{-10},\qquad
 0\le d\le d_\circ\le.0204.
\]
Put
\[
 \gamma_0=2d_\circ+.000001,\qquad
 \rho_\circ=\frac{1-\gamma_0}{2}=.4999995-d_\circ.
\]
For any $0\le\rho\le\rho_\circ$, every fixed positive multiple $n$
of $x$ and integer $k\ge1$, we have
\begin{equation}\label{qr21:Iincidence}
\begin{gathered}
 j+(.5-d)n\le
 \max\{n,\ A+Q+g,\ n/2+2g,\ n/2+R+h_k-\rho g/k\},\\
 h_k=\max\{g/2+(A-R)/k,\ g+(A/2-R)/k\}.
\end{gathered}
\end{equation}

Choose one representative of each reduced ideal. Before taking
powers restore only the primes omitted at the current sixth root,
leaving every fixed omission and every zero of the reduced symbol
in place. By Lemma~\ref{v4op:columns} the error in that prime sum is
$O_x(U^{-x/2+o(1)})$, of relative order
$O_x(U^{-(3/4-d/2)x+o(1)})$.
With $c=u_1$, $\mathbf r=(u_2,\ldots,u_5)$ write the power of
length $n$ as in the proof of Lemma~\ref{VQ:pushi:count},
\[
 P_n(c,\mathbf r)=\sum_a\lambda_n(a)\vartheta_c(a)\xi_{\mathbf r}(a),
 \qquad
 \xi_{\mathbf r}(a)=\prod_{i=2}^5\vartheta_{u_i}(a)^i .
\]
Here $\vartheta_c(a)$ is the sextic residue symbol, up to a common
conjugation. The coefficients are common, supported on an annulus
of length $n$, and $|\lambda_n(a)|\al U^{-n/2}$ by the divisor
bound. On each incident pair $(c,\mathbf r)$ the squared modulus
is at least $U^{(.5-d)n-o(1)}$.

Let $\mathcal S(c)$ be the set of tuples incident to $c$ and
$\mathcal C(\mathbf r)$ the set of first components incident to
$\mathbf r$. Write $\mathcal C$ and $\mathcal S$ for the two
projections of the incidence relation. We have
\[
 |\mathcal S|\al U^g,\qquad
 |\mathcal C(\mathbf r)|\al U^R,\qquad
 \sum_{\mathbf r\in\mathcal S}|\mathcal C(\mathbf r)|=U^{j+o(1)},
 \qquad j=g+R .
\]

\begin{lemma}[Common neighbors]\leavevmode\label{qr21:Icommon}
\resultmark{Lemma}{Common neighbors}
For $M(c,c')=|\mathcal S(c)\cap\mathcal S(c')|$ we have
\begin{equation}\label{qr21:Ipairsquare}
 \sum_{c,c'\in\mathcal C}M(c,c')^2
       \al U^{2R+g+2dg+x}\al U^{j+R+\gamma_0g}.
\end{equation}
\end{lemma}
\begin{proof}
Interchanging the two pairs of variables gives
\[
 \sum_{c,c'\in\mathcal C}M(c,c')^2
 =
 \sum_{\mathbf r,\mathbf r'\in\mathcal S}
       |\mathcal C(\mathbf r)\cap\mathcal C(\mathbf r')|^2 .
\]
For fixed $\mathbf r$ write
\[
 w(\mathbf r')=|\mathcal C(\mathbf r)\cap\mathcal C(\mathbf r')|,
 \qquad W=\sum_{\mathbf r'\in\mathcal S}w(\mathbf r')^2,
 \qquad n_0=x\lfloor g/x\rfloor .
\]
By positivity and the lower bound on incident pairs,
\begin{equation}\label{qr21:Iweighted}
 U^{(.5-d)n_0-o(1)}W\le
 \sum_{c\in\mathcal C(\mathbf r),\,\mathbf r'\in\mathcal S}
   w(\mathbf r')|P_{n_0}(c,\mathbf r')|^2 .
\end{equation}
On the entire product use the symbols with all their zeros,
including where the first component and a tuple coordinate
have a common prime.

For the right side use the argument of \eqref{VQ:pushi:rectangle}.
Expand in $a,b$, apply the bound on $\lambda_{n_0}$ and use
Cauchy--Schwarz in $a,b$ with a common nonnegative smooth
majorant of the annulus in each variable. The two kernels are
\[
 K_1=\sum_{c\in\mathcal C(\mathbf r)}
          \vartheta_c(a)\overline{\vartheta_c(b)},\qquad
 K_2=\sum_{\mathbf r'\in\mathcal S}w(\mathbf r')
          \xi_{\mathbf r'}(a)\overline{\xi_{\mathbf r'}(b)} .
\]
With the indicated majorants, \eqref{v4op:finite} gives
\[
 \begin{aligned}
 \sum |K_1|^2
 &\al U^{2n_0+R}+U^{n_0+2R}\al U^{n_0+2R},\\
 \sum |K_2|^2
 &\al U^{2n_0}W+U^{n_0}\Big(\sum_{\mathbf r'}w(\mathbf r')\Big)^2
   \al U^{n_0+g}W .
 \end{aligned}
\]
Indeed $0<n_0\le g\le R$. Distinct first components have
nonprincipal quotient, as do distinct tuples by the distinct
exponents $0,2,3,4,5$ modulo six. Common prime factors at
which the quotient is trivial remain excluded.

Consequently \eqref{qr21:Iweighted} gives
\[
 U^{(.5-d)n_0}W\al U^{-n_0} U^{n_0+R+g/2}W^{1/2},
 \qquad
 W\al U^{2R+g-(1-2d)n_0}\al U^{2R+2dg+x}.
\]
Summing over $\mathbf r$ proves \eqref{qr21:Ipairsquare} since
$x<.000001g$.
\end{proof}

\paragraph{Application to the dual sum.}
Use the flat vector and the joint dyads of
the proof of Lemma~\ref{VQ:pushi:count}. We give the change in
the argument for \eqref{VQ:pushi:outer}--\eqref{VQ:pushi:trace}. At fixed outer divisors
$b_0=((d_{ij}),\delta,l)$ in the first square, let
$M_{b_0}(a_1,\widetilde a_1)$ be the number of common first-side
tuples for this pair of distinct first coordinates. The equal
coordinates have exponent at most $A+Q+g-\theta_2$ as in
the proof of Lemma~\ref{VQ:pushi:count}, where $g-\theta_2$ bounds the count exponent of the
opposite tuples.

The divisor enumeration of \eqref{VQ:pushi:outer} and
Lemma~\ref{qr21:Icommon} give
\[
 \sum M_{b_0}\al U^{j+R},\qquad
 \sum M_{b_0}^2\al U^{j+R+\gamma_0g},
\]
summing also over $b_0$. Indeed the original first component is
$la_1\prod_jd_{1j}$ and each original tuple coordinate is
$c_i\prod_jd_{ij}$ for $i>1$. At fixed $b_0$ these maps are
injective. In the second moment, the original two components
and two common tuples determine all four incidences. Even one
of these incidences allows only divisor-many choices of $b_0$,
since $d_{ij}\mid u_i$, $l\mid u_1$ and
$\delta\mid\prod_i d_{ii}$.

Put $p_k=2k/(2k-1)$ and take norms jointly over these indices.
By interpolation,
\[
 \|M_{b_0}\|_{p_k}
 \le\|M_{b_0}\|_1^{1-1/k}\|M_{b_0}\|_2^{1/k}
 \al U^{(j+R)(1-1/(2k))+\gamma_0g/(2k)} .
\]
The kernel $T_{b_0}(a_1,\widetilde a_1)$ of \eqref{VQ:pushi:trace}
is independent of the common tuple. By that estimate and
\eqref{VQ:pushi:outer}, with $A_1=A'-D_1-L_0$,
\[
 \sum|T_{b_0}|^{2k}\al U^{\theta_1+D_1+L_0}
  \big(U^{2A_1+k(g-\theta_2)}+U^{A_1+2k(g-\theta_2)}\big) .
\]
Apply H\"older to $U^{-j+n/2}\sum M_{b_0}|T_{b_0}|$.
As $j=g+R$, the resulting exponent in the first square is
at most
\[
 n/2+R+h_k-\rho_\circ g/k+(\theta_1-\theta_2)/(2k) .
\]
The opposite correction cancels in the geometric mean at the
same dyad, including when the maxima occur in different terms.
Restoring the original diagonal of exponent $n$ gives
\eqref{qr21:Iincidence}, even without the term $n/2+2g$.

\begin{lemma}[Choice of the moment order]\leavevmode\label{qr21:Iorder}
\resultmark{Lemma}{Choice of the moment order}
Suppose $D>M$, $0\le d\le d_\circ\le.0204$, $d_\circ>0$ and
\begin{equation}\label{qr21:Igroup}
\begin{gathered}
 H_-\le H\le H_+,\qquad v\le V_0<J,\qquad
 z\ge Z>0,\qquad N>Z,\\
 g\ge g_0\ge0,\qquad C_1+Zd-(Q+v)/12\le g\le Q/2+Nd,\\
 j\ge H/2+J-v,\qquad R\ge H/2+J-v-Q/2 .
\end{gathered}
\end{equation}
Use $\rho=\rho_\circ=.4999995-d_\circ$. Put
\[
 M_0=H_+/2-J,\qquad E_0=C_1+(Z-N)d_\circ,\qquad
 u_0=6E_0/7,\qquad u_3=M_0/3 .
\]
On $[u_0,u_3]$ define
\begin{equation}\label{qr21:Ipiece}
\begin{aligned}
 g_*(u)&=\max\{g_0,C_1+Zd_\circ-u/6\},\\
 a(u)&=M_0-3u,\qquad b(u)=J+u,\\
 n_+(u)&=(M_0-u)/(.5-d_\circ)+.00000002,\qquad \mu(u)=d_\circ n_+(u),\\
 t_1(u)&=g_*(u)/2-\mu(u),\qquad
 \Delta_g(u)=(u-g_*(u))_+,\\
 L_1(u)&=a(u)-\rho g_*(u)-\Delta_g(u),\\
 R_1(u)&=b(u)+\rho(g_*(u)+\Delta_g(u)),\qquad
 V_1(u)=R_1(u)/\mu(u).
\end{aligned}
\end{equation}
Assume
\begin{equation}\label{qr21:Ihyp}
\begin{gathered}
 0<u_0<u_3<H_-/2-J,\qquad M_0<.5,\\
 \max\{g_0,C_1-u_3/6\}>.00164,\qquad
 H_+/2+J-V_0>(.5+d_\circ)n_+(u_0).
\end{gathered}
\end{equation}
Divide $[u_0,u_3]$ at those of the following points which are
interior to it,
\[
 u_2=6(C_1+Zd_\circ-g_0),\qquad
 u_\Delta=\max\{g_0,6(C_1+Zd_\circ)/7\}.
\]
At the endpoints of each piece require
\begin{equation}\label{qr21:Iends}
\begin{gathered}
 H_-/2+J-V_0-2M_0/3-Nd_\circ>\mu,\qquad n_+>(.5+\rho)Z,\\
 t_1>.00077,\quad b>2\mu,\quad
 (\lceil V_1\rceil-1)t_1>L_1 .
\end{gathered}
\end{equation}
Require also $(m-1)t_1>L_1$ at every $V_1=m\in\Z$ on the piece.
Then the hypotheses are incompatible.
\end{lemma}

\begin{proof}
Use \eqref{VQ:pushi:q}--\eqref{VQ:pushi:crossing} and \eqref{VC:n20i:group}--\eqref{VC:n20i:integer} with the following substitutions.
Write $u=(Q+v)/2$. By \eqref{qr21:Igroup},
\[
 H/2+J-v-u\le R\le A\le H-4v-4u,\qquad
 7u/6\ge C_1-(N-Z)d\ge E_0 .
\]
Thus $u_0\le u\le u_3$, and $g>.00164$ by \eqref{qr21:Ihyp}.
Since $R=j-g$, we have
\[
 R\ge H/2+J-v-u+\Delta,\qquad \Delta=(u-g)_+ .
\]
Consequently
\[
 A-R+\Delta\le a(u),\qquad R-A/2-\Delta\ge b(u),\qquad
 g\ge g_*(u)-Z(d_\circ-d).
\]
The only possible change of slope in $g_*$ is at $u_2$, and
$u=g_*(u)$ precisely at $u_\Delta$. Hence all the expressions
in \eqref{qr21:Iends} except the last comparison are affine
on each piece.
Choose a positive multiple $n$ of $x$ with
\[
 .00000001<n-\frac{H/2-J-u}{.5-d_\circ}<.00000002 .
\]
It exists by \eqref{qr21:Ihyp} and $x\le X$. Then $n<n_+(u)$ and
\[
 j>(.5+d)n,\qquad (.5-d)n>A+Q-R,\qquad R-g>nd .
\]
For the first comparison subtract $(.5+d_\circ)$ times the upper
endpoint for $n$ from $H/2+J-V_0$. Its minimum occurs at
$H=H_+$ and $u=u_0$. The second uses $A+Q-R\le H/2-J-u$.
For the third use $Q\le2M_0/3$ in \eqref{qr21:Igroup} and the first
inequality of \eqref{qr21:Iends}. These comparisons exclude the
first three alternatives in \eqref{qr21:Iincidence}.

On each piece $V_1>2$ increases strictly, since $\mu$ decreases
and $R_1'\ge1-\rho/6>0$ by
$g_*+\Delta_g=\max(g_*,u)$.
For endpoints denoted by
$-,+$ and an integer $m$ in the closed image, set
\[
 A_m=R_{1,+}-m\mu_+,\qquad B_m=m\mu_- - R_{1,-}.
\]
The comparison at $V_1=m$ is precisely
\begin{equation}\label{qr21:Iinteger}
 (m-1)(A_m t_{1,-}+B_m t_{1,+})>A_m L_{1,-}+B_m L_{1,+}.
\end{equation}
Indeed $A_m,B_m$ are nonnegative with positive sum and give
the interpolation weights. Between consecutive endpoints or
integer values, $\lceil V_1\rceil-1$ is constant on the interval
open at the left and closed at the right. Its value there is at
least the value at the left endpoint. Thus the last comparison
of \eqref{qr21:Iends} holds everywhere by affinity and $t_1>0$.
Consequently
\[
 k=\max\{2,\lfloor L_1/t_1\rfloor+1\},\qquad
 L_1/t_1<k<V_1,\qquad 2\le k\le667 ,
\]
using $L_1\le M_0<.5$. Put $\epsilon=d_\circ-d$. We have
\[
 g\ge g_*-Z\epsilon,\qquad
 nd\le\mu-n_+\epsilon,\qquad n_+>(.5+\rho)Z .
\]
Since $k\ge2$, the function
$v\mapsto(k/2+\rho)v+(u-v)_+$ is increasing, with slopes at
most $k/2+\rho$. Also $\rho g+\Delta\ge\rho\max(g,u)$.
It follows that
\[
 \begin{aligned}
 k(g/2-nd)+\rho g+\Delta
 &\ge kt_1+\rho g_*+\Delta_g>a\ge A-R+\Delta,\\
 \rho g-knd+\Delta
 &\ge\rho(g_*+\Delta_g)-k\mu>-b\ge A/2-R+\Delta .
 \end{aligned}
\]
This excludes both terms of $h_k$ in \eqref{qr21:Iincidence}.
\end{proof}

\subsection{Successive designations of primes}

We now apply Lemma~\ref{qr21:Iorder} while moving primes into
the auxiliary ideal. If the least prime deficit is small,
Lemma~\ref{qr21:Icomp} controls the length of a complementary
divisor. The second operation in Lemma~\ref{qr21:Ioperations}
then permits a new choice of the set of pairs at smaller height.

Put
\[
 \tau=.16666666,\qquad a_*=\tau s,\qquad
 b_*=s-2G_0-.000000011-2a_*,\qquad N_0=.933165 .
\]
At the four vertices
\[
 (.213,.001),\quad (.213,.00164745),\quad
 (.2262669,.00164745),\quad (.2288567,.001)
\]
of \eqref{qr21:Irange}, use both endpoint values $z_c\pm2X$.
Affine comparison yields
\begin{equation}\label{qr21:Ivertices}
\begin{gathered}
 .03549<a_*<.03815,\qquad G_0<.004293,\qquad
 .14004<b_*<.1455,\qquad b_*-2G_0>.13367,\\
 s/4-a_*/2-G_0>.03340,\qquad 7s/12-a_*/2-2G_0>.10454+3X,\\
 z_0-3a_*-2G_0-6X>.20909,\qquad D_0+z_0-3a_* >.991414,\\
 .892157+2\gamma+a_*<N_0,\qquad a_*-2G_0-7X>.02912,\\
 (z_0-s/2-2G_0)/2>.00865,\qquad 3s/4-z_0/2-G_0>0 .
\end{gathered}
\end{equation}

\paragraph{Initial designation and parameters.}
When $a_0>0$, designate prime length $a_0$ in \eqref{qr21:Igoal}
by \eqref{v4tra:for}, as in the proof of Lemma~\ref{VQ:pushi:main}. We have
$z_0>3a_0$, and the last line of \eqref{qr21:Ivertices}
excludes the two origins $1,D_0+z_{\rm in}+a_0$. The surviving
outer ideal has length $w\le a_0$ and comprises distinct primes
of length $x$. We have $D\le D_0$, $z\le z_0-3a_0$ and, after
subtracting the exterior exponent $w$,
\[
 G=G_0-(a_0-w)/2-(D_0-D)/4-(z_0-3a_0-z)/2 .
\]
This includes $a_0=0$ without a transformation.

After $i$ further designations of one prime each, put
\[
 \begin{gathered}
 a=a_0+ix,\qquad e=a-w,\qquad H=1-6r,\qquad t=a_*-a-r,\\
 U_1=z_0-3a+\mathcal L-\nu-z,\qquad
 \mathcal L=\sum_{j<i}(2x-Y_j),\qquad
 \mathcal I=\sum_{j<i}Y_jd_j .
 \end{gathered}
\]
Here $Y_j\in\{x,2x\}$ is the length removed pointwise at the
$j$th single designation, $d_j$ the current least prime deficit,
and $\nu$ the total length removed at complementary operations.
All three sums start at zero. Initially $r=0$.

\paragraph{Choosing the length removed.}
To specify $Y_i$ at $a_i=a_0+ix$, put
\begin{equation}\label{qr21:Ipoly}
\begin{aligned}
 &\delta=.058245,\quad C(u)=\delta+4(a_*-u),\quad
 N(u)=N_0-a_*+u,\quad A_*=.03815,\\
 &a_b=.03747,\qquad u_b=.00866,\qquad v_0=.0377,\\
 &Q_0(u)=.5583184-.47785u-1.69563u^2+3.932u^3,\\
 &Q_1(u)=.62344+1.882u-10.2u^2-20u^3,\\
 &p(u;v)=u\{Q_0(u)+(v-v_0)Q_1(u)\},\qquad
 p(u)=p(u;a_*),\qquad P_0(u)=p(u;A_*),\\
 &I(u)=\frac{u^2-u_b^2}{2N_0}
      +\frac{u^3/6-u u_b^2/2+u_b^3/3}{N_0^2}.
\end{aligned}
\end{equation}
Here $p(u)$ denotes a polynomial, separately from the auxiliary ideal.
For $.03549\le a_*\le A_*$ and $0\le u\le A_*$ we have
\[
 .5<\partial_u p(u;a_*)<.575,\qquad
 .58<Q_1(u)<.72,\qquad
 .5<p(u)/u\le P_0(u)/u<.559 ,
\]
with the polynomial quotient at $u=0$. The key bound is
\begin{equation}\label{qr21:Ipbound}
 N(u)p(u)\le u/2+\mathcal D(u,p(u),I(u)),\qquad
 \mathcal D(u,y,I)=2(1+2y)y\{C(u)y+I\}.
\end{equation}

For verification, on sending the two intervals in $a_*,u$ affinely to
$[0,1]$ write $F(y,z)=\sum f_{ij} y^i z^j$ of bidegree at most
$(m,n)$. Its Bernstein coefficients are
\[
 B_{rs}=\sum_{i\le r,\, j\le s}
          f_{ij}\frac{\binom ri\binom sj}{\binom mi\binom nj}.
\]
By the binomial theorem $\min B_{rs}\le F\le\max B_{rs}$.
For the last three polynomial comparisons use degrees $(1,3)$
for the quotients and derivative, and $(0,3)$ for $Q_1$.
For the right side minus the left side in \eqref{qr21:Ipbound}
divide by $u$ first and use degrees $(4,12)$. The coefficients
are all greater than $10^{-8}$.
Start with $R_0^*=0$. After deciding to designate a prime by
\eqref{qr21:Ichoice}, put $d_i'=\min(d_i,p(a_i))$.
If $.00865\le a_i<a_b$ take
\begin{equation}\label{qr21:IchooseY}
 Y_i=\begin{cases}
 x,& R_i^*\ge(.5-d_i')x,\\
 2x,& R_i^*<(.5-d_i')x,
 \end{cases}\qquad
 R_{i+1}^*=R_i^*+(.5+d_i')Y_i-x .
\end{equation}
Otherwise take $Y_i=2x$, $R_{i+1}^*=R_i^*$.
A complementary operation leaves $R_i^*$ unchanged.
Since $P_0(a_b)<.0202$, before $a_b$ we have $.5+p(a_i)<.521$.
Thus $0\le R_i^*\le.521x$ by induction. For $.00865\le a_i<a_b$
put $P_i=P_0(a_i)$. Then
\[
 2x-Y_i\le\frac{4xP_i}{1+2P_i}
              -\frac{R_{i+1}^*-R_i^*}{.5+P_i}.
\]
The sum of the second fractions is nonnegative by summation by
parts, since $1/(.5+P_i)$ decreases and the initial $R_i^*$ is
zero. Summing over completed designations in this range gives
\begin{equation}\label{qr21:Iextra}
 0\le\mathcal L\le4x\sum_i\frac{P_i}{1+2P_i}
 \le4\int_{.00865}^{a_b+X}P_0(u)\{1-2P_0(u)+4P_0(u)^2\}\,du<.00141 .
\end{equation}
Here $P_0/(1+2P_0)$ increases and
$(1+2P_0)^{-1}\le1-2P_0+4P_0^2$.

We keep $\theta=1$ and maintain
\begin{equation}\label{qr21:Imaintain}
\begin{aligned}
 &e,t,U_1\ge0,\qquad 8r\le\nu\le9r,\qquad D\le D_0,\\
 &G\le G_0-\mathcal I-e/2-r/2-(D_0-D)/4-U_1/2,\\
 &B-2G\ge b_*-2G_0+2t-3r+2\mathcal I+\mathcal L,\\
 &F:=3S/4-z/2-1.5w-G\ge3s/4-z_0/2-G_0+R_i^*>0 .
\end{aligned}
\end{equation}
The third line follows on using
\[
 B=z_0-s/2-2a+3r-\nu-e-(D_0-D)/2-U_1+\mathcal L .
\]
The last line holds initially. We verify its preservation in
the two operations below.

\paragraph{Bounds before choosing the next class.}
We shall only increase $r$ by amounts less than $.01038$ from
values below $.00860$. Provisionally $r<.01898$ and
$B-2G>.074$. Set $\bar D=\max(D,D_0-.0205)$. By $t\ge0$,
\[
 6w+2x\le H-\bar D\le (s+.0205)H<.25H
\]
since $s-6a_*=.00000004s>2x$. If $z\le(H-\bar D)/2-w$,
\eqref{v4tra:short} gives upper exponent $H-w+2x<P-G$.
Otherwise the exceptional exponent is smaller than $P-G$, since
$z\le1.5s+.002-3a$ and
\[
 P-G-H/4-.71(D+z)
 \ge .04-3r+.145s-.00042-.004293>0
\]
even at $r=.01898$. Apply \eqref{v4tra:long} off the exceptional
union at deficit zero and with inverse upper length $\bar D$.
Then $G\ge-(\bar D-D)/4-3x$. If $\bar D>D$, this contradicts
\eqref{qr21:Imaintain} since $.0205/4>.004293+3X$. Thus
\begin{equation}\label{qr21:Iforwardcut}
\begin{gathered}
 \bar D=D,\quad G\ge-3x,\quad e+r\le2(G_0+3x)<.00860,\quad H>.948,\\
 B-2G>.107,\quad z>.20909-5r,\qquad w/2+G<S/8 .
\end{gathered}
\end{equation}
Indeed $U_1\le2G_0-r+6x$ and $a\le a_*-r$ give the bound on
$z$, and $S/8-w/2-G\ge s/8-a_*/2-G_0+r/4>0$.
If $G_0<-3x$ we already have a contradiction. As $D+z<2$,
\eqref{qr21:Iselection} holds. Make the selection described there,
with $p$ still restricted to the ideals retained so far.
By \eqref{v4tra:long} on this class and \eqref{qr21:Iholder},
\begin{equation}\label{qr21:Ifclass}
                          L+dB\le G+3x .
\end{equation}

\begin{lemma}[The forward comparison]\leavevmode\label{qr21:Iforward}
\resultmark{Lemma}{The forward comparison}
Under \eqref{qr21:Imaintain} and \eqref{qr21:Iforwardcut},
suppose $d\le d_c:=.02036-.55r$. Put
\[
 J_a=11/204-\gamma-a/2,\qquad
 \mathcal E=\frac{\mathcal I+e+d(\delta-r+4t+\mathcal L)}{1-2d}.
\]
Then $D\le M$ and
\begin{equation}\label{qr21:Ifrontbounds}
\begin{aligned}
 g&\le Q/2+(N_0-5r-t-2\mathcal E-2q)d,\\
 c+3v&\le(8/7)(G+(N_0-5r)d+2x)-3w/7,\\
 h=c+v&\le P_c:=c+2v-y\le(11/4)(G-dB-L+10x).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
We choose the length of the mixed product so that the
pointwise removal contributes $2d\mathcal E$ in addition to
its contribution at length $N_0-5r-t$. By \eqref{qr21:Imaintain},
\eqref{qr21:Iextra} and \eqref{qr21:Iforwardcut},
\[
 0\le\mathcal E\le
 \frac{3(.004293+3X)+.02036(\delta+4A_*+.00141)}{1-2\cdot.02036}<.02 .
\]
Retain prime sums so that the total product length is
\[
 n'=D+x\left\lfloor (N_0-5r-t-2\mathcal E-D)/x\right\rfloor .
\]
Indeed $N_0-5r-t-2\mathcal E-x>D_0$ and
\[
D_0+z_0-3a-\nu>.991414-6r+3t,\qquad
 D_0-D+U_1\le4G_0+12x .
\]
Remove the excess pointwise on the class at squared exponent
$(.5-d)(D+z-n')$. Use \eqref{v4op:full}, \eqref{v4op:project}--\eqref{v4op:class} on the
remaining product, with all omissions, including those at the
sixth root. Subtracting $v$ for the roots, the lower exponent is
at least
\begin{equation}\label{qr21:Imixed}
 H/2+n'/2+J_a-r-v+\mathcal E
 \le\max\{n',A+2Q,n'/2+R+Q/2\}.
\end{equation}
In fact
\[
 S/4-w/2-G\ge J_a-r+\mathcal I+e+(D_0-D+U_1)/2 ,
\]
and $D+z-n'\ge \delta-r+4t+\mathcal L+2\mathcal E-(D_0-D+U_1)$. This proves
\eqref{qr21:Imixed} since $d<1/2$.
Now $J_a-r\ge.03340-r/2>v$ and $n'\le H$.
Also $.892157+2\gamma+a-4r<N_0-5r-t$ and
\[
 1/2+11/204+(.892157-.00000001)/2-1=649/10200000000>0 .
\]
Thus the lower bound exceeds both $n'$ and $A+2Q\le H-6v$.
We obtain
\[
 R\ge H/2+J_a-r-v-Q/2+\mathcal E,\qquad
 2.5q\le H/2-J_a+r\le1/2
\]
using $R\le A$ and $q\le Q$.

For the first pure power take a multiple $n$ of $x$ in
$(N_1-.00000001,N_1)$, where
\[
 N_1=.892157+2\gamma+a-4r-2\mathcal E-2q
       \le N_0-5r-t-2\mathcal E-2q .
\]
Here $N_1-.00000001>0$ since $\mathcal E<.02$ and $2q\le.4$.
Use the common prime sum after restoration as in
\eqref{qr21:Iincidence}. If $g>Q/2+N_1d$, then
\[
 j+(.5-d)n>R+Q/2+n/2
 \ge H/2+J_a-r-v+\mathcal E+n/2>\max\{n,A+2Q\}.
\]
For the second entry use $A+2Q\le H-6v-q$ and the same
difference $649/10200000000$ above. This contradicts \eqref{v4op:counting}
and proves the first bound of \eqref{qr21:Ifrontbounds}.

Suppose $D>M$. For $r_0=i/1000$, $r_1=(i+1)/1000$,
$0\le i\le8$, take $r_0\le r\le r_1$ and use
Lemma~\ref{qr21:Iorder} with $g_0=0$. Set
\begin{equation}\label{qr21:Istrips}
\begin{gathered}
 H_+=1-6r_0,\quad H_-=1-6r_1,\quad V_0=.01875,\qquad
 J=.03340-r_1/2,\quad C_1=.10454-2r_1,\\
 N=N_0-5r_0,\qquad Z=.20909-5r_1,\qquad d_\circ=.02036-.55r_0 .
\end{gathered}
\end{equation}
In each of the nine intervals,
$.96(C_1+(Z-N)d_\circ)>.03815/2+.004293+Nd_\circ$.
Thus \eqref{qr21:Ifirstshift} applies. This gives
\eqref{qr21:Igroup} together with \eqref{qr21:Ipoint},
\eqref{qr21:Iforwardcut} and the preceding estimates. For $C_1$
use \eqref{qr21:Ivertices} and $G_0\ge r/2-3X$, giving
\[
 7S/12-w/2-G\ge7s/12-a_*/2-G_0-2.5r
 >.10454+3X+G_0-2.5r\ge C_1 .
\]
The finite comparisons \eqref{qr21:Ihyp}--\eqref{qr21:Iinteger}
are verified in Section~\ref{qr21:Iarithmetic} below. This excludes $D>M$.

By \eqref{qr21:Ishort}, $Q+4v<.04874$, and the second bound of
\eqref{qr21:Ifrontbounds} follows. In particular $H-6v>.76$ and
$c+3v\le c_0-3w/7$, where $c_0=.026624-1.24r$, since
\[
 (8/7)\{.5+5\cdot.02036+.55(N_0-5\cdot.00860)\}>1.24 .
\]
Apply Lemma~\ref{qr21:Icomp} with $\omega=0$, $\zeta=1$ and $\alpha=11/8$.
By \eqref{qr21:Ifclass}, $\lambda\ge7x$. Since
$W_\alpha\le w-2v+3.5(.004293+10X)$, adding $6v$ to the
three expressions in \eqref{qr21:Iblocks} bounds them by
\[
 \max\{8c_0+2X,\ 6c_0+7(.004293+10X),\
      3.5c_0+.03815+8.75(.004293+10X)+2X\}<.213-6r .
\]
Check $r=0,.00860$ by affinity. Also $0<S-6v\le.30(H-6v)$.
Now $Q\le W_\alpha$ gives the last bound of
\eqref{qr21:Ifrontbounds} since $P_c=Q-w+2v$.
\end{proof}

\subsection{The last designation and change of exponent}

The inequalities in Lemma~\ref{qr21:Iforward} determine whether to
designate another prime or return a complementary divisor. The
restriction to the existing auxiliary ideals is important for the
sum of the deficits. Its effect on $\mathcal R_{.768}$ will follow
from \eqref{qr21:Iholder}.

\paragraph{The choice at each stage.}
Put $N^\flat(a,d)=N(a)-2(1+2d)\{d C(a)+\mathcal I+d\mathcal L\}$.
For $d\le d_c$, the first bound of \eqref{qr21:Ifrontbounds} gives
\begin{equation}\label{qr21:Isharpg}
 g\le Q/2+N^\flat(a,d)d .
\end{equation}
Indeed $N_0-5r-t=N(a)-4r$, $\delta-r+4t=C(a)-5r$ and
\[
 \mathcal E\ge(1+2d)\{\mathcal I+d(C(a)-5r+\mathcal L)\},
 \qquad 4>10d(1+2d).
\]
If $t<x$, end the designations. Otherwise test the three inequalities
\begin{equation}\label{qr21:Ichoice}
 d\le d_c,\qquad N^\flat(a,d)d<w/2-L,\qquad h\ge x .
\end{equation}
If they all hold, then
\[
 h\le(8/7)(G+2x)+w/7<.01038
\]
by \eqref{qr21:Ishort} applied with \eqref{qr21:Isharpg}. In this case return the complementary
divisor if $h\le t$, and end the designations if $h>t$. If any
test fails, designate one further prime. We verify the two
operations explicitly.

For a single designation first remove $Y_i$ as in
\eqref{qr21:IchooseY} on the selected class, at squared exponent
$(.5-d_i)Y_i$. Only now enlarge the positive sum in $u$ and
designate one prime by \eqref{v4tra:for}, dividing the lengths
by $H$ at height $U^H$. The first origin is at most $H-w+x$.
For the second origin the difference satisfies
\[
 P-G-(D+z-Y_i+w+x+(.5-d_i)Y_i)=F+(.5+d_i)Y_i-x>0
\]
by \eqref{qr21:Imaintain} and \eqref{qr21:IchooseY}. With
$\Delta w=w'-w\in\{0,x\}$, $a'=a+x$, $D'\le D$,
$\lambda=z-Y_i-x-z'\ge0$, we have
\[
\begin{aligned}
 G'&=G-d_iY_i-(x-\Delta w)/2-(D-D')/4-\lambda/2,\quad U_1'=U_1+\lambda,\\
 F'-F&=(.5+d_i)Y_i+x-2\Delta w+D-D'+\lambda
      \ge R_{i+1}^*-R_i^* .
\end{aligned}
\]
Thus \eqref{qr21:Imaintain} holds with $r,\nu$ unchanged.
In Lemma~\ref{v4tra:forward} the old
ideal is fixed through the inner transformation. Thus it suffices
to retain its products with at most one further prime, at most
$U^{\Delta w+o(1)}$ possibilities per old ideal, with divisor
multiplicity. Consequently $L'\ge L$ on the next class.

For the complementary operation remove prime length
$\ell=x\lfloor9h/x\rfloor\in[8h,9h]$ on the class at squared
exponent at most $\ell/2$. There are enough primes for either
operation by \eqref{qr21:Iforwardcut}. Use the second form of
Lemma~\ref{qr21:Ioperations} at $\theta=1$. Its free length
$H-6v-2(w-y)-2c$ is positive since $H>.948$, $w<.03815$ and
$h<.01038$. The lower exponent is $P-G-\ell/2-2v+y$.
Subtracting the two origins of \eqref{qr21:Icomporig} with
$z-\ell$ in place of $z$ gives respectively
\[
 (B-2G-\ell)/2+4v+c,\qquad F+\ell/2-2v+2y-4c .
\]
Both are positive by $B-2G>.107$, $9h<.09342$, $\ell/2\ge4h$.
After the exterior exponent $4c$ the parameters satisfy
\begin{equation}\label{qr21:Iadditional}
\begin{aligned}
 &a'=a,\quad r'=r+h,\quad \nu'=\nu+\ell,\quad
 w'=w-y,\quad e'=e+y,\quad D'\le D,\quad z'\le z-\ell,\\
 &G'=G-2.5v-c/2-y/2-(D-D')/4-(z-\ell-z')/2 .
\end{aligned}
\end{equation}
Indeed before shortening $P'=P-4.5h+y/2-\ell/2$.
This preserves \eqref{qr21:Imaintain} with $\mathcal I,\mathcal L$ unchanged,
since $F'-F\ge-2v-4c+2y+\ell/2\ge0$.
The projection to $p'$ has at most $U^{w-L+o(1)}$ elements, so
$L'\ge L-y$. In both operations we have
\begin{equation}\label{qr21:Imonotone}
 L'+e'\ge L+e,\qquad a'+r'\ge a+r+x .
\end{equation}
Thus the number of operations is bounded by $a_*/x$. This
also justifies the provisional restriction on $r$ used in
\eqref{qr21:Iforwardcut} by induction.
\begin{lemma}[Sum of the prime deficits]\leavevmode\label{qr21:Iaccumulate}
\resultmark{Lemma}{Sum of the prime deficits}
At the end of the designations put $s_e=.2262669$,
$\sigma=(s_e-s)_+$ and
\[
 I_*=2\int_{.00865}^{a_*}p(u)\,du
      -.00077(a_*-.03774)_+-.0004|\tau s_e-a_*| .
\]
We have
\begin{equation}\label{qr21:Iintegral}
 \mathcal I+.02029\mathcal L\ge
 I_*+.000008722-.0416(r+t)-.071(L+e)-.2X .
\end{equation}
If $d\le d_c$ on the final class, then
\begin{equation}\label{qr21:Itangent}
 .926521d\ge w/2-1.004L-P_c/2-.000053435-.090\cdot.02036\tau\sigma .
\end{equation}
\end{lemma}

\begin{proof}
Write $V_*=L+e+x$ with the final $L,e$ and put
$\mathcal I_i=\sum_{j<i}Y_jd_j$, $n=N_0-A_*$. When
$d_i\le d_c(r_i)$, a single designation forces
\[
  N^\flat(a_i,d_i)d_i\ge w_i/2-L_i-x
                             \ge a_i/2-V_* .
\]
Indeed use \eqref{qr21:Ichoice} and \eqref{qr21:Imonotone}.
When only $h_i<x$ prevents a complementary operation, use
\eqref{qr21:Isharpg}, $g_i\ge w_i-L_i-v_i$ and $P_{c,i}/2\le h_i$.
Put $u=a_i$. Then $d_i\ge u/(2N(u))-V_*/n$.
For $0\le v\le u$ set
\[
 T(v)=\frac{v}{2N_0}+\frac{v(u-v)}{2N_0^2},\qquad
 D(v)=(T(v)-.02036+.55r_i)_+.
\]
Since $T(v)\le v/(2N(v))$, a previous single designation
gives $d_j\ge T(a_j)-V_*/n-D(a_j)$, including the case
$d_j>d_c(r_j)$. Also $d_i\ge T(a_j)-V_*/n$ and
$.5<T'<.56$. As $u\le a_*-r_i$,
\[
 D(u)\le A_*/(2N_0)-.02036+
   (.55-1/(2N_0))\cdot .00860<.00021 .
\]
Thus $2x\sum_{j<i}D(a_j)\le 2(.00021)^2$ by comparison
with a triangle. For $u\ge u_b$ use
\[
 \begin{aligned}
 \mathcal I_i+d_i\mathcal L_i
 &=\sum_{j<i}\{Y_jd_j+(2x-Y_j)d_i\}\\
 &\ge 2\int_{.00865}^u T(v)\,dv
         -.56A_*X-.086V_*-2(.00021)^2 .
 \end{aligned}
\]
Indeed the complete sum starts at $a_0\le.00865$,
the derivative bound gives the indicated integral error and
$2A_*/n<.086$. Here $\mathcal L_i=\sum_{j<i}(2x-Y_j)$.
By $2\int_{u_b}^u T(v)\,dv=I(u)$ and
\[
 \frac{u_b^2-.00865^2}{2N_0}>.56A_*X+2(.00021)^2
\]
we have, also for $u<u_b$ by nonnegativity on the left,
\begin{equation}\label{qr21:Icoarse}
 \mathcal I_i+d_i\mathcal L_i\ge I(u)_+-.086V_* .
\end{equation}
Indeed $T(v)\ge0$ also for $u<v\le u_b$ when $u<u_b$.

Still assuming $d_i\le d_c(r_i)$, we compare $d_i$ with $p=p(u)$. If $d_i<p$, the
inequality for $N^\flat$ gives
\[
 N(u)d_i\ge u/2-V_*+
             \mathcal D(u,d_i,\mathcal I_i+d_i\mathcal L_i).
\]
For $0\le y\le p$ and $0\le I\le I(u)_+$ the partial derivatives
of $\mathcal D$ are nonnegative and bounded respectively by
\[
 \begin{aligned}
 R_1&=2\left\{(2+6P)\frac{.559 C_*^2}{16}
      +(1+4P)\left(\frac{A_*^2}{2N_0}+\frac{A_*^3}{6N_0^2}\right)\right\},\\
 R_2&=2P(1+2P),\qquad P=.559A_*,\quad C_*=\delta+4A_* .
 \end{aligned}
\]
Use $C(u)p\le.559 C_*^2/16$ and \eqref{qr21:Ipoly}.
In the last argument of $\mathcal D$ we may first replace
$\mathcal I_i+d_i\mathcal L_i$ by
$\min\{\mathcal I_i+d_i\mathcal L_i,I(u)_+\}$ by monotonicity.
From \eqref{qr21:Ipbound} with $I(u)$ increased to $I(u)_+$
and \eqref{qr21:Icoarse} we obtain
\[
 (n-R_1)(p-d_i)\le(1+.086R_2)V_*,
 \qquad \frac{1+.086R_2}{n-R_1}<D_2:=1.133 .
\]
If $d_i>d_c(r_i)$, then $(p-d_i)_+\le (p-d_c(r_i))_+$.
Since $r_i\le r$, the two cases give
\begin{equation}\label{qr21:Ilocal}
 p(a_i)-d_i'\le V_*D_2+H_r(a_i),\qquad
 H_r(u)=(p(u)-.02036+.55r)_+ .
\end{equation}

To make use of \eqref{qr21:IchooseY}, let $d_b=.02029$ and take
\[
 \omega(y)=(d_b-y)(2-4y)(1+4y^2),\qquad
 \varpi(u)=
 \begin{cases}
 \omega(p(u)),&0\le u<\min(a_b,a_*),\\
 0,&u\ge\min(a_b,a_*).
 \end{cases}
\]
For $0\le y\le.0202$ one has $0\le\omega(y)\le 2d_b<.041$ and
$-2.1<\omega'(y)<0$ by the univariate coefficient test of
degree three. Thus $\varpi$ is nonincreasing and for
$0\le u<\min(a_b,a_*)$ we have
\[
 (.5+p)\varpi=(1-16p^4)(d_b-p)\le d_b-p .
\]
For $a_i<.00865$ we have $Y_i=2x$ and
$R_i^*=R_{i+1}^*=0$. For $a_i\ge.00865$ write
$\varpi_i=\varpi(a_i)$ and $p_i=p(a_i)$. Then
\eqref{qr21:IchooseY} and \eqref{qr21:Ilocal} give
\[
\begin{aligned}
 &Y_i d_i+d_b(2x-Y_i)+\varpi_i(R_{i+1}^*-R_i^*)\\
 &\qquad\ge 2x(1+\varpi_i)p_i
       +(2x-Y_i)\{d_b-p_i-(.5+p_i)\varpi_i\}\\
 &\hspace{32mm}-(1+\varpi_i)Y_i(p_i-d_i')\\
 &\qquad\ge 2x(1+\varpi_i)(p_i-V_*D_2-H_r(a_i)).
\end{aligned}
\]
For $a_i\ge a_b$ the term with $2x-Y_i$ vanishes.
Summation by parts bounds the sum on the left by
$\mathcal I+d_b\mathcal L+.041\cdot.521x$.
On the left every summand is nonnegative. For $Y_i=x$
this follows from $d_b-\varpi_i/2\ge0$, and for $Y_i=2x$
from $R_{i+1}^*\ge R_i^*$. Hence it suffices to sum the
lower bounds for $a_i\ge.00865$. This reduces the coefficient of
$-V_*$ to at most
\[
 2D_2
 \left(A_*-.00865+\int_0^{a_b}\varpi(u)\,du+.041X\right)<.071 .
\]
Put $v_1=\tau s_e$. Termwise integration of a polynomial
of degree at most twenty yields
\[
 2\int_{.00865}^{a_b}\omega(p(u;v_1))p(u;v_1)\,du>.000008722 .
\]
By the degree four coefficient test, $|(y\omega(y))'|<.043$
on $[0,.0202]$. Also $0\le\partial_v p(u;v)\le.72 A_*$.
On a possible omitted interval $a_*<u<a_b<v_1$ we have
$.03549/2\le p(u;v_1)\le.0202$. Since
$2\cdot.043a_b\cdot.72 A_*+4(d_b-.03549/2)\cdot.0202<.0004$,
\[
 2\int_{.00865}^{a_*}\varpi(u)p(u)\,du
 >.000008722-.0004|v_1-a_*| .
\]
The one-sided derivative of $(1+\varpi)p$ is bounded above by $.6$
off the downward jump at $\min(a_b,a_*)$. Thus the doubled integral
over $[.00865,a]$ exceeds the doubled left sum by at most
$.6A_*X+.05X$, allowing for the omitted initial interval
of length at most $x$ and $2(1+\varpi)p<.05$. If $a<.00865$
take this sum and integral to be zero.
Let $p_{\rm end}(y)$ denote the value of $p(y)$ at $a_*=y$ and put
$P_1=2p_{\rm end}(A_*)$, $\Delta=(a_*-.03774)_+$.
Using the degree four coefficient test for the derivative on $.03549\le y\le A_*$ gives
\[
 0<p_{\rm end}'(y)<.55,\quad p_{\rm end}(.03774)<.02036,\quad
 2d_b<P_1<.0416-.000070.
\]
The missing terminal integral contributes at most $P_1(r+t)$,
since $(1+\varpi)p\le d_b$ on the support of $\varpi$.
By $a\le a_*-r$ and $p'>1/2$,
$H_r(a)\le.55\Delta+.05r$. Since $H_r$ is increasing on its
positive interval, comparison with a triangle gives
\[
 \begin{aligned}
 2x\sum_i(1+\varpi_i)H_r(a_i)
 &\le 2(1.041)(.55\Delta+.05r)^2\\
 &\le .00077\Delta+.000070r.
 \end{aligned}
\]
Here $\Delta\le.00041,\ r\le.00860$.
Since $.6A_*+.05+.071+.041\cdot.521<.2$, this proves
\eqref{qr21:Iintegral}.

For \eqref{qr21:Itangent} differentiate the integral defining $I_*$
with respect to $a_*$, taking one-sided values at $\tau s_e$ and $.03774$.
The integrand is nondecreasing in $a_*$, and
$2p_{\rm end}(a_*)\ge a_*>.00077+.0004$.
Since $\partial_v p(u;v)\le.72u$, we have
\[
 0<\frac{d I_*}{d a_*}\le .0004+P_1+.72A_*^2<.043 .
\]
Direct integration gives $I_*(\tau s_e)>.00073375$.
Thus $I_*\ge.00073375-.043\tau\sigma$. For $d\le d_c$ combine
$g\ge w-L-v$ with \eqref{qr21:Ifrontbounds}. Insert
\eqref{qr21:Iintegral} in the numerator of $\mathcal E$. Put
\[
 \begin{gathered}
 \iota=.0014848<2(.00073375+.000008722-.2X),\qquad
 B_\delta=\delta+\iota,\\
 \Psi(d)=(N_0+\delta)d-\frac{B_\delta d}{1-2d}.
 \end{gathered}
\]
We obtain
\[
 w/2-L-P_c/2\le
 \Psi(d)+\frac{d}{1-2d}
 \{.086\tau\sigma+.142L+2(d_b-d)_+\mathcal L\}.
\]
The terms in $r,t,e,q$ discarded here are nonpositive since
$5(1-2d)>.0832+2d$, $1-2d>.0832$ and $2>.142$.
At $d_b=.02029$ we have the exact identity
\[
 \Psi(d)=\left(N_0+\delta-\frac{B_\delta}{(1-2d_b)^2}\right)d
    +\frac{2B_\delta d_b^2}{(1-2d_b)^2}
    -\frac{2B_\delta(d-d_b)^2}{(1-2d)(1-2d_b)^2}.
\]
The slope is less than $.926521$. Completing the square when
$d\le d_b$, and using nonpositivity otherwise, gives
\[
 \frac{2d(d_b-d)_+\mathcal L}{1-2d}
 -\frac{2B_\delta(d-d_b)^2}{(1-2d)(1-2d_b)^2}
 \le\frac{d_b^2(1-2d_b)(.00141)^2}{2B_\delta}<.000000007.
\]
Since
\[
 \frac{2B_\delta d_b^2}{(1-2d_b)^2}+.000000007<.000053435,\qquad
 \frac{.142d}{1-2d}<.004,\qquad \frac{.086}{1-2d}<.090 ,
\]
this proves \eqref{qr21:Itangent}.
\end{proof}
\paragraph{Changing the outer exponent.}
Set $b_0=.001382581$, $\widehat d=\min(d,d_c)$. Retain
\[
 z_t=x\lceil(T+b_0)/x\rceil,\qquad B_t=z_t-T\in[b_0,b_0+x],
 \qquad G_t=G-\widehat d(B-B_t) .
\]
This is possible by \eqref{qr21:Iforwardcut}. The removal is made
on the selected class before enlargement. Write $P_t=H-w+B_t/2$.
By \eqref{qr21:Iholder} the exponent of $\mathcal R_{.768}$ exceeds
$P_t-G_t+.232L$.

For $d\le d_c$ use the complementary divisor of this class.
For $d>d_c$ change only the outer exponent, and for the following
operation set $c=v=y=h=P_c=0$ independently of the actual sixth
root. In the latter case $t<x$. In either case $t\le h+x$.
The prospective parameters before shortening are
\begin{equation}\label{qr21:Iturn}
\begin{aligned}
 H_0&=1-6(r+h), &w_0&=w-y, &B^+&=B_t+3h-y,\\
 P^+&=H_0-w_0+B^+/2, &&
 G^+&=G_t-.232L-2.732v-.268y-c/2 .
\end{aligned}
\end{equation}
In fact $P^+=P_t-4.5h+y/2$, and the lower exponent in
\eqref{qr21:Iinner} is
\[
 P_t-G_t+.232L-1.768v+.768y=P^+-G^++4c .
\]
We next justify \eqref{qr21:Iturn} by excluding both origins,
without assuming a lower bound on $G^+$.

Put
\[
 A_0=.000691280,\qquad C_0=.000691285,\qquad W=.03771114.
\]
\begin{lemma}[Parameters at the start of the return]\leavevmode\label{qr21:Istart}
\resultmark{Lemma}{Parameters at the start of the return}
Write $s_e=.2262669$, $\sigma=(s_e-s)_+$,
$E=e+r+y+\tau\sigma$ and $h_e=(h-t)_+$. The parameters in
\eqref{qr21:Iturn} satisfy
\begin{equation}\label{qr21:Iapex}
 \mathcal G^+:=G^++\beta h_e\le C_0-.29E-.28h,\qquad
 w_0\ge W-E-t .
\end{equation}
The operation gives the strict lower exponent $P^+-G^+$ for
$\mathcal R_{.768}$, possibly with shortened $D,z_t$. A
shortening $D-D',z_t-z'$ subtracts $(D-D')/4+(z_t-z')/2$
from both $P^+$ and $G^+$. Moreover
\[
 w_0>.0267,\qquad h<.00425,\qquad H_0>.948,\qquad
 H_0-D\ge6(w_0-h_e).
\]
\end{lemma}

\begin{proof}
The length bound in \eqref{qr21:Iapex} follows from
$\tau s_e>W$. To apply Lemma~\ref{qr21:Iaccumulate},
we first use \eqref{qr21:Imaintain} and $\nu\le9r$ to obtain
\begin{equation}\label{qr21:Iturnupper}
 G_t\le G_0-\mathcal I-(.5-\widehat d)e-(.5-4\widehat d)r
                    -\widehat d(b_*+2t-b_0-X+\mathcal L).
\end{equation}
For $d'=(a_*/2-.000053435)/.926521$ or $d'=.02036$,
\begin{equation}\label{qr21:Imaximum}
 G_0-I_*-.000008722+.2X+.292\tau\sigma
            -d'(b_*-b_0-X)< A_0 .
\end{equation}
Indeed the expression is increasing in $\gamma$. Up to $s_e$
its derivative in $s$ on the upper boundary is at least
\[
 1/4-(.043+.292)\tau-
 \max\left\{\frac{\tau\cdot.1455+A_*(.5-2\tau)}{2\cdot.926521},
                    .02036(.5-2\tau)\right\}>0 .
\]
Beyond $s_e$, $G_0$ is constant and $I_*,b_*$ increase.
At $s_e$ the two values are below $.000691280$ and
$.00068200$, respectively, and $d'>d_b$. Throughout the domain
\[
 d'\ge d_b-\frac{\tau\sigma}{2\cdot.926521} .
\]

In \eqref{qr21:Iturnupper}, write
$\widehat d=d'+(\widehat d-d')$ on $b_*-b_0-X+\mathcal L$.
Use \eqref{qr21:Iintegral} and \eqref{qr21:Imaximum}.
When $d\le d_c$, apply \eqref{qr21:Itangent} with
$w=a_*-r-t-e$. Otherwise use $\widehat d=.02036-.55r$.
The two terms proportional to $\tau\sigma$, from
$(d_b-d')_+\mathcal L$ and \eqref{qr21:Itangent}, have total
coefficient at most
\[
 \frac{.00141/2+.090\cdot.02036(.1455+.00141)}{.926521}<.002 .
\]
With $m_*=1.004(.1455-b_0+.00141)/.926521$, use
\[
\begin{gathered}
 .0416+m_*/2<.121,\quad .071+m_*<.231,\quad m_*/2<.0795,\\
 .5-.02036-.071-m_*/2>.29,\\
 .5-4\cdot.02036-.0416-\max\{m_*/2,.55(.1455+.00141)\}>.29 .
\end{gathered}
\]
Both comparisons yield
\begin{equation}\label{qr21:Ibefore}
 G_t\le A_0-.29(e+r+\tau\sigma)+.121t+.231L+.0795P_c .
\end{equation}
Insert \eqref{qr21:Ibefore} into \eqref{qr21:Iturn}. The coefficient
of $c$ is $-.4205$, and $-2.732+2\cdot.0795+.29<-.4205$ allows
the additional subtraction $.29y$ since $y\le v$. As $.231<.232$ and
$.121t+\beta(h-t)_+\le\max\{.121,\beta\}h+.121x$ and
$.4205-\max\{.121,\beta\}>.28$, this proves \eqref{qr21:Iapex}.

When $d\le d_c$, \eqref{qr21:Ifrontbounds}, $G-dB\le G_t$ and
$t\le P_c+x$ imply
\[
 .29(e+r+\tau\sigma)+(4/11-.0795-.121)P_c+.769L
       \le A_0+10.121x .
\]
Thus $e+r+\tau\sigma<.00239$, $h\le P_c<.00425$, $w_0>.0267$
and $H_0>.948$. The free length in Lemma~\ref{qr21:Ioperations}
is positive. Subtract from $P^+-G^++4c$ the two origins in
\eqref{qr21:Icomporig} with $z=z_t$. The first difference is
$B_t/2+(3v-y+c)/2-G^+>0$. For the second use
\[
 H_0-D-6w_0+6h_e\ge s-6a_*+6(e+t+y-h+h_e)>0 .
\]
The difference is $(H_0-D)/2-w_0-B^+/2-G^+$, at least
\[
 2\cdot.0267-3\cdot.00425-(b_0+3\cdot.00425+X)/2-C_0>0 .
\]
This proves the asserted transformation and the shortening rule.
When $d>d_c$ there are no origins to exclude. In that case
$H_0=H>.948$ and $w_0\ge a_*-2G_0-7X>.02912$ by $t<x$ and
\eqref{qr21:Iforwardcut}. The same inequality for $H_0-D$ holds.
\end{proof}

\subsection{Two choices on returning a divisor}

Starting from Lemma~\ref{qr21:Istart}, we shall use both operations
of Lemma~\ref{qr21:Ioperations}. We describe their effect on the
parameters and the preliminary bounds needed for a new selection.
Lemma~\ref{qr21:Iinduction} will specify when to use each operation.

Write $h_0$ for the value of $h$ in Lemma~\ref{qr21:Istart}.
Initially set $h=h_0$, $h_e=(h_0-t)_+$, $\theta=.768$,
$\mathcal G=G+\beta h_e$, $\beta=3/22$. Keep $w_0,r,E,t$
from that lemma. Below $c,v,y$ refer to the new selection.

\paragraph{Returning a single prime.}
Choose $y_d\in\{2x,3x\}$ as in \eqref{qr21:IchooseReturn}.
On the selected class put
\[
 \theta'=\theta-\tfrac32y_d,\qquad \delta_d=d+\tfrac32L .
\]
By H\"older on the $U^{w-L+o(1)}$ ideals in this class,
\[
 \mathcal R_\theta\al U^{-(\theta-\theta')L}\mathcal R_{\theta'} .
\]
The bound $\theta'\ge.64$ is checked just below. Remove $y_d$
of prime length pointwise before the positive enlargement. Thus
the lower exponent for $\mathcal R_{\theta'}$ on the remaining
product is strictly greater than $P-G-(.5-\delta_d)y_d$.

Apply the first operation of Lemma~\ref{qr21:Ioperations} with
$p=p_0\p$ and $c=x$. The origins, including the removals, are
at most
\[
 H-w+1.5x,\qquad
 D+z+w+3x-(.5+\delta_d)y_d\le D+z+w+2x .
\]
It suffices to have
\begin{equation}\label{qr21:Iorigins}
 B-2G>3x,\qquad S/2-w-B/2-G>2x .
\end{equation}
Keep $h,h_e$ unchanged. Subtracting the exterior $4x$ and
writing $\lambda=z-y_d-z'\ge0$, we obtain
\begin{equation}\label{qr21:Istep}
\begin{aligned}
 &H'=H-6x,\quad w'=w-x,\quad D'\le D,\qquad
 \mathcal G'=\mathcal G-\delta_d y_d-(D-D')/4-\lambda/2,\\
 &B'=B+2x-y_d-(D-D')/2-\lambda\le B,\\
 &B'-2\mathcal G'=B-2\mathcal G+2x-(1-2\delta_d)y_d .
\end{aligned}
\end{equation}

\paragraph{Returning the complementary divisor.}
In the second operation of Lemma~\ref{qr21:Ioperations} put
$b'=c+v$. We use it only when $b'>x$, keeping $\theta$ fixed.
The free length is at least $H-2w-6b'$. Before shortening the
differences between \eqref{qr21:Iinner} and the two origins
\eqref{qr21:Icomporig} are respectively
\begin{equation}\label{qr21:Iadditionalorigins}
\begin{aligned}
 &B/2-G+(5-\theta)v-(1-\theta)y+c,\\
 &S/2-w-B/2-G-4c-(1+\theta)(v-y).
\end{aligned}
\end{equation}
When both are positive and the free length is positive, take
$\lambda=z-z'\ge0$ and use
\begin{equation}\label{qr21:Irecycle}
\begin{aligned}
 &H'=H-6b',\qquad w'=w-y,\qquad D'\le D,\qquad
 h'=h+b',\qquad h_e'=h_e+b'-y,\\
 &B'=B+3b'-y-(D-D')/2-\lambda,\\
 &G'=G-c/2-(3.5-\theta)v-(\theta-.5)y-(D-D')/4-\lambda/2 .
\end{aligned}
\end{equation}
Indeed $P'$ before shortening is $P-4.5b'+y/2$ and the exterior
exponent is $4c$. In particular
\[
 \mathcal G'\le\mathcal G-(.5-\beta)b',\qquad
 B'-2\mathcal G'\ge B-2\mathcal G .
\]

\paragraph{Rounding and lower bounds.}
Put $\Delta=.0000025$ and $l_i=W-(i+1)\Delta$.
On $l_i<w\le l_i+\Delta$ we shall have a number $d_i^*$ for
the current case in \eqref{qr21:Icases} below. We use
\eqref{qr21:Istep} when $\delta_d>d_i^*$, and otherwise
\eqref{qr21:Irecycle}. Above $W$ always use \eqref{qr21:Istep}.
Index only the single prime returns by $j=0,1,\ldots$.
At such a step put $D_j^*=d_i^*$ in the indicated interval,
and $D_j^*=0$ above $W$. Take
\begin{equation}\label{qr21:IchooseReturn}
 Y_0=0,\qquad Y_{j+1}=Y_j+\frac{2}{1-2D_j^*},\qquad
 y_d=x(\lfloor Y_{j+1}\rfloor-\lfloor Y_j\rfloor).
\end{equation}
These sums run through all the cases without a new start.
By construction the $d_i^*$ satisfy
\begin{equation}\label{qr21:Ivariation}
 0<d_i^*<.0204,\qquad
 d_i^*\text{ is nonincreasing in both $i$ and the case number}.
\end{equation}
Thus $y_d$ is $2x$ or $3x$. Since $w$ decreases by $x$ on
these steps and never increases, the sum of the $y_d$ is
at most $2w_0/.9592$. Hence
\[
 \theta'\ge.768-\frac{3\cdot.03815}{.9592}>.64 .
\]

The case number can only increase. Thus $D_j^*$ has total variation
less than $.041$, including an initial zero. Write
$e_j^*=Y_j-\lfloor Y_j\rfloor$. By \eqref{qr21:Istep},
\eqref{qr21:Irecycle} and summation by parts the change in
$B-2\mathcal G$ after $n$ single prime returns and any intervening
complementary operations is at least
\[
 x\sum_{j<n}(1-2D_j^*)(e_{j+1}^*-e_j^*)\ge-.082x .
\]
At the start $b_0-2C_0=.000000011$. Consequently the following
inequalities hold initially and after each justified step, including
any shortenings,
\begin{equation}\label{qr21:Ireverse}
\begin{gathered}
 H=1-6\left(r+h_0+w_0-w+\sum(b'-y)\right)\ge1-6(A_*+h-w),\\
 H-D_0\ge6(w-h_e),\qquad 0\le h_e\le h,\qquad
 B\le b_0+3h+x,\qquad B-2\mathcal G\ge .00000001,\\
 \mathcal G\le C_0-.29E-.28h,\qquad G\le G_0-(D_0-D)/4 .
\end{gathered}
\end{equation}
The sum is over \eqref{qr21:Irecycle} and $h=h_0+\sum b'$.
Here $r+w_0\le a_*$ by the last designation and
$.5-\beta>.28$. In particular $H$ decreases by at least $6x$
at every step.

\paragraph{The cutoffs.}
Use $w_0$ and the current $h$ to take the first applicable case in
\begin{equation}\label{qr21:Icases}
\begin{array}{c|cccc}
 &w_0\ge W_-&h\le h_+&C&m\\ \hline
 1&.03770914&.00000100&.000691285&14400\\
 2&.03770414&.00000600&.000691049&14360\\
 3&.03768314&.00002700&.000689869&14200\\
 4&.03758014&.00013000&.000684913&13840\\
 5&.03714014&.00057000&.000660605&12640\\
 6&.03510000&.00247000&.000556765&10800 .
\end{array}
\end{equation}
Stop when $w<W-m\Delta+x$ in the current case. Since $h$ is
nondecreasing and $w_0$ is fixed, the case number is nondecreasing
and the stopping threshold is nondecreasing.

At the initial cutoff use $w=w_0>.0267$, $h<.00425$ and $H>.948$.
As long as $w>W$, the single returns leave $h$ unchanged and
$H\ge1-6(A_*+h-w)$. The same bounds, with $w>W-x$, suffice
immediately after the first step reaching $w\le W$.
These inequalities imply the following cutoffs, which we shall
also verify just after each later operation by
\eqref{qr21:Inext} below, even when the stopping threshold has
been crossed.
\begin{equation}\label{qr21:Icutoffs}
\begin{gathered}
 H>.781,\qquad 1.75w>6h+5.5x,\qquad w/2>h+ C_0,\\
 .0205/4>.004293+\beta h+4X,\\
 2w-3h>(b_0+3h+x)/2+ C_0+2x,\\
 .04H+.46\cdot6(w-h)-.21(.125+b_0+3h+x)-w/2- C_0>0 .
\end{gathered}
\end{equation}

Again take $\bar D=\max(D,D_0-.0205)$. We have
$6(w-h_e)\le\bar S=H-\bar D\le(s+.0205)H<.25H$.
For a product of single primes as auxiliary ideal, the block
conditions of Lemma~\ref{v4sqa:partial} with first block empty hold
by \eqref{qr21:Icutoffs}. We also need the following short form
of its proof, with upper exponent $\mathfrak e_2$ for $\mathcal M_2$,
\[
 z\le\bar S/2-w\quad\Longrightarrow\quad
 \mathfrak e_2\le H-w+(6w-\bar S)_+/44+4x .
\]
Indeed omit the initial removal in the proof of Lemma~\ref{v4sqa:partial} if
the prime length already fits. The subsequent cutoffs are upper
bounds, so the accumulated pointwise exponents and the exceptional
comparison are unchanged. At the stopping length of
\eqref{v4sqa:stop}--\eqref{v4sqa:remainder} use \eqref{v4sqa:product} if primes remain,
and \eqref{v4sqa:inverse} otherwise, since the inverse length is at
most the terminal cutoff there. This proves the short form.

It follows that $z>\bar S/2-w\ge2w-3h>3x$, since
$P-G\ge H-w+\beta h_e+.000000005$.
Also $z\le .125+b_0+3h+x$, by the choice of $z_t$ and subsequent
shortenings. Thus the last inequality of \eqref{qr21:Icutoffs}
excludes the exceptional exponent. Off that union apply
\eqref{v4sqa:return} with deficit zero and upper length $\bar D$.
It gives
\[
 G\ge-\beta h_e-(\bar D-D)/4-4x .
\]
By \eqref{qr21:Icutoffs}, the last inequality
of \eqref{qr21:Ireverse} forces $\bar D=D$. Consequently
\begin{equation}\label{qr21:Ireversecut}
 S<.25H,\qquad \mathcal G\ge-4x,\qquad
 B\ge.00000001-8x>0,\qquad w/2+G<S/6 .
\end{equation}
Indeed $S/6\ge w-h_e\ge w-h>w/2+C_0$ by
\eqref{qr21:Icutoffs}. This establishes \eqref{qr21:Iselection}
and \eqref{qr21:Iorigins}. At every such cutoff,
\[
 h+E\le(C_0+4X)/.28,\qquad h<.00247,\qquad
 w_0\ge W-E-h-x>.03510
\]
by \eqref{qr21:Iapex}. The cases in \eqref{qr21:Icases} therefore
cover all possibilities. We may now choose a fresh class, or
use \eqref{qr21:Ireversecut} to finish if the stopping condition holds.

\begin{lemma}[The sixth root on a return class]\leavevmode\label{qr21:Iroot}
\resultmark{Lemma}{The sixth root on a return class}
For the fresh class chosen by \eqref{qr21:Iselection} at any of
these steps,
\begin{equation}\label{qr21:Irootbounds}
 \theta L+3v\le\mathcal G+5x,\qquad
 g\ge w-\mathcal G/\theta-8x .
\end{equation}
If $d\le.0204$, then $\theta L+dB\le\mathcal G+4x$.
\end{lemma}

\begin{proof}
Following \eqref{VQ:pushi:root}, fix the new sixth root $b$ and
take a divisor of $p/(p,b)$ of length
$Y=x\lfloor(w-v)_+/x\rfloor$ in a fixed order of its primes.
This is possible by $y\le v$, also for limiting lengths by
passing to fixed prime counts. Its square divides $u_*$.
Since $v<S/12$, at $H'=H-6v$ and $S'=S-6v$ we have
\[
 H'>(H+D)/2>.76,\qquad S/2<S'\le.30H',
\]
using $D\ge1-.2288567-.0205$. If $S\ge6w$, then $S'\ge6Y$
and $S'>2x$ by \eqref{qr21:Icases}. Otherwise $v<w/2$ and
$S'-2.5Y\ge1.75w-6h>2x$.
In both cases $(6Y-S')_+\le6h_e$, including $w<v$ when $Y=0$.
Also $B+3v+Y-w\ge B-x>0$. Apply \eqref{v4sqa:return} with deficit
zero to this auxiliary divisor and the additional omitted primes
at $b$. The original pairs have divisor multiplicity over each
fixed $b,u_*$. Including the sum over $b$ gives
\[
 P-G+\theta L\le P-3.5v-(Y-w)/2+\beta h_e+4x
                 \le P-3v+\beta h_e+5x .
\]
Use $g\ge w-L-v$ and $5/\theta<8$. Finally apply
\eqref{v4sqa:return} directly on the original class with $Y=w$
and the actual deficit for $d\le.0204$.
\end{proof}

\subsection{The choice between the two operations}

For the successive cases in \eqref{qr21:Icases} the estimates
in Lemma~\ref{qr21:Iroot} and the two moment comparisons will
either imply $\delta_d>d_i^*$ or supply a complementary divisor.
We first give the definition of $d_i^*$ and the accumulated estimate
for $\mathcal G$.

In each case $b=1,\ldots,6$ and for $0\le i<m$ define
integers $m_{b,i}$ in increasing order of $b$, then of $i$.
Use
\begin{equation}\label{qr21:Iinterpolate}
\begin{gathered}
 d_i^*=10^{-7}m_{b,i},\qquad
 r_i=10^{-9}\left\lfloor10^9\frac{2d_i^*}{1-2d_i^*}\right\rfloor,\\
 T_i=\Delta\sum_{j<i}r_j,\qquad
 G_i=\max\{0,C+X-T_i\},\qquad T_0=0.
\end{gathered}
\end{equation}
In particular $T_i,G_i$ are known before choosing $m_{b,i}$.
For each such choice start with
\[
 p=0,\qquad q=\min\{204000,\ m_{b-1,i}+1,\ m_{b,i-1}+1\},
\]
omitting undefined neighbors. While $q-p>1$ put
$k=\lfloor(p+q)/2\rfloor$ and use $d_\circ=10^{-7}k$,
$l=l_i$ in \eqref{qr21:Isubst} below. For the moment order
use $C_1+l/12$ in place of $C_1$ as in
\eqref{qr21:Isubstitute}. Test
\[
\begin{gathered}
 l/2>Nd_\circ+X,\qquad 0<u_0<u_3,\\
 t_1>.00077,\qquad R_1>2\mu,\qquad
 (\lceil V_1\rceil-1)t_1>L_1
\end{gathered}
\]
where the second line is required at all endpoints in
Lemma~\ref{qr21:Iorder}. Also test \eqref{qr21:Iinteger} on
each piece at all integers in the indicated range. If all
tests hold replace $p$ by $k$, otherwise replace $q$ by $k$.
When $q=p+1$ take $m_{b,i}=p$.

Each nonzero result passed the tests when it was assigned to $p$.
This construction requires no monotonicity of the tests in $k$.
The bound on the initial $q$ ensures \eqref{qr21:Ivariation}
once positivity is checked. Also $T_m$ is given by the sum in
\eqref{qr21:Iinterpolate}.
\begin{lemma}[Successive operations]\leavevmode\label{qr21:Iinduction}
\resultmark{Lemma}{Successive operations}
Before stopping, at $l_i<w\le l_i+\Delta$, one of the
following alternatives holds.
\begin{enumerate}
 \item We have $\delta_d>d_i^*$ and may apply \eqref{qr21:Istep}.
 \item We have $c+v>x$ and may apply \eqref{qr21:Irecycle}.
\end{enumerate}
The resulting parameters satisfy \eqref{qr21:Icutoffs}.
\end{lemma}

\begin{proof}
Proceed by induction on the number of steps. Above $W$ use
$\delta_d\ge0$. Suppose $n$ single prime returns have taken place.
By \eqref{qr21:IchooseReturn} and \eqref{qr21:Ivariation} their
total contribution to the decrease of $\mathcal G$ is at least
\[
 x\sum_{j<n}D_j^*
    \left(\frac{2}{1-2D_j^*}+e_j^*-e_{j+1}^*\right)
 \ge x\sum_{j<n}\frac{2D_j^*}{1-2D_j^*}-.09x .
\]
Indeed summation by parts bounds the error by $x$ times the sum
of the final $D_j^*$ and its total variation.

In the current case let $\psi(t)=2d_i^*/(1-2d_i^*)$ for
$l_i<t\le l_i+\Delta$, and zero outside $(W-m\Delta,W]$.
We have $0\le\psi<.043$ and its total variation is less than $.086$.
At each earlier single prime return with incoming length $w_j$,
\eqref{qr21:Ivariation} gives $2D_j^*/(1-2D_j^*)\ge\psi(w_j)$.
The intervals $[w_j-x,w_j]$ have disjoint interiors. Comparing
with the integral by summing their oscillations, and allowing for
the intervals of length $y$ skipped by \eqref{qr21:Irecycle}, gives
\[
 x\sum_{j<n}\frac{2D_j^*}{1-2D_j^*}
 \ge \int_w^{w_0}\psi(t)\,dt-.16x-.043\sum y .
\]
For $w\le W-i\Delta$ the integral is at least
$T_i-.043(W-w_0)_+$. At stopping take $i=m$, subtracting
a further $.043x$. Since
\[
 (W-w_0)_++\sum y\le E+h_0+x+\sum b'=E+h+x,
\]
the initial estimate \eqref{qr21:Iapex} and the decrease
of at least $.28b'$ in each \eqref{qr21:Irecycle} give
\begin{equation}\label{qr21:Ipartialsum}
 \mathcal G\le C_0-.247E-.237h+.5x-T_i
            \le C+.5x-T_i\le G_i .
\end{equation}
For the second inequality, failure of the preceding case in
\eqref{qr21:Icases} gives $h>h_{+,\rm prev}$ or
$E+h>W-W_{-,\rm prev}-x$. Substitute the entries of the table.
This argument allows both repeated operations in one interval
and changes of case within or across intervals.

If $\delta_d>d_i^*$ use \eqref{qr21:Istep}, justified by
\eqref{qr21:Iorigins}. We check the next cutoffs below. Otherwise
$0\le d\le\delta_d\le d_i^*$.
Write $l=l_i$ and suppose $d\le d_\circ=d_i^*$. Use
\begin{equation}\label{qr21:Isubst}
\begin{aligned}
 H_-&=.781,\qquad H_+=\min\{1,1-6(W_--l-\Delta)\},\\
 J&=\frac{(1-4d_\circ)l-G_i-(1.5-\beta-3d_\circ)h_+-.00000002d_\circ}{1-2d_\circ},
 &V_0&=(G_i+5X)/3,\\
 g_0&=l-G_i/.64-8X,\qquad C_1=3l-(3.5-\beta)h_+-G_i,
 &Z&=2l-3h_+,\\
 M_0&=H_+/2-J, &N&=2M_0+.00000002 .
\end{aligned}
\end{equation}
We have $H_-\le H\le H_+$, $v\le V_0$, $g\ge g_0$ by
\eqref{qr21:Ireverse} and \eqref{qr21:Irootbounds}.
The numerical hypotheses used next are
\begin{equation}\label{qr21:Ilengths}
\begin{gathered}
 0<d_\circ<.0204,\qquad \max\{.00164,V_0+X\}<J<l,\\
 2l>b_0+6h_++X+.00000002,\qquad H_--6V_0>.76 .
\end{gathered}
\end{equation}
We verify these and the comparisons below in
Section~\ref{qr21:Iarithmetic}.

\paragraph{Choice of length in the mixed product.}
Following \eqref{VQ:pushi:lengths}--\eqref{VQ:pushi:first}, first note that
\eqref{qr21:Isubst} gives
\[
 l-(1.5-\beta)h_+-G_i
   =J+d_\circ(4l-3h_+-2J+.00000002)\ge J .
\]
Indeed $4l-3h_+-2J\ge2l-3h_+>0$ by \eqref{qr21:Ilengths}.
By $S\ge6(w-h_e)$ we have
$S-2J>0$ and $S/2+w-2J\ge0$. Choose
\[
 n'=D+x\left\lfloor\frac{H-2J+.00000002-D}{x}\right\rfloor,
 \qquad .00000001<n'-H+2J\le.00000002 .
\]
If $n'\ge D+z$, append copies of the common prime sum attaining
$(.5-d)x$. Otherwise remove $D+z-n'$ of prime length pointwise
at squared exponent at most $(.5-d)(D+z-n')$. In either case the
change in the lower exponent is at least $(.5-d)(n'-D-z)$.
Retain the omitted primes at the sixth root in the mixed product.

By \eqref{v4op:project}--\eqref{v4op:class}, subtracting $v$ for the roots
as in \eqref{qr21:Imixed}, the resulting lower exponent is at least
\[
 H/2+n'/2+S/4-w/2-G-v-d(S/2+w-2J+.00000002)
 \ge H/2+n'/2+J-v .
\]
Indeed use $d\le d_\circ$ on the nonnegative parenthesis,
$1/4-d_\circ/2>0$, $w\ge l$, $G\le G_i-\beta h_e$ and
$1.5-\beta-3d_\circ>0$ in the identity above.
By \eqref{qr21:Ipoint}, $j\ge H/2+l-(1.5-\beta)h_+-G_i-v
\ge H/2+J-v$. As $n'\le H$ and $J>v$, the lower
exponent exceeds $n'$. Its excess over $A+2Q$ is greater than
$5v+.000000005>0$. Thus $R\ge H/2+J-v-Q/2$.

Take a pure power of the restored prime sum of length a multiple
$n$ of $x$ in $(N_1-.00000001,N_1)$, where $N_1=H-2J+.00000002\le N$.
If $g>Q/2+N_1d$, then
\[
 j+(.5-d)n>R+Q/2+n/2\ge H/2+J-v+n/2>\max\{n,A+2Q\} ,
\]
by $2J-v-.00000001>0$ and $A+2Q\le H-6v$.
As in \eqref{VQ:pushi:first}, this contradicts \eqref{v4op:counting}.
Hence $g\le Q/2+Nd$.

\paragraph{The two possible inverse lengths.}
If $D>M$, use $7S/12-w/2-G\ge C_1$ and $z\ge2w-3h_+\ge Z$.
The first comparison uses $S\ge6(w-h_e)$ and
$G\le G_i-\beta h_e$.
With $E_0=C_1+(Z-N)d_\circ$ the finite comparisons below give
\begin{equation}\label{qr21:Isubstitute}
\begin{gathered}
 .96 E_0>(l+\Delta)/2+G_i+Nd_\circ,\qquad
 1.5 E_0>1.9(l+\Delta)+G_i+Nd_\circ,\\
 C_1\ \longleftarrow\ C_1+l/12 .
\end{gathered}
\end{equation}
The last line is the substitution permitted by the first two,
since \eqref{qr21:Isecondshift} holds and $w-y\ge l-v$.
We now have \eqref{qr21:Igroup} with this larger $C_1$.
Recompute $E_0$ after the substitution. By the finite
comparisons all hypotheses of Lemma~\ref{qr21:Iorder}
are satisfied, a contradiction.

Suppose $D\le M$. Put
\[
 c_0=\max\{0,(8/7)(G_i+Nd_\circ+2X)-3l/7\},\qquad
 U_i=(11/4)(G_i+10X),\qquad W_0=l+\Delta+U_i .
\]
By \eqref{qr21:Ishort}, $c+3v\le c_0$. The numerical checks give
\begin{equation}\label{qr21:Ishorttests}
\begin{gathered}
 \max\{8c_0+2X,\ 6c_0+2W_0,\ 3.5c_0+2.5W_0+2X\}<6(l-h_+),\\
 l/2>Nd_\circ+X,\qquad N>2/3 .
\end{gathered}
\end{equation}
If $c+v\le x$, then $Q=w+c-y$ and
$w-L-v\le g\le Q/2+Nd$ yield
\[
 w/2\le Nd+L+v+(c-y)/2\le N\delta_d+x
       \le Nd_\circ+X<l/2 .
\]
Thus $b'=c+v>x$.

In Lemma~\ref{qr21:Icomp} take $\omega=h_e$, $\zeta=1$,
$\alpha=11/8$. We have $\lambda\ge6x$ by Lemma~\ref{qr21:Iroot},
and $W_\alpha+2v\le W_0$. The first inequality of
\eqref{qr21:Ishorttests} implies \eqref{qr21:Iblocks}, since
$S\ge6(l-h_+)$, $c+3v\le c_0$ and $W_\alpha+2v\le W_0$.
Also $H-6v>.76$ and $0<S-6v\le.30(H-6v)$.
Therefore
\[
 b'\le c+2v-y=Q-w+2v\le 2\alpha\lambda\le U_i .
\]
By \eqref{qr21:Ireverse}, the first difference in
\eqref{qr21:Iadditionalorigins} is positive. For the second and
the free length the numerical bounds are
\begin{equation}\label{qr21:Iextrashift}
 2l-3h_+-(b_0+3h_++X)/2-G_i-4U_i>0,\qquad
 H_--2(l+\Delta)-6U_i>0 .
\end{equation}
These suffice since $S/2-w\ge2l-3h_+$ and
$4c+(1+\theta)(v-y)\le4b'$. This proves that
\eqref{qr21:Irecycle} is available.

\paragraph{Cutoffs after either operation.}
For both choices let $U_i=(11/4)(G_i+10X)$ and use
$V_0=(G_i+5X)/3$ from \eqref{qr21:Isubst}. These bounds do not
depend on $d$. As $y\le v\le V_0$ for the complementary operation,
\begin{equation}\label{qr21:Inext}
 \begin{gathered}
 w'\ge R_i=l-V_0-X,\qquad h'\le h_i^+=h_++U_i,\\
 H'\ge H_i^-=1-6(A_*+h_i^+-R_i).
 \end{gathered}
\end{equation}
The last bound uses \eqref{qr21:Ireverse}. Substituting
$R_i,h_i^+,H_i^-$ for $w,h,H$ and $X$ for $x$ in
\eqref{qr21:Icutoffs} gives strict inequalities in every interval,
as checked below. They imply the required cutoffs by monotonicity.
This proves the induction step even if the next selection is made
in a different case, or the next cutoff is the last.
\end{proof}

\subsection{Finite comparisons and conclusion}\label{qr21:Iarithmetic}

For Lemmas~\ref{qr21:Iforward} and~\ref{qr21:Iinduction} the
following arithmetic uses only rational operations, floors and
ceilings. We give the evaluation order and bounds for the strict
comparisons, to specify in particular how points of equality in
the choice of moment order are treated.
\begin{lemma}[Finite comparisons]\leavevmode\label{qr21:Ifinite}
\resultmark{Lemma}{Finite comparisons}
The hypotheses \eqref{qr21:Ihyp}--\eqref{qr21:Iends} and the
integer comparisons of Lemma~\ref{qr21:Iorder} hold in the nine
intervals of \eqref{qr21:Istrips} and in the six cases of
\eqref{qr21:Icases} after \eqref{qr21:Isubstitute}. In the latter
cases \eqref{qr21:Ilengths}, \eqref{qr21:Ishorttests},
\eqref{qr21:Iextrashift} and the cutoffs after
\eqref{qr21:Inext} hold and
$T_m>C+4.5X$.
\end{lemma}

\begin{proof}
All terminating decimals denote rational numbers. The
following gives the calculation including the integer tests.
\begin{enumerate}
\item Start with \eqref{qr21:Istrips} for $i=0,\ldots,8$,
using $g_0=0$. The difference
$.96E_0-.03815/2-.004293-Nd_\circ$ exceeds $.0342$.
For $b=1,\ldots,6$, start with $T_0=0$ and run through
$i=0,\ldots,m-1$. Compute $G_i,m_{b,i},d_i^*$ by
\eqref{qr21:Iinterpolate} and the bisection following it, with
at most $18$ trials per $i$. In the trial tests one can evaluate
the left side minus the right side of \eqref{qr21:Iinteger}
as a quadratic in the integer. On any nonempty integer interval
check its two ends and, for a positive quadratic coefficient,
the integers in that interval nearest to the vertex.
Check $m_{b,i}>0$ and \eqref{qr21:Ivariation}, then add
$\Delta r_i$
to $T_i$. Use \eqref{qr21:Isubst}, checking
\eqref{qr21:Ilengths} and \eqref{qr21:Ishorttests}, then
\eqref{qr21:Isubstitute}. In \eqref{qr21:Ishorttests} the first
difference exceeds $.00597$ and $l/2-Nd_\circ-X>.00000000000144$.
Check \eqref{qr21:Iextrashift} and substitute \eqref{qr21:Inext}
in \eqref{qr21:Icutoffs}, using $3X$ in place of $2x$ in
the second origin comparison. The two differences in
\eqref{qr21:Iextrashift} exceed $.00272$ and those for the
next cutoffs exceed $.000163$. In all $80240$ return intervals
the two differences in \eqref{qr21:Isubstitute} exceed
$.00396$ and $.00431$, respectively.
\item In each of the $80249$ calculations compute $M_0,E_0$
with the final value of $C_1$ and check \eqref{qr21:Ihyp}.
List $u_0,u_3$ and all interior points among $u_2,u_\Delta$
in increasing order without repetitions. Evaluate
\eqref{qr21:Ipiece} at each of these points.
Strict lower bounds are
\[
 \begin{array}{r|l}
 H_+/2+J-V_0-(.5+d_\circ)n_+&.00779\\
 H_-/2+J-V_0-2M_0/3-Nd_\circ-\mu&.0738\\
 n_+-(.5+\rho)Z&.449\\
 t_1&.000808\\
 b-2\mu&.00608\\
 (\lceil V_1\rceil-1)t_1-L_1&.00000000000107
 \end{array}
\]
\item On each of the $178656$ resulting pieces, take the values
of $(t_1,L_1,\mu,R_1)$ at its two ends. Run through
$m=\lceil R_{1,-}/\mu_-\rceil,\ldots,\lfloor R_{1,+}/\mu_+\rfloor$,
with an empty list if the lower endpoint exceeds the upper.
Use \eqref{qr21:Iinteger}. For each of the $12919385$ tests
the left side minus the right side, divided by $A_m+B_m$,
exceeds $.0000000226$.
\end{enumerate}
Finally, the following entries round down the two quantities
in each case,
\begin{equation}\label{qr21:Isums}
\begin{array}{c|c|c}
 m&T_m&T_m-C\\ \hline
 14400&.00069131545079&.00000003045079\\
 14360&.00069107039709&.00000002139709\\
 14200&.00069003129639&.00000016229639\\
 13840&.00068500560538&.00000009260538\\
 12640&.00066157162653&.00000096662653\\
 10800&.00055915745646&.00000239245646 .
\end{array}
\end{equation}
Each entry in the last column exceeds $4.5X$.
\end{proof}
\begin{proof}[Completion of the proof of Lemma~\ref{qr21:I}]
At the stopping point the argument for
\eqref{qr21:Ipartialsum} applies with $i=m$, since at most $x$
of the last interval remains. By Lemma~\ref{qr21:Iinduction}
and \eqref{qr21:Isums},
\[
 -4x\le\mathcal G\le C+.5x-T_m<-4x ,
\]
contrary to \eqref{qr21:Ireversecut}. This proves
\eqref{qr21:Igoal}. The argument uses only limiting lengths
and fixed prime counts, with at most $a_*/x$ forward operations
after the initial designation and at most $1/(6x)$ returns
of either kind, since the height falls by at least $6x$.
For fixed $x$ all powers have bounded orders and the auxiliary
moment order is at most $667$. Thus the common test convention
of Section~\ref{v4tra:section} applies at every selection. If the last
uniform assertion failed for a fixed positive addition to the
exponent, take violations at unbounded $U$, with lengths within
$1/j$ of their limits and derivatives bounded by one through
order $j$, with $j\to\infty$. This sequence satisfies every
fixed seminorm condition and contradicts the bound just proved.
\end{proof}

\part{Integer and continuous comparisons of the moments}\label{v6:final}
\section{The limiting cubic and the bound at all heights}
\label{qr21:contact}

In this section we apply Lemmas~\ref{qr21:F} and~\ref{qr21:I}
to one family of sixth-power-free twists. The limiting ordinary
estimate uses $s_F+4\gamma_F=\Xi_F$, whereas the inverse estimate
uses $\gamma_I=\Gamma_I$. The different denominators in
\eqref{qr21:Bform} lead to a cubic equation.
Proposition~\ref{qr21:Bopt} gives its precise optimality property.
In Section~\ref{qr21:Bperiod} we retain the integer lengths.

\begin{theorem}\leavevmode\label{qr21:B}
\resultmark{Theorem}{The first cubic bound for the longer moments}
Assume the results listed in~\ref{hyp:v4}.
Let $e_*$ be the unique positive root of
\begin{equation}\label{qr21:Bpoly}
 \begin{aligned}
 P(e)={}&61875651978-948365298984455e\\
 &-681757411543436250e^2-23329775030071640625e^3 .
 \end{aligned}
\end{equation}
The number
\begin{equation}\label{qr21:Bvalue}
 B_*=\frac{2797}{3300}-e_*
    =.84751332140716878858154255451071402965\ldots
\end{equation}
has degree three over $\Q$. For every number field $F$ and
each continuous unitary Hecke character $\psi$ of $F$,
\[
 L_F(\rho,\psi)=0,\quad 0<\Re\rho<1
 \quad\Longrightarrow\quad 1-B_*\le\Re\rho\le B_* .
\]
\end{theorem}

We use the finite-order theorem over every number field.
Over a field containing $\mu_{12}$ we also use the cubic theta
transformation, the angular sextic functional equation, the
quadratic large sieve, the prescribed generators and reciprocity,
the two orbital summations and the ordinary fourth moment
specified in~\ref{hyp:v4}. The proofs of
Lemmas~\ref{VC:n20c:select}--\ref{VC:n20c:starts} use these results with the fixed
multiplier estimates of Section~\ref{sec:shifts}. We give the changes
to those proofs below. All terminating decimals used in
comparisons are rational numbers.

\subsection{The interval for the marked integral}\label{qr21:Brange}

We first enlarge the interval of \eqref{VC:n20c:box}. The estimates
in this subsection will also be used in the count of twists in
Section~\ref{qr21:Btwists}. Write
\[
 \begin{gathered}
 B_0=2797/3300,\quad B(e)=B_0-e,\quad \nu=2e,\quad \ell=11e/2,\\
 x_c=14/25,\quad h_c=11/25,\quad Y=38/275+2e,\quad
 v'=2(x_c+Y)-1,\\
 D'=173/275+12e,\qquad X'=237/275+20e,\qquad
 p'=Y+X'-D'=102/275+10e .
 \end{gathered}
\]
Thus $B(e)=11/12-Y/2$ and $D'/3+(X'-Y)/12=.27+\ell$.
Use
\begin{equation}\label{qr21:Bbox}
 .000080\le\nu\le.000130,\qquad
 .13826\le K_0=J\kappa<Y,\qquad
 J\in\Z_{\ge1},\quad 0<\kappa\le3.679\cdot10^{-11}.
\end{equation}
Subscripts $-,+$ on $Y,p',X',D',\ell$ refer to the two
endpoints of the interval for $\nu$. Put
$\beta_\psi=\sup\{\Re\rho:L_F(\rho,\psi)=0,\ 0<\Re\rho<1\}$.

\begin{lemma}\leavevmode\label{qr21:Bselect}
\resultmark{Lemma}{Selecting the common family}
Let $\mathbb K\supset\mu_{12}$ and let $\psi$ be nontrivial on
the connected component of the norm-one idele classes.
For fixed parameters in \eqref{qr21:Bbox}, suppose
$\Delta=\beta_\psi-B(e)>0$. With the orientation and tests of
Lemma~\ref{VC:n20c:select}, there is a sequence $Z\to\infty$ with
\[
 \big|Z^{Y/2}I^\dagger_{\mathcal P}\big|\ge Z^{.27+\Delta/2}.
\]
On a subsequence the conclusions of Lemma~\ref{v4marks:select}
hold with the present $\ell$.
\end{lemma}

\begin{proof}
Remove a global norm twist and choose the orientation so that
$\bar\Lambda\bar G_{\rm fin}\psi$ has angular weight $l\ne0$
at a complex place where $l_\Lambda=\pm1$.
Keep the two norm tests of Lemma~\ref{ex:05:tests}, in particular
$\widehat W_0(0)=0$ and
$\mathcal M(1/6)\int_0^\infty W_1(t)\,\dd t\ne0$.
Fix the omitted places, including all primes of sufficiently
small norm, before choosing the generators and the tests.
The $J$ prime tests are nonnegative, with disjoint compact supports in $(1,2)$
and integral one for $\dd t/t$. The two unmarked applications
of Corollary~\ref{v4tail:conclusion} and Proposition~\ref{prop:v4prelim} in
the proof of Lemma~\ref{VC:n20c:select} give $511/600$ and $B_0$ in
that order. Since $511/600<171/200<7/8$, one may use $171/200$
for both backgrounds in \eqref{v4tail:columns}, their finite twists
and the character $\zeta^6$ of \eqref{v4tail:gsum}, of angular
weight $48l\ne0$. The last character occurs in the signed
summation over sixth roots. Apply the result to each fixed
character separately. For varying conductors we use
Lemmas~\ref{v4shift:buffer}--\ref{v4shift:twists} and Proposition~\ref{v4shift:density}.

Before reflection the required inequalities are
\[
 \begin{gathered}
 B(e)-b_{\min}=1/14000-e>.00000642,\qquad
 23(.855-B(e))<.18,\qquad 2Y+.00002<102/275,\\
 D'<.630,\qquad v'<.397,\qquad Y+v'<.54 .
 \end{gathered}
\]
In \eqref{v4high:nonprincipalbound}--\eqref{v4high:power} the three limiting arguments are
\[
 11/12-Y/2,\qquad 5/6+h_c/12-Y/2,\qquad 11/20+5h_c/6-Y/2 .
\]
All are at most $B(e)$. For the principal frequency take the
displacement positive and less than
\[
 \min\{\Delta/4,(Y-K_0)/(40(1+h_c)),h_c/1200,\kappa/80\}.
\]
The estimates in Sections~\ref{v4high:nonprincipal}--\ref{v4high:principal} then give strictly
smaller exponents for the terms other than the main term
of the double residue. With $B(e)-5/6+x_c/3+Y/2=.27$,
the Mellin argument of \eqref{v4high:main}--\eqref{v4high:force} gives the
asserted lower bound. All displacements are fixed before
the exponent of the height and the orders of decay.

After reflection we have $D'-.54<.090$, $1.08-v'>.683$ and
$2Y<.42$. Thus the two discarded ranges of
Lemma~\ref{v4tail:cut} still have exponents below $.257$ and
$.260$, respectively, as in Section~\ref{VC:n20c:range}.
For Proposition~\ref{v4tail:reduction} use $a=5/12$, retaining the
signed sum of \eqref{v4tail:gsum} at fixed exterior divisors
and Fourier variables. Here
\[
 p'=5Y-.32,\qquad p'-2Y-(D'-.54)/2=.05 .
\]
At fixed sixth root the density estimate of \eqref{v4shift:twistcount}
gives the same exceptional count as in Section~\ref{VC:n20c:range}.
Indeed the sum over sixth roots is bounded by
$\sum_v q_v^{-6(1/4-\eta)}<\infty$ for $0<\eta<1/12$.
The exceptional exponent is at most
$D'_+/4+.105(Y_++X'_+)<.262618$.

The upper bounds on $\nu$ and $\kappa$ in the marked case
of \eqref{v4tail:cases} and the paragraph following it for
$\nu>.000082$ are smaller than those in \eqref{qr21:Bbox}. We use the proof
before its final numerical substitutions. In particular
Lemma~\ref{v4shift:products} at $D=2(b-K)$, $z=2K$,
$x_{\rm prime}=\kappa$ gives the fourth moment estimate of
the proof of \eqref{v4tail:sharp} at each fixed positive $\kappa$.
Indeed after conjugation the two ordinary factors have the
same moving symbol as all $2|\mathcal I|$ prime sums, and the
tests and omissions are fixed on the enlarged positive sum.
With $M=\max(p+Q,p'-2[k])$ as there,
\[
    D+z=2b\le2Y-2[k]<p'-2[k]\le M.
\] The powers of the prime sums
and the bounds on their number are fixed before the limit in $Z$.

For the remaining terms put $q=2\sigma_0-1$ as in
\eqref{v4tail:cap}--\eqref{v4tail:holder}. Up to $q=.26$ the fourth moment
increment in \eqref{v4tail:sharp} is at most
$(.32-Y+6\kappa)/16<.01136$. For $.26\le q\le.5$ use
\eqref{v4tail:split}--\eqref{v4tail:short}. For clarity put
\[
 A_1(q)=(1-q/.4)\frac{481}{882}+(q/.4)\frac{11}{42},
 \qquad A_2(q)=.35+.375(.5-q).
\]
The two upper bounds of the proof of Lemma~\ref{VC:n20c:select} are
\[
 \begin{aligned}
 R_1(q)={}&A_1(q)p'_++qX'_+/2+.02(6A_1(q)-2.145)_+\\
 &+(1-q/.4)(D'_+-.54)/3+(4Y_+-p'_-+22.074\cdot10^{-11})/16,\\
 R_2(q)={}&Y_{+}/4+A_2(q)p'_{+}+.244qX'_{+}
                  +.02(6A_2(q)-2.145)_{+}\\
 &+.5625(.4-q)_+(D'_+-.54).
 \end{aligned}
\]
They are convex on their respective intervals. Substitution
at the indicated rational arguments gives
\[
 \begin{array}{c|rrrr}
 q&0&.26&.4&.5\\\hline
 R_1(q)&<.266501&<.268669&&\\
 R_2(q)&&<.269798&<.266398&<.269925 .
 \end{array}
\]
Only the last term of \eqref{v4tail:split} remains. Its leading
exponent is $.27+\ell$. The disjoint supports give
$K\le b_{\rm o}$ and $K_0-K\le Y-b_{\rm o}$ before the
positive sums are enlarged. Keep $q_R^{-1}$ in the sum over
$R$ and select a contributing class at each $R$ before
grouping by the limiting exponents, as in the last paragraph
of the proof of Lemma~\ref{VC:n20c:select}. Keep $J$ and all original tests
fixed. At stage $n$ choose the mesh and error exponents first,
then the height powers and then the derivative orders, at
least $n$ for the normalized tests. Take $Z$ large enough
that the product of the constants and the number of classes
is at most $Z^{1/n}$. As the meshes and error exponents tend
to zero a subsequence gives
\eqref{v4marks:support}--\eqref{loss20} with $\epsilon_0=\Delta/2$.
\end{proof}

\subsection{The common twists and the two endpoints}\label{qr21:Btwists}

We apply the reduction of Sections~\ref{VC:n20c:families}--\ref{VC:n20c:lengths} to
Lemma~\ref{qr21:Bselect}. We keep an extra term in the count
for use in Corollary~\ref{qr21:Bfixed}. Put
\[
 \begin{gathered}
 \alpha=113/204,\qquad L_*=79/68=3\alpha-1/2,\qquad
 T_*=3-2L_*=23/34,\\
 c(t)=(56/51-t)\ell/p',\qquad d_1=2\ell/K_0,\qquad
 d(t)=td_1+6(1-t)d_1^2 .
 \end{gathered}
\]

\begin{lemma}\leavevmode\label{qr21:Bcount}
\resultmark{Lemma}{Counting distinct twists}
Under the hypotheses of Lemma~\ref{qr21:Bselect} there
are limiting parameters
\[
 .142229<\tau<.372632,\quad 0\le t\le1,\quad
 0\le\delta\le d_p\le d(t),\quad .133970d_p\le2t\ell .
\]
At $U=Z^{\tau+o(1)}$ one can retain in one unit sector a
family of distinct sixth-power-free ideals of norm at most
$U$, as in the proof of Lemma~\ref{VC:n20c:count}, with
count exponent
\begin{equation}\label{qr21:Bj}
 \begin{gathered}
 j_0+\Delta_\tau,\qquad j_0=\alpha+L_*\delta-(1+3\delta)c(t),\\
 \Delta_\tau=\max\{.03|\tau-p'|,.3028(p'-\tau)\}/\tau .
 \end{gathered}
\end{equation}
It has the common prime sum of length $x=\kappa/\tau$,
with squared modulus at least $U^{(.5-d_p)x-o(1)}$ at
each ideal, and the conclusions of Lemmas~\ref{v4mix:center}--\ref{v4mix:moment}
with $\sigma=3/4-\delta/2$.
\end{lemma}

\begin{proof}
Use the lengths and nonnegative quantities of
\eqref{VC:n20c:total}--\eqref{VC:n20c:dp}. Thus $t=\delta_A/\ell$, where
$\delta_A=b_{\rm o}/4-l_A$. The equalities and inequalities
preceding the selection of the common prime sum in
the proof of Lemma~\ref{VC:n20c:count} give, with $\ell_+=.0003575$,
\[
 \begin{aligned}
 p_-&=p'_--60\ell_+>.349859,&p_+&=p'_++3\ell_+<.372632,\\
 i_-&=X'_--48\ell_+>.845458,&j_-&=(p_-+i_-)/6-2\ell_+>.198504 .
 \end{aligned}
\]
Indeed $p\ge p_-$, $p+Q\le p_+$, $i-m\ge i_-$ by
\eqref{v4tail:cost}. For $r_2\ge r_1$ the pointwise estimate
for the second inverse sum gives
$j\ge p/6+5Q/6+r_2/3-2\delta_{r_2}\ge j_-$.

Write $z_6,\xi_6$ for the lengths of the sixth roots in
\eqref{v4marks:roots}, and use brackets for the sums over
$\p\mid R$ weighted by $\log_Z q_\p$. With $j_{\rm red}$ the
count exponent in base $Z$ of distinct reduced ideals at a fixed
first sixth root, Lemma~\ref{v4marks:pool} gives
\[
 \begin{aligned}
 \tau&=p-6z_6+[\widehat q]-6\xi_6,&
 j_{\rm red}&\ge j-z_6+Q-\rho_R-\xi_6,\\
 p-6z_6&\ge(6j-p)/5,&
 0\le\xi_6&\le Q,\qquad Q\le[\widehat q]\le5Q.
 \end{aligned}
\]
For the upper bound keep $\widehat q_\p$ in \eqref{v4tail:cost}.
With $A,B,\eta$ as in the proof of Lemma~\ref{VC:n20c:count},
\[
 \begin{aligned}
 \tau&\le p+[\widehat q]
 =p'+[V-k+w+\widehat q]+A-B-\lambda_0+\eta\\
 &\le p'+3[C_\p]+A+\eta\le p'+3(1-t)\ell\le p_+ .
 \end{aligned}
\]
Since $Q\le12\ell$, the lower bounds give
\[
 \begin{gathered}
 .142229<(6j_--p_+)/5-60\ell_+\le\tau<.372632,\\
 j_{\rm red}/\tau\ge
       (j_--p_+/6-\ell_+)/(p_++48\ell_+)>.349011,\qquad X'/\tau<7.
 \end{gathered}
\]
The remaining primes have total length
$K\ge K_0-12(1-t)\ell\ge.133970$. Choose a sum of greatest
limiting magnitude. By the argument giving \eqref{VC:n20c:dp},
\[
 d_p\le\frac{2t\ell}{K}\le
 \frac{2t\ell}{K_0-12(1-t)\ell}\le d(t),\qquad
 d_1\le d_{\max}:=2\ell_+/.13826<.005172 .
\]
The last comparison with $d(t)$ uses the tangent at $t=1$.
In particular $6d_{\max}^2<.000161$ and $x<2.6\cdot10^{-10}$.
For now Lemmas~\ref{v4mix:center}, \ref{v4mix:moment} and~\ref{v4marks:common} only require
a fixed positive limiting prime length. We prove the sharper
bound on $x$ below before applying either long moment.

The common weight selection and the restriction by zeros in
Lemma~\ref{v4marks:common} preserve the count exponent. More
precisely, restoration of extra omitted primes in the annulus
changes the sum by $O(Z^{-\kappa/2+o(1)})$ and one keeps
the zeros of the moving symbol. The angular entries are
$-10l,l_\Lambda+3l$ by \eqref{v4tail:fixed}--\eqref{v4tail:columns}, both
different from $0,l_\Lambda$. At fixed unit sector the
sixth-power-free ideals give distinct finite twists. The
$O(U^{.263})$ exclusions at each fixed stage of
the proof of Lemma~\ref{VC:n20c:count} preserve the count since
$.263<.349011$. As there, take the successive partitions of
Lemmas~\ref{v4mix:center} and~\ref{v4marks:common} before restricting the size of
the family. They give $\delta\le d_p$ and
$l_m+l_{r_1}+l_{r_2}\le(1/4-\delta/2)i$.

To retain the dependence on $\tau$, note that
\[
 c(t)\le c_0:=56\ell_+/(51p'_+)<.001057,\quad
 (1+3\delta)c(t)<.002,\qquad .5528<j_0<.592 .
\]
For the local terms in Lemma~\ref{v4marks:digit} put
\[
 N_\p=T+\widehat q_\p,\qquad
 E=W+(j_0-1/2)T-k/4+(1/4-\delta/2)V+j_0\widehat q_\p-Q_\p .
\]
We claim that
\begin{equation}\label{qr21:Blocal}
                         E+\max\{.03|N_\p|,-.0528N_\p\}\le0 .
\end{equation}
For $N_\p\ge0$ apply that lemma at $\delta'=.032$,
$\widetilde c'=0$. The resulting expression exceeds or equals
$E+L_*(.032-\delta)N_\p$, since $V\le0$. Now
$L_*(.032-.0052)>.03$. For $N_\p<0$ use
Lemma~\ref{v4tail:ledger} and the proof of Lemma~\ref{v4marks:digit}. We have
$T=-k+V+w+\epsilon_\p+h_\p$, $w\ge2Q_\p$, $W,V\le0$ and
$0\le\widehat q_\p\le5Q_\p$. Thus $k-V\ge\widehat q_\p+2Q_\p$,
and
\[
 \begin{aligned}
 E-(j_0-1/2)N_\p
 &\le \widehat q_\p/2-Q_\p-.247(k-V)\\
 &\le .253\widehat q_\p-1.494Q_\p\le0 .
 \end{aligned}
\]
This proves \eqref{qr21:Blocal} since $j_0-1/2>.0528$.

By \eqref{v4tail:lengths}, $P_{\rm loss}=p'+[T]+6G-\lambda_0-p\ge0$.
The final count in the proof of Lemma~\ref{VC:n20c:count}, keeping
$(j_0-1/2)P_{\rm loss}$, gives
\[
 \begin{aligned}
 j_{\rm red}-j_0\tau\ge{}&
  3\delta(1-t)\ell-[E]+(2.145-6(j_0-1/2))G+5\lambda_0/12\\
 &+(j_0-1/2)P_{\rm loss}+(6j_0-1)(z_6+\xi_6),\\
 \tau-p'={}&[N_\p]+6G-\lambda_0-P_{\rm loss}-6(z_6+\xi_6).
 \end{aligned}
\]
Here the constant term follows by expanding
\[
 (j_0-1/2)p'+Y/4+(1/4-\delta/2)X'-.27-t\ell=-3\delta(1-t)\ell .
\]
For each $a\in\{.03,-.0528\}$ one has
\[
 -[E]\ge a[N_\p],\quad
 2.145-6(j_0-1/2)\ge6a,\quad
 5/12,\ j_0-1/2,\ j_0-1/6\ge-a.
\]
Thus $j_{\rm red}\ge j_0\tau+a(\tau-p')$ for both choices.

For $\tau<p'$ we can retain a further term in the count.
Put $h=j_0-1/2$, $a=1/4-\delta/2$, $Z_6=z_6+\xi_6$, and
write $b_{\rm o}$ for the ordinary length. By
\eqref{v4marks:contribution}, \eqref{poolred20} and the preceding
bound on $l_m+l_{r_1}+l_{r_2}$,
\[
 j_{\rm red}\ge .27-[W]+2.145G+5\lambda_0/12+p/2-b_{\rm o}/4
                    +t\ell-ai-Z_6+Q.
\]
As in \eqref{VC:n20c:total} substitute
$p=\tau-[\widehat q]+6Z_6$, $b_{\rm o}=Y-[k]-\Delta_b$,
$i=X'+[V]-B$. This gives
\[
 \begin{aligned}
 j_{\rm red}-j_0\tau\ge{}&
 h(p'-\tau)+3\delta(1-t)\ell+2.145G+5\lambda_0/12+2Z_6\\
 &+aB+\Delta_b/4+[-W+k/4-aV+Q_\p-\widehat q_\p/2].
 \end{aligned}
\]
By Lemma~\ref{v4tail:ledger} and \eqref{v4tail:fixed},
\[
 \begin{aligned}
 &-W+k/4-aV+Q_\p-\widehat q_\p/2-a(k-V-w-\widehat q_\p)\\
 &\qquad=-W+(1/4-a)k+aw+Q_\p-(1/2-a)\widehat q_\p\\
 &\qquad\ge(7a-3/2)Q_\p\ge0 .
 \end{aligned}
\]
The identity preceding \eqref{VC:n20c:dp} reads
\[
 p'-\tau=[k-V-w-\widehat q]+B+\lambda_0-A-\eta+6Z_6 .
\]
Since $5/12\ge a$ and $2\ge6a$, we obtain
\[
 \begin{aligned}
 j_{\rm red}-j_0\tau&\ge(h+a)(p'-\tau),\\
 h+a&=\alpha-1/4-c(t)+(L_*-1/2-3c(t))\delta>.3028 .
 \end{aligned}
\]
Both bounds refer to the same family before restricting
its size. Retain a subset with the exponent in
\eqref{qr21:Bj}, and apply Lemma~\ref{v4mix:moment} on this subset.
\end{proof}

For $D=2l$, $l\in\Sigma(F)$, or $D=l$, $l\in\Sigma(I)$,
use the two closed sets of lengths of Lemma~\ref{v4mix:moment}
in one maximizing family. We may take any fixed number
$n\ge0$ of copies of the common prime sum, writing $z=nx$.
By \eqref{v4mix:lower} the second moment has lower exponent
\begin{equation}\label{qr21:Blower}
 \begin{aligned}
 j_0+\Delta_\tau+(.5-\delta)D+(.5-d_p)z
 \ \ge\ \alpha-c(t)+(D+z)/2-d_pz+\delta(1-D)+\Delta_\tau .
 \end{aligned}
\end{equation}
Here $L_*-3c(t)>1$. The common weights and the omitted
Euler factors satisfy the hypotheses of Lemmas~\ref{qr21:F}
and~\ref{qr21:I}. The orientation is $\overline{\chi_a[u]}$.
For the inverse factor the angular condition follows from the
two nonzero weights different from $l_\Lambda$ above. At
permissible lengths, including $x\le10^{-10}$, the upper
exponent for $s=1-D$ is
\begin{equation}\label{qr21:Bupper}
 3/4+D/4+z/2-(s/4-11/204+\gamma)
      =\alpha+(D+z)/2-\gamma .
\end{equation}

\begin{lemma}\leavevmode\label{qr21:Bstarts}
\resultmark{Lemma}{The two endpoints}
Let $L=(1-j_0)/(1-2\delta)$, $C_0=L_*-3c(t)$ and
\[
 b=\max\Sigma(F),\quad r=\max(\Sigma(I)\cap[0,2L]),\qquad
 s_F=1-2b,\quad s_I=1-r .
\]
Then $.3679<\tau<.372632$, $x<10^{-10}$ and
\begin{equation}\label{qr21:Bcouple}
 s_F>.2120,\qquad s_I>.213,\qquad
 s_F+2s_I\le T_*+6c(t).
\end{equation}
At $s=s_i$ any permissible parameters for the corresponding
moment of Lemma~\ref{qr21:F} or~\ref{qr21:I} satisfy
\begin{equation}\label{qr21:Bneed}
                    \gamma+\Delta_\tau\le c(t)+d(t)z .
\end{equation}
\end{lemma}

\begin{proof}
Take $0\le\xi\le\Delta_\tau$ with $\xi\le.00273$ and put
\[
 j_\xi=j_0+\xi,\qquad L_\xi=\frac{1-j_\xi}{1-2\delta},\qquad
 C_\xi=\frac{3j_\xi-1/2}{1+3\delta}
       =C_0+\frac{3\xi}{1+3\delta}.
\]
At $z=0$ use Lemma~\ref{v4shift:base} with \eqref{qr21:Blower}.
The upper exponents $1$ and $\max\{1,(1+5D)/6\}$ give
\[
 \Sigma(F)\subset[0,L_\xi],\qquad
 \Sigma(I)\subset[0,2L_\xi]\cup[C_\xi,11] .
\]
Since $L_\xi\le L\le1-\alpha+c_0$, we have
\[
 2L<.894270,\quad C_0>1.158595,\qquad
 \min\{2(C_0-2L),C_0-L\}>.52 .
\]
In particular $r\le2L_\xi$. Now $b+r\le3L<10$, so
Lemma~\ref{v4mix:gap} gives $b+r\ge C_\xi$. Consequently
\begin{equation}\label{qr21:Bshortcouple}
 s_F+2s_I\le T_*+6c(t)-\frac{6\xi}{1+3\delta},
 \qquad .52<D<.894270\quad(D=2b,r).
\end{equation}

At both endpoints put $s=1-D$ and $z=x\lfloor s/(2x)\rfloor$.
Then $D+z<1$ and $D+2z-1+6x\ge4x$. At trivial multiplier
Lemma~\ref{v4shift:products} requires no upper bound on $x$ beyond
the total length condition. Thus
\[
 \alpha-c(t)+\xi+(D+z)/2-d_pz\le1+(D+2z-1+6x)/4 .
\]
Since $.133970d_p\le2t\ell$, put
\[
 m_0=.133970/(2p'_+)>.1802808,\qquad c(t)\le c_0-m_0d_p .
\]
Cancelling $z/2$ and using $2z\le s$ gives
\begin{equation}\label{qr21:Bshort}
 (1+2d_p)s\ge4(\alpha-c_0+\xi)-2-6x+4m_0d_p .
\end{equation}

Suppose $\tau\le.3679$. We may take $\xi=.00273$, since
\[
 \Delta_\tau\ge.3028(p'_--.3679)/.3679>.00273.
\]
With $S=4(\alpha-c_0+.00273)-2-6(2.6\cdot10^{-10})$,
one has $4m_0>2S$. Now \eqref{qr21:Bshort} gives $s\ge S$.
This contradicts \eqref{qr21:Bshortcouple} since
\[
 3S>.66714>.66669>T_*+6c_0-\frac{6(.00273)}{1+3d_{\max}}.
\]
Thus $\tau>.3679$ and $x=\kappa/\tau<10^{-10}$.

Take $\xi=0$ again. For $s\le.213$ we have $2s<.428$,
so \eqref{qr21:Bshort} gives
\[
 s\ge s_0+(4m_0-.428)d_p,\qquad
 s_0=4\alpha-2-4c_0-6\cdot10^{-10}>.2114603.
\]
For the two sides take the parameters
\[
 \begin{array}{c|rrrr}
 i&s'&\gamma'&a'&\epsilon'\\\hline
 F&.2120&.00163456&.00915&.00000001\\
 I&.2130&.002500&.009&.000010 .
 \end{array}
\]
If $s\le s'$, enlarge the positive moment to height
$U^H$, $H=(1-s)/(1-s')$, and put $x'=x/H$.
For F use Lemma~\ref{qr21:F} with $a_0=a'$, since
$s'+4\gamma'=.21853824$. For I use Lemma~\ref{lem:inverse20}
with $a_0=x'\lfloor a'/x'\rfloor$ since the allowed upper
bound on $\gamma'$ there is $.003495$. The values
$a'=.009$, $\epsilon'=.000010$ on I are used only in that earlier lemma. Use
\[
 z'=x'\left\lfloor
       \frac{s'+11/102-\epsilon'-2\gamma'-2a_0}{x'}
        \right\rfloor,\qquad z=Hz' .
\]
The fixed integer $z'/x'$ is chosen at the limiting lengths.
The common tests still have subpower seminorms and the
omitted primes have product of polynomial norm. In base $U$
the upper exponent is \eqref{qr21:Bupper} with $\gamma$
replaced by $g_H=\gamma'-(H-1)(\alpha-\gamma')$,
as in \eqref{VC:n20c:height}.

For both choices substitute $s_0$ in the upper bound
\[
 0<z\le\frac{1-s_0}{1-s'}
    (s'+11/102-\epsilon'-2\gamma'-2a'+4\cdot10^{-10}).
\]
It is less than $.29848$ for F and $.29842$ for I. Hence
\[
 g_H-c(t)-d_pz\ge
 \gamma'-c_0-\frac{\alpha-\gamma'}{1-s'}(s'-s)
             -\frac{.300-m_0}{4m_0-.428}(s-s_0).
\]
For the two choices the right side at $s=s_0$ exceeds
$.00019981$ and $.00036470$, respectively. Both slopes exceed
$.2922$. This contradicts \eqref{qr21:Blower} and proves
\eqref{qr21:Bcouple}. Finally, \eqref{qr21:Blower} and
\eqref{qr21:Bupper} give
$\gamma+\Delta_\tau\le c(t)+d_pz-\delta s_i\le c(t)+d(t)z$.
\end{proof}

\subsection{The two active inequalities}\label{qr21:Bequation}

We first solve the limiting equations in
Lemma~\ref{qr21:Bstarts} with $t=1$ and $K_0=Y$, suppressing
the rounding of all prime lengths. We then choose $K_0<Y$
and an integer $J$ before applying Lemma~\ref{qr21:Bselect}.
In Lemmas~\ref{qr21:F} and~\ref{qr21:I} write
$\gamma\le\Gamma_i$, $s+4\gamma\le\Xi_i$. Here
$\epsilon_F=\epsilon_I=10^{-8}$ and
\[
 \begin{array}{c|cccc}
 i&\Xi_i&\Gamma_i&a_i&k_i=11/102-2a_i-\epsilon_i\\\hline
 F&.231018&.00163456&.00915&11/102-.01830001\\
 I&.2328567&.00164745&.00865&11/102-.01730001 .
 \end{array}
\]
The lower bounds for $\gamma$ are $0$ and $.001$, respectively.
At $a_0=a_i$ the prescribed length before rounding is
$s+k_i-2\gamma$. In the limiting comparison the three inequalities
\[
 c+d(s+k_i-2\gamma)\le\gamma,\qquad
 s+4\gamma\le\Xi_i,\qquad \gamma\le\Gamma_i
\]
give, for $d>0$,
\[
 s\le\min\left\{\frac{(1+2d)\Xi_i-4(c+dk_i)}{1+6d},
                    \frac{\Gamma_i-c}{d}+2\Gamma_i-k_i\right\}.
\]

\begin{lemma}\leavevmode\label{qr21:Broot}
\resultmark{Lemma}{The two limiting equations}
Put $a=55/102$, $c=ae/p'$, $d=11e/Y$, and
\begin{equation}\label{qr21:Bform}
 \begin{gathered}
 z_F=\frac{\Xi_F+k_F-6c}{1+6d},\qquad
 z_I=\frac{\Gamma_I-c}{d},\\
 g_i=c+dz_i,\qquad f_i=z_i-k_i+2g_i .
 \end{gathered}
\end{equation}
At $e=e_*$ one has
\[
 f_F+4g_F=\Xi_F,\quad g_I=\Gamma_I,\qquad
 f_F+2f_I=T_*+6c,\qquad g_F<\Gamma_F,\quad f_I+4g_I<\Xi_I .
\]
Moreover $l_0<e_*<l_0+10^{-50}$, where
\[
 l_0=.00006243616858878717603320306504354610179866241842 .
\]
\end{lemma}

\begin{proof}
Writing $E=f_F+2f_I-T_*-6c$, we obtain
\begin{equation}\label{eq:capres}
 \begin{aligned}
 p'(Y+66e)f_F&=\Xi_Fp'(Y+22e)-4aeY-44ep'k_F,\\
 11ep'f_I&=Y(\Gamma_Ip'-ae)+11ep'(2\Gamma_I-k_I),\\
 11ep'(Y+66e)E&=P(e)/2651601562500000 .
 \end{aligned}
\end{equation}
The polynomial decreases strictly for $e>0$ and
$P(l_0)>0>P(l_0+10^{-50})$. Its reduction
$10+12e+4e^2+12e^3$ modulo $13$ has no root in $\mathbb F_{13}$.
This proves the degree assertion in Theorem~\ref{qr21:B}.

In this interval $c,d$ increase and both $z_i$ decrease.
Also $g_F=(c+d(\Xi_F+k_F))/(1+6d)$ increases since
$\Xi_F+k_F>6c$. Substitution at the endpoints gives the lower
bounds below with errors less than $10^{-12}$.
\[
 \begin{array}{c|rrr}
 i&f_i&g_i&z_i\\\hline
 F&.224482930208&.001633767447&.310758522567\\
 I&.226265674479&.001647450000&.313513901734
 \end{array}
\]
In particular $c<.000091$, $d<.004966$ and
\[
 \Gamma_F-g_F>.00000079255,\qquad
 \Xi_I-f_I-4g_I>.00000122552 .
\]
Thus the first entry in the minimum is attained on the ordinary
side and the second on the inverse side.
\end{proof}

\begin{lemma}\leavevmode\label{qr21:Binter}
\resultmark{Lemma}{Interpolation of the two length estimates}
For every $.000040\le e<e_*$ there exist parameters in
\eqref{qr21:Bbox} and affine functions
$S_i(t),\gamma_i(t),Z_i(t)$ on $[0,1]$ such that
\begin{equation}\label{qr21:Binterior}
 \begin{gathered}
 S_F(t)+2S_I(t)>T_*+6c(t),\qquad S_i(t)+4\gamma_i(t)\le\Xi_i,\\
 .001<\gamma_i(t)\le\Gamma_i,\qquad
 Z_i(t)=S_i(t)+k_i-2\gamma_i(t),\\
 2(Z_i(t)+4\cdot10^{-10})<1-S_i(t),\qquad
 \gamma_i(t)>c(t)+d(t)(Z_i(t)+4\kappa/.35).
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Evaluate \eqref{qr21:Bform} and $\ell,p'$ at $e_*$.
Writing $u=1-t$, put
\[
 \begin{gathered}
 \rho_0=\ell/p',\qquad\lambda=.55\rho_0,\qquad
 \omega=d(1-6d),\\
 S_i(t)=f_i+4\lambda u,\quad
 \gamma_i(t)=g_i-\lambda u,\quad Z_i(t)=z_i+6\lambda u .
 \end{gathered}
\]
Then $g_F-\lambda>.001125$, $g_I-\lambda>.001139$ and
$2(z_i+6\lambda+4\cdot10^{-10})
<1-f_i-4\lambda$ by Lemma~\ref{qr21:Broot}.
At the limiting choice $K_0=Y$ we have
$c(t)=c+\rho_0u$, $d(t)=d-\omega u$. Thus
\begin{equation}\label{qr21:Bmargins}
 \begin{aligned}
 \gamma_i(t)-c(t)-d(t)Z_i(t)
   &=\{\omega z_i-\rho_0-(1+6d)\lambda\}u+6\omega\lambda u^2,\\
 S_F(t)+2S_I(t)-T_*-6c(t)&=.6\rho_0u .
 \end{aligned}
\end{equation}
The three linear coefficients exceed $.00004940$, $.00006267$
and $.000554$, respectively. To verify the first two, use
$d$ at $l_0$ in $d(1-6d)$, and $z_i,\rho_0,d,\lambda$ at
$l_0+10^{-50}$ in the remaining factors.

For the given $e<e_*$ keep the three affine functions and take
\[
 \max\{.13826,11e/d\}<K_0<38/275+2e ,
\]
where $d$ is still evaluated at $e_*$. This is possible since
$11e/(38/275+2e)$ increases strictly. At both $t=0,1$ the
values of $c(t),d(t)$ strictly decrease. They are affine in
$t$, so the two differences in \eqref{qr21:Bmargins} are now
positive throughout $[0,1]$. Choose $J$ sufficiently large
that $\kappa=K_0/J\le10^{-11}$ and $4d_1\kappa/.35$ is
less than the minimum of the first difference for both sides.
This proves \eqref{qr21:Binterior}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{qr21:B}]
First work over $\mathbb K\supset\mu_{12}$. For a character
trivial on the connected component of the norm-one idele
classes, remove the global norm twist and use the finite-order
theorem in~\ref{hyp:v4}. Otherwise fix $e$ and the
parameters of Lemma~\ref{qr21:Binter} before choosing the prime
tests. If $\beta_\psi>B(e)$, Lemmas~\ref{qr21:Bselect}--%
\ref{qr21:Bstarts} give $s_F,s_I$ as in \eqref{qr21:Bcouple}
and $x=\kappa/\tau<\kappa/.35$.

By \eqref{qr21:Binterior}, $s=s_i\le S_i(t)$ on at least one
side. Use $\gamma=\gamma_i(t)$ and put
\[
 a_0=\begin{cases}.00915,&i=F,\\
       x\lfloor .00865/x\rfloor,&i=I,\end{cases}
 \qquad
 z=x\left\lfloor
       \frac{s+11/102-\epsilon_i-2\gamma-2a_0}{x}
       \right\rfloor .
\]
Then $0<z\le Z_i(t)+2x$, $2z<1-s$, and the required length
error is at most $x$. The hypotheses on $s,\gamma$ follow
from \eqref{qr21:Bcouple} and \eqref{qr21:Binterior}. For I the
initial length $z+2a_0$ and $a_0$ are both multiples of $x$.
Take $n=z/x$ at the limiting lengths and keep this integer
fixed along the selected sequence. The estimates at converging
lengths apply with arbitrarily small fixed errors in the
exponents. Since $\gamma>c(t)+d(t)z$, they contradict
\eqref{qr21:Bneed}. This proves $\beta_\psi\le B(e)$.
Take $e\uparrow e_*$ after these scale limits.

For an arbitrary field $F$ set $\mathbb K=F(\mu_{12})$,
$\mathcal G=\operatorname{Gal}(\mathbb K/F)$. The extension
is abelian and, omitting finitely many Euler factors,
\[
 L_{\mathbb K}(s,\psi\circ\N_{\mathbb K/F})
      =\prod_{\theta\in\widehat{\mathcal G}} L_F(s,\psi\theta)
\]
as in Section~\ref{VQ:pushc:contact}. At an unramified prime with Frobenius
of order $f$, the local denominators on the right multiply
to $(1-(\psi(\p)q_\p^{-s})^f)^{|\mathcal G|/f}$.
Continue the identity into the open critical strip, where
the omitted factors are regular and nonzero and no factor has
a pole. The trivial $\theta$ shows that each zero persists
over $\mathbb K$. The lower bound follows by the functional
equation. There was no restriction on the ordinate of the zero.
\end{proof}

Comparing \eqref{eq:exact20} and \eqref{qr21:Bvalue} gives
\[
 B_{\rm c}-B_*>.00001906514360 .
\]
If the inverse range is restricted to $s+4\gamma\le .23285547$,
both sloping constraints become equalities. Indeed replacing
$\Xi_I$ by $.23285547$ and using $(\Xi_I+k_I-6c)/(1+6d)$
in place of $z_I$ gives the equation
\[
 16685791431-266598745846400e-10362188263659375e^2=0 .
\]
At its positive root $g_F<.001634$ and $g_I<.00164744927$,
by substitution. The resulting $.84751332143505761411\ldots$
is already larger than \eqref{qr21:Bvalue}.

\subsection{Optimality for separate moment estimates}\label{qr21:Bscope}

In this subsection we allow the original cutoffs and the
height of each moment to vary. We specify the continuous
comparison since Corollary~\ref{qr21:Bfixed} will use the
positive tolerance in the prime lengths.

\begin{proposition}\leavevmode\label{qr21:Bopt}
\resultmark{Proposition}{Optimality for the continuous comparison}
Use the comparison of Proposition~\ref{VC:n20:scope}, allowing
also Lemmas~\ref{qr21:F} and~\ref{qr21:I}. For a proposed
boundary $B$, take $1/2<x_c<1$, $0<Y\le1/2$, $0<K_0\le Y$
and require
\[
 \begin{aligned}
 83/60-5x_c/6-Y/2&\le B,\qquad 11/12-Y/2\le B,\\
 \ell&=2x_c+9Y/4-7/12-B,\qquad 0\le2\ell/K_0\le1/2,\\
 p&=3x_c+5Y-2,\qquad X=8x_c+10Y-5 .
 \end{aligned}
\]
Keep the subtraction $10^{-8}$ in our two moment estimates,
and $.000001$ and $.000010$ in the previous ordinary and
inverse estimates, respectively. Set the rounding errors and
tolerances to zero. Allow any initial
lengths in the stated ranges, different tests on successive
intervals and separate enlargements to height $U^H$, $H\ge1$.
Use only zero and the two prescribed endpoints, combining
the exclusions through $b+r\ge C_\xi$ as in
\eqref{qr21:Bshortcouple}, where
$0\le\xi\le\min\{\Delta_\tau,.00273\}$. In particular require
the case $t=1$, $\delta=0$, equal inverse lengths $X/2$,
equal deficit per unit of marked length and all other
deficits zero. In this case put
\[
 j=1/6+X/(6p),\qquad c=\alpha-j,\qquad d=2\ell/K_0 .
\]
The supremum of $B_0-B$ in this comparison is $e_*$.
\end{proposition}

\begin{proof}
For $.000040\le e<e_*$ take the parameters of
Lemma~\ref{qr21:Binter}. The proof of Theorem~\ref{qr21:B}
applies with $z=s/2$ in the short product test and without
integer parts in the other lengths. This proves the lower
bound for the supremum.

Suppose $e=B_0-B>e_*$. Put
$w=Y-38/275-2e$ and $v=x_c-14/25+3w/5$.
The first two upper bounds on the cutoffs give $w,v\ge0$.
Expanding as in \eqref{VQ:pushc:variation} gives
\[
 \begin{aligned}
 \ell&=11e/2+21w/20+2v,\qquad p=102/275+10e+16w/5+3v,\\
 X&=237/275+20e+26w/5+8v,\qquad X-2p=2x_c-1>0 .
 \end{aligned}
\]
In particular $j>1/2$. The required case of the comparison
has $\ell\le K_0/4$, $X/2>p$ and
\[
 \frac12\left(\frac p6+\frac{5X}{12}-pj\right)=\frac X8,
 \qquad -p/2+pj+Y/4-\ell+X/4=B-5/6+x_c/3+Y/2 .
\]
Thus the pointwise and second moment estimates agree on both
inverse lengths. Also $\tau=p$ with no change from the
initial length in this case. The additional count in
\eqref{qr21:Bj} is zero. The two separate exclusions must
reach a sum of thresholds at least $3-2(3j-1/2)=T_*+6c$,
with the inverse threshold counted twice.

Write $c_*,d_*,f_i^*,g_i^*,z_i^*$ for the values at the
root in Lemma~\ref{qr21:Broot} and set
$\Delta c=c-c_*$, $\Delta d=d-d_*$. Then
\[
 \begin{aligned}
 p\Delta c&=(55/102-10c_*)(e-e_*)+
        (19/51-16c_*/5)w-(35/204+3c_*)v>-.172v,\\
 Y\Delta d&\ge(11-2d_*)(e-e_*)+(21/10-d_*)w+4v>4v .
 \end{aligned}
\]
Here $c_*<.000091$ and $d_*<.004966$.
Since $p-(51/19)Y=(88/19)e+(49/95)w+3v\ge0$,
\begin{equation}\label{qr21:Bdirection}
                     \Delta d>0,\qquad\Delta c+.02\Delta d>0 .
\end{equation}

For an exclusion of $s$ at height $U^H$ by a long moment,
write $s'=1-(1-s)/H\ge s$ and $z'=s'+k-2\gamma$, with
$k=11/102-\epsilon'-2a_0$ for the chosen initial length and
the subtraction $\epsilon'$ in the estimate used.
By \eqref{VC:n20c:height}, even in the closure one needs
\[
 \gamma\ge c+dHz'+(H-1)(\alpha-\gamma)\ge c+dz'.
\]
Write $\gamma\le A-Ls'$, with $L=0$ or $1/4$, and put
\[
 \begin{aligned}
 D_1&=d+(1+2d)L,\qquad z_0=f_i^*+k-2(A-Lf_i^*),\\
 R_0&=(1+2d_*)(A-Lf_i^*-g_i^*)-d_*(k-k_i).
 \end{aligned}
\]
Subtracting $g_i^*=c_*+d_*z_i^*$ yields
\begin{equation}\label{qr21:Bvariation}
 D_1(s'-f_i^*)\le R_0-\Delta c-z_0\Delta d .
\end{equation}

For Lemmas~\ref{qr21:F} and~\ref{qr21:I} take respectively
$(A,L)=(\Xi_F/4,1/4)$ and $(\Gamma_I,0)$. Then
$k\ge k_i$, $R_0\le0$ and $z_0\ge z_i^*>.30$.
For each earlier estimate with $s'+4\gamma\le X_i'$ take
$(A,L)=(X_i'/4,1/4)$.
The upper bounds in Lemmas~\ref{VC:n20:F} and~\ref{VC:n20:I}
are $.229700$ and $.232330$. The bounds in
Lemmas~\ref{VQ:pushf:main} and~\ref{VQ:pushi:main} are no larger, as recorded in
the proof of Proposition~\ref{VC:n20:scope}. The corresponding ranges in
Lemmas~\ref{lem:ordinaryplus20}, \ref{lem:inverse20}, \ref{lem:newordinary} and~\ref{lem:newinverse} satisfy $X_F'\le.22800$,
$X_I'\le.23130$, $a_0\le.012$. Indeed in the last inverse range
\[
 s'\le.23130-4(.00044)=.22954,\qquad
 .16666s'-.02629<.012 .
\]
In fact one can allow all earlier estimates with
$X_F'\le.230236$, $X_I'\le.232570$ and $a_0\le.012$.
Indeed $k-k_F\ge-.005701$ on F and $k-k_I\ge-.00671$ on I.
Thus $z_0\ge z_i^*-.00671>.298$ in both cases, and
\[
 R_0\le
 \begin{cases}
 -.000782/4+.005701\cdot.004966<0,&i=F,\\
 -.00028547/4+.00671\cdot.004966<0,&i=I .
 \end{cases}
\]
In all cases $0<D_1\le1$ and $z_0>.02(1+6D_1)$.
Hence \eqref{qr21:Bdirection} and \eqref{qr21:Bvariation} imply
\[
 s_I<f_I^*,\qquad s_F<f_F^*+6\Delta c
\]
for the respective exclusions. For fixed cutoffs the
difference in each case is at least $\Delta c+.02\Delta d$,
so the strict inequalities persist for the suprema.

For the shorter products the difference to maximize is
\[
 j+(1-s)/2+(.5-d)z-H-(2z+1-s-H)_+/4 .
\]
It has slopes $.5-d$ and $-d$ in $z$. The maximum at
$z=(H-1+s)/2$ decreases in $H$ with derivative $-3/4-d/2$.
Thus the threshold is at most $S_0=(4j-2)/(1+2d)\ge2j-1$,
which includes the base test. At the limiting parameters
$.21320<S_0^*=(4(\alpha-c_*)-2)/(1+2d_*)<.21321$.
By \eqref{qr21:Bdirection} and $2S_0^*>16\cdot.02$,
\[
 \begin{aligned}
 (1+2d)(S_0-S_0^*)&=-4\Delta c-2S_0^*\Delta d<0,\\
 (1+2d)(S_0-S_0^*-6\Delta c)
   &=-(4+6(1+2d))\Delta c-2S_0^*\Delta d<0 .
 \end{aligned}
\]
The pair $(f_F^*+6\Delta c,f_I^*)$ therefore satisfies
the coupling with equality and escapes all strict exclusions.
Both entries belong to $(0,1)$ since $v\le Y/8$,
$p\ge(51/19)Y$ and $j>1/2$ imply $-.0081<\Delta c<.054$.
This proves the upper bound for the supremum.
\end{proof}

\section{The integer lengths and their optimality}\label{qr21:Bperiod}

In this section we use the tolerance $2x$ in
Lemmas~\ref{qr21:F} and~\ref{qr21:I} to improve the
continuous optimum of Proposition~\ref{qr21:Bopt}. The largest
permissible integer on the inverse side changes at the new
boundary. We first prove the resulting bound and then show
why this change limits the comparison.

\begin{corollary}\leavevmode\label{qr21:Bfixed}
\resultmark{Corollary}{A fixed number of prescribed primes}
Under the hypotheses of Theorem~\ref{qr21:B}, put
\begin{equation}\label{eq:fixedJ}
 \begin{gathered}
 J=3759460769,\qquad N=3166190882,\qquad
 e_R=\frac{(102/275)\Gamma_I J}{11N+(55/102-10\Gamma_I)J}.
 \end{gathered}
\end{equation}
For every number field and every continuous unitary Hecke character,
\[
 \beta_\psi\le B_{\rm r}^{(0)}=B_0-e_R
   =\frac{4770973419725915415263}{5629378676673349753500}
   =.84751332140713188170778182\ldots .
\]
\end{corollary}

\subsection{Rounding the two lengths}\label{qr21:Bround}
We retain the same family on both sides of \eqref{qr21:Bcouple}.
For the inverse sum the bound $\gamma_I\le\Gamma_I$ allows
a fixed integral number of factors when $t$ is sufficiently close to
one. We track the change of this number as $t$ decreases.

\begin{proof}[Proof of Corollary~\ref{qr21:Bfixed}]

Write \(P=p'=102/275+10e,\ Y=38/275+2e,\ \ell=11e/2\). For \(e<e_R\) sufficiently close to \(e_R\), put
\[
 \begin{gathered}
 K_0=Y-10^{-17},\quad\kappa=K_0/J,\quad x_0=\kappa/P,\\
 c=\frac{55 e}{102P},\quad d=\frac{11e}{K_0},\quad \rho=\ell/P,\quad
 \omega=d(1-6d),\quad T=23/34 .
 \end{gathered}
\]
Use \((\Xi_i,\Gamma_i,a_i)=(.231018,.00163456,.00915)\) on F and
\((.2328567,.00164745,.00865)\) on I, with \(k_i=11/102-2a_i-10^{-8}\). Let
\[
 z_F=\frac{\Xi_F+k_F-6c}{1+6d},\quad z_I=\frac{\Gamma_I-c}{d},\quad
 g_i=c+dz_i,\quad f_i=z_i-k_i+2g_i,\quad E=f_F+2f_I-T-6c .
\]
In particular \(f_F+4g_F=\Xi_F,\ g_I=\Gamma_I\). The integer \(N\) has been chosen so that
\[
 \frac{z_I}{x_0}=\frac{J(\Gamma_I P-(55/102)e)}{11e}=N+\vartheta,
 \qquad 0<\vartheta<10^{-5}.
\]
Indeed the ratio equals \(N\) at \(e_R\) and decreases strictly with \(e\). Put \(r=\{a_I/x_0\},\ \phi=\{z_F/x_0\}\). Direct substitution at \(e_R\) and continuity give
\[
\begin{gathered}
 .000945<r<.000946,\quad .76139<\phi<.76140,\\
 \lfloor a_I/x_0\rfloor=87356736,\quad \lfloor z_F/x_0\rfloor=3138364186,\\
 3.99836<-E/x_0<3.99838,\qquad
 .00092427<\rho<.00092428,\qquad .00496575<d<.00496577,\\
 .31075<z_F<.31076,\quad .31351<z_I<.31352,\\
 .22448<f_F<.22449,\quad .22626<f_I<.22627,\\
 .0016337<g_F<.0016338,\qquad \Xi_I-f_I-4g_I>1.22\cdot10^{-6}.
\end{gathered}
\]
Thus \(\kappa<3.679\cdot10^{-11}\) as required by \eqref{qr21:Bbox}. After the reductions of Theorem~\ref{qr21:B}, assume $\beta_\psi>B(e)$ and take the limiting common family of Lemmas~\ref{qr21:Bselect}--\ref{qr21:Bstarts}. Put
\[
 x=\kappa/\tau,\quad y=(1-t)/x,\quad w=(\tau-P)/\kappa,\quad
 W=\max(w,0),\quad U_-=\max(-w,0).
\]
Since $\tau-P\le3(1-t)\ell$ by the proof of Lemma~\ref{qr21:Bcount}, we have \(1/x=1/x_0+w,\ 0<x<10^{-10},\ W\le.00278y\),
\[
 c(t)=c+\rho xy,\quad \Delta_\tau/x=.03W+.3028U_-,\quad d_p\le d-\omega xy .
\]
Indeed for \(w>0\) we have \(\tau>P\), so \(W\le3\ell y/\tau\le3\rho y<.00278y\) for positive \(y\). When \(y\le60\) also \(d_p\le d(1-xy)\), since \(0\le(K_0-K)/\kappa\le12\ell y/\tau<1\) is an integer. We shall use
\begin{equation}\label{eq:intneed}
 s_F>.2120,\quad s_I>.213,\quad s_F+2s_I\le T+6c(t),
 \qquad \gamma_i+\Delta_\tau\le c(t)+d_p z . \end{equation}
The last inequality is the stronger conclusion at the end of the proof of Lemma~\ref{qr21:Bstarts}, valid for every admissible test at \(s_i\).

In each range we give \(S_i,\gamma_i\) with \(S_F+2S_I\) strictly greater than the upper bound on \(s_F+2s_I\) in \eqref{eq:intneed} or its refinement \eqref{eq:intrefined} below. For \(s_i\le S_i\) take
\begin{equation}\label{eq:intceil}
 m_F=a_F,\qquad m_I=x\lfloor a_I/x\rfloor,\qquad
 z=x\left(\left\lceil\frac{s_i+11/102-10^{-8}-2\gamma_i-2m_i}{x}\right\rceil-2\right). \end{equation}
The rounding error belongs to \([-2x,-x)\). On I both \(m_I\) and \(z+2m_I\) are multiples of \(x\). In all cases below \(S_i\le.23,\ .001<\gamma_i\le\Gamma_i,\ S_i+4\gamma_i\le\Xi_i\), and \(0<z<.33,\ 2z<1-s_i\) by the displayed parameter bounds. We prove that \eqref{eq:intceil} contradicts \eqref{eq:intneed} on each side where \(s_i\le S_i\).

\paragraph{The range \(0\le y\le60\).}

Let
\[
 \begin{gathered}
 M=\lfloor .127y+6.3W\rfloor,\qquad
 q_I=2-2r-\vartheta+M-.331W,\\
 q_F=\begin{cases}.0349+.00247y+.12W&M=0,\\0&M\ge1.\end{cases}
 \end{gathered}
\]
Take
\[
 S_i=f_i+xq_i,\qquad \gamma_F=g_F-xq_F/4,\quad \gamma_I=g_I=\Gamma_I .
\]
Here \(0\le M\le8,\ 0<q_I<11\). Since \(W\le.18\), \(E/x=E/x_0+wE>-3.9985\). For \(y\le60\), apply \eqref{qr21:Bshortcouple} with \(\xi=.03Wx\le\min\{\Delta_\tau,.00273\}\). Since \(\delta\le.005172\), this gives
\begin{equation}\label{eq:intrefined}
 s_F+2s_I\le T+6c(t)-\frac{6\xi}{1+3\delta}\le T+6c(t)-.177Wx. \end{equation}
If \(M\ge1\),
\[
 q_F+2q_I-6\rho y+.177W\ge 6-.003784-.00002-.662(.18)-6(.00092428)60>5.
\]
For \(M=0\) use \(.127y+6.3W<1,\ 0\le W\le.00278y\). The maximum of \((6\rho-.00247)y+.365W\) occurs in the closure at \(W=.00278y\) by comparison of the two ratios. Thus
\[\begin{aligned}
 q_F+2q_I-6\rho y+.177W
 &>4+.0349-4(.000946)-2\cdot10^{-5}\\
 &\qquad-\frac{6(.00092428)-.00247+.365(.00278)}{.127+6.3(.00278)}
 >4.00279 .
\end{aligned}\]
Thus \(S_F+2S_I>T+6c(t)-.177Wx\), as required by \eqref{eq:intrefined}.

\textit{Inverse side.} From \eqref{eq:intceil}, \(s_I\le S_I\) and \(z_I+2a_I<.331\),
\[
 z/x\le N+M-2\lfloor r-a_IU_-\rfloor .
\]
Indeed the argument of the ceiling is at most
\(N+2+M+(z_I+2a_I)w-.331W-2\lfloor r+a_Iw\rfloor\).
For \(v\ge0\),
\[
 -2\lfloor r-a_Iv\rfloor\le (2a_I/r)v<20.3v \quad(v>0).
\]
The first inequality follows separately for \(a_Iv\le r\) and \(a_Iv>r\), using \(1-r+a_Iv\le a_Iv/r\) in the latter case. On the other hand,
\[
\begin{aligned}
 \frac{\Gamma_I-c(t)+\Delta_\tau}{d(1-xy)x}
 &=N+\vartheta+\frac{(z_I-\rho/d)y+z_Iw(1-xy)+(.03W+.3028U_-)/d}{1-xy}\\
 &\ge N+\vartheta+.127y+6.3W+20.3U_- .
\end{aligned}
\]
Here \(z_I-\rho/d>.127,\ z_I+.03/d>6.3,\ .3028/d-z_I>20.3\). Since \(\vartheta>0\), these estimates give \(d_p z<\Gamma_I-c(t)+\Delta_\tau\).

\textit{Ordinary side.} If \(M\ge1\), \eqref{eq:intceil} gives \(z<z_F-x\), and \(d z_F>\rho\) gives the contradiction immediately. If \(M=0\), then
\[\begin{aligned}
 \phi+1.5q_F+z_FW
 &\le .76140+1.5(.0349+.00247/.127+.12(.00278)/.127)\\&\quad+.311(.00278)/.127<1.
\end{aligned}\]
Consequently \eqref{eq:intceil} gives \(z\le z_F+x(-1-\phi-z_Fw)\). At negative \(w\) the positive increment is covered by \(.3028 U_- x\), since \(d z_F<.3028\). Hence
\[
 \frac4x(\gamma_F+\Delta_\tau-c(t)-d_p z)
 \ge 4d(1+\phi)+4\{d(z_F-2x)-\rho\}y+.12W-q_F>0 ,
\]
using \(4d(1+\phi)>.0349,\ 4(d(z_F-2x)-\rho)>.00247\).

\paragraph{The remaining ranges.}

For \(60<y<12000\), put \(S_F=f_F,\ S_I=f_I+.08xy,\ \gamma_i=g_i\). The positive increment on I is at most \(9.6\cdot10^{-8}\), below the available difference \(\Xi_I-f_I-4g_I\). The sum of the thresholds exceeds \(T+6c(t)\) by \(E+(.16-6\rho)xy>0\), since \(x_0/x=\tau/P<1.01\). The lengths from \eqref{eq:intceil} satisfy \(z<z_F\) on F and \(z\le z_I+.08xy+x\) on I. Thus the respective lower bounds for \(\gamma_i-c(t)-d_p z\) are
\[
 (\omega z_F-\rho)xy>0,\qquad
 (\omega z_I-\rho-.08d)xy-dx>0 .
\]
The latter coefficient of \(xy\) exceeds \(.00018\).

For \(y\ge12000\) write \(u=xy,\ \lambda=.55\rho\). Take \(S_i=f_i+4\lambda u,\ \gamma_i=g_i-\lambda u\). Then
\[
 S_F+2S_I-T-6c(t)=E+.6\rho xy>0,\qquad
 z\le z_i+6\lambda u+x .
\]
On both sides
\[
 \gamma_i-c(t)-d_p z\ge
 \{\omega z_i-\rho-(1+6d)\lambda\}xy+6\omega\lambda x^2y^2-dx>0 ,
\]
since the coefficient in braces exceeds \(.000049\).

All choices of integers in \eqref{eq:intceil} use limiting lengths for the particular fixed \(e,J\). The strict exponent differences allow the moment estimates at converging lengths with arbitrarily small fixed errors. This contradicts \eqref{eq:intneed}. Letting \(e\uparrow e_R\) after the scale limits proves the rational bound. The descent and the norm twists are as in Theorem~\ref{qr21:B}.
\end{proof}

\subsection{Optimality with a fixed number of prescribed primes}
\label{sec:meshopt}

We return to the comparison of Proposition~\ref{qr21:Bopt}.
The case with equal deficits suffices for the upper bound on the
improvement, even when the cutoffs and the moment heights vary.

\begin{proposition}\leavevmode\label{qr21:meshopt}
\resultmark{Proposition}{Optimality at a fixed number of primes}
In Proposition~\ref{qr21:Bopt} impose $K_0=J\kappa$,
$0<\kappa\le3.679\cdot10^{-11}$, and use the actual rounding
conditions of Lemmas~\ref{qr21:F} and~\ref{qr21:I} at length
$x/H$ on enlargement to $U^H$, where $x=\kappa/p$ in the
necessary case. Allow the earlier long estimates with length
errors up to $10x/H$. For short products allow the continuous
maximum in the proof of Proposition~\ref{qr21:Bopt}.
Retain the same two endpoints and the same rule for combining
their exclusions, including \eqref{qr21:Bshortcouple}.
Let $B_{\min}(J)$ be the infimum of the admissible boundaries
for a fixed positive integer $J$, with $\inf\varnothing=+\infty$.
Then
\[
 \begin{gathered}
 B_{\min}(3759460769)=B_{\rm r}^{(0)},\\
 .8475133214071315\le\inf_{J\ge1}B_{\min}(J)\le B_{\rm r}^{(0)}.
 \end{gathered}
\]
These assertions concern only the specified comparison.
\end{proposition}

\begin{proof}
The comparisons in the proof of Corollary~\ref{qr21:Bfixed}
as $e\uparrow e_R$, with $J$ fixed throughout, give both upper
bounds. For the necessary case $\tau=p$ we have $\xi=0$.
For the reverse inequalities choose $B^\circ$ equal to
$.8475133214071315$ or to $B_{\rm r}^{(0)}$. Use a superscript
$\circ$ for the quantities in \eqref{qr21:Bform} at
$e^\circ=B_0-B^\circ$, $K_0^\circ=Y^\circ$ and the cutoffs of
Section~\ref{qr21:Brange}. Put
\[
 p^\circ=102/275+10e^\circ,\quad
 h=\frac{3.679\cdot10^{-11}}{p^\circ},\quad
 E^\circ=f_F^\circ+2f_I^\circ-T_*-6c^\circ .
\]
Direct rational substitution gives
\[
 \begin{array}{c|cc}
 B^\circ&.8475133214071315&B_{\rm r}^{(0)}\\\hline
 -E^\circ/h&>4.0396&>3.99
 \end{array}
 \qquad
 d^\circ<.004966,\quad 9.90\cdot10^{-11}<h<9.91\cdot10^{-11}.
\]

Suppose $e>e^\circ$. Write $w,v$ as in the proof of
Proposition~\ref{qr21:Bopt}, so $w,v\ge0$, $p\ge p^\circ$
and $x\le h$. With $\Delta c=c-c^\circ$ and
$\Delta d=d-d^\circ$, the same calculation gives
\eqref{qr21:Bdirection}. The comparison with short products
is unchanged, since $.21320<S_0^\circ<.21321$.
For a long product put $s'=1-(1-s)/H$ as before.
A tolerance of $m x/H$ contributes at most $mdx$ on the
right in \eqref{qr21:Bvariation}, since the actual prime
length in the original units is at least $H(s'+k-2\gamma)-mx$.
Hence
\[
 D_1(s'-f_i^\circ)\le R_0-\Delta c-z_0\Delta d+mdx .
\]
Here $R_0,z_0$ are computed at the reference point. For the
earlier estimates $R_0<-10^{-5}$ by the same numerical bounds
as before, whereas $10dx<5\cdot10^{-10}$. For the two new
estimates $m=2$, $R_0\le0$ and $z_0>.30$. Using
$2dx\le2d^\circ h+2h\Delta d$, we find that the exclusions
can reach at most
\begin{equation}\label{eq:meshlim}
 s_F\le f_F^\circ+6\Delta c+.039h,\qquad
 s_I\le f_I^\circ+2h .
\end{equation}
Indeed $8d^\circ/(1+6d^\circ)<.039$ on the ordinary side,
and $D_1=d$ on the inverse side. The remaining terms have the
required signs by $z_0-2h>.02(1+6D_1)$.
For the first reference value the sum of these thresholds,
counting the inverse one twice, is strictly below $T_*+6c$.
Thus the two exclusions cannot cover the required case.

Now take $B^\circ=B_{\rm r}^{(0)}$ and $J$ as in \eqref{eq:fixedJ}.
We can replace $2h$ by $1.5h$ in the inverse threshold.
Only Lemma~\ref{qr21:I} needs checking. If it permits exclusion
at $s_I>f_I^\circ+1.5h$, the last comparison with $D_1=d$
would give
\[
 .28\Delta d<.5dh,\qquad d<.005,\qquad
 \Delta d<10^{-12}.
\]
Since
\[
 Y\Delta d\ge (11-2d^\circ)(e-e^\circ)
                 +(2.1-d^\circ)w+4v ,
\]
we have $Y-Y^\circ=2(e-e^\circ)+w<10^{-12}$.
Let $n$ be the integer such that $z_{\rm in}=nx/H$.
Exclusion requires $\Gamma_I\ge c+dnx$.
But $c^\circ+11e^\circ N/(Jp^\circ)=\Gamma_I$ and
\[
 \begin{aligned}
 p(c+dNx-\Gamma_I)
  ={}&(55/102+11N/J-10\Gamma_I)(e-e^\circ)\\
     &+(19/51+2.1N/J-16\Gamma_I/5)w\\
     &+(-35/204+4N/J-3\Gamma_I)v>0 .
 \end{aligned}
\]
Thus $n\le N-1$. The tolerance in Lemma~\ref{qr21:I} yields
\[
 \begin{aligned}
 s_I&\le s'\le(n+2)x/H+2\Gamma_I-k_I\\
    &\le f_I^\circ+h+\frac{N(Y-Y^\circ)}{Jp^\circ}
     <f_I^\circ+1.5h ,
 \end{aligned}
\]
since $z_I^\circ=NY^\circ/(Jp^\circ)$. This contradiction proves
the sharper threshold. As $3.039<3.99$, the required sum is
again out of reach. This proves both assertions.
\end{proof}

\subsection{Varying the number of primes}\label{sec:varyj}

For the lower bound in Proposition~\ref{qr21:meshopt} we only
used $t=1$. Consider $t$ just below one, before the permissible
inverse length increases by one prime.

\begin{proposition}\leavevmode\label{qr21:varyj}
\resultmark{Proposition}{Varying the number of prescribed primes}
In Proposition~\ref{qr21:meshopt} require equal deficits on the
marked primes also for $1-8x<t<1$. More precisely, require
the comparison to cover
\[
 \tau=p,\quad \delta=\Delta_\tau=0,\quad d_p=td,\qquad
 c(t)=c+\rho(1-t),\quad \rho=\ell/p .
\]
Write $B_{\min}^{\,\prime}(J)$ for the resulting infimum. Then
\[
 .84751332140713173719\le\inf_{J\ge1}B_{\min}^{\,\prime}(J)
       \le B_{\rm r}^{(0)},\qquad
 B_{\min}^{\,\prime}(3759460769)=B_{\rm r}^{(0)}.
\]
The interval for the infimum has length less than
$1.446\cdot10^{-16}$.
\end{proposition}

\begin{proof}
The proof of Corollary~\ref{qr21:Bfixed} includes these cases.
In the notation of Lemma~\ref{qr21:Bcount} take the entire
set of prescribed primes, $b_{\rm o}=Y$, $i=X$,
$m=0$, $r_1=r_2=X/2$, $l_A=Y/4-t\ell$ and
$l_{r_i}=r_i/4$. Indeed, with $j(t)=\alpha-c(t)$,
\[
 \frac12\big(p/6+5X/12-pj(t)\big)-X/8=(1-t)\ell/2 .
\]
The two inverse deficits together with $t\ell$ sum to $\ell$.
Only the scalar inequalities for these choices enter the lower bound.

Take $B^\circ=.84751332140713173719$ in the preceding proof,
and suppose $e>e^\circ$. Put $\eta=\Delta c+.02\Delta d$.
As $p\ge(51/19)Y$, we have
\[
 \eta\ge(.02-.172\cdot19/(4\cdot51))\Delta d
       >.00397\Delta d .
\]
For $t=1$ the sharper form of \eqref{eq:meshlim} is
\[
 s_F\le f_F^\circ+6\Delta c+\frac{8d^\circ h}{1+6d^\circ}-\eta,
 \qquad s_I\le f_I^\circ+2h-\eta .
\]
Indeed, for $m=6$ on F and $m=0$ on I we have
\[
 (1+mD_1)\Delta c+(z_0-2h)\Delta d
 \ge (1+mD_1)\eta\ge D_1\eta,
\]
since $D_1\le1$ and $z_0-2h>.02(1+6D_1)$.
For short products use
$2S_0^\circ>.02(4+7(1+2d))$ and the two identities for $S_0$
in the proof of Proposition~\ref{qr21:Bopt}.
Direct substitution gives
\[
 E^\circ+\left(4+\frac{8d^\circ}{1+6d^\circ}\right)h
 <2.45\cdot10^{-12},\qquad -E^\circ/h>4.0139134 .
\]
If $\eta\ge10^{-12}$, subtracting only $10^{-12}$ from each
threshold already makes their weighted sum less than $T_*+6c$.

Hence $\eta<10^{-12}$. The lower bound on $Y\Delta d$ in the
preceding proof, with $Y\le1/2$, gives
\[
 \begin{gathered}
 0<\Delta d<3\cdot10^{-10},\quad |\Delta c|<7\cdot10^{-12},\\
 0<p-p^\circ<10^{-9},\qquad 0<\ell-\ell^\circ<10^{-10}.
 \end{gathered}
\]
Use \eqref{qr21:Bform} at $c,d$ and put
$E=f_F+2f_I-T_*-6c$. Applying the same variation calculation
to these two functions, with zero tolerance, gives
$E\le E^\circ-3\eta$. Define
\[
 \begin{gathered}
 d_+=d^\circ+3\cdot10^{-10},\qquad
 R_-=\ell^\circ/(p^\circ+10^{-9}),\qquad
 Z_+=z_F^\circ+42\cdot10^{-12},\\
 H_+=(\Gamma_I-c^\circ+7\cdot10^{-12})/d^\circ,\quad
 D_-=1+6d^\circ(1-8h),\qquad L_+=H_+-R_-/d_++h .
 \end{gathered}
\]
Then $\rho\ge R_-$, $z_F\le Z_+$, $z_I\le H_+$, and
$.1273<\mu=z_I-\rho/d<L_+<.1275$.

Write $z_I/x=n+\theta$, $n\in\Z$, $0\le\theta<1$, and take
\[
 t=1-xy,\qquad 0<y<y_0=\frac{1-\theta}{\mu+x(1-\theta)}<8 .
\]
In Lemma~\ref{qr21:I} an integer $n'$ of prime factors must
satisfy
\[
 n'\le\frac{\Gamma_I-c(t)}{tdx}
     =n+\theta+\frac{\mu y}{1-xy}<n+1 .
\]
Thus $s_I\le(n+2)x/H+2\Gamma_I-k_I\le f_I+(2-\theta)x$.
On the ordinary side we may drop integrality and substitute
$c(t),td,k_F-2x$ in \eqref{qr21:Bform}. This gives
\[
 s_F\le f_F+x\frac{8d(1-xy)+4(dz_F-\rho)y}{1+6d(1-xy)} .
\]
These bounds apply at all heights by the comparison leading to
\eqref{qr21:Bvariation}. The short products give $s<.214$.
For the earlier long estimates the changes $|c(t)-c|<10^{-12}$,
$|td-d|<4\cdot10^{-12}$ and $10dx<5\cdot10^{-10}$ leave the
right side of \eqref{qr21:Bvariation} below $-10^{-5}$.

Let $y\uparrow y_0$. Since $y_0\ge(1-\theta)/L_+$, the upper
bound for $s_F+2s_I-T_*-6c(t)$ in the limit is at most
\[
 E+x\left(4+\frac{8d_+}{D_-}-2\theta-
            A(1-\theta)\right),\qquad
 A=\frac{6R_--4(d_+Z_+-R_-)/D_-}{L_+}.
\]
By rational substitution $0<A<2$ and
$4+8d_+/D_--A<4.0139133$. Since $x\le h$ and
$-E/h>4.0139134$, this is negative. It remains negative for
some $y<y_0$, contrary to the required exclusion. This proves
the uniform lower bound. The fixed value follows from
Proposition~\ref{qr21:meshopt} and Corollary~\ref{qr21:Bfixed}.
\end{proof}

\section{Two comparisons with a variable number of primes}\label{opt:scope}
We now determine the infimum over the number of prescribed primes.
We use the analytic results listed in~\ref{hyp:v4} throughout.
Write $B_0=2797/3300$, and let $\beta_\psi$ be the
supremum of the real parts of the zeros in the open critical strip
of a continuous unitary Hecke character over a number field.

\begin{theorem}\leavevmode\label{opt:main}
\resultmark{Theorem}{The second limiting cubic}
For every such character,
\[
 \beta_\psi\le B_{\mathrm{mom}}=B_0-e_m
   =.84751331136120025244669122113058252395\ldots ,
\]
where $e_m$ is the unique positive root of
\[
 \begin{aligned}
 61362979272-909807245319005e
 -1163912098404078375e^2\\
 {}-42096743070717843750e^3=0 .
 \end{aligned}
\]
This is the optimal continuous boundary in the separate
comparison of Proposition~\ref{qr21:Bopt} with the additional estimates
of Section~\ref{opt:moments}.
\end{theorem}

\begin{theorem}\leavevmode\label{opt:fixed}
\resultmark{Theorem}{The infimum for the original moments}
Keep the ranges of Lemmas~\ref{qr21:F} and~\ref{qr21:I} fixed. In the
integer comparison specified below the infimum over all positive
integers $J$ is
\[
  B_{\mathrm{int}}=\frac{298236094615224498773}{351895465336239448500}
     =.84751332140713176564143209732439\ldots .
\]
The same infimum holds for $J=3760094384$ alone. In particular
the original moment ranges give $\beta_\psi\le B_{\mathrm{int}}$.
\end{theorem}

\begin{theorem}\leavevmode\label{opt:secondmain}
\resultmark{Theorem}{The rational bound and its optimality}
Allow both new moments in the integer comparison below. Then
\[
 \boxed{\displaystyle
 \beta_\psi\le B_{\rm r}
   =\frac{591564554784550217293}{698000310855835588500}
   =.84751331136116281051885992717578\ldots .}
\]
The infimum over $J$ is $B_{\rm r}$, also the infimum at
$J=3760918478$. This concerns the stated estimates and the
specified comparison only.
\end{theorem}

We first prove Theorem~\ref{opt:fixed}. Only the count and the final
integer comparison change. Sections~\ref{opt:moments} and~\ref{opt:mixed}
prove Theorem~\ref{opt:main} independently of this integer optimization. In
Section~\ref{opt:second} we optimize the integer lengths again
with the two additional estimates. In these sections $e_*$
denotes the parameter in \eqref{opt:jstar}, distinct from the root
of \eqref{qr21:Bpoly}.

\subsection{Scope of the infimum}
We retain the cutoffs, the two endpoints, all the earlier estimates
and the separate height enlargements of Propositions~\ref{qr21:Bopt},~\ref{qr21:meshopt} and~\ref{qr21:varyj}. In particular $K_0=J\kappa$,
$0<\kappa\le3.679\cdot10^{-11}$, and the tolerance is $2x/H$
at height $U^H$ for each of the two final estimates. The case
of equal deficits is required at $t=1$ and $1-8x<t<1$ as in
Proposition~\ref{qr21:varyj}. The comparison must cover the family
of Lemmas~\ref{qr21:Bselect}--\ref{qr21:Bstarts}. In using \eqref{qr21:Bshortcouple} and the lower
moment bound, we retain the count proved in Lemma~\ref{opt:count}
below, including when $\tau\ne p'$. This specifies which
information from the count is available. For necessity we will
only use $\tau=p$, where the additional count vanishes.
No assertion of optimality concerns the actual zeros.

For $B=B_0-e$ define the canonical quantities
\[
 \begin{gathered}
 P=102/275+10e,\qquad Y=38/275+2e,\qquad \ell=11e/2,\\
 c=(55/102)e/P,\quad \rho=\ell/P,\quad d=2\ell/K_0,\quad
 T=23/34,\quad k=11/102-10^{-8},\quad k_i=k-2a_i .
 \end{gathered}
\]
The parameters until Section~\ref{opt:moments} are
\[
\begin{array}{c|ccc}
 i&\Xi_i&\Gamma_i&a_i\\\hline
 F&.231018&.00163456&.00915\\
 I&.2328567&.00164745&.00865
\end{array}
\qquad
\begin{aligned}
 z_F&=(\Xi_F+k_F-6c)/(1+6d),\\
 z_I&=(\Gamma_I-c)/d,\\
 g_i&=c+dz_i,\quad f_i=z_i-k_i+2g_i.
\end{aligned}
\]
Put $E=f_F+2f_I-T-6c$. Thus $f_F+4g_F=\Xi_F$ and $g_I=\Gamma_I$.
For the constructive choice put
\begin{equation}\label{opt:jstar}
 J_*=3760094384,\quad N_*=3166724508,\qquad
 e_*=\frac{(102/275)\Gamma_I}{55/102+11N_*/J_*-10\Gamma_I}.
\end{equation}
Then $B_0-e_*= B_{\mathrm{int}}$.

\section{The count and the construction}\label{opt:countsection}
Here we retain the dependence on the reduced length $\tau$ in
Lemma~\ref{qr21:Bcount}. Both signs of $\tau-P$ matter, since a change
of one in the initial inverse divisor changes the prime count by two.

\begin{lemma}\leavevmode\label{opt:count}
\resultmark{Lemma}{Dependence on the reduced length}
With $L=(1-t)\ell$ the increment $\Delta_\tau$ in \eqref{qr21:Bj} may be
taken to be
\[
 \tau\Delta_\tau=\max\{.062(\tau-P),\ .3028(P-\tau),\
                            .3861(P-\tau)-1.11L\}.
\]
\end{lemma}
\begin{proof}
Put $\mathcal D=j_{\rm red}-j_0\tau$, $h=j_0-1/2$,
$a=1/4-\delta/2$, $Z_6=z_6+\xi_6$. The middle bound is
Lemma~\ref{qr21:Bcount}. For the first, replace $j_0$ in the local
expression before \eqref{qr21:Blocal} by $\bar j=5/8-\delta/4$. Then
\[
 W+(\bar j-1/2)T_{\rm loc}-k_{\rm loc}/4+aV+
       \bar j\widehat q-Q_{\mathfrak p}\le0 ,
\]
where $T_{\rm loc},k_{\rm loc}$ denote the local $T,k$ there.
Indeed the two endpoint maxima multiplied by $5000$ in the
enumeration of Lemma~\ref{v4tail:ledger} are
\[
\begin{array}{c|rrrrrrrr}
 &T&\mathfrak f_{0,3}&\mathfrak f_2&\mathfrak f_3&
 \mathcal C_0&\mathcal C_1&\mathcal D_0&\mathcal D_1\\\hline
 \#&8&40&2&26&20&45&21&23\\
 0&-2500&0&-6250&0&0&-8750&0&-16250\\
 .0052&-2500&0&-6250&0&0&-8711&0&-16289
\end{array}
\]
The expression is affine in $\delta$. Increasing the second
indices by their periods only decreases it. For the four
remaining ranges the bound in the notation of that lemma is
\[
 1-H_1+(u_0+3)/8+.2474(-w_1+u_0+2)+5(5/8)-1<0 .
\]
We have
\[
 \bar j-j_0\ge5/8-113/204-(1/4+79/68)(.0052)>.062.
\]
Use this inequality when $T_{\rm loc}+\widehat q\ge0$,
and \eqref{qr21:Blocal} otherwise. The summation in Lemma~\ref{qr21:Bcount}
now gives $\mathcal D\ge.062(\tau-P)$ since $2.145-6h>6(.062)$.

For the last term start from the lower bound retaining $aB$
in the same proof. Add $L\ge[C_{\mathfrak p}]+B/12$ from
\eqref{VC:n20c:total} and use the identity preceding \eqref{VC:n20c:dp} to obtain
\[
\begin{aligned}
 \mathcal D+L-(h+1/3)(P-\tau)
 &\ge3\delta L+2.145G+\lambda_0/12+(A+\eta)/3+\Delta_b/4\\
 &\quad-\delta(B-[V])/2\\
 &\quad+[-2W-k_{\rm loc}/6+2w/3+(Q_{\mathfrak p}-\widehat q)/6].
\end{aligned}
\]
The last summand is at least $-2W+(2w-k_{\rm loc})/6\ge0$
since $2Q_{\mathfrak p}\le w$ and $\widehat q\le5Q_{\mathfrak p}$.
Indeed $k_{\rm loc}\le2w$ on the finite lists, this inequality
persists under the periodic changes of the second index, and
$k_{\rm loc}\le w$ on the four remaining ranges. By \eqref{v4tail:cost}
and \eqref{VC:n20c:total}, $B-[V]\le B+48[C_{\mathfrak p}]\le48L$. Since $1+21\delta<1.11$ and $h+1/3>.3861$, the result
follows for $\tau\le P$. All three estimates apply before
restricting the same family to the indicated size.
\end{proof}

\subsection{Attaining the infimum as a limit}
We use the new count only when $y\le60$. In the two remaining
ranges we use the comparison of Corollary~\ref{qr21:Bfixed}.

\begin{proposition}\leavevmode\label{opt:construct}
\resultmark{Proposition}{Construction at the first infimum}
For $J=J_*$ the comparison excludes $\beta_\psi>B_0-e$
for all $e<e_*$ sufficiently close to $e_*$.
\end{proposition}
\begin{proof}
Write $N=N_*$. Use \(K_0=Y-10^{-17}\) and \(e<e_*\) sufficiently close, as in
Corollary~\ref{qr21:Bfixed}. Retain its notation, writing \(U=U_-\) only
in the formulas below. Thus \(w=(\tau-P)/\kappa=W-U\), \(W=w_+\), \(U=(-w)_+\), \(x=\kappa/\tau\),
\(x_0=\kappa/P,\ 1/x=1/x_0+w,\ y=(1-t)/x\). We have
\[
 \begin{gathered}
 .000248<r<.000249,\quad .88966<\phi<.88969,\quad
 z_I/x_0=N+\vartheta,\qquad 0<\vartheta<10^{-5},\\
 E/x_0+.18E>-4.01163,\quad
 .00496575<d<.00496577,\quad .00092427<\rho<.00092428,\\
 \mu=z_I-\rho/d>.12735,\quad
 z_F<.311,\quad z_I+2a_I<.331,\quad
 \Xi_I-f_I-4\Gamma_I>1.22\cdot10^{-6}.
 \end{gathered}
\]
The other ranges of the parameters in Corollary~\ref{qr21:Bfixed} are unchanged,
including \(\kappa<3.679\cdot10^{-11}\), \(\tau>.3679\) and \(x<10^{-10}\).
These inequalities are strict at \(e_*\), except for \(\vartheta=0\)
there. Here $r=\{a_I/x_0\}$ and $\phi=\{z_F/x_0\}$.
The two integer parts are $87371459$ and $3138893122$.
The identity
\[
 z_I/x_0=J(\Gamma_I P-(55/102)e)/(11e)
\]
is strictly decreasing in $e$ and equals $N$ at $e_*$.
For $s_i\le S_i$ take \eqref{eq:intceil} with
$m_F=a_F$, $m_I=x\lfloor a_I/x\rfloor$. The desired
contradiction to \eqref{qr21:Blower}--\eqref{qr21:Bupper} is
$\gamma_i+\Delta_\tau>c+\rho xy+d_p z$.

For \(0\le y\le60\), \(W\le.00278y\le.18\) and all marks remain,
so \(d_p\le d(1-xy)\). By Lemma~\ref{opt:count}, \(\ell/\tau<.00094\),
\[
 \Lambda:=\Delta_\tau/x\ge
 \max\{.062W,\ .3028 U,\ .3861U-1.11(.00094)y\}.
\]
In \eqref{qr21:Bshortcouple} use
\(\xi=x(.062W+.3028\min(U,.03))\) to get
\[
 s_F+2s_I\le T+6c(t)-x\{.365W+1.78\min(U,.03)\}.
\]
After the same rounding as \eqref{eq:intceil}, use \(S_i=f_i+xq_i\),
\(\gamma_I=\Gamma_I,\ \gamma_F=g_F-xq_F/4\), where
\[
 \begin{aligned}
 M &=
 \begin{cases}
 \mathbf1_{\{.12735y+12.7W\ge1\}}& U\le r/a_I,\\
 \mathbf1_{\{y>11\}}& U>r/a_I ,
 \end{cases}\\
 q_I&=2-2r-\vartheta+M-.331W,\\
 q_F&=\begin{cases}
 0&M=1,\\
 .0375+.00247y+.248W&M=0,\ U\le r/a_I,\\
 .0375&M=0,\ U>r/a_I .
 \end{cases}
 \end{aligned}
\]
Since $E/x=E/x_0+wE>-4.01163$, it suffices to prove
\[
 q_F+2q_I-6\rho y+.365W+1.78\min(U,.03)>4.01163. 
\]
If \(M=1\), the left side exceeds
\(6-.000996-.00002-.662(.18)-6(.00092428)60>5\).
If \(M=0\) and \(U>r/a_I>.02867\), the left side exceeds
\[
 4+.0375-.000996-.00002-6(.00092428)11+1.78(.02867)>4.0265 .
\]
In the remaining case
\[
 \frac{.662-.248-.365}{12.7}<
 \frac{6(.00092428)-.00247}{.12735}.
\]
Consequently the same expression exceeds
\[
 4+.0375-.000996-.00002-\frac{6(.00092428)-.00247}{.12735}
 >4.0123.
\]

For the inverse length the ceiling in \eqref{eq:intceil} gives
\[
 z/x\le N+M-2\lfloor r-a_I U\rfloor.
\]
Indeed the additional term in the ceiling is at most
$(z_I+2a_I)w-.331W-2\lfloor r+a_Iw\rfloor$.
The available length in prime units is
\[
 \frac{\Gamma_I-c(t)+\Delta_\tau}{d(1-xy)x}
 =N+\vartheta+z_I w+\frac{\mu y+\Lambda/d}{1-xy}
 >N+.12735y+12.7 W+60.6 U .
\]
When \(U\le r/a_I\), this suffices. For \(U>r/a_I\), the same
quantity exceeds \(N+70.7U\), by minimizing
\[
 60.6U+.12735y+\frac{(.0833U-1.11(.00094)y)_+}{d}
 \ \ge\
 \left(60.6+\frac{.12735(.0833)}{1.11(.00094)}\right)U .
\]
 For \(r/a_I<U\le.04\)
the negative floor is \(-1\), and \(70.7(.02867)>2\).
If also \(M=1\), then
\(.12735(11)+60.6(.02867)>3\). For \(U>.04\),
\(60.6U>2+2a_I U\ge-2\lfloor r-a_I U\rfloor\),
and \(M=1\) again implies \(.12735y>1\). These inequalities
give the strict inverse contradiction.

For the ordinary length with \(M=1\), \(z<z_F-x\) as before.
For \(M=0\) one has \(\phi+1.5q_F+z_FW<1\), since it is bounded by
\[
 .88969+1.5\left(.0375+\frac{.00247+.248(.00278)}{.12735}\right)
 +\frac{.311(.00278)}{.12735}<1 .
\]
Thus \(z\le z_F+x(-1-\phi-z_F w)\). The positive correction
from \(w<0\) is covered by \(.3028Ux\), since \(d z_F<.3028\).
This gives
\[
 \frac4x(\gamma_F+\Delta_\tau-c(t)-d_p z)
 \ge 4d(1+\phi)+4\{d(z_F-2x)-\rho\}y+.248W-q_F>0,
\]
using \(4d(1+\phi)>.0375,\ 4(d(z_F-2x)-\rho)>.00247\).
The admissibility checks are as in Corollary~\ref{qr21:Bfixed}, since \(0<q_I<3\) and
\(0\le q_F<.063\).

For \(y>60\) keep the two arguments of Corollary~\ref{qr21:Bfixed} unchanged. In particular
\(1.01E/x_0+(.16-6\rho)60>5.21\) and
\(1.01E/x_0+.6\rho\cdot12000>2.60\).
The integer choices are at fixed limiting lengths before sending
\(e\uparrow e_*\). There is no restriction on the height of the zero.

\end{proof}

\section{Excluding all better integer choices}\label{opt:allj}
The following reduction uses the last value of $1-t$ before
another inverse prime becomes permissible. It allows the actual
cutoffs, the two heights and the initial divisors to vary. The
necessary test will involve only $J$.

\subsection{Reduction to a finite interval}
In this subsection a subscript $*$ denotes the canonical
quantities at $e_*$ with $K_{0,*}=Y_*$. Put
$h=3.679\cdot10^{-11}/P_*$ and $s_0=-E_*P_*/Y_*$.
Rational substitution in \eqref{opt:jstar} gives
\[
 4.0108<-E_*/h<4.0109,\qquad
 0<E_*+4.039h<3\cdot10^{-12}.
\]

\begin{lemma}\leavevmode\label{opt:range}
\resultmark{Lemma}{Bounds on the number of primes}
If a comparison with $e>e_*$ is successful, then
\[
 3759355546\le J\le3785758148 .
\]
Moreover $x=\kappa/p>.993h$ in the necessary equal-deficit case.
\end{lemma}
\begin{proof}
Write $u=e-e_*>0$, $w=Y-Y_*-2u\ge0$,
$v=x_c-14/25+3w/5\ge0$ as in Proposition~\ref{qr21:Bopt}.
Here $p,Y,\ell,c,d$ denote the actual quantities at $t=1$.
Then
\[
 \begin{aligned}
 p-P_*&=10u+16w/5+3v,\qquad \ell-\ell_*=11u/2+21w/20+2v,\\
 pc-P_*c_*&=(55/102)u+(19/51)w-(35/204)v .
 \end{aligned}
\]
Put $\Delta d=d-d_*$ and $\Delta c=c-c_*$. We have
\[
 \begin{aligned}
 Y\Delta d&=(11-2d_*)u+(2.1-d_*)w+4v+d(Y-K_0),\\
 p\Delta c&>-.172v,\qquad \Delta c>-.02\Delta d .
 \end{aligned}
\]
The last inequality uses $p\ge(51/19)Y$. Since
$10>2P_*/Y_*$ and $16/5>P_*/Y_*$,
\[
 x\le x_J:=Y_*/(JP_*),\qquad x\le h.
\]
At $t=1$ apply the variation argument for \eqref{eq:meshlim} with the
actual tolerance $2x/H$. The upper thresholds are
\begin{equation}\label{opt:pre}
 s_F\le f_{F,*}+6\Delta c+.039x,\qquad
 s_I\le f_{I,*}+2x-.28\Delta d/d .
\end{equation}
The second inequality here is for the final inverse estimate.
Indeed the right side of \eqref{qr21:Bvariation} gains at most $2dx$,
$D_1=d$ on I and $z_0\ge z_{I,*}>.31$.
On F use $8d_* /(1+6d_*)<.039$ and absorb $2x\Delta d$
by $z_0\Delta d$ as in \eqref{eq:meshlim}.
For the earlier estimates we can omit the last negative
term on I, with a strict loss of at least $10^{-5}$ from the
corresponding threshold. This follows from the two bounds for
$R_0$ in Proposition~\ref{qr21:Bopt}, $10dx<5\cdot10^{-10}$,
and $.21320<S_{0,*}<.21321$ for the short tests. Such a loss
alone makes the required sum impossible.

Thus $0\le E_*+4.039x-.56\Delta d/d$. This gives
$x>.993h$, $J\le\lfloor4.039/s_0\rfloor$ and
$\Delta d/d<3\cdot10^{-12}/.56$. As $d_*<.004966$, we obtain
$d<.005$, $\Delta d<3\cdot10^{-14}$ and $v<3.75\cdot10^{-15}$.
Also $Y-K_0\le Y\Delta d/d<3\cdot10^{-12}$, so that
$J\ge\lceil(Y_*-3\cdot10^{-12})/(3.679\cdot10^{-11})\rceil$.
\end{proof}

\subsection{A necessary test at the first change of inverse length}
We now eliminate the remaining real parameters. Write
$Z=z_{I,*}$, $\mu=Z-\rho_*/d_*$, and put
\[
 n=\lceil Z/x_J\rceil-1,\quad \theta=Z/x_J-n\in(0,1],\quad
 q_*=\frac{(1-\theta)x_J}{\mu+(1-\theta)x_J}.
\]
The convention at an integer is essential. Define
\[
 C_*=c_*+\rho_*q_*,\qquad D_*=d_*x_J(1-q_*).
\]
Thus $C_*+D_*(n+1)=\Gamma_I$.

\begin{lemma}\leavevmode\label{opt:test}
\resultmark{Lemma}{The first change of inverse length}
Let $m=\lfloor a_I/x_J\rfloor$ and set
\[
 \begin{aligned}
 I_J&=2\Gamma_I-k+
       \max\{(n+2+2m)x_J,(n+4+2m)a_I/(m+1)\},\\
 F_J&=\max_{l\in\mathbb Z_{\ge0}}
       \min\{\Xi_F-4C_*-4D_*l,\ (2(l+2)x_J-2k_F+\Xi_F)/3\}.
 \end{aligned}
\]
A successful comparison with $e>e_*$ requires
$F_J+2I_J\ge T+6C_*$.
\end{lemma}
\begin{proof}
Take $q=1-t$ given by $\ell q=\ell_*q_*+.2v$.
Throughout the interval of Lemma~\ref{opt:range},
$x_J\le h$ since $\lceil Y_*/(3.679\cdot10^{-11})\rceil=3759355546$.
Also $\mu>.12738$, and
\[
 0\le q\le7.86h+.2(3.75\cdot10^{-15})/\ell_*<8x.
\]
In this case let $C=c+\ell q/p$, $D=2\ell(1-q)/(Jp)$.
One has $C>C_*$ and $D>D_*$. In fact
\[
 \begin{aligned}
 p(C-C_*)&=(55/102-10C_*)u+(19/51-16C_*/5)w\\
 &\quad+(.2-35/204-3C_*)v,\\
 Jp(D-D_*)&=(11-10JD_*)u+(2.1-16JD_*/5)w
                     +(3.6-3JD_*)v .
 \end{aligned}
\]
All coefficients are positive since $C_*<.000091$,
$JD_*<.002$. This choice of $q$ is why varying the initial
cutoffs cannot remove the obstruction.

At height $U^H$, put $X=x/H$ and $s'=1-(1-s)/H\ge s$.
For $l$ prime factors \eqref{qr21:Bvariation} and its preceding necessary
inequality give $\gamma\ge C+Dl$ even on dropping
$(H-1)(\alpha-\gamma)$. On I this forces $l\le n$. Hence
\[
 s_I\le s'\le(n+2+2\lfloor a_I/X\rfloor)X+2\Gamma_I-k .
\]
The right side increases on each interval of constant floor.
The successive endpoint values at $X=a_I/j$ decrease with
$j$, proving the bound $I_J$. In particular it would be
incorrect to assume the maximum always occurs at $x_J$.
On F use $s'+4\gamma\le\Xi_F$ twice, first with the lower
bound for $\gamma$ and then in $s'+k_F-2\gamma\le(l+2)X$.
This gives $F_J$.

The earlier tests remain below these bounds. More explicitly
$|C-c_*|<10^{-12}$ and $|td-d_*|<5\cdot10^{-12}$ by the
preceding estimates and $q<8h$. The earlier long tests retain
a loss $>10^{-5}$ in \eqref{qr21:Bvariation}, and the short tests give
$s<.214$. In contrast $I_J\ge f_{I,*}-x_J$ by taking $X=x_J$,
and $F_J\ge f_{F,*}-10^{-9}$ by taking
$l=\lfloor z_{F,*}/x_J\rfloor$. The necessary sum is at
least $T+6C$, proving the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{opt:fixed}]
For clarity we give the exact finite calculation. Write
$r=\{a_I/x_J\}$. Then $(n+2)/(m+1)>36$ and
\[
 I_J\le f_{I,*}+x_J(2-\theta-\min\{2r,36(1-r)\}).
\]
Allowing real $l$ in Lemma~\ref{opt:test} gives
\[
 F_J-f_{F,*}\le
 \frac{8d_*(1-q_*)x_J+4(d_*z_{F,*}-\rho_*)q_*}{1+6d_*(1-q_*)}
 <.039x_J+.0025q_* .
\]
Since $6\rho_*>.0025$, it follows that
\begin{equation}\label{opt:sieve}
 s_0J+2\theta+2\min\{2r,36(1-r)\}\le4.039.
\end{equation}
As $s_0J>4.0108$, it suffices to retain
$\theta\le.015$ and either $r\le.008$ or $r\ge.999$.
For the final maximum use the floor and ceiling of
\[
 \frac{\Xi_F+k_F-6C_*-2x_J}{x_J+6D_*},
\]
the intersection of the two affine functions. The following
counts use only rational numbers.
\[
 \begin{array}{lr}
 \text{Integers in Lemma~\ref{opt:range}}&26402603\\
 \text{After the two fractional part tests}&3549\\
 \text{After \eqref{opt:sieve}}&458\\
 \text{After Lemma~\ref{opt:test}}&0
 \end{array}
\]
For reproduction, for each $J$ form $r$ by reducing
$J a_I P_*/Y_*$ modulo one. For $\theta$ reduce $J ZP_*/Y_*$
in the same way and replace zero by one. Discard in the order
just given. Among the 458 integers the largest value of
$(F_J+2I_J-T-6C_*)/x_J$ occurs at $3761321806$ and is
less than $-.00339$. The calculation is given in
\texttt{sieve.py}. This contradicts Lemma~\ref{opt:test}.
Proposition~\ref{opt:construct} gives the opposite inequality
by letting $e\uparrow e_*$, proving both infimum assertions.
\end{proof}

\section{Enlarging the moment ranges}\label{opt:moments}
The old comparison is particularly sensitive to the upper
bound for $\gamma_I$. Increasing it makes the ordinary
moment more restrictive. We therefore increase the initial
divisor on the ordinary side at the same time. The two
modifications below are independent.

\begin{proposition}\leavevmode\label{opt:change}
\resultmark{Proposition}{Refined ordinary and inverse estimates}
The estimates and uniformity assertions of
Lemmas~\ref{qr21:F} and~\ref{qr21:I} hold with the following respective
parameters, keeping $x\le10^{-10}$, the length subtraction
$10^{-8}$ and the tolerance $2x$:
\[
 \begin{array}{c|ccc}
       &\Xi_i&\Gamma_i&a_i\\\hline
  F&.231018&.0016338&.009173\\
  I&.2328567&.0016478&.00865
 \end{array}
\]
In particular the ordinary estimate trades a smaller upper
bound on $\gamma_F$ for a longer initial divisor.
\end{proposition}

\subsection{The ordinary sum}
We give the changes to the proof of Lemma~\ref{qr21:F}.
The only change to the polynomial $f$ is on its first
positive interval. The two later intervals, the function
$\beta$ and the polynomial $f_R$ for the single-prime return remain the same.

\begin{proof}[Proof of Proposition~\ref{opt:change} for F]
Use $\tau=11/204-.0016338$, $s_*=4(\tau+\bar G)=.2244828$
throughout the large-$G_0$ estimates and the return,
including the definition before \eqref{qr21:Fentry}. Use $a_F=.009173$ in the initial
transfer and split the interval of the first calculation
also at $a_F+.007667=.016840$. The lower bounds
$T_0/2-a_F>.0928$ and $T_0>.2091$ persist. For
$t=(a-a_F)/(a_1-a_F)$ on $[a_F,a_1]$ take
\[
 10^8 f(a)=507942+1394656t-33656t^2-2536t^3+122t^4+11t^5.
\]
The value at $a_1$ matches the second polynomial. On all
three positive pieces $0<f'<.62$ by the derivative coefficients
in the Bernstein basis.

Use the following values in place of \eqref{qr21:Fblocks}, with the
same endpoints and the same order of the two derivative bounds.
\begin{center}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rr|rrrrr}
\toprule
$a_{\rm left}$&$a_{\rm right}$&$\Delta$&$c_{\max}$&$m_1$&$m_0$&$f_l$\\
\midrule
 .033160&.033400&.0007214&.0013309&40.201&40.201&.0179314\\
 .033400&.033700&.0006971&.0012865&43.998&43.998&.0180565\\
 .033700&.034000&.0006669&.0012313&49.169&49.169&.0182129\\
 .034000&.034200&.000637&.0011765&52.945&52.945&.0183691\\
 .034200&.034350&.0006172&.0011401&56.268&56.268&.0184732\\
 .034350&.034460&.0006024&.001113&58.897&58.897&.0185513\\
 .034460&.034530&.0005916&.0010932&60.572&60.572&.0186085\\
 .034530&.034569&.0005847&.0010806&61.479&61.479&.0186449\\
 .034569&.034800&.0005809&.0010736&57.864&53.063&.0186651\\
 .034800&.035000&.0005525&.0010218&63.313&58.001&.0187852\\
 .035000&.035200&.0005293&.0009795&69.716&63.893&.018889\\
 .035200&.035350&.0005073&.0009395&74.758&68.662&.0189928\\
 .035350&.035500&.0004916&.0009109&80.547&74.12&.0190705\\
 .035500&.035600&.0004766&.0008837&84.374&77.82&.0191482\\
 .035600&.035700&.0004671&.0008662&88.707&81.953&.0191999\\
 .035700&.035750&.0004578&.0008494&90.661&83.891&.0192517\\
 .035750&.035800&.0004533&.0008413&92.968&86.101&.0192775\\
 .035800&.035850&.0004489&.0008332&95.324&88.363&.0193034\\
 .035850&.035866&.0004445&.0008254&95.881&88.948&.0193292\\
 .035866&.035880&.0004432&.0008229&96.117&89.277&.0193375\\
 .035880&.035925&.000442&.0008208&96.88&90.348&.0193447\\
 .035925&.035970&.0004382&.0008139&97.652&91.436&.0193679\\
 .035970&.036120&.0004345&.0008072&100.285&95.183&.0193912\\
 .036120&.036260&.0004227&.000786&102.828&98.851&.0194686\\
 .036260&.036400&.0004126&.0007676&105.452&102.682&.0195408\\
 .036400&.036530&.0004032&.0007508&107.963&106.386&.0196129\\
 .036530&.036620&.0003952&.0007365&109.742&109.033&.0196798\\
 .036620&.036691&.00039&.0007275&111.169&111.169&.0197261\\
\bottomrule
\end{tabular}
\end{center}
For the two derivative bounds use \eqref{qr21:Framp} with the right
endpoint and the largest allowed increment. The coefficient
of $t$ in the integral for $m_1$ gives the weight $2t$.
The 56 differences, multiplied by $a_+-a_1$, are positive.
For the final integral, using the three polynomials gives
\[
 \begin{aligned}
 I_e&=\int_{a_F}^{a_+}f(a)(2+\beta'(a))\,da-12\varepsilon
  =\frac{48339899295006603633893}{14332679772000000000000000},\\
 d_*&=f(a_+)-.000470-\varepsilon=.0192928799 .
 \end{aligned}
\]
Here $\varepsilon=10^{-10}$. At $a_*=x\lfloor a_+/x\rfloor$
the integrand is bounded by $2.26$ on the omitted interval.
Thus $\bar G-I_*(a_*)+3\varepsilon<.000461$ and
$.392(.000461)<.390(.000470)$. This gives \eqref{qr21:Fendmin} from
\eqref{qr21:Fmin} in the large radical case. For \eqref{qr21:Fentry} we have
\[
 (1-2d_*)\bar G-I_e-d_*(T_0-2a_+-.139-b_0)
    <.00038983<C-5\varepsilon,\qquad C=.0003899 .
\]
In particular the return starts with the same upper bound $C$.

For completeness, the finite calculations of Section~\ref{qr21:Farithmetic}
use the new first interval, the displayed table and $s_*$
above. On each rectangle expand in the two unit variables.
For a polynomial $\sum p_{ij}u^iv^j$ of bidegree $(m,n)$
use the coefficients
\[
 b_{ab}=\sum_{i\le a,\,j\le b}p_{ij}
   \frac{\binom ai\binom bj}{\binom mi\binom nj}.
\]
For sums take the larger degree in each variable and for
products add the corresponding degrees, as in Section~\ref{qr21:Farithmetic}.
With the denominators cleared as there, lower bounds for
the incoming differences and the return upper differences are
$.000020$ and $.00494$. Those for $Q_d$, $dP(Q_s)$ and the
two alternatives of \eqref{qr21:Fresbounds} are, in order,
\[
 .0000051,\qquad .0000040,\qquad .0000022,\qquad .000156.
\]
The nine incidence inequalities have differences $>.000026$.
For $G_0\le.002365$ the terminal comparison for $F_a$ exceeds
$.00030$. On the positive polynomial pieces the lower bound for
$A_a(f)$ exceeds $.000000037$. The two comparisons involving
$\mathcal L_1$ exceed $.0000032$. These calculations consist of 197023
positive coefficients or scalars. In particular all required
error allowances in Section~\ref{qr21:Farithmetic} hold. To justify $J_{\rm p}=J_*$
after \eqref{qr21:Fqd}, use the proof of Lemma~\ref{VC:n20f:in}.
Through $a_1$ one has $D+z>.98$. In the last interval first take
$u_0=J_*-.16d$ since $D+z>.84$. The preliminary comparisons give
\[
 B_i(u_0)\le B_i(J_*)+6(.16)d/h_+< Z_*-10^{-6}\quad(i=a,b),
 \qquad B_a(J_*)>.70m.
\]
They imply $D_l<Z_*\le D+z$ for $D_l<.98m$, so one may take
$J_{\rm p}=J_*$ also on this interval. The final return
integral is unchanged and exceeds $C$ by $3.729\cdot10^{-7}$.
The same terminal contradiction and the fixed-count argument
of Section~\ref{qr21:ordinary} now give the assertion.
\end{proof}

\subsection{The inverse sum}
We extend the first four return intervals to smaller remaining
lengths. This requires revisiting the admissible orders and
the minimum height. We keep the polynomial in \eqref{qr21:Ipoly} and the
coefficient $.00077$ in the triangular estimate.

\begin{proof}[Proof of Proposition~\ref{opt:change} for I]
In Lemma~\ref{qr21:Icommon} and \eqref{qr21:Ihyp} replace $.00164$ by $.00140$.
Thus the lower bound on $\max\{g_0,C_1-u_3/6\}$ in \eqref{qr21:Ihyp}
gives $g>.00140$. This suffices in the common-neighbor estimate
since $x<10^{-6}g$ and $x\lfloor g/x\rfloor>0$. In particular
$2dg+x\le(2d_\circ+10^{-6})g$ as before.
In \eqref{qr21:Iends} of Lemma~\ref{qr21:Iorder} and in the bisection following \eqref{qr21:Iinterpolate}
require $t_1>.00068$. The two order inequalities are unchanged,
and $L_1\le M_0<1/2$ gives
$\max(2,1+\lfloor L_1/t_1\rfloor)\le736$.
This replaces $667$ for the auxiliary moment order $k$.
At fixed $x$ the powers of the prime sums are separately bounded.

Test \eqref{qr21:Ivertices} at both length endpoints and the four vertices
\[
 (.213,.001),\quad(.213,.0016478),\quad
 (.2262655,.0016478),\quad(.2288567,.001).
\]
All the strict inequalities persist. Use $s_e=.2262655$ in
the integral estimate and at the start of the return. With
$v_1=.16666666s_e$ the integrals in the proof of
Lemma~\ref{qr21:Iaccumulate} satisfy
\[
 \begin{aligned}
 v_1&>.03771091,\qquad I_*(v_1)>.00073375862,\\
 2\int_{.00865}^{a_b}\omega(p(u;v_1))p(u;v_1)\,du
  &>.00000872215 .
 \end{aligned}
\]
The polynomial bounds on the whole rectangle are unchanged.
Use
\[
 b_0=.001382649,\quad A_0=.000691316,\quad
 C_0=.000691319,\quad W=.03771091 .
\]
The two expressions in \eqref{qr21:Imaximum} at $s_e$ are less than
$.000691313163$ and $.000681894544$. The edge derivatives
have the signs proved there, since the bounds on the
derivatives and $a_*$ are unchanged. Thus \eqref{qr21:Imaximum} holds.
Now $A_0+.121X<C_0$ and $b_0-2C_0=11\cdot10^{-9}$, with
$X=10^{-10}$. This proves \eqref{qr21:Iapex} and preserves the lower
bound for $B-2\mathcal G$ on return.

Replace \eqref{qr21:Icases} by the following six cases.
\begin{equation}\label{opt:qr21:Icases}\begin{array}{c|cccc}
 i&W_-&h_+&C&m\\\hline
1&.03770891&.00000100&.000691319&14475\\
2&.03770391&.00000600&.000691083&14473\\
3&.03768291&.00002700&.000689903&14320\\
4&.03757991&.00013000&.000684947&13920\\
5&.03713991&.00057000&.000660639&12640\\
6&.03510000&.00247000&.000556799&10800\\
\end{array}\end{equation}

In \eqref{qr21:Icutoffs} require $H>.78001$. With the local meaning of
$J$ in \eqref{qr21:Isubst}--\eqref{qr21:Ilengths} take
\[
 H_-=.78001,\qquad J>\max(.00140,V_0+X).
\]
At the sixth root we still have $H>.78$, $2J-v-10^{-8}>0$ and
\[
 (H+D)/2>(.78001+1-.2288567-.0205)/2>.76 .
\]
Also
\[
 (C_0+4X)/.28<.00247,\quad W-(C_0+4X)/.28-X>.03510 .
\]
At each change of case
$C-C_0+.237\min(W-W_{-,{\rm prev}}-X,h_{+,{\rm prev}})
\ge10^{-9}$. Consequently \eqref{qr21:Ipartialsum} holds. Both preceding
sequences needed in the bisection exist since the stopping
indices decrease.

Use $\Delta=.0000025$ and the recursion of \eqref{qr21:Iinterpolate}.
At every trial include the breakpoints of \eqref{qr21:Ipiece}.
The difference in \eqref{qr21:Iinteger} is quadratic in the crossing integer,
so the endpoints and the integers adjacent to an interior
minimum suffice. Check all crossing integers at the final
ordinates. The nine preliminary and 80628 return intervals
give 179820 affine pieces with 14738107 integer comparisons.
The lower bounds for the six endpoint differences of
Section~\ref{qr21:Iarithmetic}, in the order there, are
\[
 .00694,\quad .0733,\quad .449,\quad .000723,\quad
 .00542,\quad 9.48\cdot10^{-11}.
\]
The normalised difference at every integer exceeds
$4.34\cdot10^{-9}$. The two differences in \eqref{qr21:Ishorttests} exceed
$.00530$ and $1.96\cdot10^{-12}$. Those in \eqref{qr21:Iextrashift} exceed
$.00233$, the next cutoff differences exceed $.0000668$ and
the two in \eqref{qr21:Isubstitute} exceed $.00353$ and $.00383$.
The exact sums replacing \eqref{qr21:Isums} are
\begin{equation}\label{opt:qr21:Isums}\begin{array}{r|cc}
m&T_m&T_m-C\\\hline
14475&.0006913250021425&.0000000060021425\\
14473&.0006910928456275&.0000000098456275\\
14320&.0006900739380050&.0000001709380050\\
13920&.0006850660201125&.0000001190201125\\
12640&.0006615599688775&.0000009209688775\\
10800&.0005591476891775&.0000023486891775\\
\end{array}\end{equation}

In every case $T_m-C-4.5X\ge5.5521425\cdot10^{-9}$.
Thus the two alternatives in Lemma~\ref{qr21:Iinduction} lead to
$-4x\le\mathcal G\le C+.5x-T_m<-4x$ by \eqref{qr21:Ireversecut} and \eqref{qr21:Ipartialsum}.
All orders and counts are bounded at fixed $x$, so the same
argument gives uniformity in a neighborhood of the limiting
lengths.
\end{proof}

\section{The new limiting equation}\label{opt:mixed}
We now combine Proposition~\ref{opt:change} with the selection in
Section~\ref{qr21:contact}. We retain the original estimates for shorter
products, including the two enlarged-height tests in the
proof of Lemma~\ref{qr21:Bstarts}.

\begin{proof}[Proof of Theorem~\ref{opt:main}]
Use the canonical parameters with $K_0=Y$ and take
$\Xi_i,\Gamma_i,a_i$ from Proposition~\ref{opt:change}. Define
\[
 z_F=\frac{\Gamma_F-c}{d},\qquad
 z_I=\frac{\Xi_I+k_I-6c}{1+6d},\qquad
 g_i=c+dz_i,\quad f_i=z_i-k_i+2g_i .
\]
Now $g_F=\Gamma_F$ and $f_I+4g_I=\Xi_I$. Writing $P_m$ for
the polynomial in Theorem~\ref{opt:main}, substitution gives
\[
 \begin{aligned}
 11eP f_F&=Y(\Gamma_F P-55e/102)+11eP(2\Gamma_F-k_F),\\
 P(Y+66e) f_I&=\Xi_I P(Y+22e)-4(55/102)eY-44eP k_I,\\
 11eP(Y+66e)(f_F+2f_I-T-6c)&=P_m(e)/5303203125000000 .
 \end{aligned}
\]
The polynomial decreases strictly on $e>0$. Modulo $31$ it
has degree three and no root. In particular $e_m$ has degree
three. The displayed decimal in Theorem~\ref{opt:main}, with
its last digit rounded down, gives opposite signs on substituting
$B_0$ minus this decimal and $B_0$ minus the next one in the
last place. At the root one obtains
\[
 \begin{gathered}
 .22448267<f_F<.22448268,\quad .22626584<f_I<.22626585,\\
 \Xi_F-f_F-4g_F>1.28\cdot10^{-7},\qquad
 \Gamma_I-g_I>8.69\cdot10^{-8}.
 \end{gathered}
\]

For the interpolation fix all these values at $e_m$ and put
$\lambda=.55\rho$, $\omega=d(1-6d)$, $u=1-t$. Then
\[
 S_i=f_i+4\lambda u,\quad \gamma_i=g_i-\lambda u,\quad
 Z_i=z_i+6\lambda u .
\]
We have $S_i<.23$, $.001<\gamma_i\le\Gamma_i$,
$S_i+4\gamma_i\le\Xi_i$ and $Z_i<.33$. Moreover
\[
 \begin{aligned}
 S_F+2S_I-T-6(c+\rho u)&=.6\rho u,\\
 \gamma_i-c-\rho u-(d-\omega u)Z_i
  &=\{\omega z_i-\rho-(1+6d)\lambda\}u+6\omega\lambda u^2.
 \end{aligned}
\]
The linear coefficients on F and I exceed $.000049$ and
$.000062$, respectively. For $e<e_m$ sufficiently close to
$e_m$ choose $\max(.13826,11e/d)<K_0<38/275+2e$, where $d$
on the left is still evaluated at $e_m$. Both $c(t)$ and
$d(t)$ of Lemma~\ref{qr21:Bcount} now decrease strictly at the two
endpoints, hence for all $t$. All differences are strictly
positive on the closed interval.

Choose $J$ so large that the rounding errors in the two
moment inequalities are smaller than these differences, as
in Lemma~\ref{qr21:Binter}. If $\beta_\psi>B_0-e$, then \eqref{qr21:Bcouple}
gives $s_i\le S_i$ for at least one of the two lengths.
Use $m_F=a_F$, $m_I=x\lfloor a_I/x\rfloor$ and
\[
 z=x\left\lfloor(s_i+k-2m_i-2\gamma_i)/x\right\rfloor .
\]
Then $z\le Z_i+2x$ and $2z<1-s_i$. The lower bounds on $s_i$
in \eqref{qr21:Bcouple} apply. Use \eqref{qr21:Blower} on the common family of
Lemmas~\ref{qr21:Bselect}--\ref{qr21:Bstarts}. For the upper bound \eqref{qr21:Bupper} apply
Proposition~\ref{opt:change}, with the same factors and omissions.
As in \eqref{qr21:Bneed} this gives
\[
 \gamma_i+\Delta_\tau\le c(t)+d_p z-\delta s_i
                      \le c(t)+d(t)z ,
\]
a contradiction. Take the scale limit first, then let $e\uparrow e_m$.
The finite-order case, norm twists and descent from $F(\mu_{12})$
are identical to Theorem~\ref{qr21:B}. This proves the assertion
at every height.

For optimality in the continuous comparison use \eqref{qr21:Bvariation} at
$e_m$ with $(A,L)=(\Gamma_F,0)$ on F and
$(A,L)=(\Xi_I/4,1/4)$ on I. Thus $R_0\le0$ and
$z_0>.30$. For the old ordinary moment the sloping inequality
gives
\[
 R_0\le (1+2d)(\Xi_F-f_F-4g_F)/4-.000046d
        <-1.95\cdot10^{-7}.
\]
The old inverse moment is contained in the new one. For
the earlier ranges of Proposition~\ref{qr21:Bopt} use
$d<.004967$, $k_{\rm old}-k_i\ge-.00671$ for the corresponding
difference of initial length constants, and
$f_F+4g_F>.2310178$, $f_I+4g_I=.2328567$.
The earlier upper bounds $.230236$ and $.232570$ give
$R_0<-10^{-5}$ on both sides. The short maximum remains
below $.214$ at the reference point. The signs in \eqref{qr21:Bdirection}
and the two short-product comparisons are unchanged since
$c<.000091$, $d<.004967$ and $2S_0>16(.02)$ there.
Consequently for $e>e_m$ the two exclusions cannot reach the
pair $(f_F+6\Delta c,f_I)$ with the required sum. This proves
the continuous optimality statement.
\end{proof}

\section{The integer optimum for the enlarged moments}\label{opt:second}
We now allow Proposition~\ref{opt:change} as well as the original
moments. The restrictions on $\kappa$, the two tolerances and
the use of \eqref{qr21:Bshortcouple} are exactly those in Section~\ref{opt:scope}.
The active upper bound for $\gamma$ is now on the ordinary side.
We first exhibit the new integer choice and then give a
second finite calculation covering all $J$.

\begin{proof}[Proof of Theorem~\ref{opt:secondmain}, construction]
Write $J=3760918478$, $N=3139113448$ and put
\[
 e_\dagger=\frac{(102/275)\Gamma_F}{55/102+11N/J-10\Gamma_F}.
\]
Use $e<e_\dagger$ sufficiently close to $e_\dagger$ and
$K_0=Y-10^{-17}$. Use the formulas of Section~\ref{opt:mixed} with
$d=11e/K_0$, and $x,x_0,W,U,y$ as in Section~\ref{opt:countsection}. This time put
\[
 r=\{a_I/x_0\},\quad \phi=\{z_I/x_0\},\quad
 z_F/x_0=N+\vartheta,\quad 0<\vartheta<10^{-5}.
\]
As in the proof of Proposition~\ref{opt:construct}, $z_F/x_0$ is decreasing and equals $N$
at the limiting value. Substitution and continuity give
\[
\begin{gathered}
 .000555<r<.000556,\quad .904408<\phi<.904409,\\
 \lfloor a_I/x_0\rfloor=87390619,\qquad
 \lfloor z_I/x_0\rfloor=3167415386,\\
 .00496655<d<.00496656,\quad .00092442<\rho<.00092443,\quad
 \mu=z_F-\rho/d>.12458,\\
 \Xi_F-f_F-4g_F>1.29\cdot10^{-7},\quad
 \Gamma_I-g_I>8.69\cdot10^{-8},\quad E/x_0+.18E>-2.07159 .
\end{gathered}
\]
Again $\kappa<3.679\cdot10^{-11}$, $W\le.00278y$,
$x<10^{-10}$, $x_0/x<1.01$, and $d_p\le d(1-xy)$ for $y\le60$.

For $0\le y\le60$ put
\[
 \begin{gathered}
 M=\mathbf1_{\{.12458y+12.7W\ge1\}},\quad
 q_F=2-\vartheta+M-.311W,\\
 q_I=\begin{cases}
 .037833+.0025306y,&M=0,\\
 0,&M=1 .
 \end{cases}
 \qquad S_i=f_i+xq_i,\qquad
 \gamma_F=\Gamma_F,\quad\gamma_I=g_I-xq_I/4 .
 \end{gathered}
\]
These parameters satisfy both moment conditions since $q_F\le3$
and $0\le q_I<.059$. Use $\xi=.062Wx$ in \eqref{qr21:Bshortcouple}.
The excess required in units of $x$ is $-E/x<2.07159$.
For $M=1$ we have $q_F+2q_I-6\rho y+.365W>2.6$.
For $M=0$ this expression exceeds
\[
 2-10^{-5}+2(.037833)-
 \frac{6(.00092443)-2(.0025306)}{.12458}>2.07174 .
\]
Thus at least one $s_i\le S_i$.

On F, \eqref{eq:intceil} gives $z/x\le N+M$ since $z_F<.311$. But
\[
 \frac{\Gamma_F-c(t)+\Delta_\tau}{d(1-xy)x}
 =N+\vartheta+z_Fw+\frac{\mu y+\Delta_\tau/(dx)}{1-xy}
 >N+.12458y+12.7W.
\]
On I the ceiling in \eqref{eq:intceil} gives
\[
 z\le z_I+x(-1-\phi-z_Iw+2L),\qquad
 L=-\lfloor r-a_IU\rfloor .
\]
Indeed $\phi+2r+1.5q_I+(z_I+2a_I)W<1$. For $M=1$ use
$W<.18$, $z_I+2a_I<.331$. For $M=0$ the left side is at most
\[
 .904409+2(.000556)+1.5(.037833)
   +\max\{1.5(.0025306)/.12458,.331/12.7\}<.993.
\]
If $L>0$, then $U>r/a_I>.064$ and
$(.3028/d-z_I)U>2+2a_IU\ge2L$. Hence
$\Delta_\tau\ge dx(z_I U+2L)$ in all cases. Substitution yields
\[
 \frac4x(\gamma_I+\Delta_\tau-c(t)-d_pz)
 \ge4d(1+\phi)+4\{d(z_I-2x)-\rho\}y-q_I>0,
\]
since the first two coefficients exceed $.037833$ and
$.0025306$. This contradicts \eqref{qr21:Blower}--\eqref{qr21:Bupper} in either case.

For $60<y<12000$ take $S_F=f_F+.08xy$, $S_I=f_I$,
$\gamma_i=g_i$. The increase is at most $9.6\cdot10^{-8}$.
The two lengths are bounded above by $z_F+.08xy$ and $z_I+x$,
respectively. With $\omega=d(1-6d)$ use
\[
 \begin{gathered}
 E+(.08-6\rho)xy>0,\quad
 \omega z_F-\rho-.08d>.00017,\quad \omega z_I-\rho>d/60 .
 \end{gathered}
\]
For $y\ge12000$ use Section~\ref{opt:mixed} with $u=xy$ at the
current parameters. In \eqref{eq:intceil} we have $z\le Z_i+x$.
The linear coefficients exceed $.000049>d/12000$ and
$E+.6\rho xy>0$. This finishes the construction, with
$e\uparrow e_\dagger$ only after the scale limits.
\end{proof}

\subsection{The necessary comparison}
We use the same notation as in Section~\ref{opt:allj}, with reference
values now taken at $e_\dagger$, $K_0=Y_*$ and the two lengths of
Section~\ref{opt:mixed}. The restriction $1-8x<t<1$ is important.
For the new lengths the first change at $\theta=0$ would require
$(1-t)/x>8$. We use a fixed value below that change.

\begin{proof}[Proof of Theorem~\ref{opt:secondmain}, optimality]
Suppose $e>e_\dagger$. Put $h=3.679\cdot10^{-11}/P_*$,
$x_J=Y_*/(JP_*)$, $s_0=-E_*P_*/Y_*$. Here
\[
 -E_*/h>2.0707,\qquad 0<E_*+2.078h<7.3\cdot10^{-13}.
\]
The variation argument in Lemma~\ref{opt:range}, now with the
constant upper bound on F and the sloping one on I, gives
\[
 s_F\le f_{F,*}+2x-.28\Delta d/d,\qquad
 s_I\le f_{I,*}+3\Delta c+.039x .
\]
Indeed $D_1=d$ on F, $z_{F,*}>.31$, while on I
$z_{I,*}-2h>.02(1+3D_1)$ and $8d_* /(1+6d_*)<.039$.
The old F and I estimates have $R_0<-1.95\cdot10^{-7}$ and
$R_0<-2.64\cdot10^{-7}$, respectively. For the former use
the old sloping bound, for the latter the old constant bound.
All still earlier estimates have $R_0<-10^{-5}$ as in
Section~\ref{opt:mixed}. Thus even allowing $10x/H$ error, the
old estimates fall short by more than $10^{-7}$ with the
negative term $-.28\Delta d/d$ omitted. The short tests also
fall short by \eqref{qr21:Bdirection} and the two comparisons for $S_0$.
Consequently
\[
 0\le E_*+2.078x-.28\Delta d/d .
\]
As in Lemma~\ref{opt:range}, $x>.996h$, $\Delta d<3\cdot10^{-14}$,
$v<3.75\cdot10^{-15}$ and $Y-K_0<3\cdot10^{-12}$. Hence
\[
 3759356092=\left\lceil\frac{Y_*-3\cdot10^{-12}}{3.679\cdot10^{-11}}\right\rceil
 \le J\le \lfloor2.078/s_0\rfloor=3772576083 .
\]

Put $n=\lceil z_{F,*}/x_J\rceil-1$ and $\theta=z_{F,*}/x_J-n$.
Here $x_J\le h$ since $\lceil Y_*/(3.679\cdot10^{-11})\rceil=3759356092$.
At $t=1$ put $R=(n+1)/J\ge z_{F,*}P_*/Y_*>.83$.
Then $c_*+2\ell_* R/P_*\ge\Gamma_F$. The variation of $c$
alone need not be positive. Using $dx=2\ell/(Jp)$, we obtain
\[
 \begin{aligned}
 p(c+dx(n+1)-\Gamma_F)
 &=P_*(c_*+2\ell_*R/P_*-\Gamma_F)\\
 &\quad+(55/102+11R-10\Gamma_F)u\\
 &\quad+(19/51+2.1R-16\Gamma_F/5)w\\
 &\quad+(-35/204+4R-3\Gamma_F)v>0 .
 \end{aligned}
\]
All three coefficients are positive and $u>0$. Thus
$s_F\le(n+2)x_J+2\Gamma_F-k_F=f_{F,*}+(2-\theta)x_J$.
Combining with the bound for I gives the first test
\begin{equation}\label{opt:secondtest}
 s_0J+\theta\le2.078,\qquad 0<\theta<.0073.
\end{equation}
Now take $q_*=7.9x_J$, $C_*=c_*+\rho_*q_*$,
$D_*=d_*x_J(1-q_*)$. Since $z_{F,*}-\rho_*/d_*<.12459$,
\[
 \frac{\Gamma_F-C_*}{D_*}
  =n+\theta+\frac{7.9(z_{F,*}-\rho_*/d_*)}{1-7.9x_J}<n+1.
\]
For $\ell q=\ell_*q_*+.2v$ we have
$q\le7.9h+.2(3.75\cdot10^{-15})/\ell_*<8x$.
The two strict variations of Lemma~\ref{opt:test} apply again.
Indeed the extra $.2v$ in $\ell q$ contributes $.2v$ to
$p(C-C_*)$ and $-.4v$ to $Jp(D-D_*)$, leaving both positive.
The same bound for $s_F$ therefore holds at $t=1-q$.

On I put $m(X)=\lfloor a_I/X\rfloor$ and define
\[
 A(X)=\max_{l\in\mathbb Z_{\ge0}}\min\left\{
 \Xi_I-4C_*-4D_*l,\
 \frac{2(l+2+2m(X))X-2k+\Xi_I}{3}\right\}.
\]
For fixed $l$ on each interval of constant $m(X)$ the second
entry increases with $X$. At the points $a_I/j$ its values
decrease with $j$. With $X=x/H$ this proves the necessary test
\begin{equation}\label{opt:lasttest}
 (n+2)x_J+2\Gamma_F-k_F+
  2\max\{A(x_J),A(a_I/(m(x_J)+1))\}\ge T+6C_* .
\end{equation}
As in Lemma~\ref{opt:test}, earlier estimates cannot enlarge
these bounds. For example, $A(x_J)\ge f_{I,*}-10^{-9}$
by taking $l=\lfloor z_{I,*}/x_J\rfloor$, and the changes
to the earlier estimates are below $10^{-9}$.

Use the two integers adjoining
\[
 \frac{\Xi_I+k-6C_*-(2+2m(X))X}{X+6D_*}
\]
in each evaluation of $A$. Of the $13219992$ integers in
the interval, $48133$ pass \eqref{opt:secondtest}. None pass
\eqref{opt:lasttest}. The largest difference of its left and right
sides divided by $x_J$ occurs at $3762830168$ and is less
than $-.00169$. The exact rational calculation is in
\texttt{second.py}. This completes the proof.
\end{proof}
\paragraph{Reproduction.}
The accompanying calculation files use integer or rational arithmetic.
The scripts \texttt{local.py}, \texttt{bounds.py} and
\texttt{sieve.py} check the count, the construction and the
necessary tests. The two moment directories contain the
finite calculations for Proposition~\ref{opt:change}. The file
\texttt{mixed.py} checks the polynomial, root interval and
active constraints. An independent enumeration of the two
necessary tests by arithmetic progressions is given in
\texttt{progressions.py}. These calculations assume the analytic
estimates invoked in the proofs.

\section{Two transfers and the quadratic bound}\label{pnew:section}
In this section we use the square divisor retained in the proof
of Lemma~\ref{qr21:Fkeep} to prescribe a second product of primes.
On the inverse side we separate the vertex of the admissible
region from the point of evaluation of the return integral.
The comparison in Section~\ref{pnew:proof} uses the same family
of twists as Section~\ref{qr21:contact}.

\begin{theorem}\leavevmode\label{pnew:bound}
\resultmark{Theorem}{The quadratic bound at every height}
Using the results of Section~\ref{intro:inputs}, for every continuous
unitary Hecke character of a number field we have
\[
 \boxed{\displaystyle
 \beta_\psi\le B_{\rm q}=\frac{2797}{3300}-e_{\rm q}
 =.84751324253948267237156574413902535208\ldots ,}
\]
where $e_{\rm q}$ is the positive root of
\begin{equation}\label{pnew:polynomial}
 P_{\rm q}(e)=16705756707-266580055556375e-10361698871218750e^2 .
\end{equation}
\end{theorem}

For the two estimates in this section take
\begin{equation}\label{pnew:parameters}
 \begin{array}{c|cccc}
 i&\Xi_i&\Gamma_i&a_i&\epsilon_i\\\hline
 F&.231047&.0016365&.009175&.000006\\
 I&.23285309&.001649458&.00865&10^{-8}
 \end{array}
\end{equation}
Thus the central prime length after removing $2a_0$ is
$s+11/102-2\gamma-2a_0-\epsilon_i$.
Write $\delta_F=\epsilon_F=.000006$ in the ordinary estimate.
We take $\epsilon_I=10^{-8}$ in the inverse estimate and retain
$\varepsilon=10^{-10}$ and $\eta=10^{-8}$ in the internal comparisons.

\subsection{Two successive transfers in the ordinary moment}\label{pnew:ordinary}
In this subsection we enlarge the range of the ordinary moment in
Proposition~\ref{opt:change}. We use the three operations of
Section~\ref{qr21:Fdiv}. On returning the prime divisors, we apply
the summation in Lemma~\ref{qr21:Fpartial} a second time to a sum in
which a prescribed square divisor has survived. This gives a lower
bound for the number of higher tuples on an additional interval of
lengths.

\begin{lemma}[Ordinary moment with two successive returns]\leavevmode
\label{pnew:F}
\resultmark{Lemma}{Ordinary moment with two successive returns}
Assume the results in~\ref{hyp:v4}. Use the factors and character
conditions of Lemma~\ref{qr21:F}. Put
\begin{equation}\label{pnew:Fdata}
\begin{gathered}
 \Xi_F=.231047,\quad \Gamma_F=.0016365,\quad a_F=.009175,\quad
 \delta_F=.000006,\\
 s\ge .2120,\quad 0\le\gamma\le\Gamma_F,\quad s+4\gamma\le\Xi_F,\quad
 \theta_0=11/204,\quad\theta=\theta_0-\gamma,\\
 D_0=1-s,\qquad G_0=s/4-\theta,\qquad
 0<x\le\varepsilon=10^{-10},\quad 0\le a_0\le a_F,\\
 z_0=n_0x,\quad n_0\in\Z_{\ge0},\qquad
 |z_0-(1.5s-2G_0-\delta_F-2a_0)|\le2x .
\end{gathered}
\end{equation}
For a product $B_0$ of two ordinary factors of total length $D_0$
and prime sums $Q_i$ of length $x$ we have
\[
 \sum_{0<q_u\le U}\left|B_0(u)\prod_{i=1}^{n_0} Q_i(u)\right|^2
 \le U^{3/4+D_0/4+z_0/2-G_0+o(1)}.
\]
One may replace $\lceil h_\circ/x\rceil$ sums by one ordinary
or inverse factor of length $0<h_\circ\le\varepsilon$, with
the common scale, weight and omissions of Lemma~\ref{qr21:F}.
The same uniformity holds, retaining $z_0$ on the right.
\end{lemma}

\begin{proof}
We argue by contradiction, using the notation of
Section~\ref{qr21:ordinary}. We give the changes to the proof there,
including all the numerical data replacing those of
Proposition~\ref{opt:change}. We verify the rational inequalities at
the end of the proof.

\textit{Initial transfer.}
The number $\eta=10^{-8}$ in the estimates on a contributing class
is unchanged. The subtraction $\delta_F$ in \eqref{pnew:Fdata} gives
\[
\begin{aligned}
 \tau&=\theta_0-\Gamma_F,\qquad T_0=4\tau-\delta_F-4\varepsilon>.2091,\\
 -4x&\le z_c-(1.5s-2G_0-\delta_F)\le6\varepsilon,\quad z_c<.33890,\\
 P_{\rm in}-G_0-1&\ge T_0/2-a_F>.0928,\qquad
 .75s-z_c/2-G_0\ge\delta_F/2-3\varepsilon>0 .
\end{aligned}
\]
Here $z_c=z_0+2a_{\rm in}$ as in Section~\ref{qr21:Fdiv}.
Thus both zero frequencies are excluded. The identities
\eqref{qr21:Ftransfer} and the count \eqref{qr21:Fcount} are
unchanged. In Section~\ref{qr21:Frad} use
\[
 V=1+2\tau-\delta_F-4\varepsilon-3a-\beta(a).
\]
For $G_0\le .002365$ use $\bar G=.002365$, $a_*=x\lfloor.0284/x\rfloor$
and the terminal value $.0151$ as before. The last inequality is
\[
 (1-2\cdot.0151)\cdot.002365-.0151(T_0-2\cdot.0284)+3\varepsilon<0 .
\]

\textit{Increasing the divisor.}
For $G_0>.002365$ put
\[
\begin{gathered}
 \bar G=\Xi_F/4-\theta_0,\quad s_*=4(\tau+\bar G)=.224501,\quad
 a_*=x\lfloor a_+/x\rfloor,\\
 a_1=.034569,\quad a_T=.035834,\quad a_t=.035880,\quad a_+=.036680,\\
 q(v)=.092v+.0071v^2+.0399v^3,\qquad
 \beta(a)=q\bigl((a-a_1)_+/(a_+-a_1)\bigr).
\end{gathered}
\]
Set $f=I_*=0$ for $a<a_F$. On the three remaining pieces use the
following coefficients of $10^8f$ in ascending powers of the affine
parameter from $0$ to $1$, taking right-hand values at the joins.
\[
\begin{array}{c|rrrrrr}
 {[a_F,a_1]}&508042&1394538&-33650&-2535&122&11\\
 {[a_1,a_t]}&1866528&68157&-173&-26&-1&0\\
 {[a_t,a_+]}&1934485&41330&-95&-7&0&0
\end{array}
\]
Write $a_b=a_+-.000004$. For $a_F\le a\le a_+$ put
\[
 I_*(a)=\int_{a_F}^a f(t)(2+\beta'(t))\,dt-10\varepsilon-.000000202 .
\]
Replace \eqref{qr21:Fmin} and \eqref{qr21:Fendmin} by the respective
requirements
\begin{equation}\label{pnew:Fmin}
\begin{aligned}
 d_i&\ge f(a)-.562E-1.25L_1-.000440\,{\bf1}_{a\ge a_b}
                       &&(a_F\le a<a_*),\\
 d_i&\ge f(a)-.000440-.23E-1.20L_1 &&(a=a_*).
\end{aligned}
\end{equation}
When the first inequality fails, use the second or the third
operation. For the second operation beginning at $a\ge.03316$ use
$d_i\ge f(a)-\Delta-.17E-1.20L_1$, $c'\le c_{\max}$ and $f(a)>f_l$.
The constants for these estimates and \eqref{qr21:Framp} are as follows.
\begin{center}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rr|rrrrr}
\toprule
$a_{\rm left}$&$a_{\rm right}$&$\Delta$&$c_{\max}$&$m_1$&$m_0$&$f_l$\\
\midrule
.03316&.0334&.0007311&.0013487&44.565&44.565&.0179314\\
.0334&.0337&.0007067&.0013042&47.378&47.378&.0180566\\
.0337&.034&.0006766&.001249&51.632&51.632&.0182129\\
.034&.0342&.0006466&.0011942&54.876&54.876&.0183691\\
.0342&.03435&.0006268&.0011578&57.788&57.788&.0184732\\
.03435&.03446&.000612&.0011307&60.12&60.12&.0185513\\
.03446&.03453&.0006011&.0011108&61.614&61.614&.0186085\\
.03453&.034569&.0005943&.0010982&62.427&62.427&.0186449\\
.034569&.0348&.0005905&.0010912&59.167&54.993&.0186652\\
.0348&.035&.0005613&.0010381&63.971&59.237&.0187852\\
.035&.0352&.0005377&.0009951&69.725&64.434&.018889\\
.0352&.03535&.0005156&.0009548&74.311&68.708&.0189928\\
.03535&.0355&.0005&.0009263&79.635&73.665&.0190705\\
.0355&.0356&.0004851&.0008992&83.175&77.051&.0191482\\
.0356&.0357&.0004756&.000882&87.209&80.86&.0192\\
.0357&.03575&.0004664&.0008654&89.035&82.652&.0192517\\
.03575&.03579&.000462&.0008573&90.698&84.244&.0192775\\
.03579&.03581&.0004585&.000851&91.465&84.998&.0192982\\
.03581&.03583&.0004568&.0008479&92.348&85.838&.0193086\\
.03583&.035834&.0004551&.0008448&92.44&85.945&.0193189\\
.035834&.03586&.0004547&.0008442&92.883&86.531&.019321\\
.03586&.03588&.0004526&.0008402&93.193&86.963&.0193344\\
.03588&.0359&.0004509&.0008372&93.506&87.398&.0193447\\
.0359&.035925&.0004492&.0008342&93.898&87.946&.0193551\\
.035925&.03595&.0004472&.0008305&94.294&88.5&.019368\\
.03595&.03597&.0004452&.0008268&94.612&88.947&.0193809\\
.03597&.03612&.0004436&.0008239&97.054&92.407&.0193912\\
.03612&.03626&.000432&.000803&99.418&95.809&.0194686\\
.03626&.0364&.000422&.0007851&101.866&99.377&.0195408\\
.0364&.03653&.0004129&.0007686&104.214&102.839&.019613\\
.03653&.03662&.0004051&.0007547&105.881&105.319&.0196799\\
.03662&.03668&.0004002&.0007459&107.011&107.011&.0197262\\
\bottomrule
\end{tabular}
\end{center}
To verify \eqref{qr21:Framp}, take
$v=(a_{\rm right}-a_1)/(a_+-a_1)$ and
$H=\min(c_{\max},a_+-a_{\rm right})/(a_+-a_1)$.
For $a_{\rm left}<a_1$ bound both means, after multiplication by
$a_+-a_1$, by $q'(\max(0,v+H))$. Otherwise integrate $q'(v+tH)$
against $2t\,dt$ and $dt$. The resulting upper bounds are
$q'(v+2H/3)+.0399H^2/6$ and $q'(v+H/2)+.0399H^2/4$.

We give the new integral estimate in the induction of
Lemma~\ref{qr21:Fincrease}. For $a<.03316$ a longer step ends before
$a_1$ and its integral is at most $.04c'<.046c$. Otherwise put
\[
 b_i=\Delta\widehat\beta,\quad B_1=.262(m_1+2),\qquad
 h_1=\min(c_{\max},a_+-a_{\rm left}).
\]
For a completed step $b_i\le(m_0+.0001)c'$ and $c'\le1.0001c$.
Since $0<f'<.524$ on the open pieces above $.03316$, the integral
of $(f(t)-f(a))(2+\beta'(t))$ over the step is at most $B_1(c')^2$.
The two scalar inequalities needed are
\[
 1.0001\max\{24\Delta+B_1h_1,\ (m_0+3.0001)\Delta-f_l+B_1h_1\}<.046 .
\]
For $b_i\le22c'$ use only $(2c'+b_i)d_i$. For $b_i>22c'$ use
$1.20(3c'+b_i)\le1.25(2c'+b_i)$. In both cases
\[
 (2c'+b_i)f(a)+B_1(c')^2-(3c'+b_i)d_i
 \le (.255E+1.25L_1)(2c'+b_i)+.046c .
\]
For single-prime steps beginning at $a\ge a_b$, monotonicity of
$\widehat\beta$ and $0\le\beta'<112$ bound the additional error by
\[
 .000440\sum_{a\ge a_b}(2x+\Delta\widehat\beta)
 \le .000440\cdot114(.000004+\varepsilon)<.000000202 .
\]
The rounding errors in Section~\ref{qr21:Fforward} still total less
than $2\varepsilon$, since $f<.020$ is increasing on the positive
part. With $T_*=2(a_+-a_F)+.139+2\varepsilon$ we have
$.562T_*<.110$ and $1.25T_*<.243$. Hence in
\eqref{qr21:Fintegral} and \eqref{qr21:Fbalance} we obtain
\begin{equation}\label{pnew:Fbalance}
 \begin{aligned}
 I_i&\ge I_*-.110E-.243L_1-.046C_f,\\
 k&\ge .890E+.210\max(L_1,C_f)+(y+b)/2 .
 \end{aligned}
\end{equation}
Indeed $.5-.00005-.046-.243>.210$ and $D_f\le\min(C_f,L_1)$.
The first line may be strengthened by $8\varepsilon$ on the positive
part. The remaining two lines of \eqref{qr21:Fbalance} persist.

\textit{Selection at a given class.}
Throughout Sections~\ref{qr21:Fforward}--\ref{qr21:Fchoice} the
bounds to use are
\[
\begin{gathered}
 \bar G<.003842,\quad G<2\cdot.003842,\quad
 \rho<.001925,\quad v<.00129,\quad k<.01539,\\
 E+C_f+4\rho<.007685,\quad s+y<.24645,\quad
 C_f+c+4\rho<.007682670\quad\text{at a longer step}.
\end{gathered}
\]
For the induction use $I_i\ge0$ and the direct inequality
\[
 \widehat G\le G_0-I_i-E/2-y/4-b/2-.49995 C_f-2\rho .
\]
At a contributing class $\widehat G\ge-3x$ gives the bound on
$E+C_f+4\rho$ since $2\bar G+.0001\cdot.007685+10\varepsilon<.007685$.
At a third operation $3\delta\le3v\le\widehat G+5x$ gives
$2(\rho+\delta)\le\bar G+5x$. The upper bounds involving $k$ and
$Q+h$ use $I_*\ge-2030\varepsilon$ and
$\bar G+2030\varepsilon<.003842$. The exceptional pairs are negligible
by the proof of Lemma~\ref{qr21:Fincrease}, using $H>1-6\cdot.001925$,
$D\le.7880$ and $z\le.33890$.

For $Q\le W$ use the proof of Lemma~\ref{qr21:Fselection} starting
at $.02688$ in place of $.02690$. In its notation,
\[
\begin{aligned}
 D_f-.45395C_f&\le.54605L_1,\qquad .243+.54605+.04<.840,\\
 F_a(d)&\le .1144E+.840L_1,\qquad F_a'(d)<-.71\quad(0\le d\le f(a)).
\end{aligned}
\]
For $c<10^{-6}$ and $\delta<10^{-7}$ the inequality
$A_a(f)>0$ and $A_a'<-.89$ give the first line of
\eqref{pnew:Fmin}, since $.89\cdot.562>.5$ and $.89\cdot1.25>1$.
For $c<10^{-6}$ and $\delta\ge10^{-7}$ we may remove the part
supported on the sixth root. For $c\ge10^{-6}$ the same projection
as in \eqref{qr21:Fproject} gives
\[
 C_f+c+4\rho\le2(\bar G+\eta)+.0001\cdot.007685<.007682670 .
\]
If $a\le .02688$, then $a+c'\le.02688+1.0001\cdot.007685<a_1$.
Otherwise take
\[
 d_0=\begin{cases}
 .01706+.616(a-.03316),&a<.03316,\\
 f(a)-\Delta,&a\ge.03316 ,
 \end{cases}\qquad
 B_0=T_0+2\bar G-2a-\beta .
\]
Here $B_0$ is the scalar of Section~\ref{qr21:Fchoice}.
With $P_0=2(\bar G-I_*-d_0B_0+\eta)$, $C_0(a)=P_0/(1+2d_0)$,
the tests are
\[
\begin{gathered}
 0<d_0<f(a),\quad F_a(d_0)>0,\quad B_0>0,\\
 .52+.17X<.890,\quad1.20X<.210\quad(X=B_0,B_0+P_0),\\
 a+C_0(a)+\varepsilon<
 \begin{cases}
  a_1,&a<.03316,\\ a_+,&.03316\le a<a_T,\\
  a_++ .000746,&a\ge a_T ,
 \end{cases}
 \\ C_0(a)+\varepsilon<c_{\max}\quad(a\ge.03316).
\end{gathered}
\]
Consequently $d_i\ge d_0-.17E-1.20L_1$. With
$\lambda=\bar G-G_0$, the two tests involving $X$ and
\eqref{pnew:Fbalance} give $c\le C_0(a)-1.84\lambda$ by the two
successive substitutions in the proof of Lemma~\ref{qr21:Fselection}.
For $a\ge a_T$ this gives
\[
 s-6\min(a+c',a_*)\ge s_*-6a_+-4\cdot.000746/1.84>2x.
\]
In the terminal case $a=a_*$ use
$F_a(f(a)-.000440)>F_a(f(a)-.0004002)>0$
and the derivative bound to obtain the second line of
\eqref{pnew:Fmin}. For the small-$G_0$ terminal case use
$F_a(.0151)>0$ and $F_a(d)\le0$ as before.

At a completed step in the table the three upper bounds on the
removed length are $.192$, $.07825-2\lambda$, $.072$ for
$a<a_1$, $a_1\le a<.03597$, $a\ge.03597$, respectively.
For the first two test $(3+m_0)c_{\max}+\varepsilon$ against
$.192,.07825$, using $1.84(3+m_0)>2$ in the second case.
For the last test $(3+m_0)(a_+-a_{\rm left})+\varepsilon<.072$.
The available lengths follow as in Section~\ref{qr21:Fforward} from
$D+z>.98$ through $a_1$ and thereafter from
$z>s/2-a_++ .0028-6x$.

Now suppose $Q>W$ and the required bound on $d_i$ fails.
For $a\le.03067$ or the small-$G_0$ terminal case use
$\mathcal L(a,0)>0$ in \eqref{qr21:Froom}. For larger $a$ put
$d_b=.019325$. We need $\mathcal L(a,d_b)>0$ only for
$a\le a_b$. Indeed $\partial_d\mathcal L>0$, and for $a\ge a_b$
we already have $f(a)\le .01975713<d_b+.000440$.
Thus $d<d_b$ also at $a=a_*$. This argument avoids any need
to deduce the second inequality of \eqref{pnew:Fmin} from the first.

For the application of the proof of Lemma~\ref{qr21:Fcomplement} use
$K_1=C_f+\varepsilon$, $\sigma=0$, $v<.00129$, $\gamma_1\le.003842$,
$S\le.24645$ and $w>.022$. In that proof $T>5\gamma_1$,
$c<.24645/6+.027\cdot.020+4\varepsilon<.042$, and
$S'\le.24645$, $H'-S'>.75$ imply $S'<.30H'$. In the proof of $9K_1<2w$
the opposite inequality would give
\[
 a\le4.5(.007685+\varepsilon)<.03459,\qquad
 m-D-6W\ge .2120-6a-12(\bar G+\eta)+12(.49995)(2a/9-\varepsilon)>2x .
\]
Here we are in the alternative $m-D-6W\le2x$ of
Section~\ref{qr21:Fchoice}. We have $H-S>.75355$, $T>.06$ and
$w>.03067-.007685>.022$. This last lower bound suffices in the
proof of Lemma~\ref{qr21:Fcomplement}, since $w-v>K_1$ and
$K_1<2w/9$. The ordinary length estimates in
Section~\ref{qr21:Frad} use
\[
\begin{gathered}
 m>1-6(.001925+.00129)=.98071,\quad
 .98071-.911-10\varepsilon>9(.007685+\varepsilon),\\
 Y_0-C_f\ge a_F-.007685-.00129>.00005 .
\end{gathered}
\]

Use \eqref{qr21:Froomnew} with $.210$ in place of $.200$ and
\[
 d_c=\begin{cases}
 .010323(a-.03067)/(a_1-.03067),&a\le a_1,\\
 .010323+.00148(a-a_1)/(a_+-a_1),&a\ge a_1 .
 \end{cases}
\]
With $\mathcal L_1,b_1,D_c$ as in \eqref{qr21:Finterpolation},
the new inequalities are
\[
\begin{gathered}
 \min\{\mathcal L_1(a,d_c),\mathcal L_1(a,d_b)\}>2000\varepsilon,\qquad
 N_0-V+V(1-2d_b)^3>0,\\
 b_1-48D_c(d)<1.04(12\cdot.210-48d)\qquad(0\le d\le d_c).
\end{gathered}
\]
Concavity excludes $d_c\le d\le d_b$. For $d<d_c$ the divided
difference gives $E+\max(L_1,C_f)\le1.04(d_c-d)$, hence
\[
 Q\ge2\{a-v-1.04(d_c-d)-d\bar n\}.
\]
Use this in place of \eqref{qr21:Fqd}, together with
\eqref{qr21:Fqa}, \eqref{qr21:Fqb} and \eqref{qr21:Fupper}, in
the respective cases of Lemma~\ref{qr21:Fselection}. The four
inequalities of \eqref{VC:n20f:gaps} exclude all of them.
For $J_{\rm p}=J_*$ use the argument after Proposition~\ref{opt:change}.
When $D+z>.84$ first take $J_*-.16d$. The estimates
$B_i(J_*)+6(.16)d/h_+<Z_*-10^{-6}$ and $B_a(J_*)>.70m$
then give $D_l<Z_*$ for $D_l<.98m$.
This completes the induction up to the last class of
Lemma~\ref{qr21:Fincrease}, with the new constants.

\textit{Changing the exponent.}
Keep $h_t,\omega_t,b_t,t_0,I'$ of Section~\ref{qr21:Freturn}.
We have $0\le\omega_t<.000746$. In the integral over the last,
possibly incomplete step use $h_t$ in place of $c'$ and split at
$b_t=22h_t$. For the intervals beginning at or above $a_T$ the tests are
\[
\begin{aligned}
 \max\{24\Delta,(m_0+3)\Delta-f_l\}+B_1(a_+-a_{\rm left})&<.046,\\
 \Delta&\le.000440+.18(a_+-a_{\rm right}-\varepsilon).
\end{aligned}
\]
The rounding term is at most $\Delta x$. Using the $8\varepsilon$ improvement after \eqref{pnew:Fbalance},
$\Delta x<\varepsilon$, $f'<.62$ and
$I_*(a_+)-I_*(a_*)\le2.26\varepsilon$, we obtain
\[
\begin{aligned}
 I'&\ge I_e-.110E-.243L_1-.046(C_f+h_t),\\
 d_i&\ge d_*-.80h_t-.23E-1.20L_1,\\
 I_e&=I_*(a_+)-2\varepsilon
     =\frac{23775106159607934368381}{7055470223250000000000000},\\
 d_*&=f(a_+)-.000440-\varepsilon=.0193171299 .
\end{aligned}
\]
For $h_t=0$ the bound on $d_i$ follows from \eqref{pnew:Fmin}.
With the same $\zeta=.724$ take
\[
\begin{gathered}
 w_h=a_+,\quad b_0=.000806,\quad C=.000400,\quad
 p_R=.07978,\quad q_R=.896,\\
 \sigma(r)=p_Rr-q_Rr^2,\qquad \alpha=2+p_R-q_R\omega_t .
\end{gathered}
\]
The removal of length $t_0+\mathcal D$ is possible, since
\[
\begin{aligned}
 t_0+\mathcal D&\ge.0028-.22\cdot.007685-7\varepsilon-b_0>0,\\
 \mathcal D+6h_t&\ge T_0-2a_+-.139+2I_e-b_0-12\varepsilon
            -.22(\bar G-I_e+3\varepsilon)/.39>0,\\
 B_t-b'&\le2\theta_0+\Xi_F/2-\delta_F+6\varepsilon
      -2(a_+-\varepsilon)-.139+114\varepsilon-b_0+\varepsilon<.012,\\
 \mathcal D&\le B_t-b'+\alpha\omega_t<.013,\qquad z_t-m_t>0.
\end{aligned}
\]
As before truncate $d_i$ at $.020$ in this operation. Then
\[
 (d_*-d_i)\mathcal D
 \le .013(.80h_t+.23E+1.20L_1)+.020\cdot6h_t .
\]
Apply \eqref{qr21:Fcount} before returning the distinguished divisor.
In the calculation of \eqref{qr21:Fentry}, the coefficients of
$E,h_t$ are at most
\[
 -.5+.110+d_*+.23\cdot.013<-.367,\qquad
 -.5+.046+.80\cdot.013+.020\cdot6<-.18 .
\]
For $D_f\le\min(C_f,L_1)$ keep the negative coefficient of $L_1$,
so that
\[
 (.243+.013\cdot1.25-.276)L_1+.276D_f-.45395C_f-2\rho
 \le-.18C_f-2\rho .
\]
It follows that
\begin{equation}\label{pnew:Fentry}
\begin{aligned}
 G_{\rm in}&\le C_i+\varepsilon-(1-2d_*)(\lambda+y/4+b/2)-.367E\\
 &\qquad-.18(r_0-\omega_t)-(.5+\alpha d_*)\omega_t,\\
 C_i&=(1-2d_*)\bar G-I_e-d_*(T_0-2a_+-.139-b_0)
     <.000399960<C-5\varepsilon .
\end{aligned}
\end{equation}
Here $r_0\le C_f+c_t+\rho<.007685$.
The two origin estimates at the end of Section~\ref{qr21:Freturn}
hold by $b_0-2C-4\varepsilon>.000005$, $2-\alpha+2\alpha d_*>0$
and $.2120/2-w_h-b_0/2-C-3\cdot.007685-1.5\cdot.000746>0$.

\textit{Single-prime returns.}
In \eqref{qr21:Fstate}--\eqref{qr21:Fshort} use
\[
\begin{gathered}
 r_{\max}=.01155,\quad w_l=.035570,\quad
 s_l=.222820,\quad s_h=.234550,\quad s_J=.224432,\\
 f_R(r)=.019185-.3956r-2.63r^2,\qquad
 I_R(r)=\int_0^r(2+\sigma'(u))f_R(u)\,du .
\end{gathered}
\]
Initially $w_0+\omega_t-r_0\ge a_*-2\cdot.007685>.0213$.
Projecting only for the upper estimates, as in \eqref{qr21:Fshort},
gives $G^\dagger\ge-3x$. Thus \eqref{pnew:Fentry} yields
\[
\begin{aligned}
 \lambda+y/4&\le\rho_0=(C+3\varepsilon)/(1-2d_*)<.000417,\qquad
 E<.001095,\\
 .18(r_0-\omega_t)+\alpha d_*\omega_t&\le C+3\varepsilon,\qquad
 \Delta_D/4+\Delta_z/2\le C+3\varepsilon,\\
 B^\dagger&\le b_0+2r_0-m_t\\
 &\le b_0+2(C+3\varepsilon)/.18+
       (2-\alpha-2\alpha d_*/.18)\omega_t+x<.00535 .
\end{aligned}
\]
We have $w_l+x\le w_0\le w_h$, $s_l<s_*-4\rho_0$,
$\Xi_F+4\rho_0+4(C+3\varepsilon)<s_h$, $s_J<s_*-8d_*\rho_0$.
Assuming $d_j\ge f_R(r_j)$ at preceding steps, summation by parts
gives $\sum_j t_jd_j\ge I_R(r)-I_R(r_0)-.02x$. Use
\[
 I_R(r_0)\le.18(r_0-\omega_t)+\alpha d_*\omega_t,\qquad
 2I_R(r)\ge\sigma(r).
\]
Exactly as in Section~\ref{qr21:Fsingle}, we obtain
\[
\begin{aligned}
 G^\dagger&\le C-I_R(r)-.367E-(1-2d_*)\lambda-\Delta_D/4-\Delta_z/2,\\
 B^\dagger-2G^\dagger&>.000005+2I_R(r)-\sigma(r)\ge.000005,\qquad
 w^\dagger>.02401 .
\end{aligned}
\]
The second origin in the single-prime return is excluded by
$(s_l-6r)/2-w_h-.000746+r-.00535/2-C>3x$.

As in Lemma~\ref{qr21:Fearly} suppress the daggers in the upper
estimates. Assume $d=d_i<f_R(r)$. The proof up to the exclusion of
$Q\le W$ applies with $\widehat G=G-\zeta L$, $\widehat w=w_h-r-2\varepsilon$
and
\[
\begin{gathered}
 .367E+.724L+3v+dB'\le C-I_R(r)+5x,\quad
 L+v<.00056,\quad v<.000135,\quad m>.92,\\
 0\le k_R<.00295,\qquad .850<n<.93<H-v,\qquad n'-D-z>.025,\\
 \kappa_d=(1-2d)/.724-2d,\quad
 d\bar n_R+\kappa_d(C-I_R+5\varepsilon)+2\eta<\widehat w/2.
\end{gathered}
\]
In particular the bound for $Q\le W$ is impossible even at $d=0$.
The upper estimates \eqref{VC:n20f:rupper} imply
\[
 Q+h\le 2(w_h-r)+4C+4(.93)f_R(r)+8\varepsilon<\min(.151,m-D).
\]
Use $\mu_R=0$, $\Lambda_R=C-I_R(r)+\eta$ throughout, and put
\[
\begin{gathered}
 \mathcal J=[.00660,.00830),\qquad \mathcal K=[.00650,.00830),\\
 d_R=\begin{cases}
 .011834-1.215r,&0\le r<.00660,\\
 .003967-1.32(r-.0065),&.00660\le r<.0074,\\
 .00277-.13(r-.0074),&.0074\le r<.0082,\\
 .002659-.536(r-.0082),&.0082\le r\le.01155,
 \end{cases}
 \quad
 d_T=\begin{cases}
 .00391-.65(r-.0065),&r\in\mathcal J,\\
 d_R,&r\notin\mathcal J .
 \end{cases}
\end{gathered}
\]
For $d\le d_R$ and $r<.0074$, take
$Q\ge Q_d=2(\widehat w-E-L-v-nd)$ by \eqref{VC:n20f:op}.
For $d\le d_R$ and $r\ge.0074$, use the incidence argument
of Lemma~\ref{qr21:Fearly} with
\[
 k=30,\qquad
 g_0=\widehat w-(C-I_R(r)+10\varepsilon)/.367 .
\]
Indeed $g\ge\widehat w-E-L-v\ge g_0$, $d_R<.002894$ and $g_0>.002$.
The two inequalities in \eqref{qr21:Ftail} exclude both alternatives
of \eqref{qr21:Iincidence}.

For $d_T<d<f_R(r)$ set $\gamma_1=\widehat G-dB'$,
$c_*=(\gamma_1+\eta)/(2d)$ and $c=x\lfloor c_*/x\rfloor$.
Use the proof of \eqref{qr21:Fearlybound} with these parameters.
In the case $r\in\mathcal K$, $d<.004$, take
\[
 q_K=\begin{cases}.0205,&r<.0074,\\ .01995,&r\ge.0074.\end{cases}
\]
The required inequalities are
\[
 \begin{aligned}
 c_*&<q_K<.35(s_l/2-w_h-2r-.000746)\le .35T,\\
 \nu&\ge\widehat w-(C-I_R+5\varepsilon)/.362-1.862\cdot.004>q_K .
 \end{aligned}
\]
Otherwise $c_*<T/3-2\gamma_1/3-2v-2\eta$ and $c_*<T/3$.
For $\nu\ge c$ apply Lemma~\ref{qr21:Fpartial}.
For $\nu<c$ return the entire complement as in
Section~\ref{qr21:Fsingle}, with $K_1=\varepsilon$ and $\sigma=0$.
The contradiction to \eqref{qr21:Fcomptest} follows from
\[
 \ell(s_*-6w_h-12C+12I_R)+24d(\widehat w-1.862d)>2100\varepsilon
\]
by concavity and the tests at $d_R,f_R$. Thus
\[
 Q\ge Q_s=s_*-6r+6C+.000015-3\sigma(r)-2d\bar n_R-3\Lambda_R/d .
\]

\textit{A second return of prescribed primes.}
It remains to treat $d_R<d\le d_T$, so $r\in\mathcal J$.
The original estimate for the count of the transformed higher
tuples will exclude small values of the new prime deficit. For
the larger values we use a second prescribed product on that same
class.

Put $b=.008$, $d_+=.0064$, $d_-=.00318$, $N_1=.84$ and
\[
 \xi=\begin{cases}.68,&r<.0074,\\1.3,&r\ge.0074,\end{cases}
 \qquad c_f=.01869-\xi(r-.0074)-1.7(d-d_R),\qquad
 c=x\lfloor c_f/x\rfloor .
\]
Here $c_f$ denotes the prescribed real length before rounding.
The estimates on this interval give
\[
\begin{gathered}
 n\le\bar n_R<.900,\qquad .0025<d<d_+,\quad
 .017<c_f-\varepsilon\le c\le c_f<.01995<.35T,\\
 2dc_f>\Lambda_R-(d_+-d)b,\qquad
 2dc\ge\gamma_1+\eta-(d_+-d)b-2dx .
\end{gathered}
\]
Use the notation $p'=p/(p,b_6)$, $\omega=\log_U q_{(p,b_6)}$,
$f_1=(u_2u_3u_4u_5)/p'$, $\nu=\log_U q_{f_1}=Q-w+\omega$.
With $H_1=H-6v-6c$, $S_1=H_1-D$, $Y=w-\omega-c$ and
$T_1=S_1/2-Y$, the bounds used below are
\begin{equation}\label{pnew:Fsecond}
\begin{aligned}
 v\le v_m&=(C-I_R+5\varepsilon)/3<.000053,\qquad
 E\le E_m=(C-I_R+5\varepsilon)/.367<.00043,\\
 \nu&\ge\widehat w-(C-I_R+5\varepsilon)/.362-1.8d>.022,\\
 \nu-Y&\ge c_f-\varepsilon-2(C-I_R+5\varepsilon)/.724-1.8d\\
 &>4(d_-N_1+d_+b)+20\varepsilon,\\
 .009&<\widehat w-E_m-v_m-c_f\le Y\le w_h-r-c_f+\varepsilon<.013,\\
 n_1&:=H_1-2Y\le H-2\widehat w+2E_m-4(c_f-\varepsilon)<N_1,\\
 S_1&\le s_h-6r-6(c_f-\varepsilon)<.085,\qquad
 S_1-6Y\ge s_l-6w_h-6v_m>.002,\\
 T_1&\ge s_l/2-w_h-2r-2c_f-3v_m-2\varepsilon>.021 .
\end{aligned}
\end{equation}
Indeed $Q\ge2(w-L-v-nd)$, $\nu-Y=Q-2w+2\omega+c$ and
$.367E+.724L+3v\le C-I_R+5\varepsilon$.
In particular $w-\omega>c+\varepsilon$ and
$H-6v-2Q>.92-2(.151)>4c$.

Suppose that $g\le S/2-3c-(.5+d_+)b$. Use the argument of
Lemma~\ref{qr21:Fkeep} up to the estimate of the transformed radical,
with the present bounds \eqref{pnew:Fsecond}. We detail the changes.
Prescribe $p'=p_1 e$ with $e$ a product of single primes of length
$c$ in total. Choose the factorization $p_1f_1e$ and the factors of
$p_1$ before enlarging the positive inner sum. As in
Lemma~\ref{qr21:Fpartial} order the factorizations at each product
independently of the free variable, and retain a contributing part.
Keep the omission at the fixed sixth root. Discard prime sums of length
\[
 t=x\left\lfloor (B'+2c+3v-\omega-b)/x\right\rfloor,\qquad
 \widetilde b=B'+2c+3v-\omega-t\in[b,b+x).
\]
Since $2c>b+x$ and $2c+3v-b<T$, we have $0<t<z$.
The lower exponent and the two differences at zero frequency satisfy
\[
\begin{aligned}
 \mathcal B&=H-w-c-v-\gamma_1+2dc+(.5-d)(\widetilde b-3v+\omega),\\
 \mathcal B-(H-6v-Q)
  &=\nu-\omega-c+5v-\gamma_1+2dc+(.5-d)(\widetilde b-3v+\omega)>0,\\
 \mathcal B-(D+z-t+4c+g)
  &\ge S/2-3c-g-(.5+d_+)b+\eta-2x>0 .
\end{aligned}
\]
Here $\nu>.022$, $\gamma_1<.000159$ and $b>3v$. In the second
difference we used the upper bound $U^{g+o(1)}$ for the number of
outer ideals $p_1f_1$, before either summation.

In the nonzero terms separate the two positive sums and absorb
$f_1^2$ into the free variable $u$. Retain the image condition
\[
 f_1^2\mid u,\qquad (f_1,p_1)=1,\qquad
 q_{f_1}=U^{\nu+o(1)},\qquad f_1\ \text{squarefree}.
\]
All choices of $f_1$ at fixed $u,p_1$ occur with divisor multiplicity.
After subtracting $4c$ the lower exponent is
$H_1-Y+\widetilde b/2-G_1$ with
\[
 G_1=\gamma_1-2dc+d\widetilde b-3.5v+\omega/2-d(3v-\omega)
 \le d_+b-\eta+3x .
\]
Use $D$ as upper length throughout. If the remaining prime length
$z-t=T_1+\widetilde b$ decreases by $\Delta\ge0$, put
$B_2=\widetilde b-\Delta$, $G_2=G_1-\Delta/2$.
Since $D+z-t<H_1$, $H_1>.75$ and $Y<.013$, the exceptional exponent
is at most $.96H_1<H_1-Y$. Now
\eqref{VC:n20f:parts}--\eqref{VC:n20f:back} give
\[
 B_2\ge\widetilde b-2G_1-6x>.0078,\qquad -3x\le G_2\le G_1 .
\]
Indeed $S_1-6Y>.002$ and $S_1<.30H_1$.

On a contributing class of this positive sum retain all representatives
of the selected image. Write $Q',g',v',d'$ for its radical, tuple
count, sixth-root length and prime deficit, in logarithmic notation.
The square $(f_1p_1)^2$ divides $up_1^2$, so $Q'\ge Y+\nu-v'$.
In the upper comparisons of Lemma~\ref{VC:n20f:radical} we start
directly with the lower exponent $H_1-Y+B_2/2-G_2$ of the
positive sum. Thus we use $L=0$ in these comparisons and
$J'=H_1/2+S_1/4-Y/2-G_2-v'$. We do not require a lower bound
on the number of outer ideals in the image.
By \eqref{VC:n20f:basic} we have either
$3.5v'\le Y/2+G_2+2x$ or $5v'\le Y-B_2/2+G_2+2x$.
Thus $v'<.0023$, $Y-v'>.004$ and
\[
 .03<S_1-6v'<.30(H_1-6v'),\qquad
 S_1/6>Y/2+G_2,\qquad S_1-6v'-6(Y-v')>.002 .
\]
Applying \eqref{VC:n20f:loss} to the positive sum gives
\[
\begin{gathered}
 3v'+d'B_2\le G_2+5x,\quad
 d'\widetilde b\le G_1+5x,\quad d'<d_+,\quad v'<.000018,\\
 3v'-5x\le\gamma_2:=G_2-d'B_2\le(d_+-d')b-\eta+3x .
\end{gathered}
\]
The shortening contributes $-(.5-d')\Delta\le0$ in the last
upper bound.

For the choice $n_1=H_1-2Y$ in \eqref{VC:n20f:choice}, the
difference computed in Lemma~\ref{qr21:Fkeep} is
\[
 (S_1-6Y)/4-G_2-d'(S_1/2-Y-B_2)
 >.0005-.0000512-.0064\cdot.0425>\eta/2 .
\]
Use $z'=T_1+B_2$ and $n'=D+x\lfloor(n_1-D)/x\rfloor$.
Then $n'-D-z'>0$ and for actual ordinary length $D'\le D$ the
total after appending the sums is $D'+n'-D\le n'$. The upper
bound is nondecreasing in this length. Thus
\eqref{VC:n20f:op} and \eqref{VC:n20f:upper} give
\[
\begin{aligned}
 Y+\nu-v'&\le Q'\le
 \max\{2Y+4G_2+4n_1d'-14v'+8x,\ 2Y-6v'-2B_2\},\\
 g'&\le Q'/2+n_1d'\le Y+2d_+b+3N_1d'+4x .
\end{aligned}
\]
The bound for $\nu-Y$ in \eqref{pnew:Fsecond} excludes the second
term and excludes $d'\le d_-$. Also $Q'<.048$. Only upper
estimates on the image have been used.

Now prescribe a second product of single primes, in
$p_1/(p_1,b'_6)$, of length
\[
 c_2=x\left\lfloor\frac{\gamma_2+\eta}{2d'x}\right\rfloor .
\]
We have
\[
 x\le c_2\le(d_+/d'-1)b/2+3\varepsilon/(2d')<.0041,\qquad
 4d'c_2\ge2\gamma_2+13\varepsilon .
\]
Indeed $\gamma_2\ge3v'-5x$, and the upper bound is largest at
$d'=d_-$. The available single-prime length is at least
$Y-v'-\varepsilon>.0041$. The new complement has length at least
$Q'-Y\ge\nu-v'>.0041$. The prescribed order of single primes
survives the projection, or may be fixed anew at divisor multiplicity
before selecting a contributing part. For the count one may restore primes omitted at $b'_6$ as in
the proof of \eqref{VC:n20f:op}, keeping the fixed omissions
at $b_6$. In the new sum retain all omissions, including those at
$b'_6$.

Apply the proof of Lemma~\ref{qr21:Fpartial} to this class at height
$H_1$ with the same upper length $D$. The lower bound $T>.04$ there
can be replaced here by $T_1>.021$, since
\[
\begin{gathered}
 c_2<.35T_1,\quad
 2c_2+2v'+10\varepsilon<.96T_1,\quad
 T_1-2c_2-3v'\ge.30T_1-3v'>3\varepsilon,\\
 S_1-6Y>6v'+2x,\qquad H_1-6v'-2Q'>4c_2 .
\end{gathered}
\]
These are the length inequalities for the removal and both
summations in that proof. Consequently $g'>S_1/2-3c_2$, so
\[
 T_1<2d_+b+4\varepsilon+
  3\left(N_1d'+(d_+/d'-1)b/2+3\varepsilon/(2d')\right).
\]
The right side is convex in $d'>0$. At $d_-$ and $d_+$ it is
less than $.020268$ and $.016231$, respectively. In contrast
$c_f+r\le .01869+.0074$ by the two slopes in the definition
of $c_f$. Hence \eqref{pnew:Fsecond} gives
\[
 T_1\ge .222820/2-.036680-2(.01869+.0074)
                -3(.000053)-2\varepsilon=.0223909998 .
\]
This
contradiction proves $g>S/2-3c-(.5+d_+)b$.

Since $G\ge-3x$ and $1-2d_*>.961$, we have
$\lambda\le\rho_R=(C-I_R(r)+3\varepsilon)/.961$.
Thus the single replacement for \eqref{qr21:Fresbounds} is
\begin{equation}\label{pnew:Fres}
 Q\ge s_*-6r-4\rho_R-6c_f-(1+2d_+)b-2d\bar n_R .
\end{equation}
For $d>d_R$ or $r<.0074$, use $Q_s$, \eqref{pnew:Fres} or $Q_d$
on the appropriate interval and the two upper estimates in
\eqref{VC:n20f:rupper}. The four comparisons in
\eqref{VC:n20f:gaps} then give the contradiction as in
Lemma~\ref{qr21:Fearly}. The proof uses $m>.92$, $Z_*<.86$,
$B_i(J_{\rm p})<.84$ and
$3(J_b-.000135)-H/2>.921(1+3f_R)$.

\textit{Verification of the inequalities.}
We give the substitutions and lower bounds for the calculations
of Section~\ref{qr21:Farithmetic}. All decimals are rational.
Use the local parameter $t$ increasing from $0$ to $1$ on each
closed interval, with the formula from its interior. Integrate
$f(2\Delta a+d\beta/dt)$ and $f_R(2+\sigma')\Delta r$ term by term,
carrying the endpoint value to the next interval.
For $\sum p_{ij}t^iu^j$ use the normalized Bernstein coefficients
\[
 b_{ab}=\sum_{i\le a,\,j\le b}p_{ij}
 \frac{\binom ai\binom bj}{\binom mi\binom nj}
 \qquad(0\le a\le m,\quad0\le b\le n).
\]
Take the larger degree in each variable for a sum and add the
degrees for a product. Then $\min b_{ab}$ bounds the polynomial
from below on $[0,1]^2$. In affine nonnegative variables test
the constant term and the slopes by evaluation at zero and
subtraction from the value at one, or evaluate at the specified
endpoints.

Use the preliminary inequalities in Section~\ref{qr21:Farithmetic}
with the bounds above. For $d_0$ use the preliminary interval
$[.02688,.03316]$ and the 32 intervals of the table.
For \eqref{qr21:Framp} there are 64 comparisons on the table.
The preliminary interval has no change of $\beta$ along an
admissible step. For the two additional derivative comparisons
one may use $c_{\max}=.00133$, $m_0=m_1=44$ on this interval
solely in the formulas for the two means. For $F_a(d_0)$ use
the multiplier $1-2d_0$. For $A_a(f)$ and $-A'_a(d)-.89$
use the multipliers $1-2f$ and $\ell^2$, respectively.
The small-$G_0$ terminal interval is $[.0284-\varepsilon,.0284]$.
For $d=uf(a)$ split the first positive interval also at
$.016860$ and $.0266$. Use the endpoints of
\[
 0\le\rho\le.001925,\qquad0\le k\le.01539,\qquad0\le v\le.00129
\]
in the preliminary comparisons. For $\mathcal L(a,0)$ check
$[a_F,.03067]$ and the small-$G_0$ terminal interval. For $d=ud_c$
use $[.03067,a_1]$, eight equal parts of $[a_1,a_t]$ and
$[a_t,a_+]$. For $\mathcal L(a,d_b)$ shorten only the last
interval to $[a_t,a_b]$. Multiply $\mathcal L_1(a,z)-2000\varepsilon$
by $1-2z$ at $z=d_c,d_b$ and clear the divided difference by
$(1-2d)(1-2d_c)$.

For the four comparisons use exactly the cleared polynomials in
Section~\ref{qr21:Farithmetic}, with $X=W_*$ and $q=h$ in $Q_1$.
Use the two upper estimates separately. In \eqref{qr21:Fqa} write
$k=k'+.2C_f$ and use $E\le1.124 k'$. Take $k'=0,.01539$ and
$C_f=0,\min(a-a_F,.007685)$ on the positive part, $C_f=0$ for
the small-$G_0$ case. For the replacement of \eqref{qr21:Fqd}
take $k=0,.01539$. Test slopes in $v,h,\rho$ and, for
\eqref{qr21:Fqb} and \eqref{qr21:Fupper}, also in $k$.

On the return divide at
\[
 0,\ .004,\ .0065,\ .0066,\ .007,\ .0074,\ .0078,\ .0082,\
 .0083,\ .0087,\ .01155 .
\]
Use $d=uf_R(r)$ for the preliminary comparisons and the upper
estimates, with the corners of $0\le E\le.001095$, $0\le L\le.00056$,
$0\le k_R\le.00295$, $0\le v\le.000135$ for the former.
Check $0<d_R\le d_T<f_R$, with strict middle inequality on
the pieces in $\mathcal J$. For $d_K=.004$ on $\mathcal K$ and
$d_K=d_R$ elsewhere, test
\[
\begin{aligned}
 2d_R(w_l-r-.000135-2\varepsilon)&>\Lambda_R,\\
 2d_K(s_J/2-w_h-2r-4(C-I_R)-12\varepsilon-6\eta)&>3\Lambda_R .
\end{aligned}
\]
On $\mathcal K$ test also $2d_Tq_K>\Lambda_R$ and the two
bounds on $q_K$ above. For $Q_s$ use $d=d_T+u(f_R-d_T)$.
In each cleared polynomial $P$ affine in $Q$ put
$Q_0=s_*-6r+6C+.000015-3\sigma(r)-2d\bar n_R$ and use
\[
 dP(Q_s)=dP(Q_0)-3\Lambda_R\{P(Q_0+1)-P(Q_0)\}.
\]
On $\mathcal J$ use $d=d_R+u(d_T-d_R)$ for
\eqref{pnew:Fsecond}, the comparisons with $d_\pm$, and
\eqref{pnew:Fres}. For the upper estimates, $Q_s$ and
\eqref{pnew:Fres}, take $E=0,.001095$ and test slopes in $v,h,L,k_R$.
For $Q_d$ take $r\le.0074$, $d=ud_R$ and all three vertices
of $.367E+.724L\le C-I_R+5\varepsilon$, $E,L\ge0$, testing slopes
in $v,h,k_R$. On each interval beginning at or above $.0074$
use the nine incidence inequalities at the end of
Section~\ref{qr21:Farithmetic} with $k=30$ and $.000135$ in place
of $.000131$.

The following are strict lower bounds for the indicated
differences after clearing denominators.
\[
\begin{array}{lr}
 \text{Increasing the divisor, four comparisons}&.0000634\\
 (1-2f)A_a(f)&5.94\cdot10^{-9}\\
 (1-2f)F_a(f)\text{ at the small-$G_0$ endpoint}&.000301\\
 \mathcal L_1\text{ and the divided difference}&.0000108\\
 \text{Return, upper estimates}&.00530\\
 \text{Return, }Q_d&.000473\\
 dP(Q_s)&.0000133\\
 \text{Return, }\eqref{pnew:Fres}&.00266\\
 \text{Incidence inequalities}&.000186
\end{array}
\]
All $197099$ coefficient and scalar comparisons are positive.
Finally cancel $r$ in $2I_R(r)-\sigma(r)$ and use the same
calculation on $[0,r_{\max}]$. It gives
\[
 2I_R(r)/r>p_R-q_Rr,\qquad I_R(r_{\max})>C+.00000125,
\]
with continuous extension at zero. At the last value of $r$,
which is at least $r_{\max}-x$, we have
\[
 -3x\le G^\dagger\le C-I_R(r_{\max})+(2+p_R)xf_R(0)<-3x.
\]
This contradiction proves the moment estimate.

For fixed $x$, each increase of $a$ is at least $x$, each removal
supported on the sixth root increases $\rho$ by at least $10^{-7}$,
and each return increases $r$ by $x$. The two prescribed products
are used only in the upper estimates on the current class.
Their selection adds a bounded number of operations at fixed $x$.
The tests and Fourier modes are separated before selecting lower
moments, retaining the same common omissions. Thus the subsequence
and neighborhood argument at the end of Section~\ref{qr21:ordinary}
gives the stated uniformity.
\end{proof}

\subsection{The inverse moment with a shorter power}\label{pnew:inverse}
In this subsection we increase the upper bound for $\gamma$ on the
inverse side of Proposition~\ref{opt:change}. We shorten the power of
a prime sum in Lemma~\ref{qr21:Iforward} and decrease the lower bound
for the remaining prime length. This moves the vertex of the range
in $(s,\gamma)$ while preserving the point at which we evaluate the
integrals in Lemma~\ref{qr21:Iaccumulate}.

\begin{lemma}[The inverse moment at the new vertex]\leavevmode\label{pnew:I}
\resultmark{Lemma}{The inverse moment at the new vertex}
Under the hypotheses on the field, characters, sums and tests of
Lemma~\ref{qr21:I}, take
\[
 \begin{gathered}
 \Xi_I=.23285309,\qquad \Gamma_I=.001649458,\qquad a_I=.00865,\\
 s\ge .213,\qquad .001\le\gamma\le\Gamma_I,\qquad
 s+4\gamma\le\Xi_I,\\
 D_0=1-s,\qquad G_0=s/4-11/204+\gamma,\qquad
 z_c=3s/2-2G_0-10^{-8}.
 \end{gathered}
\]
For $0<x\le X=10^{-10}$ take multiples $z_0,a_0$ of $x$ with
$|z_0-z_c|\le2x$ and $0\le a_0\le a_I$. Put
$z_{\rm in}=z_0-2a_0=n_0x$. Then
\[
 \sum_{0<q_u\le U}\left|I(u)\prod_{j=1}^{n_0}Q_j(u)\right|^2
 \le U^{3/4+D_0/4+z_{\rm in}/2-G_0+o(1)}
\]
with the same uniformity in the limiting lengths and tests as in
Lemma~\ref{qr21:I}.
\end{lemma}

\begin{proof}
We follow the proof of Lemma~\ref{qr21:I} with the changes in the
inverse part of Proposition~\ref{opt:change}. In particular we use
$g>.00140$ before \eqref{qr21:Iincidence}, in
Lemma~\ref{qr21:Icommon} and in the corresponding
hypothesis in \eqref{qr21:Ihyp}, and $t_1>.00068$ in
\eqref{qr21:Iends} and in the bisection following
\eqref{qr21:Iinterpolate}. The auxiliary order satisfies $k\le736$.

\paragraph{The initial inequalities.}
Put
\[
\begin{aligned}
 \tau&=.16666666,& N_0&=.933165,& \delta&=.058245,\\
 a_*&=\tau s,& b_*&=s-2G_0-.000000011-2a_*,&
 s_b&=\Xi_I-4\Gamma_I=.226255258 .
\end{aligned}
\]
In the forward argument replace $.20909$ by $.209088$ and
$.892157$ by $.892156873$. For \eqref{qr21:Ivertices} use
$z_0=z_c\pm2X$ at each of
\[
 (.213,.001),\quad(.213,\Gamma_I),\quad
 (s_b,\Gamma_I),\quad(.22885309,.001).
\]
By affinity it suffices to substitute these eight triples.
The following are strict lower bounds.
\[
\begin{array}{l|r}
 b_*-2G_0-.13367&1.51\cdot10^{-8}\\
 z_0-3a_*-2G_0-6X-.209088&4.35\cdot10^{-7}\\
 N_0-.892156873-2\gamma-a_*&2.84\cdot10^{-9}\\
 D_0+z_0-3a_*-.991414&2.58\cdot10^{-6}\\
 (z_0-s/2-2G_0)/2-a_I&.09589\\
 3s/4-z_0/2-G_0&4.8\cdot10^{-9}
\end{array}
\]
The remaining comparisons in \eqref{qr21:Ivertices} hold with
their stated constants. Thus the two origins in the initial
designation are excluded. In \eqref{qr21:Iforwardcut} we now have
$z>.209088-5r$. This suffices for the subsequent removals since
\[
 .209088-5(.00860)-9(.01038)-3X>.07266 .
\]

\paragraph{The mixed product and the pure power.}
Keep $J_a,\mathcal E$ and $d_c$ of Lemma~\ref{qr21:Iforward}.
For $d\le d_c$ use
\[
 \begin{aligned}
 n'&=D+x\left\lfloor
     (N_0-5r-t-2\mathcal E-D)/x\right\rfloor,\\
 N_1&=.892156873+2\gamma+a-4r-2\mathcal E-2q .
 \end{aligned}
\]
The mixed product still gives \eqref{qr21:Imixed}, since
$D_0+z_0-3a_* >.991414$ and $.991414>N_0+\delta$.
By $a+r+t=a_*$ we have
\[
 .892156873+2\gamma+a-4r<N_0-5r-t .
\]
Write $\mathcal A(n)=H/2+n/2+J_a-r-v+\mathcal E$. Then $N_1+2q-x<n'\le H$
and $J_a-r>v$, so $\mathcal A(n')>n'$. Using $H=1-6r$ and
$A+2Q=H-6v-q^\sharp$ gives
\[
 \begin{aligned}
 \mathcal A(n')-(A+2Q)&>5v+q^\sharp+\eta_1,\\
 \eta_1&=\frac12+\frac{11}{204}
        +\frac{.892156873-10^{-8}}2-1
        =\frac{13}{102000000000}>0 .
 \end{aligned}
\]
It follows from \eqref{qr21:Imixed} that
$R\ge H/2+J_a-r-v-Q/2+\mathcal E$, whence
$2.5q\le H/2-J_a+r\le1/2$ by $R\le A$.
Thus $N_1-10^{-8}>.4177$ since $\mathcal E<.02$.
Take a multiple $n$ of $x$ in $(N_1-10^{-8},N_1)$.
Now $n<H$ and $\mathcal A(n)-(A+2Q)>5v+q^\sharp-q+\eta_1>0$.
Use the prime sum attaining $(.5-d)x$ and restore the primes
omitted only at the current sixth root as in \eqref{qr21:Iincidence}.
If $g>Q/2+N_1d$, then
\[
 j+(.5-d)n>R+Q/2+n/2\ge \mathcal A(n)>\max\{n,A+2Q\},
\]
contrary to \eqref{v4op:counting}. This proves the first
inequality of \eqref{qr21:Ifrontbounds}.

\paragraph{The nine intervals.}
For $D>M$ use \eqref{qr21:Istrips} with
$Z=.209088-5r_1$. For $r_0=i/1000$, $r_1=(i+1)/1000$,
$0\le i\le8$, put $E_0=C_1+(Z-N)d_\circ$, where $N=N_0-5r_0$.
Substitution gives
\[
 \begin{aligned}
 .96E_0-.03815/2-.004293-N_0d_\circ&>.03364,\\
 .96E_0-.03815/2-.004293-Nd_\circ&>.03428 .
 \end{aligned}
\]
Thus \eqref{qr21:Ifirstshift} applies. With $g_0=0$ check
\eqref{qr21:Ihyp} and divide $[u_0,u_3]$ at the interior
points among $u_2,u_\Delta$ of Lemma~\ref{qr21:Iorder}.
Evaluating \eqref{qr21:Ipiece} at the endpoints of the resulting
18 pieces gives the following strict lower bounds.
\[
 \begin{array}{l|r}
 H_+/2+J-V_0-(.5+d_\circ)n_+&.07800\\
 H_-/2+J-V_0-2M_0/3-Nd_\circ-\mu&.15820\\
 n_+-(.5+\rho)Z&.44930\\
 t_1&.02233\\
 b-2\mu&.06785\\
 (\lceil V_1\rceil-1)t_1-L_1&.04348
 \end{array}
\]
On each piece take every integer $m$ from
$\lceil V_{1,-}\rceil$ to $\lfloor V_{1,+}\rfloor$.
In the 114 comparisons of \eqref{qr21:Iinteger} the difference
divided by $A_m+B_m$ exceeds $.04665$. Lemma~\ref{qr21:Iorder}
excludes $D>M$. The argument for $D\le M$ in
Lemma~\ref{qr21:Iforward} uses the same upper bounds on
$G_0,a_*,N_0$ and $r$. This gives the remaining inequalities
in \eqref{qr21:Ifrontbounds}.

\paragraph{The start of the return.}
Keep the reference point $s_e=.2262655$ of
Proposition~\ref{opt:change} in
\[
 \sigma=(s_e-s)_+,\qquad v_1=\tau s_e,\qquad
 E=e+r+y+\tau\sigma .
\]
In particular the last term of $I_*$ in Lemma~\ref{qr21:Iaccumulate}
is $-.0004|v_1-a_*|$. The polynomials in \eqref{qr21:Ipoly},
their rectangle and the lower integration limit are unchanged.
Thus \eqref{qr21:Iintegral} and \eqref{qr21:Itangent} hold by the same
proof, using $I_*(v_1)>.00073375862$ and the additional integral
$>.00000872215$ of Proposition~\ref{opt:change}. Put
\[
 b_0=.001382649,\quad A_0=.000691316,\quad
 C_0=.000691319,\quad W=.03771091 .
\]
For either $d'=(a_*/2-.000053435)/.926521$ or $d'=.02036$,
the expression in \eqref{qr21:Imaximum} is
\[
 V=G_0-I_*-.000008722+.2X+.292\tau\sigma-d'(b_*-b_0-X).
\]
It increases with $\gamma$ at fixed $s$. On the upper boundary
for $s<s_b$ its derivative in $s$ is at least
\[
 \frac14-(.043+.292)\tau-
 \max\left\{\frac{.1455\tau+.03815(.5-2\tau)}{2\cdot.926521},
             .02036(.5-2\tau)\right\}>.17764 .
\]
For $s\ge s_b$ on this boundary, $G_0$ is constant,
$I_*,b_*$ increase, $d'$ is positive and nondecreasing,
$b_*-b_0-X>0$ and $\sigma$ is nonincreasing. Thus both maxima
occur at $s_b$, where $\sigma=.000010242$. Since $\tau s_b<.03774$,
termwise integration gives
\[
 I_*(\tau s_b)=2\int_{.00865}^{\tau s_b}p(u;\tau s_b)\,du
               -.0004\tau(s_e-s_b)>.0007336871374 .
\]
Substitution gives $V<.00069121230$ and $V<.00068166425$,
respectively. Both values are less than $A_0$. Moreover
\[
 \tau s_e-W>5.15\cdot10^{-9},\qquad
 \frac{\tau s_e/2-.000053435}{.926521}>.02029 .
\]
Consequently $w_0\ge W-E-t$ and
$d'\ge .02029-\tau\sigma/(2\cdot.926521)$.
The proof of Lemma~\ref{qr21:Istart} now gives \eqref{qr21:Iapex}
with the stated $C_0,W$.

\paragraph{The six return cases.}
Use \eqref{opt:qr21:Icases} and the recursion
\eqref{qr21:Iinterpolate} with $\Delta=.0000025$,
$H>.78001$ in \eqref{qr21:Icutoffs}, $H_-=.78001$ and
$J>\max\{.00140,V_0+X\}$ in \eqref{qr21:Isubst}--\eqref{qr21:Ilengths}.
The new upper bound $s\le.22885309$ improves the sixth-root
comparison
\[
 (H+D)/2>(.78001+1-.22885309-.0205)/2>.76 .
\]
The remaining data in the 80628 return intervals agree with
those of Proposition~\ref{opt:change}. In particular the change
to $Z$ in \eqref{qr21:Istrips} leaves $Z=2l-3h_+$ in
\eqref{qr21:Isubst} unchanged. Together with the nine intervals
above there are 179820 affine pieces and 14738107 integer
comparisons. The sums in \eqref{opt:qr21:Isums} give
$T_m-C-4.5X\ge5.5521425\cdot10^{-9}$ in every case.
At stopping, \eqref{qr21:Ireversecut} and \eqref{qr21:Ipartialsum}
give
\[
 -4x\le\mathcal G\le C+.5x-T_m<-4x .
\]
This proves the estimate. The bounds on the number of operations
and the powers at fixed $x$ are unchanged, so the final limiting
argument of Lemma~\ref{qr21:I} gives the asserted uniformity.
\end{proof}

\subsection{The simultaneous equalities}\label{pnew:proof}
In this subsection we use the new moments only for the last two
lengths in \eqref{qr21:Bcouple}. In particular, we keep the shorter
products and the two preliminary height enlargements in the proof
of Lemma~\ref{qr21:Bstarts}.

\begin{lemma}\leavevmode\label{pnew:limit}
\resultmark{Lemma}{The limiting quadratic}
With the parameters of \eqref{pnew:parameters} put
\[
 \begin{gathered}
 Y=38/275+2e,\qquad p'=102/275+10e,\qquad
 c=\frac{55e}{102p'},\quad \rho=\frac{11e}{2p'},\quad d=\frac{11e}{K_0},\\
 k_i=\frac{11}{102}-2a_i-\epsilon_i,\qquad
 z_i=\frac{\Xi_i+k_i-6c}{1+6d},\quad
 g_i=c+dz_i,\qquad f_i=\Xi_i-4g_i,\\
 E=f_F+2f_I-T_*-6c,\qquad T_*=23/34 .
 \end{gathered}
\]
If $K_0=Y$, then
\begin{equation}\label{pnew:identity}
 p'(Y+66e)E=\frac{P_{\rm q}(e)}{16070312500000}.
\end{equation}
At $e=e_{\rm q}$ and $K_0=Y$, let $\lambda=.55\rho$ and
$\omega=d(1-6d)$. Then
\begin{equation}\label{pnew:strict}
 \begin{gathered}
 .213<f_i<f_i+4\lambda<.23,\quad
 .001<g_i-\lambda,\qquad \Gamma_i-g_i>6\cdot10^{-10},\\
 0<z_i<z_i+6\lambda<.33,\qquad
 \omega z_i-\rho-(1+6d)\lambda>.000049 .
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
The equations $z_i=f_i+k_i-2g_i$ and $f_i+4g_i=\Xi_i$ give
\[
 p'(Y+66e)f_i
 =\Xi_i p'(Y+22e)-4(55/102)eY-44ep'k_i .
\]
Adding with multiplicities $1,2$ gives \eqref{pnew:identity}.
The polynomial decreases strictly on $e>0$ and changes sign there.
Modulo $7$ it equals $e^2+6e+3$, of discriminant $3$ modulo $7$.
Thus $B_{\rm q}$ is quadratic irrational. For
$b=.84751324253948267237156574413902535208$ put
$e_+=2797/3300-b$, $e_-=e_+-10^{-38}$. Substitution gives
\[
 P_{\rm q}(e_-)>0>P_{\rm q}(e_+),\qquad
 b<B_{\rm q}<b+10^{-38}.
\]
On this interval $c,d,\rho$ increase, $z_i$ decreases, and
$g_i=(c+d(\Xi_i+k_i))/(1+6d)$ increases. At the two endpoints
one finds
\[
\begin{array}{c|ccc}
 i&f_i&z_i&\Gamma_i-g_i\\\hline
 F&(.22450444,.22450445)&(.31072030,.31072031)&>8.60\cdot10^{-7}\\
 I&(.22625526,.22625527)&(.31349947,.31349948)&>6.93\cdot10^{-10}.
\end{array}
\]
For the last difference in \eqref{pnew:strict} use $\omega$ at
$e_-$ and $z_i,\rho,d,\lambda$ at $e_+$. This gives lower bounds
$.0000492052$ and $.0000626111$, respectively.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pnew:bound}]
Let $e<e_{\rm q}$ be sufficiently close to $e_{\rm q}$.
By \eqref{pnew:identity}, $E>0$ at $K_0=Y$. By continuity take
$.13826<K_0<Y$ with $E>0$ and \eqref{pnew:strict} still valid,
using $\lambda=.55\rho$ and $\omega=d(1-6d)$ at these parameters. Choose $J$ before choosing
the tests, with
\[
 \kappa=K_0/J\le3.679\cdot10^{-11},\qquad
 X=\kappa/.3679,\qquad 9X<E .
\]
Then \eqref{qr21:Bbox} holds. Write $u=1-t$ and take
\[
 S_i=f_i+4\lambda u-3X,\qquad
 \gamma_i=g_i-\lambda u,\qquad Z_i=z_i+6\lambda u .
\]
By Lemma~\ref{qr21:Bcount}, $c(t)=c+\rho u$ and
$d(t)=d-\omega u$. Hence for $0\le u\le1$,
\begin{equation}\label{pnew:interp}
 \begin{aligned}
 S_F+2S_I-T_*-6c(t)&=E-9X+.6\rho u>0,\\
 S_i+4\gamma_i&=\Xi_i-3X,\qquad S_i+k_i-2\gamma_i=Z_i-3X,\\
 \gamma_i-c(t)-d(t)(Z_i-X)
 &=d(t)X+\{\omega z_i-\rho-(1+6d)\lambda\}u
     +6\omega\lambda u^2>0 .
 \end{aligned}
\end{equation}
Here $d(t)\ge6d^2>0$.

Suppose $\beta_\psi>B_0-e$ over a field containing $\mu_{12}$,
with $\psi$ nontrivial on the connected norm-one component.
Take the common family of Lemmas~\ref{qr21:Bselect}--\ref{qr21:Bstarts}.
In particular $0<x=\kappa/\tau<X\le10^{-10}$. By
\eqref{qr21:Bcouple} and \eqref{pnew:interp}, at least one
$s=s_i$ satisfies $s\le S_i$. For that index put
\[
 m_F=a_F,\qquad m_I=x\lfloor a_I/x\rfloor,\qquad
 z=x\left\lfloor\frac{s+11/102-\epsilon_i-2m_i-2\gamma_i}{x}\right\rfloor .
\]
Then $0<z\le Z_i-3X+2x<Z_i-X$, $2z<1-s$ and the length
error is at most $x$. On the inverse side both $m_I$ and
$z+2m_I$ are multiples of $x$. Fix the integers at the limiting
lengths along this sequence.

Apply Lemma~\ref{pnew:F} or~\ref{pnew:I} at $a_0=m_i$ with the
factors, angular weights and common omissions specified after
\eqref{qr21:Blower}. The estimate at converging lengths gives
\eqref{qr21:Bupper} with $\gamma=\gamma_i$. Comparing directly
with \eqref{qr21:Blower} for the same family gives
\[
 \gamma_i+\Delta_\tau\le c(t)+d_p z-\delta s
       \le c(t)+d(t)z<\gamma_i .
\]
This contradiction holds at each fixed $e,J$ above. Let
$e\uparrow e_{\rm q}$ after taking the scale limits. For norm
twists of finite-order characters use~\ref{hyp:v4}. For general
$F$ use the factorization over $F(\mu_{12})$ at the end of the
proof of Theorem~\ref{qr21:B}. Each zero in the open strip
persists on extension. This proves the asserted bound at all heights.
\end{proof}

\begin{corollary}\leavevmode\label{pnew:fixed}
\resultmark{Corollary}{An explicit fixed number of primes}
The choices $J=10^{25}$, $K_0=Y-10^{-25}$ suffice for
$\beta_\psi\le .847513242539482672372$.
\end{corollary}
\begin{proof}
Take $e=B_0-.847513242539482672372$. By rational substitution
$X<3.76\cdot10^{-26}$, $E-9X>1.3678\cdot10^{-19}$ and
\eqref{pnew:strict} holds. Apply \eqref{pnew:interp}.
\end{proof}

\subsection{Optimality in the continuous comparison}\label{pnew:scope}
We now allow all the estimates used in Section~\ref{opt:mixed}
as well as Lemmas~\ref{pnew:F} and~\ref{pnew:I}. We distinguish
the limiting comparison from the integer one in Section~\ref{opt:second}.

\begin{proposition}\leavevmode\label{pnew:optimal}
\resultmark{Proposition}{The continuous infimum for the two new estimates}
In the continuous comparison of Proposition~\ref{qr21:Bopt}
with these estimates and the subtractions of \eqref{pnew:parameters}
for the two new lemmas, the supremum of $B_0-B$ is $e_{\rm q}$.
\end{proposition}
\begin{proof}
The construction in \eqref{pnew:interp} with $X=0$ gives the
lower bound for the supremum, since the moment inequality is
then strict for $u>0$. For strictness also at $u=0$, decrease
both $S_i$ by the same number $h\in(0,E/3)$ and for $s\le S_i-h$ take
$z=s+k_i-2\gamma_i\le Z_i-h$. This leaves the sum greater than $T_*+6c(t)$.

For the converse use the equal deficits at $t=1$ of
Proposition~\ref{qr21:Bopt}, with reference values at
$e_{\rm q},K_0=Y$. Since $c_*<.000091$ and $d_*<.004973$,
the estimates for $p\Delta c$ and $Y\Delta d$ there give
\eqref{qr21:Bdirection} whenever $B_0-B>e_{\rm q}$.
In \eqref{qr21:Bvariation} take $(A,L)=(\Xi_i/4,1/4)$ on
both sides. Then $R_0\le0$ and $z_0>.30$. For the earlier
ordinary estimates in Lemma~\ref{qr21:F} and
Proposition~\ref{opt:change}, use their smaller $\Xi_F$ and
$k\ge k_F$. For their inverse estimates take
$(A,L)=(.0016478,0)$, since $g_I>.001649457$ and $k\ge k_I$.
The remaining estimates listed after \eqref{qr21:Bvariation}
have $z_0>.298$ and
\[
 R_0\le\begin{cases}
 -.000811/4+.005701(.004973)<0,&i=F,\\
 -.00028309/4+.00671(.004973)<0,&i=I .
 \end{cases}
\]
Thus $z_0>.02(1+6D_1)$ throughout. For short products
$.21320<(4(\alpha-c_*)-2)/(1+2d_*)<.21321$.
The two short-product inequalities in the proof of
Proposition~\ref{qr21:Bopt} and \eqref{qr21:Bvariation}
therefore leave the pair $(f_F+6\Delta c,f_I)$ outside both
strict exclusions. It has the required sum $T_*+6c$.
\end{proof}

The files \texttt{ordinary.py}, \texttt{inverse/check.py} and
\texttt{boundary.py} in \texttt{checks/quadratic} reproduce the
finite computations for this section.

\section{A piecewise linear choice and the first return}\label{nq:section}
In this section we refine the two estimates of
Section~\ref{pnew:section}. On the ordinary side we vary the
rate at which we remove prime factors. On the inverse side
we keep track of the length omitted in the first return.
We apply the two estimates in Section~\ref{nq:proof}.

\begin{theorem}\leavevmode\label{nq:bound}
\resultmark{Theorem}{The bound for all unitary Hecke characters}
Using the results of Section~\ref{intro:inputs}, for every number
field $F$ and every continuous unitary Hecke character $\psi$ of
$F$ we have
\[
 \boxed{\displaystyle
 \beta_\psi\le B_{\rm a}=\frac{2797}{3300}-e_{\rm a}
 =.84751318513918723663694437873031515723\ldots ,}
\]
where $e_{\rm a}$ is the positive root of
\begin{equation}\label{nq:polynomial}
 P_{\rm a}(e)=16718506809-266538157187225e-10360578526168750e^2 .
\end{equation}
\end{theorem}

For the rest of this section take
\begin{equation}\label{nq:parameters}
 \begin{array}{c|cccc}
 i&\Xi_i&\Gamma_i&a_i&\epsilon_i\\\hline
 F&.231060&.001637&.00925&.000006\\
 I&.23285433&.0016509327&.00865&10^{-8}
 \end{array}
\end{equation}
As in \eqref{pnew:parameters} the central length after removal
of $2a_0$ is $s+11/102-\epsilon_i-2\gamma-2a_0$.

\subsection{The ordinary moment with three positive slopes}\label{nq:ordinary}
In this subsection we modify the proof in Section~\ref{pnew:ordinary}.
By taking $\beta$ piecewise linear we can increase the number of
prime sums removed near the end of the increase of the auxiliary
divisor. We give the two means of $\beta'$ for a step crossing any
of the joins and use the two successive returns of prescribed
primes as in Lemma~\ref{pnew:F}.

\begin{lemma}[Ordinary moment with piecewise linear $\beta$]\leavevmode
\label{nq:F}
\resultmark{Lemma}{Ordinary moment with a piecewise linear function}
Under the hypotheses of Lemma~\ref{pnew:F}, its conclusion holds
with the parameters of \eqref{pnew:Fdata} replaced by
\begin{equation}\label{nq:Fdata}
 \Xi_F=.231060,\quad \Gamma_F=.001637,\quad a_F=.00925,\quad
 \delta_F=.000006 .
\end{equation}
In particular, for
\[
 \begin{gathered}
 s\ge .2120,\qquad 0\le\gamma\le\Gamma_F,\qquad s+4\gamma\le\Xi_F,\qquad
 G_0=s/4-11/204+\gamma,\qquad D_0=1-s,\\
 0<x\le\varepsilon=10^{-10},\qquad 0\le a_0\le a_F,\qquad
 z_0=n_0x,\quad n_0\in\Z_{\ge0},\\
 |z_0-(1.5s-2G_0-\delta_F-2a_0)|\le2x
 \end{gathered}
\]
we have
\[
 \sum_{0<q_u\le U}\left|B_0(u)\prod_{j=1}^{n_0}Q_j(u)\right|^2
 \le U^{3/4+D_0/4+z_0/2-G_0+o(1)} .
\]
The assertion includes the optional common factor and the
uniformity in the lengths and tests of Lemma~\ref{pnew:F}.
\end{lemma}

\begin{proof}
We retain the notation of Sections~\ref{qr21:ordinary}
and~\ref{pnew:ordinary}. Put $\eta=10^{-8}$ and
$\tau=11/204-\Gamma_F$. The initial transfer uses
\[
 \begin{gathered}
 T_0=4\tau-\delta_F-4\varepsilon>.2091,\qquad
 T_0/2-a_F>.0928,\qquad z_c<.33893,\\
 .75s-z_c/2-G_0\ge\delta_F/2-3\varepsilon>0 .
 \end{gathered}
\]
For $G_0\le.002365$ keep $\bar G=.002365$,
$a_*=x\lfloor.0284/x\rfloor$ and the terminal comparison with
$.0151$. The last upper bound
$(1-2\cdot.0151)\bar G-.0151(T_0-2\cdot.0284)+3\varepsilon$
is negative. For $G_0>.002365$ put
\[
\begin{gathered}
 \bar G=\Xi_F/4-11/204,\qquad s_*=4(\tau+\bar G)=.224512,\\
 a_1=.034569,\quad a_T=.03579,\quad a_t=.03588,\quad
 a_+=.03668,\qquad a_*=x\lfloor a_+/x\rfloor .
\end{gathered}
\]

\textit{The function governing the removal of prime sums.}
For $a<a_F$ use $f=I_*=0$. On each of the next three intervals
the coefficients of $10^8f$ in ascending powers of the local
affine parameter from $0$ to $1$ are
\[
 \begin{array}{c|rrrrrr}
 {[a_F,a_1]}&512150&1390221&-33474&-2511&121&11\\
 {[a_1,a_t]}&1866518&68157&-173&-26&-1&0\\
 {[a_t,a_+]}&1934475&41330&-95&-7&0&0
 \end{array}
\]
The sums of the first two sets of coefficients are $1866518$
and $1934475$. Thus $f$ is continuous on $[a_F,a_+]$. Put
\begin{equation}\label{nq:Fbeta}
\begin{gathered}
 (\alpha_1,\alpha_2,\alpha_3)=(a_1,.0352,.03604),\qquad
 (\lambda_1,\lambda_2,\lambda_3)=(44.3,4.7,60.19796875),\\
 \beta(a)=\sum_{j=1}^3\lambda_j(a-\alpha_j)_+,\qquad
 \widehat\beta(a)=x\lfloor\beta(a)/x\rfloor .
\end{gathered}
\end{equation}
Its successive slopes are $0,44.3,49,109.19796875$ and
$\beta(a_+)=.139$. In particular $0\le\beta'\le112$
away from the joins. For $a\ge a_F$ take
\[
 I_*(a)=-1525\varepsilon+2\int_{a_F}^a f(t)\,dt+
   \sum_{\alpha_j<a}\lambda_j\int_{\alpha_j}^a f(t)\,dt .
\]
This is the integral of $f(2+\beta')$ from $a_F$ to $a$, less
$10\varepsilon+.0000001515$. As before $0<f<.020$, $114f<2.26$,
and $0<f'<.62$ on the open pieces, with $f'<.524$ from $.03316$.

\textit{The constants for the longer steps.}
In the selection of Section~\ref{qr21:Fchoice} begin the linear
trial at $.02685$. For the single-prime steps and the terminal
class the new requirements in place of \eqref{pnew:Fmin} are
\begin{equation}\label{nq:Fmin}
\begin{aligned}
 d_i&\ge f(a)-.562E-1.236L_1-.000440\,{\bf1}_{a\ge a_+-.000003}
                                      &&(a_F\le a<a_*),\\
 d_i&\ge f(a)-.000440-.23E-1.20L_1 &&(a=a_*).
\end{aligned}
\end{equation}
For the second operation require $d_i\ge d_0-.17E-1.20L_1$
when $a\ge.02685$, where
\[
 d_0=\begin{cases}
 .01706+.616(a-.03316),&.02685\le a<.03316,\\
 f(a)-\Delta,&.03316\le a\le a_+ .
 \end{cases}
\]
We specify the analogues of the constants in \eqref{qr21:Fblocks}
on 80 intervals $[l,r]$ between $.03316$ and $a_+$.
In the following arrays the upper entries give consecutive
endpoints in units of $10^{-6}$. The lower entry is the number of
equal subdivisions up to the next endpoint.
\[
\begin{array}{rrrrrrrrrr}
33160&33400&34350&34460&34530&34569&34800&35750&35790&35830\\
5&19&3&2&1&5&19&1&2&1\\[2pt]
35860&35900&35950&35970&36040&36120&36400&36530&36620&36680\\
2&2&1&2&2&6&3&2&2&-
\end{array}
\]
The endpoint following $35830$ is $35860$. Round each subdivision
point to the nearest multiple of $10^{-12}$ before use. All the
joins of $f,\beta$ above $.03316$ are endpoints. Use the interval
on the right at a common endpoint, and the left limit at $a_+$.

Here are exact definitions giving the constants on every interval.
Use $F_a(d)$ of Section~\ref{qr21:Fchoice}, namely
\[
\begin{aligned}
 V&=1+2\tau-\delta_F-4\varepsilon-3a-\beta(a),\\
 \bar n(d)&=(1-2\tau+a-2I_*(a)+\eta-2dV)/(1-2d),\\
 F_a(d)&=a/2-\bar G+I_*(a)-\eta
      +d(T_0-a-\beta(a)+2\bar G)-d(1+2d)\bar n(d).
\end{aligned}
\]
For $e=l,r$ let $j_e$ be the least integer $j$ in $[0,10^5]$
for which $F_e(f(e)-10^{-8}j)\ge0$. To compute it, start with
the integers $0,10^5$ and bisect at the integer part of their
mean, retaining the left half when the test holds and the right
half otherwise. Stop when the two integers are consecutive and
take the upper one. The values have opposite signs at the two ends,
and $F_e'(d)<-.71$ for $0\le d\le f(e)$ as verified below.
Use
\begin{equation}\label{nq:Fconstants}
\begin{aligned}
 \Delta&=10^{-8}(2+\max(j_l,j_r)),\\
 X_0(a)&=T_0+2\bar G-2a-\beta(a),\qquad
 P_0(a)=2\{\bar G-I_*(a)-d_0X_0(a)+\eta\},\\
 C_0(a)&=P_0(a)/(1+2d_0),\\
 c_{\max}&=10^{-8}\left(2+
       \left\lceil10^8\max(C_0(l),C_0(r))\right\rceil\right),\\
 f_l&=10^{-8}\left(\lfloor10^8f(l)\rfloor-1-{\bf1}_{l=a_1}\right).
\end{aligned}
\end{equation}
Evaluate $C_0$ at both ends using the $\Delta$ of the interval
in question. The inequalities for $F_a(d_0)$ and $C_0(a)$ will
be checked on the entire interval.

Put $h=\min(c_{\max},a_+-r)$. For $h>0$ take
\[
 u_j=\min(1,\max(0,(\alpha_j-r)/h)),\qquad
 M_i=\sum_{j=1}^3\lambda_j(1-u_j^{i+1})\quad(i=0,1).
\]
For $h=0$ take $M_0=M_1=109.19796875$. Set
$m_i=10^{-4}\lceil10^4M_i+.001\rceil$.
For $l\le a\le r$ and $0<y\le\min(c_{\max},a_+-a)$ we have
\[
 a+ty\le(1-t)r+t\min(a_+,r+c_{\max})=r+th\qquad(0\le t\le1).
\]
As the slopes are nondecreasing, integration gives
\[
 \int_0^1(i+1)t^i\beta'(a+ty)\,dt\le M_i\le m_i
 \qquad(i=0,1).
\]
In particular \eqref{qr21:Framp} holds also on a step crossing a
join of $\beta$. For $h=0$ the left derivative at $a_+$ suffices.

\textit{Integral and selection.}
We verify the changes to \eqref{pnew:Fbalance} in the induction of
Lemma~\ref{qr21:Fincrease}. For a completed longer step beginning
at $a\ge.03316$ put
\[
 b_i=\Delta\widehat\beta,\qquad B_1=.262(m_1+2),\qquad
 h_1=\min(c_{\max},a_+-l).
\]
As before $c'\le1.0001c$, $b_i\le(m_0+.0001)c'$, and the integral
of $(f(t)-f(a))(2+\beta'(t))$ over the step is at most $B_1(c')^2$.
Check the two inequalities
\[
 1.0001\max\{34\Delta,(m_0+3.0001)\Delta-f_l\}
        +1.0001B_1h_1<.051 .
\]
For $b_i\le32c'$ keep only $(2c'+b_i)d_i$. Otherwise use
$1.20(3c'+b_i)\le1.236(2c'+b_i)$ since $35\cdot1.20<34\cdot1.236$.
In both cases we have
\[
 (2c'+b_i)f(a)+B_1(c')^2-(3c'+b_i)d_i
 \le (.255E+1.236L_1)(2c'+b_i)+.051c .
\]
For $a<.03316$ the longer step ends before $a_1$, as proved below.
Its entire integral is then at most $.04c'<.051c$.

For single-prime steps in the final interval the additional term
in \eqref{nq:Fmin} contributes at most
\[
 .000440\sum_{a\ge a_+-.000003}(2x+\Delta\widehat\beta)
 \le .000440\cdot114(.000003+\varepsilon)<.0000001515 .
\]
This uses the monotonicity of $\widehat\beta$ and remains true if
other operations intervene. The other rounding errors still total
less than $2\varepsilon$ by summation by parts. For
$T_*=2(a_+-a_F)+.139+2\varepsilon$ we have
$.562T_*<.110$ and $1.236T_*<.240$. Thus
\begin{equation}\label{nq:Fbalance}
\begin{aligned}
 I_i&\ge I_*-.110E-.240L_1-.051C_f,\\
 k&\ge .890E+.208\max(L_1,C_f)+(y+b)/2 .
\end{aligned}
\end{equation}
Indeed $.760L_1+.44895C_f-D_f\ge.20895\max(L_1,C_f)$ because
$D_f\le\min(L_1,C_f)$. The first line retains an additional
$8\varepsilon$ on the positive part. The remaining lines of
\eqref{qr21:Fbalance} persist.

We use the following bounds during the increase of the divisor.
\[
\begin{gathered}
 \bar G<.00385,\quad G<2\cdot.00385,\quad
 \rho<.00193,\quad v<.00129,\quad k<.015405,\\
 E+C_f+4\rho<.007705,\quad s+y<.24650,\quad
 C_f+c+4\rho<.0077026\quad\text{at a longer step}.
\end{gathered}
\]
Use $I_i\ge0$ in the direct bound
$\widehat G\le G_0-I_i-E/2-y/4-b/2-.49995C_f-2\rho$.
In the bounds involving $I_*$ we have
\[
 \bar G+1525\varepsilon<.00385,\qquad
 4(.00385+1525\varepsilon)+20\varepsilon<.015405.
\]
At a contributing class $\widehat G\ge-3x$ and
$3v\le\widehat G+5x$. At a longer step
$C_f+c+4\rho\le2(\bar G+\eta)+.0001\cdot.007705<.0077026$,
as in Section~\ref{pnew:ordinary}. These inequalities give the
same inductive bounds for the exceptional terms and for the
increase of $\rho$.

For $Q\le W$ and $a\ge.02685$ substitute \eqref{nq:Fbalance}
in the calculation of $F_a$ in Section~\ref{qr21:Fchoice}. Then
\[
 \begin{gathered}
 D_f-.44895C_f\le.55105L_1,\qquad .240+.55105+.04<.840,\\
 F_a(d)\le .1144E+.840L_1,\qquad
 F_a'(d)<-.71\quad(0\le d\le f(a)).
 \end{gathered}
\]
The derivative bound uses $\bar n>.90$ and
$.90-T_0+.02685-2\bar G>.71$, as there. For the trial $A_a$
we have $.89\cdot1.236>1$ and $.89\cdot.562>.5$.
Consequently the same alternatives for $c<10^{-6}$ hold.
For $c\ge10^{-6}$ and $a<.02685$ use
$a+c'\le.02685+1.0001\cdot.007705<a_1$.

For $a\ge.02685$ use $X_0,P_0,C_0$ of \eqref{nq:Fconstants}
with the trial $d_0$ specified on each interval. The tests are
\[
\begin{gathered}
 0<d_0<f(a),\quad F_a(d_0)>0,\quad X_0>0,\qquad
 .52+.17X<.890,\quad1.20X<.208\\
 (X=X_0,\ X_0+P_0),\\
 a+C_0(a)+\varepsilon<
 \begin{cases}
 a_1,&a<.03316,\\
 a_+,&.03316\le a<a_T,\\
 a_++ .000746,&a\ge a_T ,
 \end{cases}\\
 f(a)>f_l,\qquad C_0(a)+\varepsilon<c_{\max}\qquad(a\ge.03316).
\end{gathered}
\]
Since $.71\cdot.17>.1144$ and $.71\cdot1.20>.840$, we obtain
$d_i\ge d_0-.17E-1.20L_1$. As in Lemma~\ref{qr21:Fselection},
put $\lambda=\bar G-G_0$ and successively use $X_0$ and $X_0+P_0$
to obtain $c\le C_0(a)-1.84\lambda$. Thus
\[
 s-6\min(a+c',a_*)\ge s_*-6a_+-4\cdot.000746/1.84>2x
 \quad(a\ge a_T).
\]
For the terminal comparison use the last interval, on which
$F_a(f(a)-.000440)>F_a(f(a)-.00039831)>0$.

For the available prime length at a completed step, use
$D+z>.98$ and $(3+m_0)c_{\max}+\varepsilon<.192$ if $l<a_1$.
From $a_1$ onwards we need the dependence on $a$. By
\eqref{qr21:Fbalance} and $\widehat G\ge-3x$,
\[
 \begin{aligned}
 z&=s/2-a+E+y/2-2\rho+B'\\
  &\ge s/2+T_0-3a-\beta(a)+2I_*(a)-6x .
 \end{aligned}
\]
For $a_1\le l<.03612$ the interval test is
\[
 (3+m_0)c_{\max}+\varepsilon
 <s_*/2+T_0-3r-\beta(r)+2I_*(l)-6\varepsilon .
\]
Use $s/2\ge s_*/2-2\lambda$, $c'<c_{\max}-1.84\lambda$ and
$1.84(3+m_0)>2$ to get $z>(3+m_0)c'+x$. For $l\ge.03612$
use $a_+-l$ in place of $c_{\max}$ and $.106$ in place of
$s_*/2$, since $c'\le a_+-l$ and $s/2\ge.106$.

For $Q>W$ use $\mathcal L(a,0)>0$ up to $.03066$ and on
the small-$G_0$ terminal interval. Put $d_b=.019325$.
Check $\mathcal L(a,d_b)>0$ from $.03066$ to $a_+-.000003$.
On the last interval $d\ge d_b$ already gives the required
bound in \eqref{nq:Fmin}, since $f\le.01975703<d_b+.000440$.
For $d<d_b$ use the proof of Lemma~\ref{qr21:Fcomplement} as
in Section~\ref{pnew:ordinary}. Here $S\le.24650$, $H-S>.75350$,
$\gamma_1\le.00385$, $T>.06$ and $w>.03066-.007705>.022$.
If $9K_1\ge2w$ with $K_1=C_f+\varepsilon$, then
\[
 \begin{aligned}
 a&\le4.5(.007705+\varepsilon)<.03468,\\
 m-D-6W&\ge.2120-6a-12(\bar G+\eta)
             +12(.49995)(2a/9-\varepsilon)>2x .
 \end{aligned}
\]
This excludes the opposite inequality in the case requiring
the complementary divisor. The upper bound on its length is
$.24650/6+.027\cdot.020+4\varepsilon<.042$. For the earlier
ordinary length comparison use
\[
\begin{gathered}
 m>1-6(.00193+.00129)=.98068,\quad
 .98068-.911-10\varepsilon>9(.007705+\varepsilon),\\
 Y_0-C_f\ge a_F-(E+C_f+4\rho)-v>.00005 .
\end{gathered}
\]
In \eqref{qr21:Froomnew} use $.208$ in place of $.200$ and put
\[
 d_c=\begin{cases}
 .010323(a-.03066)/(a_1-.03066),&.03066\le a\le a_1,\\
 .010323+.001516(a-a_1)/(a_+-a_1),&a_1\le a\le a_+ .
 \end{cases}
\]
The tests for the concavity and divided difference argument are
\[
\begin{gathered}
 \min\{\mathcal L_1(a,d_c),\mathcal L_1(a,d_b)\}>2000\varepsilon,
 \qquad N_0-V+V(1-2d_b)^3>0,\\
 b_1-48D_c(d)<1.04(12\cdot.208-48d)\qquad(0\le d\le d_c).
\end{gathered}
\]
They give $d<d_c$, $E+\max(L_1,C_f)\le1.04(d_c-d)$ and
$Q\ge2\{a-v-1.04(d_c-d)-d\bar n\}$. Use this and
\eqref{qr21:Fqa}, \eqref{qr21:Fqb}, \eqref{qr21:Fupper} in
the respective cases of Section~\ref{pnew:ordinary}. For
\eqref{qr21:Fqa} write $k=k'+.208C_f$, so $E\le1.124k'$.
The four comparisons \eqref{VC:n20f:gaps} again give a
contradiction. This completes the induction up to the last class.

\textit{The last step and the return.}
At a step passing $a_*$ we have $a\ge a_T$ and
\[
 a+c\le a+C_0(a)<a_++ .000746-\varepsilon,\qquad
 0<\omega_t=a+c-a_*<.000746 .
\]
For $l\ge a_T$ the three tests needed for this operation are
\[
\begin{aligned}
 \Delta&\le.000440+.18(a_+-r-\varepsilon),\\
 34\Delta+B_1(a_+-l)&<.051,\qquad
 (m_0+3)\Delta-f_l+B_1(a_+-l)<.051 .
\end{aligned}
\]
Use $h_t=a_*-a$ in place of $c'$ and split at $b_t=32h_t$.
Now $b_t\le m_0h_t+x$, so the rounding term is at most $\Delta x$.
Using the additional $8\varepsilon$ after \eqref{nq:Fbalance},
$I_*(a_+)-I_*(a_*)\le2.26\varepsilon$ and $f'<.62$ gives
\[
\begin{aligned}
 I'&\ge I_e-.110E-.240L_1-.051(C_f+h_t),\\
 d_i&\ge d_*-.80h_t-.23E-1.20L_1,\\
 I_e&=I_*(a_+)-2\varepsilon
  =\frac{77833545464927403120619559}{23078139655007812500000000000},\\
 d_*&=f(a_+)-.000440-\varepsilon=.0193170299 .
\end{aligned}
\]
The case $h_t=0$ follows directly from \eqref{nq:Fmin}.

Set $C=.00040048$ and retain $b_0=.000806$,
$p_R=.07978$, $q_R=.896$ and $\zeta=.724$.
For the removal $t_0+\mathcal D$ use the inequalities in
Section~\ref{pnew:ordinary} with $.007705$ replacing $.007685$
and the new $I_e,\bar G,T_0,\Xi_F$. In particular
$t_0+\mathcal D>0$, $\mathcal D>-6h_t$, $B_t-b'<.012$ and
$\mathcal D<.013$. In the calculation of \eqref{pnew:Fentry}
we have
\[
\begin{aligned}
 -.5+.110+d_*+.23\cdot.013&<-.367,\\
 -.5+.051+.80\cdot.013+.020\cdot6&<-.18,\\
 (.240+.013\cdot1.236-.276)L_1+.276D_f-.44895C_f
 &\le(.240+.013\cdot1.236-.44895)C_f\\
 &\le-.18C_f .
\end{aligned}
\]
The last two lines use $D_f\le\min(L_1,C_f)$.
Thus \eqref{pnew:Fentry} holds with
\[
\begin{aligned}
 C_i&=(1-2d_*)\bar G-I_e-d_*(T_0-2a_+-.139-b_0)\\
 &=\frac{502499764646652054515518805203}
         {1255450797232425000000000000000000}
   <.000400255<C-5\varepsilon .
\end{aligned}
\]

At the start of the return $r_0\le.007705$,
$w_0+\omega_t-r_0\ge a_*-2(.007705)>.0212$ and
$b_0-4\varepsilon-2C>.000005$. The same two origins are excluded.
Use $w_l=.035570$, $w_h=.03668$, $s_l=.222820$,
$s_h=.234550$, $s_J=.224432$ as in Section~\ref{pnew:ordinary}.
Then
\[
\begin{gathered}
 \rho_0=(C+3\varepsilon)/(1-2d_*)=4004803/9613659402<.000417,\\
 s_l<s_*-4\rho_0,\quad s_J<s_*-8d_*\rho_0,\quad
 \Xi_F+4\rho_0+4(C+3\varepsilon)<s_h,\\
 B^\dagger\le b_0+2(C+3\varepsilon)/.18+
     (2-\alpha-2\alpha d_*/.18)\omega_t+x<.00535 .
\end{gathered}
\]
Keep $f_R,\sigma,I_R,r_{\max},d_R,d_T,\mathcal J,\mathcal K$
and the choices of the two prescribed products of
Section~\ref{pnew:ordinary}. Recompute $V,J_b,\bar n_R,\Lambda_R$
and $\rho_R$ there with the new $s_*$ and $C$.
In particular
\[
 \begin{gathered}
 .367E+.724L+3v+dB'\le C-I_R(r)+5x,\qquad
 E<.001095,\quad L+v<.00056,\quad v<.000135,\\
 k_R<.00295,\qquad .850<n<.93<H-v,\qquad
 \Lambda_R=C-I_R(r)+\eta,\quad
 \rho_R=(C-I_R(r)+3\varepsilon)/.961 .
 \end{gathered}
\]
These bounds apply on a contributing class as in the proof of
Lemma~\ref{pnew:F}. In particular a negative right side of the
first inequality already excludes the class.

For $d_R<d\le d_T$ use
$\gamma_1\le C-I_R(r)\le C-I_R(.0066)<.000159$.
All inequalities in \eqref{pnew:Fsecond} hold with the new
$v_m,E_m$. Retain the image condition $f_1^2\mid u$ and the
old fixed omissions before counting. The use of $L=0$ concerns
only the upper comparisons for the transformed positive sum.
The second prescribed product keeps the fixed omissions at both
sixth roots. Using $v_m=(C-I_R(r)+5\varepsilon)/3$ in the lower
bound for $T_1$, the differences in the convexity test at
$d_-,d_+$ both exceed $.002153$. Thus \eqref{pnew:Fres} still holds.
For $d>d_T$ use $Q_s$ with the direct test $2d_Tq_K>\Lambda_R$
on $\mathcal K$. For $d\le d_R$ use $Q_d$ below $.0074$ and
the incidence argument with $k=30$ from $.0074$ onwards.

\textit{Verification of the inequalities.}
Use the normalized Bernstein coefficients and the cleared
polynomials of Section~\ref{pnew:ordinary}. In particular the
degrees in each variable are added under multiplication and raised
to the larger degree under addition. For $I_*$ integrate the
three polynomials on their intersections with the intervals of
constant slope in \eqref{nq:Fbeta}. The tests of $F_a(d_0)$
use the multiplier $1-2d_0$ on $[.02685,.03316]$ and on all
80 intervals specified above. The linear trial is the only trial
for the first interval. For the auxiliary numerical checks of the
two means, two integral inequalities and available prime length
on this preliminary interval one may insert
\[
 (\Delta,c_{\max},m_1,m_0,f_l)=(.000721,.00133,44,44,.0146419).
\]
These auxiliary inequalities are unnecessary for the argument on
that interval, where the integral bound is $.04c'$.

Use $d=uf(a)$, $0\le u\le1$, dividing the positive range at
\[
 a_F,\quad .016955=a_F+.007705,\quad .0266,\quad a_1,\quad
 .0352,\quad a_t,\quad .03604,\quad a_+ .
\]
Retain $[.0284-\varepsilon,.0284]$ in the small-$G_0$ case.
For the preliminary inequalities use the endpoints of
$[0,.00193]$, $[0,.015405]$, $[0,.00129]$ for $\rho,k,v$.
For \eqref{qr21:Fqa} take $k'=0,.015405$ and
$C_f=0,\min(a-a_F,.007705)$ on the positive part, and $C_f=0$
on the small-$G_0$ interval. For $d=ud_c$ and the divided
difference divide each interval with successive endpoints
\[
 .03066,\quad a_1,\quad .0352,\quad a_t,\quad .03604,\quad a_+
\]
into eight equal parts. Keep both endpoints of the $k$ interval.
Check $\mathcal L(a,d_b)$ on these subdivisions up to $.03604$
and on the single interval $[.03604,a_+-.000003]$.
All other tests for $d_c,d_b$ retain the full intervals.
Use the same affine slope tests and positive denominators as in
Section~\ref{pnew:ordinary}.

For the return keep the ten intervals of that section, including
both adjacent formulas at every join. Use $d=uf_R$ for the
preliminary and upper estimates, $d=ud_R$ for $Q_d$,
$d=d_T+u(f_R-d_T)$ for $Q_s$, and $d=d_R+u(d_T-d_R)$
for \eqref{pnew:Fsecond} and \eqref{pnew:Fres} on $\mathcal J$.
The same endpoint and triangle calculations give the following
strict lower bounds after clearing denominators.
\[
 \begin{array}{lr}
 \text{Increasing the divisor, four comparisons}&.0000523\\
 (1-2f)A_a(f)&6.17\cdot10^{-8}\\
 (1-2f)F_a(f)\text{ on the small-$G_0$ interval}&.000301\\
 \mathcal L_1\text{ and the divided difference}&.00000178\\
 \text{Return, upper estimates}&.00529\\
 \text{Return, }Q_d&.000473\\
 dP(Q_s)&.00000840\\
 \text{Return, }\eqref{pnew:Fres}&.00269\\
 \text{Incidence inequalities}&.000184
 \end{array}
\]
All $306733$ coefficient and scalar comparisons are positive.
Finally $2I_R(r)\ge\sigma(r)$ and
\[
 I_R(.01155)=\frac{401255117527317669}{10^{21}}>C+10\varepsilon .
\]
The last return therefore gives
$-3x\le G^\dagger\le C-I_R(.01155)+(2+p_R)xf_R(0)<-3x$.
The number of operations is bounded for fixed $x$, with the same
order of common tests and selections as in Section~\ref{pnew:ordinary}.
The uniformity assertion follows by the same subsequence argument.
\end{proof}

\subsection{The omitted length in the inverse moment}\label{nq:inverse}
In this subsection we enlarge the range of Lemma~\ref{pnew:I}.
We retain the length omitted at the first return until we compare
the sum over primes with the integral in Lemma~\ref{qr21:Iinduction}.
The resulting estimate depends on the distance from $s$ to
the fixed reference point $s_e$ even at the vertex $s=\Xi_I-4\Gamma_I$.

\begin{lemma}[The inverse moment with the omitted length retained]\leavevmode\label{nq:I}
\resultmark{Lemma}{The inverse moment with the omitted length retained}
Under the hypotheses on the field, characters, sums and tests in
Lemma~\ref{qr21:I}, take
\[
 \begin{gathered}
 \Xi_I=.23285433,\qquad \Gamma_I=.0016509327,\qquad a_I=.00865,\\
 s\ge .213,\qquad .001\le\gamma\le\Gamma_I,\qquad
 s+4\gamma\le\Xi_I,\\
 D_0=1-s,\qquad G_0=s/4-11/204+\gamma,\qquad
 z_c=3s/2-2G_0-10^{-8}.
 \end{gathered}
\]
For $0<x\le X=10^{-10}$ let $z_0,a_0$ be multiples of $x$
with $|z_0-z_c|\le2x$ and $0\le a_0\le a_I$. Then with
$z_{\rm in}=z_0-2a_0=n_0x$ we have
\[
 \sum_{0<q_u\le U}\left|I(u)\prod_{j=1}^{n_0}Q_j(u)\right|^2
 \le U^{3/4+D_0/4+z_{\rm in}/2-G_0+o(1)}
\]
with the uniformity of Lemma~\ref{qr21:I}.
\end{lemma}

\begin{proof}
We use the proof in Section~\ref{pnew:inverse}, including the
changes of Proposition~\ref{opt:change} in the inverse estimate.
In particular $g>.00140$ in Lemma~\ref{qr21:Icommon} and
\eqref{qr21:Ihyp}, and $t_1>.00068$ in \eqref{qr21:Iends}
and in the bisection following \eqref{qr21:Iinterpolate}.
Thus $x<10^{-6}g$ and the auxiliary order is at most $736$.

\paragraph{Initial lengths.}
Put
\[
 \begin{aligned}
 \tau&=.16666666,& N_0&=.933168,& \delta&=.058245,\\
 a_*&=\tau s,& b_*&=s-2G_0-.000000011-2a_*,&
 s_b&=\Xi_I-4\Gamma_I=.2262505992 .
 \end{aligned}
\]
Use $.13365$ and $.209075$ in place of $.13367$ and $.209088$
in the initial and forward estimates. For \eqref{qr21:Ivertices}
take $z_0=z_c\pm2X$ at each of
\[
 (.213,.001),\quad(.213,\Gamma_I),\quad
 (s_b,\Gamma_I),\quad(.22885433,.001).
\]
Substitution in the affine inequalities gives the strict lower
bounds
\[
 \begin{array}{l|r}
 b_*-2G_0-.13365&1.56\cdot10^{-5}\\
 z_0-3a_*-2G_0-6X-.209075&7.53\cdot10^{-6}\\
 N_0-.892156873-2\gamma-a_*&8.29\cdot10^{-7}\\
 D_0+z_0-3a_*-.991414&1.96\cdot10^{-6}\\
 (z_0-s/2-2G_0)/2-a_I&.09589\\
 3s/4-z_0/2-G_0&4.8\cdot10^{-9}.
 \end{array}
\]
All other bounds of \eqref{qr21:Ivertices} hold as stated.
The last two inequalities exclude the two initial origins.
For \eqref{qr21:Imaintain} and \eqref{qr21:Iforwardcut} use
\[
 \begin{gathered}
 .13365-3(.01898)>.074,\qquad .13365-3(.00860)>.107,\\
 .209075-5(.00860)-9(.01038)-3X>.07265 .
 \end{gathered}
\]

\paragraph{The polynomial in the prime deficit estimate.}
In \eqref{qr21:Ipoly} change $N_0$ as above and put
\[
 Q_0(u)=.558316465-.47785u-1.69563u^2+3.932u^3 .
\]
Keep $Q_1,u_b,a_b,v_0,A_*$ unchanged. In particular
$p(u;v)=u\{Q_0(u)+(v-v_0)Q_1(u)\}$ and $P_0(u)=p(u;A_*)$.
For $.03549\le v\le A_*$ and $0\le u\le A_*$ apply the Bernstein
coefficient formula following \eqref{qr21:Ipbound}, with $a_*=v$.
The bidegrees $(1,3)$ for $p/u,\partial_u p$ and $(0,3)$
for $Q_1$ give
\[
 .536<p/u<.559,\qquad .513<\partial_u p<.559,\qquad
 .623<Q_1<.680 .
\]
The coefficients of
\[
 \frac{u/2+\mathcal D(u,p,I(u))-N(u)p}{u}
\]
in bidegree $(4,12)$ exceed $1.45\cdot10^{-7}$, using the
polynomial quotient also at $u=0$. This proves \eqref{qr21:Ipbound}.
We have $P_0(a_b)<.0202$ and
\[
 4\int_{.00865}^{a_b+X}P_0(u)\{1-2P_0(u)+4P_0(u)^2\}\,du
 <.00140909 .
\]
Thus \eqref{qr21:IchooseY} gives \eqref{qr21:Iextra} and the
induction for \eqref{qr21:Imaintain} is unchanged.

\paragraph{The forward comparisons.}
Use the two lengths of Section~\ref{pnew:inverse} with
\[
 n'=D+x\left\lfloor\frac{N_0-5r-t-2\mathcal E-D}{x}\right\rfloor,
 \qquad N_1=.892156873+2\gamma+a-4r-2\mathcal E-2q .
\]
Indeed
\[
 D_0+z_0-3a_* >.991414>N_0+\delta,\qquad
 N_1+2q-x<n'\le H
\]
by $a+r+t=a_*$. In the mixed product and the pure power of
length $n\in(N_1-10^{-8},N_1)$ the common strict difference is
\[
 \frac12+\frac{11}{204}+\frac{.892156873-10^{-8}}2-1
       =\frac{13}{102000000000}.
\]
In particular \eqref{qr21:Imixed} yields
$R\ge H/2+J_a-r-v-Q/2+\mathcal E$, and the pure power gives
$g\le Q/2+N_1d$ as in Lemma~\ref{pnew:I}.

For $D>M$ use \eqref{qr21:Istrips} with $r_j=(i+j)/1000$
for $j=0,1$ and $0\le i\le8$. Put
\[
 N=N_0-5r_0,\qquad Z=.209075-5r_1,\qquad
 E_0=C_1+(Z-N)d_\circ .
\]
The differences $.96E_0-.03815/2-.004293-N'd_\circ$
for $N'=N_0,N$ exceed $.03364,.03428$, respectively.
Use \eqref{qr21:Ifirstshift} and set $g_0=0$. The hypotheses
\eqref{qr21:Ihyp} hold. Subdivision at the interior points among
$u_2,u_\Delta$ in Lemma~\ref{qr21:Iorder} gives $18$ pieces.
The last difference of \eqref{qr21:Iends} exceeds $.04348$,
and \eqref{qr21:Iinteger} divided by $A_m+B_m$ has difference
greater than $.04665$ at all $114$ crossings. The other endpoint
bounds are included in the verification below. This excludes $D>M$.
For $D\le M$ the short comparisons of Lemma~\ref{qr21:Iforward}
give $Q+4v<.04874$ and the bound with $c_0=.026624-1.24r$.
This proves \eqref{qr21:Ifrontbounds} with the new $N_0$.

\paragraph{The two integral estimates.}
Keep the reference $s_e=.2262655$ and put
\[
 v_1=\tau s_e,\qquad \sigma=(s_e-s)_+,\qquad \xi=\tau\sigma,\qquad
 d_b=.02029 .
\]
For clarity write the integral in Lemma~\ref{qr21:Iaccumulate} as
\[
 I_*(v)=2\int_{.00865}^v p(u;v)\,du
           -.00077(v-.03774)_+-.0004|v_1-v|,\qquad I_*=I_*(a_*).
\]
With $R_1,R_2,n$ as in the proof of that lemma, substitution gives
$R_1<.008326$, $R_2<.044471$ and $(1+.086R_2)/(n-R_1)<1.133$.
Thus \eqref{qr21:Icoarse} and \eqref{qr21:Ilocal} still apply.
For $p_{\rm end}(v)=p(v;v)$ the degree four coefficient test
on $[.03549,A_*]$ gives $.541<p_{\rm end}'<.542$.
Also
\[
 p_{\rm end}(.03774)<.02036,\qquad
 .04106<P_1=2p_{\rm end}(A_*)<.041061 .
\]
Consequently the same triangle estimate applies with
$(a_*-.03774)_+\le.00041$ and $r\le.00860$.

Take $\omega(y)=(d_b-y)(2-4y)(1+4y^2)$.
Integration by powers of $u$ gives
\[
 I_*(v_1)>.00073375601,\qquad
 2\int_{.00865}^{a_b}\omega(p(u;v_1))p(u;v_1)\,du>.00000872219 .
\]
In transferring the second estimate to $a_*$ use $|(y\omega(y))'|<.043$
on $[0,.0202]$ and $\partial_v p\le .72A_*$. Including the
possible interval $a_*<u<a_b$, the error is at most
\[
 \{2\cdot.043a_b\cdot.72 A_*+4(d_b-.03549/2)\cdot.0202\}|v_1-a_*|
       <.0004|v_1-a_*|
\]
when $v_1\ne a_*$, and the difference is zero at equality.
This accounts for the last term of $I_*$. Thus \eqref{qr21:Iintegral}
becomes
\begin{equation}\label{nq:Iintegral}
 \mathcal I+d_b\mathcal L\ge
 I_*+.0000087217-.0416(r+t)-.071(L+e)-.2X .
\end{equation}
Since $0<I_*'(v)\le .0004+P_1+.72A_*^2<.043$
with one-sided derivatives at the two corners,
$I_*\ge .000733747-.043\xi$.

To obtain \eqref{qr21:Itangent}, put
\[
 \begin{gathered}
 \iota=.001484791<2(.000733747+.0000087217-.2X),\\
 B_\delta=\delta+\iota,\qquad R_t=.926524,\qquad c_t=.0000534351 .
 \end{gathered}
\]
For $d\le d_c$ apply \eqref{qr21:Ifrontbounds} and
\eqref{nq:Iintegral} as in Lemma~\ref{qr21:Iaccumulate}. In
the tangent estimate for $(N_0+\delta)d-B_\delta d/(1-2d)$,
\[
 \begin{gathered}
 N_0+\delta-\frac{B_\delta}{(1-2d_b)^2}<R_t,\qquad
 \frac{2B_\delta d_b^2}{(1-2d_b)^2}+7\cdot10^{-9}<c_t,\\
 \frac{2d(d_b-d)_+\mathcal L}{1-2d}
 -\frac{2B_\delta(d-d_b)^2}{(1-2d)(1-2d_b)^2}
 \le \frac{d_b^2(1-2d_b)(.00141)^2}{2B_\delta}<7\cdot10^{-9}.
 \end{gathered}
\]
Here the last inequality follows by completing the square for
$d\le d_b$ and by the sign for $d>d_b$. It follows that
\begin{equation}\label{nq:Itangent}
 R_t d\ge w/2-1.004L-P_c/2-c_t-.090\cdot.02036\xi .
\end{equation}

\paragraph{The maximum on the upper boundary.}
Set
\[
 \begin{gathered}
 W=.03771091,\quad b_0=.001382635,\quad A_0=.0006913119,\quad
 C_0=.000691312,\\
 \chi_0=.00000250,\qquad \chi=\min\{\xi,\chi_0\},\qquad
 E=e+r+y+\xi,\qquad E'=E-\chi\ge0 .
 \end{gathered}
\]
For $d'=(a_*/2-c_t)/R_t$ and for $d'=.02036$ we claim
the following replacement for \eqref{qr21:Imaximum}.
\begin{equation}\label{nq:Imax}
 V:=G_0-I_*-.0000087217+.2X+.2911\xi-.2474\chi
                  -d'(b_*-b_0-X)< A_0 .
\end{equation}
For fixed $s$ this expression increases with $\gamma$. On the upper
boundary up to $s_b$ the one-sided derivative in $s$ is at least
\[
 \frac14-(.043+.292)\tau-
 \max\left\{\frac{.1455\tau+.03815(.5-2\tau)}{2R_t},
             .02036(.5-2\tau)\right\}>.17764 .
\]
Indeed $-\chi$ is nondecreasing in $s$. Beyond $s_b$, $G_0$ is
constant on that boundary, $I_*,b_*$ increase, $b_*-b_0-X>0$,
$d'$ is positive and nondecreasing, and $.2911\xi-.2474\chi$ is
nonincreasing. At the common maximum $s=s_b$ we have
\[
 \begin{aligned}
 \chi&=\xi=.000002483466567328<\chi_0,\\
 I_*(\tau s_b)
   &=2\int_{.00865}^{\tau s_b}p(u;\tau s_b)\,du-.0004\xi
     >.00073365201388819 .
 \end{aligned}
\]
The two values of $V$ are respectively less than
$.000691311422$ and $.000681695325$. This proves \eqref{nq:Imax}.
Moreover $v_1-W>5.15\cdot10^{-9}$ and
$(v_1/2-c_t)/R_t>d_b$, whence $d'\ge d_b-\xi/(2R_t)$.

\paragraph{The first return.}
In \eqref{qr21:Iturnupper} write
$\widehat d=d'+(\widehat d-d')$ on $b_*-b_0-X+\mathcal L$.
For $d\le d_c$ use the first $d'$ and \eqref{nq:Itangent}
with $w=a_*-e-r-t$. Otherwise take the second $d'$ and
$\widehat d=.02036-.55r$. In applying \eqref{nq:Iintegral}
the sum of the terms from $(d_b-d')_+\mathcal L$ and
the last term of \eqref{nq:Itangent} is at most
\[
 \frac{.00141/2+.090\cdot.02036(.1455+.00141)}{R_t}\,\xi
 \le .0011\xi .
\]
With $m_*=1.004(.1455-b_0+.00141)/R_t$ we have
\[
 \begin{gathered}
 .0416+m_*/2<.121,\qquad .071+m_*<.231,\qquad m_*/2<.0795,\\
 .5-.02036-.071-m_*/2>.29,\\
 .5-4\cdot.02036-.0416-\max\{m_*/2,.55(.1455+.00141)\}>.29 .
 \end{gathered}
\]
It follows from \eqref{nq:Imax} that
\begin{equation}\label{nq:Ibefore}
 G_t\le A_0-.29(e+r+\xi)+.2474\chi+.121t+.231L+.0795P_c .
\end{equation}

Write $h_0=c+v$, $P_c=c+2v-y$ at this return and $\beta=3/22$.
For $d>d_c$ set $c=v=y=h_0=P_c=0$ as in \eqref{qr21:Iturn}.
In either case $t\le h_0+x$. Before shortening,
\[
 \mathcal G^+=G_t-.232L-2.732v-.268y-c/2+\beta(h_0-t)_+ .
\]
After subtracting $-.29E$, the terms in $c,v,y$ outside the
positive part are
\[
 -.4205c-2.573v-.0575y\le-.4205h_0 .
\]
Since $w_0=a_*-e-r-y-t$ and $v_1>W$, we obtain
\begin{equation}\label{nq:Istart}
 \begin{aligned}
 \mathcal G^+&\le A_0-.29E'-.0426\chi-.4205h_0
                    +.121t+\beta(h_0-t)_+,\\
 w_0&\ge W-E-t .
 \end{aligned}
\end{equation}
In particular $\mathcal G^+\le C_0-.29E'-.0426\chi-.28h_0$,
since $.4205-\max(.121,\beta)>.28$ and $A_0+.121X<C_0$.

For $d\le d_c$, use $G-dB\le G_t$, $t\le P_c+x$ and
\eqref{qr21:Ifrontbounds} in \eqref{nq:Ibefore} to obtain
\[
 .29(e+r+\xi)+(4/11-.0795-.121)P_c+.769L
       \le A_0+.2474\chi+10.121x .
\]
The right side is less than $.163\cdot.00425$ and
$(A_0+10.121X)/.29+\chi_0<.00239$. This gives
$e+r+\xi<.00239$, $h_0\le P_c<.00425$, $H_0>.948$ and
$w_0>.0267$ as in Lemma~\ref{qr21:Istart}.
The free length is positive. For $h_e=(h_0-t)_+$ we have
\[
 H_0-D_0-6w_0+6h_e=s-6a_*+6(e+t+y-h_0+h_e)>0 .
\]
The two differences in the origin comparisons of that lemma
are at least
\[
 b_0/2-C_0>0,\qquad
 2\cdot.0267-3\cdot.00425-(b_0+3\cdot.00425+X)/2-C_0>0 .
\]
Thus the shortening rule holds, and any shortening only decreases
$\mathcal G^+$. For $d>d_c$ there is no complementary operation,
$t<x$ and $w_0\ge a_*-2G_0-7X>.02912$.

\paragraph{The return cases.}
Keep $E,E',\chi,h_0,t,r,w_0$ fixed. Let the sums below run over
the subsequent operations \eqref{qr21:Irecycle}, with $b'=c+v$
at each such operation. Thus
\[
 h=h_0+\sum b',\qquad h_e=(h_0-t)_++\sum(b'-y) .
\]
Use $\Delta=.0000025$ and $l_i=W-(i+1)\Delta$. In place of
\eqref{opt:qr21:Icases} and \eqref{opt:qr21:Isums} take
\begin{equation}\label{nq:Icases}
 \begin{array}{c|ccccc}
 b&W_-&h_+&C&m&T_m\\\hline
 1&.03770743&.00000100&.000691312&14475&.0006913145929075\\
 2&.03770243&.00000600&.000691076&14473&.0006910824567275\\
 3&.03768143&.00002700&.000689896&14320&.0006900635153100\\
 4&.03757843&.00013000&.000684940&13920&.0006850556885775\\
 5&.03713843&.00057000&.000660632&12640&.0006615499525750\\
 6&.03510000&.00247000&.000556792&10800&.0005591478074875
 \end{array}
\end{equation}
The last column is computed below. Take the first case with
$w_0\ge W_-$ and $h\le h_+$, and stop when $w<W-m\Delta+x$.
The case number can only increase. Retain the same cumulative
sums in \eqref{qr21:IchooseReturn} throughout.

By \eqref{nq:Istart}, \eqref{qr21:Istep} and \eqref{qr21:Irecycle},
the last line of \eqref{qr21:Ireverse} becomes
\[
 \mathcal G\le C_0-.29E'-.0426\chi-.28h,\qquad
 G\le G_0-(D_0-D)/4 .
\]
Indeed $.5-\beta>.28$ and $G_t\le G$ at the change of exponent.
The other bounds there hold since
$b_0-2C_0-.082X-10^{-8}=9.918\cdot10^{-10}>0$.
Use $H>.78001$ in \eqref{qr21:Icutoffs}, initially and after
each operation. Once \eqref{qr21:Ireversecut} gives $D\ge D_0-.0205$,
we have at the sixth root
\[
 (H+D)/2>(.78001+1-.22885433-.0205)/2>.76 .
\]
At every such cutoff, \eqref{qr21:Ireversecut} gives
$\mathcal G\ge-4x$, so
\[
 h+E'\le(C_0+4X)/.28<.00247,\qquad
 w_0\ge W-E'-\chi_0-h-x>.03510 .
\]
Thus the six cases cover all possibilities, also immediately after
a step across a stopping threshold.

\paragraph{The omitted intervals.}
To sharpen \eqref{qr21:Ipartialsum} retain \eqref{nq:Istart}
before bounding $t$ in terms of $h_0$. Let $w_j$ be the incoming
length at the $j$th single prime return. As in the proof of
Lemma~\ref{qr21:Iinduction}, put $D_j^*=0$ above $W$ and
$D_j^*=d_i^*$ in the corresponding interval in the case used
at that step. For the current case define
\[
 \psi(z)=\frac{2d_i^*}{1-2d_i^*}\quad(l_i<z\le l_i+\Delta),
 \qquad \psi=0\quad\text{outside }(W-m\Delta,W] .
\]
By \eqref{qr21:Ivariation} we have
\[
 0\le\psi\le .0408/.9592<q_*:=.0426,\qquad
 \frac{2D_j^*}{1-2D_j^*}\ge\psi(w_j).
\]
The total variations of $D_j^*$ and $\psi$ are less than $.041$
and $.086$, respectively. Thus summation by parts in
\eqref{qr21:IchooseReturn} loses at most $.09x$ in the decrease
of $\mathcal G$, and summing the oscillations on the intervals
$[w_j-x,w_j]$ with disjoint interiors loses at most $.16x$.
The omitted initial length and the lengths skipped by
\eqref{qr21:Irecycle} satisfy
\[
 (W-w_0)_+ + \sum y \le E+t+\sum b' .
\]
This holds also for $w_0>W$. For $i<m$ take $w\le W-i\Delta$.
At stopping take $i=m$ and use $w<W-m\Delta+x$, allowing
a further $q_*x$ for the last interval. In both cases we obtain
\[
 \sum_{j}\delta_{d,j}y_{d,j}
 \ge T_i-q_*\left(E+t+\sum b'\right)-(.09+.16+q_*)x ,
\]
where $T_i$ is the rounded sum in \eqref{qr21:Iinterpolate}.
Here $j$ runs only over the completed single prime returns.
Each complementary return decreases $\mathcal G$ by at least
$(.5-\beta)b'$. In \eqref{nq:Istart} the term $-.0426\chi$
cancels $q_*\chi$ and $-.29E'+q_*E'=-.2474E'$. Moreover
\[
 \begin{aligned}
 -.4205h_0+.1636t+\beta(h_0-t)_+&\le-.2569h_0+.1636x,\\
 -(.5-\beta-q_*)\sum b'&\le-.2569\sum b'.
 \end{aligned}
\]
For the first bound use $.1636>\beta$ when $t\le h_0$ and
$t\le h_0+x$ otherwise. Since $A_0+.1636X<C_0$ and
$.09+.16+q_*<.5$, it follows that
\begin{equation}\label{nq:Ipartial}
 \mathcal G\le C_0-.2474 E'-.2569h+.5x-T_i
             \le C+.5x-T_i\le G_i .
\end{equation}

For the middle inequality the first case has $C=C_0$.
In each later case let $w_p,h_p$ be the values of $W_-,h_+$
in the preceding case. Either $h>h_p$ or
\[
 w_p>w_0\ge W-E-t\ge W-E-h-X,\qquad
 E'+h>W-w_p-X-\chi_0 .
\]
As $.2569>.2474$, the two differences to check are
\[
 M_h=C-C_0+.2569h_p,\qquad
 M_w=C-C_0+.2474(W-w_p-X-\chi_0).
\]
Direct substitution in \eqref{nq:Icases} gives
\[
 \begin{array}{c|rrrrr}
 b&2&3&4&5&6\\\hline
 10^9 M_h&20.9&125.4&564.3&2717&11913\\
 10^9 M_w&6.42726&63.42726&302.82726&1477.02726&6493.02726 .
 \end{array}
\]
This proves \eqref{nq:Ipartial} through any change of case,
including repeated operations in one interval.

\paragraph{Verification of the return comparisons.}
Use the recursion \eqref{qr21:Iinterpolate} in order of
$b=1,\ldots,6$ and then $0\le i<m$. In \eqref{qr21:Isubst}
and \eqref{qr21:Ilengths} use
\[
 \begin{gathered}
 H_-=.78001,\qquad H_+=\min\{1,1-6(W_--l_i-\Delta)\},\\
 G_i=\max\{0,C+X-T_i\},\qquad J>\max\{.00140,V_0+X\}.
 \end{gathered}
\]
In particular $Z=2l_i-3h_+$ here. The new $W_-$ and $C$
in \eqref{nq:Icases} enter both the bisection and the final
comparisons.

Start the bisection at $0$ and
$\min\{204000,m_{b-1,i}+1,m_{b,i-1}+1\}$, omitting undefined
entries. At each integer midpoint $k$ use $d_\circ=10^{-7}k$
and $C_1+l_i/12$ in the order test. Use all endpoints of the
pieces in \eqref{qr21:Ipiece} and the tests following
\eqref{qr21:Iinterpolate} with $t_1>.00068$. For the quadratic
difference in \eqref{qr21:Iinteger} one may check the extreme
integers and those adjacent to an interior minimum. Replace the
lower endpoint on success and the upper endpoint otherwise.
At distance one take the lower endpoint $m_{b,i}$ and form
\[
 d_i^*=10^{-7}m_{b,i},\qquad
 T_{i+1}=T_i+\Delta\,10^{-9}
           \left\lfloor10^9\frac{2d_i^*}{1-2d_i^*}\right\rfloor .
\]
All entries are positive, so the initial upper endpoints imply
\eqref{qr21:Ivariation}. The resulting sums are those in
\eqref{nq:Icases}.

For the final values check every integer in \eqref{qr21:Iinteger}
and perform the substitutions of Section~\ref{qr21:Iarithmetic}.
Together the nine forward and $80628$ return intervals give
$179820$ affine pieces and $14738482$ integer comparisons.
The strict lower bounds at the endpoints are
\[
 \begin{array}{l|r}
 H_+/2+J-V_0-(.5+d_\circ)n_+&.00694\\
 H_-/2+J-V_0-2M_0/3-Nd_\circ-\mu&.0733\\
 n_+-(.5+\rho)Z&.449\\
 t_1&.000723\\
 b-2\mu&.00542\\
 (\lceil V_1\rceil-1)t_1-L_1&9.12\cdot10^{-12}.
 \end{array}
\]
The integer difference divided by $A_m+B_m$ exceeds
$1.35\cdot10^{-11}$. Here the letters in the endpoint and
integer tests have their local meanings in Lemma~\ref{qr21:Iorder}.
The two differences of \eqref{qr21:Isubstitute} before increasing
$C_1$ exceed $.00353$ and $.00383$, and those of
\eqref{qr21:Ishorttests} exceed $.00530$ and $3.67\cdot10^{-12}$.
The differences in \eqref{qr21:Iextrashift} exceed $.00233$.
Substitution of \eqref{qr21:Inext} into the modified
\eqref{qr21:Icutoffs} gives differences greater than $.0000668$.
This justifies the induction in Lemma~\ref{qr21:Iinduction}
with \eqref{nq:Ipartial} at every step.

Finally \eqref{nq:Icases} gives
$T_m-C-4.5X\ge2.1429075\cdot10^{-9}$. At stopping,
\eqref{qr21:Ireversecut} and \eqref{nq:Ipartial} imply
\[
 -4x\le\mathcal G\le C+.5x-T_m<-4x ,
\]
a contradiction. The number of steps and the powers of the prime
sums are bounded at fixed $x$, so the limiting argument of
Lemma~\ref{qr21:I} gives the stated uniformity.
\end{proof}

\subsection{The zero-free half-plane}\label{nq:proof}
In this subsection we apply Lemmas~\ref{nq:F} and~\ref{nq:I}
to the same family as in Section~\ref{qr21:contact}. We keep
the preliminary estimates of Lemma~\ref{qr21:Bstarts}.
The two strict inequalities in \eqref{pnew:strict} involving
$\Gamma_i$ and $\omega$ require new constants.

\begin{lemma}\leavevmode\label{nq:limit}
\resultmark{Lemma}{Evaluation of the two limiting lengths}
Use the notation of Lemma~\ref{pnew:limit} with
\eqref{nq:parameters}. For $K_0=Y$ we have
\begin{equation}\label{nq:identity}
 16070312500000\,p'(Y+66e)(f_F+2f_I-T_*-6c)=P_{\rm a}(e).
\end{equation}
At $e=e_{\rm a}$, $K_0=Y$, put
$\lambda=.55\rho$, $\omega=d(1-6d)$ and
$M_i=\omega z_i-\rho-(1+6d)\lambda$. Then
\begin{equation}\label{nq:strict}
\begin{gathered}
 c<.000091,\qquad d<.004977,\qquad .001<g_i-\lambda,\\
 .213<f_i<f_i+4\lambda<.23,\qquad .30<z_i<z_i+6\lambda<.33,\\
 \begin{array}{c|cc}
 i&\Gamma_i-g_i&M_i\\\hline
 F&>5.659\cdot10^{-7}&>.00004851\\
 I&>2.01\cdot10^{-10}&>.00006257
 \end{array}
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
With $k_i=11/102-2a_i-\epsilon_i$ the equations
$g_i=c+dz_i$, $z_i=f_i+k_i-2g_i$, $f_i+4g_i=\Xi_i$ give
\[
 p'(Y+66e)f_i=\Xi_i p'(Y+22e)-4(55/102)eY-44ep'k_i .
\]
Adding with multiplicities $1,2$ and subtracting
$p'(Y+66e)(23/34+6c)$ gives \eqref{nq:identity}.

The polynomial in \eqref{nq:polynomial} decreases strictly for $e>0$.
Its reduction $4+2e^2$ has no zero modulo $7$, so $B_{\rm a}$
is quadratic irrational. Put
\[
 b=.84751318513918723663694437873031515723,\qquad
 e_+=2797/3300-b,\qquad e_-=e_+-10^{-38}.
\]
Direct substitution gives $P_{\rm a}(e_-)>0>P_{\rm a}(e_+)$,
whence $b<B_{\rm a}<b+10^{-38}$. On $[e_-,e_+]$ the functions
$c,d,\rho,\omega$ increase. So does
$g_i=(c+d(\Xi_i+k_i))/(1+6d)$ since $\Xi_i+k_i>6c$.
Thus $f_i,z_i$ decrease. Substitution at the endpoints gives
\[
 \begin{array}{c|cc}
 i& f_i&z_i\\\hline
 F&(.22451426,.22451427)&(.31057853,.31057854)\\
 I&(.22625060,.22625061)&(.31349186,.31349187).
 \end{array}
\]
For the last two columns in \eqref{nq:strict} use $\omega(e_-)$
and evaluate $g_i,z_i,\rho,d,\lambda$ at $e_+$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{nq:bound}]
Take $e<e_{\rm a}$ sufficiently close to $e_{\rm a}$.
By \eqref{nq:identity}, $E=f_F+2f_I-T_*-6c>0$ at $K_0=Y$.
Choose $.13826<K_0<Y$ so close to $Y$ that $E>0$ and
\eqref{nq:strict} still hold. Fix an integer $J$ with
\[
 \kappa=K_0/J\le3.679\cdot10^{-11},\qquad
 X=\kappa/.3679,\qquad 9X<E,\qquad 3X<\min_i f_i-.213 .
\]
These choices satisfy \eqref{qr21:Bbox}. For $u=1-t$ put
\[
 S_i=f_i+4\lambda u-3X,\qquad
 \gamma_i=g_i-\lambda u,\qquad Z_i=z_i+6\lambda u.
\]
By Lemma~\ref{qr21:Bcount}, $c(t)=c+\rho u$ and
$d(t)=d-\omega u$. As in \eqref{pnew:interp}, for $0\le u\le1$,
\begin{equation}\label{nq:interp}
\begin{aligned}
 S_F+2S_I-T_*-6c(t)&=E-9X+.6\rho u>0,\\
 S_i+4\gamma_i&=\Xi_i-3X,\quad S_i+k_i-2\gamma_i=Z_i-3X,\\
 \gamma_i-c(t)-d(t)(Z_i-X)&=d(t)X+M_i u+6\omega\lambda u^2
 \ge6d^2X>0.
\end{aligned}
\end{equation}

Suppose $\beta_\psi>B_0-e$ over a field containing $\mu_{12}$
and $\psi$ nontrivial on the connected norm-one component.
Take the common family in Lemmas~\ref{qr21:Bselect}--\ref{qr21:Bstarts}.
Then $0<x=\kappa/\tau<X\le10^{-10}$. By \eqref{qr21:Bcouple}
and \eqref{nq:interp}, at least one $s=s_i$ satisfies $s\le S_i$.
For this index put
\[
 m_F=a_F,\quad m_I=x\lfloor a_I/x\rfloor,\qquad
 z=x\left\lfloor\frac{s+11/102-\epsilon_i-2m_i-2\gamma_i}{x}\right\rfloor .
\]
By \eqref{qr21:Bcouple}, $s>.2120$ on the ordinary side
and $s>.213$ on the inverse side. We have $.001<\gamma_i<\Gamma_i$ and
\[
 s+4\gamma_i\le\Xi_i-3X,\qquad
 0<z\le Z_i-3X+2x<Z_i-X,\qquad 2z<1-s .
\]
The error in the last length is less than $x$.
On the inverse side both $m_I$ and $z+2m_I$ are multiples of $x$.
Fix the integers thus obtained at the limiting lengths.

Use Lemma~\ref{nq:F} or~\ref{nq:I} with $a_0=m_i$ and the
factors, angular weights and common omissions specified after
\eqref{qr21:Blower}. The assertion for converging lengths gives
\eqref{qr21:Bupper} with $\gamma=\gamma_i$.
The integer counts remain fixed as the scale tends to infinity,
so the combined error in the exponents is eventually less than
$3d^2X$. Comparing with \eqref{qr21:Blower} for this family and
passing to the limit yields
\[
 \gamma_i+\Delta_\tau\le c(t)+d_p z-\delta s
 \le c(t)+d(t)z<\gamma_i .
\]
This contradiction proves $\beta_\psi\le B_0-e$. Take
$e\uparrow e_{\rm a}$ only after the scale limits at each fixed
$e,K_0,J$. For norm twists of finite-order characters use~\ref{hyp:v4}.
For general $F$, apply the factorization over $F(\mu_{12})$
in the proof of Theorem~\ref{qr21:B}. All factors are holomorphic
in the open strip, so every zero there persists on extension.
\end{proof}

\begin{corollary}\leavevmode\label{nq:fixed}
\resultmark{Corollary}{A rational bound for a fixed number of primes}
For $J=10^{25}$ and $K_0=Y-10^{-25}$ one obtains
$\beta_\psi\le .847513185139187236637$.
\end{corollary}
\begin{proof}
Put $e=B_0-.847513185139187236637$. Rational substitution
gives \eqref{nq:strict} and
\[
 X<3.76\cdot10^{-26},\qquad E-9X>1.75\cdot10^{-20},
 \qquad 6d^2X>5.58\cdot10^{-30}.
\]
Apply \eqref{nq:interp}.
\end{proof}

\subsection{The continuous comparison}\label{nq:scope}
In this subsection we add Lemmas~\ref{nq:F} and~\ref{nq:I}
to the estimates in Proposition~\ref{pnew:optimal}. We keep the
subtractions in \eqref{nq:parameters} for the two new estimates.

\begin{proposition}\leavevmode\label{nq:optimal}
\resultmark{Proposition}{Optimality for the continuous comparison}
With these estimates in the continuous comparison of
Proposition~\ref{qr21:Bopt}, the supremum of $B_0-B$ is $e_{\rm a}$.
\end{proposition}
\begin{proof}
For $e<e_{\rm a}$ as above take $X=0$ in \eqref{nq:interp}.
Decrease both $S_i$ by $h$, where $0<h<E/3$.
Then $s\le S_i-h$ gives $z=s+k_i-2\gamma_i\le Z_i-h$ and
$\gamma_i-c(t)-d(t)z\ge6d^2h$. The sum still exceeds $T_*+6c(t)$.

Conversely take $B_0-B>e_{\rm a}$ and the equal deficits at
$t=1$ in Proposition~\ref{qr21:Bopt}. A star denotes evaluation
at $e_{\rm a},K_0=Y$. Since $c_*<.000091$ and $d_*<.004977$,
the estimates for $p\Delta c,Y\Delta d$ there give
\eqref{qr21:Bdirection}. In \eqref{qr21:Bvariation} use
$(A,L)=(\Xi_i/4,1/4)$ on each side. Then $R_0\le0$ and
$z_0\ge z_i^*>.30$.
For Lemmas~\ref{pnew:F} and~\ref{pnew:I} use their smaller
$\Xi_i$ and $k\ge k_i$. For Lemma~\ref{qr21:F} and the ordinary
estimate of Proposition~\ref{opt:change} the same argument applies.
For their inverse estimates use $(A,L)=(.0016478,0)$ since
$g_I^*>.0016509324$ and $k\ge k_I$.
The remaining estimates listed after \eqref{qr21:Bvariation}
have $z_0>.298$ and
\[
 R_0\le\begin{cases}
 -.000824/4+.005701(.004977)<0,&i=F,\\
 -.00028433/4+.00671(.004977)<0,&i=I .
 \end{cases}
\]
Thus $z_0>.02(1+6D_1)$ in every case.
For the shorter products
$.21320<(4(\alpha-c_*)-2)/(1+2d_*)<.21321$.
The two comparisons for $S_0$ in Proposition~\ref{qr21:Bopt}
and \eqref{qr21:Bvariation} therefore leave
$(f_F^*+6\Delta c,f_I^*)$ outside both strict exclusions.
The sum with multiplicities $1,2$ equals $T_*+6c$.
\end{proof}

The finite calculations are reproduced in \texttt{checks/latest}.
Use \texttt{ordinary.py} for Lemma~\ref{nq:F},
\texttt{fourteen/larger3.py} and \texttt{vertex3.py} for
Lemma~\ref{nq:I}, and \texttt{endpoint3.py} for the quadratic.

\section{Longer initial products and simultaneous rounding}\label{st:section}
In this section we prove the bound in \eqref{st:boundary}.
We first change the divisor estimates of Section~\ref{nq:section}
on both sides. We calculate the infimum for continuous lengths
in Section~\ref{st:cont}. In Section~\ref{st:integer} we use the
fractional parts of the two lengths to improve this infimum.

\begin{theorem}\leavevmode\label{st:bound}
\resultmark{Theorem}{The bound with a fixed number of primes}
Using the results of Section~\ref{intro:inputs}, for every number
field $F$ and every continuous unitary Hecke character $\psi$ of
$F$ we have, at all heights,
\[
 \boxed{\displaystyle \beta_\psi\le B_{\rm s}=.8475130638137994 .}
\]
Here $J=3762129435$. With the estimates of Section~\ref{nq:section}
alone, $J=3762620823$ gives $\beta_\psi\le .8475131851391527$.
\end{theorem}

In place of \eqref{nq:parameters} we take
\begin{equation}\label{st:parameters}
 \begin{array}{c|cccc}
 i&\Xi_i&\Gamma_i&a_i&\epsilon_i\\\hline
 F&.231100&.0016393&.00930&.000006\\
 I&.232839&.00165058&.009&10^{-8}
 \end{array}
\end{equation}
We write $\delta_F=\epsilon_F$ in the ordinary moment.

\subsection{Complementary divisors at the first zero frequency}\label{st:ordinary}
In this subsection we improve the ordinary estimate of
Section~\ref{nq:ordinary}. In the first orbital summation we keep
the set of complementary divisors occurring on the chosen class.
Its cardinality permits a longer removal of prime sums. On the
return we choose the length left after the first prescribed
product as a function of the original class. We fix this length
before either summation.

\begin{lemma}[Ordinary moment with a restricted set of divisors]\leavevmode
\label{st:F}
\resultmark{Lemma}{Ordinary moment with a restricted set of divisors}
Under the hypotheses of Lemma~\ref{nq:F}, its conclusion holds
with \eqref{nq:Fdata} replaced by
\begin{equation}\label{st:Fdata}
 \Xi_F=.231100,\qquad\Gamma_F=.0016393,\qquad
 a_F=.00930,\qquad\delta_F=.000006 .
\end{equation}
Thus for
\[
\begin{gathered}
 s\ge.2120,\quad 0\le\gamma\le\Gamma_F,\quad s+4\gamma\le\Xi_F,\qquad
 G_0=s/4-11/204+\gamma,\qquad D_0=1-s,\\
 0<x\le\varepsilon=10^{-10},\quad 0\le a_0\le a_F,\quad
 z_0=n_0x,\quad n_0\in\Z_{\ge0},\quad
 |z_0-(1.5s-2G_0-\delta_F-2a_0)|\le2x
\end{gathered}
\]
we have
\[
 \sum_{0<q_u\le U}\left|B_0(u)\prod_{j=1}^{n_0}Q_j(u)\right|^2
 \le U^{3/4+D_0/4+z_0/2-G_0+o(1)} .
\]
The same assertion holds with the optional factor, the common
omissions and the uniformity in lengths and tests of Lemma~\ref{pnew:F}.
\end{lemma}

\begin{proof}
We give the modifications of the induction in
Sections~\ref{qr21:ordinary}, \ref{pnew:ordinary} and
\ref{nq:ordinary}. Write $\eta=10^{-8}$,
$\tau=11/204-\Gamma_F$ and $T_0=4\tau-\delta_F-4\varepsilon$.
The initial transfer uses
\[
 T_0>.2091,\quad T_0/2-a_F>.0928,\quad z_c<.339,\qquad
 .75s-z_c/2-G_0\ge\delta_F/2-3\varepsilon>0 .
\]
For $G_0\le.002365$ retain $\bar G=.002365$,
$a_*=x\lfloor .0284/x\rfloor$ and the terminal comparison
with $.0151$. The last upper bound
$(1-2\cdot.0151)\bar G-.0151(T_0-2\cdot.0284)+3\varepsilon$
is negative. For $G_0>.002365$ use
\[
\begin{gathered}
 \bar G=\Xi_F/4-11/204,\qquad s_*=4(\tau+\bar G)=.2245428,\\
 a_1=.034569,\quad a_T=.03575,\quad a_t=.03588,\qquad
 a_+=.03668,\quad a_*=x\lfloor a_+/x\rfloor .
\end{gathered}
\]

\textit{The increase of the divisor.}
Below $a_F$ set $f=I_*=0$. The coefficients of $10^8f$ in
ascending powers of the affine parameter from $0$ to $1$ on each
subsequent interval are
\[
 \begin{array}{c|rrrrrr}
 {[a_F,a_1]}&514882&1387344&-33357&-2495&120&11\\
 {[a_1,a_t]}&1866505&68157&-173&-26&-1&0\\
 {[a_t,a_+]}&1934462&41330&-95&-7&0&0
 \end{array}
\]
The adjacent endpoint values agree. Use \eqref{nq:Fbeta} with
\[
 \begin{gathered}
 (\alpha_1,\alpha_2,\alpha_3)=(a_1,.0352,.036),\qquad
 (\lambda_1,\lambda_2,\lambda_3)=(41,6,\mu-47),\\
 \mu=\frac{.139-41(.0352-a_1)-47(.036-.0352)}{a_+-.036}.
 \end{gathered}
\]
The slopes $0,41,47,\mu$ increase and $\mu<112$.
Thus $\beta(a_+)=.139$, and the two means of $\beta'$ at
any step crossing a join are bounded as in Section~\ref{nq:ordinary}.
Use
\[
 I_*(a)=\int_{a_F}^{a}f(t)(2+\beta'(t))\,dt-9049\varepsilon
 \quad(a\ge a_F).
\]
The bounds $f<.020$, $114f<2.26$, $0<f'<.62$ hold on the
open positive pieces, with $f'<.524$ above $.03316$.
Put $a_b=a_+-.000018$. Replace \eqref{nq:Fmin} by
\begin{equation}\label{st:Fmin}
\begin{aligned}
 d_i&\ge f(a)-.562E-1.236L_1-.000440\,{\bf1}_{a\ge a_b}
                                      &&(a_F\le a<a_*),\\
 d_i&\ge f(a)-.000440-.23E-1.20L_1 &&(a=a_*).
\end{aligned}
\end{equation}
For a longer step beginning at $a\ge.0268$ require
$d_i\ge d_0-.17E-1.18L_1$, with
\[
 d_0=\begin{cases}
 .017105+.625(a-.03316),&.0268\le a<.03316,\\
 f(a)-\Delta,&.03316\le a\le a_+.
 \end{cases}
\]

For precision, take the 80 intervals of Section~\ref{nq:ordinary},
changing the single subdivision point $.036005$ to $.036$.
This replaces the two equal parts of $[.03597,.03604]$ by
$[.03597,.036]$ and $[.036,.03604]$. Use the same rounding
to $10^{-12}$ at all other subdivision points. At $e=l,r$ let
$j_e$ be the least $j\in\{0,\ldots,10^5\}$ with
$F_e(f(e)-10^{-8}j)\ge0$, using $F_a$ in
Section~\ref{nq:ordinary} with the present data. The signs
at $0,10^5$ are opposite and the test is increasing in $j$.
Use the bisection there and \eqref{nq:Fconstants} with
\[
 \Delta=10^{-8}(2+\max(j_l,j_r)),\qquad
 f_l=10^{-8}\bigl(\lfloor10^8f(l)\rfloor-1-{\bf1}_{l\in\{a_1,a_t\}}\bigr).
\]
Compute $C_0(l),C_0(r)$ with this same $\Delta$ and put
$c_{\max}=10^{-8}(2+\lceil10^8\max(C_0(l),C_0(r))\rceil)$.
For $h=\min(c_{\max},a_+-r)>0$ take
\[
 u_j=\min(1,\max(0,(\alpha_j-r)/h)),\quad
 M_i=\sum_{j=1}^3\lambda_j(1-u_j^{i+1}),\quad
 m_i=10^{-4}\lceil10^4M_i+.001\rceil\quad(i=0,1).
\]
For $h=0$ use $M_0=M_1=\mu$. For example the first and last
values of $\Delta$ are $.00074925$ and $.00040799$.
On each closed interval use its own formulas for testing the
inequalities, with right-hand values for actual choices at joins.

For $a<.03316$ the longer step ends before $a_1$ and the
integral is at most $.04c'$. Above this cutoff split at
$b_i=32c'$ in the proof of \eqref{nq:Fbalance}, now using
$35\cdot1.18<34\cdot1.236$. For $B_1=.262(m_1+2)$ and
$h_1=\min(c_{\max},a_+-l)$ the tests are
\[
 1.0001\bigl(\max\{34\Delta,(m_0+3.0001)\Delta-f_l\}
          +B_1h_1\bigr)<.0554 .
\]
The single-prime subtraction at $a\ge a_b$ contributes at most
$.000440\cdot114(.000018+\varepsilon)<9039\varepsilon$ by telescoping
$\widehat\beta$. With $T_*=2(a_+-a_F)+.139+2\varepsilon$ we have
$.562T_*<.110$, $1.236T_*<.240$. Thus
\begin{equation}\label{st:Fbalance}
 \begin{aligned}
 I_i&\ge I_*-.110E-.240L_1-.0554C_f,\\
 k&\ge.890E+.204\max(L_1,C_f)+(y+b)/2 .
 \end{aligned}
\end{equation}
Indeed $.44455-.240>.204$ and $D_f\le\min(C_f,L_1)$.
The first line retains $8\varepsilon$ on the positive part by
the same rounding estimate. The last two lines of
\eqref{qr21:Fbalance} are unchanged.

\textit{Selection on the original class.}
The bounds during the increase of the divisor are
\[
 \begin{gathered}
 \bar G<.003865,\quad G<2\cdot.003865,\quad
 \rho<.00194,\quad v<.00130,\quad k<.01547,\\
 E+C_f+4\rho<.00774,\quad s+y<.24660,\qquad
 C_f+c+4\rho<.00773\quad\text{at a longer step}.
 \end{gathered}
\]
Use $I_i\ge0$ in the direct estimate for $\widehat G$,
$\bar G+9049\varepsilon<.003865$ in \eqref{qr21:Fupper},
and $2(\bar G+\eta)+.0001\cdot.00774<.00773$.
For $Q\le W$, $a\ge.0268$, the estimates in
Section~\ref{qr21:Fchoice} become
\[
 \begin{gathered}
 D_f-.44455C_f\le.55545L_1,\qquad
 .240+.55545+.04<.8375<.71\cdot1.18,\\
 F_a(d)\le.1144E+.8375L_1,\qquad F_a'(d)<-.71\quad(0\le d\le f(a)).
 \end{gathered}
\]
The derivative uses $\bar n>.901$ and
$.901-T_0+.0268-2\bar G>.71$. As in Section~\ref{nq:ordinary},
$A_a(f)>0$, $A_a'<-.89$ give the alternative for $c<10^{-6}$.
For $c\ge10^{-6}$ and $a<.0268$ use
$.0268+1.0001\cdot.00774<a_1$. For $a\ge.0268$ check
\[
\begin{gathered}
 0<d_0<f(a),\quad F_a(d_0)>0,\quad X_0>0,\quad
 .52+.17X<.890,\quad1.18X<.204\quad(X=X_0,X_0+P_0),\\
 a+C_0(a)+\varepsilon<
 \begin{cases}
 a_1,& a<.03316,\\
 a_+,&.03316\le a<a_T,\\
 a_++ .000789,&a\ge a_T ,
 \end{cases}\\
 f(a)>f_l,\quad C_0(a)+\varepsilon<c_{\max}\qquad(a\ge.03316).
\end{gathered}
\]
These yield $d_i\ge d_0-.17E-1.18L_1$ and
$c\le C_0(a)-1.84\lambda$ with $\lambda=\bar G-G_0$ by the two
successive substitutions of Section~\ref{qr21:Fchoice}. Use
$s_*-6a_+-4\cdot.000789/1.84>2x$ at the possible last step.
For the available prime length retain the tests of
Section~\ref{nq:ordinary}, with $.192$ before $a_1$ and
\[
 z\ge s/2+T_0-3a-\beta(a)+2I_*(a)-6x
\]
thereafter, switching from $c_{\max}$ to $a_+-l$ at $.03612$.
At $a=a_*$ we use
$F_a(f(a)-.000440)>F_a(f(a)-.00040799)>0$ directly.

\textit{The complementary divisor and the first zero frequency.}
For $Q>W$ use $\mathcal L(a,0)>0$ up to $.03060$ and on the
small-$G_0$ terminal interval. Put $d_a=.019325$. We have
$\mathcal L(a,d_a)>0$ from $.03060$ to $a_b$. For $a\ge a_b$,
$d\ge d_a$ already gives \eqref{st:Fmin} since
$f(a)\le.01975690<d_a+.000440$. In \eqref{qr21:Fqa}
take $k=k'+.204C_f$ and $E\le1.124k'$. For the length
comparison there the previous estimate for $A_0(J_*-.16d)$ is
at most $(3.04-4(.528-.16\cdot.020))/1.04<.909$. We have
\[
 m>.98056,\quad .98056-.909-10\varepsilon>9(.00774+\varepsilon),
 \qquad Y_0-C_f\ge a_F-.00774-.00130>.00005 .
\]
As in Section~\ref{qr21:Fchoice}, it remains to consider
\[
 Q>W,\quad m-D-6W\le2x,\quad Q<Q_b,\quad a>.03060,\quad 0\le d<d_a .
\]
Use $K_1=C_f+\varepsilon$. If $9K_1\ge2w$, then
$a\le4.5(.00774+\varepsilon)<.03490$ and
\[
 m-D-6W\ge .2120-6a-12(\bar G+\eta)+12(.49995)(2a/9-\varepsilon)>2x .
\]
Thus $9K_1<2w$. We have $T>.06$, $w>.03060-.00774>.022$,
$S<.24660$, $H-S>.75340$ and
$3v-5\varepsilon\le\gamma_1=\widehat G-dB'\le.003865$.
In particular $T>5\gamma_1$. By \eqref{qr21:Fqb},
$Q<w+T/3-2\gamma_1/3-2v-2\eta$.

Write $p'=p/(p,b_6)$, $f_1=(u_2u_3u_4u_5)/p'$,
$\omega=\log_U q_{(p,b_6)}$, and in this argument let
$c=Q-w+\omega$ denote the length of the full complement $f_1$.
Let $g$ be the exponent of the number of distinct higher tuples
on the original class. We claim that for every
\[
 0\le U_0\le\min\{.0043,\ 2(Q-g),\ 2c,\ (S-6w)/3\}
\]
the following strengthening of \eqref{qr21:Fcomptest} holds.
\begin{equation}\label{st:Forigin}
 \ell(S-6w)-12\gamma_1+24dc+(36+24d)v+12dU_0\le2000\varepsilon .
\end{equation}
Here $\ell=1-2d$ and $h_+=1+2d$.

Use the proof of Lemma~\ref{qr21:Fcomplement} with $\sigma=0$,
choosing the removal from the fixed limiting data of the class,
before transforming the sums. Take
\[
 t=x\left\lfloor\frac{2c+B'-2\widehat G+8v-\eta/2+U_0}{\ell x}
       \right\rfloor,\quad
 \ell t=2c+B'-2\widehat G+8v+U_0-\delta,\quad
 \eta/2\le\delta\le\eta/2+x .
\]
The lower bound $Q>W$ gives
$\ell(t-B'-c)>h_+\omega+\ell v+2\eta-\delta+U_0>\ell v$.
Since $c<T/3-2\gamma_1/3-v-2\eta$,
\[
 \ell(t-B')<2T/3-10\gamma_1/3+6v-4\eta+U_0
 \le2T/3+6(.00130)+.0043<.96T .
\]
Thus $B'+c+v<t<z$. After fixing $b_6$ and the unit sector the
strict lower exponent for the positive sum is
\[
 \mathcal B=P-\widehat G-v-(.5-d)t .
\]
As in Lemma~\ref{qr21:Fpartial}, prescribe the decompositions
before enlarging the sum. Keep the omission at $b_6$ and the set
of occurring pairs $(p',f_1)$. Only the free argument in
$u_*=u'(p'f_1)^2$ is enlarged at this stage. Since
$p'f_1=u_2u_3u_4u_5$, every higher tuple determines the product.
The choices of its ordered factors and of $p$ over $p'$ at fixed
$b_6$ have divisor multiplicity. Consequently there are at most
$U^{g+o(1)}$ such pairs, also after the choice of the common tests.

Apply the first orbital summation of Lemma~\ref{v4tra:oneblock}
in the joint $\ell^2$ norm over $u',f_1$ at fixed $p'$. The first zero frequency is
bounded by $U^{H-6v-2Q+o(1)}$ for each allowed $f_1$, since the
free length is $H-6v-2Q$. In the sum of inner squares the factor
counting $f_1$ is therefore the actual cardinality at $p'$.
The first difference is
\[
 \mathcal B-(H-6v-2Q+g)=v-\omega+Q-g+(\delta-U_0)/2>0 .
\]
For nonzero frequency $h$, the identity in the proof of
\eqref{v4tra:one} absorbs $f_1$ into $hf_1^4$, including all
zeros of the symbol. After separation, $f_1^4\mid(hf_1^4)$
gives divisor multiplicity and we enlarge the frequency range
as there. We use no further estimate for the cardinality of
the original set of pairs. In particular the second zero
frequency has exponent at most $D+z-t+w-\omega+4c$. The
difference multiplied by $\ell$ equals
\[
 \ell T-2\gamma_1+(3+10d)v+\ell\omega-(3-10d)c
              -h_+\delta/2+h_+U_0/2>0
\]
by the bound on $c$ and $T>5\gamma_1$, as in
Lemma~\ref{qr21:Fcomplement}.

For the remaining terms put $H'=H-6(v+c)$,
$S'=S-6(v+c)$ and $Y_*=\min(w-\omega,S'/6)$.
The estimates for \eqref{qr21:Freduced} persist, since
$9K_1<S'<.30H'$, $H'>.75$, $w-\omega\ge w-.00130>K_1$,
$c<.042$ and $z-t-S'/2+Y_*<2c+3v$.
In the case $z-t\le S'/2-Y_*$ the difference before the
$6\varepsilon$ error is
\[
 c+v+Y_*-w+(\delta-U_0)/2
 \ge\min\{c,(S-6w)/6\}+(\delta-U_0)/2\ge\delta/2 .
\]
This is impossible. Otherwise the difference is
$(c+Y_*-w)/2+3.5v-\widehat G+dt$.
For $Y_*=w-\omega$ this exceeds
$\eta-d(v-\omega)+d(t-B'-c)\ge\eta$. Hence $Y_*=S'/6$.
Multiplication by $12\ell$ gives the left side of
\eqref{st:Forigin} less $12d\delta$. Since
$12d\delta+72\ell\varepsilon<2000\varepsilon$, the claim follows.

\textit{Exclusion of the remaining class.}
Put $S_b=s_*-6a$ and take
\[
 U_0=\max\{0,\min(.0043,(S_b-4\lambda)/3,\
                    a-E-2L_1-2v-2d\bar n)\}.
\]
Indeed $S-6w\ge S_b-4\lambda+y+6E$ and
$g\le\min(Q,Q/2+nd)$. Since $Q>W\ge w-v$, we have
\[
 \begin{aligned}
 2(Q-g)&\ge Q-2nd\ge a-E-2L_1-2v-2d\bar n,\\
 c&\ge w-2(L+v+nd)\ge a-E-2L_1-2v-2d\bar n .
 \end{aligned}
\]
This proves admissibility, also when the minimum is negative.
Define
\[
 U_b(d)=\min(.0043,S_b/3,a-2d\bar n),\qquad
 \mathcal L_2(a,d)=\mathcal L_1(a,d)+12dU_b(d).
\]
We have $U_0\ge U_b(d)-4\lambda/3-E-2L_1-2v$.
Insert this in \eqref{st:Forigin} and repeat the calculation of
\eqref{qr21:Froomnew}. The coefficients of $\lambda,v$ are at
least $8\ell-16d,36-48d$, respectively. The terms in $E,L_1$
decrease by at most $12dE+24dL_1$. By \eqref{st:Fbalance}
we obtain
\begin{equation}\label{st:Froom}
 2000\varepsilon\ge\mathcal L_2(a,d)
     +(12\cdot.204-72d)(E+\max(L_1,C_f)).
\end{equation}
Put
\[
 d_c=\begin{cases}
 .010311(a-.03060)/(a_1-.03060),&a\le a_1,\\
 .010311+.001498(a-a_1)/(a_+-a_1),&a\ge a_1 .
 \end{cases}
\]
At $z=d_c,d_a$ we verify $\mathcal L_2(a,z)>2000\varepsilon$.
Each of the three functions in this minimum is affine in $d$
less $48d^2\bar n$ or $72d^2\bar n$. As in
\eqref{qr21:Finterpolation}, $V>0$ and
$N_0-V+V(1-2d_a)^3>0$ give $(d^2\bar n)''>0$.
Thus concavity excludes $d_c\le d\le d_a$.
For $0\le d<d_c$, $(d\bar n)'>.89$ implies that $U_b$
is nonincreasing. Since $U_b\le.0043$,
\[
 \frac{\mathcal L_2(a,d_c)-\mathcal L_2(a,d)}{d_c-d}
 \le b_1-48D_c(d)+.0516<1.06(12\cdot.204-72d).
\]
Consequently \eqref{st:Froom} gives
\[
 E+\max(L_1,C_f)\le1.06(d_c-d),\qquad
 Q\ge2\{a-v-1.06(d_c-d)-d\bar n\}.
\]
Use this bound in place of \eqref{qr21:Fqd}. The remaining
comparisons with \eqref{qr21:Fqa}, \eqref{qr21:Fqb} and
\eqref{qr21:Fupper} are those of Section~\ref{nq:ordinary}.
They give the contradiction in \eqref{VC:n20f:gaps}.

\textit{Change of exponent.}
Use $b_0=.000826$, $C=.000410$, $w_h=.03668$,
$p_R=.079745$, $q_R=.896$ and $\zeta=.724$. When a longer step
crosses $a_*$, $a_*<a+c<a_++ .000789-\varepsilon$, hence
$0<\omega_t<.000789$. At $a=a_*$ put $h_t=\omega_t=0$. For $l\ge a_T$ check
\[
 \begin{aligned}
 \Delta&\le.000440+.18(a_+-r-\varepsilon),\\
 \max\{34\Delta,(m_0+3)\Delta-f_l\}+B_1(a_+-l)&<.0554 .
 \end{aligned}
\]
Split at $b_t=32h_t$, keeping the rounding error $\Delta x$.
As in Section~\ref{nq:ordinary}, using $f'<.62$,
$I_*(a_+)-I_*(a_*)\le2.26\varepsilon$ and the
$8\varepsilon$ after \eqref{st:Fbalance}, we obtain
\[
 \begin{aligned}
 I'&\ge I_e-.110E-.240L_1-.0554(C_f+h_t),\\
 d_i&\ge d_*-.80h_t-.23E-1.20L_1,\\
 I_e&=I_*(a_+)-2\varepsilon
   =\frac{10628419960392355643658232493}{3150935334230400000000000000000},\\
 d_*&=f(a_+)-.000440-\varepsilon=.0193168999 .
 \end{aligned}
\]
For $h_t=0$ use \eqref{st:Fmin} directly. For the last removal
use the bounds in Section~\ref{pnew:ordinary} with the new
parameters and $.00774$ in place of $.007685$. They give
$t_0+\mathcal D>0$, $-6h_t<\mathcal D<.013$ and $z_t-m_t>0$.
The three coefficient estimates are
\[
 \begin{aligned}
 -.5+.110+d_*+.23\cdot.013&<-.367,\\
 -.5+.0554+.80\cdot.013+.020\cdot6&<-.18,\\
 (.240+.013\cdot1.236-.276)L_1+.276D_f-.44455C_f
 &\le(.240+.013\cdot1.236-.44455)C_f\le-.18C_f .
 \end{aligned}
\]
Thus \eqref{pnew:Fentry} holds with
\[
 \begin{aligned}
 C_i&=(1-2d_*)\bar G-I_e-d_*(T_0-2a_+-.139-b_0)\\
 &=\frac{2744862811762423232057479406791}
         {6695737585239600000000000000000000}
   <.000409942<C-5\varepsilon .
 \end{aligned}
\]
Use $r_0\le.00774$, $a_*-2(.00774)>.02119$ and
$b_0-4\varepsilon-2C>.000005$ in the projection and the
two origin estimates.

\textit{Successive returns.}
Use \eqref{qr21:Fstate}--\eqref{qr21:Fshort} with
\[
 \begin{gathered}
 w_l=.03555,\quad s_l=.22282,\quad s_h=.23455,\quad
 s_J=.224432,\quad r_{\max}=.01187,\\
 f_R(r)=.019175-.3956r-2.63r^2,\quad
 \sigma(r)=.079745r-.896r^2,\quad
 I_R(r)=\int_0^r f_R(t)(2+\sigma'(t))\,dt .
 \end{gathered}
\]
The initial estimates give
\[
 \begin{gathered}
 \rho_0=(C+3\varepsilon)/(1-2d_*)<.000427,\quad
 s_*-4\rho_0>s_l,\quad s_*-8d_*\rho_0>s_J,\\
 \Xi_F+4\rho_0+4(C+3\varepsilon)<s_h,\quad
 B^\dagger\le b_0+2(C+3\varepsilon)/.18+x<.00543 .
 \end{gathered}
\]
Assuming $d_j\ge f_R(r_j)$ at previous steps we have
$B^\dagger-2G^\dagger>.000005+2I_R(r)-\sigma(r)\ge.000005$
and $w^\dagger>.0235$. Suppress the daggers in the upper
comparisons. For a contributing class with $d<f_R(r)$ we get
\[
 \begin{gathered}
 .367E+.724L+3v+dB'\le C-I_R(r)+5x,\qquad E<.00112,\quad L+v<.00057,\\
 v<.000138,\qquad k_R<.003,\qquad m>.92,\quad H-v>.928,\\
 .850<n<\min(.93,H-.000138),\qquad n'-D-z>.025 .
 \end{gathered}
\]
We check the two upper bounds on $n$ separately.
As in Section~\ref{pnew:ordinary} the comparison with $\kappa_d$
excludes $Q\le W$, and $Q+h<\min(.151,m-D)$.

Take $\Lambda_R=C-I_R+\eta$, $\mu_R=0$ and
\[
 \begin{gathered}
 \mathcal J=[.00634,.00968),\qquad\mathcal K=[.00616,.00968),\\
 d_R=\begin{cases}
 .011834-1.215r,&r<.00634,\\
 .003986-1.33(r-.0065),&.00634\le r<.0074,\\
 .002774-.15(r-.0074),&.0074\le r<.0082,\\
 .00265-.533(r-.0082),&.0082\le r\le.01187 ,
 \end{cases}
\\
 d_T=\begin{cases}
 .00417-.695(r-.0065),&r\in\mathcal J,\\
 d_R,&r\notin\mathcal J .
 \end{cases}
 \end{gathered}
\]
For $d\le d_R$, take $Q_d=2(\widehat w-E-L-v-nd)$
when $r<.0074$. For $r\ge.0074$ use \eqref{qr21:Ftail}
with $k=30$, $p_2=.84790$,
$g_0=\widehat w-(C-I_R+10\varepsilon)/.367$.
Here $d_R\le.002774<.002894$, $n<.896$, $n-Z_*<.060$.

For $d>d_T$ put $c_*=(\gamma_1+\eta)/(2d)$,
$c=x\lfloor c_*/x\rfloor$, and on $\mathcal K$ set
\[
 (d_K,q_K)=
 \begin{cases}
 (.00438,.02145),&r<.0066,\\
 (.00438,.02072),&.0066\le r<.0074,\\
 (.00360,.01995),&r\ge.0074.
 \end{cases}
\]
When $r\in\mathcal K$ and $d<d_K$ we have
\[
 c_*\le\Lambda_R/(2d_T)<q_K<.40T,\qquad
 \nu\ge\widehat w-(C-I_R+5\varepsilon)/.362-1.862d_K>q_K .
\]
Otherwise $c_*<\min(T/3,T/3-2\gamma_1/3-2v-2\eta)$.
For $\nu\ge c$ the proof of Lemma~\ref{qr21:Fpartial}
allows $c\le.40T$, since $T>.05$ and
\[
 .80T+.00248+10\varepsilon<.96T,\quad
 T-2c-3v\ge.20T-.00372>3\varepsilon,\quad
 H-6v-2Q>.92-2(.151)>4c .
\]
Here $c\le.20s_h$. For $\nu<c$ apply the complementary lemma
as in Section~\ref{pnew:ordinary}, with $U_0=0$.
Thus \eqref{qr21:Fearlybound} again gives
$Q\ge Q_s=s_*-6r+6C+.000015-3\sigma(r)-2d\bar n_R-3\Lambda_R/d$.

\textit{The two prescribed transfers.}
Suppose $d_R<d\le d_T$. Fix $r,d$ on the original class and set
$h_r=r-.0074$, $t_d=d-d_R$, $N_1=.84$, $d_+=.0067$ and
\begin{equation}\label{st:Fprescribe}
 \begin{aligned}
 b&=.0094+1.3\min(h_r,0)-1.7t_d,\\
 d_-&=.00355+.418\min(h_r,0)-.17\max(h_r,0)-.82t_d,\\
 c_f&=\begin{cases}
 .01854-.36h_r-1.2t_d,&h_r<0,\\
 .01849-1.3h_r-1.2t_d,&h_r\ge0 .
 \end{cases}
 \end{aligned}
\end{equation}
These choices precede the selection of prime factors and both
summations. In particular $b,d_-$ are independent of the new
deficit $d'$ and of all subsequent subdivisions of the image.

With $c=x\lfloor c_f/x\rfloor$, $\gamma_1=\widehat G-dB'$,
use $v_m,E_m,H_1,S_1,Y,T_1$ of \eqref{pnew:Fsecond}.
The bounds, obtained from the same expressions there, are
\[
 \begin{gathered}
 .0077<b\le.0094,\quad .0027<d_-<d_+,\quad
 .0018<d<d_+,\quad .0145<c_f-\varepsilon\le c\le c_f<.0206,\\
 2dc_f>\Lambda_R-(d_+-d)b,\quad \bar n_R<.900,\quad
 \gamma_1\le C-I_R(.00634)<.000175,\\
 v_m<.000067,\quad E_m<.00053,\quad \nu>.022,\qquad
 \nu-Y>4(d_-N_1+d_+b)+20\varepsilon,\\
 .0087<Y<.0138,\quad H_1-2Y<N_1,\quad
 S_1<.085,\quad S_1-6Y>.002,\quad T_1>.020 .
 \end{gathered}
\]
Indeed $c<.0206<.40(s_l/2-w_h-2\cdot.00968-.000789)\le.40T$.
Suppose $g\le S/2-3c-(.5+d_+)b$.
In the first transfer discard
$t=x\lfloor(B'+2c+3v-\omega-b)/x\rfloor$ as in
Section~\ref{pnew:ordinary}. Here $2c>b+x$ and
$2c+3v-b<.05<T$. The first origin is excluded by
$\nu>.022>c+.0004$ and $b>3v$. The second difference is at
least $\eta-2x$ by $2dc\ge\gamma_1+\eta-(d_+-d)b-2dx$.

Retain the same image condition $f_1^2\mid u$ with
$(f_1,p_1)=1$ before counting. With
$\widetilde b=B'+2c+3v-\omega-t$ and shortening $\Delta$,
the calculation there gives
\[
 \begin{gathered}
 G_1\le d_+b-\eta+3x<.000063,\quad
 G_2=G_1-\Delta/2\ge-3x,\qquad
 B_2=\widetilde b-\Delta\ge b-2G_1-6x>.0075 .
 \end{gathered}
\]
The two alternatives $3.5v'\le Y/2+G_2+2x$ or
$5v'\le Y-B_2/2+G_2+2x$ give $v'<.0023$. Thus $Y-v'>.004$,
$S_1-6v'>.03$ and $S_1/6>Y/2+G_2$.
Using $L=0$ only in the upper estimates for the positive sum gives
\[
 3v'+d'B_2\le G_2+5x,\quad d'<d_+,\quad v'<.000022,\qquad
 3v'-5x\le\gamma_2:=G_2-d'B_2\le(d_+-d')b-\eta+3x .
\]
Use the upper length $D$ in appending prime sums at $n_1=H_1-2Y$,
since $.0005-.000063-.0067\cdot.0425>\eta/2$.
The same estimates as in Section~\ref{pnew:ordinary} give
\[
 \begin{aligned}
 Y+\nu-v'&\le Q'\le
 \max(2Y+4G_2+4n_1d'-14v'+8x,2Y-6v'-2B_2)<.051,\\
 g'&\le Q'/2+n_1d'\le Y+2d_+b+3N_1d'+4x .
 \end{aligned}
\]
The lower bound on $\nu-Y$ forces $d'>d_-$.

In the second transfer retain the omissions at both sixth roots.
Choose the prescribed length in $p_1/(p_1,b'_6)$ by
\[
 x\le c_2=x\left\lfloor\frac{\gamma_2+\eta}{2d'x}\right\rfloor
 \le\frac{(d_+-d_-)b+3\varepsilon}{2d_-}<.0062<.35T_1 .
\]
Both $Y-v'-\varepsilon$ and $\nu-v'$ exceed $.0062$. Also
$4d'c_2\ge2\gamma_2+13\varepsilon$ and
\[
 2c_2+2v'+10\varepsilon<.96T_1,\quad
 T_1-2c_2-3v'>3\varepsilon,\quad H_1-6v'-2Q'>4c_2 .
\]
Thus the proof of Lemma~\ref{qr21:Fpartial} gives
$g'>S_1/2-3c_2$, whence
\[
 T_1<2d_+b+4x+3\left(N_1d'+\frac{(d_+-d')b+3\varepsilon}{2d'}\right).
\]
For fixed $r,d$ the right side is convex in $d'>0$.
Writing $T_{\min}=s_l/2-w_h-2r-2c_f-3v_m-2\varepsilon\le T_1$,
we verify at both $a=d_-,d_+$ that
\[
 a(T_{\min}-2d_+b-4\varepsilon)
 -3\{a^2N_1+(d_+-a)b/2+3\varepsilon/2\}>10^{-6}.
\]
This contradiction proves $g>S/2-3c-(.5+d_+)b$. Hence
\eqref{pnew:Fres} holds with the values in \eqref{st:Fprescribe}.
The four comparisons \eqref{VC:n20f:gaps} now exclude this case
and the earlier cases requiring $Q_s$ or $Q_d$.

\textit{Rational verification and conclusion.}
Use the normalized Bernstein coefficients of
Section~\ref{pnew:ordinary} after clearing the positive
denominators as in Section~\ref{qr21:Farithmetic}.
Integrate $f(2+\beta')$ piecewise with the new joins.
For the linear trial on $[.0268,.03316]$ retain the auxiliary
numerical tests of Section~\ref{nq:ordinary}, using only $.04c'$
in the proof. Test $F_a(d_0)$ and $C_0(a)$ also on all 80
closed intervals. On the positive range put $d=uf(a)$ and split
at $.01704,.0266,a_1,.0352,a_t,.036,a_+$.
Use the endpoints of $[0,.00194]$, $[0,.01547]$, $[0,.00130]$
for $\rho,k,v$ in the preliminary estimates. For \eqref{qr21:Fqa}
use $k'=0,.01547$ and $C_f=0,\min(a-a_F,.00774)$.
The small-$G_0$ test is unchanged. For $d=ud_c$ and the divided
difference divide each interval with successive endpoints
$.03060,a_1,.0352,a_t,.036,a_+$ into eight equal parts.
For $\mathcal L(a,d_a)$ replace just the last eight parts by
$[.036,a_b]$. For $\mathcal L_2$ at $z=d_c,d_a$ put
$L_z=1-2z$ and test the three expressions
\[
 L_z\{\mathcal L_1(a,z)-2000\varepsilon\}+12zX,\qquad
 X\in\{.0043L_z,L_z S_b/3,L_z a-2z(N_0-2zV)\}.
\]
For the divided difference multiply by $(1-2d)(1-2d_c)$.

The return uses the consecutive endpoints
\[
 \begin{gathered}
 0,\ .004,\ .00616,\ .00634,\ .0065,\ .00655,\ .0066,\ .007,\\
 .0074,\ .0078,\ .0082,\ .0087,\ .009,\ .00968,\ .01187 .
 \end{gathered}
\]
Test each closed interval with its interior formulas.
For the direct tests extend $d_K$ by $d_R$ off $\mathcal K$ and check
\[
 \begin{aligned}
 2d_R(w_l-r-.000138-2\varepsilon)&>\Lambda_R,\\
 2d_K(s_J/2-w_h-2r-4(C-I_R)-12\varepsilon-6\eta)&>3\Lambda_R .
 \end{aligned}
\]
On $\mathcal K$ check also
\[
 \begin{gathered}
 2d_Tq_K>\Lambda_R,\qquad q_K<.40(s_l/2-w_h-2r-.000789),\\
 q_K<\widehat w-(C-I_R+5\varepsilon)/.362-1.862d_K .
 \end{gathered}
\]
Use $d=uf_R$ for the preliminary and upper estimates,
$d=ud_R$ for $Q_d$, $d=d_T+u(f_R-d_T)$ for $Q_s$ and
$d=d_R+u(d_T-d_R)$ on $\mathcal J$ for \eqref{st:Fprescribe}.
Use the endpoints and the triangle of Section~\ref{pnew:ordinary}
with the new bounds on $E,L,k_R,v$. For $c_2$ multiply its
upper comparison by $d_-$. Substitute \eqref{st:Fprescribe}
before taking coefficients in the two endpoint tests for $T_{\min}$
and in \eqref{pnew:Fres}. The following are strict lower bounds
for the respective cleared differences.
\[
 \begin{array}{lr}
 \text{Increase of the divisor, four comparisons}&.0000884\\
 (1-2f)A_a(f)&5.23\cdot10^{-8}\\
 (1-2f)F_a(f)\text{ on the small-$G_0$ interval}&.000301\\
 \mathcal L_2\text{ and the divided difference}&.0000359\\
 \text{Return, upper estimates}&.00524\\
 \text{Return, }Q_d&.000170\\
 dP(Q_s)&.00000318\\
 \text{Return, }\eqref{pnew:Fres}&.001209\\
 \text{Incidence inequalities}&.000138
 \end{array}
\]
All $358992$ coefficient and scalar comparisons are positive.
After cancelling $r$ we obtain $2I_R(r)/r>p_R-q_Rr$ with
continuous extension at zero. Finally
\[
 I_R(.01187)=\frac{1025880952585822998841}{2500000000000000000000000}
             >C+.00000035+10\varepsilon .
\]
Thus $-3x\le G^\dagger\le C-I_R(.01187)+(2+p_R)xf_R(0)<-3x$
at the last return, a contradiction.
The choices of $U_0,b,d_-$ use fixed limiting data on the class
before transformation. All lengths rounded to multiples of $x$
involve bounded counts for fixed $x$. Indeed the first two
operations increase the grid variable $a$ by at least $x$, and
each operation of the third kind increases $\rho$ by at least
$10^{-7}$ with $\rho<.00194$. The same order of common
tests, selections and limits as in Section~\ref{pnew:ordinary}
therefore gives the uniformity assertion.
\end{proof}

\subsection{The mixed inverse moment on the return}\label{st:inverse}
In this subsection we increase the length of the first designation
in Section~\ref{nq:inverse}. We change the polynomial in the sum
of the prime deficits and retain the term $dB$ in the mixed product
on the return. The same term improves the lower bound for $g$ in
the case $D>M$. We give both calculations since the second one
requires a change in the hypotheses of Lemma~\ref{qr21:Iorder}.

\begin{lemma}[The inverse moment with a longer initial designation]\leavevmode\label{st:I}
\resultmark{Lemma}{The inverse moment with a longer initial designation}
Assume the results listed in~\ref{hyp:v4}. Use the field
$\mathbb K\supset\mu_{12}$, characters, sums and tests of
Lemma~\ref{qr21:I}. On the inverse side take
\[
 \begin{gathered}
 \Xi_I=.232839,\qquad \Gamma_I=.00165058,\qquad
 K=a_I=.009,\qquad \epsilon_I=10^{-8},\\
 s\ge.213,\qquad .001\le\gamma\le\Gamma_I,\qquad
 s+4\gamma\le\Xi_I,\\
 D_0=1-s,\quad G_0=s/4-11/204+\gamma,\quad
 z_c=3s/2-2G_0-\epsilon_I .
 \end{gathered}
\]
For $0<x\le X=10^{-10}$ let $z_0,a_0$ be multiples of $x$
with $|z_0-z_c|\le2x$ and $0\le a_0\le K$.
Put $z_{\rm in}=z_0-2a_0=n_0x$. For the central inverse sum $I$
of length $D_0$ and central prime sums $Q_j$ of length $x$ we have
\[
 \sum_{0<q_u\le U}\left|I(u)\prod_{j=1}^{n_0}Q_j(u)\right|^2
 \le U^{3/4+D_0/4+z_{\rm in}/2-G_0+o(1)}
\]
with the same uniformity as in Lemma~\ref{qr21:I}.
\end{lemma}

\begin{proof}
We use the successive designations of Lemma~\ref{qr21:I},
the reductions in the inverse part of Proposition~\ref{opt:change}
and the choice of the pure power in Section~\ref{pnew:inverse}.
We retain the omitted lengths as in Lemma~\ref{nq:I}.
In particular the bounds for $g$ in Lemma~\ref{qr21:Icommon}
and \eqref{qr21:Ihyp}, and for $t_1$ in \eqref{qr21:Iends},
are $g>.00140$ and $t_1>.00068$. They give
$x<10^{-6}g$ and $k\le736$.

\paragraph{The initial designation.}
Take
\[
 \begin{aligned}
 \tau&=.16666666,& N_0&=.9331644,& \delta&=.0582575,\\
 a_*&=\tau s,& b_*&=s-2G_0-.000000011-2a_*,&
 s_b&=\Xi_I-4\Gamma_I=.22623668 .
 \end{aligned}
\]
In \eqref{qr21:Ivertices} substitute $z_0=z_c\pm2X$ at
\[
 (.213,.001),\quad(.213,\Gamma_I),\quad
 (s_b,\Gamma_I),\quad(.228839,.001).
\]
By affinity this gives the strict lower bounds
\begin{equation}\label{st:Ivertices}
 \begin{array}{l|r}
 b_*-2G_0-.13365&2.17\cdot10^{-5}\\
 z_0-3a_*-2G_0-6X-.209075&8.94\cdot10^{-6}\\
 N_0-.892156873-2\gamma-a_*&2.55\cdot10^{-7}\\
 D_0+z_0-3a_*-.991422&1.63\cdot10^{-6}\\
 (z_0-s/2-2G_0)/2-K&.09554\\
 3s/4-z_0/2-G_0&4.8\cdot10^{-9}.
 \end{array}
\end{equation}
The remaining bounds in \eqref{qr21:Ivertices} hold as stated.
For $a_0>0$ apply \eqref{v4tra:for} with $w=0$, $b=a_0$ and
$z=z_{\rm in}$, since $z_0-3K>.29054$. The last two lines of
\eqref{st:Ivertices} exclude the origins $1,D_0+z_{\rm in}+a_0$.
For $a_0=0$ no initial transformation is needed.

\paragraph{The rule for removing prime sums.}
Replace $.00865$ by $K$ throughout the choice of $Y_i$ and the
estimates for $\mathcal L,\mathcal I$. In \eqref{qr21:Ipoly}
use $N_0,\delta$ above and
\[
 u_b=.00901,\qquad Q_0(u)=.5583145-.47785u-1.69563u^2+3.932u^3.
\]
In particular, keeping $Q_1,v_0,a_b,A_*$ there,
\[
 \begin{aligned}
 p(u;v)&=u\{Q_0(u)+(v-v_0)Q_1(u)\},&
 P_0(u)&=p(u;A_*),\\
 I(u)&=\frac{u^2-u_b^2}{2N_0}
        +\frac{(u-u_b)^2(u+2u_b)}{6N_0^2},&
 a_b&=.03747 .
 \end{aligned}
\]
Here $I(u)$ is the polynomial of \eqref{qr21:Ipoly}.
On $[.03549,A_*]\times[0,A_*]$ in $v,u$ apply the Bernstein
coefficient formula following \eqref{qr21:Ipbound}, with $a_*=v$.
In bidegrees $(1,3)$ for $p/u,\partial_u p$ and $(0,3)$ for $Q_1$
the bounds are
\[
 .536<p/u<.559,\qquad .513<\partial_u p<.559,\qquad
 .623<Q_1<.680.
\]
In bidegree $(4,12)$ all coefficients of
\[
 \frac{u/2+\mathcal D(u,p(u;v),I(u))-N(u)p(u;v)}{u}
\]
exceed $2.57\cdot10^{-7}$. Use the polynomial quotient also at
zero. This proves \eqref{qr21:Ipbound} for the new polynomial.

Use \eqref{qr21:IchooseY} for $K\le a_i<a_b$ and take
$Y_i=2x$, $R_{i+1}^*=R_i^*$ otherwise. Thus $R_i^*=0$ up to
the first $a_i\ge K$. Since $P_0(a_b)<.0202$, the proof of
\eqref{qr21:Iextra} gives $0\le R_i^*\le.521x$ and
\[
 0\le\mathcal L\le
 4\int_K^{a_b+X}P_0(u)\{1-2P_0(u)+4P_0(u)^2\}\,du<.00140230 .
\]
Here the first retained grid point is at least $K$ and the
integrand used to bound the left sum, $P_0/(1+2P_0)$, is increasing.
This proves the bounds needed in \eqref{qr21:Imaintain}.

\paragraph{The forward estimates.}
In \eqref{qr21:Iforwardcut} use $z>.209075-5r$.
Indeed
\[
 \begin{gathered}
 .13365-3(.01898)>.074,\qquad .13365-3(.00860)>.107,\\
 .209075-5(.00860)-9(.01038)-3X>.07265 .
 \end{gathered}
\]
For $d\le d_c=.02036-.55r$ take $J_a,\mathcal E$ as in
Lemma~\ref{qr21:Iforward} with the new $\delta$.
The lengths of Section~\ref{pnew:inverse} are
\[
 n'=D+x\left\lfloor\frac{N_0-5r-t-2\mathcal E-D}{x}\right\rfloor,
 \qquad N_1=.892156873+2\gamma+a-4r-2\mathcal E-2q .
\]
By \eqref{st:Ivertices} and $a+r+t=a_*$,
\[
 \begin{gathered}
 D_0+z_0-3a_* >.991422>N_0+\delta=.9914219,\qquad
 N_1+2q-x<n'\le H,\\
 0\le\mathcal E\le
 \frac{3(.004293+3X)+.02036(\delta+4A_*+.00141)}{1-2\cdot.02036}<.02 .
 \end{gathered}
\]
In the comparison before pointwise removal use
$D_0+z_0-3a-\nu>.991422-6r+3t$, since
$a=a_*-r-t$ and $\nu\le9r$. This gives \eqref{qr21:Imixed}. The common strict
difference used for the mixed product and the pure power is
\[
 \frac12+\frac{11}{204}+\frac{.892156873-10^{-8}}2-1
 =\frac{13}{102000000000}>0 .
\]
This gives $R\ge H/2+J_a-r-v-Q/2+\mathcal E$ and
$2.5q\le H/2-J_a+r\le.5$. In particular $N_1-10^{-8}>.4177$.
The multiple of $x$ in $(N_1-10^{-8},N_1)$ used in the proof of
Lemma~\ref{pnew:I} gives $g\le Q/2+N_1d$.

For $D>M$ use the nine intervals of \eqref{qr21:Istrips} with
$N=N_0-5r_0$ and $Z=.209075-5r_1$. With $E_0=C_1+(Z-N)d_\circ$,
the two differences $.96E_0-.03815/2-.004293-N'd_\circ$ for
$N'=N_0,N$ exceed $.03364,.03428$, respectively. Use
\eqref{qr21:Ifirstshift} and Lemma~\ref{qr21:Iorder} with $g_0=0$.
On the $18$ pieces of \eqref{qr21:Ipiece} the last difference
of \eqref{qr21:Iends} at the endpoints exceeds $.04348$ and the
difference of \eqref{qr21:Iinteger} divided by $A_m+B_m$ exceeds
$.04665$ at all $114$ crossings. The other endpoint checks are
included below. Hence $D\le M$. For this case the two differences
\[
 \tfrac78(.04874)-A_*/2-.004293-.02036N_0-2X,\qquad
 \tfrac78(.026624)-.004293-.02036N_0-2X
\]
exceed $3.77\cdot10^{-6}$. The slope comparison
$\tfrac87\{.5+5(.02036)+.55(N_0-5\cdot.00860)\}>1.24$
therefore gives the same bounds $Q+4v<.04874$ and
$c+3v\le.026624-1.24r-3w/7$ by \eqref{qr21:Ishort}.
The block comparisons in Lemma~\ref{qr21:Iforward} are
unchanged. This proves \eqref{qr21:Ifrontbounds}.

\paragraph{The first interval and the deficit sum.}
We give the details of the change of lower limit in
Lemma~\ref{qr21:Iaccumulate}. At each completed single designation
with $d_i\le d_c(r_i)$ put $u=a_i$ and use \eqref{qr21:Isharpg}
and \eqref{qr21:Ichoice} as there.
Put $n=N_0-A_*$, $V_*=L+e+x$ and
\[
 T(v)=\frac{v(N_0+u-v)}{2N_0^2},\qquad
 D(v)=(T(v)-.02036+.55r_i)_+ .
\]
On $[0,u]$ we have $.5<T'<.56$, $D(u)<.00021$ and
$d_j\ge T(a_j)-V_*/n-D(a_j)$ for $j<i$,
while $d_i\ge T(a_j)-V_*/n$. Hence for $u\ge u_b$,
\[
 \begin{aligned}
 \mathcal I_i+d_i\mathcal L_i
 &\ge 2x\sum_{j<i}T(a_j)-.086V_*-2(.00021)^2\\
 &\ge 2\int_K^u T(v)\,dv-.56A_*X-.086V_*-2(.00021)^2.
 \end{aligned}
\]
Indeed the complete sum starts at $a_0\le K$.
Since $I(u)=2\int_{u_b}^uT(v)\,dv$ and
\[
 \frac{u_b^2-K^2}{2N_0}-.56A_*X-2(.00021)^2>8.29\cdot10^{-9},
\]
we obtain \eqref{qr21:Icoarse}. For $u<u_b$ this follows from
$I(u)\le0$, as $T$ is nonnegative also on $[u,u_b]$.

For the two partial derivatives used in \eqref{qr21:Ilocal} we have
\[
 R_1<.008327,\qquad R_2<.044471,\qquad
 (1+.086R_2)/(n-R_1)<1.133 .
\]
Use $\omega,\varpi$ in Lemma~\ref{qr21:Iaccumulate} with the
new $p$. In the weighted lower sum the indices with $a_i<K$
have $Y_i=2x$ and give nonnegative contributions. The first
$a_i\ge K$ lies in $[K,K+x)$, since only single designations
increase $a_i$ and their increment is $x$. The omitted initial
interval thus contributes at most $.05X$ by
$2(1+\varpi)p<.05$. For $a<K$ take the truncated integral
and sum to be zero. The coefficient of $V_*$ is at most
\[
 2(1.133)\{A_*-K+.041(a_b+X)\}<.06954<.071.
\]
For $p_{\rm end}(v)=p(v;v)$ the degree four coefficient test gives
$.541<p_{\rm end}'<.542$ on $[.03549,A_*]$. Also
$p_{\rm end}(.03774)<.02036$ and
$.04106<2p_{\rm end}(A_*)<.041061$. Hence the triangle estimate
in that lemma still holds with coefficients $.00077,.000070$.

As in Section~\ref{nq:inverse} put $s_e=.2262655$, $v_1=\tau s_e$,
$\xi=\tau(s_e-s)_+$ and
\[
 I_*(v)=2\int_K^v p(u;v)\,du-.00077(v-.03774)_+-.0004|v_1-v|,
 \qquad I_*=I_*(a_*) .
\]
Termwise integration gives
\[
 I_*(v_1)>.00073033118,\qquad
 2\int_K^{a_b}\omega(p(u;v_1))p(u;v_1)\,du>.00000861784.
\]
The displacement of the second integral, including the possible
interval $a_*<u<a_b$, is bounded by $.0004|v_1-a_*|$ as in
the proof of \eqref{nq:Iintegral}. Indeed $|(y\omega(y))'|<.043$
on $[0,.0202]$ and $0\le\partial_v p\le.72A_*$.
Thus with $d_b=.02029$,
\begin{equation}\label{st:Iintegral}
 \mathcal I+d_b\mathcal L\ge
 I_*+.00000861784-.0416(r+t)-.071(L+e)-.2X .
\end{equation}
Since $0<I_*'(v)<.043$ with one-sided values at the corners,
$I_*\ge.00073033118-.043\xi$.

\paragraph{The first return.}
For the tangent calculation take
\[
 \begin{gathered}
 \iota=.0014778979<2(.00073033118+.00000861784-.2X),\qquad
 B_\delta=\delta+\iota,\\
 R_t=.92652646,\qquad c_t=.00005343985 .
 \end{gathered}
\]
The three comparisons in the proof of \eqref{nq:Itangent} are
\[
 \begin{gathered}
 N_0+\delta-\frac{B_\delta}{(1-2d_b)^2}<R_t,\qquad
 \frac{2B_\delta d_b^2}{(1-2d_b)^2}+7\cdot10^{-9}<c_t,\\
 \frac{d_b^2(1-2d_b)(.00141)^2}{2B_\delta}<7\cdot10^{-9}.
 \end{gathered}
\]
Consequently \eqref{st:Iintegral} gives, for $d\le d_c$,
\[
 R_td\ge w/2-1.004L-P_c/2-c_t-.090\cdot.02036\xi .
\]
Use
\[
 \begin{gathered}
 W=.03771091,\quad b_0=.001382871,\quad A_0=.0006914299,
 \quad C_0=.000691430,\\
 \chi_0=.000005,\quad \chi=\min\{\xi,\chi_0\},\quad
 E=e+r+y+\xi,\quad E'=E-\chi\ge0 .
 \end{gathered}
\]
For $d'=(a_*/2-c_t)/R_t$ or $d'=.02036$ the inequality
replacing \eqref{nq:Imax} is
\begin{equation}\label{st:Imax}
 G_0-I_*-.00000861784+.2X+.2911\xi-.2474\chi
      -d'(b_*-b_0-X)<A_0 .
\end{equation}
The left side increases with $\gamma$. Up to $s_b$ the one-sided
derivatives along the upper boundary are at least
\[
 \frac14-(.043+.292)\tau-
 \max\left\{\frac{.1455\tau+.03815(.5-2\tau)}{2R_t},
             .02036(.5-2\tau)\right\}>.17764 .
\]
Beyond $s_b$, $G_0$ is constant, $I_*,b_*$ increase,
$d'>0$ is nondecreasing, $b_*-b_0-X>0$, and
$.2911\xi-.2474\chi$ is nonincreasing. At $s_b$ we have
\[
 \chi=\xi=.0000048033331412,\qquad
 I_*(\tau s_b)=2\int_K^{\tau s_b}p(u;\tau s_b)\,du-.0004\xi
       >.000730130061667 .
\]
Substitution gives the respective upper bounds
$.000691428325$ and $.000681627691$, proving \eqref{st:Imax}.

At $v_1$ we have $v_1>W$ and $(v_1/2-c_t)/R_t>d_b$.
Thus $d'\ge d_b-\xi/(2R_t)$ and
\[
 \frac{.00141/2+.090\cdot.02036(.1455+.00141)}{R_t}<.0011 .
\]
The comparisons on $m_*=1.004(.1455-b_0+.00141)/R_t$ in
Section~\ref{nq:inverse} hold with the same strict bounds.
It follows from \eqref{qr21:Iturnupper} and \eqref{st:Imax}
that \eqref{nq:Ibefore} holds. For the provisional estimates
preceding the exclusion of the two origins use
\[
 M'=A_0+.2474\chi_0+10.121X=.0006926679121
    <\min\{.29(.00239),.163(.00425)\}.
\]
Hence the proof following \eqref{nq:Istart} gives
$h_0<.00425$, $w_0>.0267$, $H_0>.948$ and both origin
comparisons. For $\beta=3/22$, the bound before shortening is
\[
 \mathcal G^+\le A_0-.29E'-.0426\chi-.4205h_0
                   +.121t+\beta(h_0-t)_+,\qquad w_0\ge W-E-t .
\]

\paragraph{Eight cases for the remaining length.}
Use $\Delta=.0000008$, $l_i=W-(i+1)\Delta$ and the following
data in place of \eqref{nq:Icases}.
\begin{equation}\label{st:Icases}
 \begin{array}{c|ccccc}
 b&W_-&h_+&C&m&T_m\\\hline
 1&.03770578&.00000012&.000691430&45263&.0006914357531264\\
 2&.03770525&.00000065&.000691401&45257&.0006914107582608\\
 3&.03770270&.00000320&.000691270&45251&.0006912922700656\\
 4&.03768940&.00001650&.000690639&45176&.0006906698831408\\
 5&.03762340&.00008250&.000687348&44701&.0006875628410712\\
 6&.03730590&.00040000&.000671020&43138&.0006720969630264\\
 7&.03650590&.00120000&.000592470&40138&.0006318464140808\\
 8&.03510000&.00247000&.000394550&35013&.0005632724444608
 \end{array}
\end{equation}
We compute the last column below. Use the first case with
$w_0\ge W_-$ and $h\le h_+$ and stop for $w<W-m\Delta+x$.
Here $h=h_0+\sum b'$, $h_e=(h_0-t)_++\sum(b'-y)$, where
$b'=c+v$ in each \eqref{qr21:Irecycle}. The case number is
nondecreasing, and the sums of \eqref{qr21:IchooseReturn}
continue through all changes of case.

Put $\eta=10^{-8}$. The rounding argument for
\eqref{qr21:Ireverse} applies, since
\[
 A_0+.1636X<C_0,\quad b_0-2C_0=110X,\quad
 B-2\mathcal G\ge b_0-2C_0-.082X>\eta .
\]
As in the proof of Lemma~\ref{nq:I},
\[
 \mathcal G=G+\beta h_e\le C_0-.29E'-.0426\chi-.28h,\qquad
 G\le G_0-(D_0-D)/4 .
\]
Use $H>.78001$ in \eqref{qr21:Icutoffs}. After
\eqref{qr21:Ireversecut} gives $D\ge D_0-.0205$ we have
$(H+D)/2>(.78001+1-.228839-.0205)/2>.76$ at the sixth root.
Since $\mathcal G\ge-4x$ at every cutoff,
\[
 h+E'\le(C_0+4X)/.28<.00247,\qquad
 w_0\ge W-E'-h-\chi_0-X>.03510 .
\]
Thus the eight cases cover the full range.

For the accumulated estimate keep $t$ and $h_0$ separate as
in \eqref{nq:Ipartial}. The integrand is bounded by
$.0408/.9592<.0426$, and the total omitted length is at most
$E+t+\sum b'$. For $i<m$ use $w\le W-i\Delta$.
At stopping take $i=m$ and allow an additional interval of
length at most $x$. The errors from the floors, oscillations
and this last interval are at most $(.09+.16+.0426)x$.
The inequalities
\[
 \begin{gathered}
 -.4205h_0+.1636t+\beta(h_0-t)_+\le-.2569h_0+.1636X,\\
 .5-\beta-.0426>.2569,\qquad
 -.29E'-.0426\chi+.0426E=-.2474E'
 \end{gathered}
\]
therefore yield
\begin{equation}\label{st:Ipartial}
 \mathcal G\le C_0-.2474E'-.2569h+.5x-T_i
       \le C+.5x-T_i\le G_i,\qquad G_i=\max\{0,C+X-T_i\}.
\end{equation}
For the second inequality the first case has $C=C_0$.
If $w_p,h_p$ are the values of $W_-,h_+$ in the preceding
case, either $h>h_p$ or $E'+h>W-w_p-X-\chi_0$.
By \eqref{st:Icases} in each of the seven comparisons,
\[
 C-C_0+\min\{.2569h_p,\ .2474(W-w_p-X-\chi_0)\}
       >1.82\cdot10^{-9}.
\]

\paragraph{The mixed product on the return.}
As in Lemma~\ref{qr21:Iinduction}, above $W$ use
\eqref{qr21:Istep}. Before stopping in $l=l_i<w\le l_i+\Delta$
write $d_\circ=d_i^*$. If $\delta_d>d_\circ$, again use
\eqref{qr21:Istep}. Otherwise $0\le d\le\delta_d\le d_\circ$.
In place of \eqref{qr21:Isubst} take
\begin{equation}\label{st:Isubst}
 \begin{aligned}
 H_-&=.78001,\qquad H_+=\min\{1,1-6(W_--l-\Delta)\},\\
 J&=\frac{(1-4d_\circ)l-(1-2d_\circ)G_i
                -(1.5-\beta-3d_\circ)h_+-\eta d_\circ}{1-2d_\circ},\\
 V_0&=(G_i+5X)/3,\qquad g_0=l-G_i/.64-8X,\\
 C_1&=3l-(3.5-\beta)h_+-G_i,\qquad Z'=2l-3h_++2G_i+\eta,\\
 M_0&=H_+/2-J,\qquad N=2M_0+2\eta .
 \end{aligned}
\end{equation}
In particular $v\le V_0$ and $g\ge g_0$ by
\eqref{qr21:Irootbounds}. Since $l\ge.00150051$ and
$G_i\le C_0+X$, we have $g_0>.0004201$. We verify \eqref{qr21:Ilengths}
with $J>\max\{.00140,V_0+X\}$ below.
The common estimate for the two uses of $B$ is
\begin{equation}\label{st:IB}
 -G+dB\ge -(1-2d)\mathcal G+\beta h_e+d\eta
      \ge -(1-2d)G_i+\beta h_e+d\eta .
\end{equation}
Indeed the difference of the two outer expressions is
\[
 D_*=(1-2d)(G_i-\mathcal G)+d(B-2\mathcal G-\eta)\ge0 .
\]
Put $T=S-6(w-h_e)\ge0$ and
\[
 K_1=4l-3h_+-2J-2G_i+\eta,\qquad
 (1-2d_\circ)K_1=2l-2\beta h_++\eta>0 .
\]
It follows that $l-(1.5-\beta)h_+-G_i=J+d_\circ K_1$.
In particular \eqref{qr21:Ipoint} gives $j\ge H/2+J-v$.

Take
\[
 n'=D+x\left\lfloor\frac{H-2J+2\eta-D}{x}\right\rfloor
     =H-2J+\eta',\qquad \eta<\eta'\le2\eta .
\]
Since $1.75(W-m\Delta)>6h_+$ in each case, we have
$S\ge6(l-h_+)>2l$. Thus $D\le n'\le H$ by $.00140<J<l$.
Since $B=z-S/2+w$,
\[
 n'-D-z=S/2+w-B-2J+\eta' .
\]
If this difference is nonnegative, append copies of a common
prime sum attaining the squared exponent $(.5-d)x$. Otherwise
remove the excess prime sums pointwise before enlargement.
In either case the change in the lower exponent is at least
$(.5-d)(n'-D-z)$, with the omissions at the current sixth root
retained. Applying the mixed product estimate as in
\eqref{qr21:Imixed}, the resulting lower exponent is at least
\[
 H/2+n'/2-v+S/4-w/2-G-d(S/2+w-B-2J+\eta') .
\]
The excess of this bound over $H/2+n'/2+J-v$ is
\[
 \begin{aligned}
 &(\tfrac14-d/2)T+(1-4d)(w-l)
       +(1.5-\beta-3d)(h_+-h_e)\\
 &\hspace{15mm}{}+D_*+d(2\eta-\eta')+(d_\circ-d)K_1\ge0 .
 \end{aligned}
\]
In particular no sign condition on $n'-D-z$ is used to replace
$d$ by $d_\circ$.

Since $J>v$, $n'\le H$ and $A+2Q\le H-6v$,
\[
 H/2+n'/2+J-v>\max\{n',A+2Q\} .
\]
This gives $R\ge H/2+J-v-Q/2$ as before. Restore the prime
sum as in \eqref{qr21:Iincidence} and use a pure power of
length $n$ a multiple of $x$ in
$(H-2J+\eta,H-2J+2\eta)$. For $g>Q/2+Nd$ we would have
\[
 j+(.5-d)n>R+Q/2+n/2\ge H/2+J-v+n/2>\max\{n,A+2Q\},
\]
contrary to \eqref{v4op:counting}. Thus $g\le Q/2+Nd$.

\paragraph{The shift in the long case.}
Suppose $D>M$. Here we need the combination $-G+dz$.
By $z=S/2-w+B$ and \eqref{st:IB},
\begin{equation}\label{st:Icombined}
 \begin{aligned}
 7S/12-w/2-G+dz-C_1-Z'd
  &=(7/12+d/2)T+(3+2d)(w-l)\\
  &\quad +(3.5-\beta+3d)(h_+-h_e)+D_*\ge0 .
 \end{aligned}
\end{equation}
We derive the two conclusions of Corollary~\ref{qr21:Ishift}
using \eqref{st:Icombined} in place of the separate bounds
there. In particular we need no inequality $z\ge Z'$.

Put $E_0=C_1+(Z'-N)d_\circ$. The finite comparisons below give
\begin{equation}\label{st:Ishift}
 \begin{gathered}
 N>Z'>0,\qquad .96E_0>(l+\Delta)/2+G_i+Nd_\circ,\\
 1.5E_0>1.9(l+\Delta)+G_i+Nd_\circ .
 \end{gathered}
\end{equation}
The first bound of \eqref{qr21:Ifixed} and $g\le Q/2+Nd$
imply
\[
 5Q/6\ge7Q/12+q/4\ge C_1+(Z'-N)d\ge E_0 .
\]
If the first alternative in \eqref{qr21:Inewlong} holds at
$a=0$, combine it with the first bound in \eqref{qr21:Ifixed}
with weights $7/10,3/10$, respectively. Using $dz\ge0$ and
$q\le Q$, we obtain
\[
 g\ge 11Q/8-.075q-w/2-G\ge1.3Q-w/2-G .
\]
Hence $.96E_0\le.8Q\le w/2+G+Nd_\circ$, contrary to
\eqref{st:Ishift}. The second alternative at $a=0$ therefore
holds and gives by \eqref{st:Icombined}
\[
 g\ge C_1+Z'd-Q/12,\qquad 7Q/12\ge E_0 .
\]

Next combine the first alternative at $a=w-y$, if it holds,
with the second at $a=0$, using the latter in its original
form in \eqref{qr21:Inewlong}. The same weights cancel $S$,
and give $g\ge11Q/8-1.9w-G$ since $y,v,dz\ge0$.
This contradicts \eqref{st:Ishift}, as
$1.5E_0\le7Q/8\le1.9w+G+Nd_\circ$. We conclude that
\[
 g\ge C_1+Z'd-(Q-w+y)/12
   \ge C_1+l/12+Z'd-(Q+v)/12 .
\]

\paragraph{The order of the moment.}
Increase $C_1$ by $l/12$ and recompute $E_0$. We use the proof
of Lemma~\ref{qr21:Iorder} with $Z'$ in place of $Z$ and with
$N>Z'>0$ in place of the two conditions $z\ge Z>0$, $N>Z$
in \eqref{qr21:Igroup}. We verify why this weaker hypothesis
suffices. With $u=(Q+v)/2$ the bounds just proved give
\[
 \begin{gathered}
 7u/6\ge C_1-(N-Z')d\ge E_0,\qquad
 H/2+J-v-u\le R\le A\le H-4v-4u,\\
 u_0=6E_0/7\le u\le M_0/3=u_3,\qquad
 g\ge g_*(u)-Z'(d_\circ-d),\\
 g_*(u)=\max\{g_0,C_1+Z'd_\circ-u/6\}.
 \end{gathered}
\]
Combining $R\ge H/2+J-v-u$ with $j=g+R\ge H/2+J-v$ gives
$R\ge H/2+J-v-u+\Delta'$, where $\Delta'=(u-g)_+$. Thus
\[
 A-R+\Delta'\le M_0-3u,\qquad R-A/2-\Delta'\ge J+u .
\]
Use \eqref{qr21:Ipiece} with this $g_*$ and the same $n_+(u)$.
The endpoint tests and \eqref{qr21:Iinteger} below imply
\[
 k=\max\{2,1+\lfloor L_1/t_1\rfloor\},\qquad
 L_1/t_1<k<V_1,\qquad k\le736 .
\]
Indeed $V_1$ increases strictly on each affine piece and the
comparison at an integer $V_1=m$ uses $m-1$.
As in the proof of that lemma take a positive multiple $n$ of
$x$ with
\[
 \eta<n-\frac{H/2-J-u}{.5-d_\circ}<2\eta .
\]
The conditions \eqref{qr21:Ihyp} and \eqref{qr21:Iends}
with the stated changes give
$j>(.5+d)n$, $(.5-d)n>A+Q-R$ and $R-g>nd$.
Finally, writing $\varepsilon=d_\circ-d$, we have
\[
 nd\le\mu-n_+\varepsilon,\qquad
 n_+>(.5+\rho)Z',\qquad \rho=.4999995-d_\circ .
\]
As $g\ge g_*-Z'\varepsilon$ and $k\ge2$, the increasing
function $v\mapsto(k/2+\rho)v+(u-v)_+$ has slopes at most
$k/2+\rho$. Also $\rho g+\Delta'\ge\rho\max(g,u)$.
Consequently
\[
 \begin{aligned}
 k(g/2-nd)+\rho g+\Delta'
 &\ge kt_1+\rho g_*+\Delta_g>M_0-3u,\\
 \rho g-knd+\Delta'
 &\ge\rho(g_*+\Delta_g)-k\mu>-J-u .
 \end{aligned}
\]
This excludes the two terms of $h_k$ in \eqref{qr21:Iincidence}.
The preceding three comparisons exclude all its other entries.
This proves the contradiction for $D>M$.

\paragraph{The complementary divisor.}
For $D\le M$ take
\[
 \begin{gathered}
 c_0=\max\{0,(8/7)(G_i+Nd_\circ+2X)-3l/7\},\\
 U_i=(11/4)(G_i+10X),\qquad W_0=l+\Delta+U_i .
 \end{gathered}
\]
By \eqref{qr21:Ishort}, $c+3v\le c_0$. If $c+v\le x$, then
\[
 w/2\le Nd+L+v+(c-y)/2\le N\delta_d+x\le Nd_\circ+X<l/2
\]
by \eqref{qr21:Ishorttests}, a contradiction. Thus $b'=c+v>x$.
With $\omega=h_e$, $\zeta=1$ and $\alpha=11/8$ the first
comparison in \eqref{qr21:Ishorttests} gives \eqref{qr21:Iblocks}
as in Lemma~\ref{qr21:Iinduction}. Hence Lemma~\ref{qr21:Icomp}
gives $b'\le c+2v-y\le U_i$. The inequality $B-2\mathcal G>\eta$
and \eqref{qr21:Iextrashift} exclude the two origins
\eqref{qr21:Iadditionalorigins} and ensure positive free length.
We can therefore use \eqref{qr21:Irecycle}.
For both operations \eqref{qr21:Inext} gives the next cutoffs by
the comparisons below. This applies also to a step changing the
case or crossing the stopping threshold.

\paragraph{Finite comparisons.}
Use \eqref{qr21:Iinterpolate} in increasing order of $b=1,\ldots,8$
and then of $0\le i<m$. In each case $T_0=0$.
Compute $G_i$ from \eqref{st:Ipartial}. Start the bisection at
\[
 p=0,\qquad q=\min\{204000,m_{b-1,i}+1,m_{b,i-1}+1\},
\]
omitting undefined entries. The stopping indices decrease with
$b$, so all preceding cases used at index $i$ reach that index.
At a trial $j=\lfloor(p+q)/2\rfloor$ take $d_\circ=10^{-7}j$,
$l=l_i$ in \eqref{st:Isubst}. For the order test use
$C_1+l/12$ in place of $C_1$, and $Z'$ in place of $Z$.
Check
\[
 l/2>Nd_\circ+X,\qquad 0<u_0<u_3 .
\]
Insert the interior points among $u_2,u_\Delta$ of
Lemma~\ref{qr21:Iorder} and discard repetitions. At every
endpoint require
\[
 t_1>.00068,\qquad R_1>2\mu,\qquad
 (\lceil V_1\rceil-1)t_1>L_1 .
\]
On each piece check \eqref{qr21:Iinteger} at the integers
between the endpoint values of $V_1$, inclusive.
During bisection one may check the two extreme integers and
those adjacent to an interior minimum, since the difference
is quadratic in the integer. Replace $p$ by $j$ on success
and $q$ by $j$ otherwise. At distance one take $m_{b,i}=p$ and set
\[
 d_i^*=10^{-7}m_{b,i},\qquad
 T_{i+1}=T_i+\Delta\,10^{-9}
       \left\lfloor10^9\frac{2d_i^*}{1-2d_i^*}\right\rfloor .
\]
All selected integers are positive. Thus \eqref{qr21:Ivariation}
follows from the initial upper endpoints, independently of
monotonicity of the trial tests.

At the selected values use the substitutions of
Section~\ref{qr21:Iarithmetic} with \eqref{st:Isubst}.
Check \eqref{qr21:Ilengths} and \eqref{st:Ishift} before increasing
$C_1$. The differences in the two shift comparisons exceed
$.00349$ and $.00380$, respectively. The differences
\[
 4l-3h_+-2J-2G_i+\eta,\qquad 2l-3h_+-2G_i,\qquad
 l-J-G_i-(1.5-\beta)h_+
\]
exceed $1.48\cdot10^{-7}$. In \eqref{qr21:Ishorttests}
the first difference exceeds $.00524$ and
$l/2-Nd_\circ-X>2.419\cdot10^{-14}$, with $N>2/3$.
Both differences in \eqref{qr21:Iextrashift} exceed $.00230$.
Substitution of \eqref{qr21:Inext} into the modified
\eqref{qr21:Icutoffs}, using $3X$ in the second origin comparison,
gives differences greater than $.0000587$.

With $C_1$ now increased on the return, check the order
hypotheses and every crossing integer. The nine forward
and $343937$ return intervals give $772928$ affine pieces
and $73070505$ integer comparisons. Write $Z_1=Z$ in the forward
calculation and $Z_1=Z'$ on the return. The strict lower bounds
at the endpoints in the notation of \eqref{qr21:Ipiece} are
\[
 \begin{array}{l|r}
 H_+/2+J-V_0-(.5+d_\circ)n_+&.00685\\
 H_-/2+J-V_0-2M_0/3-Nd_\circ-\mu&.07371\\
 n_+-(.5+\rho)Z_1&.449\\
 t_1&.000713\\
 b-2\mu&.00535\\
 (\lceil V_1\rceil-1)t_1-L_1&1.16\cdot10^{-11}.
 \end{array}
\]
The difference in \eqref{qr21:Iinteger} divided by $A_m+B_m$
exceeds $4.314\cdot10^{-10}$ at every crossing. This verifies the
induction with \eqref{st:Ipartial}. The resulting sums in
\eqref{st:Icases} satisfy $T_m-C-4.5X\ge5.3031264\cdot10^{-9}$.
At stopping, \eqref{qr21:Ireversecut} and \eqref{st:Ipartial} imply
\[
 -4x\le\mathcal G\le C+.5x-T_m<-4x ,
\]
a contradiction. For fixed $x$ the number of operations and
the powers of the prime sums are bounded. Thus the limiting
argument of Lemma~\ref{qr21:I} gives the asserted uniformity.
\end{proof}

\subsection{Comparison with continuous lengths}\label{st:cont}
In this subsection we calculate the infimum when the
rounding errors and tolerances are set equal to zero.
Although $\Xi_I$ decreases from \eqref{nq:parameters} to
\eqref{st:parameters}, we can use a larger initial length.

\begin{proposition}\leavevmode\label{st:opt}
\resultmark{Proposition}{Continuous comparison at the larger initial lengths}
Add Lemmas~\ref{st:F} and~\ref{st:I}, with the subtractions
in \eqref{st:parameters}, to the comparison of
Proposition~\ref{nq:optimal}. The infimum of the admissible $B$ is
\[
 B_0-e_* = .84751306381383398478225816932251085596\ldots ,
\]
where $e_*$ is the positive zero of
\[
 P_*(e)=334523994-5322864247943e-206998721934125e^2 .
\]
\end{proposition}
\begin{proof}
With the definitions in Lemma~\ref{pnew:limit} and the parameters
of \eqref{st:parameters}, at $K_0=Y$ the identity for
$p'(Y+66e)f_i$ in Lemma~\ref{nq:limit} gives
\[
 321406250000\,p'(Y+66e)E=P_*(e).
\]
The polynomial decreases strictly for $e>0$ and has no zero
modulo $23$. If $b_*$ is the displayed truncation to $38$
decimal places, substitution gives
$P_*(B_0-b_*-10^{-38})>0>P_*(B_0-b_*)$.
At $e_*$ put $\lambda=.55\rho$. As in Lemma~\ref{nq:limit},
bounding the monotone factors at the endpoints gives
\[
\begin{gathered}
 c<.000091,\qquad .004986<d<.004987,\qquad
 .001<g_i-\lambda,\qquad .213<f_i<f_i+4\lambda<.23,\\
 .30<z_i<z_i+6\lambda<.33,\qquad
 .0016505744<g_I<.0016505745,\\
 \begin{array}{c|cc}
 i&\Gamma_i-g_i&d(1-6d)z_i-\rho-(1+6d)\lambda\\\hline
 F&>7.85\cdot10^{-8}&>.00004811\\
 I&>5.53\cdot10^{-9}&>.00005912 .
 \end{array}
\end{gathered}
\]
For $e<e_*$ sufficiently close to $e_*$ we may therefore take
$K_0<Y$ sufficiently close to $Y$ with $E>0$. Put $X=0$ in
\eqref{nq:interp} and decrease both $S_i$ by $h$, $0<h<E/3$.
As in Proposition~\ref{nq:optimal}, the strict comparison holds
for all $t$.

Conversely let $B_0-B>e_*$ and use the equal deficits at $t=1$
of Proposition~\ref{qr21:Bopt}. A star denotes evaluation at
$e_*,K_0=Y$. The estimates for $p\Delta c,Y\Delta d$ there,
with $c_*<.000091$ and $d_*<.004987$, give \eqref{qr21:Bdirection}.
In \eqref{qr21:Bvariation} put $(A,L)=(\Xi_i/4,1/4)$.
Then $R_0\le0$ and $z_0\ge z_i^*>.30$. For the ordinary estimates
of Lemmas~\ref{nq:F}, \ref{pnew:F}, \ref{qr21:F} and
Proposition~\ref{opt:change} use their smaller $\Xi_F$ and $k\ge k_F$.
For the corresponding inverse estimates take
$(A,L)=(.0016509327,0)$. Since $k-k_I\ge.0007$, $z_0>.30$ and
\[
 R_0\le (1+2d_*)(.0016509327-g_I^*)-.0007d_*<0 .
\]
For the other estimates listed after \eqref{qr21:Bvariation},
$z_0>.298$ and
\[
 R_0\le\begin{cases}
 -.000864/4+.005701(.004987)<0,&i=F,\\
 -.000269/4+.00671(.004987)<0,&i=I .
 \end{cases}
\]
In each case $z_0>.02(1+6D_1)$. For the shorter products
$.21319<(4(\alpha-c_*)-2)/(1+2d_*)<.21320$.
The two comparisons for $S_0$ in Proposition~\ref{qr21:Bopt}
and \eqref{qr21:Bvariation} leave $(f_F^*+6\Delta c,f_I^*)$
outside both strict exclusions. Their sum with multiplicities
$1,2$ is $T_*+6c$.
\end{proof}

\subsection{Two choices of the integer lengths}\label{st:integer}
In this subsection we apply the rounding argument of
Section~\ref{qr21:Bround} to both pairs of moments. The integer $J$
is chosen so that the two prime products can be shortened
simultaneously when $\tau$ is close to $p'$.
Use the indicated parameters for $i=F,I$ in each case.
\begin{equation}\label{st:counts}
 \begin{array}{c|cc}
 \text{Parameters}&B&J\\\hline
 \eqref{nq:parameters}&.8475131851391527&3762620823\\
 \eqref{st:parameters}&.8475130638137994&3762129435
 \end{array}
\end{equation}
With the notation of Section~\ref{qr21:Brange}, put
\[
\begin{gathered}
 e=2797/3300-B,\qquad Y=38/275+2e,\qquad P=p'=102/275+10e,\\
 K_0=Y-10^{-19},\qquad \kappa=K_0/J,\qquad x_0=\kappa/P,\qquad X=10^{-10},\\
 \ell=11e/2,\quad c=55e/(102P),\quad d=2\ell/K_0,\quad
 \omega=d(1-6d),\quad \lambda=\ell/(2P),\quad b=.009165 .
\end{gathered}
\]
As in Lemma~\ref{nq:limit}, solve $g_i=c+dz_i$,
$f_i+4g_i=\Xi_i$, $z_i=f_i+k_i-2g_i$ by setting
\[
\begin{gathered}
 k_i=11/102-2a_i-\epsilon_i,\qquad z_i=(\Xi_i+k_i-6c)/(1+6d),\\
 g_i=c+dz_i,\qquad f_i=\Xi_i-4g_i,\qquad E=f_F+2f_I-23/34-6c .
\end{gathered}
\]

\begin{lemma}\leavevmode\label{st:digits}
\resultmark{Lemma}{Fractional parts of the two lengths}
Both choices in \eqref{st:counts} satisfy \eqref{qr21:Bbox}.
For $r=\{a_I/x_0\}$ and $\phi_i=\{z_i/x_0\}$ we have
\[
 \begin{gathered}
 .0015<r<.0036,\qquad \phi_F<.851,\qquad \phi_I+2r<.851,\\
 d(1-60X)(1+\phi_i)>.009171,\qquad E<0,\qquad E+12b x_0>3\cdot10^{-15},\\
 \omega z_i-(3+6d)\lambda>.000095,\qquad
 dz_i-(3+6d)\lambda>.000142 .
 \end{gathered}
\]
\end{lemma}
\begin{proof}
Multiplying $a_I,z_F,z_I$ by $JP/K_0$ gives the integer parts
\[
\begin{array}{c|rrr}
 J&\lfloor a_I/x_0\rfloor&\lfloor z_F/x_0\rfloor&\lfloor z_I/x_0\rfloor\\\hline
 3762620823&87430313&3139188247&3168634871\\
 3762129435&90956213&3138007625&3161018253
\end{array}
\]
Subtracting these integers and substituting the rational parameters gives
\[
\begin{array}{c|cccc}
 J&r&\phi_F&\phi_I+2r&10^{15}(E+12b x_0)\\\hline
3762620823&(.00350,.00351)&(.85025,.85026)&(.85024,.85025)&(4.17,4.18)\\
3762129435&(.00152,.00153)&(.84236,.84237)&(.84731,.84732)&(7.09,7.10)
\end{array}
\]
The same substitutions give the remaining inequalities and
\[
\begin{gathered}
 .13826<K_0<Y,\qquad .000080<2e<.000130,\qquad
 3.6758\cdot10^{-11}<\kappa<3.679\cdot10^{-11},\\
 .004976<d<.004987,\qquad 6\lambda<.002785,\qquad
 .213<f_i<f_i+4\lambda+.0368X<.23,\\
 .001<g_i-\lambda-.0092X<g_i<\Gamma_i,\qquad
 .30<z_i<z_i+6\lambda+2X<.33,\qquad z_i+2a_i<.331 .
\end{gathered}
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{st:bound}]
Fix either choice in \eqref{st:counts} before selecting the tests.
Suppose first that the field contains $\mu_{12}$ and $\psi$ is nontrivial
on the connected norm-one component. If $\beta_\psi>B$, take the common
family of Lemmas~\ref{qr21:Bselect}--\ref{qr21:Bstarts}. Put
\[
 x=\kappa/\tau,\quad u=1-t,\quad y=u/x,\quad
 w=(\tau-P)/\kappa,\quad W=w_+,\quad D=.03W+.3028(-w)_+ .
\]
By \eqref{qr21:Bj} and Lemma~\ref{qr21:Bstarts},
\[
\begin{gathered}
 .3679<\tau<.372632,\qquad 9.8\cdot10^{-11}<x<X,\qquad
 1/x=1/x_0+w,\\
 \Delta_\tau=xD,\qquad c(t)=c+2\lambda u,\qquad d_p\le d-\omega u .
\end{gathered}
\]
If $y\le60$, the retained length $K$ in the proof of
Lemma~\ref{qr21:Bcount} satisfies
\[
 0\le (K_0-K)/\kappa\le12\ell y/\tau\le720\ell/.3679<1 .
\]
Each retained prime sum has limiting length $\kappa$ in base $Z$.
Thus $(K_0-K)/\kappa$ is an integer, $K=K_0$ and
\begin{equation}\label{st:full}
 d_p\le 2t\ell/K_0=d(1-u)\qquad(y\le60).
\end{equation}

Put $q=b x_0/x=b(1+w x_0)=b\tau/P<.0092$ and
\[
 S_i=f_i+4\lambda u+4qx,\qquad \gamma_i=g_i-\lambda u-qx.
\]
By Lemma~\ref{st:digits} and \eqref{qr21:Bcouple},
\[
 (S_F-s_F)+2(S_I-s_I)\ge E+12b x_0>3\cdot10^{-15}.
\]
Choose $i$ with $S_i-s_i>10^{-15}$. Then $s_i<.23$,
$s_F>.2120$, $s_I>.213$ and $S_i+4\gamma_i=\Xi_i$.
Take
\[
\begin{gathered}
 m_F=a_F,\qquad m_I=x\lfloor a_I/x\rfloor,\qquad R_i=(a_i-m_i)/x,\\
 L=s_i+11/102-\epsilon_i-2\gamma_i-2m_i,\qquad
 z=x(\lceil L/x\rceil-2).
\end{gathered}
\]
Here $R_F=0$, $0\le R_I<1$ and $-2x\le z-L<-x$. Hence
\begin{equation}\label{st:length}
 .297<z\le z_i+6\lambda u+(6q+2R_i-1)x<.33,\qquad 2z<1-s_i .
\end{equation}
Fix the integers $z/x$ and $m_I/x$ at the limiting lengths.
Now put $\widehat\gamma_i=\gamma_i+10^{-16}$. Since
$qx=b x_0>8\cdot10^{-13}$, we have
\[
 .001<\widehat\gamma_i<\Gamma_i,\qquad
 s_i+4\widehat\gamma_i<\Xi_i,\qquad
 -2x<z-L+2\cdot10^{-16}<0 .
\]
Apply Lemmas~\ref{nq:F} and~\ref{nq:I} for the first choice in
\eqref{st:counts}, or Lemmas~\ref{st:F} and~\ref{st:I} for the second,
using the selected side with $a_0=m_i$ and $\gamma=\widehat\gamma_i$.
On the ordinary side take $z_0=z$. On the inverse side $z_0=z+2m_I$
and $a_0=m_I$ are both multiples of $x$, with $z_{\rm in}=z$.
In either case the signed length error is $z-L+2\cdot10^{-16}$.

Use the same factors, angular weights and common omissions as after
\eqref{qr21:Blower}. The estimate for converging lengths gives
\eqref{qr21:Bupper} with $D$ there equal to $1-s_i$. Comparing with
\eqref{qr21:Blower} on the common family and passing to the scale limit gives
\[
 \widehat\gamma_i+xD\le c(t)+d_pz-\delta s_i,\qquad
 R:=\frac{\gamma_i+xD-c(t)-d_pz}{x}\le0 .
\]
We show that $R>0$. If $d_p\le d-Au$ with $A=\omega$ or $A=d$,
substitution of \eqref{st:length} gives
\[
 R\ge D-q+\{Az_i-(3+6d)\lambda\}y
      +6A\lambda uy+(d-Au)(1-6q-2R_i).
\]
For $w\notin[-.06,.6]$, use $A=\omega$ and $D\ge.018$.
By Lemma~\ref{st:digits},
\[
 R\ge .018-.0092-1.0552d>.00353 .
\]
Otherwise $q\le q_*:=b(1+.6X)<.00917$ and
$0<r+a_I w<.01$. Thus $R_I=r+a_I w$ and $1-6q-2R_i>.924$.
For $y\ge60$ we obtain
\[
 R\ge-q_*+.000095y+.924(d-\omega Xy)
 \ge-q_*+.000095\cdot60+.924(d-60\omega X)>.00113 .
\]
For $y\le60$ take $A=d$ by \eqref{st:full}.
If $.000142y+.03W\ge.00459$, then
\[
 R\ge .00459-q_*+.924d(1-60X)>.000022 .
\]
In the remaining range
\[
 6\lambda y+.331W
 \le.00459\max\{.002785/.000142,.331/.03\}<.0901 .
\]
Write $n_i=\lfloor z_i/x_0\rfloor$. By the two fractional part
bounds of Lemma~\ref{st:digits} and $z_I+2a_I<.331$,
\[
 L/x\le n_i+\phi_i+z_iw+6\lambda y+6q+2R_i
 \le n_i+.851+.0901+.05502<n_i+1 .
\]
Consequently $z/x\le n_i-1$ and $(z_i-z)/x\ge1+\phi_i+z_iw$.
By \eqref{st:full},
\[
 \begin{aligned}
 R&\ge D-q+(dz_i-3\lambda)y+d(1-u)(1+\phi_i+z_iw)\\
  &\ge .009171-q_*>.00000599 ,
 \end{aligned}
\]
since $.3028>dz_i$. Thus $xR>5.8\cdot10^{-16}$ in all cases.
For the fixed integer counts the combined exponent errors in
\eqref{qr21:Blower} and \eqref{qr21:Bupper} are eventually less than
$2\cdot10^{-16}$. This proves the contradiction for the chosen $B$.

For norm twists of finite-order characters use~\ref{hyp:v4}.
For an arbitrary number field $F$ use the factorization over
$F(\mu_{12})$ in the proof of Theorem~\ref{qr21:B}.
Every factor is holomorphic in the open strip, so each zero
there persists on extension. The functional equation for the
contragredient character gives the other side of the strip.
\end{proof}

The calculations for this section are reproduced in
\texttt{checks/strong}. Use \texttt{ordinary.py} and
\texttt{adaptive.py} for Lemma~\ref{st:F}, \texttt{inverse/check.py}
and \texttt{aux.py} for Lemma~\ref{st:I}, and \texttt{integer.py}
for the inequalities in Section~\ref{st:integer}.

\section{A third transfer and the inverse exponent}\label{tr:section}
In this section we prove the bound \eqref{tr:boundary}. We retain
a square divisor in each of two successive applications of
the argument of Section~\ref{st:ordinary}. For the inverse moment
we prove a family of estimates with a common choice of the
intervals on the return. Section~\ref{tr:continuous} treats the
continuous comparison. In Section~\ref{tr:integer} we use
the following fixed number of primes.

\begin{theorem}\leavevmode\label{tr:bound}
\resultmark{Theorem}{The all-height bound after three transfers}
Using the results of Section~\ref{intro:inputs}, for every number
field $F$ and every continuous unitary Hecke character $\psi$ of
$F$ we have, at all heights,
\[
 \boxed{\displaystyle \beta_\psi\le B_{\rm t}=.8475129522978896 .}
\]
Here $J=3760768035$.
\end{theorem}

For the proof of Theorem~\ref{tr:bound} use
\begin{equation}\label{tr:parameters}
 \begin{array}{c|cccc}
 i&\Xi_i&\Gamma_i&a_i&\epsilon_i\\\hline
 F&.231140&.0016427&.00930&.000006\\
 I&.232836879172846215&.00165341197509&.009&10^{-8}
 \end{array}
\end{equation}
As in Section~\ref{st:ordinary} we write $\delta_F=\epsilon_F$.

\subsection{Two successive square divisors}\label{tr:ordinary}
In this subsection we refine the ordinary estimate of
Section~\ref{st:ordinary}. We use the entire complementary radical
in the bound for an ordinary length. On the return we retain a
square divisor in each of two successive sums. The lower bound
for the first transformed deficit then enters the estimate for a
third prescribed product.

\begin{lemma}[Ordinary moment with two retained squares]\leavevmode
\label{tr:F}
\resultmark{Lemma}{Ordinary moment with two retained squares}
Under the hypotheses of Lemma~\ref{st:F}, its conclusion holds
with \eqref{st:Fdata} replaced by
\begin{equation}\label{tr:Fdata}
 \Xi_F=.231140,\qquad\Gamma_F=.0016427,\qquad
 a_F=.00930,\qquad\delta_F=.000006 .
\end{equation}
Thus for
\[
\begin{gathered}
 s\ge.2120,\quad 0\le\gamma\le\Gamma_F,\quad s+4\gamma\le\Xi_F,\qquad
 G_0=s/4-11/204+\gamma,\qquad D_0=1-s,\\
 0<x\le\varepsilon=10^{-10},\quad 0\le a_0\le a_F,\quad
 z_0=n_0x,\quad n_0\in\Z_{\ge0},\quad
 |z_0-(1.5s-2G_0-\delta_F-2a_0)|\le2x
\end{gathered}
\]
we have
\[
 \sum_{0<q_u\le U}\left|B_0(u)\prod_{j=1}^{n_0}Q_j(u)\right|^2
 \le U^{3/4+D_0/4+z_0/2-G_0+o(1)} .
\]
The same assertion holds with the optional factor, the common
omissions and the uniformity in lengths and tests of Lemma~\ref{pnew:F}.
\end{lemma}

\begin{proof}
Use the induction of Section~\ref{st:ordinary} with the following
parameters and comparisons. Write $\eta=10^{-8}$,
$\tau=11/204-\Gamma_F$ and $T_0=4\tau-\delta_F-4\varepsilon$.
The initial transfer uses
\[
 T_0>.2091,\quad T_0/2-a_F>.0928,\quad z_c<.339,\qquad
 .75s-z_c/2-G_0\ge\delta_F/2-3\varepsilon>0 .
\]
For $G_0\le.002365$ retain $\bar G=.002365$,
$a_*=x\lfloor .0284/x\rfloor$ and the terminal comparison
with $.0151$. The last upper bound
$(1-2\cdot.0151)\bar G-.0151(T_0-2\cdot.0284)+3\varepsilon$
is negative. For $G_0>.002365$ use
\[
\begin{gathered}
 \bar G=\Xi_F/4-11/204,\qquad s_*=4(\tau+\bar G)=.2245692,\\
 a_1=.034569,\quad a_T=.03575,\quad a_t=.03588,\qquad
 a_+=.03668,\quad a_*=x\lfloor a_+/x\rfloor .
\end{gathered}
\]

\textit{The increase of the divisor.}
Below $a_F$ set $f=I_*=0$. The coefficients of $10^8f$ in
ascending powers of the affine parameter from $0$ to $1$ on each
subsequent interval are
\[
 \begin{array}{c|rrrrrr}
 {[a_F,a_1]}&514862&1387344&-33357&-2495&120&11\\
 {[a_1,a_t]}&1866485&68157&-173&-26&-1&0\\
 {[a_t,a_+]}&1934442&41330&-95&-7&0&0
 \end{array}
\]
Keep $\beta$, its slopes and the notation $\alpha_j,\lambda_j,\mu$
of Section~\ref{st:ordinary}. In particular $\beta(a_+)=.139$. Put
\[
 I_*(a)=\int_{a_F}^{a}f(t)(2+\beta'(t))\,dt-20085\varepsilon
 \quad(a\ge a_F).
\]
The bounds $f<.020$, $114f<2.26$, $0<f'<.62$ hold on the
open positive pieces, with $f'<.524$ above $.03316$.
Put $a_b=a_+-.000040$. Replace the constants in \eqref{st:Fmin} as follows.
\begin{equation}\label{tr:Fmin}
\begin{aligned}
 d_i&\ge f(a)-.562E-1.236L_1-.000440\,{\bf1}_{a\ge a_b}
                                      &&(a_F\le a<a_*),\\
 d_i&\ge f(a)-.000440-.23E-1.20L_1 &&(a=a_*).
\end{aligned}
\end{equation}
For a longer step beginning at $a\ge.0268$ require
$d_i\ge d_0-.17E-1.186L_1$, with
\[
 d_0=\begin{cases}
 .0171643+.638(a-.03316),&.0268\le a<.03316,\\
 f(a)-\Delta,&.03316\le a\le a_+.
 \end{cases}
\]

Use the 80 intervals $[l,r]$ of Section~\ref{st:ordinary} above
$.03316$, including the subdivision at $.036$. At $e=l,r$ let
$j_e$ be the least $j\in\{0,\ldots,10^5\}$ with
$F_e(f(e)-10^{-8}j)\ge0$, using $F_a$ in
Section~\ref{nq:ordinary} with the present data. The signs
at $0,10^5$ are opposite and the test is increasing in $j$.
Use the bisection there and \eqref{nq:Fconstants} with
\[
 \Delta=10^{-8}(2+\max(j_l,j_r)),\qquad
 f_l=10^{-8}\bigl(\lfloor10^8f(l)\rfloor-1-{\bf1}_{l=a_1}\bigr).
\]
Compute $C_0(l),C_0(r)$ with this same $\Delta$ and put
$c_{\max}=10^{-8}(2+\lceil10^8\max(C_0(l),C_0(r))\rceil)$.
For $h=\min(c_{\max},a_+-r)>0$ take
\[
 u_j=\min(1,\max(0,(\alpha_j-r)/h)),\quad
 M_i=\sum_{j=1}^3\lambda_j(1-u_j^{i+1}),\quad
 m_i=10^{-4}\lceil10^4M_i+.001\rceil\quad(i=0,1).
\]
For $h=0$ use $M_0=M_1=\mu$. For example the first and last
values of $\Delta$ are $.00076299$ and $.00041949$.
On each closed interval use its own formulas for testing the
inequalities, with right-hand values for actual choices at joins.
Thus $f_{a_1}=.01866483$ and $f_{a_t}=.01934441$.

For $a<.03316$ the longer step ends before $a_1$ and the
integral is at most $.04c'$. Above this cutoff split at
$b_i=32c'$ in the proof of \eqref{nq:Fbalance}, now using
$35\cdot1.186<34\cdot1.236$. For $B_1=.262(m_1+2)$ and
$h_1=\min(c_{\max},a_+-l)$ the tests are
\[
 1.0001\bigl(\max\{34\Delta,(m_0+3.0001)\Delta-f_l\}
          +B_1h_1\bigr)<.05635 .
\]
The single-prime subtraction at $a\ge a_b$ contributes at most
$.000440\cdot114(.000040+\varepsilon)<20075\varepsilon$ by telescoping
$\widehat\beta$. With $T_*=2(a_+-a_F)+.139+2\varepsilon$ we have
$.562T_*<.110$, $1.236T_*<.240$. Thus
\begin{equation}\label{tr:Fbalance}
 \begin{aligned}
 I_i&\ge I_*-.110E-.240L_1-.05635C_f,\\
 k&\ge.890E+.2035\max(L_1,C_f)+(y+b)/2 .
 \end{aligned}
\end{equation}
Indeed $.44360-.240>.2035$ and $D_f\le\min(C_f,L_1)$.
The first line retains $8\varepsilon$ on the positive part by
the same rounding estimate. The last two lines of
\eqref{qr21:Fbalance} are unchanged.

\textit{Selection on the original class.}
The bounds during the increase of the divisor are
\[
 \begin{gathered}
 \bar G<.003869,\quad G<2\cdot.003869,\quad
 \rho<.00194,\quad v<.00130,\quad k<.01550,\\
 E+C_f+4\rho<.00774,\quad s+y<.24666,\qquad
 C_f+c+4\rho<.007739\quad\text{at a longer step}.
 \end{gathered}
\]
Use $I_i\ge0$ in the direct estimate for $\widehat G$,
$\bar G+20085\varepsilon<.003869$ in \eqref{qr21:Fupper},
and $2(\bar G+\eta)+.0001\cdot.00774<.007739$.
For $Q\le W$, $a\ge.0268$, the estimates in
Section~\ref{qr21:Fchoice} become
\[
 \begin{gathered}
 D_f-.44360C_f\le.55640L_1,\qquad
 .240+.55640+.04<.8394<.7118\cdot1.186,\\
 F_a(d)\le.1144E+.8394L_1,\qquad F_a'(d)<-.7118\quad(0\le d\le f(a)).
 \end{gathered}
\]
The derivative uses $\bar n>.902$ and
$.902-T_0+.0268-2\bar G>.7118$. Indeed
$\bar n'=2(\bar n-V)/(1-2d)>-.43$, whence
$4\bar n+(1+2d)\bar n'>0$. As in Section~\ref{nq:ordinary},
$A_a(f)>0$, $A_a'<-.89$ give the alternative for $c<10^{-6}$.
For $c\ge10^{-6}$ and $a<.0268$ use
$.0268+1.0001\cdot.00774<a_1$. For $a\ge.0268$ check
\[
\begin{gathered}
 0<d_0<f(a),\quad F_a(d_0)>0,\quad X_0>0,\\
 .52+.17X<.890,\quad1.186X<.2035\quad(X=X_0,X_0+P_0),\\
 a+C_0(a)+\varepsilon<
 \begin{cases}
 a_1,& a<.03316,\\
 a_+,&.03316\le a<a_T,\\
 a_++ .000789,&a\ge a_T ,
 \end{cases}\\
 f(a)>f_l,\quad C_0(a)+\varepsilon<c_{\max}\qquad(a\ge.03316).
\end{gathered}
\]
These yield $d_i\ge d_0-.17E-1.186L_1$ and
$c\le C_0(a)-1.84\lambda$ with $\lambda=\bar G-G_0$ by the two
successive substitutions of Section~\ref{qr21:Fchoice}. Use
$s_*-6a_+-4\cdot.000789/1.84>2x$ at the possible last step.
For the available prime length retain the tests of
Section~\ref{nq:ordinary}, with $.192$ before $a_1$ and
\[
 z\ge s/2+T_0-3a-\beta(a)+2I_*(a)-6x
\]
thereafter, switching from $c_{\max}$ to $a_+-l$ at $.03612$.
At $a=a_*$ we use
$F_a(f(a)-.000440)>F_a(f(a)-.00041949)>0$ directly.

\textit{The complementary divisor and the first zero frequency.}
For $Q>W$ use $\mathcal L(a,0)>0$ up to $.03060$ and on the
small-$G_0$ terminal interval. Put $d_a=.019325$. We have
$\mathcal L(a,d_a)>0$ from $.03060$ to $a_b$. For $a\ge a_b$,
$d\ge d_a$ already gives \eqref{tr:Fmin} since
$f(a)\le.01975670<d_a+.000440$. In \eqref{qr21:Fqa}
take $k=k'+.2035C_f$ and $E\le1.124k'$. For the length
comparison there the previous estimate for $A_0(J_*-.16d)$ is
at most $(3.04-4(.528-.16\cdot.020))/1.04<.909$. We have
\[
 m>.98056,\quad .98056-.909-10\varepsilon>9(.00774+\varepsilon),
 \qquad Y_0-C_f\ge a_F-.00774-.00130>.00005 .
\]
As in Section~\ref{qr21:Fchoice}, it remains to consider
\[
 Q>W,\quad m-D-6W\le2x,\quad Q<Q_b,\quad a>.03060,\quad 0\le d<d_a .
\]
Use $K_1=C_f+\varepsilon$. If $9K_1\ge2w$, then
$a\le4.5(.00774+\varepsilon)<.03490$ and
\[
 m-D-6W\ge .2120-6a-12(\bar G+\eta)+12(.49995)(2a/9-\varepsilon)>2x .
\]
Thus $9K_1<2w$. We have $T>.06$, $w>.03060-.00774>.022$,
$S<.24666$, $H-S>.75334$ and
$3v-5\varepsilon\le\gamma_1=\widehat G-dB'\le.003869$.
In particular $T>5\gamma_1$. By \eqref{qr21:Fqb},
$Q<w+T/3-2\gamma_1/3-2v-2\eta$.

The proof of \eqref{st:Forigin} now applies verbatim. In particular
$2T/3+6(.00130)+.0043<.96T$. Keep the pairs $(p',f_1)$ of the
chosen class through the first zero frequency and use the same
$U_0$ as in Section~\ref{st:ordinary}. With the functions
$U_b,\mathcal L_2,D_c$ of that section, \eqref{tr:Fbalance} gives
\begin{equation}\label{tr:Froom}
 2000\varepsilon\ge\mathcal L_2(a,d)
     +(12\cdot.2035-72d)(E+\max(L_1,C_f)).
\end{equation}
Put
\[
 d_c=\begin{cases}
 .010445(a-.03060)/(a_1-.03060),&a\le a_1,\\
 .010445+.001454(a-a_1)/(a_+-a_1),&a\ge a_1 .
 \end{cases}
\]
At $z=d_c,d_a$ we verify $\mathcal L_2(a,z)>2000\varepsilon$.
Each of the three functions in this minimum is affine in $d$
less $48d^2\bar n$ or $72d^2\bar n$. As in
\eqref{qr21:Finterpolation}, $V>0$ and
$N_0-V+V(1-2d_a)^3>0$ give $(d^2\bar n)''>0$.
Thus concavity excludes $d_c\le d\le d_a$.
For $0\le d<d_c\le.011899<f(.03060)$, $(d\bar n)'>.89$ implies that $U_b$
is nonincreasing. Since $U_b\le.0043$,
\[
 \frac{\mathcal L_2(a,d_c)-\mathcal L_2(a,d)}{d_c-d}
 \le b_1-48D_c(d)+.0516<1.06(12\cdot.2035-72d).
\]
Consequently \eqref{tr:Froom} gives
\[
 E+\max(L_1,C_f)\le1.06(d_c-d),\qquad
 Q\ge2\{a-v-1.06(d_c-d)-d\bar n\}.
\]

\textit{A longer square divisor.}
Denote the last lower bound by $Q_d$ and put $W_*=a-1.124k-\rho-v$.
In the proof of Lemma~\ref{VC:n20f:gap} take $J_{\rm p}=J_*-.16d$
first. The inequalities
\[
 B_i(J_*)+6(.16)d/h_+<Z_*-10^{-6}\quad(i=a,b),\qquad
 B_a(J_*)>.70m
\]
give $D_l<Z_*$ for ordinary lengths and for inverse lengths
$l\le m$. Thus $\delta(Z_*-D_l)\ge0$ and we may take
$J_{\rm p}=J_*$ in $D_l\le B(J_*)+24\varepsilon$.
Use $W_*$ throughout this computation and in the comparison with $c_f$.

For the ordinary lengths take the following lower bounds for
$Q$ and arguments $X$ in \eqref{VC:n20f:sharp}.
\begin{equation}\label{tr:Fpair}
 \begin{array}{c|cc}
 &\text{lower bound}&X\\ \hline
 d\le.0097 &Q_d&W_*\\
 d>.0097,\quad Q\ge Q_d+.00040&Q_d+.00040&W_*\\
 d>.0097,\quad Q<Q_d+.00040&Q_d&W_*+.0012
 \end{array}
\end{equation}
For the last choice $a>.034$ and $.0097<d<d_c\le.011899$
since $d_c(.034)<.0097$. Write $P'=w-\omega$,
$c_1=Q-P'$ as in \eqref{qr21:Falternative}.
Since $w=a-E-\rho$, $0\le\omega\le v$,
$E+\rho,C_f\le1.06(d_c-d)$ and $.902<\bar n<.93$,
\[
 \begin{aligned}
 c_1&<a-1.06(d_c-d)-v-2d\bar n+.00040\\
    &\le.03668-1.804(.0097)+.00040<.01965,\\
 Q-C_f-\varepsilon-W_*
    &\ge a-v-3.18(d_c-d)-1.86d-\varepsilon\\
    &>.034-.00130-3.18(.01190)+1.32(.0097)-\varepsilon>.0012 .
 \end{aligned}
\]
For an ordinary length $.70m<D_l<.98m$ we have $B(J_*)<.80$
on $0\le d\le d_c$. Hence
\[
 S_l=m-D_l>.1804>9c_1,\quad S_l/6-c_1>.010,\quad
 P'-C_f\ge a-E-\rho-v-C_f>.024 .
\]
Set
\[
 Y_t=\min(Q-C_f-\varepsilon,S_l/6),\qquad
 t=x\lfloor(S_l/2-Y_t)/x\rfloor .
\]
Fix $t$ before the common test and the dyad in
\eqref{v4mix:lower}. For each reduced twist $u_*$ take one
representative. Take first the entire higher radical outside
$p'=p/(p,b_6)$, of length $c_1$, retaining a nonunit of limiting
length zero. Its square divides $u_*$. The factors of $p'$
other than the single primes have length at most $C_f+\varepsilon$,
including the optional factor. Since $Y_t-c_1>.010$, complete the
first factor from the single primes to a divisor $e$ of length
$Y\in[Y_t-3\varepsilon,Y_t-2\varepsilon]$. The mesh is at most $x$.
For the injection $u_*\mapsto(u_*/e^2,e)$ we have
\[
 6c_1<2S_l/3\le S_l-2Y,\quad S_l-6Y>2x,\quad
 S_l/2-Y_t-x\le t\le S_l/2-Y .
\]
Partition into norm dyads as in the proof of
Lemma~\ref{VC:n20f:square}. The same common test and
\eqref{VC:n20f:parts}--\eqref{VC:n20f:back} give
\[
 D_l+2Y_t\le A_0(J_*+\delta(Z_*-D_l))+22\varepsilon/h_+,\quad
 Y_t\ge\min(W_*+.0012,S_l/6).
\]
Thus \eqref{VC:n20f:sharp} follows since $33/.92<40$.

In each case of \eqref{tr:Fpair} we verify
$\Psi_a(d;X)>.70m$. Hence the comparison for $2b_*\le.70m$
in the proof of Lemma~\ref{VC:n20f:gap} follows from that for
$\Psi_a(d;X)$. Otherwise the branch of \eqref{VC:n20f:sharp}
holding at $b_*$ gives $\Psi_i(\delta)>.70m-40\varepsilon$,
which suffices for the derivative estimate in that proof.
The comparisons of \eqref{VC:n20f:gaps}, with the unchanged
inverse comparison and the preceding bounds, now give a
contradiction in each case.

\textit{Change of exponent.}
Use $b_0=.000850$, $C=.000422$, $w_h=.03668$,
$p_R=.0787$, $q_R=.896$ and $\zeta=.724$. When a longer step
crosses $a_*$, $a_*<a+c<a_++ .000789-\varepsilon$, hence
$0<\omega_t<.000789$. At $a=a_*$ put $h_t=\omega_t=0$. For $l\ge a_T$ check
\[
 \begin{aligned}
 \Delta&\le.000440+.18(a_+-r-\varepsilon),\\
 \max\{34\Delta,(m_0+3)\Delta-f_l\}+B_1(a_+-l)&<.05635 .
 \end{aligned}
\]
Split at $b_t=32h_t$, keeping the rounding error $\Delta x$.
As in Section~\ref{nq:ordinary}, using $f'<.62$,
$I_*(a_+)-I_*(a_*)\le2.26\varepsilon$ and the
$8\varepsilon$ after \eqref{tr:Fbalance}, we obtain
\[
 \begin{aligned}
 I'&\ge I_e-.110E-.240L_1-.05635(C_f+h_t),\\
 d_i&\ge d_*-.80h_t-.23E-1.20L_1,\\
 I_e&=I_*(a_+)-2\varepsilon
   =\frac{10624820483111426877757432493}{3150935334230400000000000000000},\\
 d_*&=f(a_+)-.000440-\varepsilon=.0193166999 .
 \end{aligned}
\]
For $h_t=0$ use \eqref{tr:Fmin} directly. For the last removal
use the bounds in Section~\ref{pnew:ordinary} with the new
parameters and $.00774$ in place of $.007685$. They give
$t_0+\mathcal D>0$, $-6h_t<\mathcal D<.013$ and $z_t-m_t>0$.
The three coefficient estimates are
\[
 \begin{aligned}
 -.5+.110+d_*+.23\cdot.013&<-.367,\\
 -.5+.05635+.80\cdot.013+.020\cdot6&<-.18,\\
 (.240+.013\cdot1.236-.276)L_1+.276D_f-.44360C_f
 &\le(.240+.013\cdot1.236-.44360)C_f\le-.18C_f .
 \end{aligned}
\]
Thus \eqref{pnew:Fentry} holds with
\[
 \begin{aligned}
 C_i&=(1-2d_*)\bar G-I_e-d_*(T_0-2a_+-.139-b_0)\\
 &=\frac{2821750332748145123765406542791}
         {6695737585239600000000000000000000}
   <.000421425<C-5\varepsilon .
 \end{aligned}
\]
Use $r_0\le.00774$, $a_*-2(.00774)>.02119$ and
$b_0-4\varepsilon-2C>.000005$ in the projection and the
two origin estimates.

\textit{Successive returns.}
Use \eqref{qr21:Fstate}--\eqref{qr21:Fshort} with
\[
 \begin{gathered}
 w_l=.03550,\quad s_l=.22280,\quad s_h=.23465,\quad
 s_J=.224432,\quad r_{\max}=.01268,\\
 f_R(r)=.01896-.3956r-2.63r^2,\quad
 \sigma(r)=.0787r-.896r^2,\quad
 I_R(r)=\int_0^r f_R(t)(2+\sigma'(t))\,dt .
 \end{gathered}
\]
The initial estimates give
\[
 \begin{gathered}
 \rho_0=(C+3\varepsilon)/(1-2d_*)<.000439,\quad
 s_*-4\rho_0>s_l,\quad s_*-8d_*\rho_0>s_J,\\
 \Xi_F+4\rho_0+4(C+3\varepsilon)<s_h,\quad
 B^\dagger\le b_0+2(C+3\varepsilon)/.18+x<.0056 .
 \end{gathered}
\]
Assuming $d_j\ge f_R(r_j)$ at previous steps we have
$B^\dagger-2G^\dagger>.000005+2I_R(r)-\sigma(r)\ge.000005$
and $w^\dagger>.0227$. Suppress the daggers in the upper
comparisons. For a contributing class with $d<f_R(r)$ we get
\[
 \begin{gathered}
 .367E+.724L+3v+dB'\le C-I_R(r)+5x,\qquad E<.00117,\quad L+v<.00060,\\
 v<.000143,\qquad k_R<.0031,\qquad m>.92,\quad H-v>.9235,\\
 .850<n<\min(.93,H-.000143),\qquad n'-D-z>.025 .
 \end{gathered}
\]
We check the two upper bounds on $n$ separately.
As in Section~\ref{pnew:ordinary} the comparison with $\kappa_d$
excludes $Q\le W$, and $Q+h<\min(.151,m-D)$.

For the latter comparison we use
$2(w_h-r)+4C+4(.93)f_R+8\varepsilon<\min(.151,m-D)$.
Put $v_k=.000143$. We have $3(J_b-v_k)-H/2>.921(1+3f_R)$.
As in Section~\ref{qr21:ordinary}, the proofs of
Lemmas~\ref{VC:n20f:square} and~\ref{VC:n20f:gap} apply with
$m>.92$, $Z_*<.86$ and $B(J_{\rm p})<.84$.
Indeed $S_l>.02m>.0184$ and
$(.86-.70\cdot.92+40\varepsilon)1.04/.92<.509$.

Take $\widehat w=w_h-r-2\varepsilon$,
$\Lambda_R=C-I_R+\eta$, $\mu_R=0$ and
\[
 \begin{gathered}
 d_R=\begin{cases}
 .011819-1.213r,&0\le r<.0061,\\
 .003962-1.33(r-.0065),&.0061\le r<.0074,\\
 .002735-.15(r-.0074),&.0074\le r<.0082,\\
 .002611-.533(r-.0082),&.0082\le r<.0095,\\
 .00196-.28(r-.01),&.0095\le r\le.01268 ,
 \end{cases}\\
 \mathcal J=[.00520,.01034),\qquad
 d_T=\begin{cases}
 .00465-.709(r-.0065),&r\in\mathcal J,\\
 d_R,&r\notin\mathcal J .
 \end{cases}
 \end{gathered}
\]
For $d\le d_R$ use $Q\ge Q_d=2(\widehat w-E-L-v-nd)$
when $r<.0074$, on the triangle $.367E+.724L\le C-I_R+5\varepsilon$.
When $r\ge.0074$ use \eqref{qr21:Iincidence} and
\eqref{qr21:Ftail} with
\[
 \begin{gathered}
 p_2=.84790,\quad g_0=\widehat w-(C-I_R+10\varepsilon)/.367,\quad
 k=\begin{cases}30,&r<.0095,\\34,&r\ge.0095,\end{cases}\\
 U_1=.896d_R,\qquad U_2=p_2d_R,\qquad \delta_R=.060d_R+\eta/2.
 \end{gathered}
\]
Here $g_0>.002$, $n<.896$, $n-Z_*<.060$,
$d_R\le.002735<.002894$, and $.4999995-.002894>.497$.
Restore only the primes omitted at the current sixth root in
the count estimate, keeping all fixed omissions and symbol zeros.

For $d>d_T$ put $\gamma_1=\widehat G-dB'$,
$c_*=(\gamma_1+\eta)/(2d)$ and $c=x\lfloor c_*/x\rfloor$.
The following bounds hold throughout the return.
\[
 \begin{aligned}
 2d_T(w_l-r-v_k-2\varepsilon)&>\Lambda_R,\\
 2d_T\{s_J/2-w_h-2r-4(C-I_R)-12\varepsilon-6\eta\}&>3\Lambda_R .
 \end{aligned}
\]
Since $w\le w_h-r$ after projection,
$T\ge s_l/2-w_h-2r\ge.04936$. Using
$S-4G\ge s_J-6r-4(C-I_R)$, $G\ge-3x$,
$\gamma_1\le G$ and $3v\le C-I_R+5x$, we find
\[
 c_*<w_l-r-v-2\varepsilon,\qquad
 3c_*<\min(T,T-2\gamma_1-6v-6\eta).
\]
In particular $x\le c$, $4dc>2\gamma_1+13\varepsilon$.
Write $\nu=Q-w+\omega$ for the length outside $p'$.
When $\nu\ge c$, Lemma~\ref{qr21:Fpartial} gives $g>S/2-3c$,
since $H-6v-2Q>.92-2(.151)>4c$.
When $\nu<c$ use the proof of Lemma~\ref{qr21:Fcomplement}
with $\sigma=0$. Since $w>.0227$ and $K_1=\varepsilon$,
we have $9K_1<2w$ and $w-v-K_1>3\varepsilon$. Also
\[
 T>5\gamma_1,\qquad
 2T/3-10\gamma_1/3+6v-4\eta<.96T
\]
by $3v-5\varepsilon\le\gamma_1\le C$. As in the proof of
\eqref{qr21:Fearlybound}, the complementary case is impossible,
since for $a=d_R,f_R$ the concave quadratic satisfies
\[
 (1-2a)(s_*-6w_h-12C+12I_R)
 +24a(w_h-r-2\varepsilon-1.862a)>2100\varepsilon .
\]
Thus \eqref{qr21:Fearlybound} gives
\[
 Q\ge Q_s=s_*-6r+6C+.000015-3\sigma(r)-2d\bar n_R-3\Lambda_R/d .
\]

\textit{Two retained squares.}
Suppose $d_R<d\le d_T$, so $r\in\mathcal J$. Write
$h_r=r-.0074$, $t_d=d-d_R$, $N_1=.84$,
$d_+=.00727$ and $D_+=.00633$. On this class put
\begin{equation}\label{tr:Fprescribe}
 \begin{aligned}
 b&=.01284+1.7\min(h_r,0)-1.4\max(h_r,0)-3t_d,\\
 c_f&=.01795-.90\min(h_r,0)-1.32\max(h_r,0)-.4t_d,\\
 d_-&=\frac{c_f-\varepsilon-2(C-I_R+5\varepsilon)/.724
                   -1.812d-4d_+b-.000030}{4N_1}.
 \end{aligned}
\end{equation}
Choose $c=x\lfloor c_f/x\rfloor$ and set
\[
 v_m=(C-I_R+5\varepsilon)/3,\qquad
 E_m=3v_m/.367,\qquad \rho_R=(C-I_R+3\varepsilon)/.961 .
\]
These data are fixed before selection of any new common test.
The calculations below give
\[
 \begin{gathered}
 .008<b<.01304,\quad .00253<d_-<d_+,\quad .0015<d<d_+,\quad
 .0135<c_f-\varepsilon\le c\le c_f<.02010,\\
 \bar n_R<.906,\qquad
 2dc_f>\Lambda_R-(d_+-d)b,\quad v_m<.000081,\quad E_m<.00066,\\
 3v-5x\le\gamma_1=\widehat G-dB'\le C-I_R\le C-I_R(.0052)<.0004.
 \end{gathered}
\]
As $Q\ge2(w-L-v-nd)$, $\nu=Q-w+\omega$ and $Y=w-\omega-c$,
\[
 \begin{aligned}
 \nu&\ge\widehat w-(C-I_R+5\varepsilon)/.362-1.812d>.02053,\\
 \nu-Y&\ge c-2(L+v)-2nd\ge4(d_-N_1+d_+b)+.000030 .
 \end{aligned}
\]
Let $H_1=H-6v-6c$, $S_1=H_1-D$, $T_1=S_1/2-Y$.
Since $\lambda\le\rho_R$ by $G\ge-3x$ and $1-2d_*>.961$, we have
$S\ge s_*-4\rho_R-6r$. In particular
\begin{equation}\label{tr:Ffirst}
 \begin{aligned}
 .0095&<\widehat w-E_m-v_m-c_f\le Y\le w_h-r-c_f+\varepsilon<.0138,\\
 H_1-2Y&\le H-2\widehat w+2E_m-4(c_f-\varepsilon)<N_1,\\
 S_1&\le s_h-6r-6(c_f-\varepsilon)<.091,\\
 S_1-6Y&\ge s_l-6w_h-6v_m>.002,\\
 T_1&\ge T_{10}:=s_*/2-2\rho_R-w_h-2r-2c_f-3v_m-2\varepsilon>.0239 .
 \end{aligned}
\end{equation}

Suppose
\begin{equation}\label{tr:Fsmall}
 g\le S/2-3c-(.5+d_+)b .
\end{equation}
Use the proof of Lemma~\ref{qr21:Fkeep}. Prescribe the
factorization $p'f_1=p_1ef_1$ on the actual support before
enlargement, with $e$ the first $c/x$ surviving single primes in
the prescribed order. This is possible since $Y>.0095$.
The choice of $b_6$ and unit sector subtracts at most $v$ from
the lower exponent. Keep all previous omissions and the omission
at $b_6$. Discard prime sums of total length
\[
 t=x\left\lfloor\frac{B'+2c+3v-\omega-b}{x}\right\rfloor,\qquad
 \widetilde b=B'+2c+3v-\omega-t\in[b,b+x).
\]
We have $0<t<z$ since $2c>b+x$, $2c+3v-b<T$, and
$H-6v-2Q>4c$. The lower exponent is
\[
 \mathcal B=H-w-c-v-\gamma_1+2dc+(.5-d)(\widetilde b-3v+\omega).
\]
In the second zero frequency keep the original outer support.
The differences at the two zero frequencies are positive, since
$\nu>c+\gamma_1$, $\omega\le v$, $b>3v$ and
$2dc\ge\gamma_1+\eta-(d_+-d)b-2dx$. Indeed
\[
 \begin{aligned}
 \mathcal B-(H-6v-Q)
  &=\nu-\omega-c+5v-\gamma_1+2dc+(.5-d)(\widetilde b-3v+\omega)>0,\\
 \mathcal B-(D+z-t+4c+g)
  &\ge S/2-3c-g-(.5+d_+)b+\eta-2x>0 .
 \end{aligned}
\]

Separate into positive sums before absorbing $f_1^2$. On the
image retain the condition
\[
 f_1^2\mid u,\qquad (f_1,p_1)=1,\qquad q_{f_1}=U^{\nu+o(1)},
 \qquad f_1\ \text{squarefree}
\]
for some $f_1$. The decompositions at each product can be ordered
independently of the free variable, at divisor multiplicity.
Multiplication by $f_1^2$ also has divisor multiplicity.
This keeps the common tests and the fixed omissions.
After subtraction of $4c$ the lower exponent is
$H_1-Y+\widetilde b/2-G_1$, with
\[
 \begin{aligned}
 G_1&=\gamma_1-2dc+d\widetilde b-3.5v+\omega/2-d(3v-\omega)\\
    &\le d_+b-\eta+3x<.000095 .
 \end{aligned}
\]
Keep $D$ as an upper length. For a shortening $\Delta\ge0$
from prime length $T_1+\widetilde b$ write $B_1=\widetilde b-\Delta$,
$G'_1=G_1-\Delta/2$. Exceptional pairs have exponent at most
$.96H_1<H_1-Y$ since $D+T_1+\widetilde b<H_1$, $H_1>.75$.
By \eqref{VC:n20f:parts}--\eqref{VC:n20f:back} the upper exponent
is $H_1-Y+(B_1)_+/2+3x$. Thus
\[
 B_1\ge\widetilde b-2G_1-6x>.0078,\qquad -3x\le G'_1\le G_1 .
\]

Take a contributing class on this image, retaining all its
representatives after projection. Denote its data by primes.
Only in the upper estimates for the positive sum use $L=0$.
By \eqref{VC:n20f:basic}
\[
 3.5v'\le Y/2+G'_1+2x\quad\text{or}\quad
 5v'\le Y-B_1/2+G'_1+2x .
\]
Thus $v'<.0023$, $Y-v'>.004$, $S_1-6v'>.03$,
$S_1/6>Y/2+G'_1$. Also $S_1-6v'<.30(H_1-6v')$.
By \eqref{VC:n20f:loss} and $0\le d'\le.5$,
\[
 \begin{gathered}
 3v'+d'B_1\le G'_1+5x,\qquad d'<d_+,\quad v'<.000032,\\
 3v'-5x\le\gamma':=G'_1-d'B_1\le(d_+-d')b-\eta+3x .
 \end{gathered}
\]
Here the term due to shortening is $-(.5-d')\Delta\le0$.
Take $n_1=H_1-2Y$ in \eqref{VC:n20f:choice}. Indeed
$D<n_1<H_1-v'$, $T_1-B_1>x$ and
\[
 (S_1-6Y)/4-G'_1-d'(T_1-B_1)>
 .0005-.000095-.00727(.0455)>\eta/2 .
\]
Put $Z_*=D+T_1+B_1$ in \eqref{VC:n20f:choice}, decreasing
$J_*$ from $H_1/2+S_1/4-Y/2-G'_1-v'$ by the excess of the
preceding left side over $\eta/2$. Round at $n'=D+x\lfloor(n_1-D)/x\rfloor$
and append $(n'-D-T_1-B_1)/x$ copies. For ordinary length
$D'\le D$ the actual total length is $D'+n'-D\le n'$,
and the upper estimates are nondecreasing in this length.
Only for the estimate of $g'$ restore the primes omitted at
$b'_6$, keeping the omissions at $b_6$ and every fixed omission.
As $(f_1p_1)^2\mid up_1^2$, removal of the sixth root and
\eqref{VC:n20f:op}--\eqref{VC:n20f:upper} give
\begin{equation}\label{tr:Fimage}
 \begin{aligned}
 Y+\nu-v'&\le Q'\le
 \max\{2Y+4G'_1+4n_1d'-14v'+8x,\ 2Y-6v'-2B_1\}<.053,\\
 g'&\le Q'/2+n_1d'\le Y+2d_+b+3N_1d'+4x .
 \end{aligned}
\end{equation}
The lower bound on $\nu-Y$ excludes the second alternative
and forces $d'>d_-$.

\textit{The second square.}
On the class just chosen put
\[
 \begin{gathered}
 C_2=\max\left\{.0004,\frac{(d_+-d')b+10^{-7}}{2D_+}\right\},
 \qquad c_2=x\lfloor C_2/x\rfloor,\qquad b_2=2c_2,\\
 .00039<c_2\le C_2\le c_{2m}:=\frac{(d_+-d_-)b+10^{-7}}{2D_+}<.0039 .
 \end{gathered}
\]
Here $c_{2m}>.0004$. Write $\omega'=\log_U q_{(p_1,b'_6)}$.
The length outside $p_1/(p_1,b'_6)$ is
$\nu'=Q'-Y+\omega'\ge\nu-v'>.02053-.000032$.
The single primes have available length $Y-v'-\varepsilon>.0039$.
We have $b_2>3v'$ and
\[
 \begin{aligned}
 2D_+c_2&\ge(d_+-d')b+10^{-7}-2D_+x\ge\gamma'+\eta,\\
 2d'c_2&\ge\gamma'+\eta-(D_+-d')b_2 .
 \end{aligned}
\]
The second inequality is valid for either sign of $D_+-d'$.

Assume
\begin{equation}\label{tr:Fsecond}
 g'\le S_1/2-(4+2D_+)c_2=S_1/2-3c_2-(.5+D_+)b_2 .
\end{equation}
Apply the preceding transformation with
$(H_1,S_1,Y,v',Q',B_1,\omega',d',\gamma',c_2,b_2,D_+)$
in place of $(H,S,w,v,Q,B',\omega,d,\gamma_1,c,b,d_+)$.
Prescribe the factorization anew on the actual support, keeping
all previous omissions and the one at $b'_6$. Now
\[
 t_2=x\lfloor(B_1+3v'-\omega')/x\rfloor,\qquad
 \widetilde b_2=B_1+2c_2+3v'-\omega'-t_2\in[b_2,b_2+x).
\]
We have $0<t_2<T_1+B_1$ since $B_1>.0078$, $3v'<T_1$,
and $H_1-6v'-2Q'>4c_2$.
The first zero frequency is excluded by $\nu'>c_2+.000095$
and the second by \eqref{tr:Fsecond}, with difference
at least $\eta-2x$. After separation retain the new outside
radical of length $\nu'$ as a square divisor coprime to the
new auxiliary ideal. At this point we may drop the previous
existence condition. The same divisor bound applies.

Write
\[
 H_2=H_1-6v'-6c_2,\quad S_2=H_2-D,\quad
 Y_2=Y-\omega'-c_2,\quad T_2=S_2/2-Y_2 .
\]
Thus
\[
 \begin{gathered}
 .00556<Y_2<.0138,\qquad S_2<.091,\qquad
 S_2-6Y_2=S_1-6Y-6(v'-\omega')>.0018,\\
 T_2\ge T_{10}-2c_2-3v'>.0239-2c_2-.000096>.016,\qquad
 n_2=H_2-2Y_2\le n_1<N_1 .
 \end{gathered}
\]
The new deficit is
\[
 G_2=\gamma'-2d'c_2+d'\widetilde b_2-3.5v'+\omega'/2-d'(3v'-\omega')
 \le D_+b_2-\eta+3x<.000050 .
\]
Again $H_2>.75$ and $D+T_2+\widetilde b_2<H_2$. Removing
exceptional pairs and allowing shortening $\Delta_2\ge0$ gives
\[
 B_2=\widetilde b_2-\Delta_2\ge\widetilde b_2-2G_2-6x>.00067,
 \qquad -3x\le G'_2=G_2-\Delta_2/2\le G_2 .
\]
The same count alternatives on the second image give
$v''<Y_2/5+.000011$, since $.2Y_2>G'_2+2x$ and
$5(.000011)>G'_2+2x$. Consequently $Y_2-v''>.004$,
$S_2/6>Y_2/2+G'_2$ and
\[
 .03<2(.016)+.8(.00556)-.000066<S_2-6v''<.30(H_2-6v'').
\]
By \eqref{VC:n20f:loss}
\[
 \begin{gathered}
 3v''+d''B_2\le G'_2+5x,\qquad d''<D_+,\quad v''<.000017,\\
 3v''-5x\le\gamma'':=G'_2-d''B_2\le(D_+-d'')b_2-\eta+3x .
 \end{gathered}
\]
Repeat the choice, rounding and count with $n_2$, restoring
only the primes omitted at $b''_6$ for the count, since $D<n_2<H_2-v''$,
$T_2-B_2>x$ and
\[
 (S_2-6Y_2)/4-G'_2-d''(T_2-B_2)>
 .00045-.000050-.00633(.0455)>\eta/2 .
\]
The analogue of \eqref{tr:Fimage} now reads
\[
 \begin{aligned}
 Y_2+\nu'-v''&\le Q''\le
 \max\{2Y_2+4G'_2+4n_2d''-14v''+8x,\ 2Y_2-6v''-2B_2\}<.053,\\
 g''&\le Q''/2+n_2d''\le Y_2+2D_+b_2+3N_1d''+4x .
 \end{aligned}
\]
Keep the value of $d_-$ from \eqref{tr:Fprescribe} and put
$D_-(q)=d_-+.297q+.000006$. Then
\[
 \begin{aligned}
 \nu'-Y_2&\ge \nu-Y+c_2-v'
 \ge4(d_-N_1+d_+b)+c_2-.000002\\
 &>4(D_-(c_2)N_1+2D_+c_2)+20\varepsilon ,
 \end{aligned}
\]
because $4N_1(.297)<1$ and
$4(.008d_+-2D_+(.0039))>4N_1(.000006)+.000002+20\varepsilon$.
Hence $D_-(c_2)<d''<D_+$.

\textit{The third prescribed product.}
On this class choose
\[
 x\le c_3=x\left\lfloor\frac{\gamma''+\eta}{2d''x}\right\rfloor
 \le (D_+/d''-1)c_2+3\varepsilon/(2d'')<.0028 .
\]
The lower bound uses $\gamma''\ge-5x$. For the upper bound and
the ensuing convexity argument we verify, for $0\le q\le c_{2m}$
and $a=D_-(q),D_+$,
\begin{equation}\label{tr:Fthird}
 \begin{aligned}
 D_+&>D_-(q),\\
 .0028D_-(q)&>(D_+-D_-(q))q+3\varepsilon/2,\\
 a(T_{10}-2q-.000096-4D_+q-4\varepsilon)
 &>3\{a^2N_1+(D_+-a)q+3\varepsilon/2\}.
 \end{aligned}
\end{equation}
Both $Y_2-v''-\varepsilon$ and $\nu'-v''$ exceed $.0028$.
We have $4d''c_3>2\gamma''+13\varepsilon$ and
\[
 \begin{gathered}
 H_2-6v''-2Q''>4c_3,\qquad S_2-6Y_2>6v''+2x,\\
 c_3<.35T_2,\qquad 2c_3+2v''+10\varepsilon<.96T_2,\qquad
 T_2-2c_3-3v''>3\varepsilon .
 \end{gathered}
\]
These inequalities replace the use of $T>.04$ in the proof of
Lemma~\ref{qr21:Fpartial}. Retaining the omissions at all sixth
roots, we get
\[
 g''>S_2/2-3c_3,\qquad
 T_2<4D_+c_2+4x+
 3\{N_1d''+(D_+/d''-1)c_2+3\varepsilon/(2d'')\}.
\]
The right side is convex in $d''>0$. At both endpoints
$D_-(c_2),D_+$ it is less than $T_{10}-2c_2-.000096$
by \eqref{tr:Fthird}. This contradicts the lower bound on $T_2$,
and excludes \eqref{tr:Fsecond}.

Combining $g'>S_1/2-(4+2D_+)c_2$ with \eqref{tr:Fimage} yields
\[
 T_1<2d_+b+4x+3N_1d'+(4+2D_+)C_2 .
\]
For fixed $r,d$ the right side is a maximum of two affine
functions of $d'$. For both $a=d_-,d_+$ and each
$A\in\{.0004,((d_+-a)b+10^{-7})/(2D_+)\}$ we have
\[
 T_{10}-2d_+b-4\varepsilon-3N_1a-(4+2D_+)A>.000208 .
\]
This contradicts \eqref{tr:Ffirst} and excludes \eqref{tr:Fsmall}.
Consequently
\begin{equation}\label{tr:Fres}
 Q\ge2(g-nd)>s_*-6r-4\rho_R-6c_f-(1+2d_+)b-2d\bar n_R .
\end{equation}
The four comparisons \eqref{VC:n20f:gaps} give a contradiction
with this lower bound, as in the previous cases with $Q_s,Q_d$.

\textit{Rational verification and conclusion.}
Use the normalized Bernstein coefficients of
Section~\ref{pnew:ordinary} after clearing the positive
denominators as in Section~\ref{qr21:Farithmetic}.
Integrate $f(2+\beta')$ piecewise with the new joins.
For the linear trial on $[.0268,.03316]$ retain the auxiliary
numerical tests of Section~\ref{nq:ordinary}, using only $.04c'$
in the proof. Test $F_a(d_0)$ and $C_0(a)$ also on all 80
closed intervals. On the positive range put $d=uf(a)$ and split
at $.01704,.0266,a_1,.0352,a_t,.036,a_+$.
Use the endpoints of $[0,.00194]$, $[0,.01550]$, $[0,.00130]$
for $\rho,k,v$ in the preliminary estimates. For \eqref{qr21:Fqa}
use $k'=0,.01550$ and $C_f=0,\min(a-a_F,.00774)$.
The small-$G_0$ test is unchanged. For $d=ud_c$ and the divided
difference divide each interval with successive endpoints
$.03060,a_1,.0352,a_t,.036,a_+$ into eight equal parts.
For $\mathcal L(a,d_a)$ replace just the last eight parts by
$[.036,a_b]$. For $\mathcal L_2$ at $z=d_c,d_a$ put
$L_z=1-2z$ and test the three expressions
\[
 L_z\{\mathcal L_1(a,z)-2000\varepsilon\}+12zX,\qquad
 X\in\{.0043L_z,L_z S_b/3,L_z a-2z(N_0-2zV)\}.
\]
For the divided difference multiply by $(1-2d)(1-2d_c)$.

On the same eighths test $B_i(J_*)<.80$ with $W_*$ and
$\Psi_a(d;X)>.70m$ with $X=W_*+.0012$ for $d=ud_c$,
$0\le u\le1$. Test the second lower bound of \eqref{tr:Fpair}
on all these intervals for the same $d$. For the first use
$d=ud_c$ if the right endpoint is at most $.034$, and
$d=.0097u$ otherwise. For the third take all intervals with
right endpoint greater than $.034$ and $d=ud_c$. Use $k=0,.01550$
and check the constant and three coefficients in $v,h,\rho$
as in Section~\ref{qr21:Farithmetic}.

The return uses the successive endpoints
\[
 \begin{gathered}
 0,\ .004,\ .00520,\ .00585,\ .0061,\ .0065,\ .00655,\ .0066,\ .007,\\
 .0074,\ .0078,\ .0082,\ .0087,\ .009,\ .0095,\ .01,\ .01034,\ .01268 .
 \end{gathered}
\]
On each closed interval use its interior formulas. Test
$0<d_R\le d_T<f_R$, with $d_R<d_T$ on $\mathcal J$, and
the two bounds involving $2d_T$. Use $d=uf_R$ for preliminary
and upper estimates, $d=ud_R$ for $Q_d$ when $r<.0074$,
$d=d_T+u(f_R-d_T)$ for $Q_s$ and $d=d_R+u(d_T-d_R)$ on
$\mathcal J$ for \eqref{tr:Fprescribe}. Take the endpoints and
the triangle of Section~\ref{pnew:ordinary} with the new bounds on
$E,L,k_R,v$. For $Q_s$ multiply the differences by $d$.
In \eqref{tr:Fthird} each difference $P(q)$ is quadratic or
linear in $q$. Before taking the coefficients in $r,d$ as above,
test the three expressions
\[
 P(0),\qquad
 2P(c_{2m}/2)-\tfrac12\{P(0)+P(c_{2m})\},\qquad P(c_{2m}).
\]
These are the Bernstein coefficients of degree two on
$[0,c_{2m}]$. For the preceding affine comparison substitute
the two values of $A$ at $d_-,d_+$ before expansion.
Strict lower bounds for the cleared differences are
\[
 \begin{array}{lr}
 \text{Comparisons with }Q_a,Q_b,Q_c,Q_e,\ Q_d+.00040&.000243\\
 (1-2f)A_a(f)&5.38\cdot10^{-8}\\
 (1-2f)F_a(f)\text{ on the small-$G_0$ interval}&.000300\\
 \mathcal L_2\text{ and the divided difference}&.0000155\\
 \text{First and third cases of }\eqref{tr:Fpair}&.000259,\ .0000494\\
 \text{Return, upper estimates}&.00729\\
 \text{Return, }Q_d&.000210\\
 dP(Q_s)&.0000120\\
 \text{Return, }\eqref{tr:Fres}&.00131\\
 \text{Incidence inequalities}&.000146\\
 \eqref{tr:Fthird}\text{ at the three coefficients}&.00000129
 \end{array}
\]
After cancelling $r$ we obtain $2I_R(r)/r>p_R-q_Rr$ with
continuous extension at zero. Finally
\[
 I_R(.01268)=\frac{12530370069600822403}{29296875000000000000000}
       >C+.00000570+10\varepsilon .
\]
Thus $-3x\le G^\dagger\le C-I_R(.01268)+(2+p_R)xf_R(0)<-3x$
on the last return. This contradiction proves the estimate.
The choices of $c,b,d_-$ use only the original class, that of
$c_2$ uses the first image and that of $c_3$ the second image.
Each precedes the next common test and summation. The number
of additional choices is bounded at fixed $x$, so the uniformity
argument of Section~\ref{st:ordinary} applies.
\end{proof}

\subsection{An interval of inverse estimates}\label{tr:inverse}
In this subsection we extend the return in Section~\ref{st:inverse}
to smaller values of $w$. For the exclusion of large sixth roots
we use the current upper bound for $\mathcal G$ at each step.
One choice of the polynomial and the eight cases below will suffice
for a full interval of values of $\Gamma_I$.

\begin{lemma}[An interval of inverse moment estimates]\leavevmode\label{tr:I}
\resultmark{Lemma}{An interval of inverse moment estimates}
Assume the results listed in~\ref{hyp:v4}. Use the field
$\mathbb K\supset\mu_{12}$, characters, sums and tests of
Lemma~\ref{qr21:I}. Fix
\begin{equation}\label{tr:Irange}
 \begin{gathered}
 Q_- = .00164750\le Q\le .00165420=Q_+,\qquad \Gamma_I=Q,\\
 \Xi_I(Q)=.232837665-.7365(Q-.001652345),\qquad
 a_I=K=.009,\qquad \epsilon_I=10^{-8}.
 \end{gathered}
\end{equation}
For
\[
 \begin{gathered}
 s\ge .213,\qquad .001\le\gamma\le Q,\qquad s+4\gamma\le\Xi_I(Q),\\
 D_0=1-s,\qquad G_0=s/4-11/204+\gamma,\qquad
 z_c=3s/2-2G_0-\epsilon_I ,
 \end{gathered}
\]
take $0<x\le X=10^{-10}$ and multiples $z_0,a_0$ of $x$ with
$|z_0-z_c|\le2x$ and $0\le a_0\le K$. Put $z_{\rm in}=z_0-2a_0=n_0x$.
Then \eqref{qr21:Igoal} holds with the uniformity of Lemma~\ref{st:I}
for each fixed $Q$. In particular we may take
\[
 Q=.00165341197509,\qquad \Xi_I(Q)=.232836879172846215 .
\]
\end{lemma}

\begin{proof}
We give the changes in the proof of Lemma~\ref{st:I}.
Write $\Gamma=\Gamma_I$, $\Xi=\Xi_I(\Gamma)$, reserving $Q$
in the moment calculations for the local length of
Section~\ref{qr21:inverse}. Put
\[
 \begin{aligned}
 s_b&=\Xi-4\Gamma,&s_{\max}&=\Xi-.004,&\tau&=.16666666,\\
 a_*&=\tau s,& A_*&=.03815,&N_0&=.9331688,\\
 b_*&=s-2G_0-.000000011-2a_*,&&&\delta&=.0582531 .
 \end{aligned}
\]

\paragraph{Initial and forward estimates.}
In \eqref{qr21:Ivertices} use $z_0=z_c\pm2X$ at
\[
 (.213,.001),\quad (.213,\Gamma),\quad (s_b,\Gamma),\quad
 (s_{\max},.001)
\]
for $\Gamma=Q_-,Q_+$. The comparisons are affine, including
the dependence of each vertex on $\Gamma$. We obtain
\[
 \begin{gathered}
 .03549<a_*<A_*,\quad G_0<.004293,\quad .14002<b_*<.1455,\quad
 a_*-2G_0-7X>.02912,\\
 s/4-a_*/2-G_0>.03340,\quad 7s/12-a_*/2-2G_0>.10452+3X,
 \end{gathered}
\]
and, in the order of \eqref{st:Ivertices},
\[
 \begin{array}{l|r}
 \text{Expression}&\text{Strict lower bound}\\ \hline
 b_*-2G_0-.13365&1.29\cdot10^{-5}\\
 z_0-3a_*-2G_0-6X-.20905&1.94\cdot10^{-5}\\
 N_0-.892156873-2\gamma-a_*&2.78\cdot10^{-7}\\
 D_0+z_0-3a_*-.991422&5.14\cdot10^{-7}\\
 (z_0-s/2-2G_0)/2-K&.09553\\
 3s/4-z_0/2-G_0&4.8\cdot10^{-9}.
 \end{array}
\]
In particular $z_0-3K>.29053$, so \eqref{v4tra:for} applies
for $a_0>0$ with the same exclusion of the two origins.
Also $(a_*^2-K^2)/(2N_0)>.000593$ at $s=.213$ and hence throughout.

In \eqref{qr21:Ipoly} use the present $N_0,\delta$ and take
\[
 \begin{gathered}
 Q_0(u)=.5583118-.47785u-1.69563u^2+3.932u^3,\qquad
 p(u;v)=u\{Q_0(u)+(v-v_0)Q_1(u)\},\\
 u_b=.00901,\qquad a_b=.03747,\qquad P_0(u)=p(u;A_*).
 \end{gathered}
\]
Keep $v_0,Q_1$ and the formula for $I(u)$ in Section~\ref{st:inverse}.
On $[.03549,A_*]\times[0,A_*]$ in $v,u$ the coefficient test
following \eqref{qr21:Ipbound} gives
\[
 .536<p/u<.559,\qquad .513<\partial_u p<.559,\qquad .623<Q_1<.680.
\]
Use bidegrees $(1,3),(1,3),(0,3)$, respectively. In bidegree
$(4,12)$ all coefficients of the polynomial quotient
\[
 \{u/2+\mathcal D(u,p(u;v),I(u))-N(u)p(u;v)\}/u
\]
exceed $2.22\cdot10^{-7}$, with $a_*=v$. Also $P_0(a_b)<.0202$
and
\[
 4\int_K^{a_b+X}P_0(u)\{1-2P_0(u)+4P_0(u)^2\}\,du<.00140230 .
\]
Thus \eqref{qr21:IchooseY} on $K\le a_i<a_b$, with $Y_i=2x$
elsewhere, gives \eqref{qr21:Iextra} and \eqref{qr21:Imaintain}.

In \eqref{qr21:Iforwardcut} we have $z>.20905-5r$ and
\[
 .20905-5(.00860)-9(.01038)-3X>.07262 .
\]
For the mixed product use $n'$ of Section~\ref{st:inverse}
with the present $N_0,\delta$. Indeed
\[
 \begin{gathered}
 N_0+\delta=.9914219<.991422<D_0+z_0-3a_*,\\
 D_0+z_0-3a-\nu>.991422-6r+3t,\qquad
 \frac{3(.004293+3X)+.02036(\delta+4A_*+.00141)}{1-2\cdot.02036}<.02 .
 \end{gathered}
\]
With $N_1$ as there we have $N_1+2q-x<n'\le H$.
The mixed comparison \eqref{qr21:Imixed} gives
$2.5q\le H/2-J_a+r\le.5$, whence $N_1-10^{-8}>.4177$.
Take the pure power of length $n\in x\mathbb Z\cap(N_1-10^{-8},N_1)$.
The common strict difference in the two comparisons remains
$13/102000000000$.
For $D>M$ take in the nine intervals of \eqref{qr21:Istrips}
\[
 C_1=.10452-2r_1,\quad Z=.20905-5r_1,\quad N=N_0-5r_0,\quad
 E_0=C_1+(Z-N)d_\circ .
\]
The differences $.96E_0-A_*/2-.004293-N'd_\circ$ exceed
$.03362,.03426$ for $N'=N_0,N$, respectively. This gives the
first shift \eqref{qr21:Ifirstshift}. For $g_0=0$ the $18$ pieces
of \eqref{qr21:Ipiece} give differences greater than $.04333$
in the last comparison of \eqref{qr21:Iends} at the endpoints
and greater than $.04657$ in \eqref{qr21:Iinteger} after division
by $A_m+B_m$ at the $114$ integers. The remaining order tests
are included below. Hence Lemma~\ref{qr21:Iorder}, with the
bounds on $g,t_1,k$ specified below, excludes $D>M$.

For $D\le M$ both
\[
 \tfrac78(.04874)-A_*/2-.004293-.02036N_0-2X,\qquad
 \tfrac78(.026624)-.004293-.02036N_0-2X
\]
exceed $3.68\cdot10^{-6}$ and
$\tfrac87\{.5+5(.02036)+.55(N_0-5\cdot.00860)\}>1.24$.
Thus \eqref{qr21:Ishort} gives $Q+4v<.04874$ and
$c+3v\le.026624-1.24r-3w/7$ as before. This proves
\eqref{qr21:Ifrontbounds} with the same block comparisons.

\paragraph{The accumulated deficit.}
Use Lemma~\ref{qr21:Iaccumulate} as in Section~\ref{st:inverse}.
The complete sum preceding \eqref{qr21:Icoarse} starts at
$a_0\le K$ and
\[
 \frac{u_b^2-K^2}{2N_0}-.56A_*X-2(.00021)^2>8.29\cdot10^{-9}.
\]
In the weighted sum the first grid point at or above $K$, if
present, lies in $[K,K+x)$. As before, the missing interval
contributes at most $.05X$. In \eqref{qr21:Ilocal}, with $n=N_0-A_*$,
\[
 R_1<.008327,\qquad R_2<.044471,\qquad
 (1+.086R_2)/(n-R_1)<1.133 .
\]
For $p_{\rm end}(v)=p(v;v)$ the degree four test gives
$.541<p_{\rm end}'<.542$ on $[.03549,A_*]$ and
\[
 p_{\rm end}(.03774)<.02036,\qquad
 .041059<P_1=2p_{\rm end}(A_*)<.041061.
\]
In particular $P_1+.000070<.0416$, so the same triangle
estimate applies. Put
\[
 \begin{gathered}
 s_e=.2262655,\quad v_1=\tau s_e,\quad \xi=\tau(s_e-s)_+,\quad
 d_b=.02029,\\
 I_*(v)=2\int_K^v p(u;v)\,du-.00077(v-.03774)_+-.0004|v_1-v|,
 \qquad I_*=I_*(a_*) .
 \end{gathered}
\]
Termwise integration gives
\[
 I_*(v_1)>.00073032756,\qquad
 2\int_K^{a_b}\omega(p(u;v_1))p(u;v_1)\,du>.00000861790 .
\]
Since $|(y\omega(y))'|<.043$ on $[0,.0202]$ and
$\partial_vp\le.72A_*$, the term $.0004|v_1-v|$ covers the
same displacement as in \eqref{st:Iintegral}. We obtain
\[
 \mathcal I+d_b\mathcal L\ge
 I_*+.00000861790-.0416(r+t)-.071(L+e)-.2X .
\]
We have $0<I_*'(v)<.043$ on the smooth pieces, whence
$I_*\ge.00073032756-.043\xi$.

In \eqref{nq:Itangent} use
\[
 \begin{gathered}
 \iota=.0014778908<2(.00073032756+.00000861790-.2X),
 \qquad B_\delta=\delta+\iota,\\
 N_0+\delta-\frac{B_\delta}{(1-2d_b)^2}<R_t=.92653125,\qquad
 \frac{d_b^2(1-2d_b)(.00141)^2}{2B_\delta}<7\cdot10^{-9},\\
 \frac{2B_\delta d_b^2}{(1-2d_b)^2}+7\cdot10^{-9}<c_t=.00005343591 .
 \end{gathered}
\]
Thus $R_td\ge w/2-1.004L-P_c/2-c_t-.090\cdot.02036\xi$
for $d\le d_c$.

\paragraph{The maximum on the upper boundary.}
Set
\[
 \begin{gathered}
 W=.03771091,\quad b_0=.001382891,\quad
 A_0=.0006914399,\quad C_0=.000691440,\\
 \chi_0=.00000850,\qquad \chi=\min\{\xi,\chi_0\},\qquad
 E=e+r+y+\xi,\qquad E'=E-\chi .
 \end{gathered}
\]
For each $d'\in\{(a_*/2-c_t)/R_t,.02036\}$ we claim
\begin{equation}\label{tr:Imax}
 V=G_0-I_*-.00000861790+.2X+.2911\xi-.2474\chi
       -d'(b_*-b_0-X)<A_0 .
\end{equation}
As in \eqref{st:Imax}, $V$ increases in $\gamma$.
On the upper edge $\gamma=\Gamma$ the one-sided derivatives
with respect to $s$ are bounded below by
\[
 \frac14-(.043+.292)\tau-
 \max\left\{\frac{.1455\tau+.03815(.5-2\tau)}{2R_t},
             .02036(.5-2\tau)\right\}>.1776 .
\]
On $s+4\gamma=\Xi$ we have $G_0$ constant, $I_*,b_*$ strictly
increasing, $d'>0$ nondecreasing and $.2911\xi-.2474\chi$
nonincreasing. Thus the maximum occurs at $(s_b,\Gamma)$.

At this vertex
\[
 \begin{gathered}
 .2262194987925\le s_b\le .2262512333425,\qquad
 0<\xi<\chi_0,\quad \chi=\xi,\quad a_*<.03774,\\
 I_*=2\int_K^{a_*}p(u;a_*)\,du-.0004\xi .
 \end{gathered}
\]
Since $p(u;v)$ has degree four in $u$ and degree one in $v$,
the two differences $A_0-V$ at the vertex have degree at most
six in $\Gamma$. For $j=0,\ldots,6$ put
$\Gamma_j=Q_-+j(Q_+-Q_-)/6$. Solve over the rationals
\[
 (A_0-V)(\Gamma_j)=\sum_{k=0}^6
 \binom6k(j/6)^k(1-j/6)^{6-k}B_k .
\]
These seven values determine the Bernstein coefficients on
$[Q_-,Q_+]$. For the first $d'$ the strict lower bounds for
$10^9B_k$ in increasing order of $k$ are
\[
 1.256,\quad 1.208,\quad 1.164,\quad 1.126,\quad
 1.092,\quad 1.062,\quad 1.037 .
\]
For the second $d'$ every $B_k>9.63\cdot10^{-6}$.
This proves \eqref{tr:Imax} throughout the interval.

\paragraph{The provisional cutoffs.}
We have $v_1>W$, $(v_1/2-c_t)/R_t>d_b$ and
\[
 \frac{.00141/2+.090\cdot.02036(.1455+.00141)}{R_t}<.0011 .
\]
The inequalities on $m_*=1.004(.1455-b_0+.00141)/R_t$
preceding \eqref{nq:Ibefore} hold with the same bounds.
Hence \eqref{tr:Imax} gives \eqref{nq:Ibefore}
and \eqref{nq:Istart}. For $d\le d_c$ use
\[
 \begin{aligned}
 .29(e+r+\xi)+(4/11-.0795-.121)P_c+.769L
 &\le A_0+.2474\chi_0+10.121X\\
 &=.0006935438121\\
 &<\min\{.29(.0024),.163(.00427)\}.
 \end{aligned}
\]
Thus $e+r+\xi<.0024$, $h_0\le P_c<.00427$,
$H_0\ge1-6(.0024+.00427)>.948$ and
$w_0\ge W-.0024-2(.00427)-X>.0267$. In the proof of
Lemma~\ref{qr21:Istart} the two origin differences are at least
\[
 b_0/2-C_0>0,\qquad
 2(.0267)-3(.00427)-(b_0+3(.00427)+X)/2-C_0>0 .
\]
For $d>d_c$ the original $w_0>.02912$ and $H_0>.948$ suffice.
By the shortening rule and \eqref{qr21:Ireverse},
with $\beta=3/22$ and $\eta=10^{-8}$,
\[
 \begin{gathered}
 A_0+.1636X<C_0,\qquad B-2\mathcal G\ge b_0-2C_0-.082X>\eta,\\
 \mathcal G=G+\beta h_e\le C_0-.29E'-.0426\chi-.28h,\qquad
 G\le G_0-(D_0-D)/4 .
 \end{gathered}
\]
Here $h=h_0+\sum b'$, $h_e=(h_0-t)_++\sum(b'-y)$ with
$b'=c+v$ in \eqref{qr21:Irecycle}.

\paragraph{The cutoff at smaller heights.}
In \eqref{qr21:Icutoffs} change just the two inequalities on
$H$ and $w/2$ to
\begin{equation}\label{tr:Icutoffs}
 H>.774,\qquad w/2>h+\mathcal G .
\end{equation}
Keep $C_0$ in the comparisons of the second origin and the
exceptional contribution. Initially, above $W$ and on the first
step reaching $w\le W$ we may still use $w/2>h+C_0$. Indeed
at the initial step use $w>.0267$, $h<.00427$, $H>.948$,
and subsequently, down to $w>W-x$, use $H\ge1-6(A_*+h-w)$
with $h$ unchanged. At later steps we shall verify
\eqref{tr:Icutoffs} before choosing the next case.

We justify the modified cutoffs in the order of the proof of
\eqref{qr21:Ireversecut}. With $\bar D=\max\{D,D_0-.0205\}$,
\[
 6(w-h_e)\le\bar S=H-\bar D\le(s+.0205)H<.25H,
 \qquad s\le s_{\max}\le .2288412333425<.228842 .
\]
Here $H>.774>.76$ and $1.75w>6h+5.5x$ give the height and
block conditions of Lemma~\ref{v4sqa:partial} with first block
empty. Its short
form in the proof of \eqref{qr21:Ireversecut} excludes
$z\le\bar S/2-w$ as before, since $B-2\mathcal G>\eta$.
The unchanged last comparison of \eqref{qr21:Icutoffs}
excludes the exceptional contribution. Now \eqref{v4sqa:return}
gives $G\ge-\beta h_e-(\bar D-D)/4-4x$. Together with
$G\le G_0-(D_0-D)/4$ and $.0205/4>.004293+\beta h+4X$
this gives $\bar D=D$ and $\mathcal G\ge-4x$. Consequently
\[
 S/6\ge w-h_e\ge w-h>w/2+\mathcal G\ge w/2+G .
\]
Thus \eqref{qr21:Ireversecut} holds.

Use \eqref{qr21:Iselection} with $.774<H\le1$ on the return.
Indeed for sixth roots of length $v$ the exceptional count
in \eqref{v4tra:exception} has exponent at most
$v+(H-6v)/4\le H/4$. One can first enlarge $H-6v$ by a fixed
positive $\varepsilon$ throughout, using the finite twists of
Proposition~\ref{prop:v4prelim} and the small positive heights
of Lemmas~\ref{v4shift:buffer}, \ref{v4shift:twists}
and~\ref{v4shift:products}, and then let $\varepsilon$ tend to
zero. This includes $6v=H$. The exceptional moment therefore
has exponent at most $H/4+.71(D+z)<P-G$.
Off this set remove the prime sums pointwise, retaining the
omissions at the sixth root. For $v\ge S/12$ the exponent from
\eqref{v4shift:inverse} after summing over the roots is at most
\[
 \max\{H-5v,(H+5D)/6\}+z/2
 \le H-5S/12+z/2<P-G .
\]
This proves the selection as in Section~\ref{qr21:inverse}.

Only now use $D\ge D_0-.0205$ at the selected root. Since
$v<S/12$,
\[
 \begin{gathered}
 H'=H-6v>(H+D)/2>(.774+1-.228842-.0205)/2>.76,\\
 S/2<S'=S-6v,\qquad S'/H'\le S/H<.25 .
 \end{gathered}
\]
For $Y=x\lfloor(w-v)_+/x\rfloor$ in Lemma~\ref{qr21:Iroot}
we have $S'\ge6Y$ and $S'>2x$ if $S\ge6w$.
Otherwise $v<w/2$ and $S'-2.5Y\ge1.75w-6h>2x$.
Hence \eqref{qr21:Irootbounds} continues to hold, as does the
height condition of Lemma~\ref{qr21:Icomp}.

\paragraph{Cases on the return.}
Use $\Delta=.0000008$, $l_i=W-(i+1)\Delta$ and replace
\eqref{st:Icases} by
\begin{equation}\label{tr:Icases}
 \begin{array}{c|ccccc}
 b&W_-&h_+&C&m&T_m\\\hline
 1&.03770228&.00000012&.000691440&46088&.0006914514819672\\
 2&.03770175&.00000065&.000691411&46088&.0006914269169312\\
 3&.03769920&.00000320&.000691280&46076&.0006913084723952\\
 4&.03768590&.00001650&.000690649&46038&.0006906901881640\\
 5&.03761990&.00008250&.000687358&45888&.0006876207747184\\
 6&.03730240&.00040000&.000671030&43888&.0006722306866592\\
 7&.03650240&.00120000&.000592480&40138&.0006318232153248\\
 8&.03510000&.00247000&.000394560&35013&.0005632723766256
 \end{array}
\end{equation}
The last column will be computed below. At each cutoff
\[
 h+E'\le(C_0+4X)/.28<.00247,\qquad
 w_0\ge W-E'-h-\chi_0-X>.03510 .
\]
Use the first case with $w_0\ge W_-$ and $h\le h_+$.
Stop when $w<W-m\Delta+x$. The case number is nondecreasing
and the stopping index is nonincreasing, with equality allowed
in the first transition. Carry the sums in \eqref{qr21:IchooseReturn}
through all changes of case.

For the preceding values $w_p,h_p$ of $W_-,h_+$, all seven
comparisons give
\[
 C-C_0+\min\{.2569h_p,.2474(W-w_p-X-\chi_0)\}>1.82\cdot10^{-9}.
\]
Thus the proof of \eqref{st:Ipartial} applies. Indeed the omitted
length is at most $E+t+\sum b'$, the integrand is at most
$.0408/.9592<.0426$ and the error is at most
$(.09+.16+.0426)x$, including the final interval of length
at most $x$. The term $-.0426\chi$ in \eqref{nq:Istart}
cancels the part $.0426\chi$ of $.0426E$. For $i<m$ with
$w\le W-i\Delta$, or at stopping with $i=m$, we have
\begin{equation}\label{tr:Ipartial}
 \mathcal G\le C_0-.2474E'-.2569h+.5x-T_i
      \le C+.5x-T_i\le G_i,\qquad G_i=\max\{0,C+X-T_i\}.
\end{equation}

\paragraph{The two operations.}
As in Lemma~\ref{qr21:Iinduction}, use \eqref{qr21:Istep}
above $W$. Before stopping, in $l=l_i<w\le l_i+\Delta$, take
$d_\circ=d_i^*$ and use \eqref{st:Isubst} with $H_-=.774$.
Use \eqref{qr21:Istep} if $\delta_d>d_\circ$.
Otherwise $0\le d\le\delta_d\le d_\circ$. In
\eqref{qr21:Ilengths} take
\[
 \max\{.00078,V_0+X\}<J<l .
\]
The numerical inequality $R_i/2>h_i^++G_i$ verified below, with
$R_i=l-V_0-X$ as in \eqref{qr21:Inext}, gives $G_i<l/2$.
Thus $g_0=l-G_i/.64-8X>7l/32-8X>0$ since
$l\ge W-46088\Delta=.00084051$. By \eqref{qr21:Irootbounds}
we have $v\le V_0$ and $g\ge g_0$.

Keep the two occurrences of $dB$ as in \eqref{st:IB}.
The nonnegative excess for the mixed product in
Section~\ref{st:inverse} is unchanged, since $B-2\mathcal G>\eta$,
$1.75(W-m\Delta)>6h_+$ and $S\ge6(l-h_+)>2J$.
For $n'=H-2J+\eta'$ there, $\eta<\eta'\le2\eta$, we still have
$D\le n'\le H$ and $J>v$. Thus the mixed product and pure power
give
\[
 R\ge H/2+J-v-Q/2,\qquad g\le Q/2+Nd .
\]
For $D>M$ apply \eqref{st:Icombined} and \eqref{st:Ishift}
before increasing $C_1$ by $l/12$. The two shifts at $0,w-y$ give
\[
 g\ge C_1+l/12+Z'd-(Q+v)/12 .
\]
Use the joint estimate with $N>Z'>0$ as in Section~\ref{st:inverse}.
It requires no separate lower bound $z\ge Z'$.

After increasing $C_1$, recompute $E_0$ and use
Lemma~\ref{qr21:Iorder} with $Z'$ in place of $Z$.
On the forward intervals use their original $Z$ and $C_1$.
In both applications take
\[
 \max\{g_0,C_1-u_3/6\}>.00078,\qquad t_1>.00030
\]
in \eqref{qr21:Ihyp} and \eqref{qr21:Iends}.
Indeed $g>.00078$ gives $x<10^{-6}g$, $x\lfloor g/x\rfloor>0$
and $2dg+x\le(2d_\circ+10^{-6})g$. These give
Lemma~\ref{qr21:Icommon} with the same exponent. Also $L_1\le M_0<.5$
gives
\[
 k=\max\{2,1+\lfloor L_1/t_1\rfloor\}\le1667 .
\]
With the endpoint and integer comparisons below one has
$L_1/t_1<k<V_1$, and the argument of Section~\ref{st:inverse}
excludes every term of \eqref{qr21:Iincidence}.

For $D\le M$ use the same $c_0,U_i,W_0$ as in
Section~\ref{st:inverse}. By \eqref{qr21:Ishort}, $c+3v\le c_0$.
Also $c+v>x$, since otherwise \eqref{qr21:Ishorttests} gives
\[
 w/2\le Nd+L+v+(c-y)/2\le N\delta_d+x\le Nd_\circ+X<l/2 .
\]
Thus the first comparison of \eqref{qr21:Ishorttests} gives
\eqref{qr21:Iblocks} with $\omega=h_e$, $\zeta=1$, $\alpha=11/8$.
By Lemma~\ref{qr21:Icomp}, $b'\le c+2v-y\le U_i$.
Now $B-2\mathcal G>\eta$ and \eqref{qr21:Iextrashift} justify
\eqref{qr21:Irecycle}.

For either operation at $w\le W$, take the case and interval
\emph{before} the operation. By \eqref{qr21:Istep}, \eqref{qr21:Irecycle}
and \eqref{tr:Ipartial}, even with shortening,
\[
 \mathcal G'\le\mathcal G\le G_i .
\]
In the second operation the decrease is at least
$(.5-\beta)b'$. Thus \eqref{qr21:Inext} gives
\[
 w'/2\ge R_i/2>h_i^++G_i\ge h'+\mathcal G',
 \qquad H'\ge H_i^->.774 .
\]
The other comparisons use $C_0$ as in \eqref{qr21:Icutoffs}.
This proves the induction also at a change of case and on the
last step, independently of the choice of the next interval.

\paragraph{Finite comparisons.}
Use the bisection in Section~\ref{st:inverse} with
\eqref{tr:Icases} and \eqref{tr:Ipartial}. More explicitly,
in increasing order of $b$ and then $0\le i<m$, start at
\[
 p=0,\qquad q=\min\{204000,m_{b-1,i}+1,m_{b,i-1}+1\},
\]
omitting undefined terms. At $j=\lfloor(p+q)/2\rfloor$
use $d_\circ=10^{-7}j$ in \eqref{st:Isubst}. For the order
test increase $C_1$ by $l/12$ and use $Z'$.
Require $l/2>Nd_\circ+X$ and $0<u_0<u_3$. Divide at the interior
points among $u_2,u_\Delta$ in Lemma~\ref{qr21:Iorder}, omitting
repetitions. Test at all endpoints
\[
 t_1>.00030,\qquad R_1>2\mu,\qquad
 (\lceil V_1\rceil-1)t_1>L_1 .
\]
Require \eqref{qr21:Iinteger} on each piece at all integers in
the closed image of $V_1$. Replace $p$ by $j$ on success and
$q$ by $j$ otherwise. At distance one take $m_{b,i}=p$ and set
\[
 d_i^*=10^{-7}m_{b,i},\qquad
 T_{i+1}=T_i+\Delta\,10^{-9}
 \left\lfloor10^9\frac{2d_i^*}{1-2d_i^*}\right\rfloor,\qquad T_0=0 .
\]
All selected integers are positive. The initial upper limits
therefore imply \eqref{qr21:Ivariation}, as required in
\eqref{tr:Ipartial}.

At the selected values the modified comparisons in
\eqref{qr21:Ilengths} have differences greater than
$1.89\cdot10^{-7}$. Before increasing $C_1$, check
\eqref{st:Ishift} with differences greater than $.00197,.00214$
respectively in the two shifts. Each of
\[
 4l-3h_+-2J-2G_i+\eta,\qquad 2l-3h_+-2G_i,\qquad
 l-J-G_i-(1.5-\beta)h_+
\]
exceeds $2.60\cdot10^{-8}$. In \eqref{qr21:Ishorttests} the first
difference exceeds $.00293$, $l/2-Nd_\circ-X>1.06\cdot10^{-13}$
and $N>2/3$. Both differences of \eqref{qr21:Iextrashift} exceed
$.000938$. Substitute $R_i,h_i^+,H_i^-$ in \eqref{qr21:Icutoffs}
with \eqref{tr:Icutoffs}, using $G_i$ for $\mathcal G$ in
\eqref{tr:Icutoffs} and $3X$ in the second origin comparison.
The differences exceed $.0002468$. In each case
$1.75(W-m\Delta)>6h_++5.5X$.

After increasing $C_1$ on the return, verify \eqref{qr21:Ihyp}
with the stated change. In particular
$\max\{g_0,C_1-u_3/6\}-.00078>.0000605$.
The nine forward and $349217$ return intervals give $788770$
affine pieces and $130963788$ integer comparisons.
With $Z_1=Z$ in the forward calculation and $Z_1=Z'$ on the
return the endpoint differences have strict lower bounds
\[
 \begin{array}{l|r}
 H_+/2+J-V_0-(.5+d_\circ)n_+&.00386\\
 H_-/2+J-V_0-2M_0/3-Nd_\circ-\mu&.07071\\
 n_+-(.5+\rho)Z_1&.449\\
 t_1&.000408\\
 b-2\mu&.00302\\
 (\lceil V_1\rceil-1)t_1-L_1&1.013\cdot10^{-11}.
 \end{array}
\]
The difference in \eqref{qr21:Iinteger} divided by $A_m+B_m$
exceeds $7.49\cdot10^{-9}$ at every crossing. These tests use the
common bounds above and are independent of $\Gamma$.

Finally \eqref{tr:Icases} gives $T_m-C-4.5X\ge1.10319672\cdot10^{-8}$.
At stopping \eqref{qr21:Ireversecut} and \eqref{tr:Ipartial}
would give
\[
 -4x\le\mathcal G\le C+.5x-T_m<-4x .
\]
This contradiction proves \eqref{qr21:Igoal}. For fixed $\Gamma,x$
the number of operations and the moment orders are bounded,
so the limiting argument and the uniformity assertion in
Lemma~\ref{qr21:I} apply.
\end{proof}

\subsection{The continuous comparison with a variable inverse exponent}
\label{tr:continuous}
In this subsection we let the upper bound $Q$ for the inverse
exponent vary over the interval of Lemma~\ref{tr:I}. We determine
the optimal $Q$ at the limiting lengths. In Section~\ref{tr:integer}
we shall use the rational value in \eqref{tr:parameters}.

\begin{proposition}\leavevmode\label{tr:opt}
\resultmark{Proposition}{The cubic for the continuous comparison}
Add Lemmas~\ref{tr:F} and~\ref{tr:I} to the continuous comparison
of Proposition~\ref{st:opt}, keeping the subtractions of
\eqref{tr:parameters}. The infimum of the admissible $B$ is
\[
 B_0-e_\circ=.84751295229792412804220368972086982186\ldots,
\]
where $e_\circ$ is the positive zero of the irreducible cubic
\begin{equation}\label{tr:cubic}
\begin{aligned}
 P_\circ(e)={}&1425884011972119-21922043817788452250e\\
 &-12410662969135848649375e^2-444275876089739988593750e^3 .
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
Write
\[
 \begin{gathered}
 m_F=4,\quad m_I=4.7365,\quad M_F=.231140,\qquad
 M_I=.232837665+.7365(.001652345),\\
 k_i=11/102-2a_i-\epsilon_i,\qquad i=F,I.
 \end{gathered}
\]
The inequalities $\gamma\le Q$, $s+4\gamma\le M_I-.7365Q$
give $s+m_I\gamma\le M_I$, with equality only if $\gamma=Q$.
For $K_0=Y$ use $c,d,p',Y,\rho$ of Lemma~\ref{pnew:limit}. Set
\[
 g_i=\frac{c+d(M_i+k_i)}{1+(m_i+2)d},\qquad
 f_i=M_i-m_i g_i,\qquad z_i=f_i+k_i-2g_i .
\]
Then $g_i=c+dz_i$. For $H_i=Y+11(m_i+2)e$,
\[
 p'H_i f_i=M_i p'(Y+22e)-m_i\{(55/102)eY+11ep'k_i\}.
\]
Adding with multiplicities $1,2$ after multiplication by the
other $H_j$ gives
\[
 8838671875000000000\,p'H_FH_I(f_F+2f_I-23/34-6c)=P_\circ(e).
\]
The polynomial decreases on the positive axis, and its reduction
modulo $13$ has degree three and no root. If $b_\circ$ is the
displayed truncation to $38$ decimal places, then
\[
 P_\circ(B_0-b_\circ-10^{-38})>0>P_\circ(B_0-b_\circ).
\]
On this interval for $e$, $c,d,\rho$ increase. So do the $g_i$
since $M_i+k_i>(m_i+2)c$. Thus $f_i,z_i$ decrease. Bounding
each factor by its endpoint values, with $\lambda=.55\rho$, gives
\[
\begin{gathered}
 c<.00009115,\qquad .004995<d<.004996,\qquad
 .00165341197508<g_I<.00165341197509,\\
 .001<g_i-\lambda,\quad .213<f_i<f_i+4\lambda<.23,\quad
 .30<z_i<z_i+6\lambda<.33,\qquad
 \Gamma_F-g_F>4.56\cdot10^{-7},\\
 d(1-6d)z_i-\rho-(1+6d)\lambda>
 \begin{cases}.00004820,&i=F,\\ .00005903,&i=I.\end{cases}
\end{gathered}
\]

A star denotes evaluation at $e_\circ$ and $K_0=Y$.
Fix $Q=g_I^*$, which is interior to the interval of
Lemma~\ref{tr:I}. At this $Q$ take
$\Xi_I=M_I-.7365Q$ and revert to $f_i+4g_i=\Xi_i$
on both sides, retaining $g_i=c+dz_i$ and $z_i=f_i+k_i-2g_i$.
The values at the root are unchanged. As $e$ decreases slightly,
both $g_i$ decrease strictly. Thus $g_I<Q$ and
$E=f_F+2f_I-23/34-6c>0$. Take $K_0<Y$ sufficiently close to $Y$
that these strict inequalities and the slope estimates persist.
As in \eqref{nq:interp} take $X=0$ and decrease both $S_i$ by
$h$ with $0<h<E/3$. The sum exceeds $T_*+6c(t)$, and the
inequality for each moment is strict by at least $6d^2h$.

Conversely, take $B_0-B>e_\circ$ and the equal deficits at $t=1$
of Proposition~\ref{qr21:Bopt}. The bounds above give
$35/204+3c_*<.172$ and $11-2d_*>0$, so the same expansion
of $p\Delta c,Y\Delta d$ gives \eqref{qr21:Bdirection}.
The subtraction in \eqref{qr21:Bvariation} applies for any
$0\le L\le1/4$. For our new estimates take $(A,L)=(M_i/m_i,1/m_i)$.
Then $R_0\le0$ and $z_0\ge z_i^*>.30$ even when $Q$ varies.
For the ordinary estimates in Proposition~\ref{st:opt} with
$k\ge k_F$ and $\Xi'_F\le.231100$ take
$(A,L)=(\Xi'_F/4,1/4)$. For the corresponding inverse estimates
use $(A,L)=(.0016509327,0)$ since $k\ge k_I$ and $g_I^*>.0016534$.
For the remaining estimates after \eqref{qr21:Bvariation},
use $f_I^*+4g_I^*=M_I-.7365g_I^*>.2328368$ to obtain
$z_0>.298$ and
\[
 R_0\le\begin{cases}
 -.000904/4+.005701(.004996)<0,&i=F,\\
 -.0002668/4+.00671(.004996)<0,&i=I .
 \end{cases}
\]
Thus $z_0>.02(1+6D_1)$ throughout. Also
$.21319<(4(\alpha-c_*)-2)/(1+2d_*)<.21320$.
The two short product comparisons of Proposition~\ref{qr21:Bopt}
and \eqref{qr21:Bvariation} leave
$(f_F^*+6\Delta c,f_I^*)$ outside the strict exclusions, with
weighted sum $T_*+6c$. This proves the converse.
\end{proof}

\subsection{The two integer lengths}\label{tr:integer}
In this subsection we apply Lemmas~\ref{tr:F} and~\ref{tr:I} to the
common family of Section~\ref{qr21:Btwists}. We use the construction of
Section~\ref{st:integer} with \eqref{tr:parameters}. Here the auxiliary
value $g_I$ exceeds $\Gamma_I$. We verify the upper bound for the
exponent used in the moment estimate after fixing the two integers.

Take
\[
 \begin{gathered}
 B=.8475129522978896,\qquad J=3760768035,\qquad e=2797/3300-B,\\
 Y=38/275+2e,\qquad P=p'=102/275+10e,\qquad \ell=11e/2,\\
 K_0=Y-10^{-19},\quad \kappa=K_0/J,\quad x_0=\kappa/P,\quad
 X=10^{-10},\quad b=.009165,\\
 c=55e/(102P),\quad d=2\ell/K_0,\quad
 \omega=d(1-6d),\quad \lambda=\ell/(2P).
 \end{gathered}
\]
For $i=F,I$ put
\[
 \begin{gathered}
 k_i=11/102-2a_i-\epsilon_i,\quad
 z_i=\frac{\Xi_i+k_i-6c}{1+6d},\quad
 g_i=c+dz_i,\quad f_i=\Xi_i-4g_i,\\
 E=f_F+2f_I-23/34-6c,\quad
 r=\{a_I/x_0\},\quad \phi_i=\{z_i/x_0\}.
 \end{gathered}
\]
Then $z_i=f_i+k_i-2g_i$.

\begin{lemma}\leavevmode\label{tr:digits}
\resultmark{Lemma}{The fractional parts and the inverse exponent}
The parameters satisfy \eqref{qr21:Bbox} and
\[
 \begin{gathered}
 .00291<r<.00292,\quad .84138<\phi_F<.84139,\quad
 .85046<\phi_I+2r<.85047,\\
 E+12b x_0>1.88\cdot10^{-14},\qquad
 .001<g_i-\lambda-.0092X<g_i-bx_0+10^{-16}<\Gamma_i,\\
 \omega z_i-(3+6d)\lambda>.000095,\qquad
 dz_i-(3+6d)\lambda>.000142,\qquad
 d(1-60X)(1+\phi_i)>.009171 .
 \end{gathered}
\]
\end{lemma}
\begin{proof}
Substitution gives
\[
\begin{gathered}
 .000080<2e<.000130,\quad .13826<K_0<Y,\quad
 3.6758\cdot10^{-11}<\kappa<3.679\cdot10^{-11},\\
 .004995<d<.004996,\qquad 6\lambda<.002790,\qquad
 9.0719<10^{13}b x_0<9.0720 .
\end{gathered}
\]
Multiplying $a_I,z_F,z_I$ by $JP/K_0$ gives the integer parts
\[
 \lfloor a_I/x_0\rfloor=90923425,\quad
 \lfloor z_F/x_0\rfloor=3137097344,\quad
 \lfloor z_I/x_0\rfloor=3159685342 .
\]
Subtracting gives the stated bounds on the fractional parts.
Using $(1+6d)f_i=(1+2d)\Xi_i-4(c+dk_i)$ gives
\[
 \begin{gathered}
 1.88<10^{14}(E+12b x_0)<1.89,\qquad \Gamma_F-g_F>4.56\cdot10^{-7},\\
 8.74<10^{13}(g_I-\Gamma_I)<8.75,\qquad
 \Gamma_I-(g_I-bx_0+10^{-16})>3.28\cdot10^{-14}.
 \end{gathered}
\]
The same rational substitutions give the remaining inequalities and
\[
 .213<f_i<f_i+4\lambda+.0368X<.23,\quad
 .30<z_i<z_i+6\lambda+2X<.33,\quad z_i+2a_i<.331 .
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tr:bound}]
Fix $B,J$ and the parameters of \eqref{tr:parameters} before
choosing the tests. First suppose that the field contains $\mu_{12}$
and that $\psi$ is nontrivial on the connected norm-one component.
If $\beta_\psi>B$, take the common family of
Lemmas~\ref{qr21:Bselect}--\ref{qr21:Bstarts}. Put
\[
 x=\kappa/\tau,\quad u=1-t,\quad y=u/x,\quad
 w=(\tau-P)/\kappa,\quad W=w_+,\quad D=.03W+.3028(-w)_+ .
\]
By \eqref{qr21:Bj} and Lemma~\ref{qr21:Bstarts},
\[
 \begin{gathered}
 .3679<\tau<.372632,\quad 9.8\cdot10^{-11}<x<X,\quad
 1/x=1/x_0+w,\\
 \Delta_\tau=xD,\qquad c(t)=c+2\lambda u,\qquad d_p\le d-\omega u .
 \end{gathered}
\]
For $y\le60$ the number of prime sums discarded in
Lemma~\ref{qr21:Bcount} is at most
\[
 (K_0-K)/\kappa\le 12\ell y/\tau\le720\ell/.3679<1 .
\]
Indeed, each retained sum has limiting length $\kappa$ in base $Z$.
Thus $K=K_0$ and $d_p\le d(1-u)$ as in \eqref{st:full}.

Set
\[
 q=b x_0/x=b\tau/P<.0092,\qquad
 S_i=f_i+4\lambda u+4b x_0,\qquad
 \gamma_i=g_i-\lambda u-bx_0 .
\]
By \eqref{qr21:Bcouple} and Lemma~\ref{tr:digits},
\[
 (S_F-s_F)+2(S_I-s_I)\ge E+12b x_0>1.88\cdot10^{-14}.
\]
Choose $i$ with $S_i-s_i>10^{-15}$. Then $s_i<.23$,
$s_F>.2120$, $s_I>.213$ and $S_i+4\gamma_i=\Xi_i$.
Take
\[
 \begin{gathered}
 m_F=a_F,\qquad m_I=x\lfloor a_I/x\rfloor,\qquad R_i=(a_i-m_i)/x,\\
 L=s_i+11/102-\epsilon_i-2m_i-2\gamma_i,\qquad
 z=x(\lceil L/x\rceil-2).
 \end{gathered}
\]
Since $R_F=0$, $0\le R_I<1$ and $-2x\le z-L<-x$, we have
\begin{equation}\label{tr:length}
 .297<z\le z_i+6\lambda u+(6q+2R_i-1)x<.33,\qquad 2z<1-s_i .
\end{equation}
Fix the integers $z/x$ and $m_I/x$ at the limiting lengths.
Put $\widehat\gamma_i=\gamma_i+10^{-16}$. Lemma~\ref{tr:digits}
gives
\[
 \begin{gathered}
 .001<\widehat\gamma_i\le g_i-bx_0+10^{-16}<\Gamma_i,\qquad
 s_i+4\widehat\gamma_i<S_i+4\gamma_i=\Xi_i,\\
 -2x<z-L+2\cdot10^{-16}<0 .
 \end{gathered}
\]
Use $\gamma=\widehat\gamma_i$ and $a_0=m_i$ in
Lemma~\ref{tr:F} or~\ref{tr:I}. On the ordinary side take
$z_0=z$. On the inverse side $z_0=z+2m_I$ and $a_0=m_I$ are
multiples of $x$, with $z_{\rm in}=z$. In both cases the signed
error in the prime length is $z-L+2\cdot10^{-16}$.

Keep the factors, angular weights and common omissions specified
after \eqref{qr21:Blower}. For these fixed counts the uniform estimate
at converging lengths gives \eqref{qr21:Bupper}, with $1-s_i$ in
place of $D$ there. Comparison on this family with \eqref{qr21:Blower}
and passage to the scale limit give
\[
 \widehat\gamma_i+xD\le c(t)+d_p z-\delta s_i,\qquad
 R:=\frac{\gamma_i+xD-c(t)-d_p z}{x}\le0 .
\]
We prove the opposite inequality. If $d_p\le d-Au$ with $A=\omega$
or $A=d$, substitution of \eqref{tr:length} gives
\[
 R\ge D-q+\{Az_i-(3+6d)\lambda\}y
       +6A\lambda uy+(d-Au)(1-6q-2R_i).
\]
For $w\notin[-.06,.6]$ take $A=\omega$. Then $D\ge.018$ and
\[
 R\ge.018-.0092-1.0552d>.00352 .
\]
Otherwise $q\le q_*:=b(1+.6X)<.00917$ and $0<r+.009w<.01$.
Thus $R_I=r+.009w$ and $1-6q-2R_i>.924$. If $y\ge60$,
Lemma~\ref{tr:digits} gives
\[
 R\ge-q_*+.000095y+.924(d-\omega Xy)
 \ge-q_*+.000095\cdot60+.924(d-60\omega X)>.00113 .
\]
For $y\le60$ take $A=d$. If $.000142y+.03W\ge.00459$, then
\[
 R\ge.00459-q_*+.924d(1-60X)>.000022 .
\]
In the remaining case
\[
 6\lambda y+.331W\le.00459\max\{.002790/.000142,.331/.03\}<.0902 .
\]
Put $n_i=\lfloor z_i/x_0\rfloor$. By Lemma~\ref{tr:digits},
$\phi_F<.851$ and $\phi_I+2r<.851$. Since $z_I+2a_I<.331$,
\[
 L/x\le n_i+\phi_i+z_iw+6\lambda y+6q+2R_i
      \le n_i+.851+.0902+.05502<n_i+1 .
\]
Hence $z/x\le n_i-1$ and $(z_i-z)/x\ge1+\phi_i+z_iw$.
Using $d_p\le d(1-u)$ once more gives
\[
 \begin{aligned}
 R&\ge D-q+(dz_i-3\lambda)y+d(1-u)(1+\phi_i+z_iw)\\
  &\ge .009171-q_*>.00000599 ,
 \end{aligned}
\]
since $D+d(1-u)z_iw\ge0$ by $.3028>dz_i$.
Thus $xR>5.8\cdot10^{-16}$ in all cases. The combined exponent
errors in \eqref{qr21:Blower} and \eqref{qr21:Bupper} are eventually
less than $2\cdot10^{-16}$ for the chosen integers. This is the
required contradiction.

For norm twists of finite-order characters use~\ref{hyp:v4}.
Over an arbitrary field $F$ use the factorization over $F(\mu_{12})$
in the proof of Theorem~\ref{qr21:B}. All factors are holomorphic
in the open strip, so every zero there persists on extension.
The functional equation for the contragredient character gives
the other side of the strip.
\end{proof}

The calculations for this section are reproduced in
\texttt{checks/third}. Use \texttt{ordinary.py} and
\texttt{ordinary\_table.py} for Lemma~\ref{tr:F},
\texttt{inverse/check.py} and \texttt{inverse/trade.py}
for Lemma~\ref{tr:I}, \texttt{continuous.py} for
Proposition~\ref{tr:opt} and \texttt{integer.py} for
Lemma~\ref{tr:digits}.

\section{A refinement of the third transfer and a weighted inverse estimate}\label{wt:section}
In this section we prove \eqref{wt:boundary}. In
Section~\ref{wt:ordinary} we retain the loss in the count
at the first of the three transfers of Section~\ref{tr:ordinary}.
In Section~\ref{wt:inverse} we use the sum of the preceding
deficits twice, first in the individual estimate for each prime
and then with the improved individual estimates. We optimize the
limiting comparison in Section~\ref{wt:continuous} and fix the
two integers in Section~\ref{wt:integer}.

\begin{theorem}\leavevmode\label{wt:bound}
\resultmark{Theorem}{The all-height bound with the weighted inverse estimate}
Using the results of Section~\ref{intro:inputs}, for every number
field $F$ and every continuous unitary Hecke character $\psi$
of $F$ we have, at all heights,
\[
 \boxed{\displaystyle\beta_\psi\le B_{\rm w}=.8475128455778937 .}
\]
Here $J=3762350505$.
\end{theorem}

For Theorem~\ref{wt:bound} we use
\begin{equation}\label{wt:parameters}
 \begin{array}{c|cccc}
 i&\Xi_i&\Gamma_i&a_i&\epsilon_i\\\hline
 F&.231180&.00164545&.00930&.000006\\
 I&.23283398882675973&.00165612295917&.009&10^{-8}
 \end{array}
\end{equation}
As in Section~\ref{tr:ordinary} we put $\delta_F=\epsilon_F$.

\subsection{Two ranges in the ordinary moment}\label{wt:ordinary}
In this subsection we refine the ordinary estimate of
Section~\ref{tr:ordinary}. We distinguish two cases according to
the number of outer ideals on the selected class. This allows us
to vary the prime lengths in both sums with a retained square.
We also use the complementary divisor estimate
\eqref{st:Forigin} on the return.

\begin{lemma}[Ordinary moment with variable prime lengths]\leavevmode
\label{wt:F}
\resultmark{Lemma}{Ordinary moment with variable prime lengths}
Under the hypotheses of Lemma~\ref{tr:F}, its conclusion holds
with \eqref{tr:Fdata} replaced by
\begin{equation}\label{wt:Fdata}
 \Xi_F=.231180,\qquad\Gamma_F=.00164545,\qquad
 a_F=.00930,\qquad\delta_F=.000006 .
\end{equation}
Thus for
\[
\begin{gathered}
 s\ge.2120,\quad 0\le\gamma\le\Gamma_F,\quad s+4\gamma\le\Xi_F,\qquad
 G_0=s/4-11/204+\gamma,\qquad D_0=1-s,\\
 0<x\le\varepsilon=10^{-10},\quad 0\le a_0\le a_F,\quad
 z_0=n_0x,\quad n_0\in\Z_{\ge0},\quad
 |z_0-(1.5s-2G_0-\delta_F-2a_0)|\le2x
\end{gathered}
\]
we have
\[
 \sum_{0<q_u\le U}\left|B_0(u)\prod_{j=1}^{n_0}Q_j(u)\right|^2
 \le U^{3/4+D_0/4+z_0/2-G_0+o(1)} .
\]
The same assertion holds with the optional factor, the common
omissions and the uniformity in lengths and tests of Lemma~\ref{pnew:F}.
\end{lemma}

\begin{proof}
Use the induction of Section~\ref{tr:ordinary} with the following
parameters and comparisons. Write $\eta=10^{-8}$,
$\tau=11/204-\Gamma_F$ and $T_0=4\tau-\delta_F-4\varepsilon$.
The initial transfer uses
\[
 T_0>.20908,\quad T_0/2-a_F>.0928,\quad z_c<.3391,\qquad
 .75s-z_c/2-G_0\ge\delta_F/2-3\varepsilon>0 .
\]
For $G_0\le.002365$ retain $\bar G=.002365$,
$a_*=x\lfloor .0284/x\rfloor$ and the terminal comparison
with $.0151$. The last upper bound
$(1-2\cdot.0151)\bar G-.0151(T_0-2\cdot.0284)+3\varepsilon$
is negative. For $G_0>.002365$ use
\[
\begin{gathered}
 \bar G=\Xi_F/4-11/204,\qquad s_*=4(\tau+\bar G)=.2245982,\\
 a_1=.034569,\quad a_T=.03570,\quad a_t=.03588,\qquad
 a_+=.03668,\quad a_*=x\lfloor a_+/x\rfloor .
\end{gathered}
\]

\textit{The increase of the divisor.}
Below $a_F$ set $f=I_*=0$. The coefficients of $10^8f$ in
ascending powers of the affine parameter from $0$ to $1$ on each
subsequent interval are
\[
 \begin{array}{c|rrrrrr}
 {[a_F,a_1]}&514839&1387344&-33357&-2495&120&11\\
 {[a_1,a_t]}&1866462&68157&-173&-26&-1&0\\
 {[a_t,a_+]}&1934419&41330&-95&-7&0&0
 \end{array}
\]
Use \eqref{nq:Fbeta} with
\[
 \begin{gathered}
 (\alpha_1,\alpha_2,\alpha_3)=(a_1,.0352,.036),\qquad
 (\lambda_1,\lambda_2,\lambda_3)=(42.4,5.1,\mu-47.5),\\
 \mu=\frac{.139-42.4(.0352-a_1)-47.5(.036-.0352)}{a_+-.036}.
 \end{gathered}
\]
The slopes $0,42.4,47.5,\mu$ increase, $\mu<112$ and
$\beta(a_+)=.139$. Put
\[
 I_*(a)=\int_{a_F}^{a}f(t)(2+\beta'(t))\,dt-29615\varepsilon
 \quad(a\ge a_F).
\]
The bounds $f<.020$, $114f<2.26$, $0<f'<.62$ hold on the
open positive pieces, with $f'<.524$ above $.03313$.
Put $a_b=a_+-.000059$. Replace the constants in \eqref{tr:Fmin} as follows.
\begin{equation}\label{wt:Fmin}
\begin{aligned}
 d_i&\ge f(a)-.562E-1.236L_1-.000440\,{\bf1}_{a\ge a_b}
                                      &&(a_F\le a<a_*),\\
 d_i&\ge f(a)-.000450-.23E-1.236L_1 &&(a=a_*).
\end{aligned}
\end{equation}
For a longer step beginning at $a\ge.0268$ require
$d_i\ge d_0-.17E-1.186L_1$, with
\[
 d_0=\begin{cases}
 .017134+.6393(a-.03313),&.0268\le a<.03313,\\
 f(a)-\Delta,&.03313\le a\le a_+.
 \end{cases}
\]

The table gives the successive right endpoints $r$ starting
at $l=.0268$. Each succeeding left endpoint is the preceding
right endpoint. The entries give $\Delta,c_{\max},m_1,m_0,f_l$
in the notation of Section~\ref{tr:ordinary}, with the indicated
scale factors. Use the formulas on both ends of a closed interval
for checking the bounds and the right-hand values for actual
choices at joins. On $[.0268,.03313]$ the linear trial alone
enters the length bound. The other entries on this first
interval serve only for auxiliary comparisons.
{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
33130000000&72100&133000&440000&440000&1464190\\
33160000000&80000&150000&70000&40000&1790000\\
33208000000&77642&143277&41414&21239&1793086\\
33256000000&77153&142384&63444&33007&1795589\\
33304000000&76665&141491&85087&44923&1798093\\
33352000000&76178&140600&106330&56996&1800596\\
33400000000&75691&139710&127149&69226&1803099\\
33450000000&75205&138821&148504&82225&1805601\\
33500000000&74699&137896&169190&95306&1808208\\
33550000000&74194&136971&189331&108564&1810814\\
33600000000&73690&136049&208909&122009&1813420\\
33650000000&73186&135127&227885&135638&1816026\\
33700000000&72683&134206&246229&149455&1818631\\
33750000000&72180&133286&263910&163466&1821236\\
33800000000&71678&132367&280894&177673&1823841\\
33850000000&71177&131450&297147&192083&1826445\\
33900000000&70676&130533&313044&206903&1829049\\
33950000000&70176&129618&330872&223333&1831653\\
34000000000&69677&128703&347792&239997&1834256\\
34050000000&69178&127790&363761&256904&1836859
 \end{array}
\]
}

{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
34100000000&68680&126878&378732&274055&1839462\\
34150000000&68183&125967&392654&291456&1842064\\
34200000000&67686&125057&405475&309111&1844667\\
34250000000&67190&124148&417143&327027&1847268\\
34300000000&66694&123240&427601&345208&1849870\\
34350000000&66199&122333&436790&363660&1852471\\
34386666667&65705&121427&442559&377173&1855072\\
34423333333&65343&120764&447737&391058&1856979\\
34460000000&64981&120101&452147&405096&1858886\\
34495000000&64620&119438&455604&418627&1860793\\
34530000000&64275&118807&458324&432321&1862613\\
34569000000&63931&118176&460460&447769&1864433\\
34615200000&63547&117473&462362&449612&1866460\\
34661400000&62938&116363&464074&451395&1868862\\
34707600000&62339&115271&465694&453215&1871263\\
34753800000&61748&114195&467214&455073&1873664\\
34800000000&61168&113137&468625&456969&1876064\\
34850000000&60596&112095&470028&459077&1878464\\
34900000000&59988&110987&482197&466701&1881061\\
34950000000&59390&109898&526120&490891&1883657\\
35000000000&58803&108828&569295&515666&1886253
 \end{array}
\]
}

{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
35050000000&58226&107777&611598&541030&1888848\\
35100000000&57659&106745&652902&566987&1891442\\
35150000000&57103&105731&693066&593536&1894036\\
35200000000&56557&104737&731968&620689&1896630\\
35250000000&56021&103760&769563&645977&1899222\\
35300000000&55478&102772&805678&671701&1901814\\
35350000000&54945&101803&840379&697998&1904406\\
35400000000&54424&100855&873532&724877&1906997\\
35450000000&53914&99926&904975&752330&1909587\\
35500000000&53414&99018&934562&780365&1912176\\
35550000000&52925&98128&962125&808971&1914765\\
35600000000&52446&97259&987511&838155&1917353\\
35650000000&51978&96408&1010548&867907&1919941\\
35700000000&51520&95576&1031073&898228&1922527\\
35750000000&51072&94763&1047273&926028&1925114\\
35790000000&50635&93969&1057505&946299&1927699\\
35810000000&50292&93347&1062427&957134&1929767\\
35830000000&50122&93040&1067174&968478&1930800\\
35860000000&49955&92737&1073867&986532&1931834\\
35880000000&49706&92287&1077969&999321&1933384\\
35900000000&49543&91990&1081709&1012765&1934418
 \end{array}
\]
}

{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
35925000000&49381&91697&1085761&1030571&1935451\\
35950000000&49180&91334&1088954&1049598&1936742\\
35970000000&48982&90976&1090746&1065784&1938033\\
36000000000&48826&90692&1091848&1091848&1939066\\
36040000000&48593&90272&1091848&1091848&1940615\\
36080000000&48152&89477&1091848&1091848&1942680\\
36120000000&47726&88710&1091848&1091848&1944744\\
36166666667&47315&87969&1091848&1091848&1946808\\
36213333333&46853&87139&1091848&1091848&1949215\\
36260000000&46412&86345&1091848&1091848&1951621\\
36306666667&45989&85585&1091848&1091848&1954027\\
36353333333&45585&84860&1091848&1091848&1956432\\
36400000000&45299&84178&1091848&1091848&1958836\\
36443333333&44832&83510&1091848&1091848&1961240\\
36486666667&44507&82928&1091848&1091848&1963471\\
36530000000&44197&82373&1091848&1091848&1965702\\
36575000000&43901&81846&1091848&1091848&1967932\\
36620000000&43610&81327&1091848&1091848&1970247\\
36650000000&43334&80836&1091848&1091848&1972561\\
36680000000&43159&80524&1091848&1091848&1974103
 \end{array}
\]
}

For $h=\min(c_{\max},a_+-r)>0$ and
$u_j=\min(1,\max(0,(\alpha_j-r)/h))$ we check
\[
 m_i>\sum_{j=1}^3\lambda_j(1-u_j^{i+1})\qquad(i=0,1).
\]
At $h=0$ check $m_i>\mu$. These bounds suffice for both
means of $\beta'$ as in Section~\ref{tr:ordinary}.
For $a<.03313$ the longer step ends before $a_1$ and the
integral is at most $.04c'$. Above this cutoff split at
$b_i=32c'$ in the proof of \eqref{nq:Fbalance}, now using
$35\cdot1.186<34\cdot1.236$. For $B_1=.262(m_1+2)$ and
$h_1=\min(c_{\max},a_+-l)$ the tests are
\[
 1.0001\bigl(\max\{34\Delta,(m_0+3.0001)\Delta-f_l\}
          +B_1h_1\bigr)<.0581 .
\]
The single-prime subtraction at $a\ge a_b$ contributes at most
$.000440\cdot114(.000059+\varepsilon)<29605\varepsilon$ by telescoping
$\widehat\beta$. With $T_*=2(a_+-a_F)+.139+2\varepsilon$ we have
$.562T_*<.110$, $1.236T_*<.240$. Thus
\begin{equation}\label{wt:Fbalance}
 \begin{aligned}
 I_i&\ge I_*-.110E-.240L_1-.0581C_f,\\
 k&\ge.890E+.2018\max(L_1,C_f)+(y+b)/2 .
 \end{aligned}
\end{equation}
Indeed $.44185-.240>.2018$ and $D_f\le\min(C_f,L_1)$.
The first line retains $8\varepsilon$ on the positive part by
the same rounding estimate. The last two lines of
\eqref{qr21:Fbalance} are unchanged.

\textit{Selection on the original class.}
The bounds during the increase of the divisor are
\[
 \begin{gathered}
 \bar G<.003875,\quad G<2\cdot.003875,\quad
 \rho<.001945,\quad v<.00130,\quad k<.01554,\\
 E+C_f+4\rho<.00775,\quad s+y<.24675,\qquad
 C_f+c+4\rho<.0077489\quad\text{at a longer step}.
 \end{gathered}
\]
Use $I_i\ge0$ in the direct estimate for $\widehat G$,
$\bar G+29615\varepsilon<.003877$ in \eqref{qr21:Fupper},
and $2(\bar G+\eta)+.0001\cdot.00775<.0077489$.
For $Q\le W$, $a\ge.0268$, the estimates in
Section~\ref{qr21:Fchoice} become
\[
 \begin{gathered}
 D_f-.44185C_f\le.55815L_1,\qquad
 .240+.55815+.04<.840<.7117\cdot1.186,\\
 F_a(d)\le.1144E+.840L_1,\qquad F_a'(d)<-.7117\quad(0\le d\le f(a)).
 \end{gathered}
\]
The derivative uses $\bar n>.902$ and
$.902-T_0+.0268-2\bar G>.7117$. Indeed
$\bar n'=2(\bar n-V)/(1-2d)>-.43$, whence
$4\bar n+(1+2d)\bar n'>0$. As in Section~\ref{nq:ordinary},
$A_a(f)>0$, $A_a'<-.89$ give the alternative for $c<10^{-6}$.
For $c\ge10^{-6}$ and $a<.0268$ use
$.0268+1.0001\cdot.00775<a_1$. For $a\ge.0268$ check
\[
\begin{gathered}
 0<d_0<f(a),\quad F_a(d_0)>0,\quad X_0>0,\\
 .52+.17X<.890,\quad1.186X<.2018\quad(X=X_0,X_0+P_0),\\
 a+C_0(a)+\varepsilon<
 \begin{cases}
 a_1,& a<.03313,\\
 a_+,&.03313\le a<a_T,\\
 a_++ .000803,&a\ge a_T ,
 \end{cases}\\
 f(a)>f_l,\quad C_0(a)+\varepsilon<c_{\max}\qquad(a\ge.03313).
\end{gathered}
\]
These yield $d_i\ge d_0-.17E-1.186L_1$ and
$c\le C_0(a)-1.84\lambda$ with $\lambda=\bar G-G_0$ by the two
successive substitutions of Section~\ref{qr21:Fchoice}. Use
$s_*-6a_+-4\cdot.000803/1.84>2x$ at the possible last step.
For the available prime length retain the tests of
Section~\ref{nq:ordinary}, with $.192$ before $a_1$ and
\[
 z\ge s/2+T_0-3a-\beta(a)+2I_*(a)-6x
\]
thereafter, switching from $c_{\max}$ to $a_+-l$ at $.03612$.
At $a=a_*$ we use
$F_a(f(a)-.000450)>F_a(f(a)-.00043159)>0$ directly.

\textit{The complementary divisor and the first zero frequency.}
For $Q>W$ use $\mathcal L(a,0)>0$ up to $.03060$ and on the
small-$G_0$ terminal interval. Put $d_a=.019325$. We have
$\mathcal L(a,d_a)>0$ from $.03060$ to $a_b$. For $a\ge a_b$,
$d\ge d_a$ already gives \eqref{wt:Fmin} since
$f(a)\le.01975647<d_a+.000440$. In \eqref{qr21:Fqa}
take $k=k'+.2018C_f$ and $E\le1.124k'$. For the length
comparison there the previous estimate for $A_0(J_*-.16d)$ is
at most $(3.04-4(.528-.16\cdot.020))/1.04<.909$. We have
\[
 m>.98053,\quad .98053-.909-10\varepsilon>9(.00775+\varepsilon),
 \qquad Y_0-C_f\ge a_F-.00775-.00130>.00005 .
\]
As in Section~\ref{qr21:Fchoice}, it remains to consider
\[
 Q>W,\quad m-D-6W\le2x,\quad Q<Q_b,\quad a>.03060,\quad 0\le d<d_a .
\]
Use $K_1=C_f+\varepsilon$. If $9K_1\ge2w$, then
$a\le4.5(.00775+\varepsilon)<.03490$ and
\[
 m-D-6W\ge .2120-6a-12(\bar G+\eta)+12(.49995)(2a/9-\varepsilon)>2x .
\]
Thus $9K_1<2w$. We have $T>.06$, $w>.03060-.00775>.022$,
$S<.24675$, $H-S>.75325$ and
$3v-5\varepsilon\le\gamma_1=\widehat G-dB'\le.003875$.
In particular $T>5\gamma_1$. By \eqref{qr21:Fqb},
$Q<w+T/3-2\gamma_1/3-2v-2\eta$.

Put $\ell=1-2d$, $c=Q-w+\omega$ and
\[
 U_0=\min\{.0043,\,2(Q-g),\,2c,\,(S-6w)/3\}.
\]
This is nonnegative, since $g\le Q$ and $S-6w\ge s-6a>2x$.
For the latter inequality use $4\tau+4I_*(a)-6a>300\varepsilon$,
$114f<2.26$ and the preceding class at single-prime steps beyond
$a_1$, and the bound for the length of the longer steps as in
Section~\ref{qr21:ordinary}. Apply \eqref{st:Forigin} with this
choice before transforming the sums. Keep the actual pairs
$(p',f_1)$ up to the first zero frequency. The estimates there
apply since $2T/3+6(.00130)+.0043<.96T$.
Now $m=S+D-6v$ and $6W\ge m-D-2x$ give
\[
 Q>S/6-v-x/3,\qquad
 2c\ge(S-6w)/3-2v-2x/3,\qquad 2(Q-g)\ge Q-2nd .
\]
Write $S_b=s_*-6a$. Since $S\ge s_*-4\lambda-6\rho$ and
$S-6w\ge S_b-4\lambda$, we have
\[
 \begin{aligned}
 U_b(d)&=\min\{.0043,S_b/3,s_*/6-2d\bar n\},\\
 U_0&\ge U_b(d)-4\lambda/3-\rho-2v-2x/3 .
 \end{aligned}
\]
Define $\mathcal L_2(a,d)=\mathcal L_1(a,d)+12dU_b(d)$.
Substitute in \eqref{st:Forigin} as for \eqref{qr21:Froomnew}.
The coefficients of $\lambda,v$ are at least $8\ell-16d,36-48d$,
respectively. The remaining extra subtractions are at most $12dL_1+8dx$
as $\rho\le L_1$. Thus $8dx<\varepsilon$ and
\eqref{wt:Fbalance} give
\begin{equation}\label{wt:Froom}
 2001\varepsilon\ge\mathcal L_2(a,d)
     +(12\cdot.2018-60d)(E+\max(L_1,C_f)).
\end{equation}
Put
\[
 d_c=\begin{cases}
 .010452(a-.03060)/(a_1-.03060),&a\le a_1,\\
 .010452+.001465(a-a_1)/(a_+-a_1),&a\ge a_1 .
 \end{cases}
\]
At $z=d_c,d_a$ we verify $\mathcal L_2(a,z)>2001\varepsilon$.
Each of the three functions in this minimum is affine in $d$
less $48d^2\bar n$ or $72d^2\bar n$. As in
\eqref{qr21:Finterpolation}, $V>0$ and
$N_0-V+V(1-2d_a)^3>0$ give $(d^2\bar n)''>0$.
Thus concavity excludes $d_c\le d\le d_a$.
For $0\le d<d_c\le.011917<f(.03060)$, $(d\bar n)'>.89$ implies that $U_b$
is nonincreasing. Since $U_b\le.0043$,
\[
 \frac{\mathcal L_2(a,d_c)-\mathcal L_2(a,d)}{d_c-d}
 \le b_1-48D_c(d)+.0516<1.0622(12\cdot.2018-60d).
\]
Consequently \eqref{wt:Froom} gives
\[
 E+\max(L_1,C_f)\le1.0622(d_c-d),\qquad
 Q\ge2\{a-v-1.0622(d_c-d)-d\bar n\}.
\]

\textit{A longer square divisor.}
Denote the last lower bound by $Q_d$ and put $W_*=a-1.124k-\rho-v$.
In the proof of Lemma~\ref{VC:n20f:gap} take $J_{\rm p}=J_*-.16d$
first. The inequalities
\[
 B_i(J_*)+6(.16)d/h_+<Z_*-10^{-6}\quad(i=a,b),\qquad
 B_a(J_*)>.70m
\]
give $D_l<Z_*$ for ordinary lengths and for inverse lengths
$l\le m$. Thus $\delta(Z_*-D_l)\ge0$ and we may take
$J_{\rm p}=J_*$ in $D_l\le B(J_*)+24\varepsilon$.
Use $W_*$ throughout this computation and in the comparison with $c_f$.

For the ordinary lengths take the following lower bounds for
$Q$ and arguments $X$ in \eqref{VC:n20f:sharp}.
\begin{equation}\label{wt:Fpair}
 \begin{array}{c|cc}
 &\text{lower bound}&X\\ \hline
 d\le.0095 &Q_d&W_*\\
 d>.0095,\quad Q\ge Q_d+.00040&Q_d+.00040&W_*\\
 d>.0095,\quad Q<Q_d+.00040&Q_d&W_*+.00155
 \end{array}
\end{equation}
For the last choice $a>.034$ and $.0095<d<d_c\le.011917$
since $d_c(.034)<.0095$. Write $P'=w-\omega$,
$c_1=Q-P'$ as in \eqref{qr21:Falternative}.
Since $w=a-E-\rho$, $0\le\omega\le v$,
$E+\rho,C_f\le1.0622(d_c-d)$ and $.902<\bar n<.93$,
\[
 \begin{aligned}
 c_1&<a-1.0622(d_c-d)-v-2d\bar n+.00040\\
    &\le.03668-1.804(.0095)+.00040<.01997,\\
 Q-C_f-\varepsilon-W_*
    &\ge a-v-3.1866(d_c-d)-1.86d-\varepsilon\\
    &>.034-.00130-3.1866(.01193)+1.3266(.0095)-\varepsilon>.00155 .
 \end{aligned}
\]
For an ordinary length $.70m<D_l<.98m$ we have $B(J_*)<.80$
on $0\le d\le d_c$. Hence
\[
 S_l=m-D_l>.18035>9c_1,\quad S_l/6-c_1>.010,\quad
 P'-C_f\ge a-E-\rho-v-C_f>.024 .
\]
Use the construction of Section~\ref{tr:ordinary} with
$Y_t=\min(Q-C_f-\varepsilon,S_l/6)$ and
$t=x\lfloor(S_l/2-Y_t)/x\rfloor$ fixed before the common
test. Take the whole radical outside $p'$ and fill from the single
primes of $p'$ to length $Y\in[Y_t-3\varepsilon,Y_t-2\varepsilon]$.
Then $6c_1<2S_l/3\le S_l-2Y$ and
$Y_t\ge\min(W_*+.00155,S_l/6)$. Hence the proof of
\eqref{VC:n20f:sharp} gives the required alternative with error
$40\varepsilon$.

In each case of \eqref{wt:Fpair} we verify
$\Psi_a(d;X)>.70m$. Hence the comparison for $2b_*\le.70m$
in the proof of Lemma~\ref{VC:n20f:gap} follows from that for
$\Psi_a(d;X)$. Otherwise the branch of \eqref{VC:n20f:sharp}
holding at $b_*$ gives $\Psi_i(\delta)>.70m-40\varepsilon$,
which suffices for the derivative estimate in that proof.
The comparisons of \eqref{VC:n20f:gaps}, with the unchanged
inverse comparison and the preceding bounds, now give a
contradiction in each case.

\textit{Change of exponent.}
Use $b_0=.000874$, $C=.000434$, $w_h=.03668$,
$p_R=.07934$, $q_R=.896$ and $\zeta=.724$. When a longer step
crosses $a_*$, $a_*<a+c<a_++ .000803-\varepsilon$, hence
$0<\omega_t<.000803$. At $a=a_*$ put $h_t=\omega_t=0$. For $l\ge a_T$ check
\[
 \begin{aligned}
 \Delta&\le.000450+.18(a_+-r-\varepsilon),\\
 \max\{34\Delta,(m_0+3)\Delta-f_l\}+B_1(a_+-l)&<.0581 .
 \end{aligned}
\]
Split at $b_t=32h_t$, keeping the rounding error $\Delta x$.
As in Section~\ref{nq:ordinary}, using $f'<.62$,
$I_*(a_+)-I_*(a_*)\le2.26\varepsilon$ and the
$8\varepsilon$ after \eqref{wt:Fbalance}, we obtain
\[
 \begin{aligned}
 I'&\ge I_e-.110E-.240L_1-.0581(C_f+h_t),\\
 d_i&\ge d_*-.80h_t-.23E-1.236L_1,\\
 I_e&=I_*(a_+)-2\varepsilon
   =\frac{829617171225496051429552819}{246166822986750000000000000000},\\
 d_*&=f(a_+)-.000450-\varepsilon=.0193064699 .
 \end{aligned}
\]
For $h_t=0$ use \eqref{wt:Fmin} directly. For the last removal
use the bounds in Section~\ref{pnew:ordinary} with the new
parameters and $.00775$ in place of $.007685$. They give
$t_0+\mathcal D>0$, $-6h_t<\mathcal D<.013$ and $z_t-m_t>0$.
The three coefficient estimates are
\[
 \begin{aligned}
 -.5+.110+d_*+.23\cdot.013&<-.367,\\
 -.5+.0581+.80\cdot.013+.020\cdot6&<-.18,\\
 (.240+.013\cdot1.236-.276)L_1+.276D_f-.44185C_f
 &\le(.240+.013\cdot1.236-.44185)C_f\le-.18C_f .
 \end{aligned}
\]
Thus \eqref{pnew:Fentry} holds with
\[
 \begin{aligned}
 C_i&=(1-2d_*)\bar G-I_e-d_*(T_0-2a_+-.139-b_0)\\
 &=\frac{181440727396925132260651229401}
         {418483599077475000000000000000000}
   <.000433568<C-5\varepsilon .
 \end{aligned}
\]
Use $r_0\le.00775$, $a_*-2(.00775)>.02117$ and
$b_0-4\varepsilon-2C>.000005$ in the projection and the
two origin estimates.

\textit{Successive returns.}
Use \eqref{qr21:Fstate}--\eqref{qr21:Fshort} with
\[
 \begin{gathered}
 w_l=.03547,\quad s_l=.22276,\quad s_h=.23494,\quad
 s_J=.22449,\quad r_{\max}=.01294,\\
 f_R(r)=.01912-.3956r-2.63r^2,\quad
 \sigma(r)=.07934r-.896r^2,\quad
 I_R(r)=\int_0^r f_R(t)(2+\sigma'(t))\,dt .
 \end{gathered}
\]
The initial estimates give
\[
 \begin{gathered}
 \rho_0=(C+3\varepsilon)/(1-2d_*)<.000452,\quad
 s_*-4\rho_0>s_l,\quad s_*-8d_*\rho_0>s_J,\\
 \Xi_F+4\rho_0+4(C+3\varepsilon)<s_h,\quad
 B^\dagger\le b_0+2(C+3\varepsilon)/.18+x<.00575 .
 \end{gathered}
\]

At each return let $L$ be the deficit in the count exponent $w-L$
of the original outer ideals on the current class. Keep this value
of $L$ when passing to \eqref{qr21:Fshort}. Indeed the product
$b_e$ of $e/x$ single primes, $e=x\lceil\omega_t/x\rceil$, is
prescribed before the partitions. The map
\[
 (u,p)\longmapsto(ub_e^2,p/b_e)
\]
preserves $up^2$ and has divisor multiplicity. Keep all
representatives. Then
\[
 P-G+.724L=P^\dagger-G^\dagger+.724L,\qquad
 g\ge w-L-v\ge w^\dagger-L-v .
\]
The entry parameters $E=a_*-w_0$ and $\lambda=\bar G-G_0$ remain
fixed. Assuming $d_j\ge f_R(r_j)$ at previous steps, the partial
summation following \eqref{qr21:Fshort} gives
\begin{equation}\label{wt:Fproject}
 \begin{aligned}
 -3x\le G^\dagger&\le C-I_R(r)-.367E-(1-2d_*)\lambda,\\
 B^\dagger-2G^\dagger&>.000005+2I_R(r)-\sigma(r)\ge.000005 .
 \end{aligned}
\end{equation}
Here $I_R'<.04$ and $f_R(0)<d_*$. We have $w^\dagger>.0225$.
Suppress the daggers in the upper comparisons, writing $B'$ for
$B^\dagger$. For a contributing class with $d<f_R(r)$ we obtain
\[
 \begin{gathered}
 .367E+.724L+3v+dB'\le C-I_R(r)+5x,\qquad E<.00119,\quad L+v<.00061,\\
 v<.000145,\qquad k_R<.0031,\qquad m>.92,\quad H-v>.9219,\\
 .850<n<\min(.93,H-.000145),\qquad n'-D-z>.025 .
 \end{gathered}
\]
We check the two upper bounds on $n$ separately.
As in Section~\ref{pnew:ordinary} the comparison with $\kappa_d$
excludes $Q\le W$, and $Q+h<\min(.151,m-D)$.

For the latter comparison we use
$2(w_h-r)+4C+4(.93)f_R+8\varepsilon<\min(.151,m-D)$.
Put $v_k=.000145$. We have $3(J_b-v_k)-H/2>.921(1+3f_R)$.
As in Section~\ref{qr21:ordinary}, the proofs of
Lemmas~\ref{VC:n20f:square} and~\ref{VC:n20f:gap} apply with
$m>.92$, $Z_*<.86$ and $B(J_{\rm p})<.84$.
Indeed $S_l>.02m>.0184$ and
$(.86-.70\cdot.92+40\varepsilon)1.04/.92<.509$.

Take $\widehat w=w_h-r-2\varepsilon$,
$\Lambda_R=C-I_R+\eta$, $\mu_R=0$ and
\[
 \begin{gathered}
 d_R=\begin{cases}
 .011819-1.213r,&0\le r<.0061,\\
 .003962-1.33(r-.0065),&.0061\le r<.0074,\\
 .002735-.15(r-.0074),&.0074\le r<.0082,\\
 .002611-.533(r-.0082),&.0082\le r<.0095,\\
 .002135-.28(r-.01),&.0095\le r\le.01294 ,
 \end{cases}\\
 \mathcal J=[.005,.01047),\qquad
 d_T=\begin{cases}
 .00486-.692(r-.0065),&r\in\mathcal J,\\
 d_R,&r\notin\mathcal J .
 \end{cases}
 \end{gathered}
\]
For $d\le d_R$ use $Q\ge Q_d=2(\widehat w-E-L-v-nd)$
when $r<.0074$, on the triangle $.367E+.724L\le C-I_R+5\varepsilon$.
When $r\ge.0074$ use \eqref{qr21:Iincidence} and
\eqref{qr21:Ftail} with
\[
 \begin{gathered}
 p_2=.84790,\quad g_0=\widehat w-(C-I_R+10\varepsilon)/.367,\quad
 k=\begin{cases}30,&r<.0095,\\34,&r\ge.0095,\end{cases}\\
 U_1=.896d_R,\qquad U_2=p_2d_R,\qquad \delta_R=.060d_R+\eta/2.
 \end{gathered}
\]
Here $g_0>.002$, $n<.896$, $n-Z_*<.060$,
$d_R\le.002735<.002894$, and $.4999995-.002894>.497$.
Restore only the primes omitted at the current sixth root in
the count estimate, keeping all fixed omissions and symbol zeros.

For $d>d_T$ put $\gamma_1=\widehat G-dB'$,
$c_*=(\gamma_1+\eta)/(2d)$ and $c=x\lfloor c_*/x\rfloor$.
The following bounds hold throughout the return.
\[
 \begin{aligned}
 2d_T(w_l-r-v_k-2\varepsilon)&>\Lambda_R,\\
 2d_T\{s_J/2-w_h-2r-4(C-I_R)-12\varepsilon-6\eta\}&>3\Lambda_R .
 \end{aligned}
\]
Since $w\le w_h-r$ after projection,
$T\ge s_l/2-w_h-2r\ge.04882$. Using
$S-4G\ge s_J-6r-4(C-I_R)$, $G\ge-3x$,
$\gamma_1\le G$ and $3v\le C-I_R+5x$, we find
\[
 c_*<w_l-r-v-2\varepsilon,\qquad
 3c_*<\min(T,T-2\gamma_1-6v-6\eta).
\]
In particular $x\le c$, $4dc>2\gamma_1+13\varepsilon$.
Write $\nu=Q-w+\omega$ for the length outside $p'$.
When $\nu\ge c$, the proof of Lemma~\ref{qr21:Fpartial} gives $g>S/2-3c$,
since $H-6v-2Q>.92-2(.151)>4c$.
When $\nu<c$ we have $Q<w+T/3-2\gamma_1/3-2v-2\eta$.
Use the proof of \eqref{st:Forigin} with $\nu$ in place of the
complementary length and
\[
 U_0=\min\{.0043,2(Q-g),2\nu,(S-6w)/3\}.
\]
Here $U_0\ge0$ since $S-6w\ge s_l-6w_h>0$. To check the
hypotheses, use $w>.0225$, $K_1=\varepsilon$,
$3v-5\varepsilon\le\gamma_1\le C$ and
\[
 \begin{gathered}
 T>.048,\quad T>5\gamma_1,\quad
 (.96-2/3)T>.0043+6v_k,\qquad \nu<T/3\le s_h/6<.042,\\
 S'=S-6(v+\nu)>2w+4\gamma_1+12\eta>9K_1,\qquad
 H'=S'+D,\quad D\ge1-s_h=.76506 .
 \end{gathered}
\]
Thus $S'<.30H'$, $w-v-K_1>3\varepsilon$ and
$2T/3-10\gamma_1/3+6v-4\eta+U_0<.96T$.
At the first zero frequency keep the occurring pairs on the
projected class. At fixed sixth root their cardinality is still
at most $U^{g+o(1)}$ by divisor multiplicity.

Write $z_R=\widehat w-1.862d$. Since
$Q\ge2(w-L-v-nd)$ and $g\le Q/2+nd$, we have
\[
 \begin{aligned}
 2(Q-g)&\ge2(w-L-v-2nd),\\
 2\nu&\ge2(w-2L-2v-2nd),\\
 U_0&\ge\min\{.0043,(s_*-6w_h)/3,2z_R\}
          -4\lambda/3-2E-4L-4v .
 \end{aligned}
\]
Use $\widehat w-E\le w\le w_h-r-E$, $S\ge s_*-4\lambda-6r$,
$B'-2G>.000005$ and \eqref{wt:Fproject} in \eqref{st:Forigin}.
Indeed
\[
 \ell(S-6w)-12\gamma_1\ge
 \ell(S-6w-12G)+12(.724)L .
\]
After inserting the estimate for $U_0$, the coefficients of
$\lambda,E,L,v$ are bounded below respectively by
\[
 \ell(12\cdot.961-4)-16d,\quad
 \ell(6+12\cdot.367)-48d,\quad
 12\cdot.724-96d,\quad36-72d,
\]
all positive. Thus for at least one
$V_1\in\{.0043,(s_*-6w_h)/3,2z_R\}$,
\[
 \ell(s_*-6w_h-12C+12I_R)+24d z_R+12dV_1\le2000\varepsilon .
\]
For each choice the left side is concave in $d$ and exceeds
$2100\varepsilon$ at $d=d_R,f_R$. This contradiction excludes
$\nu<c$. From $g>S/2-3c$ we now obtain as in
\eqref{qr21:Fearlybound}
\[
 Q\ge Q_s=s_*-6r+6C+.000015-3\sigma(r)-2d\bar n_R-3\Lambda_R/d .
\]

\textit{The first retained square.}
Let $d_R<d\le d_T$, so $r\in\mathcal J$. Fix the class used in
\eqref{wt:Fproject} and set
\[
 \begin{gathered}
 u_c=E+L+\lambda,\qquad u_0=.000014,\qquad
 v_m=(C-I_R+5\varepsilon)/3,\quad E_m=3v_m/.367,\\
 L_m=3v_m/.724,\qquad \rho_m=(C-I_R+3\varepsilon)/.961,\\
 (\chi,M_c,\rho_R)=
 \begin{cases}
 (0,u_0+v_m,u_0),&u_c<u_0,\\
 (.0000049,L_m,\rho_m),&u_c\ge u_0 .
 \end{cases}
 \end{gathered}
\]
Since $B^\dagger>.000005-6x>0$ and $1-2d_*=.9613870602$,
we have $L+v\le M_c$, $\lambda\le\rho_R$ in both cases.
With the original $L$ and $\ell=1-2d$ we obtain
\begin{equation}\label{wt:Fsplit}
 \begin{aligned}
 \gamma_1+\eta
 &=G^\dagger-.724L-dB^\dagger+\eta\\
 &=\ell G^\dagger-.724L-d(B^\dagger-2G^\dagger)+\eta\\
 &\le\Lambda_R-d(.000005+2C-\sigma(r))
       -\ell(.367E+.961\lambda)-.724L\\
 &\le\Lambda_R-d(.000005+2C-\sigma(r))-\chi .
 \end{aligned}
\end{equation}
The last line uses $.96(.367)u_0=.00000493248>.0000049$
in the second case. We keep the same choice of $\chi,M_c,\rho_R$
through the proof on this class.

Put $h_r=r-.0074$, $t_d=d-d_R$ and $N_1=.8315$.
Before the new common tests define
\begin{equation}\label{wt:Fprescribe}
 \begin{aligned}
 b&=.01372+1.7\min(h_r,0)-1.4\max(h_r,0)-2.5t_d,\\
 c_f&=.01772-.90\min(h_r,0)-1.32\max(h_r,0)-.4t_d,\\
 A_b+\chi&=
 \begin{cases}
 \Lambda_R-d(.000005+2C-\sigma(r)+2c_f-b),&h_r<0,\\
 (.00764-.62h_r-.66t_d)b,&h_r\ge0,
 \end{cases}\\
 Z_c&=c_f-\varepsilon-2M_c-1.812d,\qquad
 d_-=\frac{Z_c-4A_b-.000036}{4N_1}.
 \end{aligned}
\end{equation}
Take $c=x\lfloor c_f/x\rfloor$, $d_+=A_b/b$ and
\[
 D_+=
 \begin{cases}
 .00587+.4(r-.0061),&h_r<0,\ u_c<u_0,\\
 .00573+.4(r-.0061),&h_r<0,\ u_c\ge u_0,\\
 .00642,&h_r\ge0,\ u_c<u_0,\\
 .00630,&h_r\ge0,\ u_c\ge u_0 .
 \end{cases}
\]
The polynomial comparisons below give
\[
 \begin{gathered}
 .0015<d<.01,\quad .00240<d_-<d_+<.008,\quad
 .008<b<.0138,\quad A_b<.000105,\\
 .0133<c_f-\varepsilon\le c\le c_f<.0204,\quad
 \bar n_R<.906,\quad v_m<.000085,\quad E_m<.00070,\\
 A_b+\chi\ge\Lambda_R-d(.000005+2C-\sigma(r)+2c_f-b).
 \end{gathered}
\]
In particular \eqref{wt:Fsplit} implies
\[
 2dc\ge\gamma_1+\eta-(d_+-d)b-2dx .
\]
We shall use this inequality for either sign of $d_+-d$.
As $Q\ge2(w-L-v-nd)$, $\nu=Q-w+\omega$ and $Y=w-\omega-c$,
\[
 \begin{aligned}
 \nu&\ge\widehat w-(C-I_R+5\varepsilon)/.362-1.812d>.0198,\\
 \nu-Y&\ge c-2(L+v)-2nd\ge Z_c=4(d_-N_1+A_b)+.000036 .
 \end{aligned}
\]
Let $H_1=H-6v-6c$, $S_1=H_1-D$, $T_1=S_1/2-Y$.
Using $S\ge s_*-4\lambda-6r$ and $\lambda\le\rho_R$ in the
chosen case, we have
\begin{equation}\label{wt:Ffirst}
 \begin{aligned}
 .0095&<\widehat w-E_m-v_m-c_f\le Y\le w_h-r-c_f+\varepsilon<.0138,\\
 H_1-2Y&\le H-2\widehat w+2E_m-4(c_f-\varepsilon)<N_1,\\
 S_1&\le s_h-6r-6(c_f-\varepsilon)<.091,\\
 S_1-6Y&\ge s_l-6w_h-6v_m>.002,\\
 T_1&\ge T_{10}:=s_*/2-2\rho_R-w_h-2r-2c_f-3v_m-2\varepsilon>.0239 .
 \end{aligned}
\end{equation}

Suppose
\begin{equation}\label{wt:Fsmall}
 g\le S/2-3c-(.5+d_+)b .
\end{equation}
Use the proof of Lemma~\ref{qr21:Fkeep}. Prescribe the
factorization $p'f_1=p_1ef_1$ on the actual support before
enlargement, with $e$ the first $c/x$ surviving single primes in
the prescribed order. This is possible since $Y>.0095$.
The choice of $b_6$ and unit sector subtracts at most $v$ from
the lower exponent. Keep all previous omissions and the omission
at $b_6$. Discard prime sums of total length
\[
 t=x\left\lfloor\frac{B'+2c+3v-\omega-b}{x}\right\rfloor,\qquad
 \widetilde b=B'+2c+3v-\omega-t\in[b,b+x).
\]
We have $0<t<z$ since $2c>b+x$, $2c+3v-b<T$, and
$H-6v-2Q>4c$. The lower exponent is
\[
 \mathcal B=H-w-c-v-\gamma_1+2dc+(.5-d)(\widetilde b-3v+\omega).
\]
In the second zero frequency keep the original outer support.
At the first zero frequency keep the contribution of $\widetilde b$.
Since $d<.01$, $\omega\le v$ and $\gamma_1\le C$,
\[
 \begin{aligned}
 \mathcal B-(H-6v-Q)
  &=\nu-\omega-c+5v-\gamma_1+2dc+(.5-d)(\widetilde b-3v+\omega)\\
  &>.0198-.0204-C+.49(.008-3v_k)>0,\\
 \mathcal B-(D+z-t+4c+g)
  &\ge S/2-3c-g-(.5+d_+)b+\eta-2x>0 .
 \end{aligned}
\]
In the last line we used \eqref{wt:Fsmall}, the bound for $2dc$
and $(.5+3d)v-(.5+d)\omega\ge0$.

Separate into positive sums before absorbing $f_1^2$. On the
image retain the condition
\[
 f_1^2\mid u,\qquad (f_1,p_1)=1,\qquad q_{f_1}=U^{\nu+o(1)},
 \qquad f_1\ \text{squarefree}
\]
for some $f_1$. The decompositions at each product can be ordered
independently of the free variable, at divisor multiplicity.
Multiplication by $f_1^2$ also has divisor multiplicity.
This keeps the common tests and the fixed omissions.
After subtraction of $4c$ the lower exponent is
$H_1-Y+\widetilde b/2-G_1$, with
\[
 \begin{aligned}
 G_1&=\gamma_1-2dc+d\widetilde b-3.5v+\omega/2-d(3v-\omega)\\
    &\le A_b-\eta+3x<.000105 .
 \end{aligned}
\]
Keep $D$ as an upper length. For a shortening $\Delta\ge0$
from prime length $T_1+\widetilde b$ write $B_1=\widetilde b-\Delta$,
$G'_1=G_1-\Delta/2$. Exceptional pairs have exponent at most
$.96H_1<H_1-Y$ since $D+T_1+\widetilde b<H_1$, $H_1>.75$.
By \eqref{VC:n20f:parts}--\eqref{VC:n20f:back} the upper exponent
is $H_1-Y+(B_1)_+/2+3x$. Thus
\[
 B_1\ge\widetilde b-2G_1-6x>.0077,\qquad -3x\le G'_1\le G_1 .
\]

Take a contributing class on this image, retaining all its
representatives after projection. Denote its data by primes.
Only in the upper estimates for the positive sum use $L=0$.
By \eqref{VC:n20f:basic}
\[
 3.5v'\le Y/2+G'_1+2x\quad\text{or}\quad
 5v'\le Y-B_1/2+G'_1+2x .
\]
Thus $v'<.0023$, $Y-v'>.004$, $S_1-6v'>.03$,
$S_1/6>Y/2+G'_1$. Also $S_1-6v'<.30(H_1-6v')$.
By \eqref{VC:n20f:loss} and $0\le d'\le.5$,
\[
 \begin{gathered}
 3v'+d'B_1\le G'_1+5x,\qquad d'<d_+,\quad v'<.000036-20\varepsilon,\\
 3v'-5x\le\gamma':=G'_1-d'B_1\le(d_+-d')b-\eta+3x .
 \end{gathered}
\]
Indeed $3v'\le.000105+5\varepsilon$ and
$d'\widetilde b\le G_1+5x<A_b$. The term due to shortening is $-(.5-d')\Delta\le0$.
Take $n_1=H_1-2Y$ in \eqref{VC:n20f:choice}. Indeed
$D<n_1<H_1-v'$, $T_1-B_1>x$ and
\[
 (S_1-6Y)/4-G'_1-d'(T_1-B_1)>
 .0005-.000105-.008(.0455)>\eta/2 .
\]
Put $Z_*=D+T_1+B_1$ in \eqref{VC:n20f:choice}, decreasing
$J_*$ from $H_1/2+S_1/4-Y/2-G'_1-v'$ by the excess of the
preceding left side over $\eta/2$. Round at $n'=D+x\lfloor(n_1-D)/x\rfloor$
and append $(n'-D-T_1-B_1)/x$ copies. For ordinary length
$D'\le D$ the actual total length is $D'+n'-D\le n'$,
and the upper estimates are nondecreasing in this length.
Only for the estimate of $g'$ restore the primes omitted at
$b'_6$, keeping the omissions at $b_6$ and every fixed omission.
As $(f_1p_1)^2\mid up_1^2$, removal of the sixth root and
\eqref{VC:n20f:op}--\eqref{VC:n20f:upper} give
\begin{equation}\label{wt:Fimage}
 \begin{aligned}
 Y+\nu-v'&\le Q'\le
 \max\{2Y+4G'_1+4n_1d'-14v'+8x,\ 2Y-6v'-2B_1\}<.055,\\
 g'&\le Q'/2+n_1d'\le Y+2A_b+3N_1d'+4x .
 \end{aligned}
\end{equation}
The lower bound on $\nu-Y$ excludes the second alternative
and forces $d'>d_-$.

\textit{The second square.}
For $y\in[d_-,d_+]$ put
\[
 R_2(y)=\frac{A_b-by+10^{-7}}{4D_+-2y},\qquad
 C_2=\max\{.0004,R_2(d')\},\qquad
 c_2=x\lfloor C_2/x\rfloor,\qquad b_2=4c_2 .
\]
Here $D_+\ge.00529$, $d_+<.008$, and the tests give
$2D_+b>A_b+10^{-7}$. Thus the denominator is positive and
$R_2'(y)=2(A_b+10^{-7}-2D_+b)/(4D_+-2y)^2<0$.
Define
\[
 c_{2m}=\begin{cases}
 .003145-1.1t_d,&r<.0061,\\
 .00311-t_d,&.0061\le r<.007,\\
 .00306-.26(r-.007)-.8t_d,&.007\le r<.0074,\\
 .00302-.71t_d-.48(r-.0074),&r\ge.0074 .
 \end{cases}
\]
We verify $c_{2m}>\max(.0004,R_2(d_-))$ after multiplication
by $4D_+-2d_-$. In particular
\[
 .00039<c_2\le C_2\le c_{2m}<.0034 .
\]
Write $\omega'=\log_U q_{(p_1,b'_6)}$. The length outside
$p_1/(p_1,b'_6)$ is $\nu'=Q'-Y+\omega'\ge\nu-v'>.0198-.000036$.
The single primes have available length $Y-v'-\varepsilon>.0034$.
We have $b_2>3v'$ and
\begin{equation}\label{wt:Fretain}
 \begin{aligned}
 2d'c_2+(D_+-d')b_2&=(4D_+-2d')c_2\\
 &\ge A_b-bd'+10^{-7}-4D_+x>\gamma'+\eta .
 \end{aligned}
\end{equation}
This holds for either sign of $D_+-d'$.

Assume
\begin{equation}\label{wt:Fsecond}
 g'\le S_1/2-(5+4D_+)c_2=S_1/2-3c_2-(.5+D_+)b_2 .
\end{equation}
Apply the preceding transformation with
$(H_1,S_1,Y,v',Q',B_1,\omega',d',\gamma',c_2,b_2,D_+)$
in place of $(H,S,w,v,Q,B',\omega,d,\gamma_1,c,b,d_+)$.
Prescribe the factorization anew on the actual support, keeping
all previous omissions and the one at $b'_6$. Now
\[
 t_2=x\lfloor(B_1-2c_2+3v'-\omega')/x\rfloor,\qquad
 \widetilde b_2=B_1+2c_2+3v'-\omega'-t_2\in[b_2,b_2+x).
\]
We have $0<t_2<T_1+B_1$ since $B_1-2c_2>.0077-2(.0034)>x$, $3v'<T_1$,
and $H_1-6v'-2Q'>4c_2$.
The first zero frequency is excluded by $\nu'>c_2+.000105$
and the second by \eqref{wt:Fsecond}, with difference
at least $\eta-2x$. After separation retain the new outside
radical of length $\nu'$ as a square divisor coprime to the
new auxiliary ideal. At this point we may drop the previous
existence condition. The same divisor bound applies.

Write
\[
 H_2=H_1-6v'-6c_2,\quad S_2=H_2-D,\quad
 Y_2=Y-\omega'-c_2,\quad T_2=S_2/2-Y_2 .
\]
Thus
\[
 \begin{gathered}
 .00606<Y_2<.0138,\qquad S_2<.091,\qquad
 S_2-6Y_2=S_1-6Y-6(v'-\omega')>.00178,\\
 T_2\ge T_{10}-2c_2-3v'>.0239-2c_2-.000108>.016,\qquad
 n_2=H_2-2Y_2\le n_1<N_1 .
 \end{gathered}
\]
The new deficit is
\[
 G_2=\gamma'-2d'c_2+d'\widetilde b_2-3.5v'+\omega'/2-d'(3v'-\omega')
 \le D_+b_2-\eta+3x<.000090 .
\]
Again $H_2>.75$ and $D+T_2+\widetilde b_2<H_2$. Removing
exceptional pairs and allowing shortening $\Delta_2\ge0$ gives
\[
 B_2=\widetilde b_2-\Delta_2\ge\widetilde b_2-2G_2-6x>.00137,
 \qquad -3x\le G'_2=G_2-\Delta_2/2\le G_2 .
\]
The same count alternatives on the second image give
$v''<Y_2/5+.000019$, since $.2Y_2>G'_2+2x$ and
$5(.000019)>G'_2+2x$. Consequently $Y_2-v''>.004$,
$S_2/6>Y_2/2+G'_2$ and
\[
 .03<2(.016)+.8(.00606)-.000114<S_2-6v''<.30(H_2-6v'').
\]
By \eqref{VC:n20f:loss}
\[
 \begin{gathered}
 3v''+d''B_2\le G'_2+5x,\qquad d''<D_+,\quad v''<.000031,\\
 3v''-5x\le\gamma'':=G'_2-d''B_2\le(D_+-d'')b_2-\eta+3x .
 \end{gathered}
\]
Repeat the choice, rounding and count with $n_2$, restoring
only the primes omitted at $b''_6$ for the count, since $D<n_2<H_2-v''$,
$T_2-B_2>x$ and
\[
 (S_2-6Y_2)/4-G'_2-d''(T_2-B_2)>
 .000445-.000090-.0065(.0455)>\eta/2 .
\]
The analogue of \eqref{wt:Fimage} now reads
\[
 \begin{aligned}
 Y_2+\nu'-v''&\le Q''\le
 \max\{2Y_2+4G'_2+4n_2d''-14v''+8x,\ 2Y_2-6v''-2B_2\}<.055,\\
 g''&\le Q''/2+n_2d''\le Y_2+2D_+b_2+3N_1d''+4x .
 \end{aligned}
\]
Set
\[
 D_-(q)=\frac{Z_c-.000036+(1-16D_+)q}{4N_1}.
\]
Since $Z_c-.000036=4(N_1d_-+A_b)>0$ and $16D_+<1$,
$D_-(q)>0$ for $q\ge0$. Moreover
\[
 \nu'-Y_2\ge \nu-Y+c_2-v'\ge Z_c+c_2-v'
 >4(N_1D_-(c_2)+D_+b_2)+20\varepsilon
\]
by the strict upper bound for $v'$. Thus $D_-(c_2)<d''<D_+$.

\textit{The third prescribed product.}
On this class choose
\[
 x\le c_3=x\left\lfloor\frac{\gamma''+\eta}{2d''x}\right\rfloor
 \le 2(D_+/d''-1)c_2+3\varepsilon/(2d'')<.0042 .
\]
The lower bound uses $\gamma''\ge-5x$. For the upper bound and
the ensuing convexity argument we verify, for $0\le q\le c_{2m}$
and $a=D_-(q),D_+$,
\begin{equation}\label{wt:Fthird}
 \begin{aligned}
 D_+&>D_-(q),\\
 .0042D_-(q)&>2(D_+-D_-(q))q+3\varepsilon/2,\\
 a(T_{10}-2q-.000108-8D_+q-4\varepsilon)
 &>3\{a^2N_1+2(D_+-a)q+3\varepsilon/2\}.
 \end{aligned}
\end{equation}
Both $Y_2-v''-\varepsilon$ and $\nu'-v''$ exceed $.0042$.
We have $4d''c_3>2\gamma''+13\varepsilon$ and
\[
 \begin{gathered}
 H_2-6v''-2Q''>4c_3,\qquad S_2-6Y_2>6v''+2x,\\
 c_3<.35T_2,\qquad 2c_3+2v''+10\varepsilon<.96T_2,\qquad
 T_2-2c_3-3v''>.007507>3\varepsilon .
 \end{gathered}
\]
These inequalities replace the use of $T>.04$ in the proof of
Lemma~\ref{qr21:Fpartial}. Retaining the omissions at all sixth
roots, we get
\[
 g''>S_2/2-3c_3,\qquad
 T_2<8D_+c_2+4x+
 3\{N_1d''+2(D_+/d''-1)c_2+3\varepsilon/(2d'')\}.
\]
The right side is convex in $d''>0$. At both endpoints
$D_-(c_2),D_+$ it is less than $T_{10}-2c_2-.000108$
by \eqref{wt:Fthird}. This contradicts the lower bound on $T_2$,
and excludes \eqref{wt:Fsecond}.

Write $K=5+4D_+$, $T_b=T_{10}-2A_b-4\varepsilon$.
Combining $g'>S_1/2-Kc_2$ with \eqref{wt:Fimage} yields
\[
 T_b<3N_1d'+K C_2 .
\]
The case $C_2=.0004$ is impossible, since
$b(T_b-.0004K)>3N_1 A_b$ and $d'<A_b/b$.
For $C_2=R_2(d')$ multiplication by $4D_+-2d'>0$ gives
$P(d')<0$, where
\[
 P(y)=6N_1y^2+(Kb-2T_b-12N_1D_+)y+4D_+T_b-K(A_b+10^{-7}).
\]
But
\[
 24N_1\{4D_+T_b-K(A_b+10^{-7})\}-(Kb-2T_b-12N_1D_+)^2>0 .
\]
Thus $P(y)>0$ for all real $y$. This contradiction excludes
\eqref{wt:Fsmall}. We have proved
\begin{equation}\label{wt:Fres}
 Q\ge2(g-nd)>s_*-6r-4\rho_R-6c_f-b-2A_b-2d\bar n_R .
\end{equation}
Use the choice of $\rho_R,A_b$ belonging to the original class.
The four comparisons of \eqref{VC:n20f:gaps} give the contradiction
in both cases, as for the lower bounds $Q_s,Q_d$.

\textit{Rational verification and conclusion.}
Use the normalized Bernstein coefficients of
Section~\ref{pnew:ordinary} after clearing the positive
denominators as in Section~\ref{qr21:Farithmetic}.
Integrate $f(2+\beta')$ piecewise with the new joins.
For the linear trial on $[.0268,.03313]$ retain the auxiliary
numerical tests of Section~\ref{nq:ordinary}, using only $.04c'$
in the integral. Test $F_a(d_0)$ and $C_0(a)$ on this first interval
and the 81 subsequent closed intervals. On the positive range put $d=uf(a)$ and split
at $.01705,.0266,a_1,.0352,a_t,.036,a_+$.
Use the endpoints of $[0,.001945]$, $[0,.01554]$, $[0,.00130]$
for $\rho,k,v$ in the preliminary estimates. For \eqref{qr21:Fqa}
use $k'=0,.01554$ and $C_f=0,\min(a-a_F,.00775)$.
The small-$G_0$ test is unchanged. For $d=ud_c$ and the divided
difference divide each interval with successive endpoints
$.03060,a_1,.0352,a_t,.036,a_+$ into eight equal parts.
For $\mathcal L(a,d_a)$ replace just the last eight parts by
$[.036,a_b]$. For $\mathcal L_2$ at $z=d_c,d_a$ put
$L_z=1-2z$ and test the three expressions
\[
 L_z\{\mathcal L_1(a,z)-2001\varepsilon\}+12zX,\qquad
 X\in\{.0043L_z,L_z S_b/3,L_z s_*/6-2z(N_0-2zV)\}.
\]
For the divided difference multiply by $(1-2d)(1-2d_c)$.

On the same eighths test $B_i(J_*)<.80$ with $W_*$ and
$\Psi_a(d;X)>.70m$ with $X=W_*+.00155$ for $d=ud_c$,
$0\le u\le1$. Test the second lower bound of \eqref{wt:Fpair}
on all these intervals for the same $d$. For the first use
$d=ud_c$ if the right endpoint is at most $.034$, and
$d=.0095u$ otherwise. For the third take all intervals with
right endpoint greater than $.034$ and $d=ud_c$. Use $k=0,.01554$
and check the constant and three coefficients in $v,h,\rho$
as in Section~\ref{qr21:Farithmetic}.

The return uses the successive endpoints
\[
 \begin{gathered}
 0,\ .004,\ .005,\ .0054,\ .00565,\ .00585,\ .0061,\ .0065,\\
 .00655,\ .0066,\ .0068,\ .007,\ .0072,\ .0074,\ .0078,\ .0082,\\
 .0087,\ .009,\ .0095,\ .01,\ .01047,\ .01294 .
 \end{gathered}
\]
On each closed interval use its interior formulas. Test
$0<d_R\le d_T<f_R$, with $d_R<d_T$ on $\mathcal J$, and
the two bounds involving $2d_T$. Use $d=uf_R$ for preliminary
and upper estimates, $d=ud_R$ for $Q_d$ when $r<.0074$,
$d=d_T+u(f_R-d_T)$ for $Q_s$ and $d=d_R+u(d_T-d_R)$ on
$\mathcal J$ for \eqref{wt:Fprescribe}. Take the endpoints and
the triangle of Section~\ref{pnew:ordinary} with the new bounds on
$E,L,k_R,v$. For $Q_s$ multiply the differences by $d$.
Here $u$ parametrizes the interval of $d$ independently of $u_c$.
For each interval in $\mathcal J$ evaluate \eqref{wt:Fprescribe}
and all subsequent tests twice, once for each choice in
\eqref{wt:Fsplit}. In particular use the corresponding
$\rho_R,A_b$ in \eqref{wt:Fres} before testing the affine
coefficients in $v,h,L,k_R$ at $E=0,.00119$.
In \eqref{wt:Fthird} each difference $P(q)$ is quadratic or
linear in $q$. Before taking the coefficients in $r,d$ as above,
test the three expressions
\[
 P(0),\qquad
 2P(c_{2m}/2)-\tfrac12\{P(0)+P(c_{2m})\},\qquad P(c_{2m}).
\]
These are the Bernstein coefficients of degree two on
$[0,c_{2m}]$. For $R_2$ use the tests
\[
 2D_+b-A_b-10^{-7}>0,\qquad
 (4D_+-2d_-)c_{2m}-A_b+bd_--10^{-7}>0 .
\]
Check the two final comparisons with $T_b$ by direct substitution.
Strict lower bounds for the cleared differences are
\[
 \begin{array}{lr}
 \text{Comparisons with }Q_a,Q_b,Q_c,Q_e,\ Q_d+.00040&.000143\\
 (1-2f)A_a(f)&1.08\cdot10^{-7}\\
 (1-2f)F_a(f)\text{ on the small-$G_0$ interval}&.000300\\
 \mathcal L_2\text{ and the divided difference}&.0000447\\
 \text{First and third cases of }\eqref{wt:Fpair}&.000541,\ .0000940\\
 \text{Return, upper estimates}&.00556\\
 \text{Return, }Q_d&.000244\\
 dP(Q_s)&.00000449\\
 \text{Return, }\eqref{wt:Fres}&.00304\\
 \text{Incidence inequalities}&.000123\\
 \eqref{wt:Fthird}\text{ at the three coefficients}&.000000119
 \end{array}
\]
After cancelling $r$ we obtain $2I_R(r)/r>p_R-q_Rr$ with
continuous extension at zero. Finally
\[
 I_R(.01294)=\frac{34321380096782101743}{78125000000000000000000}
       >C+.00000531+10\varepsilon .
\]
Thus $-3x\le G^\dagger\le C-I_R(.01294)+(2+p_R)xf_R(0)<-3x$
on the last return. This contradiction proves the estimate.
The choices of $c,b,d_-$ use only the original class, that of
$c_2$ uses the first image and that of $c_3$ the second image.
Each precedes the next common test and summation. The number
of additional choices is bounded at fixed $x$, so the uniformity
argument of Section~\ref{tr:ordinary} applies.
\end{proof}

\subsection{A weighted sum of the preceding prime deficits}\label{wt:inverse}
In this subsection we improve the sum of prime deficits used in
Section~\ref{tr:inverse}. At each single designation we estimate
the preceding sum with a weight depending on the current length.
The resulting lower bound for the individual deficit allows us
to use a larger polynomial on $[K,a_b]$ in the proof of
Lemma~\ref{qr21:Iaccumulate}.
We combine this estimate with Section~\ref{wt:ordinary} in
the continuous comparison of Section~\ref{wt:continuous} and in
the proof of Theorem~\ref{wt:bound} in Section~\ref{wt:integer}.

\begin{lemma}[The inverse moment by a weighted sum of prime deficits]\leavevmode\label{wt:I}
\resultmark{Lemma}{The inverse moment by a weighted sum of prime deficits}
Assume the results listed in~\ref{hyp:v4}. Use the field
$\mathbb K\supset\mu_{12}$, characters, sums and tests of
Lemma~\ref{qr21:I}. Fix
\begin{equation}\label{wt:Irange}
 \begin{gathered}
 Q_- = .00165611\le Q\le .00165614=Q_+,\qquad \Gamma_I=Q,\\
 \Xi_I(Q)=.232835102-1.831(Q-.001655515),\qquad
 a_I=K=.009,\qquad \epsilon_I=10^{-8}.
 \end{gathered}
\end{equation}
For
\[
 \begin{gathered}
 s\ge .213,\qquad .001\le\gamma\le Q,\qquad s+4\gamma\le\Xi_I(Q),\\
 D_0=1-s,\qquad G_0=s/4-11/204+\gamma,\qquad
 z_c=3s/2-2G_0-\epsilon_I ,
 \end{gathered}
\]
take $0<x\le X=10^{-10}$ and multiples $z_0,a_0$ of $x$ with
$|z_0-z_c|\le2x$ and $0\le a_0\le K$. Put $z_{\rm in}=z_0-2a_0=n_0x$.
Then \eqref{qr21:Igoal} holds with the uniformity of Lemma~\ref{tr:I}
for each fixed $Q$. In particular \eqref{wt:parameters} uses
\[
 Q=.00165612295917,\qquad \Xi_I(Q)=.23283398882675973 .
\]
\end{lemma}

\begin{proof}
We give the changes in the proof of Lemma~\ref{tr:I}.
Write $\Gamma=\Gamma_I$, $\Xi=\Xi_I(\Gamma)$, reserving $Q$
in the moment calculations for the local length of
Section~\ref{qr21:inverse}. Put
\[
 \begin{aligned}
 s_b&=\Xi-4\Gamma,&s_{\max}&=\Xi-.004,&\tau&=.16666666,\\
 a_*&=\tau s,& A_*&=.03815,&N_0&=.93317079,\\
 b_*&=s-2G_0-.000000011-2a_*,&&&\delta&=.0582516 .
 \end{aligned}
\]

\paragraph{The initial lengths.}
In \eqref{qr21:Ivertices} use $z_0=z_c\pm2X$ at
\[
 (.213,.001),\quad (.213,\Gamma),\quad (s_b,\Gamma),\quad
 (s_{\max},.001)
\]
for $\Gamma=Q_-,Q_+$. The comparisons are affine, including
the dependence of each vertex on $\Gamma$. We obtain
\[
 \begin{gathered}
 .03549<a_*<A_*,\quad G_0<.004293,\quad .14001<b_*<.1455,\quad
 a_*-2G_0-7X>.02912,\\
 s/4-a_*/2-G_0>.03340,\quad 7s/12-a_*/2-2G_0>.10451+3X,
 \end{gathered}
\]
and, in the order of \eqref{st:Ivertices},
\[
 \begin{array}{l|r}
 \text{Expression}&\text{Strict lower bound}\\ \hline
 b_*-2G_0-.13364&1.85\cdot10^{-5}\\
 z_0-3a_*-2G_0-6X-.20904&2.17\cdot10^{-5}\\
 N_0-.892156873-2\gamma-a_*&7.22\cdot10^{-8}\\
 D_0+z_0-3a_*-.9914224&3.72\cdot10^{-6}\\
 (z_0-s/2-2G_0)/2-K&.09553\\
 3s/4-z_0/2-G_0&4.8\cdot10^{-9}.
 \end{array}
\]
In particular $z_0-3K>.29053$, so \eqref{v4tra:for} applies
for $a_0>0$ with the same exclusion of the two origins.
Also $(a_*^2-K^2)/(2N_0)>.000593$ at $s=.213$ and hence throughout.

\paragraph{Two polynomials and the choice of length.}
In \eqref{qr21:Ipoly} take the present $N_0,\delta$,
$u_b=.00901$, $a_b=.03747$ and $v_0=.0377$. Put
\begin{equation}\label{wt:Ipoly}
 \begin{aligned}
 Q_0(u)&=.55831075-.47785u-1.69563u^2+3.932u^3,\\
 Q_1(u)&=.62344+1.882u-10.2u^2-20u^3,\\
 p_0(u;v)&=u\{Q_0(u)+(v-v_0)Q_1(u)\},\\
 p_1(u;v)&=p_0(u;v)+u(.000625u-.000005125).
 \end{aligned}
\end{equation}
In polynomial comparisons $v=a_*$ and we abbreviate
$p_j(u)=p_j(u;a_*)$. Keep
\[
 \begin{aligned}
 N(u)&=N_0-v+u,\qquad C(u)=\delta+4(v-u),\\
 I(u)&=\frac{u^2-u_b^2}{2N_0}
          +\frac{(u-u_b)^2(u+2u_b)}{6N_0^2}.
 \end{aligned}
\]
On $[.03549,A_*]\times[0,A_*]$ in $v,u$, the Bernstein
coefficient test following \eqref{qr21:Ipbound} gives, for $j=0,1$,
\[
 .536<p_j/u<.559,\quad .513<\partial_u p_j<.559,\quad
 .623<Q_1<.680 .
\]
Here and below use polynomial quotients at zero. The bidegrees
are $(1,3),(1,3),(0,3)$, respectively. In bidegree $(4,12)$
all coefficients of
\begin{equation}\label{wt:Ifirst}
 \{u/2+\mathcal D(u,p_0(u),I(u))-N(u)p_0(u)\}/u
\end{equation}
exceed $5.45\cdot10^{-8}$, with $\mathcal D$ in
\eqref{qr21:Ipbound}.

At every single designation put $d_i'=\min\{d_i,p_1(a_i)\}$.
If $K\le a_i<a_b$, choose $Y_i$ and $R_{i+1}^*$ by
\eqref{qr21:IchooseY}. At all other single designations
take $Y_i=2x$ and $R_{i+1}^*=R_i^*$. Complementary operations
leave $R_i^*$ unchanged. Write $P_{\max}(u)=p_1(u;A_*)$.
We have $P_{\max}(a_b)<.0202$, hence $0\le R_i^*\le.521x$.
The summation by parts of \eqref{qr21:Iextra} and termwise
integration now give
\[
 \begin{aligned}
 0\le\mathcal L
 &\le4\int_K^{a_b+X}P_{\max}(u)
       \{1-2P_{\max}(u)+4P_{\max}(u)^2\}\,du\\
 &<.00140232<.00141 .
 \end{aligned}
\]
In particular the upper bound $.00141$ used in the mixed
product holds before estimating any individual $d_i$.

\paragraph{The forward comparison.}
With \eqref{qr21:Imaintain} we have
$B-2G>.13364-3(.01898)>.074$ provisionally and
$B-2G>.13364-3(.00860)>.107$ after applying
\eqref{v4tra:short} and \eqref{v4tra:long}.
In \eqref{qr21:Iforwardcut} we have $z>.20904-5r$ and
\[
 .20904-5(.00860)-9(.01038)-3X>.07261 .
\]
For the mixed product use $n'$ of Section~\ref{st:inverse}
with the present $N_0,\delta$. Indeed
\[
 \begin{gathered}
 N_0+\delta=.99142239<.9914224<D_0+z_0-3a_*,\\
 D_0+z_0-3a-\nu>.9914224-6r+3t,\qquad
 \frac{3(.004293+3X)+.02036(\delta+4A_*+.00141)}{1-2\cdot.02036}<.02 .
 \end{gathered}
\]
With $N_1$ as there we have $N_1+2q-x<n'\le H$.
The mixed comparison \eqref{qr21:Imixed} gives
$2.5q\le H/2-J_a+r\le.5$, whence $N_1-10^{-8}>.4177$.
Take the pure power of length $n\in x\mathbb Z\cap(N_1-10^{-8},N_1)$.
The common strict difference in the two comparisons remains
$13/102000000000$.
For $D>M$ take in the nine intervals of \eqref{qr21:Istrips}
\[
 C_1=.10451-2r_1,\quad Z=.20904-5r_1,\quad N=N_0-5r_0,\quad
 E_0=C_1+(Z-N)d_\circ .
\]
The differences $.96E_0-A_*/2-.004293-N'd_\circ$ exceed
$.03361,.03425$ for $N'=N_0,N$, respectively. This gives the
first shift \eqref{qr21:Ifirstshift}. For $g_0=0$ the $18$ pieces
of \eqref{qr21:Ipiece} give differences greater than $.04326$
in the last comparison of \eqref{qr21:Iends} at the endpoints
and greater than $.04653$ in \eqref{qr21:Iinteger} after division
by $A_m+B_m$ at the $114$ integers. The first five endpoint
differences in the last table of Section~\ref{tr:inverse}
exceed $.07797,.15820,.44935,.02231,.06782$, respectively.
Also the five differences from $u_0>0$, $u_3>u_0$,
$H_-/2-J>u_3$, $N>Z$ and $.5>M_0$ exceed $.03289$, and
$C_1-u_3/6>.06$. Hence Lemma~\ref{qr21:Iorder} excludes $D>M$.

For $D\le M$ both
\[
 \tfrac78(.04874)-A_*/2-.004293-.02036N_0-2X,\qquad
 \tfrac78(.026624)-.004293-.02036N_0-2X
\]
exceed $3.64\cdot10^{-6}$ and
$\tfrac87\{.5+5(.02036)+.55(N_0-5\cdot.00860)\}>1.24$.
Thus \eqref{qr21:Ishort} gives $Q+4v<.04874$ and
$c+3v\le.026624-1.24r-3w/7$ as before. This proves
\eqref{qr21:Ifrontbounds} with the same block comparisons.

\paragraph{Choice between the two designations.}
Put $A(d)=1+2d+4d^2$ and replace $N^\flat$ in
\eqref{qr21:Isharpg} and \eqref{qr21:Ichoice} by
\begin{equation}\label{wt:Isharp}
 N^\sharp(u,d)=N(u)-2A(d)\{\mathcal I+d(C(u)+\mathcal L)\}.
\end{equation}
Indeed $N_0-5r-t=N(a)-4r$, $C(a)-5r=\delta-r+4t>0$.
For $d\le d_c(r)=.02036-.55r$ we have
\[
 A(d)\le(1-2d)^{-1},\qquad 4>10dA(d),\qquad
 \mathcal E\ge A(d)\{\mathcal I+d(C(a)-5r+\mathcal L)\}.
\]
Thus
\[
 \begin{aligned}
 N_0-5r-t-2\mathcal E-2q
 &\le N^\sharp(a,d)-(4-10dA(d))r-2q\\
 &\le N^\sharp(a,d)\le N^\flat(a,d).
 \end{aligned}
\]
In particular $g\le Q/2+N^\sharp(a,d)d$.

End the designations if $t<x$. Otherwise test
\[
 d\le d_c(r),\qquad N^\sharp(a,d)d<w/2-L,\qquad h\ge x .
\]
If all three hold, \eqref{qr21:Ishort} with the new bound
on $g$ gives $h\le(8/7)(G+2x)+w/7<.01038$. Use the
complementary divisor for $h\le t$, and end the designations
for $h>t$. If a test fails, designate one more prime.
The origin comparisons following \eqref{qr21:Ichoice} hold
for these choices. For a single designation the first origin
is at most $H-w+x$ and for the second we have
\[
 F+(.5+d_i)Y_i-x
 \ge F+R_{i+1}^*-R_i^*>0 .
\]
For the complementary operation take $\ell=x\lfloor9h/x\rfloor$.
Since $8h\le\ell\le9h<.09342$ and $B-2G>.107$,
\[
 (B-2G-\ell)/2+4v+c>0,\qquad F+\ell/2-2v+2y-4c>0 .
\]
Here $v$ denotes the sixth-root length. Hence
\eqref{qr21:Imaintain} and \eqref{qr21:Imonotone} persist,
including after shortening.

\paragraph{The first individual estimate.}
In the polynomial comparisons put $v=a_*$, $D_2=1.133$,
$n=N_0-A_*$ and $V_*=L+e+x$ with the final $L,e$. Fix a
completed single designation $i$ with $d_i\le d_c(r_i)$ and
write $u=a_i$. With the sums in \eqref{wt:Isharp} taken
just before this designation,
\begin{equation}\label{wt:Iindividual}
 N^\flat(u,d_i)d_i\ge N^\sharp(u,d_i)d_i
 \ge w_i/2-L_i-x\ge u/2-V_* .
\end{equation}
Indeed if the second test holds we must have $h_i<x$.
Writing $Q_i,v_i$ for the local lengths $Q,v$ at this
designation, combine $g_i\ge w_i-L_i-v_i$ with
$g_i\le Q_i/2+N^\sharp(u,d_i)d_i$ and
$P_{c,i}/2=(Q_i-w_i+2v_i)/2\le h_i$.
The last inequality in \eqref{wt:Iindividual} follows from
$w_i=u-e_i$ and \eqref{qr21:Imonotone}.

The proof of \eqref{qr21:Icoarse} uses only $x\le Y_j\le2x$
and the bound with $N^\flat$ in \eqref{wt:Iindividual}.
Indeed the complete sum starts at $a_0\le K$ and
\[
 \frac{u_b^2-K^2}{2N_0}-.56A_*X-2(.00021)^2>8.29\cdot10^{-9}.
\]
With \eqref{wt:Ifirst}, the partial derivative estimates
preceding \eqref{qr21:Ilocal} give
\[
 R_1<.008327,\qquad R_2<.044471,\qquad
 \frac{1+.086R_2}{n-R_1}<D_2,\qquad d_i\ge p_0(u)-D_2V_* .
\]
For $j<i$ the same estimate holds at $a_j$ if
$d_j\le d_c(r_j)$. In the other case
\[
 d_j>d_c(r_j)\ge d_c(r_i)\ge d_i\ge p_0(u)-D_2V_*
     \ge p_0(a_j)-D_2V_* .
\]

\paragraph{Weighting the preceding designations.}
Assume $K\le u\le v$. For this fixed $u$ write
\begin{equation}\label{wt:Iplus}
 \begin{aligned}
 P(t)&=p_0(t;v),\qquad U_0=P(u),\qquad u_+=.009005,\\
 \Omega(t)&=(U_0-P(t))(2-4P(t)),\\
 I_+(u,v)&=2\int_{u_+}^{u}P(t)(1+\Omega(t))\,dt .
 \end{aligned}
\end{equation}
For $K\le t\le u$, $\Omega$ is nonincreasing,
$0\le\Omega(t)<.042$, and
\[
 (\tfrac12+P(t))\Omega(t)=(U_0-P(t))(1-4P(t)^2)\le U_0-P(t).
\]
We used $P(t)\le p_0(A_*;A_*)<.021$. Also $P(t)\le p_1(t;v)$
since $.000625K>.000005125$.

For $K\le a_j<u$ put $P_j=P(a_j)$ and take $\Omega_j=\Omega(a_j)$
if $a_j<a_b$, $\Omega_j=0$ otherwise. Set $\varepsilon=D_2V_*$.
We have $d_j,d_j'\ge P_j-\varepsilon$, $d_i\ge U_0-\varepsilon$.
If $a_j<a_b$, insertion in \eqref{qr21:IchooseY} gives
\[
 \begin{aligned}
 &Y_jd_j+(2x-Y_j)d_i+\Omega_j(R_{j+1}^*-R_j^*)
                  -2x(1+\Omega_j)(P_j-\varepsilon)\\
 &\quad\ge(2x-Y_j)\{U_0-P_j-(.5+P_j)\Omega_j+\varepsilon\Omega_j\}\\
 &\quad=(2x-Y_j)\{4P_j^2(U_0-P_j)+\varepsilon\Omega_j\}\ge0 .
 \end{aligned}
\]
The first line is also nonnegative for $a_j\ge a_b$ since then
$Y_j=2x$. The terms before $K$ contribute nonnegatively to
$\mathcal I_i+d_i\mathcal L_i$.

By summation by parts,
$\sum_{K\le a_j<u}\Omega_j(R_{j+1}^*-R_j^*)\le.042(.521)x$.
The integrand $P(t)(1+\Omega(t)\mathbf1_{t<a_b})$
has derivative bounded above by $.575(1+.042)<.6$ off its
possible downward jump. The first grid point at or above $K$
lies in $[K,K+x)$. Thus the excess of the doubled integral
over the doubled left sum, plus the preceding sum in $R_j^*$,
is at most
\[
 \{.6 A_*+2(.021)(1+.042)+.042(.521)\}X<X .
\]
The portion of the doubled integral suppressed above $a_b$ is
at most $2(.021)(.575)(A_*-a_b)^2$, since
$U_0-P(t)\le.575(u-t)$. For $u\ge u_+$,
\[
 2\int_K^{u_+}P(t)(1+\Omega(t))\,dt
 \ge K(u_+-K)>2(.021)(.575)(A_*-a_b)^2+X .
\]
If $K\le u<u_+$, the oriented integral $I_+(u,v)$ is nonpositive
since $1+\Omega(t)>0$ on $[u,u_+]$. As
$2D_2(1+.042)(A_*-K)<.086$, in either case
\begin{equation}\label{wt:Iweighted}
 \mathcal I_i+d_i\mathcal L_i\ge\max\{I_+(u,v),0\}-.086V_* .
\end{equation}

\paragraph{The second individual estimate.}
Put $\mathcal D_1(u,y,I)=2yA(y)\{C(u)y+I\}$. We claim that
\begin{equation}\label{wt:Isecond}
 N(u)p_1(u)\le u/2+\mathcal D_1(u,p_1(u),I_+(u,v)).
\end{equation}
Divide the right side minus the left side by $u$ as a polynomial.
In \eqref{wt:Iplus} we may integrate the three terms
\[
 P(t),\qquad P(u)P(t)(2-4P(t)),\qquad -P(t)^2(2-4P(t))
\]
separately. Thus $I_+$ has bidegree at most $(3,13)$ in $v,u$,
and the quotient has bidegree at most $(6,24)$. Subdivide
the two intervals at the indicated points
\[
 \begin{array}{c|ccccc}
 v&.03549&.037&.0375&.03815\\
 u&0&.009&.015&.026&.03815 .
 \end{array}
\]
On each of the twelve rectangles use the coefficient formula
following \eqref{qr21:Ipbound} in bidegree $(6,24)$.
Equivalently one can first recover the dependence on $v$ by
interpolation at the seven equally spaced points including the
ends. All Bernstein coefficients exceed $1.615\cdot10^{-7}$,
proving \eqref{wt:Isecond}.

Let $P_*=.559A_*$, $C_*=\delta+4A_*$ and
$I_{\rm hi}=1.042(.559)A_*^2$. Then $I_+\le I_{\rm hi}$.
For $0\le y\le p_1(u)$, $0\le I\le I_{\rm hi}$ and $u\le v$
we have $0\le C(u)y\le.559C_*^2/16$ and
\[
 \begin{aligned}
 0\le\partial_y\mathcal D_1&\le R_1
 =2\{(2+6P_*+16P_*^2).559C_*^2/16\\
 &\hspace{33mm}{}+(1+4P_*+12P_*^2)I_{\rm hi}\}<.008483,\\
 0\le\partial_I\mathcal D_1&\le R_2
 =2P_* A(P_*)<.044549,\qquad (1+.086R_2)/(n-R_1)<D_2 .
 \end{aligned}
\]
In \eqref{wt:Isecond} increase $I_+$ to $I'=\max\{I_+,0\}$.
By \eqref{wt:Iindividual},
\[
 N(u)d_i\ge u/2-V_*+
 \mathcal D_1(u,d_i,\min\{\mathcal I_i+d_i\mathcal L_i,I'\}).
\]
If $d_i<p_1(u)$, subtraction and \eqref{wt:Iweighted} imply
\[
 (n-R_1)(p_1(u)-d_i)\le(1+.086R_2)V_* .
\]
Including the case $d_i>d_c(r_i)$ by $r_i\le r$ as in
\eqref{qr21:Ilocal}, every completed single designation with
$a_i\ge K$ therefore satisfies
\begin{equation}\label{wt:Ilocal}
 p_1(a_i)-d_i'\le D_2V_*+(p_1(a_i)-.02036+.55r)_+ .
\end{equation}
We have used \eqref{wt:Iweighted} only to prove \eqref{wt:Ilocal}.

\paragraph{The final weighted sum and the tangent.}
For $p_{\rm end}(v)=p_1(v;v)$ the degree four test gives
$.541<p_{\rm end}'<.542$ on $[.03549,A_*]$ and
\[
 p_{\rm end}(.03774)<.02036,\qquad
 .041061<P_1=2p_{\rm end}(A_*)<.041062.
\]
In particular $P_1+.000070<.0416$, so the same triangle
estimate applies. More explicitly, for
$\Delta'=(a_*-.03774)_+$ and the weights $\varpi_i$ in the
proof of Lemma~\ref{qr21:Iaccumulate}, computed with $p_1$,
\[
 \begin{aligned}
 2x\sum_{K\le a_i<a}(1+\varpi_i)(p_1(a_i)-.02036+.55r)_+
 &\le2(1.041)(.55\Delta'+.05r)^2\\
 &\le.00077\Delta'+.000070r .
 \end{aligned}
\]
Here $\Delta'\le.00041$ and $r\le.00860$. Put
\[
 \begin{gathered}
 s_e=.2262655,\quad v_1=\tau s_e,\quad \xi=\tau(s_e-s)_+,\quad
 d_b=.02029,\\
 I_*(v)=2\int_K^v p_1(u;v)\,du-.00077(v-.03774)_+-.0004|v_1-v|,
 \qquad I_*=I_*(a_*) .
 \end{gathered}
\]
Termwise integration gives
\[
 I_*(v_1)>.00073034130,\qquad
 2\int_K^{a_b}\omega(p_1(u;v_1))p_1(u;v_1)\,du>.00000861756 .
\]
Since $|(y\omega(y))'|<.043$ on $[0,.0202]$ and
$\partial_v p_1\le.72A_*$, the term $.0004|v_1-v|$ covers the
same displacement as in \eqref{st:Iintegral}. For $K\le a_i<a$
use \eqref{wt:Ilocal} in the summation by parts following
\eqref{qr21:Ilocal}, with $(.5+p_1)\omega(p_1)\le d_b-p_1$
on the support of the weight. The indices below $K$ have $Y_i=2x$
and nonnegative contribution. In view of
\[
 2D_2\{A_*-K+.041(a_b+X)\}<.071,\qquad
 .6A_*+.05+.071+.041(.521)<.2 ,
\]
including the first partial interval of length at most $x$,
we obtain
\[
 \mathcal I+d_b\mathcal L\ge
 I_*+.00000861756-.0416(r+t)-.071(L+e)-.2X .
\]
We have $0<I_*'(v)<.043$ on the smooth pieces, whence
$I_*\ge.00073034130-.043\xi$.

In \eqref{nq:Itangent} use
\[
 \begin{gathered}
 \iota=.0014779176<2(.00073034130+.00000861756-.2X),
 \qquad B_\delta=\delta+\iota,\\
 N_0+\delta-\frac{B_\delta}{(1-2d_b)^2}<R_t=.92653334,\qquad
 \frac{d_b^2(1-2d_b)(.00141)^2}{2B_\delta}<7\cdot10^{-9},\\
 \frac{2B_\delta d_b^2}{(1-2d_b)^2}+7\cdot10^{-9}<c_t=.00005343459 .
 \end{gathered}
\]
Thus $R_td\ge w/2-1.004L-P_c/2-c_t-.090\cdot.02036\xi$
for $d\le d_c$.

\paragraph{The maximum on the upper boundary.}
Set
\[
 \begin{gathered}
 W=.03771091,\quad b_0=.001382891,\quad
 A_0=.0006914399,\quad C_0=.000691440,\\
 \chi_0=.000008509,\qquad \chi=\min\{\xi,\chi_0\},\qquad
 E=e+r+y+\xi,\qquad E'=E-\chi .
 \end{gathered}
\]
For each $d'\in\{(a_*/2-c_t)/R_t,.02036\}$ we claim
\begin{equation}\label{wt:Imax}
 V=G_0-I_*-.00000861756+.2X+.2911\xi-.2474\chi
       -d'(b_*-b_0-X)<A_0 .
\end{equation}
As in \eqref{tr:Imax}, $V$ increases in $\gamma$.
On the upper edge $\gamma=\Gamma$ the one-sided derivatives
with respect to $s$ are bounded below by
\[
 \frac14-(.043+.292)\tau-
 \max\left\{\frac{.1455\tau+.03815(.5-2\tau)}{2R_t},
             .02036(.5-2\tau)\right\}>.1776 .
\]
On $s+4\gamma=\Xi$ we have $G_0$ constant, $I_*,b_*$ strictly
increasing, $d'>0$ nondecreasing and $.2911\xi-.2474\chi$
nonincreasing. Thus the maximum occurs at $(s_b,\Gamma)$.

At this vertex
\[
 \begin{gathered}
 .226209397625\le s_b\le .226209572555,\qquad
 a_*<.03774,\\
 .00000932<\xi<.00000936,\qquad \chi=\chi_0<\xi,\\
 I_*=2\int_K^{a_*}p_1(u;a_*)\,du-.0004\xi .
 \end{gathered}
\]
Since $p_1(u;v)$ has degree four in $u$ and degree one in $v$,
the two differences $A_0-V$ at the vertex have degree at most
six in $\Gamma$. For $j=0,\ldots,6$ put
$\Gamma_j=Q_-+j(Q_+-Q_-)/6$. Solve over the rationals
\[
 (A_0-V)(\Gamma_j)=\sum_{k=0}^6
 \binom6k(j/6)^k(1-j/6)^{6-k}B_k .
\]
These seven values determine the Bernstein coefficients on
$[Q_-,Q_+]$, using the constant $\chi_0$ in \eqref{wt:Imax}
at all seven points. In the two cases, respectively, we obtain
\[
 \min_k B_k>4.3748\cdot10^{-10},\qquad
 \min_k B_k>1.0163\cdot10^{-5}.
\]
This proves \eqref{wt:Imax} throughout the interval.

\paragraph{The provisional cutoffs.}
We have $v_1>W$, $(v_1/2-c_t)/R_t>d_b$ and
\[
 \frac{.00141/2+.090\cdot.02036(.1455+.00141)}{R_t}<.0011 .
\]
The inequalities on $m_*=1.004(.1455-b_0+.00141)/R_t$
preceding \eqref{nq:Ibefore} hold with the same bounds.
Hence \eqref{wt:Imax} gives \eqref{nq:Ibefore}
and \eqref{nq:Istart}. For $d\le d_c$ use
\[
 \begin{aligned}
 .29(e+r+\xi)+(4/11-.0795-.121)P_c+.769L
 &\le A_0+.2474\chi_0+10.121X\\
 &=.0006935460387\\
 &<\min\{.29(.0024),.163(.00427)\}.
 \end{aligned}
\]
Thus $e+r+\xi<.0024$, $h_0\le P_c<.00427$,
$H_0\ge1-6(.0024+.00427)>.948$ and
$w_0\ge W-.0024-2(.00427)-X>.0267$. In the proof of
Lemma~\ref{qr21:Istart} the two origin differences are at least
\[
 b_0/2-C_0>0,\qquad
 2(.0267)-3(.00427)-(b_0+3(.00427)+X)/2-C_0>0 .
\]
For $d>d_c$ the original $w_0>.02912$ and $H_0>.948$ suffice.
By the shortening rule and \eqref{qr21:Ireverse},
with $\beta=3/22$ and $\eta=10^{-8}$,
\[
 \begin{gathered}
 A_0+.1636X<C_0,\qquad B-2\mathcal G\ge b_0-2C_0-.082X>\eta,\\
 \mathcal G=G+\beta h_e\le C_0-.29E'-.0426\chi-.28h,\qquad
 G\le G_0-(D_0-D)/4 .
 \end{gathered}
\]
Here $h=h_0+\sum b'$, $h_e=(h_0-t)_++\sum(b'-y)$ with
$b'=c+v$ in \eqref{qr21:Irecycle}.

\paragraph{Transition between return cases.}
Retain \eqref{tr:Icutoffs}. At the first cutoff, above $W$
and immediately after the first step reaching $w\le W$,
the bounds $w>.0267$, $h<.00427$, $H>.948$ at entry and
$H\ge1-6(A_*+h-w)$ subsequently with unchanged $h$ give the
initial comparisons in Section~\ref{tr:inverse}. Also
\[
 s\le s_{\max}\le.228834012555<.228842 .
\]
Thus the proof of \eqref{qr21:Ireversecut} there, including
the comparison with $\bar D=\max\{D,D_0-.0205\}$ before the
selection, gives $D\ge D_0-.0205$ and $\mathcal G\ge-4x$.
For the selected sixth root $v<S/12$ we have
\[
 \begin{gathered}
 H-6v>(H+D)/2>(.774+1-.228842-.0205)/2>.76,\\
 (S-6v)/(H-6v)<.25 .
 \end{gathered}
\]
At every cutoff,
\[
 \begin{gathered}
 h+E'\le(C_0+4X)/.28<.00247,\\
 w_0\ge W-E'-h-\chi_0-X
     \ge W-(C_0+4X)/.28-\chi_0-X=.0352329709>.03510 .
 \end{gathered}
\]
Hence the cases in \eqref{tr:Icases} cover the required range.

Keep $\Delta=.0000008$, $l_i=W-(i+1)\Delta$ and the rule for
stopping of Section~\ref{tr:inverse}. Use the first applicable
case as there. The proof of \eqref{tr:Ipartial} retains
$E'=e+r+y+\xi-\chi$, since
\[
 -.29E'-.0426\chi+.0426E=-.2474E' .
\]
In passing to a later case let $w_p,h_p$ be the values of
$W_-,h_+$ in the preceding case. If $h\le h_p$, then $w_0<w_p$,
so $E'+h>W-w_p-\chi_0-X$. For the seven successive comparisons
the exact values of
\[
 10^{10}\big(C-C_0+\min\{.2569h_p,.2474(W-w_p-\chi_0-X)\}\big)
\]
are
\[
 9.1066,\quad10.3266,\quad9.0266,\quad3.2266,\quad
 7.2266,\quad2.2266,\quad2.2266 .
\]
Keep the sums of \eqref{qr21:IchooseReturn} throughout.
The initial error $.1636x$ was covered by $A_0+.1636X<C_0$.
For the entire sequence the errors in the proof of
\eqref{tr:Ipartial}, including the last interval of length at
most $x$, sum to at most $(.09+.16+.0426)x<.5x$.
Consequently, for $i<m$ and $w\le W-i\Delta$, and at stopping
with $i=m$ and $w<W-m\Delta+x$, we have
\[
 \mathcal G\le C_0-.2474E'-.2569h+.5x-T_i
            \le C+.5x-T_i\le G_i .
\]

The ordinates and all the $T_i$ in Section~\ref{tr:inverse}
are unchanged. Indeed the bisection uses only the data of
\eqref{tr:Icases}, $W,\Delta,X,\eta,\beta$ and the substitutions
\eqref{st:Isubst} with $H_-=.774$. It is independent of $\chi_0$
and $s_{\max}$. Thus the $349217$ return intervals satisfy the
same mixed, shift, order and complementary comparisons as there.
For either operation at $w\le W$ use the current case to obtain
$\mathcal G'\le\mathcal G\le G_i$ and then
\[
 w'/2\ge R_i/2>h_i^++G_i\ge h'+\mathcal G',\qquad H'>.774 .
\]
The remaining cutoffs and the two origin comparisons are
unchanged. This proves the induction including on a change of
case. By \eqref{tr:Icases}, $T_m-C-4.5X\ge1.10319672\cdot10^{-8}$,
contradicting $-4x\le\mathcal G\le C+.5x-T_m$ at stopping.
For fixed $\Gamma,x$ the same bounds on the number of operations
and on the moment orders as in Lemma~\ref{tr:I} give the stated
limiting estimate and uniformity.
\end{proof}

\subsection{The limiting comparison for the two moment estimates}\label{wt:continuous}
In this subsection we optimize the upper limit $Q$ in
Lemma~\ref{wt:I}. As in Proposition~\ref{tr:opt} we first allow
real lengths. Section~\ref{wt:integer} uses the rational parameters
in \eqref{wt:parameters} and the integral lengths.

\begin{proposition}\leavevmode\label{wt:opt}
\resultmark{Proposition}{The infimum for real lengths}
Add Lemmas~\ref{wt:F} and~\ref{wt:I} to the continuous comparison
of Proposition~\ref{tr:opt}, with $a_i,\epsilon_i$ as in
\eqref{wt:parameters}. The infimum of the admissible $B$ is
\[
 B_0-e_{\rm w}=.84751284557792797681998463666117313336\ldots ,
\]
where $e_{\rm w}$ is the unique positive root of the irreducible cubic
\begin{equation}\label{wt:cubic}
 \begin{aligned}
 P_{\rm w}(e)={}&225710105808843-3459661402394555600e\\
 &-2030845835816095423125e^2-72172086035484687656250e^3 .
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
Set $K_0=Y$ in Lemma~\ref{pnew:limit} and put
\[
 \begin{array}{c|cc}
 i&m_i&M_i\\\hline
 F&4&.231180\\
 I&5.831&.232835102+1.831(.001655515)
 \end{array}
 \qquad k_i=11/102-2a_i-\epsilon_i .
\]
Indeed
\[
 \gamma_I\le Q,\quad s_I+4\gamma_I\le M_I-1.831Q
 \quad\Longrightarrow\quad s_I+5.831\gamma_I\le M_I ,
\]
with equality only if $\gamma_I=Q$. Write
\[
 \begin{gathered}
 g_i=\frac{c+d(M_i+k_i)}{1+(m_i+2)d},\quad f_i=M_i-m_i g_i,
 \quad z_i=f_i+k_i-2g_i,\\
 H_i=Y+11(m_i+2)e,\qquad E=f_F+2f_I-23/34-6c .
 \end{gathered}
\]
Then $g_i=c+dz_i$ and
\[
 \begin{aligned}
 p'H_i f_i&=M_i p'(Y+22e)-m_i\{(55/102)eY+11ep'k_i\},\\
 1205273437500000000\,p'H_FH_I E&=P_{\rm w}(e).
 \end{aligned}
\]
The polynomial decreases for $e>0$ and has degree three and no
root modulo $43$. For the displayed truncation $b$ to $38$ places,
\[
 P_{\rm w}(B_0-b-10^{-38})>0>P_{\rm w}(B_0-b).
\]
On this interval $c,d,\rho$ increase, and $M_i+k_i>(m_i+2)c$.
Thus $g_i$ increases and $f_i,z_i$ decrease. Bounding the factors
at the endpoints, with $\lambda=.55\rho$, gives
\[
 \begin{gathered}
 c<.00009131,\quad .005003<d<.005004,\quad
 .00165612295916<g_I<.00165612295917,\\
 \Gamma_F-g_F>3.05\cdot10^{-7},\quad .001<g_i-\lambda,\qquad
 .213<f_i<f_i+4\lambda<.23,\quad .30<z_i<z_i+6\lambda<.33,\\
 d(1-6d)z_i-\rho-(1+6d)\lambda>
 \begin{cases}.00004828,&i=F,\\ .00005893,&i=I.\end{cases}
 \end{gathered}
\]

A star denotes evaluation at $e=e_{\rm w}$ and $K_0=Y$.
Fix $Q=g_I^*\in(.00165611,.00165614)$ and put
$\Xi_F=M_F$, $\Xi_I=M_I-1.831Q$. Now solve
\[
 f_i+4g_i=\Xi_i,\qquad g_i=c+dz_i,\qquad z_i=f_i+k_i-2g_i .
\]
At the root the values are unchanged. With this fixed $Q$,
decreasing $e$ slightly decreases both $g_i$ and gives $E>0$.
Choose $K_0<Y$ sufficiently close to $Y$ to preserve $E>0$,
$g_I<Q$ and the strict inequalities above.
For $u=1-t$, $0<h<E/3$ sufficiently small, put
$S_i=f_i+4\lambda u-h$, $\gamma_i=g_i-\lambda u$. Then
\[
 \begin{aligned}
 S_F+2S_I-T_*-6c(t)&=E-3h+.6\rho u>0,\\
 S_i+4\gamma_i&=\Xi_i-h,\\
 \gamma_i-c(t)-d(t)(S_i+k_i-2\gamma_i)&\ge6d^2h>0
 \end{aligned}
\]
by \eqref{nq:interp}. This proves sufficiency.

Conversely take $B_0-B>e_{\rm w}$. For the equal deficits at
$t=1$ in Proposition~\ref{qr21:Bopt}, the expansions of
$p\Delta c,Y\Delta d$ give \eqref{qr21:Bdirection} since
$35/204+3c_*<.172$ and $11-2d_*>0$.
In \eqref{qr21:Bvariation} take
$(A,L)=(M_i/m_i,1/m_i)$ for the present estimates. The subtraction
there is valid for any $0\le L\le1/4$. Thus $R_0\le0$ and
$z_0\ge z_i^*>.30$ for every allowed $Q$.
For the earlier estimates treated with $k\ge k_i$ in
Proposition~\ref{tr:opt}, including Lemmas~\ref{tr:F}
and~\ref{tr:I}, take
\[
 (A,L)=(.231140/4,1/4)\quad\text{on F},\qquad
 (A,L)=(.00165420,0)\quad\text{on I}.
\]
Again $R_0\le0$ and $z_0\ge z_i^*$ since $g_I^*>.00165420$.
For the remaining earlier estimates listed after
\eqref{qr21:Bvariation}, use $f_I^*+4g_I^*>.2328339$. Then
$z_0>.298$ and
\[
 R_0\le\begin{cases}
 -.000944/4+.005701(.005004)<0,&i=F,\\
 -.0002639/4+.00671(.005004)<0,&i=I .
 \end{cases}
\]
In all cases $0<D_1\le1$ and $z_0>.02(1+6D_1)$.
For the shorter products,
$.21318<(4(\alpha-c_*)-2)/(1+2d_*)<.21319$.
The two comparisons for $S_0$ in Proposition~\ref{qr21:Bopt}
and \eqref{qr21:Bvariation} therefore leave
$(f_F^*+6\Delta c,f_I^*)$ outside all strict exclusions.
The sum with multiplicities $1,2$ is $T_*+6c$, proving necessity.
\end{proof}

\subsection{The fixed number of prescribed primes}\label{wt:integer}
In this subsection we use the integer lengths of
Section~\ref{tr:integer} with the new parameters in
\eqref{wt:parameters}. In place of the limiting choice in
Proposition~\ref{wt:opt}, we fix
\[
 Q=\Gamma_I=.00165612295917,\qquad
 \Xi_I=.232835102-1.831(Q-.001655515)=.23283398882675973 .
\]
Thus $.00165611<Q<.00165614$, as required in Lemma~\ref{wt:I}.

Take $B=B_{\rm w}=.8475128455778937$, $J=3762350505$ and
$e=2797/3300-B$. As in Section~\ref{tr:integer}, put
\[
 \begin{gathered}
 Y=38/275+2e,\quad P=p'=102/275+10e,\quad \ell=11e/2,\quad
 K_0=Y-10^{-19},\\
 \kappa=K_0/J,\quad x_0=\kappa/P,\quad X=10^{-10},\quad b=.009165,\\
 c=55e/(102P),\quad d=2\ell/K_0,\quad
 \omega=d(1-6d),\quad \lambda=\ell/(2P).
 \end{gathered}
\]
For $i=F,I$ define
\[
 \begin{gathered}
 k_i=11/102-2a_i-\epsilon_i,\quad
 z_i=\frac{\Xi_i+k_i-6c}{1+6d},\quad
 g_i=c+dz_i,\quad f_i=\Xi_i-4g_i,\\
 E=f_F+2f_I-23/34-6c,\qquad
 r=\{a_I/x_0\},\qquad \phi_i=\{z_i/x_0\}.
 \end{gathered}
\]
In particular $f_i+k_i-2g_i=z_i$.

\begin{lemma}\leavevmode\label{wt:digits}
\resultmark{Lemma}{The fractional parts for the weighted estimate}
The hypotheses \eqref{qr21:Bbox} hold, and
\[
 \begin{gathered}
 .00345<r<.00346,\quad .84182<\phi_F<.84183,\quad
 .84906<\phi_I+2r<.84907,\\
 E+12b x_0>1.0005\cdot10^{-13},\qquad
 .001<g_i-\lambda-.0092X<g_i-bx_0+10^{-16}<\Gamma_i,\\
 \omega z_i-(3+6d)\lambda>.000095,\qquad
 dz_i-(3+6d)\lambda>.000142,\qquad
 d(1-60X)(1+\phi_i)>.009171 .
 \end{gathered}
\]
\end{lemma}
\begin{proof}
Direct substitution gives
\[
 \begin{gathered}
 .000080<2e<.000130,\quad .13826<K_0<Y,\quad
 3.6758\cdot10^{-11}<\kappa<3.679\cdot10^{-11},\\
 .005003<d<.0050036,\quad 6\lambda<.002794,\quad
 9.0680<10^{13}b x_0<9.0681 .
 \end{gathered}
\]
The integer parts of $a_IJP/K_0,z_FJP/K_0,z_IJP/K_0$ are
\[
 90961805,\qquad 3138649914,\qquad 3160825478 ,
\]
respectively. Subtraction gives the three fractional part bounds.
Using $(1+6d)f_i=(1+2d)\Xi_i-4(c+dk_i)$ and $4g_i=\Xi_i-f_i$
gives
\[
 \begin{gathered}
 1.0005<10^{13}(E+12b x_0)<1.0006,\qquad
 \Gamma_F-g_F>3.05\cdot10^{-7},\\
 8.73<10^{13}(g_I-\Gamma_I)<8.74,\qquad
 \Gamma_I-(g_I-bx_0+10^{-16})>3.28\cdot10^{-14}.
 \end{gathered}
\]
The same rational substitutions give the remaining inequalities and
\[
 .213<f_i<f_i+4\lambda+.0368X<.23,\quad
 .30<z_i<z_i+6\lambda+2X<.33,\quad z_i+2a_i<.331 .
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{wt:bound}]
Fix $B,J,Q$ before choosing the tests. Suppose first that the field
contains $\mu_{12}$ and $\psi$ is nontrivial on the connected norm-one
component. If $\beta_\psi>B$, use the common family and the two
endpoints of Lemmas~\ref{qr21:Bselect}--\ref{qr21:Bstarts}.
Write
\[
 x=\kappa/\tau,\quad u=1-t,\quad y=u/x,\quad
 w=(\tau-P)/\kappa,\quad W=w_+,\quad D=.03W+.3028(-w)_+ .
\]
By \eqref{qr21:Bj} and Lemma~\ref{qr21:Bstarts},
\[
 \begin{gathered}
 .3679<\tau<.372632,\quad 9.8\cdot10^{-11}<x<X,\quad
 1/x=1/x_0+w,\\
 \Delta_\tau=xD,\quad c(t)=c+2\lambda u,\quad d_p\le d-\omega u .
 \end{gathered}
\]
For $y\le60$, the number of discarded sums in
Lemma~\ref{qr21:Bcount} is the integer $(K_0-K)/\kappa$, since each
sum has limiting length $\kappa$ in base $Z$. We have
\[
 0\le(K_0-K)/\kappa\le12\ell y/\tau\le720\ell/.3679<1 .
\]
Thus $K=K_0$ and $d_p\le2t\ell/K_0=d(1-u)$ in this range.

Set
\[
 q=b x_0/x=b\tau/P<.0092,\qquad
 S_i=f_i+4\lambda u+4b x_0,\qquad
 \gamma_i=g_i-\lambda u-bx_0 .
\]
Using \eqref{qr21:Bcouple} and Lemma~\ref{wt:digits} we get
\[
 (S_F-s_F)+2(S_I-s_I)\ge E+12b x_0>1.0005\cdot10^{-13}.
\]
Choose $i$ with $S_i-s_i>10^{-15}$. We have $s_i<.23$,
$s_F>.2120$, $s_I>.213$ and $S_i+4\gamma_i=\Xi_i$.
As in \eqref{tr:length}, put
\[
 \begin{gathered}
 m_F=a_F,\quad m_I=x\lfloor a_I/x\rfloor,\quad R_i=(a_i-m_i)/x,\\
 L=s_i+11/102-\epsilon_i-2m_i-2\gamma_i,\qquad
 z=x(\lceil L/x\rceil-2).
 \end{gathered}
\]
Then $R_F=0$, $0\le R_I<1$ and $-2x\le z-L<-x$. Consequently
\begin{equation}\label{wt:length}
 .297<z\le z_i+6\lambda u+(6q+2R_i-1)x<.33,\qquad 2z<1-s_i .
\end{equation}
Fix the integers $z/x$ and $m_I/x$ at the limiting lengths.
Although $g_I>\Gamma_I$, the choice
$\widehat\gamma_i=\gamma_i+10^{-16}$ gives
\[
 \begin{gathered}
 .001<\widehat\gamma_i\le g_i-bx_0+10^{-16}<\Gamma_i,\qquad
 s_i+4\widehat\gamma_i<S_i+4\gamma_i=\Xi_i,\\
 -2x<z-L+2\cdot10^{-16}<0 .
 \end{gathered}
\]
Apply Lemma~\ref{wt:F} or~\ref{wt:I} at $\gamma=\widehat\gamma_i$
with $a_0=m_i$. Take $z_0=z$ on the ordinary side. On the inverse
side $z_0=z+2m_I$ and $a_0=m_I$ are multiples of $x$ and
$z_{\rm in}=z$. The signed error in either length is
$z-L+2\cdot10^{-16}$.

Keep the factors, angular weights and common omissions specified
after \eqref{qr21:Blower}. For the chosen integers, uniformity at
converging lengths gives \eqref{qr21:Bupper}, with $1-s_i$ for $D$
there. Comparing with \eqref{qr21:Blower} on the same family and
passing to the limit yields
\[
 \widehat\gamma_i+xD\le c(t)+d_p z-\delta s_i,\qquad
 R:=\frac{\gamma_i+xD-c(t)-d_p z}{x}\le0 .
\]
For $d_p\le d-Au$, with $A=\omega$ or $A=d$, \eqref{wt:length} gives
\[
 R\ge D-q+\{Az_i-(3+6d)\lambda\}y
       +6A\lambda uy+(d-Au)(1-6q-2R_i).
\]
If $w\notin[-.06,.6]$, use $A=\omega$ and $D\ge.018$. Then
\[
 R\ge.018-.0092-1.0552d>.00352 .
\]
Otherwise $q\le q_*:=b(1+.6X)<.00917$ and $0<r+.009w<.01$.
Thus $R_I=r+.009w$ and $1-6q-2R_i>.924$. If $y\ge60$,
Lemma~\ref{wt:digits} gives
\[
 R\ge-q_*+.000095y+.924(d-\omega Xy)
 \ge-q_*+.000095\cdot60+.924(d-60\omega X)>.00113 .
\]
For $y\le60$ take $A=d$. If $.000142y+.03W\ge.00459$, then
\[
 R\ge.00459-q_*+.924d(1-60X)>.000022 .
\]
In the remaining case
\[
 6\lambda y+.331W\le.00459\max\{.002794/.000142,.331/.03\}<.0904 .
\]
Put $n_i=\lfloor z_i/x_0\rfloor$. Since $\phi_F<.851$,
$\phi_I+2r<.851$ and $z_I+2a_I<.331$, we obtain
\[
 L/x\le n_i+\phi_i+z_iw+6\lambda y+6q+2R_i
      \le n_i+.851+.0904+.05502<n_i+1 .
\]
Hence $z/x\le n_i-1$ and $(z_i-z)/x\ge1+\phi_i+z_iw$. It follows that
\[
 \begin{aligned}
 R&\ge D-q+(dz_i-3\lambda)y+d(1-u)(1+\phi_i+z_iw)\\
  &\ge .009171-q_*>.00000599 ,
 \end{aligned}
\]
since $D+d(1-u)z_iw\ge0$ by $.3028>dz_i$.
Thus $xR>5.8\cdot10^{-16}$ in every case. The combined exponent
errors in \eqref{qr21:Blower} and \eqref{qr21:Bupper} are eventually
less than $2\cdot10^{-16}$ for the fixed integers. This gives
the required contradiction.

For norm twists of finite-order characters use~\ref{hyp:v4}.
For arbitrary $F$ use the factorization over $F(\mu_{12})$ in
the proof of Theorem~\ref{qr21:B}. Every factor is holomorphic in
the open strip, so each zero there persists on extension.
The functional equation for the contragredient character gives
the other side of the strip.
\end{proof}

The calculations in this section are reproduced in
\texttt{checks/weighted}. For Lemma~\ref{wt:F} see
\texttt{ordinary.py} and \texttt{ordinary\_table.py}, and for
Lemma~\ref{wt:I} see \texttt{inverse/check.py} and
\texttt{inverse/trade.py}. For Proposition~\ref{wt:opt}
and Lemma~\ref{wt:digits} see \texttt{continuous.py}
and \texttt{integer.py}, respectively.

\section{Two choices of the moment exponents}\label{ad:section}
In this section we prove \eqref{ad:boundary}. We refine the
two estimates of Section~\ref{wt:section} in
Sections~\ref{ad:ordinary} and~\ref{ad:inverse}.
In Section~\ref{ad:integer} we choose the inverse estimate from
a finite set after passing to the limiting lengths. In
Section~\ref{ad:restrict} we give a necessary inequality for
the comparison using these two moments.

\begin{theorem}\leavevmode\label{ad:bound}
\resultmark{Theorem}{The all-height bound with separate moment exponents}
Using the results of Section~\ref{intro:inputs}, for every number
field $F$ and every continuous unitary Hecke character $\psi$
of $F$ we have, at all heights,
\[
 \boxed{\displaystyle\beta_\psi\le B_{\rm ad}=.8475127854619575 .}
\]
Here $J=3765824647$.
\end{theorem}

The parameters in the two moments are
\begin{equation}\label{ad:parameters}
 \begin{array}{c|cccc}
 i&\Xi_i&\Gamma_i&a_i&\epsilon_i\\\hline
 F&.231200&.00164730&.00930&.000006\\
 I&.2328375238-.7338(Q-.001652345)&Q&.009&10^{-8}
 \end{array}
\end{equation}
Here $.00165610\le Q\le.00166075$ and $\delta_F=\epsilon_F$.

\subsection{Choosing the second product on the first transformed class}\label{ad:ordinary}
In this subsection we refine Lemma~\ref{wt:F} in two places.
We use $Q>S/6-v-x/3$ in the estimate for the complementary
divisor near the end of the initial increase. On the return
we choose the length of the second product of prescribed primes
after fixing the first transformed class. We retain the corresponding
decrease in the length available for the last comparison.

\begin{lemma}[Ordinary moment with a second choice on the first image]\leavevmode
\label{ad:F}
\resultmark{Lemma}{Ordinary moment with a second choice on the first image}
Under the hypotheses of Lemma~\ref{wt:F}, its conclusion holds
with \eqref{wt:Fdata} replaced by
\begin{equation}\label{ad:Fdata}
 \Xi_F=.231200,\qquad\Gamma_F=.00164730,\qquad
 a_F=.00930,\qquad\delta_F=.000006 .
\end{equation}
Thus for
\[
\begin{gathered}
 s\ge.2120,\quad 0\le\gamma\le\Gamma_F,\quad s+4\gamma\le\Xi_F,\qquad
 G_0=s/4-11/204+\gamma,\qquad D_0=1-s,\\
 0<x\le\varepsilon=10^{-10},\quad 0\le a_0\le a_F,\quad
 z_0=n_0x,\quad n_0\in\Z_{\ge0},\quad
 |z_0-(1.5s-2G_0-\delta_F-2a_0)|\le2x
\end{gathered}
\]
we have
\[
 \sum_{0<q_u\le U}\left|B_0(u)\prod_{j=1}^{n_0}Q_j(u)\right|^2
 \le U^{3/4+D_0/4+z_0/2-G_0+o(1)} .
\]
The same assertion holds with the optional factor, the common
omissions and the uniformity in lengths and tests of Lemma~\ref{pnew:F}.
\end{lemma}

\begin{proof}
Use the induction of Section~\ref{wt:ordinary} with the following
parameters and comparisons. Write $\eta=10^{-8}$,
$\tau=11/204-\Gamma_F$ and $T_0=4\tau-\delta_F-4\varepsilon$.
The initial transfer uses
\[
 T_0>.20908,\quad T_0/2-a_F>.0928,\quad z_c<.3391,\qquad
 .75s-z_c/2-G_0\ge\delta_F/2-3\varepsilon>0 .
\]
For $G_0\le.002365$ retain $\bar G=.002365$,
$a_*=x\lfloor .0284/x\rfloor$ and the terminal comparison
with $.0151$. The last upper bound
$(1-2\cdot.0151)\bar G-.0151(T_0-2\cdot.0284)+3\varepsilon$
is negative. For $G_0>.002365$ use
\[
\begin{gathered}
 \bar G=\Xi_F/4-11/204,\qquad s_*=4(\tau+\bar G)=.2246108,\\
 a_1=.034569,\quad a_T=.03570,\quad a_t=.03588,\qquad
 a_+=.03668,\quad a_*=x\lfloor a_+/x\rfloor .
\end{gathered}
\]

\textit{The increase of the divisor.}
Below $a_F$ set $f=I_*=0$. The coefficients of $10^8f$ in
ascending powers of the affine parameter from $0$ to $1$ on each
subsequent interval are
\[
 \begin{array}{c|rrrrrr}
 {[a_F,a_1]}&514835&1387344&-33357&-2495&120&11\\
 {[a_1,a_t]}&1866458&68157&-173&-26&-1&0\\
 {[a_t,a_+]}&1934415&41330&-95&-7&0&0
 \end{array}
\]
Use \eqref{nq:Fbeta} with
\[
 \begin{gathered}
 (\alpha_1,\alpha_2,\alpha_3)=(a_1,.0352,.036),\qquad
 (\lambda_1,\lambda_2,\lambda_3)=(42.4,5.1,\mu-47.5),\\
 \mu=\frac{.139-42.4(.0352-a_1)-47.5(.036-.0352)}{a_+-.036}.
 \end{gathered}
\]
The slopes $0,42.4,47.5,\mu$ increase, $\mu<112$ and
$\beta(a_+)=.139$. Put
\[
 I_*(a)=\int_{a_F}^{a}f(t)(2+\beta'(t))\,dt-14567\varepsilon
 \quad(a\ge a_F).
\]
The bounds $f<.020$, $114f<2.26$, $0<f'<.62$ hold on the
open positive pieces, with $f'<.524$ above $.03311$.
Put $a_b=a_+-.000029$. Replace the constants in \eqref{wt:Fmin} as follows.
\begin{equation}\label{ad:Fmin}
\begin{aligned}
 d_i&\ge f(a)-.562E-1.236L_1-.000440\,{\bf1}_{a\ge a_b}
                                      &&(a_F\le a<a_*),\\
 d_i&\ge f(a)-.000450-.23E-1.236L_1 &&(a=a_*).
\end{aligned}
\end{equation}
For a longer step beginning at $a\ge.0268$ require
$d_i\ge d_0-.17E-1.186L_1$, with
\[
 d_0=\begin{cases}
 .017116+.6391(a-.03311),&.0268\le a<.03311,\\
 f(a)-\Delta,&.03311\le a\le a_+.
 \end{cases}
\]

The table gives the successive right endpoints $r$ starting
at $l=.0268$. Each succeeding left endpoint is the preceding
right endpoint. The entries give $\Delta,c_{\max},m_1,m_0,f_l$
in the notation of Section~\ref{wt:ordinary}, with the indicated
scale factors. Use the formulas on both ends of a closed interval
for checking the bounds and the right-hand values for actual
choices at joins. On $[.0268,.03311]$ the linear trial alone
enters the length bound. The other entries on this first
interval serve only for auxiliary comparisons.
{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
33110000000&72100&133000&440000&440000&1464190\\
33160000000&80000&150000&70000&40000&1790000\\
33208000000&78071&144072&45625&23462&1793082\\
33256000000&77582&143178&67432&35175&1795585\\
33304000000&77094&142286&88863&47041&1798089\\
33352000000&76606&141394&109888&59057&1800592\\
33400000000&76119&140504&130494&71230&1803095\\
33450000000&75633&139615&151629&84169&1805597\\
33500000000&75127&138689&172095&97186&1808204\\
33550000000&74622&137765&192028&110382&1810810\\
33600000000&74117&136842&211395&123759&1813416\\
33650000000&73613&135919&230164&137318&1816022\\
33700000000&73110&134998&248309&151066&1818627\\
33750000000&72607&134078&265796&165005&1821232\\
33800000000&72105&133160&282593&179140&1823837\\
33850000000&71604&132242&298662&193472&1826441\\
33900000000&71103&131325&314991&208520&1829045\\
33950000000&70603&130409&332615&224860&1831649\\
34000000000&70104&129495&349343&241435&1834252\\
34050000000&69605&128582&365128&258247&1836855
 \end{array}
\]
}

{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
34100000000&69106&127669&379921&275300&1839458\\
34150000000&68609&126758&393678&292601&1842060\\
34200000000&68112&125848&406347&310154&1844663\\
34250000000&67616&124939&417873&327964&1847264\\
34300000000&67120&124030&428203&346035&1849866\\
34350000000&66625&123123&437279&364375&1852467\\
34386666667&66131&122218&442978&377806&1855068\\
34423333333&65768&121554&448091&391603&1856975\\
34460000000&65407&120891&452444&405553&1858882\\
34495000000&65045&120228&455858&418998&1860789\\
34530000000&64700&119596&458543&432603&1862609\\
34569000000&64356&118965&460653&447950&1864429\\
34615200000&63973&118262&462530&449781&1866456\\
34661400000&63362&117150&464221&451553&1868858\\
34707600000&62761&116056&465820&453362&1871259\\
34753800000&62170&114978&467320&455209&1873660\\
34800000000&61588&113918&468713&457093&1876060\\
34850000000&61015&112874&470097&459186&1878460\\
34900000000&60406&111764&490644&471047&1881057\\
34950000000&59807&110672&534005&495094&1883653\\
35000000000&59218&109600&576630&519724&1886249
 \end{array}
\]
}

{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
35050000000&58640&108547&618388&544937&1888844\\
35100000000&58073&107513&659151&570736&1891438\\
35150000000&57515&106498&698790&597125&1894032\\
35200000000&56968&105501&737161&624101&1896626\\
35250000000&56430&104522&774245&649228&1899218\\
35300000000&55886&103531&809858&674781&1901810\\
35350000000&55352&102560&844078&700905&1904402\\
35400000000&54830&101610&876764&727604&1906993\\
35450000000&54318&100679&907760&754870&1909583\\
35500000000&53817&99768&936918&782707&1912172\\
35550000000&53327&98877&964083&811114&1914761\\
35600000000&52847&98005&989093&840086&1917349\\
35650000000&52377&97152&1011789&869622&1919937\\
35700000000&51918&96318&1032006&899719&1922523\\
35750000000&51469&95503&1047273&926028&1925110\\
35790000000&51030&94706&1057505&946299&1927695\\
35810000000&50686&94083&1062427&957134&1929763\\
35830000000&50516&93775&1067174&968478&1930796\\
35860000000&50348&93470&1073867&986532&1931830\\
35880000000&50099&93019&1077969&999321&1933380\\
35900000000&49935&92722&1081709&1012765&1934414
 \end{array}
\]
}

{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
35925000000&49773&92428&1085761&1030571&1935447\\
35950000000&49572&92064&1088954&1049598&1936738\\
35970000000&49373&91704&1090746&1065784&1938029\\
36000000000&49216&91420&1091848&1091848&1939062\\
36040000000&48983&90999&1091848&1091848&1940611\\
36080000000&48540&90200&1091848&1091848&1942676\\
36120000000&48111&89429&1091848&1091848&1944740\\
36166666667&47698&88685&1091848&1091848&1946804\\
36213333333&47234&87850&1091848&1091848&1949211\\
36260000000&46790&87052&1091848&1091848&1951617\\
36306666667&46365&86288&1091848&1091848&1954023\\
36353333333&45959&85559&1091848&1091848&1956428\\
36400000000&45571&84864&1091848&1091848&1958832\\
36443333333&45202&84201&1091848&1091848&1961236\\
36486666667&44874&83615&1091848&1091848&1963467\\
36530000000&44562&83057&1091848&1091848&1965698\\
36575000000&44265&82527&1091848&1091848&1967928\\
36620000000&43972&82004&1091848&1091848&1970243\\
36650000000&43694&81509&1091848&1091848&1972557\\
36680000000&43517&81195&1091848&1091848&1974099
 \end{array}
\]
}

For $h=\min(c_{\max},a_+-r)>0$ and
$u_j=\min(1,\max(0,(\alpha_j-r)/h))$ we check
\[
 m_i>\sum_{j=1}^3\lambda_j(1-u_j^{i+1})\qquad(i=0,1).
\]
At $h=0$ check $m_i>\mu$. These bounds suffice for both
means of $\beta'$ as in Section~\ref{wt:ordinary}.
For $a<.03311$ the longer step ends before $a_1$ and the
integral is at most $.04c'$. Above this cutoff split at
$b_i=32c'$ in the proof of \eqref{nq:Fbalance}, now using
$35\cdot1.186<34\cdot1.236$. For $B_1=.262(m_1+2)$ and
$h_1=\min(c_{\max},a_+-l)$ the tests are
\[
 1.0001\bigl(\max\{34\Delta,(m_0+3.0001)\Delta-f_l\}
          +B_1h_1\bigr)<.0586 .
\]
The single-prime subtraction at $a\ge a_b$ contributes at most
$.000440\cdot114(.000029+\varepsilon)<14557\varepsilon$ by telescoping
$\widehat\beta$. With $T_*=2(a_+-a_F)+.139+2\varepsilon$ we have
$.562T_*<.110$, $1.236T_*<.240$. Thus
\begin{equation}\label{ad:Fbalance}
 \begin{aligned}
 I_i&\ge I_*-.110E-.240L_1-.0586C_f,\\
 k&\ge.890E+.2013\max(L_1,C_f)+(y+b)/2 .
 \end{aligned}
\end{equation}
Indeed $.44135-.240>.2013$ and $D_f\le\min(C_f,L_1)$.
The first line retains $8\varepsilon$ on the positive part by
the same rounding estimate. The last two lines of
\eqref{qr21:Fbalance} are unchanged.

\textit{Selection on the original class.}
The bounds during the increase of the divisor are
\[
 \begin{gathered}
 \bar G<.003880,\quad G<2\cdot.003880,\quad
 \rho<.001946,\quad v<.00130,\quad k<.01555,\\
 E+C_f+4\rho<.007762,\quad s+y<.24680,\qquad
 C_f+c+4\rho<.007760\quad\text{at a longer step}.
 \end{gathered}
\]
Use $I_i\ge0$ in the direct estimate for $\widehat G$,
$\bar G+14567\varepsilon<.003880$ in \eqref{qr21:Fupper},
and $2(\bar G+\eta)+.0001\cdot.007762<.007760$.
For $Q\le W$, $a\ge.0268$, the estimates in
Section~\ref{qr21:Fchoice} become
\[
 \begin{gathered}
 D_f-.44135C_f\le.55865L_1,\qquad
 .240+.55865+.04<.840<.7117\cdot1.186,\\
 F_a(d)\le.1144E+.840L_1,\qquad F_a'(d)<-.7117\quad(0\le d\le f(a)).
 \end{gathered}
\]
The derivative uses $\bar n>.902$ and
$.902-T_0+.0268-2\bar G>.7117$. Indeed
$\bar n'=2(\bar n-V)/(1-2d)>-.43$, whence
$4\bar n+(1+2d)\bar n'>0$. As in Section~\ref{nq:ordinary},
$A_a(f)>0$, $A_a'<-.89$ give the alternative for $c<10^{-6}$.
For $c\ge10^{-6}$ and $a<.0268$ use
$.0268+1.0001\cdot.007762<a_1$. For $a\ge.0268$ check
\[
\begin{gathered}
 0<d_0<f(a),\quad F_a(d_0)>0,\quad X_0>0,\\
 .52+.17X<.890,\quad1.186X<.2013\quad(X=X_0,X_0+P_0),\\
 a+C_0(a)+\varepsilon<
 \begin{cases}
 a_1,& a<.03311,\\
 a_+,&.03311\le a<a_T,\\
 a_++ .000811,&a\ge a_T ,
 \end{cases}\\
 f(a)>f_l,\quad C_0(a)+\varepsilon<c_{\max}\qquad(a\ge.03311).
\end{gathered}
\]
These yield $d_i\ge d_0-.17E-1.186L_1$ and
$c\le C_0(a)-1.84\lambda$ with $\lambda=\bar G-G_0$ by the two
successive substitutions of Section~\ref{qr21:Fchoice}. Use
$s_*-6a_+-4\cdot.000811/1.84>2x$ at the possible last step.
For the available prime length retain the tests of
Section~\ref{nq:ordinary}, with $.192$ before $a_1$ and
\[
 z\ge s/2+T_0-3a-\beta(a)+2I_*(a)-6x
\]
thereafter, switching from $c_{\max}$ to $a_+-l$ at $.03612$.
At $a=a_*$ we use
$F_a(f(a)-.000450)>F_a(f(a)-.00043517)>0$ directly.

\textit{The complementary divisor and the first zero frequency.}
For $Q>W$ use $\mathcal L(a,0)>0$ up to $.03060$ and on the
small-$G_0$ terminal interval. Put $d_a=.019325$. We have
$\mathcal L(a,d_a)>0$ from $.03060$ to $.036$. For $a\ge a_b$,
$d\ge d_a$ already gives \eqref{ad:Fmin} since
$f(a)\le.01975643<d_a+.000440$. In \eqref{qr21:Fqa}
take $k=k'+.2013C_f$ and $E\le1.124k'$. For the length
comparison there the previous estimate for $A_0(J_*-.16d)$ is
at most $(3.04-4(.528-.16\cdot.020))/1.04<.909$. We have
\[
 m>.98052,\quad .98052-.909-10\varepsilon>9(.007762+\varepsilon),
 \qquad Y_0-C_f\ge a_F-.007762-.00130>.00005 .
\]
As in Section~\ref{qr21:Fchoice}, it remains to consider
\[
 Q>W,\quad m-D-6W\le2x,\quad Q<Q_b,\quad a>.03060,\quad 0\le d\le f(a) .
\]
Use $K_1=C_f+\varepsilon$. If $9K_1\ge2w$, then
$a\le4.5(.007762+\varepsilon)<.03496$ and
\[
 m-D-6W\ge .2120-6a-12(\bar G+\eta)+12(.49995)(2a/9-\varepsilon)>2x .
\]
Thus $9K_1<2w$. We have $T>.06$, $w>.03060-.007762>.022$,
$S<.24680$, $H-S>.75320$ and
$3v-5\varepsilon\le\gamma_1=\widehat G-dB'\le.003880$.
In particular $T>5\gamma_1$. By \eqref{qr21:Fqb},
$Q<w+T/3-2\gamma_1/3-2v-2\eta$.

Put $\ell=1-2d$, $c=Q-w+\omega$ and
\[
 U_0=\min\{.0043,\,2(Q-g),\,2c,\,(S-6w)/3\}.
\]
This is nonnegative, since $g\le Q$ and $S-6w\ge s-6a>2x$.
For the latter inequality use $4\tau+4I_*(a)-6a>300\varepsilon$,
$114f<2.26$ and the preceding class at single-prime steps beyond
$a_1$, and the bound for the length of the longer steps as in
Section~\ref{qr21:ordinary}. Apply \eqref{st:Forigin} with this
choice before transforming the sums. Keep the actual pairs
$(p',f_1)$ up to the first zero frequency. The estimates there
apply since $2T/3+6(.00130)+.0043<.96T$.
Now $m=S+D-6v$ and $6W\ge m-D-2x$ give
\[
 Q>S/6-v-x/3,\qquad
 2c\ge(S-6w)/3-2v-2x/3,\qquad 2(Q-g)\ge Q-2nd .
\]
Write $S_b=s_*-6a$. Since $S\ge s_*-4\lambda-6\rho$ and
$S-6w\ge S_b-4\lambda$, we have
\[
 \begin{aligned}
 U_b(d)&=\min\{.0043,S_b/3,s_*/6-2d\bar n\},\\
 U_0&\ge U_b(d)-4\lambda/3-\rho-2v-2x/3 .
 \end{aligned}
\]

We first exclude $d_a\le d\le f(a)$ for $.036\le a\le a_b$.
In \eqref{st:Forigin} keep
$24dc\ge4d(S-6w)-24dv-8dx$. Since $\ell+4d=h_+$,
\[
 h_+(S-6w)-12\gamma_1+36v+12dU_0\le2000\varepsilon+8dx .
\]
Write $T_b=T_0-2a-\beta(a)$ here. As in the proof of
\eqref{qr21:Froomnew},
\[
 \begin{aligned}
 S-6w&\ge S_b-4\lambda+y+6E,\\
 \gamma_1&\le\ell(\bar G-\lambda)-I_*-dT_b-k-2(1+d)\rho
                +h_+E/2+h_+y/4+db .
 \end{aligned}
\]
The terms in $E$ cancel. With
$\mathcal H(a,d)=h_+S_b-12(\ell\bar G-I_*-dT_b+\eta)$ we obtain
\[
 \begin{aligned}
 2000\varepsilon+16dx\ge{}&
 \mathcal H(a,d)+12dU_b+(8-48d)\lambda+(36-24d)v\\
 &+(24+12d)\rho+12k-2h_+y-12db\\
 \ge{}&\mathcal H(a,d)+12dU_b ,
 \end{aligned}
\]
by \eqref{ad:Fbalance}. Direct integration gives
$\mathcal H(a_b,d_a)>-.000171$. For $.036<a<a_b$ we have
\[
 \begin{aligned}
 \partial_a\mathcal H(a,d_a)
   &=-6(1+2d_a)+12(2+\mu)(f(a)-d_a)<0,\\
 \partial_d\mathcal H(a,d)
   &=2S_b+24\bar G+12T_b>.06 .
 \end{aligned}
\]
Consequently
\[
 \mathcal H(a,d)+12dU_b\ge
 -.000171+.06(d-d_a)+12d\min\{.0043,(s_*-6a_b)/3,s_*/6-1.86d\}.
\]
The right hand side is concave in $d$ and exceeds $.000017$ at
both $d_a$ and $f(a_+)=.01975643$. This contradicts the upper
bound $2001\varepsilon$.

It remains to treat $0\le d<d_a$.
Define $\mathcal L_2(a,d)=\mathcal L_1(a,d)+12dU_b(d)$.
Substitute in \eqref{st:Forigin} as for \eqref{qr21:Froomnew}.
The coefficients of $\lambda,v$ are at least $8\ell-16d,36-48d$,
respectively. The remaining extra subtractions are at most $12dL_1+8dx$
as $\rho\le L_1$. Thus $8dx<\varepsilon$ and
\eqref{ad:Fbalance} give
\begin{equation}\label{ad:Froom}
 2001\varepsilon\ge\mathcal L_2(a,d)
     +(12\cdot.2013-60d)(E+\max(L_1,C_f)).
\end{equation}
Put
\[
 d_c=\begin{cases}
 .01046(a-.03060)/(a_1-.03060),&a\le a_1,\\
 .01046+.001462(a-a_1)/(a_+-a_1),&a\ge a_1 .
 \end{cases}
\]
At $z=d_c,d_a$ we verify $\mathcal L_2(a,z)>2001\varepsilon$.
Each of the three functions in this minimum is affine in $d$
less $48d^2\bar n$ or $72d^2\bar n$. As in
\eqref{qr21:Finterpolation}, $V>0$ and
$N_0-V+V(1-2d_a)^3>0$ give $(d^2\bar n)''>0$.
Thus concavity excludes $d_c\le d\le d_a$.
For $0\le d<d_c\le.011922<f(.03060)$, $(d\bar n)'>.89$ implies that $U_b$
is nonincreasing. Since $U_b\le.0043$,
\[
 \frac{\mathcal L_2(a,d_c)-\mathcal L_2(a,d)}{d_c-d}
 \le b_1-48D_c(d)+.0516<1.0655(12\cdot.2013-60d).
\]
Consequently \eqref{ad:Froom} gives
\[
 E+\max(L_1,C_f)\le1.0655(d_c-d),\qquad
 Q\ge2\{a-v-1.0655(d_c-d)-d\bar n\}.
\]

\textit{A longer square divisor.}
Denote the last lower bound by $Q_d$ and put $W_*=a-1.124k-\rho-v$.
In the proof of Lemma~\ref{VC:n20f:gap} take $J_{\rm p}=J_*-.16d$
first. The inequalities
\[
 B_i(J_*)+6(.16)d/h_+<Z_*-10^{-6}\quad(i=a,b),\qquad
 B_a(J_*)>.70m
\]
give $D_l<Z_*$ for ordinary lengths and for inverse lengths
$l\le m$. Thus $\delta(Z_*-D_l)\ge0$ and we may take
$J_{\rm p}=J_*$ in $D_l\le B(J_*)+24\varepsilon$.
Use $W_*$ throughout this computation and in the comparison with $c_f$.

For the ordinary lengths take the following lower bounds for
$Q$ and arguments $X$ in \eqref{VC:n20f:sharp}.
\begin{equation}\label{ad:Fpair}
 \begin{array}{c|cc}
 &\text{lower bound}&X\\ \hline
 d\le.0095 &Q_d&W_*\\
 d>.0095,\quad Q\ge Q_d+.00040&Q_d+.00040&W_*\\
 d>.0095,\quad Q<Q_d+.00040&Q_d&W_*+.00155
 \end{array}
\end{equation}
For the last choice $a>.034$ and $.0095<d<d_c\le.011922$
since $d_c(.034)<.0095$. Write $P'=w-\omega$,
$c_1=Q-P'$ as in \eqref{qr21:Falternative}.
Since $w=a-E-\rho$, $0\le\omega\le v$,
$E+\rho,C_f\le1.0655(d_c-d)$ and $.902<\bar n<.93$,
\[
 \begin{aligned}
 c_1&<a-1.0655(d_c-d)-v-2d\bar n+.00040\\
    &\le.03668-1.804(.0095)+.00040<.01997,\\
 Q-C_f-\varepsilon-W_*
    &\ge a-v-3.1965(d_c-d)-1.86d-\varepsilon\\
    &>.034-.00130-3.1965(.01193)+1.3365(.0095)-\varepsilon>.00155 .
 \end{aligned}
\]
For an ordinary length $.70m<D_l<.98m$ we have $B(J_*)<.80$
on $0\le d\le d_c$. Hence
\[
 S_l=m-D_l>.18035>9c_1,\quad S_l/6-c_1>.010,\quad
 P'-C_f\ge a-E-\rho-v-C_f>.024 .
\]
Use the construction of Section~\ref{tr:ordinary} with
$Y_t=\min(Q-C_f-\varepsilon,S_l/6)$ and
$t=x\lfloor(S_l/2-Y_t)/x\rfloor$ fixed before the common
test. Take the whole radical outside $p'$ and fill from the single
primes of $p'$ to length $Y\in[Y_t-3\varepsilon,Y_t-2\varepsilon]$.
Then $6c_1<2S_l/3\le S_l-2Y$ and
$Y_t\ge\min(W_*+.00155,S_l/6)$. Hence the proof of
\eqref{VC:n20f:sharp} gives the required alternative with error
$40\varepsilon$.

In each case of \eqref{ad:Fpair} we verify
$\Psi_a(d;X)>.70m$. Hence the comparison for $2b_*\le.70m$
in the proof of Lemma~\ref{VC:n20f:gap} follows from that for
$\Psi_a(d;X)$. Otherwise the branch of \eqref{VC:n20f:sharp}
holding at $b_*$ gives $\Psi_i(\delta)>.70m-40\varepsilon$,
which suffices for the derivative estimate in that proof.
The comparisons of \eqref{VC:n20f:gaps}, with the unchanged
inverse comparison and the preceding bounds, now give a
contradiction in each case.

\textit{Change of exponent.}
Use $b_0=.0008806$, $C=.0004373$, $w_h=.03668$,
$p_R=.07934$, $q_R=.896$ and $\zeta=.724$. When a longer step
crosses $a_*$, $a_*<a+c<a_++ .000811-\varepsilon$, hence
$0<\omega_t<.000811$. At $a=a_*$ put $h_t=\omega_t=0$. For $l\ge a_T$ check
\[
 \begin{aligned}
 \Delta&\le.000450+.18(a_+-r-\varepsilon),\\
 \max\{34\Delta,(m_0+3)\Delta-f_l\}+B_1(a_+-l)&<.0586 .
 \end{aligned}
\]
Split at $b_t=32h_t$, keeping the rounding error $\Delta x$.
As in Section~\ref{nq:ordinary}, using $f'<.62$,
$I_*(a_+)-I_*(a_*)\le2.26\varepsilon$ and the
$8\varepsilon$ after \eqref{ad:Fbalance}, we obtain
\[
 \begin{aligned}
 I'&\ge I_e-.110E-.240L_1-.0586(C_f+h_t),\\
 d_i&\ge d_*-.80h_t-.23E-1.236L_1,\\
 I_e&=I_*(a_+)-2\varepsilon
   =\frac{829985695169381636322352819}{246166822986750000000000000000},\\
 d_*&=f(a_+)-.000450-\varepsilon=.0193064299 .
 \end{aligned}
\]
For $h_t=0$ use \eqref{ad:Fmin} directly. For the last removal
use the bounds in Section~\ref{pnew:ordinary} with the new
parameters and $.007762$ in place of $.007685$. They give
$t_0+\mathcal D>0$, $-6h_t<\mathcal D<.013$ and $z_t-m_t>0$.
The three coefficient estimates are
\[
 \begin{aligned}
 -.5+.110+d_*+.23\cdot.013&<-.367,\\
 -.5+.0586+.80\cdot.013+.020\cdot6&<-.18,\\
 (.240+.013\cdot1.236-.276)L_1+.276D_f-.44135C_f
 &\le(.240+.013\cdot1.236-.44135)C_f\le-.18C_f .
 \end{aligned}
\]
Thus \eqref{pnew:Fentry} holds with
\[
 \begin{aligned}
 C_i&=(1-2d_*)\bar G-I_e-d_*(T_0-2a_+-.139-b_0)\\
 &=\frac{182939032836196349665983799801}
         {418483599077475000000000000000000}
   <.000437148<C-5\varepsilon .
 \end{aligned}
\]
Use $r_0\le.007762$, $a_*-2(.007762)>.02115$ and
$b_0-4\varepsilon-2C>.000005$ in the projection and the
two origin estimates.

\textit{Successive returns.}
Use \eqref{qr21:Fstate}--\eqref{qr21:Fshort} with
\[
 \begin{gathered}
 w_l=.03546,\quad s_l=.22276,\quad s_h=.23501,\quad
 s_J=.22450,\quad r_{\max}=.01294,\\
 f_R(r)=.01912-.3956r-2.63r^2,\quad
 \sigma(r)=.07934r-.896r^2,\quad
 I_R(r)=\int_0^r f_R(t)(2+\sigma'(t))\,dt .
 \end{gathered}
\]
The initial estimates give
\[
 \begin{gathered}
 \rho_0=(C+3\varepsilon)/(1-2d_*)<.000456,\quad
 s_*-4\rho_0>s_l,\quad s_*-8d_*\rho_0>s_J,\\
 \Xi_F+4\rho_0+4(C+3\varepsilon)<s_h,\quad
 B^\dagger\le b_0+2(C+3\varepsilon)/.18+x<.00580 .
 \end{gathered}
\]

At each return let $L$ be the deficit in the count exponent $w-L$
of the original outer ideals on the current class. Keep this value
of $L$ when passing to \eqref{qr21:Fshort}. Indeed the product
$b_e$ of $e/x$ single primes, $e=x\lceil\omega_t/x\rceil$, is
prescribed before the partitions. The map
\[
 (u,p)\longmapsto(ub_e^2,p/b_e)
\]
preserves $up^2$ and has divisor multiplicity. Keep all
representatives. Then
\[
 P-G+.724L=P^\dagger-G^\dagger+.724L,\qquad
 g\ge w-L-v\ge w^\dagger-L-v .
\]
The entry parameters $E=a_*-w_0$ and $\lambda=\bar G-G_0$ remain
fixed. Assuming $d_j\ge f_R(r_j)$ at previous steps, the partial
summation following \eqref{qr21:Fshort} gives
\begin{equation}\label{ad:Fproject}
 \begin{aligned}
 -3x\le G^\dagger&\le C-I_R(r)-.367E-(1-2d_*)\lambda,\\
 B^\dagger-2G^\dagger&>.000005+2I_R(r)-\sigma(r)\ge.000005 .
 \end{aligned}
\end{equation}
Here $I_R'<.04$ and $f_R(0)<d_*$. We have $w^\dagger>.0225$.
Suppress the daggers in the upper comparisons, writing $B'$ for
$B^\dagger$. For a contributing class with $d<f_R(r)$ we obtain
\[
 \begin{gathered}
 .367E+.724L+3v+dB'\le C-I_R(r)+5x,\qquad E<.00120,\quad L+v<.00061,\\
 v<.000146,\qquad k_R<.0031,\qquad m>.92,\quad H-v>.9219,\\
 .850<n<\min(.93,H-.000146),\qquad n'-D-z>.025 .
 \end{gathered}
\]
We check the two upper bounds on $n$ separately.
As in Section~\ref{pnew:ordinary} the comparison with $\kappa_d$
excludes $Q\le W$, and $Q+h<\min(.151,m-D)$.

For the latter comparison we use
$2(w_h-r)+4C+4(.93)f_R+8\varepsilon<\min(.151,m-D)$.
Put $v_k=.000146$. We have $3(J_b-v_k)-H/2>.921(1+3f_R)$.
As in Section~\ref{qr21:ordinary}, the proofs of
Lemmas~\ref{VC:n20f:square} and~\ref{VC:n20f:gap} apply with
$m>.92$, $Z_*<.86$ and $B(J_{\rm p})<.84$.
Indeed $S_l>.02m>.0184$ and
$(.86-.70\cdot.92+40\varepsilon)1.04/.92<.509$.

Take $\widehat w=w_h-r-2\varepsilon$,
$\Lambda_R=C-I_R+\eta$, $\mu_R=0$ and
\[
 \begin{gathered}
 d_R=\begin{cases}
 .011864-1.213r,&0\le r<.0061,\\
 .003976-1.33(r-.0065),&.0061\le r<.0074,\\
 .002764-.19(r-.0074),&.0074\le r<.0082,\\
 .002611-.533(r-.0082),&.0082\le r<.0095,\\
 .002215-.28(r-.01),&.0095\le r<.01047,\\
 .002235-.28(r-.01),&.01047\le r\le.01294 ,
 \end{cases}\\
 \mathcal J=[.005,.01047),\qquad
 d_T=\begin{cases}
 .00497-.692(r-.0065),&r\in\mathcal J,\\
 d_R,&r\notin\mathcal J .
 \end{cases}
 \end{gathered}
\]
For $d\le d_R$ use $Q\ge Q_d=2(\widehat w-E-L-v-nd)$
when $r<.0074$, on the triangle $.367E+.724L\le C-I_R+5\varepsilon$.
When $r\ge.0074$ use \eqref{qr21:Iincidence} and
\eqref{qr21:Ftail} with
\[
 \begin{gathered}
 p_2=.84790,\quad g_0=\widehat w-(C-I_R+10\varepsilon)/.367,\quad
 k=\begin{cases}
 30,&.0074\le r<.0095,\\
 32,&.0095\le r<.0100,\\
 34,&.0100\le r\le.01294,
 \end{cases}\\
 U_1=.896d_R,\qquad U_2=p_2d_R,\qquad \delta_R=.060d_R+\eta/2.
 \end{gathered}
\]
Here $g_0>.002$, $n<.896$, $n-Z_*<.060$,
$d_R\le.002764<.002894$, and $.4999995-.002894>.497$.
Restore only the primes omitted at the current sixth root in
the count estimate, keeping all fixed omissions and symbol zeros.

Put $\gamma_1=\widehat G-dB'$ on all classes. For $d>d_T$ take
$c_*=(\gamma_1+\eta)/(2d)$ and $c=x\lfloor c_*/x\rfloor$.
The following bounds hold throughout the return.
\[
 \begin{aligned}
 2d_T(w_l-r-v_k-2\varepsilon)&>\Lambda_R,\\
 2d_T\{s_J/2-w_h-2r-4(C-I_R)-12\varepsilon-6\eta\}&>3\Lambda_R .
 \end{aligned}
\]
Since $w\le w_h-r$ after projection,
$T\ge s_l/2-w_h-2r\ge.04882$. Using
$S-4G\ge s_J-6r-4(C-I_R)$, $G\ge-3x$,
$\gamma_1\le G$ and $3v\le C-I_R+5x$, we find
\[
 c_*<w_l-r-v-2\varepsilon,\qquad
 3c_*<\min(T,T-2\gamma_1-6v-6\eta).
\]
In particular $x\le c$, $4dc>2\gamma_1+13\varepsilon$.
Write $\nu=Q-w+\omega$ for the length outside $p'$.
When $\nu\ge c$, the proof of Lemma~\ref{qr21:Fpartial} gives $g>S/2-3c$,
since $H-6v-2Q>.92-2(.151)>4c$.
When $\nu<c$ we have $Q<w+T/3-2\gamma_1/3-2v-2\eta$.
Use the proof of \eqref{st:Forigin} with $\nu$ in place of the
complementary length and
\[
 U_0=\min\{.0043,2(Q-g),2\nu,(S-6w)/3\}.
\]
Here $U_0\ge0$ since $S-6w\ge s_l-6w_h>0$. To check the
hypotheses, use $w>.0225$, $K_1=\varepsilon$,
$3v-5\varepsilon\le\gamma_1\le C$ and
\[
 \begin{gathered}
 T>.048,\quad T>5\gamma_1,\quad
 (.96-2/3)T>.0043+6v_k,\qquad \nu<T/3\le s_h/6<.042,\\
 S'=S-6(v+\nu)>2w+4\gamma_1+12\eta>9K_1,\qquad
 H'=S'+D,\quad D\ge1-s_h=.76499 .
 \end{gathered}
\]
Thus $S'<.30H'$, $w-v-K_1>3\varepsilon$ and
$2T/3-10\gamma_1/3+6v-4\eta+U_0<.96T$.
At the first zero frequency keep the occurring pairs on the
projected class. At fixed sixth root their cardinality is still
at most $U^{g+o(1)}$ by divisor multiplicity.

Write $z_R=\widehat w-1.862d$. Since
$Q\ge2(w-L-v-nd)$ and $g\le Q/2+nd$, we have
\[
 \begin{aligned}
 2(Q-g)&\ge2(w-L-v-2nd),\\
 2\nu&\ge2(w-2L-2v-2nd),\\
 U_0&\ge\min\{.0043,(s_*-6w_h)/3,2z_R\}
          -4\lambda/3-2E-4L-4v .
 \end{aligned}
\]
Use $\widehat w-E\le w\le w_h-r-E$, $S\ge s_*-4\lambda-6r$,
$B'-2G>.000005$ and \eqref{ad:Fproject} in \eqref{st:Forigin}.
Indeed
\[
 \ell(S-6w)-12\gamma_1\ge
 \ell(S-6w-12G)+12(.724)L .
\]
After inserting the estimate for $U_0$, the coefficients of
$\lambda,E,L,v$ are bounded below respectively by
\[
 \ell(12\cdot.961-4)-16d,\quad
 \ell(6+12\cdot.367)-48d,\quad
 12\cdot.724-96d,\quad36-72d,
\]
all positive. Thus for at least one
$V_1\in\{.0043,(s_*-6w_h)/3,2z_R\}$,
\[
 \ell(s_*-6w_h-12C+12I_R)+24d z_R+12dV_1\le2000\varepsilon .
\]
For each choice the left side is concave in $d$ and exceeds
$2100\varepsilon$ at $d=d_R,f_R$. This contradiction excludes
$\nu<c$. From $g>S/2-3c$ we now obtain as in
\eqref{qr21:Fearlybound}
\[
 Q\ge Q_s=s_*-6r+6C+.000015-3\sigma(r)-2d\bar n_R-3\Lambda_R/d .
\]

\textit{The first retained square.}
Let $d_R<d\le d_T$, so $r\in\mathcal J$. Fix the class used in
\eqref{ad:Fproject} and set
\[
 \begin{gathered}
 u_c=E+L+\lambda,\qquad u_0=.000014,\qquad
 v_m=(C-I_R+5\varepsilon)/3,\quad E_m=3v_m/.367,\\
 L_m=3v_m/.724,\qquad \rho_m=(C-I_R+3\varepsilon)/.961,\\
 (\chi,M_c,\rho_R)=
 \begin{cases}
 (0,u_0+v_m,u_0),&u_c<u_0,\\
 (.0000049,L_m,\rho_m),&u_c\ge u_0 .
 \end{cases}
 \end{gathered}
\]
Since $B^\dagger>.000005-6x>0$ and $1-2d_*=.9613871402$,
we have $L+v\le M_c$, $\lambda\le\rho_R$ in both cases.
With the original $L$ and $\ell=1-2d$ we obtain
\begin{equation}\label{ad:Fsplit}
 \begin{aligned}
 \gamma_1+\eta
 &=G^\dagger-.724L-dB^\dagger+\eta\\
 &=\ell G^\dagger-.724L-d(B^\dagger-2G^\dagger)+\eta\\
 &\le\Lambda_R-d(.000005+2C-\sigma(r))
       -\ell(.367E+.961\lambda)-.724L\\
 &\le\Lambda_R-d(.000005+2C-\sigma(r))-\chi .
 \end{aligned}
\end{equation}
The last line uses $.96(.367)u_0=.00000493248>.0000049$
in the second case. We keep the same choice of $\chi,M_c,\rho_R$
through the proof on this class.

Put $h_r=r-.0074$, $t_d=d-d_R$,
\[
 n_m=.906-4(r-.005),\qquad
 (N_1,q_m)=\begin{cases}
 (.8305,.00337),&h_r<0,\\
 (.831,.00309),&h_r\ge0 .
 \end{cases}
\]
Before the new common tests define
\begin{equation}\label{ad:Fprescribe}
 \begin{aligned}
 b&=.01372+1.7\min(h_r,0)-1.4\max(h_r,0)-2.5t_d,\\
 c_f&=.01782-.90\min(h_r,0)-1.32\max(h_r,0)-.4t_d,\\
 A_b+\chi&=
 \begin{cases}
 \Lambda_R-d(.000005+2C-\sigma(r)+2c_f-b),&h_r<0,\\
 (.007795-.60h_r-.66t_d)b,&h_r\ge0,
 \end{cases}\\
 Z_c&=c_f-\varepsilon-2M_c-2n_m d,\qquad
 d_-=\frac{Z_c-4A_b-.000039}{4N_1}.
 \end{aligned}
\end{equation}
Take $c=x\lfloor c_f/x\rfloor$, $d_+=A_b/b$.
The polynomial comparisons below give
\[
 \begin{gathered}
 .0015<d<.01,\quad .00232<d_-<d_+<.0083,\quad
 .008<b<.0138,\quad A_b<.000115,\\
 .0133<c_f-\varepsilon\le c\le c_f<.0204,\quad
 \bar n_R<n_m,\quad v_m<.000087,\quad E_m<.00070,\\
 A_b+\chi\ge\Lambda_R-d(.000005+2C-\sigma(r)+2c_f-b).
 \end{gathered}
\]
In particular \eqref{ad:Fsplit} implies
\[
 2dc\ge\gamma_1+\eta-(d_+-d)b-2dx .
\]
We shall use this inequality for either sign of $d_+-d$.
As $Q\ge2(w-L-v-nd)$, $\nu=Q-w+\omega$ and $Y=w-\omega-c$,
\[
 \begin{aligned}
 \nu&\ge\widehat w-(C-I_R+5\varepsilon)/.362-2n_m d>.0198,\\
 \nu-Y&\ge c-2(L+v)-2nd\ge Z_c=4(d_-N_1+A_b)+.000039 .
 \end{aligned}
\]
Let $H_1=H-6v-6c$, $S_1=H_1-D$, $T_1=S_1/2-Y$.
Using $S\ge s_*-4\lambda-6r$ and $\lambda\le\rho_R$ in the
chosen case, we have
\begin{equation}\label{ad:Ffirst}
 \begin{aligned}
 .0095&<\widehat w-E_m-v_m-c_f\le Y\le w_h-r-c_f+\varepsilon<.0138,\\
 n_1:=H_1-2Y&\le H-2\widehat w+2E_m-4(c_f-\varepsilon)<N_1-4\varepsilon,\\
 S_1&\le s_h-6r-6(c_f-\varepsilon)<.091,\\
 S_1-6Y&\ge s_l-6w_h-6v_m>.0021,\\
 T_1&\ge T_{10}:=s_*/2-2\rho_R-w_h-2r-2c_f-3v_m-2\varepsilon>.0239,\\
 T_1&\le s_h/2-w_l-2r-2(c_f-\varepsilon)<.0343 .
 \end{aligned}
\end{equation}

Suppose
\begin{equation}\label{ad:Fsmall}
 g\le S/2-3c-(.5+d_+)b .
\end{equation}
Use the proof of Lemma~\ref{qr21:Fkeep}. Prescribe the
factorization $p'f_1=p_1ef_1$ on the actual support before
enlargement, with $e$ the first $c/x$ surviving single primes in
the prescribed order. This is possible since $Y>.0095$.
The choice of $b_6$ and unit sector subtracts at most $v$ from
the lower exponent. Keep all previous omissions and the omission
at $b_6$. Discard prime sums of total length
\[
 t=x\left\lfloor\frac{B'+2c+3v-\omega-b}{x}\right\rfloor,\qquad
 \widetilde b=B'+2c+3v-\omega-t\in[b,b+x).
\]
We have $0<t<z$ since $2c>b+x$, $2c+3v-b<T$, and
$H-6v-2Q>4c$. The lower exponent is
\[
 \mathcal B=H-w-c-v-\gamma_1+2dc+(.5-d)(\widetilde b-3v+\omega).
\]
In the second zero frequency keep the original outer support.
At the first zero frequency keep the contribution of $\widetilde b$.
Since $d<.01$, $\omega\le v$ and $\gamma_1\le C$,
\[
 \begin{aligned}
 \mathcal B-(H-6v-Q)
  &=\nu-\omega-c+5v-\gamma_1+2dc+(.5-d)(\widetilde b-3v+\omega)\\
  &>.0198-.0204-C+.49(.008-3v_k)>0,\\
 \mathcal B-(D+z-t+4c+g)
  &\ge S/2-3c-g-(.5+d_+)b+\eta-2x>0 .
 \end{aligned}
\]
In the last line we used \eqref{ad:Fsmall}, the bound for $2dc$
and $(.5+3d)v-(.5+d)\omega\ge0$.

Separate into positive sums before absorbing $f_1^2$. On the
image retain the condition
\[
 f_1^2\mid u,\qquad (f_1,p_1)=1,\qquad q_{f_1}=U^{\nu+o(1)},
 \qquad f_1\ \text{squarefree}
\]
for some $f_1$. The decompositions at each product can be ordered
independently of the free variable, at divisor multiplicity.
Multiplication by $f_1^2$ also has divisor multiplicity.
This keeps the common tests and the fixed omissions.
After subtraction of $4c$ the lower exponent is
$H_1-Y+\widetilde b/2-G_1$, with
\[
 \begin{aligned}
 G_1&=\gamma_1-2dc+d\widetilde b-3.5v+\omega/2-d(3v-\omega)\\
    &\le A_b-\eta+3x<.000115 .
 \end{aligned}
\]
Keep $D$ as an upper length. For a shortening $\Delta\ge0$
from prime length $T_1+\widetilde b$ write $B_1=\widetilde b-\Delta$,
$G'_1=G_1-\Delta/2$. Exceptional pairs have exponent at most
$.96H_1<H_1-Y$ since $D+T_1+\widetilde b<H_1$, $H_1>.75$.
By \eqref{VC:n20f:parts}--\eqref{VC:n20f:back} the upper exponent
is $H_1-Y+(B_1)_+/2+3x$. Thus
\[
 B_1\ge\widetilde b-2G_1-6x>.0077,\qquad -3x\le G'_1\le G_1 .
\]

Take a contributing class on this image, retaining all its
representatives after projection. Denote its data by primes.
Only in the upper estimates for the positive sum use $L=0$.
By \eqref{VC:n20f:basic}
\[
 3.5v'\le Y/2+G'_1+2x\quad\text{or}\quad
 5v'\le Y-B_1/2+G'_1+2x .
\]
Thus $v'<.0023$, $Y-v'>.004$, $S_1-6v'>.03$,
$S_1/6>Y/2+G'_1$. Also $S_1-6v'<.30(H_1-6v')$.
By \eqref{VC:n20f:loss} and $0\le d'\le.5$,
\[
 \begin{gathered}
 3v'+d'B_1\le G'_1+5x,\qquad d'<d_+,\quad v'<.000039-20\varepsilon,\\
 3v'-5x\le\gamma':=G'_1-d'B_1\le(d_+-d')b-\eta+3x .
 \end{gathered}
\]
Indeed $3v'\le.000115+5\varepsilon$ and
$d'\widetilde b\le G_1+5x<A_b$. The term due to shortening is $-(.5-d')\Delta\le0$.
Take $n_1=H_1-2Y$ in \eqref{VC:n20f:choice}. Indeed
$D<n_1<H_1-v'$, $T_1-B_1>x$ and
\[
 (S_1-6Y)/4-G'_1-d'(T_1-B_1)>
 .00052-.000115-.0083(.0455)>\eta/2 .
\]
Put $Z_*=D+T_1+B_1$ in \eqref{VC:n20f:choice}, decreasing
$J_*$ from $H_1/2+S_1/4-Y/2-G'_1-v'$ by the excess of the
preceding left side over $\eta/2$. Round at $n'=D+x\lfloor(n_1-D)/x\rfloor$
and append $(n'-D-T_1-B_1)/x$ copies. For ordinary length
$D'\le D$ the actual total length is $D'+n'-D\le n'$,
and the upper estimates are nondecreasing in this length.
Only for the estimate of $g'$ restore the primes omitted at
$b'_6$, keeping the omissions at $b_6$ and every fixed omission.
As $(f_1p_1)^2\mid up_1^2$, removal of the sixth root and
\eqref{VC:n20f:op}--\eqref{VC:n20f:upper} give
\begin{equation}\label{ad:Fimage}
 \begin{aligned}
 Y+\nu-v'&\le Q'\le
 \max\{2Y+4G'_1+4n_1d'-14v'+8x,\ 2Y-6v'-2B_1\}<.062,\\
 g'&\le Q'/2+n_1d'\le Y+2A_b+3N_1d'+4x .
 \end{aligned}
\end{equation}
The lower bound on $\nu-Y$ excludes the second alternative
and forces $d'>d_-$.

\textit{The second square.}
Only now choose the length on the first image. With $d'$ fixed put
\begin{equation}\label{ad:Fadaptive}
 \begin{aligned}
 T_b&=T_{10}-2A_b-4\varepsilon,\qquad K=5.04,\\
 q&=\min\{q_m,(T_b-3N_1d')/K\},\qquad
 y_2=\begin{cases}
 d_-,&q=q_m,\\ d',&q<q_m,
 \end{cases}\\
 R_2&=A_b+10^{-7}-y_2(b-2q),\qquad
 D_+=R_2/(4q),\qquad c_2=x\lfloor q/x\rfloor,\quad b_2=4c_2 .
 \end{aligned}
\end{equation}
We verify $b(T_b-.0004K)>3N_1 A_b$. As $d'<A_b/b$ and
$b>2q_m$, this gives
\[
 \begin{gathered}
 .0004<q\le q_m<.0034,\qquad .00039<c_2\le q,\\
 0<A_b-bd'+10^{-7}+2qd'\le R_2\le A_b+10^{-7}<.000116 .
 \end{gathered}
\]
The first inequality of \eqref{ad:Fthird} below, independent of
the next selection, yields $R_2<.04q$. In particular
$d'/2<D_+<.01$. By \eqref{ad:Fimage} and \eqref{ad:Ffirst}
\begin{equation}\label{ad:Fsecond}
 \begin{aligned}
 g'&\le Y+2A_b+3N_1d'+4x\le S_1/2-5.04q\\
   &\le S_1/2-(5+4D_+)c_2=S_1/2-3c_2-(.5+D_+)b_2 .
 \end{aligned}
\end{equation}
Write $\omega'=\log_U q_{(p_1,b'_6)}$. The length outside
$p_1/(p_1,b'_6)$ is $\nu'=Q'-Y+\omega'\ge\nu-v'>.0198-.000039$.
The single primes have available length $Y-v'-\varepsilon>.0034$.
We have $b_2>3v'$ and
\begin{equation}\label{ad:Fretain}
 \begin{aligned}
 2d'c_2+(D_+-d')b_2&=(4D_+-2d')c_2\\
 &\ge A_b-bd'+10^{-7}-4D_+x>\gamma'+\eta .
 \end{aligned}
\end{equation}
This holds for either sign of $D_+-d'$.

Apply the preceding transformation with
$(H_1,S_1,Y,v',Q',B_1,\omega',d',\gamma',c_2,b_2,D_+)$
in place of $(H,S,w,v,Q,B',\omega,d,\gamma_1,c,b,d_+)$.
Prescribe the factorization anew on the actual support, keeping
all previous omissions and the one at $b'_6$. Now
\[
 t_2=x\lfloor(B_1-2c_2+3v'-\omega')/x\rfloor,\qquad
 \widetilde b_2=B_1+2c_2+3v'-\omega'-t_2\in[b_2,b_2+x).
\]
We have $0<t_2<T_1+B_1$ since $B_1-2c_2>.0077-2(.0034)>x$, $3v'<T_1$,
and $H_1-6v'-2Q'>4c_2$.
Write $p_1/(p_1,b'_6)=p_2e_2$ with $e_2$ of length $c_2$
and $f_2$ the outside radical of length $\nu'$. Keep the set of
occurring outer products $p_2f_2$ of length $Q'-c_2$, with
their prescribed factorizations, through both zero frequencies.
Group the $e_2$ at fixed $p_2f_2$ as in the proof of
Lemma~\ref{qr21:Fpartial}.
The first is excluded by $\nu'>c_2+.000115$ and $b_2>3v'$.
In the second, the difference of the lower and upper exponents is
\[
 \begin{aligned}
 &S_1/2-3c_2-g'-\gamma'+2d'c_2-(.5+d')\widetilde b_2
         +(.5+3d')v'-(.5+d')\omega'\\
 &\hspace{3em}\ge S_1/2-3c_2-g'-(.5+D_+)b_2+\eta-2x>0
 \end{aligned}
\]
by \eqref{ad:Fretain} and \eqref{ad:Fsecond}. After separation
retain the new outside radical of length $\nu'$ as a square
divisor coprime to the new auxiliary ideal. At this point we
may drop the previous existence condition. The same divisor
bound applies.

Write
\[
 H_2=H_1-6v'-6c_2,\quad S_2=H_2-D,\quad
 Y_2=Y-\omega'-c_2,\quad T_2=S_2/2-Y_2 .
\]
Thus
\[
 \begin{gathered}
 .00606<Y_2<.0138,\qquad S_2<.091,\qquad
 S_2-6Y_2=S_1-6Y-6(v'-\omega')>.00185,\\
 .016<.0239-2q-.000117<T_{10}-2q-.000117\le T_2\le T_1,\\
 n_2=H_2-2Y_2\le n_1-4c_2<N_1-4q=:N_2 .
 \end{gathered}
\]
Here the $4\varepsilon$ in \eqref{ad:Ffirst} account for the
rounding of $q$. The new deficit satisfies
\[
 \begin{aligned}
 G_2&=\gamma'-2d'c_2+d'\widetilde b_2-3.5v'+\omega'/2-d'(3v'-\omega')\\
    &\le D_+b_2-\eta+3x<R_2 .
 \end{aligned}
\]
Again $H_2>.75$ and $D+T_2+\widetilde b_2<H_2$. Removing
exceptional pairs and allowing shortening $\Delta_2\ge0$ gives
\[
 B_2=\widetilde b_2-\Delta_2\ge\widetilde b_2-2G_2-6x>.00132,
 \qquad -3x\le G'_2=G_2-\Delta_2/2\le G_2 .
\]
The same count alternatives on the second image give
$v''<Y_2/5+.000024$, since $.2Y_2>G'_2+2x$ and
$5(.000024)>G'_2+2x$. Consequently $Y_2-v''>.004$,
$S_2/6>Y_2/2+G'_2$ and
\[
 .03<2(.016)+.8(.00606)-.000144<S_2-6v''<.30(H_2-6v'').
\]
By \eqref{VC:n20f:loss}
\[
 \begin{gathered}
 3v''+d''B_2\le G'_2+5x,\qquad d''<D_+,\quad v''<.000039,\\
 3v''-5x\le\gamma'':=G'_2-d''B_2\le(D_+-d'')b_2-\eta+3x .
 \end{gathered}
\]
Repeat the choice, rounding and count with $n_2$, restoring
only the primes omitted at $b''_6$ for the count, since $D<n_2<H_2-v''$,
$T_2-B_2>x$ and
\[
 \begin{aligned}
 G'_2+d''(T_2-B_2)
 &\le(D_+-d'')b_2+d''T_2-\eta+3x\\
 &\le D_+T_2-\eta+3x<.01(.0343)<.00046-\eta/2 .
 \end{aligned}
\]
Here $b_2<T_2$ and $(S_2-6Y_2)/4>.00046$.
The analogue of \eqref{ad:Fimage} now reads
\[
 \begin{aligned}
 Y_2+\nu'-v''&\le Q''\le
 \max\{2Y_2+4G'_2+4n_2d''-14v''+8x,\ 2Y_2-6v''-2B_2\}<.062,\\
 g''&\le Q''/2+n_2d''\le Y_2+2R_2+3N_2d''+4x .
 \end{aligned}
\]
Since $v'<.000039-20\varepsilon$,
\[
 \nu'-Y_2\ge\nu-Y+c_2-v'\ge Z_c+c_2-v'
          >Z_c+q-.000039+18\varepsilon .
\]
Hence only the first alternative for $Q''$ is possible. Define
\[
 \begin{aligned}
 M_2&=Z_c-.000039+q-4R_2,\qquad D_-=\frac{M_2}{4N_2},\\
 P_2&=N_1R_2-q(Z_c-.000039+q)
     =N_2R_2-qM_2=4N_2q(D_+-D_-),\\
 T_{20}&=T_{10}-2q-.000117-2R_2-8\varepsilon .
 \end{aligned}
\]
Then $4N_2d''>M_2\ge4N_1d_-+q-4\cdot10^{-7}$ and
$.00232<D_-<d''<D_+$.

\textit{The third prescribed product.}
For the two choices in \eqref{ad:Fadaptive} we verify
\begin{equation}\label{ad:Fthird}
 \begin{aligned}
 .04q-R_2&>0,\\
 .0046M_2-2P_2-6N_2\varepsilon&>0,\\
 M_2(T_{20}-3M_2/4)-6P_2-18N_2\varepsilon&>0,\\
 4q(T_{20}-.000001)-3R_2N_2&>0 .
 \end{aligned}
\end{equation}
On the second transformed class put
\[
 x\le c_3=x\left\lfloor\frac{\gamma''+\eta}{2d''x}\right\rfloor
 \le 2q(D_+/d''-1)+3\varepsilon/(2d'')<.0046 .
\]
The lower bound follows from $\gamma''\ge-5x$. The last expression
is decreasing in $d''$ and at $D_-$ is less than $.0046$ by
the second inequality in \eqref{ad:Fthird}. The last two
inequalities give
\[
 3N_2t+6q(D_+/t-1)+9\varepsilon/(2t)<T_{20}
 \qquad(t=D_-,D_+),
\]
by multiplication by $4N_2D_-$ at $D_-$ and
$9\varepsilon/(2D_+)<.000001$ at $D_+$. By convexity this holds
also at $t=d''$.

Both $Y_2-v''-\varepsilon$ and $\nu'-v''$ exceed $.0046$.
We have $4d''c_3>2\gamma''+13\varepsilon$ and
\[
 \begin{gathered}
 H_2-6v''-2Q''>4c_3,\qquad S_2-6Y_2>6v''+2x,\\
 c_3<.35T_2,\qquad 2c_3+2v''+10\varepsilon<.96T_2,\qquad
 T_2-2c_3-3v''>.006683>3\varepsilon .
 \end{gathered}
\]
These inequalities replace the use of $T>.04$ in the proof of
Lemma~\ref{qr21:Fpartial}. Retaining the omissions at all sixth
roots, we get
\[
 g''>S_2/2-3c_3,\qquad
 T_2<2R_2+4x+3N_2d''+3c_3
      <2R_2+4x+T_{20}\le T_2 .
\]
This contradiction excludes
\eqref{ad:Fsmall}. We have proved
\begin{equation}\label{ad:Fres}
 Q\ge2(g-nd)>s_*-6r-4\rho_R-6c_f-b-2A_b-2d\bar n_R .
\end{equation}
Use the choice of $\rho_R,A_b$ belonging to the original class.
The four comparisons of \eqref{VC:n20f:gaps} give the contradiction
in both cases, as for the lower bounds $Q_s,Q_d$.

\textit{Rational verification and conclusion.}
Use the normalized Bernstein coefficients of
Section~\ref{pnew:ordinary} after clearing the positive
denominators as in Section~\ref{qr21:Farithmetic}.
Integrate $f(2+\beta')$ piecewise with the new joins.
For the linear trial on $[.0268,.03311]$ retain the auxiliary
numerical tests of Section~\ref{nq:ordinary}, using only $.04c'$
in the integral. Test $F_a(d_0)$ and $C_0(a)$ on this first interval
and the 81 subsequent closed intervals. On the positive range put $d=uf(a)$ and split
at $.017062,.0266,a_1,.0352,a_t,.036,a_+$.
Use the endpoints of $[0,.001946]$, $[0,.01555]$, $[0,.00130]$
for $\rho,k,v$ in the preliminary estimates. For \eqref{qr21:Fqa}
use $k'=0,.01555$ and $C_f=0,\min(a-a_F,.007762)$.
The small-$G_0$ test is unchanged. For $d=ud_c$ and the divided
difference divide each interval with successive endpoints
$.03060,a_1,.0352,a_t,.036,a_+$ into eight equal parts.
For $\mathcal L(a,d_a)$ stop at $.036$. For $\mathcal L_2$
at $z=d_c,d_a$ put
$L_z=1-2z$ and test the three expressions
\[
 L_z\{\mathcal L_1(a,z)-2001\varepsilon\}+12zX,\qquad
 X\in\{.0043L_z,L_z S_b/3,L_z s_*/6-2z(N_0-2zV)\}.
\]
For the divided difference multiply by $(1-2d)(1-2d_c)$.

On the same eighths test $B_i(J_*)<.80$ with $W_*$ and
$\Psi_a(d;X)>.70m$ with $X=W_*+.00155$ for $d=ud_c$,
$0\le u\le1$. Test the second lower bound of \eqref{ad:Fpair}
on all these intervals for the same $d$. For the first use
$d=ud_c$ if the right endpoint is at most $.034$, and
$d=.0095u$ otherwise. For the third take all intervals with
right endpoint greater than $.034$ and $d=ud_c$. Use $k=0,.01555$
and check the constant and three coefficients in $v,h,\rho$
as in Section~\ref{qr21:Farithmetic}.

The return uses the successive endpoints
\[
 \begin{gathered}
 0,\ .004,\ .005,\ .0054,\ .00565,\ .00585,\ .0061,\ .0065,\\
 .00655,\ .0066,\ .0068,\ .007,\ .0072,\ .0074,\ .0078,\ .0082,\\
 .0087,\ .009,\ .0095,\ .01,\ .01047,\ .01294 .
 \end{gathered}
\]
On each closed interval use its interior formulas. Test
$0<d_R\le d_T<f_R$, with $d_R<d_T$ on $\mathcal J$, and
the two bounds involving $2d_T$. Use $d=uf_R$ for preliminary
and upper estimates, $d=ud_R$ for $Q_d$ when $r<.0074$,
$d=d_T+u(f_R-d_T)$ for $Q_s$ and $d=d_R+u(d_T-d_R)$ on
$\mathcal J$ for \eqref{ad:Fprescribe}. Take the endpoints and
the triangle of Section~\ref{pnew:ordinary} with the new bounds on
$E,L,k_R,v$. For $Q_s$ multiply the differences by $d$.
Here $u$ parametrizes the interval of $d$ independently of $u_c$.
For each interval in $\mathcal J$ evaluate \eqref{ad:Fprescribe}
and all subsequent tests twice, once for each choice in
\eqref{ad:Fsplit}. In particular use the corresponding
$\rho_R,A_b$ in \eqref{ad:Fres} before testing the affine
coefficients in $v,h,L,k_R$ at $E=0,.00120$.

For $q=q_m$ evaluate the four differences in \eqref{ad:Fthird}
with $y_2=d_-$. Otherwise substitute
$y_2=(T_b-5.04q)/(3N_1)$, so $R_2$ has degree at most two
in $q$ and each difference has degree at most four. Split
$[.0004,q_m]$ into two equal parts. On each part let
$(p_0,\ldots,p_4)$ be the values of one difference at its five
equally spaced points, including the endpoints. Before taking
coefficients in $r,u$ test the five entries of
\[
 \frac1{36}
 \begin{pmatrix}
 36&0&0&0&0\\
 -39&144&-108&48&-9\\
 26&-128&240&-128&26\\
 -9&48&-108&144&-39\\
 0&0&0&0&36
 \end{pmatrix}
 \begin{pmatrix}p_0\\p_1\\p_2\\p_3\\p_4\end{pmatrix}.
\]
These are the normalized Bernstein coefficients of degree four.
Strict lower bounds for the cleared differences are
\[
 \begin{array}{lr}
 \text{Comparisons with }Q_a,Q_b,Q_c,Q_e,\ Q_d+.00040&.0000654\\
 (1-2f)A_a(f)&1.27\cdot10^{-7}\\
 (1-2f)F_a(f)\text{ on the small-$G_0$ interval}&.000300\\
 \mathcal L_2\text{ and the divided difference}&.0000214\\
 \text{First and third cases of }\eqref{ad:Fpair}&.000455,\ .0000326\\
 \text{Return, upper estimates}&.00553\\
 \text{Return, }Q_d&.0000928\\
 dP(Q_s)&.00000309\\
 \text{Return, }\eqref{ad:Fres}&.000774\\
 \text{Incidence inequalities}&.0000602\\
 \eqref{ad:Fthird}\text{ at }q_m&.00000468\\
 \eqref{ad:Fthird}\text{ on the two subintervals}&.00000213
 \end{array}
\]
After cancelling $r$ we obtain $2I_R(r)/r>p_R-q_Rr$ with
continuous extension at zero. Finally
\[
 I_R(.01294)=\frac{34321380096782101743}{78125000000000000000000}
       >C+.000002+10\varepsilon .
\]
Thus $-3x\le G^\dagger\le C-I_R(.01294)+(2+p_R)xf_R(0)<-3x$
on the last return. This contradiction proves the estimate.
The choices of $c,b,d_-$ use only the original class, that of
$c_2$ uses the first image and that of $c_3$ the second image.
Each precedes the next common test and summation. The number
of additional choices is bounded at fixed $x$, so the uniformity
argument of Section~\ref{wt:ordinary} applies.
\end{proof}

\subsection{The inverse moment with a variable upper limit}\label{ad:inverse}

In this subsection we evaluate the second weighted integral
in the proof of Lemma~\ref{wt:I} up to $\min\{a_*,a_b\}$.
On the return we use the largest value of $2d_i^*/(1-2d_i^*)$
to bound the integral over the skipped intervals.
Together with Lemma~\ref{ad:F} of Section~\ref{ad:ordinary},
the following result supplies the moment estimates for
Theorem~\ref{ad:bound}.

\begin{lemma}[The inverse moment with the integral at the given length]\leavevmode\label{ad:I}
\resultmark{Lemma}{The inverse moment with the integral at the given length}
Assume the results listed in~\ref{hyp:v4}. Use the field
$\mathbb K\supset\mu_{12}$, characters, sums and tests of
Lemma~\ref{qr21:I}. Fix
\begin{equation}\label{ad:Irange}
 \begin{gathered}
 Q_- = .00165610\le Q\le .00166075=Q_+,\qquad \Gamma_I=Q,\\
 \Xi_I(Q)=.2328375238-.7338(Q-.001652345),\qquad
 a_I=K=.009,\qquad \epsilon_I=10^{-8}.
 \end{gathered}
\end{equation}
For
\[
 \begin{gathered}
 s\ge .213,\qquad .001\le\gamma\le Q,\qquad s+4\gamma\le\Xi_I(Q),\\
 D_0=1-s,\qquad G_0=s/4-11/204+\gamma,\qquad
 z_c=3s/2-2G_0-\epsilon_I ,
 \end{gathered}
\]
take $0<x\le X=10^{-10}$ and multiples $z_0,a_0$ of $x$ with
$|z_0-z_c|\le2x$ and $0\le a_0\le K$. Put $z_{\rm in}=z_0-2a_0=n_0x$.
Then \eqref{qr21:Igoal} holds with the uniformity of Lemma~\ref{wt:I}
for each fixed $Q$. The value of $Q$ may be chosen from
the limiting parameters in Section~\ref{ad:integer}. It is then
kept fixed in applying the estimate.
\end{lemma}

\begin{proof}
We follow Lemma~\ref{wt:I} with the changes specified below.
Write $\Gamma=\Gamma_I$, $\Xi=\Xi_I(\Gamma)$, reserving $Q$
in the moment calculations for the local length of
Section~\ref{qr21:inverse}. Put
\[
 \begin{aligned}
 s_b&=\Xi-4\Gamma,&s_{\max}&=\Xi-.004,&\tau&=.16666666,\\
 a_*&=\tau s,& A_*&=.03815,&N_0&=.93317655,\\
 b_*&=s-2G_0-.000000011-2a_*,&&&\delta&=.05824845 .
 \end{aligned}
\]

\paragraph{The initial lengths.}
In \eqref{qr21:Ivertices} use $z_0=z_c\pm2X$ at
\[
 (.213,.001),\quad (.213,\Gamma),\quad (s_b,\Gamma),\quad
 (s_{\max},.001)
\]
for $\Gamma=Q_-,Q_+$. The comparisons are affine, including
the dependence of each vertex on $\Gamma$. We obtain
\[
 \begin{gathered}
 .03549<a_*<A_*,\quad G_0<.004293,\quad .13999<b_*<.1455,\quad
 a_*-2G_0-7X>.02912,\\
 s/4-a_*/2-G_0>.03340,\quad 7s/12-a_*/2-2G_0>.10449+3X,
 \end{gathered}
\]
and, in the order of \eqref{st:Ivertices},
\[
 \begin{array}{l|r}
 \text{Expression}&\text{Strict lower bound}\\ \hline
 b_*-2G_0-.13362&2.714\cdot10^{-5}\\
 z_0-3a_*-2G_0-6X-.20900&4.326\cdot10^{-5}\\
 N_0-.892156873-2\gamma-a_*&1.19\cdot10^{-7}\\
 D_0+z_0-3a_*-.99142510&6.44\cdot10^{-7}\\
 (z_0-s/2-2G_0)/2-K&.09552\\
 3s/4-z_0/2-G_0&4.8\cdot10^{-9}.
 \end{array}
\]
In particular $z_0-3K>.29052$, so \eqref{v4tra:for} applies
for $a_0>0$ with the same exclusion of the two origins.
Also $(a_*^2-K^2)/(2N_0)>.000593$ at $s=.213$ and hence throughout.

\paragraph{The two polynomial estimates.}
For $v=a_*$ use \eqref{wt:Ipoly} with
\[
 \begin{gathered}
 Q_0(u)=.55830718-.47785u-1.69563u^2+3.932u^3,\\
 a_b=.03747,\quad u_b=.00901,\quad v_0=.0377,\qquad
 p_1(u;v)=p_0(u;v)+u(.000625u-.000005125).
 \end{gathered}
\]
Keep $Q_1$ and the formulas for $N(u),C(u),I(u)$ in
Section~\ref{wt:inverse}, with the present $N_0,\delta$.
On $[.03549,A_*]\times[0,A_*]$ in $v,u$, the coefficient
tests of that section give, for $j=0,1$,
\[
 .536<p_j/u<.559,\qquad .513<\partial_u p_j<.559,\qquad
 .623<Q_1<.680 .
\]
The coefficients of \eqref{wt:Ifirst} in bidegree $(4,12)$
exceed $4.63\cdot10^{-8}$. With $P_{\max}(u)=p_1(u;A_*)$
we have $P_{\max}(a_b)<.0202$ and
\[
 4\int_K^{a_b+X}P_{\max}(u)
       \{1-2P_{\max}(u)+4P_{\max}(u)^2\}\,du<.00140232 .
\]
Thus $d_i'=\min\{d_i,p_1(a_i;a_*)\}$ at every single
designation, with \eqref{qr21:IchooseY} on $K\le a_i<a_b$
and $Y_i=2x$ otherwise, gives $0\le R_i^*\le.521x$ and
$\mathcal L<.00141$.

\paragraph{The forward comparison.}
With \eqref{qr21:Imaintain} we have
$B-2G>.13362-3(.01898)>.074$ provisionally and
$B-2G>.13362-3(.00860)>.107$ after applying
\eqref{v4tra:short} and \eqref{v4tra:long}.
In \eqref{qr21:Iforwardcut} we have $z>.20900-5r$ and
\[
 .20900-5(.00860)-9(.01038)-3X>.07257 .
\]
For the mixed product use $n'$ of Section~\ref{st:inverse}
with the present $N_0,\delta$. Indeed
\[
 \begin{gathered}
 N_0+\delta=.991425<.99142510<D_0+z_0-3a_*,\\
 D_0+z_0-3a-\nu>.99142510-6r+3t,\qquad
 \frac{3(.004293+3X)+.02036(\delta+4A_*+.00141)}{1-2\cdot.02036}<.02 .
 \end{gathered}
\]
With $N_1$ as there we have $N_1+2q-x<n'\le H$.
The mixed comparison \eqref{qr21:Imixed} gives
$2.5q\le H/2-J_a+r\le.5$, whence $N_1-10^{-8}>.4177$.
Take the pure power of length $n\in x\mathbb Z\cap(N_1-10^{-8},N_1)$.
The common strict difference in the two comparisons remains
$13/102000000000$.
For $D>M$ take in the nine intervals of \eqref{qr21:Istrips}
\[
 C_1=.10449-2r_1,\quad Z=.20900-5r_1,\quad N=N_0-5r_0,\quad
 E_0=C_1+(Z-N)d_\circ .
\]
The differences $.96E_0-A_*/2-.004293-N'd_\circ$ exceed
$.03359,.03423$ for $N'=N_0,N$, respectively. This gives the
first shift \eqref{qr21:Ifirstshift}. For $g_0=0$ the $18$ pieces
of \eqref{qr21:Ipiece} give differences greater than $.04311$
in the last comparison of \eqref{qr21:Iends} at the endpoints
and greater than $.04645$ in \eqref{qr21:Iinteger} after division
by $A_m+B_m$ at the $114$ integers. The first five endpoint
differences in the last table of Section~\ref{tr:inverse}
exceed $.07795,.15820,.44939,.02230,.06780$, respectively.
Also the five differences from $u_0>0$, $u_3>u_0$,
$H_-/2-J>u_3$, $N>Z$ and $.5>M_0$ exceed $.03289$, and
$C_1-u_3/6>.06$. Hence Lemma~\ref{qr21:Iorder} excludes $D>M$.

For $D\le M$ both
\[
 \tfrac78(.04874)-A_*/2-.004293-.02036N_0-2X,\qquad
 \tfrac78(.026624)-.004293-.02036N_0-2X
\]
exceed $3.52\cdot10^{-6}$ and
$\tfrac87\{.5+5(.02036)+.55(N_0-5\cdot.00860)\}>1.24$.
Thus \eqref{qr21:Ishort} gives $Q+4v<.04874$ and
$c+3v\le.026624-1.24r-3w/7$ as before. This proves
\eqref{qr21:Ifrontbounds} with the same block comparisons.

Use \eqref{wt:Isharp} in \eqref{qr21:Ichoice}, as in
Section~\ref{wt:inverse}. The two origin comparisons there
continue to hold, since $F\ge 3s/4-z_0/2-G_0+R_i^*$ and
the complementary removal satisfies $8h\le\ell\le9h<.09342$.

\paragraph{The individual deficits.}
Use $V_*=L+e+x$ with the final $L,e$. For a completed
single designation $i$ with $d_i\le d_c(r_i)$ let $u=a_i$.
In the proof following \eqref{wt:Iindividual} we have
\[
 \frac{u_b^2-K^2}{2N_0}-.56A_*X-2(.00021)^2>8.29\cdot10^{-9}.
\]
The first partial derivative bounds $R_1<.008327,R_2<.044471$
still give $(1+.086R_2)/(N_0-A_*-R_1)<D_2=1.133$.
Thus \eqref{wt:Ifirst} gives
$d_i\ge p_0(u;a_*)-D_2V_*$. As before, for $j<i$ with
$d_j>d_c(r_j)$ one has $d_j>d_c(r_i)\ge d_i$, so every earlier
$d_j$ is at least $p_0(a_j;a_*)-D_2V_*$.

For $K\le u\le v=a_*$ keep \eqref{wt:Iplus}, including
$u_+=.009005$. On $K\le a_j<u$ we have $p_1(a_j;v)\ge P_j$
for $P_j=p_0(a_j;v)$. Thus, for $a_j<a_b$, the remainder
after substitution in the weighted sum is bounded below by
\[
 (2x-Y_j)\{4P_j^2(U_0-P_j)+D_2V_*\Omega_j\}\ge0 .
\]
For $a_j\ge a_b$ use $Y_j=2x$ and $\Omega_j=0$.
Since $K(u_+-K)>2(.021)(.575)(A_*-a_b)^2+X$, the same
summation by parts gives \eqref{wt:Iweighted}.

On the twelve rectangles of Section~\ref{wt:inverse} the
Bernstein coefficients of the right side minus the left side
of \eqref{wt:Isecond}, divided first by $u$, exceed
$2.422\cdot10^{-7}$ in bidegree $(6,24)$. The bounds for the
partial derivatives of $\mathcal D_1$ there are
\[
 R_1<.008483,\qquad R_2<.044549,\qquad
 (1+.086R_2)/(N_0-A_*-R_1)<D_2 .
\]
This gives \eqref{wt:Ilocal} for the new $p_1$, including
$d_i>d_c(r_i)$ by $r_i\le r$.

\paragraph{The integral at the actual upper length.}
Put $v=a_*$, $p=p_1$, $d_b=.02029$,
$\omega(y)=(d_b-y)(2-4y)(1+4y^2)$ and
\begin{equation}\label{ad:Iintegral}
 \begin{aligned}
 I_0(v)={}&2\int_K^v p(t;v)\,dt
       +2\int_K^{\min(v,a_b)}p(t;v)\omega(p(t;v))\,dt\\
       &\hspace{10mm}{}-.00077(v-.03774)_+ .
 \end{aligned}
\end{equation}
In the last summation by parts of Section~\ref{wt:inverse}
keep both integrals at $v$. Indeed $\varpi(t)=\omega(p(t;v))$
for $t<\min(v,a_b)$ and vanishes thereafter. By the degree
four coefficient test on $[.03549,A_*]$ we have
\[
 .541<\frac{d}{dv}p(v;v)<.542,\qquad
 p(.03774;.03774)<.02036,\qquad 2p(A_*;A_*)<.041062 .
\]
Thus with $\Delta'=(v-.03774)_+$ the triangle estimate is
\[
 2(1.041)(.55\Delta'+.05r)^2\le.00077\Delta'+.000070r .
\]
The terminal interval has length $r+t$ and
$.041062+.000070<.0416$. For the coefficient of $V_*$ and
the errors, including the first partial interval, we have
\[
 2D_2\{A_*-K+.041(a_b+X)\}<.071,\qquad
 .6A_*+.05+.071+.041(.521)<.2 .
\]
It follows from \eqref{wt:Ilocal} that
\begin{equation}\label{ad:Iacc}
 \mathcal I+d_b\mathcal L
 \ge I_0(v)-.0416(r+t)-.071(L+e)-.2X .
\end{equation}

Here $0\le\partial_v p(t;v)\le.68t$ on $0\le t\le v$.
On $[0,.0202]$ we have $|(y\omega(y))'|<.043$ and
$0\le\omega(y)\le2(d_b-y)$. The second integral in
\eqref{ad:Iintegral} has a moving upper limit only up to
$v=a_b$, where throughout this range $.03549/2\le p(v;v)\le.0202$.
With $D_\omega=2(.043)(.72)A_*a_b$, its integral of the
partial derivative, including the factor two, has absolute value
at most $D_\omega$. Hence on $[.03549,A_*]$, with one-sided
derivatives at the corners,
\[
 \begin{aligned}
 0&<.03549-.00077-D_\omega\le I_0'(v),\\
 I_0'(v)&\le .041062+.68A_*^2+D_\omega+
                   4(d_b-.03549/2)(.0202)<.04235 .
 \end{aligned}
\]
Put $s_e=.2262655$, $v_1=\tau s_e$, $\xi=\tau(s_e-s)_+$.
Since $a_b<v_1<.03774$, integration of the two polynomials
at $v_1$ gives
\[
 I_0(v)\ge I_0(v_1)-.04235\xi
 >.00073033654+.00000861766-.04235\xi .
\]

\paragraph{The tangent and the upper boundary.}
Take
\[
 \begin{gathered}
 \iota=.0014779083<2(.00073033654+.00000861766-.2X),
 \qquad B_\delta=\delta+\iota,\\
 R_t=.926539374,\qquad c_t=.000053431762 .
 \end{gathered}
\]
The three differences
\[
 \begin{gathered}
 R_t-N_0-\delta+B_\delta/(1-2d_b)^2,\qquad
 c_t-2B_\delta d_b^2/(1-2d_b)^2-7\cdot10^{-9},\\
 7\cdot10^{-9}-d_b^2(1-2d_b)(.00141)^2/(2B_\delta)
 \end{gathered}
\]
exceed $7.49\cdot10^{-13}$. In the proof of \eqref{qr21:Itangent},
\eqref{ad:Iacc} gives $.08470\xi$ in place of $.086\tau\sigma$
in the braces following the definition of $\Psi$.
Since $.08470/(1-2\cdot.02036)<.0884$, for $d\le d_c$ we have
\begin{equation}\label{ad:Itangent}
 R_t d\ge w/2-1.004L-P_c/2-c_t-.0884\cdot.02036\xi .
\end{equation}

Set
\[
 \begin{gathered}
 W=.03771091,\qquad b_0=.001382839,\qquad
 A_0=.0006914139,\qquad C_0=.000691414,\\
 \chi_0=.00001310,\qquad \chi=\min\{\xi,\chi_0\},\qquad
 E=e+r+y+\xi,\qquad E'=E-\chi .
 \end{gathered}
\]
For each $d'\in\{(a_*/2-c_t)/R_t,.02036\}$ we claim
\begin{equation}\label{ad:Imax}
 \begin{aligned}
 V={}&G_0-I_0(a_*)+.2X+.290283\xi-.247697\chi\\
    &\qquad +.00141(d_b-d')_+-d'(b_*-b_0-X)<A_0 .
 \end{aligned}
\end{equation}
As in \eqref{wt:Imax}, $V$ increases in $\gamma$.
Since $.04235+.290283+.00141/(2R_t)<.043+.292$,
the one-sided derivatives along $\gamma=\Gamma$ are at least
\[
 \frac14-(.043+.292)\tau-
 \max\left\{\frac{.1455\tau+.03815(.5-2\tau)}{2R_t},
             .02036(.5-2\tau)\right\}>.1776 .
\]
Along $s+4\gamma=\Xi$ the value $G_0$ is constant,
$I_0(a_*),b_*$ increase, $d'>0$ is nondecreasing, and
both $.290283\xi-.247697\chi$ and $(d_b-d')_+$ are nonincreasing.
Thus the maximum occurs at $(s_b,\Gamma)$.

At the maximizing vertices we have
\[
 \begin{gathered}
 .226188356211\le s_b\le.226210368381,\qquad
 a_b<\tau s_b<.03774,\\
 .00000918860<\xi<.00001285730<\chi_0,\qquad
 (\tau s_b/2-c_t)/R_t<d_b<.02036 .
 \end{gathered}
\]
Here $\chi=\xi$. The second integral of \eqref{ad:Iintegral}
has fixed upper endpoint $a_b$ and degree at most five in $v$.
The first has degree at most six. Both differences $A_0-V$
at the vertex therefore have degree at most six in $\Gamma$.
For $\Gamma_j=Q_-+j(Q_+-Q_-)/6$ solve the seven equations
\[
 (A_0-V)(\Gamma_j)=\sum_{k=0}^6
 \binom6k(j/6)^k(1-j/6)^{6-k}B_k,\qquad 0\le j\le6 .
\]
In the two cases respectively we obtain
\[
 \min_k B_k>6.899\cdot10^{-11},\qquad
 \min_k B_k>1.0174\cdot10^{-5}.
\]
This proves \eqref{ad:Imax} on the entire interval.

\paragraph{The change of exponent.}
In \eqref{qr21:Iturnupper} write
$\widehat d=d'+(\widehat d-d')$ on $b_*-b_0-X+\mathcal L$,
where $\widehat d=\min(d,d_c)$. By \eqref{ad:Iacc},
\[
 \begin{aligned}
 -\mathcal I-d'\mathcal L
 &\le -I_0(a_*)+.0416(r+t)+.071(L+e)+.2X
                   +.00141(d_b-d')_+ .
 \end{aligned}
\]
For $d\le d_c$ take $d'=(a_*/2-c_t)/R_t$. Since
$w=a_*-r-t-e$, \eqref{ad:Itangent} gives
\[
 \begin{gathered}
 d'-\widehat d\le
 \frac{(r+t+e)/2+1.004L+P_c/2+.0884\cdot.02036\xi}{R_t},\\
 \frac{.0884\cdot.02036(.1455-b_0+.00141)}{R_t}<.000283 .
 \end{gathered}
\]
For $d>d_c$ use $d'=.02036$ and $d'-\widehat d=.55r$.
With $m_*=1.004(.1455-b_0+.00141)/R_t$ the five comparisons
preceding \eqref{qr21:Ibefore} have differences exceeding $.00055$.
Thus \eqref{ad:Imax} implies
\begin{equation}\label{ad:Ibefore}
 G_t\le A_0-.29(e+r+\xi)+.247697\chi+.121t+.231L+.0795P_c .
\end{equation}

Let $\alpha_0=.042303=.29-.247697$ and $\beta=3/22$.
In \eqref{qr21:Iturn} put $h_0=c+v$ with $v$ the sixth-root
length for $d\le d_c$, and $c=v=y=P_c=h_0=0$ for $d>d_c$.
In both cases $t\le h_0+x$. Using $P_c=c+2v-y$ in
\eqref{ad:Ibefore} gives the respective coefficients
$-.4205,-2.573,-.0575$ of $c,v,y$ after extracting $-.29E$.
Hence before shortening
\begin{equation}\label{ad:Istart}
 \begin{aligned}
 \mathcal G^+&\le A_0-.29E'-\alpha_0\chi-.4205h_0
                    +.121t+\beta(h_0-t)_+,\\
 w_0&\ge W-E-t ,
 \end{aligned}
\end{equation}
where $v_1>W$. If $d\le d_c$, then \eqref{qr21:Ifrontbounds},
$G-dB\le G_t$ and $t\le P_c+x$ give
\[
 \begin{aligned}
 .29(e+r+\xi)+(4/11-.0795-.121)P_c+.769L
 &\le A_0+.247697\chi_0+10.121X\\
 &=.0006946597428\\
 &<\min\{.29(.0024),.163(.00427)\}.
 \end{aligned}
\]
In particular $e+r+\xi<.0024$, $h_0<.00427$,
$H_0\ge1-6(.0024+.00427)>.948$, and
$w_0\ge W-.0024-2(.00427)-X>.0267$. The two origin
differences of Lemma~\ref{qr21:Istart} are at least
\[
 b_0/2-C_0>0,\qquad
 2(.0267)-3(.00427)-(b_0+3(.00427)+X)/2-C_0>0 .
\]
For $d>d_c$ there is no complementary operation and $t<x$.
We then have $H_0>.948$, $w_0>.02912$.

\paragraph{Cutoffs and return cases.}
With $h=h_0+\sum b'$, $h_e=(h_0-t)_++\sum(b'-y)$ and
$\eta=10^{-8}$, the shortening rule, \eqref{qr21:Istep}
and \eqref{qr21:Irecycle} give
\[
 \begin{gathered}
 \mathcal G=G+\beta h_e\le C_0-.29E'-\alpha_0\chi-.28h,\qquad
 G\le G_0-(D_0-D)/4,\\
 B-2\mathcal G\ge b_0-2C_0-.082X>\eta .
 \end{gathered}
\]
Here $.4205-\max\{.121,\beta\}>.28$ and $A_0+.1636X<C_0$.
Use \eqref{qr21:Icutoffs} with \eqref{tr:Icutoffs}. At entry
the bounds just obtained imply these comparisons, and the
argument of Section~\ref{tr:inverse} applies down to the first
$w\le W$. Indeed $s_{\max}\le.228834768381<.228842$. At
each cutoff use $\bar D=\max\{D,D_0-.0205\}$ at $H>.774$.
As in \eqref{qr21:Ireversecut} we get $D=\bar D$ and
$\mathcal G\ge-4x$. Only after this step do we use
\[
 H-6v>(H+D)/2>(.774+1-.228842-.0205)/2>.76
\]
at the selected sixth root $v<S/12$. Also
\[
 h+E'\le(C_0+4X)/.28<.00247,\qquad
 w_0\ge W-(C_0+4X)/.28-\chi_0-X>.03522847 .
\]

Keep $\Delta=.0000008$, $l_i=W-(i+1)\Delta$ and replace
\eqref{tr:Icases} by
\begin{equation}\label{ad:Icases}
 \begin{array}{c|ccccc}
 b&W_-&h_+&C&m&T_m\\\hline
 1&.03769768&.00000012&.000691414&46088&.0006914191737896\\
 2&.03769715&.00000065&.000691385&46088&.0006913946420536\\
 3&.03769460&.00000320&.000691254&46076&.0006912761518344\\
 4&.03768130&.00001650&.000690623&46038&.0006906579074656\\
 5&.03761530&.00008250&.000687332&45888&.0006875886397304\\
 6&.03729780&.00040000&.000671004&43888&.0006721991412776\\
 7&.03649780&.00120000&.000592454&40138&.0006317932693168\\
 8&.03510000&.00247000&.000394534&35013&.0005632725489136
 \end{array}
\end{equation}
Use the first case with $w_0\ge W_-$ and $h\le h_+$,
and stop when $w<W-m\Delta+x$.

\paragraph{The numerical recursion.}
Define the ordinates before applying the estimate for the
omitted intervals. Use the bisection following \eqref{tr:Ipartial}
in increasing order of $b$, then $i=0,\ldots,m-1$. In each
case start at $T_0=0$ and put $G_i=\max\{0,C+X-T_i\}$.
Start the bisection at
\[
 p=0,\qquad q=\min\{204000,m_{b-1,i}+1,m_{b,i-1}+1\},
\]
omitting undefined terms. At $j=\lfloor(p+q)/2\rfloor$ use
$d_\circ=10^{-7}j$ in \eqref{st:Isubst} with
\[
 H_-=.774,\qquad H_+=\min\{1,1-6(W_--l_i-\Delta)\},\qquad l=l_i .
\]
Test $l/2>Nd_\circ+X$ and apply the order comparisons with
$Z'$ in place of $Z$ and $C_1$ increased by $l/12$.
Thus require $0<u_0<u_3$ and, at all endpoints of the
pieces in \eqref{qr21:Ipiece},
\[
 t_1>.00030,\qquad R_1>2\mu,\qquad
 (\lceil V_1\rceil-1)t_1>L_1 .
\]
Check \eqref{qr21:Iinteger} at every integer in the closed
image of $V_1$ on each piece. Replace $p$ by $j$ on success
and $q$ by $j$ otherwise. At distance one put
\[
 m_{b,i}=p,\quad d_i^*=10^{-7}m_{b,i},\quad
 T_{i+1}=T_i+\Delta\,10^{-9}
      \left\lfloor10^9\frac{2d_i^*}{1-2d_i^*}\right\rfloor .
\]
This gives the last column of \eqref{ad:Icases}. The selected
integers are positive and their first values in the eight
cases are
\[
 202927,\quad202926,\quad202925,\quad202917,\quad
 202880,\quad202700,\quad202263,\quad201605 .
\]
The initial upper limits imply monotonicity in both indices.
In particular \eqref{qr21:Ivariation} holds and
\begin{equation}\label{ad:Irate}
 \frac{2d_i^*}{1-2d_i^*}
 \le\frac{.0405854}{.9594146}<.042303=\alpha_0 .
\end{equation}

\paragraph{The accumulated return.}
Keep the sums in \eqref{qr21:IchooseReturn} through all
changes of case. In the proof of \eqref{tr:Ipartial} the omitted
length is at most $E+t+\sum b'$, with an additional $x$ at
stopping. Use \eqref{ad:Irate} on the omitted intervals and
keep the former bound $.0426$ on the last error. By
\eqref{ad:Istart} and $t\le h_0+x$,
\[
 \begin{aligned}
 -.29E'-\alpha_0\chi+\alpha_0 E&=-.247697E'\le-.2474E',\\
 -.4205h_0+(.121+\alpha_0)t+\beta(h_0-t)_+
 &\le-.2569h_0+.1636X,\\
 .5-\beta-\alpha_0&>.2569 .
 \end{aligned}
\]
Indeed $\beta<.121+\alpha_0<.1636$. The initial error
$.1636X$ is covered by $A_0+.1636X<C_0$.
The other errors over the entire sequence, including the
last interval, are at most $(.09+.16+.0426)x<.5x$.

For $b>1$ let $w_p,h_p$ be the preceding values of $W_-,h_+$.
Either $h>h_p$ or $w_0<w_p$ and
$E'+h>W-w_p-\chi_0-X$, since $w_0\ge W-E'-\chi-t$.
The seven values of
\[
 10^9\big(C-C_0+\min\{.2569h_p,.2474(W-w_p-\chi_0-X)\}\big)
\]
are
\[
 1.828,\quad3.25926,\quad3.12926,\quad2.54926,\quad
 2.94926,\quad2.44926,\quad2.44926 .
\]
For $i<m$ with $w\le W-i\Delta$, and at stopping with
$i=m$ and $w<W-m\Delta+x$, we obtain
\begin{equation}\label{ad:Ipartial}
 \mathcal G\le C_0-.2474E'-.2569h+.5x-T_i
        \le C+.5x-T_i\le G_i .
\end{equation}

\paragraph{Verification of the two operations.}
At each selected ordinate apply the tests at the end of
Section~\ref{tr:inverse}. In \eqref{qr21:Ilengths} take
$J>\max\{.00078,V_0+X\}$. The differences exceed
$1.89\cdot10^{-7}$. Before increasing $C_1$, the two shift
differences of \eqref{st:Ishift} exceed $.001974,.002148$,
respectively. Each of
\[
 4l-3h_+-2J-2G_i+\eta,\qquad 2l-3h_+-2G_i,\qquad
 l-J-G_i-(1.5-\beta)h_+
\]
exceeds $2.60\cdot10^{-8}$. Thus the mixed product with
\eqref{st:IB} and the joint estimate \eqref{st:Icombined}
apply exactly as in Section~\ref{tr:inverse}.

With $C_1$ increased by $l/12$ for the order comparison,
$\max\{g_0,C_1-u_3/6\}-.00078>.0000605$.
The $349217$ return intervals give $788756$ affine pieces
and $130973307$ integer comparisons. Including the forward
intervals, these counts are $349226,788774,130973421$,
respectively. With $Z_1=Z$ on the forward intervals and
$Z_1=Z'$ on the return, the strict lower bounds at the
endpoints in \eqref{qr21:Ipiece} are
\[
 \begin{array}{l|r}
 H_+/2+J-V_0-(.5+d_\circ)n_+&.003864\\
 H_-/2+J-V_0-2M_0/3-Nd_\circ-\mu&.070714\\
 n_+-(.5+\rho)Z_1&.44939\\
 t_1&.00040853\\
 b-2\mu&.0030248\\
 (\lceil V_1\rceil-1)t_1-L_1&2.719\cdot10^{-12}.
 \end{array}
\]
The difference in \eqref{qr21:Iinteger} divided by $A_m+B_m$
exceeds $4.216\cdot10^{-9}$ at every crossing. As in
Lemma~\ref{tr:I} we have $g>.00078$, $k\le1667$, and the
resulting order excludes $D>M$ when $d\le\delta_d\le d_i^*$.

In \eqref{qr21:Ishorttests} the first difference exceeds
$.002935$, $l/2-Nd_\circ-X>1.49\cdot10^{-12}$ and $N>2/3$.
Both differences in \eqref{qr21:Iextrashift} exceed $.0009383$.
Thus for $\delta_d\le d_i^*$ the complementary operation
\eqref{qr21:Irecycle} is available. Otherwise use
\eqref{qr21:Istep}. For either choice at $w\le W$ take the case
and interval before the operation. Substitution of
$R_i,h_i^+,H_i^-$ in \eqref{qr21:Icutoffs} with \eqref{tr:Icutoffs},
using $G_i$ in place of $\mathcal G$ and $3X$ in the second
origin comparison, gives differences greater than $.0002469$.
In particular, by \eqref{ad:Ipartial},
\[
 \mathcal G'\le\mathcal G\le G_i,\qquad
 w'/2\ge R_i/2>h_i^++G_i\ge h'+\mathcal G',\qquad H'>.774 .
\]
This proves the induction through a change of case and at
the last cutoff.

Finally \eqref{ad:Icases} gives $T_m-C-4.5X\ge4.7237896\cdot10^{-9}$.
Hence \eqref{qr21:Ireversecut} and \eqref{ad:Ipartial} imply
$-4x\le\mathcal G\le C+.5x-T_m<-4x$ at stopping.
The limiting argument of Lemma~\ref{wt:I} applies for each
fixed $\Gamma,x$, since the numbers of operations and the
moment orders are bounded before the scale tends to infinity.
This gives the required uniformity at converging lengths,
with the same common tests, characters and omissions.
\end{proof}

\subsection{The two exponents and the numbers of prime factors}\label{ad:integer}
In this subsection we prove Theorem~\ref{ad:bound}. We use the
same family as in Section~\ref{wt:integer}. We choose the exponents
in Lemmas~\ref{ad:F} and~\ref{ad:I} separately. The choice depends on
the fractional parts of the lengths and the limiting parameters of the family.

Fix $B=B_{\rm ad}$ and $J=3765824647$. Put
\[
 \begin{gathered}
 e=2797/3300-B,\quad Y=38/275+2e,\quad
 P=p'=102/275+10e,\quad \ell=11e/2,\\
 K_0=Y-10^{-19},\quad \kappa=K_0/J,\quad
 x_0=\kappa/P,\quad x_-=\kappa/.372632,\quad X=10^{-10},\\
 c=5\ell/(51P),\quad d=2\ell/K_0,\quad
 \omega=d(1-6d),\quad \lambda=\ell/(2P),\quad b=.00985 .
 \end{gathered}
\]
Write $\Xi_I(Q)=M_I-mQ$. Thus
\[
 m=.7338,\quad M_I=.2328375238+m(.001652345),\quad
 M_F=\Xi_F,\qquad \mu_F=4,\quad\mu_I=4+m .
\]
For $i=F,I$ put
\begin{equation}\label{ad:real}
 \begin{gathered}
 \beta_i=2+\mu_i,\qquad k_i=11/102-2a_i-\epsilon_i,\qquad
 z_i=\frac{M_i+k_i-\beta_i c}{1+\beta_i d},\\
 g_i=c+dz_i,\quad f_i=M_i-\mu_i g_i,\quad
 E=f_F+2f_I-23/34-6c,\\
 A_F=0,\quad A_I=a_I,\qquad r_i=\{A_i/x_0\},\quad
 n_i=\lfloor z_i/x_0\rfloor,\quad\phi_i=\{z_i/x_0\}.
 \end{gathered}
\end{equation}
In particular $z_i=f_i+k_i-2g_i$.

\begin{lemma}\leavevmode\label{ad:vertices}
\resultmark{Lemma}{The two integer lengths}
On the triangle $0\le y\le60$, $0\le W\le3\ell y/.3679$ define
\begin{equation}\label{ad:choices}
 \begin{aligned}
 C_i&=d(1-60X)(1+\phi_i+z_iW)+(dz_i-2\lambda)y+.03W,\\
 H_i&=(1-\phi_i-2r_i-(z_i+2A_i)W)/\beta_i,\\
 v_i&=\min\{C_i,\max(H_i,C_i-d)\}-10^{-6}.
 \end{aligned}
\end{equation}
Then $v_i>0$ and
\begin{equation}\label{ad:positive}
 E(1/x_0+.6)+4v_F+2\mu_Iv_I-12\lambda y>.00020 .
\end{equation}
\end{lemma}

\begin{proof}
The integer parts are
\[
 n_F=3141654361,\qquad n_I=3163649821,\qquad
 \lfloor a_I/x_0\rfloor=91045867 .
\]
Subtracting these integers gives
\[
 .8784797<\phi_F<.8784798,\quad
 .8964847<\phi_I<.8964848,\quad
 .0008737<r_I<.0008738 .
\]
Cut the triangle by $C_i-H_i=d$ for $i=F,I$.
On each resulting polygon $v_i+10^{-6}$ equals either
$\min(C_i,H_i)$ or $C_i-d$, hence is concave.
It suffices to evaluate both $v_i$ and the left side $G$
of \eqref{ad:positive} at the vertices.
Write $h=3\ell/.3679$ and $C_i-H_i-d=p_i y+q_i W-t_i$.
The intersections with $W=0,hy$ have abscissas
$t_i/p_i,t_i/(p_i+hq_i)$, respectively.
For each $i$ we have $p_i,q_i,t_i>0$.
The two abscissas for $I$ are smaller than the corresponding
ones for $F$, all four being less than $60$. Consequently the
two lines do not meet in the triangle. The following strict lower
bounds follow by substitution in \eqref{ad:choices} and
\eqref{ad:positive} with the rational values in \eqref{ad:real}.
\[
 \begin{array}{c|c|ccc}
 y&W&v_F&v_I&G\\ \hline
 0&0&.00940&.00949&.000204\\
 t_I/(p_I+hq_I)&hy&.01818&.01340&.00335\\
 t_I/p_I&0&.01984&.01511&.00141\\
 t_F/(p_F+hq_F)&hy&.01755&.01784&.00852\\
 t_F/p_F&0&.02025&.02061&.00659\\
 60&0&.04178&.04253&.10691\\
 60&60h&.04713&.04788&.17894
 \end{array}
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ad:bound}]
The parameters satisfy \eqref{qr21:Bbox}, since
\[
 .000125<2e<.000127,\quad .13826<K_0<Y,\qquad
 3.6727\cdot10^{-11}<\kappa<3.6728\cdot10^{-11}.
\]
First take $\mathbb K\supset\mu_{12}$ and $\psi$ nontrivial on
the connected component of the norm-one idele classes.
Suppose $\beta_\psi>B$. Use Lemmas~\ref{qr21:Bselect}--\ref{qr21:Bstarts}
and the family in \eqref{qr21:Blower}. Put
\[
 \begin{gathered}
 x=\kappa/\tau,\quad u=1-t,\quad y=u/x,\quad
 w=(\tau-P)/\kappa,\quad W=w_+,\quad D=.03W+.3028(-w)_+,\\
 9.7\cdot10^{-11}<x_-<x<X,\qquad
 1/x=1/x_0+w,\quad\Delta_\tau=xD .
 \end{gathered}
\]
The proof of Lemma~\ref{qr21:Bcount} gives
$\tau\le P+3u\ell$, whence $W\le3\ell y/.3679$. We have
\begin{equation}\label{ad:couple}
 \begin{gathered}
 s_F>.2120,\quad s_I>.213,\quad s_F+2s_I\le23/34+6c+12\lambda u,\\
 c(t)=c+2\lambda u,\quad d_p\le d-\omega u,\qquad
 d_p\le d(1-u)\quad(y\le60).
 \end{gathered}
\end{equation}
Indeed for $y\le60$ the integer $(K_0-K)/\kappa$ belongs to
$[0,720\ell/.3679]\subset[0,1)$, as in Section~\ref{wt:integer}.

\paragraph{Choice of the two exponents.}
For $-.06\le w\le.6$ and $0\le y\le60$ use \eqref{ad:choices} and put
\[
 \gamma_i=g_i-v_i x,\qquad S_i=f_i+\mu_i v_i x,\qquad Q_*=\gamma_I .
\]
In all other cases put
\[
 \gamma_i=g_i-bx-\lambda u,\qquad
 S_i=f_i+\mu_i b x+4\lambda u,\qquad Q_*=g_I-bx .
\]
In both ranges $S_F+4\gamma_F=\Xi_F$,
$S_I+4\gamma_I=M_I-mQ_*$. We claim that
\begin{equation}\label{ad:margin}
 (S_F-s_F)+2(S_I-s_I)>1.9\cdot10^{-14}.
\end{equation}
For the first choice use $E<0$ and $1/x\le1/x_0+.6$.
By \eqref{ad:couple} and Lemma~\ref{ad:vertices}, the left side
is at least
\[
 x(E/x+4v_F+2\mu_I v_I-12\lambda y)>.00020x .
\]
For the second choice use
\[
 -1.259\cdot10^{-11}<E<-1.258\cdot10^{-11},\qquad
 E+(12+2m)b x_->4.86\cdot10^{-13}.
\]
To check the remaining ranges put $\bar C_i=C_i(60,60h)$,
$h=3\ell/.3679$. By substitution in \eqref{ad:real},
\[
 \begin{gathered}
 2\lambda<dz_i<.3028,\qquad
 .001<g_i-\max(\bar C_i,b)X-\lambda,\quad g_F<\Gamma_F,\\
 f_i+\mu_i\max(\bar C_i,b)X+4\lambda<.23,\\
 .00165765607846<g_I-\max(\bar C_I,b)X<Q_*<g_I<.00165765608376 .
 \end{gathered}
\]
In particular $v_i\le C_i\le\bar C_i$ in the first range.

\paragraph{The finite set of inverse estimates.}
Use the $530$ multiples of $10^{-14}$ from $.00165765607847$
through $.00165765608376$. They all belong to the interval of
Lemma~\ref{ad:I}. At the limiting parameters choose
\[
 Q=10^{-14}\big(\lfloor 10^{14}Q_*\rfloor+1\big),\qquad
 S'_F=S_F,\qquad S'_I=S_I-m(Q-Q_*) .
\]
Then $\gamma_I\le Q_*<Q$ and $S'_I+4\gamma_I=\Xi_I(Q)$.
By \eqref{ad:margin},
\[
 (S'_F-s_F)+2(S'_I-s_I)>
 (1.9-2m)10^{-14}>3\cdot10^{-15}.
\]
Choose $i$ with $s_i<S'_i-10^{-15}$. Thus
\[
 s_i<.23,\qquad .001<\gamma_i<\Gamma_i,\qquad
 s_i+4\gamma_i<\Xi_i .
\]
The integer $J$ and the set of possible $Q$ were fixed before
the common family was selected. Only one fixed $Q$ is used along
the resulting subsequence.

\paragraph{The common prime sum.}
Take
\[
 \begin{gathered}
 m_F=a_F,\qquad m_I=x\lfloor a_I/x\rfloor,\quad
 R_i=(a_i-m_i)/x,\\
 L=s_i+k_i+2R_i x-2\gamma_i,\quad
 n=\lfloor L/x\rfloor-1,\qquad z=nx .
 \end{gathered}
\]
We have $-2x<z-L\le-x$ even for integral $L/x$.
Since $s_i<S_i$ and $z_i=f_i+k_i-2g_i$, in the two ranges,
respectively,
\begin{equation}\label{ad:length}
 \frac Lx<\frac{z_i}x+2R_i+
 \begin{cases}
 \beta_i v_i,&-.06\le w\le.6,\quad y\le60,\\
 \beta_i b+6\lambda y,&\text{otherwise}.
 \end{cases}
\end{equation}
In particular
\[
 \begin{aligned}
 .297&<s_i+k_i-2g_i-2X<z\\
 &<z_i+6\lambda+(1+\beta_i\max\{b,\bar C_i\})X<.33,\quad
 2z<1-s_i .
 \end{aligned}
\]
Set $a_0=m_i$ and take $z_0=z$ on the ordinary side and
$z_0=z+2m_I$ on the inverse side. In the latter case both $z_0$
and $a_0$ are multiples of $x$, and $z_{\rm in}=z$.
The signed length error in either lemma is $z-L$.

Use the orientation $\overline{\chi_a[u]}$, common tests and
omissions of \eqref{qr21:Blower}, including the two angular
weights different from $0,l_\Lambda$ on the inverse side.
Fix the numbers of factors at their limiting values. The
uniformity in the lengths in Lemmas~\ref{ad:F} and~\ref{ad:I}
gives \eqref{qr21:Bupper} with $1-s_i$ in place of $D$ there.
Comparison with \eqref{qr21:Blower} on this family gives
\begin{equation}\label{ad:contradiction}
 R:=\frac{\gamma_i+xD-c-2\lambda u-d_pz}{x}
 \le-\delta s_i/x\le0 .
\end{equation}

\paragraph{The case $w\notin[-.06,.6]$ or $y>60$.}
By \eqref{ad:length} and $z\le L-x$ we have
\[
 R\ge D-b+\{\omega z_i-(3+6d)\lambda\}y
             +(d-\omega u)(1-\beta_i b-2R_i),
\]
where we dropped $6\omega\lambda uy\ge0$.
Put $a=1-\beta_i b-2(r_i+.6A_i)$ and
$p=\omega z_i-(3+6d)\lambda$. For both $i$,
$a>0$ and $p-a\omega X>0$ by \eqref{ad:real}.
Outside the interval for $w$, we obtain
\[
 R\ge.018-b-d(1+\beta_i b)>.0027 .
\]
Within it, $0<r_I+.009w<.01$, so $R_i=r_i+A_iw$. Thus for $y>60$,
\[
 R\ge-b+ad+(p-a\omega X)y
 \ge-b+ad+60(p-a\omega X)>.0006 .
\]

\paragraph{The case $-.06\le w\le.6$ and $y\le60$.}
Here $R_i=r_i+A_iw$. By \eqref{ad:length},
\[
 L/x<n_i+\phi_i+2r_i+(z_i+2A_i)W+\beta_i v_i<n_i+2 ,
\]
since $\phi_i+2r_i+(z_i+2A_i)60h+\beta_i\bar C_i<2$.
Hence $n\le n_i$. If $v_i\le H_i$ then $L/x<n_i+1$,
so $n\le n_i-1$. By \eqref{ad:couple},
\[
 \begin{aligned}
 R&\ge D-v_i+(dz_i-2\lambda)y+
               d(1-u)(n_i+\phi_i+z_iw-n)\\
 &\ge
 \begin{cases}
 C_i-v_i,&n\le n_i-1,\\
 C_i-d-v_i,&n=n_i .
 \end{cases}
 \end{aligned}
\]
Indeed $.3028>dz_i$ absorbs the term with $w<0$, and $u\le60X$.
Always $v_i\le C_i-10^{-6}$. If $n=n_i$, then $v_i>H_i$,
so \eqref{ad:choices} gives $v_i\le C_i-d-10^{-6}$.
In every case $xR>9.7\cdot10^{-17}$, contradicting
\eqref{ad:contradiction}. The combined errors in the two
exponents are eventually less than $10^{-17}$ with the chosen
counts fixed.

For norm twists of finite-order characters apply~\ref{hyp:v4}.
For a general number field $F$, extend to $F(\mu_{12})$ as in
Theorem~\ref{qr21:B}. The factorization there contains the
original $L$-function and all factors are holomorphic in the open
strip. Hence a zero in the strip persists on extension.
The functional equation applied to the contragredient gives
the lower bound for the real parts.
\end{proof}

\subsection{A necessary bound for the two moment estimates}\label{ad:restrict}

In this subsection we bound the possible improvement in
Section~\ref{ad:integer} when the two moments are chosen separately.
We allow the choice of $Q$ in Lemma~\ref{ad:I} to depend on the two
endpoints. We retain the integer number of prime sums and allow
separate increases of the heights as in Section~\ref{qr21:Bscope}.

Fix $B=B_0-e$, $J$ and $\kappa$ as in \eqref{qr21:Bbox}, with
$K_0=J\kappa$. Use $P,Y,\ell,c,\lambda$ of Section~\ref{ad:integer}
at this $e$. In the inequalities of
Lemmas~\ref{qr21:Bcount} and~\ref{qr21:Bstarts} restrict the
parameters to
\begin{equation}\label{ad:restricteddata}
 \begin{gathered}
 \tau=P,\qquad x=\kappa/P,\qquad 0\le y\le300,\qquad
 u=xy,\qquad t=1-u,\\
 K=K_0,\qquad \delta=0,\qquad
 \bar d=2\ell/Y,\qquad d_p=\bar d(1-u),\\
 .22<s_F,s_I<.23,\qquad s_F+2s_I\le 23/34+6c+12\lambda u .
 \end{gathered}
\end{equation}
Indeed $\Delta_\tau=0$, $c(t)=c+2\lambda u$ and
$d_p\le2t\ell/K_0$ since $K_0<Y$. We use only the indicated
inequalities on the limiting data. We make no assertion that each
choice is realized by a family of twists.

For each choice in \eqref{ad:restricteddata} require that at least
one of Lemmas~\ref{ad:F} and~\ref{ad:I} give a strict contradiction
to \eqref{qr21:Blower} at its endpoint $s_i$. In detail, for
$i=F$ or $I$ take an allowed height $U^H$, $H\ge1$, and use that
lemma with
\[
 s'=1-(1-s_i)/H,\qquad x'=x/H,\qquad z'=nx',\qquad
 n\in\Z_{\ge0}.
\]
Here $z'$ is $z_0$ for $F$ and $z_{\rm in}$ for $I$.
All the parameters of the moment, including $H,n$, the initial
length and the exponent $\gamma'$, may depend on the data in
\eqref{ad:restricteddata}. Put $z=nx$ and
$\gamma=H\gamma'-(H-1)\alpha$, where $\alpha=113/204$.
Multiplying the upper exponent in \eqref{qr21:Bupper} by $H$
gives $\alpha+(1-s_i+z)/2-\gamma$. Thus the required inequality is
\begin{equation}\label{ad:strict}
             \gamma>c+2\lambda xy+\bar d(1-xy)z .
\end{equation}

\begin{proposition}\leavevmode\label{ad:necessary}
\resultmark{Proposition}{A necessary bound for the two moment estimates}
If one choice of $J,\kappa$ satisfies this requirement for
every $y,s_F,s_I$ in \eqref{ad:restricteddata}, then
\[
                 B>B_{\rm n}:=.8475127854619573096 .
\]
The difference between the value in Theorem~\ref{ad:bound} and
$B_{\rm n}$ is $1.904\cdot10^{-16}$.
\end{proposition}

\begin{proof}
Use the constants of \eqref{ad:parameters} and put
\[
 \begin{gathered}
 (M_F,\mu_F)=(.231200,4),\qquad
 (M_I,\mu_I)=(.2328375238+.7338(.001652345),4.7338),\\
 \beta_i=2+\mu_i,\quad k_F=11/102-.018606,\quad
 k_I=11/102-.01800001 .
 \end{gathered}
\]
On the inverse side combine $\gamma'\le Q$ with
$s'+4\gamma'\le M_I-.7338Q$. In both cases, by the upper bound on
the initial length and the tolerance $2x'$,
\[
 s'+\mu_i\gamma'\le M_i,\qquad z'\ge s'+k_i-2\gamma'-2x'.
\]
Consequently
\begin{equation}\label{ad:restrictheight}
 \begin{aligned}
 \gamma&\le \frac{M_i-s_i}{\mu_i}
                -(H-1)\left(\alpha+\frac{1-M_i}{\mu_i}\right),\\
 z&\ge s_i+k_i-2\frac{M_i-s_i}{\mu_i}-2x
                +(H-1)\left(1+k_i+2\frac{1-M_i}{\mu_i}\right).
 \end{aligned}
\end{equation}
Both coefficients in parentheses are positive. We may therefore
drop the terms in $H-1$ in these necessary inequalities.

\paragraph{A first lower bound.}
Put $x_*=3.679\cdot10^{-11}/P$, so $0<x\le x_*<10^{-10}$.
Taking $y=0$ in \eqref{ad:strict} and using
\eqref{ad:restrictheight} gives
\[
 s_i<S_i^*:=
 \frac{(1+2\bar d)M_i-\mu_i\{c+\bar d(k_i-2x_*)\}}
      {1+\beta_i\bar d}.
\]
This expression increases with $B$. Indeed $x_*$ increases,
$c,\bar d$ decrease, and $M_i+k_i-2x_*-\beta_i c>0$.
At the two ends of \eqref{qr21:Bbox} we have
$.22<S_i^*<.23$. Thus we must have
\[
                 S_F^*+2S_I^*>23/34+6c,
\]
since otherwise $s_i=S_i^*$ gives two permissible endpoints
at which \eqref{ad:strict} fails. At
$B_{\rm l}=.84751278546195650833$ the left side minus the right
side is less than $-1.88\cdot10^{-18}$. It remains to exclude
$B_{\rm l}<B\le B_{\rm n}$.

\paragraph{The two integers.}
On this interval define
\[
 \begin{gathered}
 \bar z_i=\frac{M_i+k_i-\beta_i c}{1+\beta_i\bar d},\quad
 \bar g_i=c+\bar d\bar z_i,\quad \bar f_i=M_i-\mu_i\bar g_i,\quad
 \bar E=\bar f_F+2\bar f_I-23/34-6c,\\
 \eta_i=\bar d\bar z_i-2\lambda,\qquad
 n_i=\lfloor\bar z_i/x\rfloor,\qquad \phi_i=\{\bar z_i/x\}.
 \end{gathered}
\]
In particular $\bar z_i=\bar f_i+k_i-2\bar g_i$.
The bounds verified below give
\[
 \bar E<0,\qquad .22<\bar f_i<.227,\qquad
 .00060<\eta_i<.00065.
\]
For a successful choice on side $i$, write
$s_i=\bar f_i+\mu_i v x$ and $n=n_i-1+j$, $j\in\Z$.
By \eqref{ad:restrictheight} we have
$\gamma\le\bar g_i-vx$ and $nx\ge\bar z_i+(\beta_i v-2)x$.
Together with \eqref{ad:strict} these give
\[
 v\le\frac{1+j-\phi_i}{\beta_i},\qquad
 v<\eta_i y+\bar d(1-xy)(1+\phi_i-j).
\]
Put
\[
 C_i(y)=\bar d(1+\phi_i)+\eta_i y,\quad
 H_i=\frac{1-\phi_i}{\beta_i},\quad
 \sigma_i(y)=\max\{0,\min\{\bar d,C_i(y)-H_i\}\}.
\]
For $j<0$ we obtain $v\le0$. For $j=0$ we have
$v\le\min\{C_i(y),H_i\}$. For $j\ge1$ take $j=1$ in the
second upper bound to get $v\le C_i(y)-\bar d$. Thus always
\[
                        v\le C_i(y)-\sigma_i(y).
\]

Let $w_F=\mu_F$, $w_I=2\mu_I$. We claim that
\begin{equation}\label{ad:bothjumps}
 \begin{gathered}
 M_0+Ty\ge\sum_{i=F,I} w_i\sigma_i(y)\qquad(0\le y\le300),\\
 M_0=\bar E/x+\sum_i w_i\bar d(1+\phi_i),\qquad
 T=\sum_i w_i\eta_i-12\lambda .
 \end{gathered}
\end{equation}
Indeed, if this fails, choose both $s_i$ slightly larger than
$\bar f_i+\mu_i x(C_i(y)-\sigma_i(y))$. These values lie in
$(.22,.23)$ since $0\le C_i(y)-\sigma_i(y)\le2\bar d+300\eta_i$.
The strict failure leaves $s_F+2s_I<23/34+6c+12\lambda xy$
for sufficiently small increases. Neither moment can give
\eqref{ad:strict}, proving \eqref{ad:bothjumps}.

\paragraph{The two transition points.}
Set
\[
 \begin{gathered}
 y_i=\frac{H_i-\bar d\phi_i}{\eta_i},\qquad
 h_i=\max(0,y_i),\qquad
 \rho_i=\frac{\beta_i\bar d}{1+\beta_i\bar d},\quad
 \rho=\max_i\rho_i,\quad p_i=w_i\eta_i\rho_i .
 \end{gathered}
\]
Then $0\le h_i\le1/(\beta_i\eta_i)<300$ and
$\sigma_i(h_i)=\bar d$. By \eqref{ad:bothjumps} at zero,
$M_0\ge\sum_i w_i\sigma_i(0)\ge0$. For $y_i<0$ we have
$\sigma_i(0)=\bar d$ and $-p_i y_i\le w_i\rho_i\bar d$.
Using $\phi_i=(1-\beta_i\eta_i y_i)/(1+\beta_i\bar d)$ and
$\bar E<0$ gives
\begin{equation}\label{ad:Vineq}
 \begin{aligned}
 V&:=\frac{\bar E}{x_*}
       +\sum_i w_i\bar d\left(1+\frac1{1+\beta_i\bar d}\right)\\
  &\ge M_0+\sum_i p_i y_i
   \ge (1-\rho)M_0+\sum_i p_i h_i .
 \end{aligned}
\end{equation}

If $h_F\le h_I$, apply \eqref{ad:bothjumps} at $0,h_I$ to get
\[
 M_0\ge w_F(\bar d-\eta_F h_F),\qquad
 M_0+Th_I\ge(w_F+w_I)\bar d.
\]
Since $T>0$, substitution in \eqref{ad:Vineq} yields
\[
 V\ge w_F\rho_F\bar d+\frac{p_I(w_F+w_I)\bar d}{T}
       +(1-\rho-\rho_F-p_I/T)M_0 .
\]
If $h_I\le h_F$, then
$\sigma_F(h_I)\ge\bar d-\eta_F(h_F-h_I)$. Hence
\eqref{ad:bothjumps} at $h_I$ gives
\[
 \begin{aligned}
 M_0+Th_I&\ge w_I\bar d,\\
 M_0+(T-w_F\eta_F)h_I+w_F\eta_Fh_F&\ge(w_F+w_I)\bar d .
 \end{aligned}
\]
Use the second bound for $h_F$ in \eqref{ad:Vineq}, then the
first for $h_I$ since $p_I-\rho_F(T-w_F\eta_F)>0$. We obtain
\[
 V\ge w_F\rho_F\bar d+\frac{(p_F+p_I)w_I\bar d}{T}
              +\left(1-\rho-\frac{p_F+p_I}{T}\right)M_0.
\]
Both coefficients of $M_0$ are positive and $p_Iw_F>p_Fw_I$.
Thus in both cases
\begin{equation}\label{ad:Vnecessary}
      V\ge w_F\rho_F\bar d+(p_F+p_I)w_I\bar d/T .
\end{equation}

\paragraph{Rational comparisons.}
For clarity we give the substitutions in the last inequalities.
Use superscripts $-,+$ for lower and upper bounds on
$[B_{\rm l},B_{\rm n}]$. For $c,\lambda,\bar d$ take the values
at $B_{\rm n},B_{\rm l}$ respectively. For
$x_*,\bar z_i,\bar f_i,\bar E,\rho_i$ take the endpoint values in
the order of increase of each quantity. Indeed
$\bar z_i,\bar f_i,\bar E$ increase with $B$, as follows also from
$\bar g_i=(c+\bar d(M_i+k_i))/(1+\beta_i\bar d)$.
The upper value of $\bar E$ is less than $-1.2654\cdot10^{-11}$.
Use
\[
 \eta_i^\pm=\bar d^\pm\bar z_i^\pm-2\lambda^\mp,\qquad
 p_i^\pm=w_i\eta_i^\pm\rho_i^\pm,\qquad
 T^\pm=\sum_i w_i\eta_i^\pm-12\lambda^\mp .
\]
Substitution gives the bounds on $\bar f_i,\eta_i$ above and
\[
 \begin{gathered}
 .00290266<T^-<T^+<.00290267,\qquad
 p_I^- w_F-p_F^+ w_I>.0000949,\\
 p_I^--\rho_F^+(T^+-w_F\eta_F^-)>.0001838,\\
 1-\max_i\rho_i^+-
 \max\left\{\rho_F^++p_I^+/T^-,(p_F^++p_I^+)/T^-\right\}>.8707 .
 \end{gathered}
\]
Finally, using the rational endpoint values before rounding, we get
\[
 \begin{aligned}
 V&\le \frac{\bar E^+}{x_*^+}+
       \sum_i w_i\bar d^+\left(1+\frac1{1+\beta_i\bar d^+}\right)
       <.004971744,\\
 w_F\rho_F^-\bar d^-+(p_F^-+p_I^-)w_I\bar d^-/T^+
     &>.004971755 .
 \end{aligned}
\]
This contradicts \eqref{ad:Vnecessary} and proves the proposition.
\end{proof}

The calculations in this section are reproduced in
\texttt{checks/adaptive}. For Lemma~\ref{ad:F} see
\texttt{ordinary.py} and \texttt{ordinary\_table.py}, and for
Lemma~\ref{ad:I} see \texttt{direct.py} and \texttt{returns.py}.
For Lemma~\ref{ad:vertices} and Proposition~\ref{ad:necessary}
see \texttt{integer.py} and \texttt{necessary.py}.

\section{Prime sums on the two transformed classes}\label{sp:section}
In this section we prove \eqref{sp:boundary}. In
Section~\ref{sp:ordinary} we estimate the discarded factors
using the prime sums on each transformed class. In
Section~\ref{sp:inverse} we give a linear bound on one side
of $d_b$ and use $d_b$ itself on the other side up to $d_c$.
The shorter interval for the inverse exponent suffices for
the comparison in Section~\ref{sp:integer}.

\begin{theorem}\leavevmode\label{sp:bound}
\resultmark{Theorem}{The all-height bound for unitary Hecke characters}
Using the results of Section~\ref{intro:inputs}, for every number
field $F$ and every continuous unitary Hecke character $\psi$
of $F$ we have, at all heights,
\[
 \boxed{\displaystyle\beta_\psi\le B_{\rm sp}=.8475127567298762 .}
\]
Here $J=3760675448$.
\end{theorem}

The parameters replacing \eqref{ad:parameters} are
\begin{equation}\label{sp:parameters}
 \begin{array}{c|cccc}
 i&\Xi_i&\Gamma_i&a_i&\epsilon_i\\\hline
 F&.231210&.00164760&.00930&.000006\\
 I&.2328376669-.7338(Q-.001652345)&Q&.009&10^{-8}
 \end{array}
\end{equation}
Here $.00165837\le Q\le.00165839$ and $\delta_F=\epsilon_F$.

\subsection{The contribution of the prime sums on the two images}\label{sp:ordinary}
In this subsection we retain a term in \eqref{VQ:pushf:upper}
on each of the two images in Section~\ref{ad:ordinary}.
The exponent of the prime sum is determined anew on each image.
We also allow three ratios between the lengths $b_2$ and $c_2$
in the second summation.

\begin{lemma}[Ordinary moment with three choices of the second length]\leavevmode
\label{sp:F}
\resultmark{Lemma}{Ordinary moment with three choices of the second length}
Under the hypotheses of Lemma~\ref{ad:F}, its conclusion holds
with \eqref{ad:Fdata} replaced by
\begin{equation}\label{sp:Fdata}
 \Xi_F=.231210,\qquad\Gamma_F=.00164760,\qquad
 a_F=.00930,\qquad\delta_F=.000006 .
\end{equation}
In particular, for
\[
 \begin{gathered}
 s\ge.2120,\quad 0\le\gamma\le\Gamma_F,\quad s+4\gamma\le\Xi_F,\qquad
 G_0=s/4-11/204+\gamma,\qquad D_0=1-s,\\
 0<x\le\varepsilon=10^{-10},\quad 0\le a_0\le a_F,\quad
 z_0=n_0x,\quad n_0\in\Z_{\ge0},\quad
 |z_0-(1.5s-2G_0-\delta_F-2a_0)|\le2x ,
 \end{gathered}
\]
we have
\[
 \sum_{0<q_u\le U}\left|B_0(u)\prod_{j=1}^{n_0}Q_j(u)\right|^2
 \le U^{3/4+D_0/4+z_0/2-G_0+o(1)}
\]
with the same optional factor, omissions and uniformity as before.
\end{lemma}

\begin{proof}
We use the induction and notation of Section~\ref{ad:ordinary}.
Put $\eta=10^{-8}$, $\tau=11/204-\Gamma_F$ and
$T_0=4\tau-\delta_F-4\varepsilon$. For $G_0\le.002365$ use
the same comparison there, since
\[
 (1-2\cdot.0151).002365-.0151(T_0-2\cdot.0284)+3\varepsilon<0 .
\]
For $G_0>.002365$ take
\[
 \bar G=\Xi_F/4-11/204,\qquad s_*=4(\tau+\bar G)=.2246196 .
\]

\textit{The initial comparison.}
Keep $a_1,a_T,a_t,a_+,a_*$ and $\beta$ of Section~\ref{ad:ordinary}.
Add $9\cdot10^{-8}$ to each of the three polynomials for $f$
on $[a_F,a_+]$. Thus
\[
 \begin{gathered}
 10^8\bigl(f(a_F),f(a_1),f(a_t),f(a_+)\bigr)
       =(514844,1866467,1934424,1975652),\\
 I_*(a)=\int_{a_F}^a f(t)(2+\beta'(t))\,dt-15570\varepsilon
 \quad (a\ge a_F),\qquad
 a_b=a_+-.000031 .
 \end{gathered}
\]
We prove \eqref{ad:Fmin} for these data. For a longer step
starting at $a\ge.02678$ we use $d_i\ge d_0-.17E-1.186L_1$,
where
\[
 d_0=\begin{cases}
 .017075+.6391(a-.03305),& .02678\le a<.03305,\\
 f(a)-\Delta,&.03305\le a\le a_+ .
 \end{cases}
\]
The following table starts at $l=.02678$. Each right endpoint
$r$ is the next left endpoint. As in Section~\ref{ad:ordinary}
use the right-hand choice at a join, testing each formula
on the corresponding closed interval. The linear trial on the
first interval is used only to bound the length, with $.04c'$
as the upper bound for the integral.
{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
33050000000&72100&133000&440000&440000&1460000\\
33160000000&80000&150000&70000&40000&1786000\\
33208000000&78397&144655&48669&25076&1793091\\
33256000000&77908&143761&70318&36752&1795594\\
33304000000&77420&142868&91588&48577&1798098\\
33352000000&76933&141977&112463&60556&1800601\\
33400000000&76446&141086&132911&72686&1803104\\
33450000000&75959&140197&153886&85580&1805606\\
33500000000&75453&139271&174196&98552&1808213\\
33550000000&74948&138347&193976&111702&1810819\\
33600000000&74443&137423&213189&125029&1813425\\
33650000000&73939&136501&231813&138540&1816031\\
33700000000&73436&135580&249814&152238&1818636\\
33750000000&72933&134660&267161&166124&1821241\\
33800000000&72431&133741&283819&180204&1823846\\
33850000000&71929&132823&299756&194480&1826450\\
33900000000&71428&131906&316398&209693&1829054\\
33950000000&70928&130990&333875&225969&1831658\\
34000000000&70429&130075&360661&242476&1834261\\
34050000000&69930&129162&366112&259220&1836864
 \end{array}
\]
}

{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
34100000000&69431&128249&380779&276203&1839467\\
34150000000&68934&127338&394417&293432&1842069\\
34200000000&68437&126427&406974&310909&1844672\\
34250000000&67940&125518&418399&328642&1847273\\
34300000000&67444&124610&428637&346635&1849875\\
34350000000&66949&123702&437631&364892&1852476\\
34386666667&66455&122796&443279&378263&1855077\\
34423333333&66093&122133&448345&391999&1856984\\
34460000000&65731&121470&452659&405884&1858891\\
34495000000&65369&120807&456041&419266&1860798\\
34530000000&65024&120175&458702&432807&1862618\\
34569000000&64680&119543&460791&448080&1864438\\
34615200000&64296&118840&462651&449904&1866466\\
34661400000&63685&117727&464326&451668&1868867\\
34707600000&63084&116631&465910&453469&1871268\\
34753800000&62491&115552&467396&455307&1873669\\
34800000000&61908&114490&468775&457182&1876069\\
34850000000&61335&113445&470146&459266&1878469\\
34900000000&60724&112332&496708&474186&1881066\\
34950000000&60124&111239&539678&498135&1883662\\
35000000000&59535&110166&581911&522664&1886258
 \end{array}
\]
}

{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
35050000000&58956&109111&623270&547764&1888853\\
35100000000&58387&108075&663639&573446&1891447\\
35150000000&57829&107058&702891&599712&1894041\\
35200000000&57281&106060&740890&626566&1896635\\
35250000000&56742&105079&777603&651574&1899227\\
35300000000&56197&104087&812863&677009&1901819\\
35350000000&55662&103114&846733&703006&1904411\\
35400000000&55139&102162&879082&729572&1907002\\
35450000000&54626&101229&909755&756701&1909592\\
35500000000&54124&100316&938606&784396&1912181\\
35550000000&53632&99423&965482&812655&1914770\\
35600000000&53152&98550&990226&841478&1917358\\
35650000000&52681&97695&1012676&870857&1919946\\
35700000000&52221&96859&1032672&900792&1922532\\
35750000000&51771&96043&1047273&926028&1925119\\
35790000000&51331&95245&1057505&946299&1927704\\
35810000000&50986&94619&1062427&957134&1929772\\
35830000000&50816&94311&1067174&968478&1930805\\
35860000000&50648&94006&1073867&986532&1931839\\
35880000000&50398&93554&1077969&999321&1933389\\
35900000000&50234&93256&1081709&1012765&1934422
 \end{array}
\]
}

{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
35925000000&50071&92961&1085761&1030571&1935456\\
35950000000&49869&92596&1088954&1049598&1936747\\
35970000000&49670&92236&1090746&1065784&1938038\\
36000000000&49513&91951&1091848&1091848&1939071\\
36040000000&49279&91529&1091848&1091848&1940620\\
36080000000&48834&90727&1091848&1091848&1942685\\
36120000000&48405&89953&1091848&1091848&1944749\\
36166666667&47990&89206&1091848&1091848&1946813\\
36213333333&47524&88369&1091848&1091848&1949220\\
36260000000&47078&87567&1091848&1091848&1951626\\
36306666667&46652&86801&1091848&1091848&1954032\\
36353333333&46244&86068&1091848&1091848&1956437\\
36400000000&45854&85370&1091848&1091848&1958841\\
36443333333&45483&84704&1091848&1091848&1961245\\
36486666667&45254&84124&1091848&1091848&1963476\\
36530000000&44841&83555&1091848&1091848&1965707\\
36575000000&44542&83022&1091848&1091848&1967937\\
36620000000&44247&82496&1091848&1091848&1970252\\
36650000000&43967&81998&1091848&1091848&1972566\\
36680000000&43790&81682&1091848&1091848&1974108
 \end{array}
\]
}

Use $u_j,m_i,B_1,h_1$ as in the verification preceding
\eqref{ad:Fbalance}. The bounds for the means of $\beta'$ hold
on all intervals. We have $f'<.524$ on the open pieces above
$.03305$, and the two integral tests are
\[
 \begin{aligned}
 1.0001\{\max(34\Delta,(m_0+3.0001)\Delta-f_l)+B_1h_1\}
     &<.0591,\\
 \max(34\Delta,(m_0+3)\Delta-f_l)+B_1(a_+-l)
     &<.0591\qquad(l\ge a_T).
 \end{aligned}
\]
Indeed, the split at $b_i=32c'$ and the corresponding split at
$b_t=32h_t$ are unchanged. The subtraction for single steps
is at most $114(.000440)(.000031+\varepsilon)<15560\varepsilon$,
leaving $10\varepsilon$ for rounding. Since
$.49995-.0591=.44085$ and $D_f\le\min(C_f,L_1)$,
\[
 .760 L_1+.44085 C_f-D_f\ge.20085\max(L_1,C_f).
\]
Thus \eqref{ad:Fbalance} becomes
\begin{equation}\label{sp:Fbalance}
 \begin{aligned}
 I_i&\ge I_*-.110E-.240L_1-.0591C_f,\\
 k&\ge.890E+.2008\max(L_1,C_f)+(y+b)/2 .
 \end{aligned}
\end{equation}
The first line retains $8\varepsilon$ on the positive part.

Use $I_i\ge0$ for the direct estimate of $\widehat G$,
and $\bar G+15570\varepsilon<.003888$ in \eqref{qr21:Fupper}.
The initial and subsequent bounds are
\[
 \begin{gathered}
 T_0>.20907,\quad T_0/2-a_F>.0928,\quad z_c<.33910,\quad
 G<2(.003888),\\
 E+C_f+4\rho<.007774,\quad C_f+c+4\rho<.007773
       \quad\text{at a longer step for the second bound},\\
 \rho<.001949,\quad v<.00130,\quad k<.01558,\quad
 s+y<.24690,\quad m>.98050,\quad H-S>.75310 .
 \end{gathered}
\]
Here $2(\bar G+\eta)+.0001(.007774)<.007773$.
For $Q\le W$ we use
\[
 \begin{gathered}
 D_f-.44085C_f\le.55915L_1,\qquad .240+.55915+.04<.840<.7117(1.186),\\
 .902-T_0+.02678-2\bar G>.7117,\qquad
 F_a(d)\le.1144E+.840L_1,\qquad F_a'(d)<-.7117
 \end{gathered}
\]
on the range $a\ge.02678$, $0\le d\le f(a)$.
The alternative with $A_a(f)>0$ for $c<10^{-6}$ is unchanged.
For larger $c$ use $.02678+1.0001(.007774)<a_1$ below $.02678$.
On the table intervals the tests for $F_a(d_0),X_0,P_0,C_0(a)$
following \eqref{ad:Fbalance} apply with cutoffs $.02678,.03305$,
coefficient $.2008$ in $1.186X<.2008$, and
\[
 \begin{gathered}
 c\le C_0(a)-1.84\lambda,\qquad
 a+C_0(a)+\varepsilon<a_++ .000827\quad(a\ge a_T),\\
 s_*-6a_+-4(.000827)/1.84>100\varepsilon .
 \end{gathered}
\]
We use the same available length comparison with the division at
$.03612$. For $a=a_*$ the final interval gives
$F_a(f-.000450)>F_a(f-.00043790)>0$.

\textit{The range $Q>W$.}
Set $a_s=.030585$, $d_a=.019325$. Use $\mathcal L(a,0)>0$
up to $a_s$ and on the small-$G_0$ terminal interval, and
$\mathcal L(a,d_a)>0$ on $[a_s,.036]$. At $a\ge a_b$ we have
$f(a)-.000440<d_a$. Use $k=k'+.2008C_f$ in \eqref{qr21:Fqa}.
The estimates there remain valid since
\[
 .98050-.909-10\varepsilon>9(.007774+\varepsilon),\qquad
 Y_0-C_f\ge a_F-.007774-.00130>.00005 .
\]
For $m-D-6W\le2x$, $Q<Q_b$ and $a>a_s$, the inequality
$9(C_f+\varepsilon)\ge2w$ would imply
$a\le4.5(.007774+\varepsilon)<.03500$, whence
\[
 m-D-6W\ge .2120-6(.03500)-12(\bar G+\eta)
          +12(.49995)(2(.03500)/9-\varepsilon)>2x .
\]
Thus $9(C_f+\varepsilon)<2w$. We have $T>.06$, $T>5\gamma_1$,
$w>a_s-.007774>.022$. The first zero frequency in
\eqref{st:Forigin} is estimated on the same support as in
Section~\ref{ad:ordinary}, with the same $U_0,U_b$.
On $[.036,a_b]$ and $d_a\le d\le f(a)$ the substitution
$24dc\ge4d(S-6w)-24dv-8dx$ and \eqref{sp:Fbalance} give
\[
 2000\varepsilon+16dx\ge\mathcal H(a,d)+12dU_b(d).
\]
Here $\mathcal H(a_b,d_a)>-.000181$ by integration.
On $.036<a<a_b$ we have
$\partial_a\mathcal H(a,d_a)<0$ and $\partial_d\mathcal H>.06$.
Thus the right side is bounded below by
\[
 -.000181+.06(d-d_a)+12d\min\{.0043,(s_*-6a_b)/3,s_*/6-1.86d\}.
\]
This is concave in $d$. Its values at $d_a$ and $f(a_+)$ are
$.00016501799$ and $.000008350197951872$, both greater than
$2100\varepsilon$.

For $d<d_a$, use \eqref{ad:Froom} with $12(.2008)-60d$ in
place of $12(.2013)-60d$. Put
\[
 d_c=\begin{cases}
 .010446(a-a_s)/(a_1-a_s),&a_s\le a\le a_1,\\
 .010446+.001487(a-a_1)/(a_+-a_1),&a_1\le a\le a_+ .
 \end{cases}
\]
For each alternative of $U_b$ we verify
$\mathcal L_2(a,z)>2001\varepsilon$ at $z=d_c,d_a$.
The same concavity excludes $d_c\le d\le d_a$.
For $0\le d<d_c\le.011933<f(a_s)$ we have
\[
 \begin{gathered}
 \frac{\mathcal L_2(a,d_c)-\mathcal L_2(a,d)}{d_c-d}
 \le b_1-48D_c(d)+.0516<1.069(12(.2008)-60d),\\
 E+\max(L_1,C_f)\le1.069(d_c-d),\qquad
 Q\ge Q_d=2\{a-v-1.069(d_c-d)-d\bar n\}.
 \end{gathered}
\]
Use \eqref{ad:Fpair} with this $Q_d$.
For the last case, $d>.0095$ implies $a>.034$ and
\[
 \begin{aligned}
 Q-C_f-\varepsilon-W_*&\ge a-v-3.207(d_c-d)-1.86d-\varepsilon\\
 &>.034-.00130-3.207(.01194)+1.347(.0095)-\varepsilon>.00155 .
 \end{aligned}
\]
Apply the preliminary estimates with $W_*$ first, using
$J_{\rm p}=J_*-.16d$ and then $J_{\rm p}=J_*$. For ordinary
lengths we get $B(J_*)<.80$, $S_l>.18035$ as before.
Since $c_1<.01997$ and $P'-C_f>.024$, the construction following
\eqref{ad:Fpair} gives $X=W_*+.00155$ in the last case.
The same four comparisons in \eqref{VC:n20f:gaps} apply in all
three cases.

\textit{Projection.}
Use $C=.00043990$, $b_0=.00088590$. The last longer step,
if it crosses $a_*$, has $\omega_t<.000827$.
For $l\ge a_T$ the table gives
$\Delta\le.000450+.18(a_+-r-\varepsilon)$.
The terminal calculation of Section~\ref{ad:ordinary} yields
\[
 \begin{aligned}
 I'&\ge I_e-.110E-.240L_1-.0591(C_f+h_t),\\
 d_i&\ge d_*-.80h_t-.23E-1.236L_1,\\
 I_e&=I_*(a_+)-2\varepsilon
   =\frac{829965297392562037438552819}{246166822986750000000000000000},\\
 d_*&=f(a_+)-.000450-\varepsilon=.0193065199 .
 \end{aligned}
\]
With the new upper bounds on $r_0$ and $\omega_t$ the last
removal still gives $t_0+\mathcal D>0$, $-6h_t<\mathcal D<.013$
and $z_t-m_t>0$. The coefficients in \eqref{pnew:Fentry} satisfy
\[
 \begin{aligned}
 -.5+.110+d_*+.23(.013)&<-.367,\\
 -.5+.0591+.80(.013)+.020(6)&<-.18,\\
 (.240+.013(1.236)-.276)L_1+.276D_f-.44085C_f
 &\le(.240+.013(1.236)-.44085)C_f\le-.18C_f .
 \end{aligned}
\]
In particular
\[
 \begin{aligned}
 C_i&=(1-2d_*)\bar G-I_e-d_*(T_0-2a_+-.139-b_0)\\
 &=\frac{184031901382365563430278917651}
         {418483599077475000000000000000000}
   <.000439759<C-5\varepsilon .
 \end{aligned}
\]
For the projection and both zero frequencies use
$r_0\le.007774$, $a_*-2(.007774)>.02113$ and
$b_0-4\varepsilon-2C>.000005$.

\textit{The return intervals.}
In \eqref{ad:Fproject} put
\[
 \begin{gathered}
 r_{\max}=.01305,\quad w_l=.03544,\quad w_h=.03668,\quad
 s_l=.22276,\quad s_h=.23511,\quad s_J=.22454,\\
 f_R(r)=.019136-.3956r-2.63r^2,\quad
 \sigma(r)=.07934r-.896r^2,\quad
 I_R(r)=\int_0^r f_R(t)(2+\sigma'(t))\,dt .
 \end{gathered}
\]
Here $f_R(0)<d_*$, $I_R'<.04$, $2I_R\ge\sigma$ and
\[
 \begin{gathered}
 \rho_0=\frac{C+3\varepsilon}{1-2d_*}
     =\frac{4399003}{9613869602}<.000464,\quad
 s_*-4\rho_0>s_l,\quad s_*-8d_*\rho_0>s_J,\\
 \Xi_F+4\rho_0+4(C+3\varepsilon)<s_h,\quad
 B^\dagger\le b_0+2(C+3\varepsilon)/.18+x<.00587,\quad
 w^\dagger>.02225 .
 \end{gathered}
\]
Use the original $L$ and all representatives in the projection
of Section~\ref{ad:ordinary}. Assuming $d_j\ge f_R(r_j)$ at earlier
steps gives \eqref{ad:Fproject} with $1-2d_*=.9613869602$.
In the preliminary estimate $v\le.0075$ use
$S-6(.0075)\ge s_l-6r_{\max}-6(.0075)>.098$,
which suffices for \eqref{VC:n20f:loss} since $Y_0>.004$.
Then for a contributing class with $d<f_R(r)$,
\[
 \begin{gathered}
 .367E+.724L+3v+dB^\dagger\le C-I_R(r)+5x,\;\;
 E<.00122,\;\; L+v<.00062,\;\; v<v_k=.000149,\\
 k_R<.0031,\;\; m>.92,\;\; H-v>.92083,\;\;
 .850<n<\min(.93,H-.000149),\;\; n'-D-z>.025 .
 \end{gathered}
\]
The two bounds on $n$ are checked separately. As in
Section~\ref{ad:ordinary}, the comparison with $\kappa_d$
gives $Q>W$, and $Q+h<\min(.151,m-D)$.
Suppress the daggers and use $\gamma_1=\widehat G-dB'$ as there.

With $\mathcal J=[.005,.01075)$ take
\[
 \begin{gathered}
 d_R=\begin{cases}
 .011950-1.213r,&0\le r<.005,\\
 .011864-1.213r,&.005\le r<.0061,\\
 .003976-1.33(r-.0065),&.0061\le r<.0074,\\
 .002756-.19(r-.0074),&.0074\le r<.0082,\\
 .002606-.533(r-.0082),&.0082\le r<.0095,\\
 .00229-.28(r-.010),&.0095\le r<.010,\\
 .002318-.28(r-.010),&.010\le r\le.01305,
 \end{cases}\\
 d_T=\begin{cases}
 .00512-.692(r-.0065),&r\in\mathcal J,\\
 d_R,&r\notin\mathcal J .
 \end{cases}
 \end{gathered}
\]
For $d\le d_R$ and $r<.0074$ use the same $Q_d$ and triangle
$.367E+.724L\le C-I_R+5\varepsilon$ as in Section~\ref{ad:ordinary}.
For $d\le d_R$ and $r\ge.0074$ use \eqref{qr21:Iincidence} and
\eqref{qr21:Ftail} with $k=30,32,33,34,35$ on the successive
intervals with endpoints
\[
 .0074,\ .0095,\ .010,\ .0111,\ .01175,\ .01305 .
\]
Use the succeeding choice at interior endpoints.
Keep $p_2=.84790$, $U_1=.896d_R$, $U_2=p_2d_R$,
$\delta_R=.060d_R+\eta/2$ and
$g_0=\widehat w-(C-I_R+10\varepsilon)/.367$,
where $\widehat w=w_h-r-2\varepsilon$.
The incidence hypotheses follow as before, with $d_R\le.002756<.002894$.

Put $\Lambda_R=C-I_R+\eta$. For $d>d_T$ use
$c=x\lfloor(\gamma_1+\eta)/(2dx)\rfloor$. We verify
\[
 \begin{aligned}
 2d_T(w_l-r-v_k-2\varepsilon)&>\Lambda_R,\\
 2d_T\{s_J/2-w_h-2r-4(C-I_R)-12\varepsilon-6\eta\}
   &>3\Lambda_R .
 \end{aligned}
\]
Use $T\ge s_l/2-w_h-2r\ge.04860$ after projection and
$D\ge1-s_h=.76489$. If $\nu<c$, we have $T>5\gamma_1$ and
$(.96-2/3)T>.0043+6v_k$. Thus the proof of \eqref{st:Forigin}
on the projected support in Section~\ref{ad:ordinary} applies.
The coefficient of $v$ is at least $36-72d$. For each
$V_1\in\{.0043,(s_*-6w_h)/3,2z_R\}$, $z_R=\widehat w-1.862d$,
the two endpoint tests at $d_R,f_R$ give
\[
 \ell(s_*-6w_h-12C+12I_R)+24dz_R+12dV_1>2100\varepsilon ,
\]
excluding $\nu<c$ by concavity. For $\nu\ge c$ the proof of
Lemma~\ref{qr21:Fpartial} gives $g>S/2-3c$. Use the same
$Q_s=s_*-6r+6C+.000015-3\sigma(r)-2d\bar n_R-3\Lambda_R/d$
and the comparisons of \eqref{VC:n20f:gaps}.

\textit{A sharper estimate on each transformed class.}
We prepare the estimates for $d_R<d\le d_T$. In this paragraph
index the two successive images by $i=1,2$. On image $i$ put
\[
 \begin{gathered}
 S_i=H_i-D,\quad T_i=S_i/2-Y_i,\quad
 z_i=T_i+B_i,\quad B_i=\widetilde b_i-\Delta_i,\quad
 b_i\le\widetilde b_i<b_i+x,\\
 G_i'=G_i-\Delta_i/2,\qquad
 P_i=H_i-Y_i+B_i/2,\qquad n_i=H_i-2Y_i .
 \end{gathered}
\]
Here $D$ is still an upper bound for the ordinary length,
$Y_i$ is the new auxiliary length and $\Delta_i\ge0$ is the
shortening of the prime product. The lower exponent of the
selected positive sum is $P_i-G_i'$. The outside radical of
length $\nu_i$ is coprime to the auxiliary ideal and its square
divides the new free variable. Keep all representatives and use
zero count deficit only in upper estimates on the image.
Let $v_i,Q_i,h_i,g_i,d_i$ be the data of the selected image
class in \eqref{VC:n20f:tuple}. In particular $d_i$ is determined
by the prime sums on this class. Removing the sixth root gives
$Q_i\ge Y_i+\nu_i-v_i$.

We will have $B_i>4x$, $T_i>b_i+2x$ and
\[
 \begin{gathered}
 G_i\le D_{i,+} b_i-\eta+3x,\qquad D_{i,+}<.01,\qquad
 (S_i-6Y_i)/4>D_{i,+}T_i,\\
 3v_i+d_i B_i\le G_i'+5x,\qquad Y_i>v_i .
 \end{gathered}
\]
Since $0\le d_i\le.5$ the shortening contributes
$-(.5-d_i)\Delta_i\le0$. Hence
\[
 \begin{aligned}
 3v_i-5x&\le G_i'-d_iB_i\le(D_{i,+}-d_i)b_i-\eta+3x,\qquad d_i<D_{i,+},\\
 G_i'+d_i(T_i-B_i)&\le D_{i,+}T_i-\eta+3x<(S_i-6Y_i)/4-\eta/2 .
 \end{aligned}
\]
Thus $D<n_i<H_i-v_i$. For \eqref{VC:n20f:choice} take
$Z_*=D+z_i$ and decrease $J_*$ from
$H_i/2+S_i/4-Y_i/2-G_i'-v_i$ by
$(S_i-6Y_i)/4-G_i'-d_i(T_i-B_i)-\eta/2$.
For $n'_i=D+x\lfloor(n_i-D)/x\rfloor$ append
$(n'_i-D-z_i)/x$ copies of the prime sum attaining $d_i$,
since $n_i-D-z_i=T_i-B_i>x$. For actual ordinary length
$D'\le D$ the lower exponent $v_i+J_*+n'_i/2+d_i(D+z_i-n'_i)$
still applies. The upper estimate in \eqref{v4op:class}
is nondecreasing from $D'+n'_i-D$ to $n'_i$. Thus the proof of
\eqref{VC:n20f:op} gives $g_i\le Q_i/2+n_i d_i$.
Only for this count restore the primes omitted at the current
sixth root alone, keeping all previous omissions.

Let $0<Z_i\le\min(\nu_i-Y_i,2T_i)$, and put
$M_i=H_i-6v_i-Q_i-h_i$. The case $z_i<(M_i-D)/2$ in
\eqref{VC:n20f:upper} gives
$Q_i+h_i<2Y_i-6v_i-2B_i$, contrary to $Q_i\ge Y_i+\nu_i-v_i$.
For the other case keep the term in \eqref{VQ:pushf:upper}
before its omission in \eqref{VC:n20f:upper}.
At fixed sixth root and higher tuple keep length
\[
 t_i^{\,u}=x\lfloor(M_i-D)_+/(2x)\rfloor
\]
in the upper estimate only. Bound the remaining prime sums
on the selected class before enlarging the sum over the first
component, preserving all omissions and symbol zeros. For
$M_i\ge D$ use \eqref{v4shift:product} with $D'+2t_i^{\,u}\le M_i$.
For $M_i<D$ use \eqref{v4shift:ordinary} and $M_i\le3M_i/4+D/4$.
As in the proof of \eqref{VQ:pushf:upper},
\[
 \begin{aligned}
 P_i-G_i'&\le v_i+g_i+3M_i/4+D/4+z_i/2-d_i(z_i-t_i^{\,u})+2x,\\
 z_i-t_i^{\,u}
 &\ge B_i+\min\{T_i,3v_i+(Q_i+h_i)/2-Y_i\}\ge B_i+Z_i/2 .
 \end{aligned}
\]
Consequently
\begin{equation}\label{sp:Fupper}
 \begin{aligned}
 Q_i+3h_i
 &\le2Y_i+4G_i'+4d_i(n_i-B_i-Z_i/2)-14v_i+8x\\
 &\le2Y_i+4G_i+4d_i(n_i-b_i-Z_i/2)-14v_i+8x .
 \end{aligned}
\end{equation}
The coefficient of $\Delta_i$ is $4d_i-2\le0$.
The count of tuples still uses the full $n_i$.

\textit{The first image.}
Suppose $d_R<d\le d_T$, so $r\in\mathcal J$.
Keep the split of \eqref{ad:Fsplit} according to
$u_c=E+L+\lambda$. With $v_m=(C-I_R+5\varepsilon)/3$ and
$E_m=3v_m/.367$ put
\[
 (\chi,M_c,\rho_R)=
 \begin{cases}
 (0,.000014+v_m,.000014),&u_c<.000014,\\
 (.0000049,3v_m/.724,(C-I_R+3\varepsilon)/.961),&u_c\ge.000014 .
 \end{cases}
\]
Thus $L+v\le M_c$, $\lambda\le\rho_R$ and
$\gamma_1+\eta\le\Lambda_R-d(.000005+2C-\sigma(r))-\chi$.
Let $h_r=r-.0074$, $t_d=d-d_R$. Replace
\eqref{ad:Fprescribe} by the following choices, where $p$ is
the integer in $b_2=pc_2$.
{\small
\[
 \begin{array}{c|cccccc}
 r&p&b+2.5t_d&c_f+.4t_d&N&\sigma_1&q_m\\ \hline
 {[.005,.0068)}&4&.01372+1.7h_r&.01782-.90h_r&.8305&.0110&.00337\\
 {[.0068,.00725)}&5&.01550+2h_r&.017515-.94h_r&.8320&.0149&.00311\\
 {[.00725,.0074)}&6&.01820+3.7h_r&.017075-1.24h_r&.8345&.0149&.00287\\
 {[.0074,.01075)}&6&.01820-1.4h_r&.017075-1.32h_r&.8345&.0149&.00287
 \end{array}
\]
}
Take $c=x\lfloor c_f/x\rfloor$ and
\begin{equation}\label{sp:Fprescribe}
 \begin{aligned}
 A_b+\chi&=\begin{cases}
 \Lambda_R-d(.000005+2C-\sigma(r)+2c_f-b),&r<.0082,\\
 (.0070-.62h_r-.54t_d)b,&r\ge.0082,
 \end{cases}\\
 n_m&=.906-4(r-.005),\qquad Z_c=c_f-\varepsilon-2M_c-2n_m d,\\
 T_{10}&=s_*/2-2\rho_R-w_h-2r-2c_f-3v_m-2\varepsilon,\\
 d_-&=\frac{Z_c-4A_b-.000049}{4(N-\sigma_1)},\qquad d_+=A_b/b .
 \end{aligned}
\end{equation}
The polynomial tests give
\[
 \begin{gathered}
 .0015<d<.01,\qquad .0075<b<.019,\qquad
 .0122<c_f-\varepsilon\le c\le c_f<.0204,\\
 .00223<d_-<d_+<.00835,\quad A_b<.000145,\quad b+Z_c/2>\sigma_1+8\varepsilon,\\
 A_b+\chi\ge\Lambda_R-d(.000005+2C-\sigma(r)+2c_f-b),\\
 \bar n_R<n_m,\qquad v_m<.000092,\qquad E_m<.00074 .
 \end{gathered}
\]
In particular $2dc+(d_+-d)b\ge\gamma_1+\eta-2dx$.
Use $Y=w-\omega-c$ and $\nu=Q-w+\omega$.
As in \eqref{ad:Ffirst} we obtain
\[
 \begin{gathered}
 \nu\ge\widehat w-(C-I_R+5\varepsilon)/.362-2n_m d>.0195,\\
 \nu-Y\ge c-2(L+v)-2nd\ge Z_c,\\
 .0095<\widehat w-E_m-v_m-c_f\le Y\le w_h-r-c_f+\varepsilon<.015,\\
 n_1\le H-2\widehat w+2E_m-4(c_f-\varepsilon)<N-4\varepsilon,\\
 S_1\le s_h-6r-6(c_f-\varepsilon)<.096,\\
 S_1-6Y\ge s_l-6w_h-6v_m>.0021,\\
 .0239<T_{10}\le T_1\le s_h/2-w_l-2r-2(c_f-\varepsilon)<.036 .
 \end{gathered}
\]
Here $H_1=H-6v-6c$, $Y_1=Y$ and
$0<Z_c<.0204-2(.87)(.0015)<.0178$.

Assume \eqref{ad:Fsmall}, namely $g\le S/2-3c-(.5+d_+)b$.
Use the proof of Lemma~\ref{qr21:Fkeep} as following \eqref{ad:Fsmall} with
the present $c,b,d_+$. Prescribe $p'f_1=p_1ef_1$ before
enlargement. Keep the occurring outer products $p_1f_1$ of
length $Q-c$ through both zero frequencies. The discarded length
$t=x\lfloor(B'+2c+3v-\omega-b)/x\rfloor$ satisfies $0<t<z$,
since $2c>b+x$ and $2c+3v-b<T$. Also $H-6v-2Q>4c$.
For the first zero frequency we use the full difference
following \eqref{ad:Fsmall}, bounded below by
\[
 .0195-.0204-C+.49(.0075-3v_k)>0 .
\]
For the second the difference is at least
$S/2-3c-g-(.5+d_+)b+\eta-2x>0$.
After separation into positive sums absorb $f_1^2$ with divisor
multiplicity, retaining the condition that the free variable has
a square divisor with squarefree root of length $\nu_1=\nu$
coprime to $p_1$. Keep the omissions at the fixed sixth root
and all previous omissions.

Take $b_1=b$, $D_{1,+}=d_+$. The calculation preceding
\eqref{ad:Fimage} yields
\[
 G_1\le A_b-\eta+3x,\qquad B_1\ge b-2G_1-6x>.0072 .
\]
Indeed on either image $H_i>D>.75$,
$D+T_i+\widetilde b_i<H_i$ and $.96H_i<H_i-Y_i$.
Exceptional pairs are negligible, and the upper exponent
$H_i-Y_i+(B_i)_+/2+3x$ from \eqref{VC:n20f:back} gives
$B_i\ge b_i-2G_i-6x$.

Use primes for the tuple data of the first image.
By \eqref{VC:n20f:basic},
$3.5v'\le Y/2+G_1'+2x$ or $5v'\le Y-B_1/2+G_1'+2x$.
Thus $v'<.0024$, $Y-v'>.004$, $.03<S_1-6v'<.30(H_1-6v')$ and
$S_1/6>Y/2+G_1'$. Since $S_1-6Y>.0021$,
\eqref{VC:n20f:loss} gives
\[
 \begin{gathered}
 3v'+d'B_1\le G_1'+5x,\quad v'<.000049-20\varepsilon,\qquad
 3v'-5x\le\gamma'=G_1'-d'B_1\le A_b-d'b-\eta+3x .
 \end{gathered}
\]
We have $T_1>b+2x$ and $.00835(.036)<.00052<(S_1-6Y)/4$.
Use \eqref{sp:Fupper} with $Z_1=Z_c<2T_1$, so
\begin{equation}\label{sp:Fimage}
 \begin{aligned}
 Y+\nu-v'&\le Q'\le 2Y+4A_b+4d'(N-\sigma_1)-14v'+8x<.065,\\
 g'&\le Q'/2+n_1d'\le Y+2A_b+(3N-2\sigma_1)d'+4x .
 \end{aligned}
\end{equation}
This gives $d_-<d'<d_+$, since
$4(N-\sigma_1)d'\ge Z_c-4A_b+13v'-8x$.

\textit{The second product.}
Only after this selection replace \eqref{ad:Fadaptive} by
\begin{equation}\label{sp:Fadaptive}
 \begin{aligned}
 T_b&=T_{10}-2A_b-4\varepsilon,\qquad K=3+.51p,\\
 q&=\min\{q_m,(T_b-(3N-2\sigma_1)d')/K\},\qquad
 y_2=\begin{cases}
 d_-,&q=q_m,\\ d',&q<q_m,
 \end{cases}\\
 R_2&=A_b+10^{-7}-y_2\{b-(p-2)q\},\qquad
 D_+=R_2/(pq),\quad c_2=x\lfloor q/x\rfloor,\quad b_2=pc_2 .
 \end{aligned}
\end{equation}
We check $b-(p-2)q_m>.00035$ and
$b(T_b-.0004K)>(3N-2\sigma_1)A_b$.
Using $y_2\le d'<A_b/b$ we obtain
\[
 \begin{gathered}
 .0004<q\le q_m<.0034,\qquad .00039<c_2\le q,\\
 0<A_b-bd'+10^{-7}+(p-2)qd'\le R_2\le A_b+10^{-7}<.000146 .
 \end{gathered}
\]
The first comparison in \eqref{sp:Fthird} below gives $D_+<.01$
before any selection on the second image. Hence \eqref{sp:Fimage}
gives the two inequalities
\begin{equation}\label{sp:Fsecond}
 \begin{aligned}
 g'&\le S_1/2-Kq\le S_1/2-3c_2-(.5+D_+)b_2,\\
 2d'c_2+(D_+-d')b_2&=(pD_+-(p-2)d')c_2\\
 &\ge A_b-bd'+10^{-7}-pD_+x>\gamma'+\eta .
 \end{aligned}
\end{equation}
These hold for either sign of $D_+-d'$.

Apply the second transformation following \eqref{ad:Fretain}
with $\omega'=\log_U q_{(p_1,b'_6)}$ and
\[
 t_2=x\lfloor(B_1-(p-2)c_2+3v'-\omega')/x\rfloor,\qquad
 \widetilde b_2=B_1+2c_2+3v'-\omega'-t_2\in[b_2,b_2+x).
\]
Indeed $B_1-(p-2)c_2>.00035-2(.000145)-6x>x$ and $3v'<T_1$.
Thus $0<t_2<T_1+B_1$. Also $H_1-6v'-2Q'>4c_2$ and
$Y-v'-\varepsilon>.0034$. Prescribe
$p_1/(p_1,b'_6)=p_2e_2$ with $e_2$ of length $c_2$,
and retain the occurring outer products $p_2f_2$ of length
$Q'-c_2$ through both zero frequencies. For the first use
\[
 b_2>3v',\qquad
 \nu'=Q'-Y+\omega'\ge\nu-v'>.0195-.000049>c_2+.000145 .
\]
For the second \eqref{sp:Fsecond} gives a difference at least
$S_1/2-3c_2-g'-(.5+D_+)b_2+\eta-2x>0$.
Separate into positive sums, preserving the omissions, including
those at $b'_6$. Retain the square of the new outside radical
$f_2$ of length $\nu_2=\nu'$ coprime to $p_2$, with the same
divisor multiplicity. Only now drop the previous square condition.

Put $H_2=H_1-6v'-6c_2$, $Y_2=Y-\omega'-c_2$, $D_{2,+}=D_+$.
Now
\[
 \begin{gathered}
 Y_2>.0095-.000049-.0034>.00605,\qquad
 S_2-6Y_2>.0021-6(.000049)>.0018,\\
 .016<T_{10}-2q-.000147\le T_2\le T_1,\qquad
 n_2\le n_1-4c_2<N-4q,\\
 G_2\le D_+b_2-\eta+3x<R_2,\qquad B_2\ge b_2-2G_2-6x>.00125 .
 \end{gathered}
\]
In the estimate for $n_2$ use the $4\varepsilon$ in the
bound for $n_1$. In each case of the table,
$.0239-.000147-(p+2)q_m>2\varepsilon$, so $T_2>b_2+2x$.
The two alternatives of \eqref{VC:n20f:basic} on this image give
$v''<Y_2/5+.000030$ since $5(.000030)>G'_2+2x$
and $.2Y_2>G'_2+2x$. Thus $Y_2-v''>.004$,
$S_2/6>Y_2/2+G'_2$ and
\[
 .03<2(.016)+.8(.00605)-.000180<S_2-6v''<.30(H_2-6v'').
\]
By \eqref{VC:n20f:loss},
\[
 \begin{gathered}
 3v''+d''B_2\le G'_2+5x,\qquad v''<.000049,\quad d''<D_+,\\
 3v''-5x\le\gamma''=G'_2-d''B_2\le(D_+-d'')b_2-\eta+3x .
 \end{gathered}
\]
Here $.01(.036)<.00045<(S_2-6Y_2)/4$.

Write
\[
 Z=Z_c+q-.000049,\qquad W_2=pq+Z/2,\qquad N_2=N-4q-W_2 .
\]
Since $v'<.000049-20\varepsilon$,
$\nu'-Y_2\ge Z_c+c_2-v'>Z+18\varepsilon$.
Use $Z_2=Z+12\varepsilon$ in \eqref{sp:Fupper}. Indeed
\[
 \begin{gathered}
 0<Z_2<.0178+.0034<2T_2,\qquad
 b_2+Z_2/2\ge W_2+(6-p)\varepsilon\ge W_2,\\
 W_2<6(.0034)+(.0178+.0034)/2=.031,\quad
 N_2>.8305-4(.0034)-.031>.785,\quad W_2<.04N_2 .
 \end{gathered}
\]
We have $n_2-b_2-Z_2/2<N_2$, while the tuple count uses
$n_2<N_2+W_2$. Consequently
\begin{equation}\label{sp:Fimage2}
 \begin{aligned}
 Y_2+\nu'-v''&\le Q''\le2Y_2+4R_2+4N_2d''-14v''+8x<.065,\\
 g''&\le Q''/2+n_2d''\le Y_2+2R_2+(3N_2+W_2)d''+4x\\
 &\le Y_2+2R_2+3.04N_2d''+4x .
 \end{aligned}
\end{equation}

\textit{The last product.}
Take
\[
 \begin{aligned}
 M_2&=Z-4R_2,\qquad D_-=\frac{M_2}{4N_2},\\
 P_2&=N_2R_2-pqM_2/4=N_2pq(D_+-D_-),\\
 T_{20}&=T_{10}-2q-.000147-2R_2-8\varepsilon .
 \end{aligned}
\]
From \eqref{sp:Fimage2} we get $4N_2d''>M_2$.
Since $R_2\le A_b+10^{-7}$,
\[
 M_2\ge4(N-\sigma_1)d_-+q-4\cdot10^{-7}>4N_2(.00223),
\]
using $.0003996>4(.0149)(.00223)$.
Thus $.00223<D_-<d''<D_+$.
The four tests replacing \eqref{ad:Fthird} are
\begin{equation}\label{sp:Fthird}
 \begin{aligned}
 .01pq-R_2&>0,\\
 .0046M_2-2P_2-6N_2\varepsilon&>0,\\
 M_2(T_{20}-.760M_2)-6P_2-18N_2\varepsilon&>0,\\
 pq(T_{20}-.000001)-3.04R_2N_2&>0 .
 \end{aligned}
\end{equation}
Choose
\[
 x\le c_3=x\left\lfloor\frac{\gamma''+\eta}{2d''x}\right\rfloor
 \le\frac{pq}{2}(D_+/d''-1)+\frac{3\varepsilon}{2d''}<.0046 .
\]
Indeed the upper bound is decreasing and the second test gives
its value at $D_-$ less than $.0046$ after multiplication by
$M_2$. The last two tests give
\[
 3.04N_2t+\frac{3pq}2(D_+/t-1)+\frac{9\varepsilon}{2t}<T_{20}
       \qquad(t=D_-,D_+).
\]
At $D_-$ multiply by $M_2$ and at $D_+$ use
$9\varepsilon/(2D_+)<.000001$. Convexity gives the inequality
at $d''$ as well.

Apply the proof of Lemma~\ref{qr21:Fpartial} as after
\eqref{ad:Fthird}, retaining all sixth root omissions. The
required inequalities follow from the bounds above, namely
\[
 \begin{gathered}
 \min(Y_2-v''-\varepsilon,\nu'-v'')>.0046,\qquad
 4d''c_3>2\gamma''+13\varepsilon,\qquad S_2-6Y_2>6v''+2x,\\
 H_2-6v''-2Q''>.75-6(.000049)-2(.065)>4c_3,\qquad c_3<.35T_2,\\
 T_2-2c_3-3v''>.016-.0092-.000147>3\varepsilon,\qquad
 2c_3+2v''+10\varepsilon<.96T_2 .
 \end{gathered}
\]
We obtain $g''>S_2/2-3c_3$, contrary to \eqref{sp:Fimage2} since
\[
 T_2<2R_2+4x+3.04N_2d''+3c_3
      <2R_2+4x+T_{20}\le T_2 .
\]
This excludes \eqref{ad:Fsmall}, giving \eqref{ad:Fres} with
the choices in \eqref{sp:Fprescribe}, specifically
\[
 Q\ge2(g-nd)>s_*-6r-4\rho_R-6c_f-b-2A_b-2d\bar n_R .
\]
The four comparisons in \eqref{VC:n20f:gaps} use the values of
$\rho_R,A_b$ belonging to the original class in each case.

\textit{Rational verification and conclusion.}
Use the normalized Bernstein coefficients as at the end of
Section~\ref{ad:ordinary}. Use the 82 closed intervals in the
first table for the length tests. For $d=uf(a)$ divide at
$.017074,.0266,a_1,.0352,a_t,.036,a_+$, using
$C_f=0,\min(a-a_F,.007774)$ and the endpoints for
$k',k,v,\rho$ with the bounds just given. The small-$G_0$
comparison uses $[.0284-\varepsilon,.0284]$. For $d=ud_c$
and the divided difference use eighths between successive
$a_s,a_1,.0352,a_t,.036,a_+$ with the same choices for
\eqref{ad:Fpair} as in Section~\ref{ad:ordinary}.

Use the following endpoints for $r$.
\[
 \begin{gathered}
 0,\ .004,\ .005,\ .0054,\ .00565,\ .00585,\ .0061,\ .0065,\ .00655,\\
 .0066,\ .0068,\ .007,\ .0072,\ .00725,\ .0074,\ .0078,\ .0082,\\
 .0087,\ .009,\ .0095,\ .01,\ .01075,\ .0111,\ .01175,\ .01305 .
 \end{gathered}
\]
Keep the four affine substitutions for $d$ and the two choices
in \eqref{ad:Fsplit}. In the upper estimates and those for
$Q_s$ and \eqref{ad:Fres} take $E=0,.00122$.
Use both endpoints of each closed interval with its interior
formulas. For \eqref{sp:Fthird} take $q=q_m$, $y_2=d_-$
directly. Otherwise put $y_2=(T_b-Kq)/(3N-2\sigma_1)$.
Each difference has degree at most four in $q$ since $N_2$
is affine and $R_2,M_2,T_{20}$ are at most quadratic.
Use the five-point matrix of Section~\ref{ad:ordinary} on each
half of $[.0004,q_m]$, then take coefficients in the unit
coordinates for $r,d$. Strict lower bounds after clearing
the positive denominators are
\[
 \begin{array}{lr}
 (1-2f)A_a(f)&3.215\cdot10^{-8}\\
 (1-2f)F_a(f)\text{ on the small-$G_0$ interval}&.000300\\
 \mathcal L_2\text{ and the divided difference}&.00000277\\
 \text{Comparisons with }Q_a,Q_b,Q_c,Q_e,\ Q_d+.00040&.0001927\\
 \text{First and third cases of }\eqref{ad:Fpair}&.0005336,\ .0000003993\\
 \text{Return, upper estimates}&.00541\\
 \text{Return, }Q_d&.000159\\
 dP(Q_s)&.0000489\\
 \text{Return, }\eqref{ad:Fres}&.000671\\
 \text{Incidence inequalities}&.0000728\\
 \eqref{sp:Fthird}\text{ at }q_m&.000002134\\
 \eqref{sp:Fthird}\text{ on the two subintervals}&.000000560
 \end{array}
\]
Thus $d\ge f_R(r)$ throughout the return. Since
\[
 I_R(.01305)=\frac{442806555186914949}{1000000000000000000000}
     > C+.00000290+10\varepsilon ,
\]
\eqref{ad:Fproject} gives the same final contradiction
$-3x\le G^\dagger<-3x$. The choices in \eqref{sp:Fprescribe}
precede the first transformation, those in \eqref{sp:Fadaptive}
precede the second and $c_3$ is fixed on the second image.
Thus the argument for uniformity at fixed $x$ in
Section~\ref{ad:ordinary} applies.
\end{proof}

\subsection{The inverse moment on a shorter interval}\label{sp:inverse}

In this subsection we refine Lemma~\ref{ad:I} on a short interval
of values of $Q$. We use the tangent at $d_b$ only for $d\le d_b$.
Above $d_b$ a direct estimate in the change of exponent suffices.
Together with Lemma~\ref{sp:F} this gives the two moment estimates
used in the proof of Theorem~\ref{sp:bound}.

\begin{lemma}[The inverse moment with a one-sided tangent estimate]\leavevmode\label{sp:I}
\resultmark{Lemma}{The inverse moment with a one-sided tangent estimate}
Assume the results listed in~\ref{hyp:v4}. Use the field
$\mathbb K\supset\mu_{12}$, characters, sums and tests of
Lemma~\ref{qr21:I}. Fix
\begin{equation}\label{sp:Irange}
 \begin{gathered}
 Q_- = .00165837\le Q\le .00165839=Q_+,\qquad \Gamma_I=Q,\\
 \Xi_I(Q)=.2328376669-.7338(Q-.001652345),\qquad
 a_I=K=.009,\qquad \epsilon_I=10^{-8}.
 \end{gathered}
\end{equation}
For
\[
 \begin{gathered}
 s\ge .213,\qquad .001\le\gamma\le Q,\qquad s+4\gamma\le\Xi_I(Q),\\
 D_0=1-s,\qquad G_0=s/4-11/204+\gamma,\qquad
 z_c=3s/2-2G_0-\epsilon_I ,
 \end{gathered}
\]
take $0<x\le X=10^{-10}$ and multiples $z_0,a_0$ of $x$ with
$|z_0-z_c|\le2x$ and $0\le a_0\le K$. Put $z_{\rm in}=z_0-2a_0=n_0x$.
Then \eqref{qr21:Igoal} holds with the uniformity of Lemma~\ref{ad:I}
for each fixed $Q$. The value of $Q$ may be chosen from
the limiting parameters in Section~\ref{sp:integer}. It is then
kept fixed in applying the estimate.
\end{lemma}

\begin{proof}
We follow Lemma~\ref{ad:I} with the changes specified below.
Write $\Gamma=\Gamma_I$, $\Xi=\Xi_I(\Gamma)$, reserving $Q$
in the moment calculations for the local length of
Section~\ref{qr21:inverse}. Put
\[
 \begin{aligned}
 s_b&=\Xi-4\Gamma,&s_{\max}&=\Xi-.004,&\tau&=.16666666,\\
 a_*&=\tau s,& A_*&=.03815,&N_0&=.93317361,\\
 b_*&=s-2G_0-.000000011-2a_*,&&&\delta&=.05825289 .
 \end{aligned}
\]

\paragraph{The initial lengths.}
In \eqref{qr21:Ivertices} use $z_0=z_c\pm2X$ at
\[
 (.213,.001),\quad (.213,\Gamma),\quad (s_b,\Gamma),\quad
 (s_{\max},.001)
\]
for $\Gamma=Q_-,Q_+$. The comparisons are affine, including
the dependence of each vertex on $\Gamma$. We obtain
\[
 \begin{gathered}
 .03549<a_*<A_*,\quad G_0<.004293,\quad .13999<b_*<.1455,\quad
 a_*-2G_0-7X>.02912,\\
 s/4-a_*/2-G_0>.03340,\quad 7s/12-a_*/2-2G_0>.10449+3X,
 \end{gathered}
\]
and, in the order of \eqref{st:Ivertices},
\[
 \begin{array}{l|r}
 \text{Expression}&\text{Strict lower bound}\\ \hline
 b_*-2G_0-.13362&2.714\cdot10^{-5}\\
 z_0-3a_*-2G_0-6X-.20900&4.326\cdot10^{-5}\\
 N_0-.892156873-2\gamma-a_*&1.33\cdot10^{-8}\\
 D_0+z_0-3a_*-.991426501&7.70\cdot10^{-9}\\
 (z_0-s/2-2G_0)/2-K&.09552\\
 3s/4-z_0/2-G_0&4.8\cdot10^{-9}.
 \end{array}
\]
In particular $z_0-3K>.29052$, so \eqref{v4tra:for} applies
for $a_0>0$ with the same exclusion of the two origins.
Also $(a_*^2-K^2)/(2N_0)>.000593$ at $s=.213$ and hence throughout.

\paragraph{Choice of the designation lengths.}
Use \eqref{wt:Ipoly} with
\[
 Q_0(u)=.55830895-.47785u-1.69563u^2+3.932u^3,
 \qquad v=a_*,\quad a_b=.03747,\quad u_b=.00901 .
\]
Keep $Q_1$, $v_0$ and the rule for $d_i',Y_i$ of
Section~\ref{ad:inverse}. In particular $p_1-p_0=u(.000625u-.000005125)$.
The same coefficient tests on $[.03549,A_*]\times[0,A_*]$ give
$.536<p_j/u<.559$, $.513<\partial_u p_j<.559$ for $j=0,1$.
For $P_{\max}(u)=p_1(u;A_*)$ we get $P_{\max}(a_b)<.0202$ and
\[
 4\int_K^{a_b+X}P_{\max}(u)
   \{1-2P_{\max}(u)+4P_{\max}(u)^2\}\,du<.00140232 .
\]
Thus $0\le R_i^*\le.521x$ and $\mathcal L<.00141$.

\paragraph{Lengths for the two powers.}
With \eqref{qr21:Imaintain} and \eqref{qr21:Iforwardcut} retain
the provisional estimates of Section~\ref{ad:inverse}. In
particular $z>.20900-5r$ and $B-2G>.13362-3(.00860)>.107$
after \eqref{v4tra:short} and \eqref{v4tra:long}.
For $d\le d_c=.02036-.55r$ and $n',N_1$ of Section~\ref{st:inverse} use $d_D=.991426501$.
Since $\nu\le9r$ and $a=a_*-r-t$, we have
\[
 \begin{gathered}
 N_0+\delta=.99142650<d_D,\qquad
 D_0+z_0-3a-\nu>d_D-6r+3t,\\
 N_0-5r-t-2\mathcal E-(N_1+2q)
   =N_0-.892156873-2\gamma-a_*>0,\\
 \frac{3(.004293+3X)+.02036(\delta+4A_*+.00141)}
      {1-2\cdot.02036}<.02 .
 \end{gathered}
\]
The mixed length therefore satisfies $N_1+2q-x<n'\le H$.
By \eqref{qr21:Imixed}, $2.5q\le H/2-J_a+r\le.5$, hence
$N_1-10^{-8}>.4177$. For $n\in x\mathbb Z\cap(N_1-10^{-8},N_1)$
the common difference in the pure and mixed comparisons
remains $13/102000000000$.

For $D>M$ apply \eqref{qr21:Istrips} with the $C_1,Z,N,E_0$
of Section~\ref{ad:inverse} and the new $N_0$.
For $N'=N_0,N$ the differences
$.96E_0-A_*/2-.004293-N'd_\circ$ exceed $.03359,.03423$,
respectively. The $18$ pieces and $114$ integer comparisons
on these nine intervals give all the same strict lower bounds
in \eqref{qr21:Iends} and \eqref{qr21:Iinteger} as in
Section~\ref{ad:inverse}. For $D\le M$ the two differences
there involving $.04874,.026624$ exceed $3.58\cdot10^{-6}$,
and $\frac87\{.5+5(.02036)+.55(N_0-5\cdot.00860)\}>1.24$.
This gives \eqref{qr21:Ifrontbounds}, including the block
comparisons. In \eqref{wt:Isharp} and \eqref{qr21:Ichoice}
the two origins are excluded as before, since
$F\ge 3s/4-z_0/2-G_0+R_i^*$ and $8h\le\ell\le9h<.09342$.

\paragraph{Polynomial and integral comparisons.}
The Bernstein coefficients of \eqref{wt:Ifirst} in bidegree
$(4,12)$ exceed $1.0297\cdot10^{-7}$. For the right side
minus the left side of \eqref{wt:Isecond} divided by $u$,
the coefficients in bidegree $(6,24)$ on the twelve rectangles
of Section~\ref{wt:inverse} exceed $3.0083\cdot10^{-7}$.
Use polynomial quotients at zero and the conversion following
\eqref{qr21:Ipbound}. The difference
$(u_b^2-K^2)/(2N_0)-.56A_*X-2(.00021)^2$ exceeds $8.29\cdot10^{-9}$.
The respective partial derivative bounds $(R_1,R_2)$ are
$(.008327,.044471)$ and $(.008483,.044549)$, both giving
$(1+.086R_2)/(N_0-A_*-R_1)<1.133$. Hence
\eqref{wt:Iindividual}, \eqref{wt:Iweighted} and \eqref{wt:Ilocal}
follow in the same order. In particular the preceding designations
are estimated first with $p_0$, using $p_1\ge p_0$ for $u\ge K$.

In \eqref{ad:Iintegral} take $p=p_1$ as above and $d_b=.02029$.
On $[.03549,A_*]$ the degree four tests give
\[
 .541<\frac{d}{dv}p(v;v)<.542,\quad
 p(.03774;.03774)<.02036,\quad 2p(A_*;A_*)<.041062 .
\]
Thus the triangle and summation estimates giving \eqref{ad:Iacc}
are unchanged. In particular
\[
 \mathcal I+d_b\mathcal L\ge I_0(a_*)-.0416(r+t)-.071(L+e)-.2X,
 \qquad 0<I_0'(v)<.04235
\]
with one-sided derivatives at the corners. Put $s_e=.2262655$,
$v_1=\tau s_e$, $\xi=\tau(s_e-s)_+$. At $v_1$ the two integrals
of \eqref{ad:Iintegral}, including the factors two, have respective
strict lower bounds $I_1=.00073033890$ and $I_2=.00000861762$
by termwise integration. Since $a_b<v_1<.03774$, we have
\[
 I_0(a_*)>I_1+I_2-.04235\xi,\qquad
 \iota=.0014779119<2(I_1+I_2-.2X).
\]

\paragraph{The one-sided tangent.}
Write $d_c=.02036-.55r$, $B_\delta=\delta+\iota$ and put
\[
 \begin{gathered}
 \Psi(d)=(N_0+\delta)d-\frac{B_\delta d}{1-2d},\qquad
 M_b=\frac{2(.00141)d_b}{1-2d_b},\\
 R_t=.92647640845,\qquad c_t=.0000546387894 .
 \end{gathered}
\]
Suppose $0\le d\le\min\{d_b,d_c\}$. As in the proof of
\eqref{qr21:Itangent}, combine $g\ge w-L-v$ with
\eqref{qr21:Ifrontbounds} and insert \eqref{ad:Iacc} in
$\mathcal E$. Here $v$ denotes the sixth-root length. This gives
\[
 \frac w2-L-\frac{P_c}2
 \le\Psi(d)+\frac d{1-2d}
       \{.08470\xi+.142L+2(d_b-d)\mathcal L\}.
\]
The discarded terms have the same signs since
$5(1-2d)>.0832+2d$, $1-2d>.0832$ and $2>.142$.
On this interval $2d\mathcal L/(1-2d)\le M_b$. Using
the tangent identity in the same proof we obtain
\[
 \begin{aligned}
 \Psi(d)+\frac{2d(d_b-d)\mathcal L}{1-2d}
 &\le\Psi(d)+M_b(d_b-d)\\
 &\le\left(N_0+\delta-\frac{B_\delta}{(1-2d_b)^2}-M_b\right)d
         +\frac{2B_\delta d_b^2}{(1-2d_b)^2}+M_bd_b\\
 &\le R_t d+c_t .
 \end{aligned}
\]
Indeed the quadratic term omitted in the second line is
$-2B_\delta(d-d_b)^2/((1-2d)(1-2d_b)^2)$. The differences in the
linear coefficient and constant in the last comparison exceed
$2.10\cdot10^{-12}$ and $2.66\cdot10^{-13}$, respectively.
Since $.142d/(1-2d)<.004$ and $.08470/(1-2d)<.0884$,
\begin{equation}\label{sp:Itangent}
 R_t d\ge w/2-1.004L-P_c/2-c_t-.0884\cdot.02036\xi .
\end{equation}

\paragraph{The three comparisons at the change of exponent.}
Set
\[
 \begin{gathered}
 W=.03771091,\qquad b_0=.001382877,\qquad
 A_0=.00069143297,\qquad C_0=.000691433,\\
 \chi_0=.00001100,\quad \chi=\min\{\xi,\chi_0\},\qquad
 E=e+r+y+\xi,\quad E'=E-\chi .
 \end{gathered}
\]
For $\widehat d=\min\{d,d_c\}$ take
\begin{equation}\label{sp:Id}
 d'=\begin{cases}
 (a_*/2-c_t)/R_t&d\le\min\{d_b,d_c\},\\
 d_b&d_b<d\le d_c,\\
 .02036&d>d_c .
 \end{cases}
\end{equation}
For each of the three expressions throughout the parameter domain,
we claim
\begin{equation}\label{sp:Imax}
 \begin{aligned}
 V(d')={}&G_0-I_0(a_*)+.2X+.290283\xi-.247697\chi\\
    &\qquad +.00141(d_b-d')_+-d'(b_*-b_0-X)<A_0 .
 \end{aligned}
\end{equation}
As in \eqref{ad:Imax}, the expression increases in $\gamma$.
On $\gamma=\Gamma$ the one-sided derivatives in $s$ are at least
\[
 \frac14-(.043+.292)\tau-
 \max\left\{\frac{.1455\tau+.03815(.5-2\tau)}{2R_t},
            .02036(.5-2\tau)\right\}>.1776 .
\]
Here $.04235+.290283+.00141/(2R_t)<.043+.292$.
On $s+4\gamma=\Xi$ the value $G_0$ is constant, $I_0(a_*),b_*$
increase and $d'>0$ is nondecreasing. Both
$.290283\xi-.247697\chi$ and $(d_b-d')_+$ are nonincreasing.
The maximum is therefore attained at $(s_b,\Gamma)$ in all three
comparisons.

At these vertices substitution at $Q_-,Q_+$ gives
\[
 \begin{gathered}
 .226199671079\le s_b\le.226199765755,\qquad a_b<\tau s_b<.03774,\\
 .00001095570<\xi<.00001097149<\chi_0,\qquad
 (\tau s_b/2-c_t)/R_t-d_b<-.00000309 .
 \end{gathered}
\]
Since $b_*-b_0-X>0$, the value at $d'=d_b$ is bounded by
the first value in \eqref{sp:Id} at the vertex.
For the first and third choices $\chi=\xi$ at the vertex
and $A_0-V(d')$ has degree at most six in $\Gamma$.
Indeed the second integral of \eqref{ad:Iintegral} has fixed
upper limit $a_b$ and degree at most five. Using the seven
values $\Gamma_j=Q_-+j(Q_+-Q_-)/6$ and the conversion following
\eqref{ad:Imax}, the respective minima of the degree six
Bernstein coefficients exceed
\[
 5.07\cdot10^{-11},\qquad 1.029\cdot10^{-5}.
\]
This proves \eqref{sp:Imax}.

In \eqref{qr21:Iturnupper} write $\widehat d=d'+(\widehat d-d')$
on $b_*-b_0-X+\mathcal L>0$. By \eqref{ad:Iacc},
\[
 -\mathcal I-d'\mathcal L
 \le-I_0(a_*)+.0416(r+t)+.071(L+e)+.2X+.00141(d_b-d')_+ .
\]
In the first case of \eqref{sp:Id}, use $w=a_*-r-t-e$ and
\eqref{sp:Itangent} to obtain
\[
 d'-\widehat d\le
 \frac{(r+t+e)/2+1.004L+P_c/2+.0884\cdot.02036\xi}{R_t}.
\]
In the second case $d'-\widehat d=d_b-d<0$, so we can discard
the whole correction. In the third case $d'-\widehat d=.55r$.
Now
\[
 \frac{.0884\cdot.02036(.1455-b_0+.00141)}{R_t}<.000283 .
\]
With $m_*=1.004(.1455-b_0+.00141)/R_t$ the five inequalities
preceding \eqref{qr21:Ibefore} all have differences exceeding
$.00054$. Hence \eqref{sp:Imax} gives
\[
 G_t\le A_0-.29(e+r+\xi)+.247697\chi+.121t+.231L+.0795P_c .
\]

Let $\alpha_0=.042303=.29-.247697$ and $\beta=3/22$.
In \eqref{qr21:Iturn} put $h_0=c+v$ with $v$ the sixth-root
length for $d\le d_c$, and $c=v=y=P_c=h_0=0$ for $d>d_c$.
In both cases $t\le h_0+x$. Using $P_c=c+2v-y$ in
the preceding estimate gives the respective coefficients
$-.4205,-2.573,-.0575$ of $c,v,y$ after extracting $-.29E$.
Hence before shortening
\begin{equation}\label{sp:Istart}
 \begin{aligned}
 \mathcal G^+&\le A_0-.29E'-\alpha_0\chi-.4205h_0
                    +.121t+\beta(h_0-t)_+,\\
 w_0&\ge W-E-t ,
 \end{aligned}
\end{equation}
where $v_1>W$. If $d\le d_c$, then \eqref{qr21:Ifrontbounds},
$G-dB\le G_t$ and $t\le P_c+x$ give
\[
 \begin{aligned}
 .29(e+r+\xi)+(4/11-.0795-.121)P_c+.769L
 &\le A_0+.247697\chi_0+10.121X\\
 &=.0006941586491\\
 &<\min\{.29(.0024),.163(.00427)\}.
 \end{aligned}
\]
In particular $e+r+\xi<.0024$, $h_0<.00427$,
$H_0\ge1-6(.0024+.00427)>.948$, and
$w_0\ge W-.0024-2(.00427)-X>.0267$. The two origin
differences of Lemma~\ref{qr21:Istart} are at least
\[
 b_0/2-C_0>0,\qquad
 2(.0267)-3(.00427)-(b_0+3(.00427)+X)/2-C_0>0 .
\]
For $d>d_c$ there is no complementary operation and $t<x$.
We then have $H_0>.948$, $w_0>.02912$.

\paragraph{Cutoffs and return cases.}
With $h=h_0+\sum b'$, $h_e=(h_0-t)_++\sum(b'-y)$ and
$\eta=10^{-8}$, the shortening rule, \eqref{qr21:Istep}
and \eqref{qr21:Irecycle} give
\[
 \begin{gathered}
 \mathcal G=G+\beta h_e\le C_0-.29E'-\alpha_0\chi-.28h,\qquad
 G\le G_0-(D_0-D)/4,\\
 B-2\mathcal G\ge b_0-2C_0-.082X>\eta .
 \end{gathered}
\]
Here $.4205-\max\{.121,\beta\}>.28$ and $C_0-A_0-.1636X=1.364\cdot10^{-11}>0$.
Use \eqref{qr21:Icutoffs} with \eqref{tr:Icutoffs}. At entry
the bounds just obtained imply these comparisons, and the
argument of Section~\ref{tr:inverse} applies down to the first
$w\le W$. Indeed $s_{\max}\le.228833245755<.228842$. At
each cutoff use $\bar D=\max\{D,D_0-.0205\}$ at $H>.774$.
As in \eqref{qr21:Ireversecut} we get $D=\bar D$ and
$\mathcal G\ge-4x$. Only after this step do we use
\[
 H-6v>(H+D)/2>(.774+1-.228842-.0205)/2>.76
\]
at the selected sixth root $v<S/12$. Also
\[
 h+E'\le(C_0+4X)/.28<.00247,\qquad
 w_0\ge W-(C_0+4X)/.28-\chi_0-X=.0352305049 .
\]

Keep $\Delta=.0000008$, $l_i=W-(i+1)\Delta$ and replace
\eqref{ad:Icases} by
\begin{equation}\label{sp:Icases}
 \begin{array}{c|ccccc}
 b&W_-&h_+&C&m&T_m\\\hline
 1&.03769978&.00000012&.000691433&46088&.0006914338230368\\
 2&.03769925&.00000065&.000691404&46088&.0006914092910712\\
 3&.03769670&.00000320&.000691273&46076&.0006912907892328\\
 4&.03768340&.00001650&.000690642&46038&.0006906725249040\\
 5&.03761740&.00008250&.000687351&45888&.0006876031585528\\
 6&.03729990&.00040000&.000671023&43888&.0006722134346376\\
 7&.03649990&.00120000&.000592473&40138&.0006318068743376\\
 8&.03510000&.00247000&.000394553&35013&.0005632724239312
 \end{array}
\end{equation}
Use the first case with $w_0\ge W_-$ and $h\le h_+$,
and stop when $w<W-m\Delta+x$.

\paragraph{The numerical recursion.}
Define the ordinates before applying the estimate for the
omitted intervals. Use the bisection following \eqref{tr:Ipartial}
in increasing order of $b$, then $i=0,\ldots,m-1$. In each
case start at $T_0=0$ and put $G_i=\max\{0,C+X-T_i\}$.
Start the bisection at
\[
 p=0,\qquad q=\min\{204000,m_{b-1,i}+1,m_{b,i-1}+1\},
\]
omitting undefined terms. At $j=\lfloor(p+q)/2\rfloor$ use
$d_\circ=10^{-7}j$ in \eqref{st:Isubst} with
\[
 H_-=.774,\qquad H_+=\min\{1,1-6(W_--l_i-\Delta)\},\qquad l=l_i .
\]
Test $l/2>Nd_\circ+X$ and apply the order comparisons with
$Z'$ in place of $Z$ and $C_1$ increased by $l/12$.
Thus require $0<u_0<u_3$ and, at all endpoints of the
pieces in \eqref{qr21:Ipiece},
\[
 t_1>.00030,\qquad R_1>2\mu,\qquad
 (\lceil V_1\rceil-1)t_1>L_1 .
\]
Check \eqref{qr21:Iinteger} at every integer in the closed
image of $V_1$ on each piece. For the normalized comparison
with a lower bound $\varepsilon$ the required polynomial is
\[
 A_k\{(k-1)t_{1,-}-L_{1,-}-\varepsilon\}
 +B_k\{(k-1)t_{1,+}-L_{1,+}-\varepsilon\}
\]
in the crossing integer $k$, using the weights of \eqref{qr21:Iinteger}.
Use $\varepsilon=0$ at the trials and $\varepsilon=10^{-17}$
at the selected ordinates. The polynomial has degree at most two.
It suffices to test the extreme integers and, in the convex case,
the integers in the interval adjacent to its minimum.
For a nonempty interval divide the positive minimum by the
maximum of $A_k+B_k$ and add back $\varepsilon$ to bound the
normalized difference from below. The denominator is affine
in $k$, so its maximum is attained at an endpoint.
Replace $p$ by $j$ on success
and $q$ by $j$ otherwise. At distance one put
\[
 m_{b,i}=p,\quad d_i^*=10^{-7}m_{b,i},\quad
 T_{i+1}=T_i+\Delta\,10^{-9}
      \left\lfloor10^9\frac{2d_i^*}{1-2d_i^*}\right\rfloor .
\]
This gives the last column of \eqref{sp:Icases}. The selected
integers are positive and their first values in the eight
cases are
\[
 202927,\quad202926,\quad202925,\quad202917,\quad
 202880,\quad202700,\quad202263,\quad201605 .
\]
The initial upper limits imply monotonicity in both indices.
In particular \eqref{qr21:Ivariation} holds and
\begin{equation}\label{sp:Irate}
 \frac{2d_i^*}{1-2d_i^*}
 \le\frac{.0405854}{.9594146}<.042303=\alpha_0 .
\end{equation}

\paragraph{The accumulated return.}
Keep the sums in \eqref{qr21:IchooseReturn} through all
changes of case. In the proof of \eqref{tr:Ipartial} the omitted
length is at most $E+t+\sum b'$, with an additional $x$ at
stopping. Use \eqref{sp:Irate} on the omitted intervals and
keep the former bound $.0426$ on the last error. By
\eqref{sp:Istart} and $t\le h_0+x$,
\[
 \begin{aligned}
 -.29E'-\alpha_0\chi+\alpha_0 E&=-.247697E'\le-.2474E',\\
 -.4205h_0+(.121+\alpha_0)t+\beta(h_0-t)_+
 &\le-.2569h_0+.1636X,\\
 .5-\beta-\alpha_0&>.2569 .
 \end{aligned}
\]
Indeed $\beta<.121+\alpha_0<.1636$. The initial error
$.1636X$ is covered by $A_0+.1636X<C_0$.
The other errors over the entire sequence, including the
last interval, are at most $(.09+.16+.0426)x<.5x$.

For $b>1$ let $w_p,h_p$ be the preceding values of $W_-,h_+$.
Either $h>h_p$ or $w_0<w_p$ and
$E'+h>W-w_p-\chi_0-X$, since $w_0\ge W-E'-\chi-t$.
Since $C-C_0$ and $W-w_p-\chi_0$ have not changed
from Section~\ref{ad:inverse}, the seven values of
\[
 10^9\big(C-C_0+\min\{.2569h_p,.2474(W-w_p-\chi_0-X)\}\big)
\]
are
\[
 1.828,\quad3.25926,\quad3.12926,\quad2.54926,\quad
 2.94926,\quad2.44926,\quad2.44926 .
\]
For $i<m$ with $w\le W-i\Delta$, and at stopping with
$i=m$ and $w<W-m\Delta+x$, we obtain
\begin{equation}\label{sp:Ipartial}
 \mathcal G\le C_0-.2474E'-.2569h+.5x-T_i
        \le C+.5x-T_i\le G_i .
\end{equation}

\paragraph{Verification of the two operations.}
At each selected ordinate apply the tests at the end of
Section~\ref{tr:inverse}. In \eqref{qr21:Ilengths} take
$J>\max\{.00078,V_0+X\}$. The differences exceed
$10^{-9}$. Before increasing $C_1$, the two shift
differences of \eqref{st:Ishift} exceed $.001974,.002148$,
respectively. Each of
\[
 4l-3h_+-2J-2G_i+\eta,\qquad 2l-3h_+-2G_i,\qquad
 l-J-G_i-(1.5-\beta)h_+
\]
exceeds $2.60\cdot10^{-8}$. Thus the mixed product with
\eqref{st:IB} and the joint estimate \eqref{st:Icombined}
apply exactly as in Section~\ref{tr:inverse}.

With $C_1$ increased by $l/12$ for the order comparison,
$\max\{g_0,C_1-u_3/6\}-.00078>.0000605$.
The $349217$ return intervals give $788754$ affine pieces
and $130968988$ integer comparisons. Including the forward
intervals, these counts are $349226,788772,130969102$,
respectively. With $Z_1=Z$ on the forward intervals and
$Z_1=Z'$ on the return, the strict lower bounds at the
endpoints in \eqref{qr21:Ipiece} are
\[
 \begin{array}{l|r}
 H_+/2+J-V_0-(.5+d_\circ)n_+&.003863\\
 H_-/2+J-V_0-2M_0/3-Nd_\circ-\mu&.070710\\
 n_+-(.5+\rho)Z_1&.44939\\
 t_1&.00040853\\
 b-2\mu&.0030248\\
 (\lceil V_1\rceil-1)t_1-L_1&5.62\cdot10^{-11}.
 \end{array}
\]
The difference in \eqref{qr21:Iinteger} divided by $A_m+B_m$
exceeds $3.80\cdot10^{-10}$ at every crossing. As in
Lemma~\ref{tr:I} we have $g>.00078$, $k\le1667$, and the
resulting order excludes $D>M$ when $d\le\delta_d\le d_i^*$.

In \eqref{qr21:Ishorttests} the first difference exceeds
$.002935$, $l/2-Nd_\circ-X>1.51\cdot10^{-12}$ and $N>2/3$.
Both differences in \eqref{qr21:Iextrashift} exceed $.0009383$.
Thus for $\delta_d\le d_i^*$ the complementary operation
\eqref{qr21:Irecycle} is available. Otherwise use
\eqref{qr21:Istep}. For either choice at $w\le W$ take the case
and interval before the operation. Substitution of
$R_i,h_i^+,H_i^-$ in \eqref{qr21:Icutoffs} with \eqref{tr:Icutoffs},
using $G_i$ in place of $\mathcal G$ and $3X$ in the second
origin comparison, gives differences greater than $.000246$.
In particular, by \eqref{sp:Ipartial},
\[
 \mathcal G'\le\mathcal G\le G_i,\qquad
 w'/2\ge R_i/2>h_i^++G_i\ge h'+\mathcal G',\qquad H'>.774 .
\]
This proves the induction through a change of case and at
the last cutoff.

Finally \eqref{sp:Icases} gives $T_m-C-4.5X\ge3.730368\cdot10^{-10}$.
Hence \eqref{qr21:Ireversecut} and \eqref{sp:Ipartial} imply
$-4x\le\mathcal G\le C+.5x-T_m<-4x$ at stopping.
The limiting argument of Lemma~\ref{wt:I} applies for each
fixed $\Gamma,x$, since the numbers of operations and the
moment orders are bounded before the scale tends to infinity.
This gives the required uniformity at converging lengths,
with the same common tests, characters and omissions.
\end{proof}

\subsection{The common prime sum and the two exponents}\label{sp:integer}
In this subsection we prove Theorem~\ref{sp:bound}. We use the
argument of Section~\ref{ad:integer} with \eqref{sp:Fdata} and
\eqref{sp:Irange}. We choose the exponents
in Lemmas~\ref{sp:F} and~\ref{sp:I} separately. The choice depends on
the fractional parts of the lengths and the limiting parameters of the family.

Fix $B=B_{\rm sp}$ of \eqref{sp:boundary} and $J=3760675448$. Put
\[
 \begin{gathered}
 e=2797/3300-B,\quad Y=38/275+2e,\quad
 P=p'=102/275+10e,\quad \ell=11e/2,\\
 K_0=Y-10^{-19},\quad \kappa=K_0/J,\quad
 x_0=\kappa/P,\quad x_-=\kappa/.372632,\quad X=10^{-10},\\
 c=5\ell/(51P),\quad d=2\ell/K_0,\quad
 \omega=d(1-6d),\quad \lambda=\ell/(2P),\quad b=.00985 .
 \end{gathered}
\]
Write $\Xi_I(Q)=M_I-mQ$. Thus
\[
 m=.7338,\quad M_I=.2328376669+m(.001652345),\quad
 M_F=.231210,\qquad \mu_F=4,\quad\mu_I=4+m .
\]
For $i=F,I$ take $(\epsilon_F,\epsilon_I)=(.000006,10^{-8})$ and put
\begin{equation}\label{sp:real}
 \begin{gathered}
 \beta_i=2+\mu_i,\qquad k_i=11/102-2a_i-\epsilon_i,\qquad
 z_i=\frac{M_i+k_i-\beta_i c}{1+\beta_i d},\\
 g_i=c+dz_i,\quad f_i=M_i-\mu_i g_i,\quad
 E=f_F+2f_I-23/34-6c,\\
 A_F=0,\quad A_I=a_I,\qquad r_i=\{A_i/x_0\},\quad
 n_i=\lfloor z_i/x_0\rfloor,\quad\phi_i=\{z_i/x_0\}.
 \end{gathered}
\end{equation}
In particular $z_i=f_i+k_i-2g_i$.

\begin{lemma}\leavevmode\label{sp:vertices}
\resultmark{Lemma}{The two lengths for the new estimates}
For $0\le y\le60$, $0\le W\le3\ell y/.3679$ use
$C_i,H_i,v_i$ of \eqref{ad:choices} with \eqref{sp:real}.
Then $v_i>0$ and
\begin{equation}\label{sp:positive}
 E(1/x_0+.6)+4v_F+2\mu_Iv_I-12\lambda y>.0003611839799 .
\end{equation}
\end{lemma}

\begin{proof}
The integer parts are
\[
 n_F=3137413647,\qquad n_I=3159276810,\qquad
 \lfloor a_I/x_0\rfloor=90921408 .
\]
Subtracting these integers gives
\[
 .8819491<\phi_F<.8819492,\quad
 .8930425<\phi_I<.8930426,\quad
 .0026595<r_I<.0026596 .
\]
As in Lemma~\ref{ad:vertices}, cut the triangle by $C_i-H_i=d$ for $i=F,I$.
On each resulting polygon $v_i+10^{-6}$ equals either
$\min(C_i,H_i)$ or $C_i-d$, hence is concave.
It suffices to evaluate both $v_i$ and the left side $G$
of \eqref{sp:positive} at the vertices.
Write $h=3\ell/.3679$ and $C_i-H_i-d=p_i y+q_i W-t_i$.
The intersections with $W=0,hy$ have abscissas
$t_i/p_i,t_i/(p_i+hq_i)$, respectively.
For each $i$ we have $p_i,q_i,t_i>0$.
The two abscissas for $I$ are smaller than the corresponding
ones for $F$, all four being less than $60$. Consequently the
two lines do not meet in the triangle. The following strict lower
bounds follow by substitution in \eqref{ad:choices} and
\eqref{sp:positive} with the rational values in \eqref{sp:real}.
\[
 \begin{array}{c|c|ccc}
 y&W&v_F&v_I&G\\ \hline
 0&0&.00942&.00948&.0003611839799\\
 t_I/(p_I+hq_I)&hy&.01787&.01338&.00214\\
 t_I/p_I&0&.01967&.01509&.000766\\
 t_F/(p_F+hq_F)&hy&.01707&.01732&.00579\\
 t_F/p_F&0&.01967&.01999&.00393\\
 60&0&.04182&.04253&.10711\\
 60&60h&.04717&.04788&.17917
 \end{array}
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sp:bound}]
The parameters satisfy \eqref{qr21:Bbox}, since
\[
 .000125<2e<.000127,\quad .13826<K_0<Y,\qquad
 3.6777\cdot10^{-11}<\kappa<3.6778\cdot10^{-11}.
\]
First take $\mathbb K\supset\mu_{12}$ and $\psi$ nontrivial on
the connected component of the norm-one idele classes.
Suppose $\beta_\psi>B$. Use Lemmas~\ref{qr21:Bselect}--\ref{qr21:Bstarts}
and the family in \eqref{qr21:Blower}. Put
\[
 \begin{gathered}
 x=\kappa/\tau,\quad u=1-t,\quad y=u/x,\quad
 w=(\tau-P)/\kappa,\quad W=w_+,\quad D=.03W+.3028(-w)_+,\\
 9.8696\cdot10^{-11}<x_-<x<X,\qquad
 1/x=1/x_0+w,\quad\Delta_\tau=xD .
 \end{gathered}
\]
The proof of Lemma~\ref{qr21:Bcount} gives
$\tau\le P+3u\ell$, whence $W\le3\ell y/.3679$. We have
\begin{equation}\label{sp:couple}
 \begin{gathered}
 s_F>.2120,\quad s_I>.213,\quad s_F+2s_I\le23/34+6c+12\lambda u,\\
 c(t)=c+2\lambda u,\quad d_p\le d-\omega u,\qquad
 d_p\le d(1-u)\quad(y\le60).
 \end{gathered}
\end{equation}
Indeed for $y\le60$ the integer $(K_0-K)/\kappa$ belongs to
$[0,720\ell/.3679]\subset[0,1)$, as in Section~\ref{ad:integer}.

\paragraph{Choice of the two exponents.}
For $-.06\le w\le.6$ and $0\le y\le60$ use \eqref{ad:choices} and put
\[
 \gamma_i=g_i-v_i x,\qquad S_i=f_i+\mu_i v_i x,\qquad Q_*=\gamma_I .
\]
In all other cases put
\[
 \gamma_i=g_i-bx-\lambda u,\qquad
 S_i=f_i+\mu_i b x+4\lambda u,\qquad Q_*=g_I-bx .
\]
In both ranges $S_F+4\gamma_F=\Xi_F$,
$S_I+4\gamma_I=M_I-mQ_*$. We claim that
\begin{equation}\label{sp:margin}
 (S_F-s_F)+2(S_I-s_I)>3.5647511\cdot10^{-14}.
\end{equation}
For the first choice use $E<0$ and $1/x\le1/x_0+.6$.
By \eqref{sp:couple} and Lemma~\ref{sp:vertices}, the left side
is at least
\[
 x(E/x+4v_F+2\mu_I v_I-12\lambda y)>.0003611839799x .
\]
Here $.0003611839799x_->3.5647511\cdot10^{-14}$ by the exact
value $x_-=(Y-10^{-19})/(.372632J)$. For the second choice use
\[
 -1.259\cdot10^{-11}<E<-1.258\cdot10^{-11},\qquad
 E+(12+2m)b x_->5.06719\cdot10^{-13}.
\]
To check the remaining ranges put $\bar C_i=C_i(60,60h)$,
$h=3\ell/.3679$. By substitution in \eqref{sp:real},
\[
 \begin{gathered}
 2\lambda<dz_i<.3028,\qquad
 .001<g_i-\max(\bar C_i,b)X-\lambda,\quad g_F<\Gamma_F,\\
 f_i+\mu_i\max(\bar C_i,b)X+4\lambda<.23,\\
 .00165838772102<g_I-\max(\bar C_I,b)X<Q_*<g_I<.00165838772632 .
 \end{gathered}
\]
In particular $v_i\le C_i\le\bar C_i$ in the first range.

\paragraph{The finite set of inverse estimates.}
Use the $530$ multiples of $10^{-14}$ from $.00165838772103$
through $.00165838772632$. They all belong to the interval of
Lemma~\ref{sp:I}. At the limiting parameters choose
\[
 Q=10^{-14}\big(\lfloor 10^{14}Q_*\rfloor+1\big),\qquad
 S'_F=S_F,\qquad S'_I=S_I-m(Q-Q_*) .
\]
Then $\gamma_I\le Q_*<Q$ and $S'_I+4\gamma_I=\Xi_I(Q)$.
By \eqref{sp:margin},
\[
 (S'_F-s_F)+2(S'_I-s_I)>
 (3.5647511-2m)10^{-14}>2.09715\cdot10^{-14}.
\]
Choose $i$ with $s_i<S'_i-6\cdot10^{-15}$. Thus
\[
 s_i<.23,\qquad .001<\gamma_i<\Gamma_i,\qquad
 s_i+4\gamma_i<\Xi_i .
\]
The integer $J$ and the set of possible $Q$ were fixed before
the common family was selected. Only one fixed $Q$ is used along
the resulting subsequence.

\paragraph{The common prime sum.}
Take
\[
 \begin{gathered}
 m_F=a_F,\qquad m_I=x\lfloor a_I/x\rfloor,\quad
 R_i=(a_i-m_i)/x,\\
 L=s_i+k_i+2R_i x-2\gamma_i,\quad
 n=\lfloor L/x\rfloor-1,\qquad z=nx .
 \end{gathered}
\]
We have $-2x<z-L\le-x$ even for integral $L/x$.
Since $s_i<S_i$ and $z_i=f_i+k_i-2g_i$, the estimate
\eqref{ad:length} holds in both ranges with the present parameters.
In particular
\[
 \begin{aligned}
 .297&<s_i+k_i-2g_i-2X<z\\
 &<z_i+6\lambda+(1+\beta_i\max\{b,\bar C_i\})X<.33,\quad
 2z<1-s_i .
 \end{aligned}
\]
Set $a_0=m_i$ and take $z_0=z$ on the ordinary side and
$z_0=z+2m_I$ on the inverse side. In the latter case both $z_0$
and $a_0$ are multiples of $x$, and $z_{\rm in}=z$.
The signed length error in either lemma is $z-L$.

Use the orientation $\overline{\chi_a[u]}$, common tests and
omissions of \eqref{qr21:Blower}, including the two angular
weights different from $0,l_\Lambda$ on the inverse side.
Fix the numbers of factors at their limiting values. The
uniformity in the lengths in Lemmas~\ref{sp:F} and~\ref{sp:I}
gives \eqref{qr21:Bupper} with $1-s_i$ in place of $D$ there.
Comparison with \eqref{qr21:Blower} on this family gives
\begin{equation}\label{sp:contradiction}
 R:=\frac{\gamma_i+xD-c-2\lambda u-d_pz}{x}
 \le-\delta s_i/x\le0 .
\end{equation}

\paragraph{The case $w\notin[-.06,.6]$ or $y>60$.}
As in Section~\ref{ad:integer}, \eqref{ad:length} and $z\le L-x$ give
\[
 R\ge D-b+\{\omega z_i-(3+6d)\lambda\}y
             +(d-\omega u)(1-\beta_i b-2R_i),
\]
where we dropped $6\omega\lambda uy\ge0$.
Put $a=1-\beta_i b-2(r_i+.6A_i)$ and
$p=\omega z_i-(3+6d)\lambda$. For both $i$,
$a>0$ and $p-a\omega X>0$ by \eqref{sp:real}.
Outside the interval for $w$, we obtain
\[
 R\ge.018-b-d(1+\beta_i b)>.0027 .
\]
Within it, $0<r_I+.009w<.01$, so $R_i=r_i+A_iw$. Thus for $y>60$,
\[
 R\ge-b+ad+(p-a\omega X)y
 \ge-b+ad+60(p-a\omega X)>.0006 .
\]

\paragraph{The case $-.06\le w\le.6$ and $y\le60$.}
Here $R_i=r_i+A_iw$. By \eqref{ad:length},
\[
 L/x<n_i+\phi_i+2r_i+(z_i+2A_i)W+\beta_i v_i<n_i+2 ,
\]
since $\phi_i+2r_i+(z_i+2A_i)60h+\beta_i\bar C_i<2$.
Hence $n\le n_i$. If $v_i\le H_i$ then $L/x<n_i+1$,
so $n\le n_i-1$. By \eqref{sp:couple},
\[
 \begin{aligned}
 R&\ge D-v_i+(dz_i-2\lambda)y+
               d(1-u)(n_i+\phi_i+z_iw-n)\\
 &\ge
 \begin{cases}
 C_i-v_i,&n\le n_i-1,\\
 C_i-d-v_i,&n=n_i .
 \end{cases}
 \end{aligned}
\]
Indeed $.3028>dz_i$ absorbs the term with $w<0$, and $u\le60X$.
Always $v_i\le C_i-10^{-6}$. If $n=n_i$, then $v_i>H_i$,
so \eqref{ad:choices} gives $v_i\le C_i-d-10^{-6}$.
In every case $xR>9.8696\cdot10^{-17}$, contradicting
\eqref{sp:contradiction}. The combined errors in the two
exponents are eventually less than $10^{-17}$ with the chosen
counts fixed.

For norm twists of finite-order characters apply~\ref{hyp:v4}.
For a general number field $F$, extend to $F(\mu_{12})$ as in
Theorem~\ref{qr21:B}. The factorization there contains the
original $L$-function and all factors are holomorphic in the open
strip. Hence a zero in the strip persists on extension.
The functional equation applied to the contragredient gives
the lower bound for the real parts.
\end{proof}

The calculations in this section are reproduced in
\texttt{checks/split}. For Lemma~\ref{sp:F} see
\texttt{ordinary.py} and \texttt{ordinary\_table.py}, and for
Lemma~\ref{sp:I} see \texttt{forward.py} and \texttt{returns.py}.
The programs \texttt{seven.py} and \texttt{hinge.py} give two
calculations of the minimum in Section~\ref{sp:integer}.

\section{Shorter lengths in the two moment estimates}\label{sh:section}
In this section we prove \eqref{sh:boundary}. We separate
the lengths in the count and the estimate for the radical in
Section~\ref{sh:ordinary}. We then shorten the intervals used
in estimating the inverse moment in Section~\ref{sh:inverse}.
Section~\ref{sh:integer} gives the choice of the two exponents.

\begin{theorem}\leavevmode\label{sh:bound}
\resultmark{Theorem}{The all-height bound for unitary Hecke characters}
Using the results of Section~\ref{intro:inputs}, for every number
field $F$ and every continuous unitary Hecke character $\psi$
of $F$ we have, at all heights,
\[
 \boxed{\displaystyle\beta_\psi\le B_{\rm sh}=.8475127441296088 .}
\]
Here $J=3763734102$.
\end{theorem}

The parameters replacing \eqref{sp:parameters} are
\begin{equation}\label{sh:parameters}
 \begin{array}{c|cccc}
 i&\Xi_i&\Gamma_i&a_i&\epsilon_i\\\hline
 F&.23121436&.00164789&.00930&.000006\\
 I&.2328377424-.7338(Q-.001652345)&Q&.009&10^{-8}
 \end{array}
\end{equation}
Here $.00165863\le Q\le.00165871$ and $\delta_F=\epsilon_F$.

\subsection{Shorter lengths on the transformed classes}\label{sh:ordinary}
In this subsection we use \eqref{VC:n20f:choice} with the full
lower bound for $J_*$ on each image in Section~\ref{sp:ordinary}.
This gives a shorter length in the estimate for the number of
tuples. We also retain the contribution of the prime sums in
\eqref{sp:Fupper}.

\begin{lemma}[Ordinary moment with shorter operator lengths]\leavevmode
\label{sh:F}
\resultmark{Lemma}{Ordinary moment with shorter operator lengths}
Under the hypotheses of Lemma~\ref{sp:F}, its conclusion holds
with \eqref{sp:Fdata} replaced by
\begin{equation}\label{sh:Fdata}
 \Xi_F=.23121436,\qquad\Gamma_F=.00164789,\qquad
 a_F=.00930,\qquad\delta_F=.000006 .
\end{equation}
In particular, if
\[
 \begin{gathered}
 s\ge.2120,\quad 0\le\gamma\le\Gamma_F,\quad s+4\gamma\le\Xi_F,\qquad
 G_0=s/4-11/204+\gamma,\quad D_0=1-s,\\
 0<x\le\varepsilon=10^{-10},\quad 0\le a_0\le a_F,\quad
 z_0=n_0x,\quad n_0\in\Z_{\ge0},\quad
 |z_0-(1.5s-2G_0-\delta_F-2a_0)|\le2x ,
 \end{gathered}
\]
then
\[
 \sum_{0<q_u\le U}\left|B_0(u)\prod_{j=1}^{n_0}Q_j(u)\right|^2
 \le U^{3/4+D_0/4+z_0/2-G_0+o(1)}
\]
with the same optional factor, omissions and uniformity.
\end{lemma}

\begin{proof}
Use the induction of Section~\ref{sp:ordinary}, with
$\eta=10^{-8}$, $\tau=11/204-\Gamma_F$ and
$T_0=4\tau-\delta_F-4\varepsilon$. We give the changes to the
initial estimates, the two length calculations and the subsequent
comparisons.

\textit{The initial parameters.}
The calculation for $G_0\le.002365$ still gives
$(1-2\cdot.0151).002365-.0151(T_0-2\cdot.0284)+3\varepsilon<0$.
For $G_0>.002365$ take
\[
 \bar G=\Xi_F/4-11/204,\qquad s_*=4(\tau+\bar G)=.22462280 .
\]
Keep $a_1,a_T,a_t,a_+,a_*$ and subtract $3$ from each constant
term of the three polynomials for $10^8 f$ in Section~\ref{sp:ordinary}.
Use
\[
 \begin{gathered}
 10^8\bigl(f(a_F),f(a_1),f(a_t),f(a_+)\bigr)
       =(514841,1866464,1934421,1975649),\\
 \mu=\frac{.139-41.70(.0352-a_1)-48.25(.036-.0352)}{a_+-.036},
 \qquad 48.25<\mu<112,\\
 \beta(a)=41.70(a-a_1)_++6.55(a-.0352)_+
               +(\mu-48.25)(a-.036)_+,\\
 I_*(a)=\int_{a_F}^a f(t)(2+\beta'(t))\,dt-16072\varepsilon
 \quad(a\ge a_F),\qquad a_b=a_+-.000032 .
 \end{gathered}
\]
In particular $\beta(a_+)=.139$.

For the longer steps use the following table in place of the first
table of Section~\ref{sp:ordinary}. The first left endpoint is
$l=.02678$, and each $r$ is the next left endpoint. At a join use
the right-hand choice. Test both ends of every closed interval.
On $[.02678,.03305]$ the linear trial
$d_0=.017075+.6391(a-.03305)$ enters only the length estimate,
and the integral is at most $.04c'$. On the remaining intervals
use $d_0=f(a)-\Delta$.
{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
33050000000&72100&133000&440000&440000&1460000\\
33160000000&80000&150000&70000&40000&1786000\\
33208000000&78554&144943&49331&25442&1793088\\
33256000000&78065&144049&70547&36907&1795591\\
33304000000&77577&143156&91390&48518&1798095\\
33352000000&77090&142265&111845&60280&1800598\\
33400000000&76603&141374&131882&72190&1803101\\
33450000000&76116&140485&152433&84849&1805603\\
33500000000&75610&139559&172333&97585&1808210\\
33550000000&75105&138634&191709&110493&1810816\\
33600000000&74600&137711&210536&123579&1813422\\
33650000000&74096&136789&228781&136844&1816028\\
33700000000&73593&135868&246415&150291&1818633\\
33750000000&73090&134947&263405&163921&1821238\\
33800000000&72588&134028&279724&177742&1823843\\
33850000000&72086&133110&295334&191756&1826447\\
33900000000&71585&132193&312356&207052&1829051\\
33950000000&71085&131277&330402&223508&1831655\\
34000000000&70585&130363&347558&240198&1834258\\
34050000000&70086&129449&363776&257124&1836861
 \end{array}
\]
}

{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
34100000000&69588&128536&379012&274292&1839464\\
34150000000&69090&127625&393219&291709&1842066\\
34200000000&68593&126714&406345&309376&1844669\\
34250000000&68097&125805&418339&327302&1847270\\
34300000000&67601&124897&429146&345489&1849872\\
34350000000&67106&123990&438709&363944&1852473\\
34386666667&66611&123083&444748&377444&1855074\\
34423333333&66249&122420&450233&391327&1856981\\
34460000000&65887&121756&454964&405360&1858888\\
34495000000&65525&121094&458742&418884&1860795\\
34530000000&65181&120462&461801&432569&1862615\\
34569000000&64836&119830&464338&448010&1864435\\
34615200000&64453&119127&466716&450346&1866462\\
34661400000&63844&118018&468859&452608&1868864\\
34707600000&63244&116925&470884&454917&1871265\\
34753800000&62654&115850&472784&457273&1873666\\
34800000000&62073&114791&474547&459676&1876066\\
34850000000&61500&113749&476299&462346&1878466\\
34900000000&60891&112639&505965&479277&1881063\\
34950000000&60293&111549&548394&503459&1883659\\
35000000000&59705&110477&590027&528209&1886255
 \end{array}
\]
}

{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
35050000000&59127&109424&630754&553537&1888850\\
35100000000&58559&108390&670449&579447&1891444\\
35150000000&58002&107374&708976&605938&1894038\\
35200000000&57454&106377&746209&633016&1896632\\
35250000000&56916&105397&782145&657568&1899224\\
35300000000&56366&104396&816603&682499&1901816\\
35350000000&55827&103416&849717&707990&1904408\\
35400000000&55299&102455&881340&734035&1906999\\
35450000000&54782&101516&911340&760645&1909589\\
35500000000&54276&100596&939558&787808&1912178\\
35550000000&53781&99696&965847&815528&1914767\\
35600000000&53296&98816&990055&843803&1917355\\
35650000000&52823&97955&1012023&872627&1919943\\
35700000000&52359&97114&1031593&902002&1922529\\
35750000000&51906&96292&1045655&926342&1925116\\
35790000000&51464&95489&1055724&946290&1927701\\
35810000000&51117&94860&1060568&956952&1929769\\
35830000000&50946&94550&1065239&968116&1930802\\
35860000000&50776&94243&1071825&985882&1931836\\
35880000000&50525&93788&1075862&998467&1933386\\
35900000000&50360&93489&1079542&1011697&1934420
 \end{array}
\]
}

{\small
\[
 \begin{array}{rrrrrr}
 10^{12}r&10^8\Delta&10^8c_{\max}&10^4m_1&10^4m_0&10^8 f_l\\ \hline
35925000000&50196&93192&1083530&1029220&1935453\\
35950000000&49993&92825&1086672&1047943&1936744\\
35970000000&49793&92463&1088436&1063871&1938035\\
36000000000&49635&92177&1089520&1089520&1939068\\
36040000000&49400&91752&1089520&1089520&1940617\\
36080000000&48956&90952&1089520&1089520&1942682\\
36120000000&48526&90179&1089520&1089520&1944746\\
36166666667&48112&89433&1089520&1089520&1946810\\
36213333333&47647&88596&1089520&1089520&1949217\\
36260000000&47201&87795&1089520&1089520&1951623\\
36306666667&46775&87029&1089520&1089520&1954029\\
36353333333&46367&86297&1089520&1089520&1956434\\
36400000000&45978&85599&1089520&1089520&1958838\\
36443333333&45607&84934&1089520&1089520&1961242\\
36486666667&45279&84346&1089520&1089520&1963473\\
36530000000&44965&83785&1089520&1089520&1965704\\
36575000000&44666&83252&1089520&1089520&1967934\\
36620000000&44371&82726&1089520&1089520&1970249\\
36650000000&44092&82229&1089520&1089520&1972563\\
36680000000&43914&81913&1089520&1089520&1974105
 \end{array}
\]
}

Use the means in the verification before \eqref{ad:Fbalance}
with $(\lambda_1,\lambda_2,\lambda_3)=(41.70,6.55,\mu-48.25)$.
With $B_1=.262(m_1+2)$ and $h_1=\min(c_{\max},a_+-l)$
the tests are
\[
 \begin{aligned}
 1.0001\{\max(34\Delta,(m_0+3.0001)\Delta-f_l)+B_1h_1\}
     &<.05930,\\
 \max(34\Delta,(m_0+3)\Delta-f_l)+B_1(a_+-l)
     &<.05930\qquad(l\ge a_T),\\
 \Delta&\le.000450+.18(a_+-r-\varepsilon)\quad(l\ge a_T).
 \end{aligned}
\]
We still have $f'<.524$ on the open pieces above $.03305$.
For the single steps $114(.000440)(.000032+\varepsilon)<16062\varepsilon$.
This leaves $10\varepsilon$ for rounding, as before. Since
$D_f\le\min(L_1,C_f)$ and $.49995-.05930=.44065$,
\[
 .760L_1+.44065C_f-D_f\ge.20065\max(L_1,C_f).
\]
Thus the calculation of \eqref{sp:Fbalance} gives
\begin{equation}\label{sh:Fbalance}
 \begin{aligned}
 I_i&\ge I_*-.110E-.240L_1-.05930C_f,\\
 k&\ge.890E+.20060\max(L_1,C_f)+(y+b)/2 .
 \end{aligned}
\end{equation}
For \eqref{qr21:Fupper} use $\bar G+16072\varepsilon<.003888$.
The other initial bounds following \eqref{sp:Fbalance} hold,
in particular
\[
 \begin{gathered}
 T_0>.20907,\quad z_c<.33910,\quad E+C_f+4\rho<.007774,\quad
 2(\bar G+\eta)+.0001(.007774)<.007773,\\
 \rho<.001949,\quad v<.00130,\quad k<.01558,\quad
 s+y<.24690,\quad m>.98050 .
 \end{gathered}
\]
For $Q\le W$ use
$D_f-.44065 C_f\le.55935L_1$ and
$.240+.55935+.04<.840<.7117(1.186)$.
The same tests for $A_a(f),F_a(d_0),X_0,P_0,C_0(a)$
apply with $1.186X<.20060$ at $X=X_0,X_0+P_0$.
We obtain $c\le C_0(a)-1.84\lambda$ and $\omega_t<.000827$
at a crossing. At $a=a_*$ the final interval gives
$F_a(f-.000450)>F_a(f-.00043914)>0$.

\textit{The complementary divisor.}
For $Q>W$ use $a_s=.030585$, $d_a=.019325$ and
$k=k'+.20060 C_f$ in \eqref{qr21:Fqa}. As in Section~\ref{sp:ordinary},
$\mathcal L(a,0)>0$ up to $a_s$ and $\mathcal L(a,d_a)>0$
from $a_s$ to $.036$. In the remaining case
$m-D-6W\le2x$, $Q<Q_b$, $a>a_s$, the proof using
$9(C_f+\varepsilon)<2w$ applies with the same cutoff $.03500$.
On $.036\le a\le a_b$, $d_a\le d\le f(a)$, \eqref{sh:Fbalance}
and \eqref{st:Forigin} imply
\[
 2000\varepsilon+16dx\ge\mathcal H(a,d)+12dU_b(d).
\]
Direct integration gives $\mathcal H(a_b,d_a)>-.000184$.
On the open interval $\partial_a\mathcal H(a,d_a)<0$ and
$\partial_d\mathcal H>.06$. The concave lower bound
\[
 -.000184+.06(d-d_a)+12d\min\{.0043,(s_*-6a_b)/3,s_*/6-1.86d\}
\]
exceeds $.00000528+2001\varepsilon$ at both $d_a$ and $f(a_+)$,
a contradiction. For $a\ge a_b$ use $f(a)-.000440<d_a$.

For $0\le d<d_a$ keep $d_c$ of Section~\ref{sp:ordinary}.
Use \eqref{ad:Froom} with coefficient $12(.20060)-60d$.
For each alternative of $U_b$ we have
$\mathcal L_2(a,z)>2001\varepsilon$ at $z=d_c,d_a$,
and thus $d<d_c$ by concavity. The divided difference and
its consequences now read
\[
 \begin{gathered}
 \frac{\mathcal L_2(a,d_c)-\mathcal L_2(a,d)}{d_c-d}
 \le b_1-48D_c(d)+.0516<1.069(12(.20060)-60d),\\
 E+\max(L_1,C_f)\le1.069(d_c-d),\qquad
 Q\ge Q_d=2\{a-v-1.069(d_c-d)-d\bar n\}.
 \end{gathered}
\]
In \eqref{ad:Fpair} use $X=W_*+.00175$ in the third case.
Indeed $d>.0095$ implies $a>.034$, $d_c<.01194$ and
\[
 Q-C_f-\varepsilon-W_*
 >.034-.00130-3.207(.01194)+1.347(.0095)-\varepsilon>.00175 .
\]
Take $W_*$ first as in Section~\ref{sp:ordinary}, obtaining
$B(J_*)<.80$, $S_l>.18035$. Then $c_1<.01997$ and
$P'-C_f>.024$ permit the construction there with
$Y_t\ge\min(W_*+.00175,S_l/6)$. The comparisons with
$\Psi_a(d;X)>.70m$ and \eqref{VC:n20f:gaps} use this choice,
keeping the first two cases as before.

\textit{Projection and return.}
Put $C=.00044080$ and $b_0=.00088666$.
Use the projection of Section~\ref{sp:ordinary} with
\[
 \begin{aligned}
 I'&\ge I_e-.110E-.240L_1-.05930(C_f+h_t),\\
 d_i&\ge d_*-.80h_t-.23E-1.236L_1,\\
 I_e&=I_*(a_+)-2\varepsilon
      =\frac{318711145696158897920919601843}{94528060026912000000000000000000},
 \qquad d_*=.0193064899 .
 \end{aligned}
\]
In particular $-6h_t<\mathcal D<.013$ and the two changed
coefficient bounds are
\[
 \begin{aligned}
 -.5+.05930+.80(.013)+.020(6)&<-.18,\\
 (.240+.013(1.236)-.276)L_1+.276D_f-.44065C_f
 &\le(.240+.013(1.236)-.44065)C_f\le-.18C_f .
 \end{aligned}
\]
Thus
\[
 \begin{aligned}
 C_i&=(1-2d_*)\bar G-I_e-d_*(T_0-2a_+-.139-b_0)\\
 &=\frac{17708754952929380509732044858421}
          {40174425511437600000000000000000000}
    <.000440797<C-5\varepsilon .
 \end{aligned}
\]
For the two zero frequencies use $r_0\le.007774$,
$a_*-2(.007774)>.02113$ and $b_0-4\varepsilon-2C=.0000050596$.

Use $f_R,\sigma,I_R,r_{\max},w_l,w_h,s_l,s_h,s_J$ of
Section~\ref{sp:ordinary}. The estimates at entry are
\[
 \begin{gathered}
 \rho_0=\frac{C+3\varepsilon}{1-2d_*}
       =\frac{4408003}{9613870202}<.000464,\qquad
 s_*-4\rho_0>s_l,\qquad s_*-8d_*\rho_0>s_J,\\
 \Xi_F+4\rho_0+4(C+3\varepsilon)<s_h,\qquad
 B^\dagger\le b_0+2(C+3\varepsilon)/.18+x<.00587 .
 \end{gathered}
\]
In \eqref{ad:Fproject} retain all representatives and the
original $L$, using $1-2d_*=.9613870202$. The bounds for a
contributing class with $d<f_R$ remain
\[
 \begin{gathered}
 .367E+.724L+3v+dB^\dagger\le C-I_R+5x,\quad
 E<.00122,\quad L+v<.00062,\quad v<v_k=.000149,\\
 w^\dagger>.02225,\quad k_R<.0031,\quad m>.92,\quad H-v>.92083,\quad
 .850<n<\min(.93,H-.000149).
 \end{gathered}
\]
In particular $n'-D-z>.025$, $Q>W$ by the comparison with
$\kappa_d$, and $Q+h<\min(.151,m-D)$.
Keep $d_R,d_T$ of Section~\ref{sp:ordinary}, including
$\mathcal J=[.005,.01075)$. For $d\le d_R$ use the same
$Q_d$ triangle below $.0074$ and the same incidence comparisons
with $k=30,32,33,34,35$ thereafter. For $d>d_T$ the two
cutoffs with $2d_T$ and the three concavity tests for $V_1$
in that section apply with $\Lambda_R=C-I_R+\eta$.
They give the same $Q_s$ with the present $s_*,C$.
The numerical verification of these cases is given below.

\textit{Choice of length on a transformed class.}
For $d_R<d\le d_T$ consider each of the two transformations
in Section~\ref{sp:ordinary}. Use its notation
$H_i,S_i,Y_i,T_i,G_i,\widetilde b_i$ and
\[
 \begin{gathered}
 B_i=\widetilde b_i-\Delta_i,\quad G_i'=G_i-\Delta_i/2,\quad
 z_i=T_i+B_i,\quad T_i=S_i/2-Y_i,\quad S_i=H_i-D,\\
 P_i=H_i-Y_i+B_i/2,\qquad
 J_i=H_i/2+T_i/2-G_i'-v_i,\qquad
 \gamma^{(i)}=G_i'-d_iB_i .
 \end{gathered}
\]
The data $d_i,v_i,Q_i,h_i,g_i$ come from the selected class on
image $i$, for $i=1,2$. In particular $\gamma^{(1)}=\gamma'$,
$\gamma^{(2)}=\gamma''$. Keep all representatives, using zero
count deficit only in the upper estimates on the image. The
lower exponent of the positive sum is
\[
 P_i-G_i'=v_i+J_i+(D+z_i)/2
\]
also when the actual ordinary length is $D'\le D$.

As in the argument preceding \eqref{sp:Fupper}, we first use
\eqref{VC:n20f:basic} and \eqref{VC:n20f:loss}. The numerical
hypotheses verified below include
\[
 \begin{gathered}
 v_i<Y_i<.015,\quad b_i<.019,\quad B_i>4x,\quad
 T_i>b_i+2x,\quad G_i\le D_{i,+}b_i-\eta+3x,\\
 D_{i,+}<.01,\quad (S_i-6Y_i)/4>D_{i,+}T_i,\qquad
 3v_i+d_i B_i\le G_i'+5x ,
 \end{gathered}
\]
where $D_{1,+}=d_+$ and $D_{2,+}=D_+$. Since
$(d_i-.5)\Delta_i\le0$, these imply
\[
 \begin{aligned}
 3v_i-5x&\le\gamma^{(i)}
       \le(D_{i,+}-d_i)b_i-\eta+3x,\qquad d_i<D_{i,+},\\
 G_i'+d_i(T_i-B_i)&\le D_{i,+}T_i-\eta+3x<(S_i-6Y_i)/4-\eta/2 .
 \end{aligned}
\]
In \eqref{VC:n20f:choice} take $J_*=J_i$, $Z_*=D+z_i$ and solve
$\mathcal F_i(n)=0$ with
\[
 \mathcal F_i(n)=J_i+d_i(D+z_i-n)+n/2-H_i+v_i-\eta/2 .
\]
This affine function has positive slope, and
\[
 \begin{aligned}
 \mathcal F_i(H_i-T_i)&=-\gamma^{(i)}-2Y_i d_i-\eta/2<0,\\
 \mathcal F_i(H_i-2Y_i)&=(S_i-6Y_i)/4-G_i'-d_i(T_i-B_i)-\eta/2>0 .
 \end{aligned}
\]
Hence
\begin{equation}\label{sh:Froot}
 D<H_i-T_i<n_i^\star
   =H_i-T_i+\frac{4Y_i d_i+2\gamma^{(i)}+\eta}{1-2d_i}
    <H_i-2Y_i<H_i-v_i .
\end{equation}
Indeed $H_i-T_i-D=T_i+2Y_i$, and
\[
 0<4Y_i d_i+2\gamma^{(i)}+\eta
   \le D_{i,+}\max(4Y_i,2b_i)-\eta+6x<.0006 .
\]
We obtain $n_i^\star<H_i-T_i+.000613$.

\textit{The count and the higher radical.}
Take $n_i'=D+x\lfloor(n_i^\star-D)/x\rfloor$ at the limiting
length. Since
\[
 n_i^\star-D-z_i
 =2Y_i-B_i+\frac{4Y_i d_i+2\gamma^{(i)}+\eta}{1-2d_i},
\]
allow either order of $n_i'$ and $D+z_i$. If $n_i'\le D+z_i$,
remove $(D+z_i-n_i')/x$ prime sums, bounding their squares
on the selected class by exponent $(.5-d_i)x$ per sum before
enlargement. Otherwise append $(n_i'-D-z_i)/x$ copies of a
prime sum attaining $d_i$, which exists since $d_i<.01$ and
$z_i>0$. Keep every omission and each zero of the symbol.
The length increment is $n_i'-D-z_i$ in both cases. Thus
the resulting lower exponent is
\[
 v_i+J_i+n_i'/2+d_i(D+z_i-n_i').
\]
For actual length $D'+n_i'-D\le n_i'$ use the monotonicity
of the upper bound in \eqref{v4op:class}. Write $\mathcal R_i$ for the counting exponent
$R$ on image $i$. With $A_i,\mathcal R_i,j_i$
as in \eqref{VC:n20f:tuple} and the preceding count definitions,
\[
 \begin{aligned}
 H_i-v_i+(\eta-x)/2
 &\le J_i+n_i'/2+d_i(D+z_i-n_i')\\
 &\le\max\{n_i',A_i+2Q_i,n_i'/2+Q_i/2+\mathcal R_i\}.
 \end{aligned}
\]
The first two alternatives fail by \eqref{sh:Froot} and
$A_i+2Q_i=H_i-6v_i-h_i$. Cancelling $n_i'/2$ gives
\[
 \mathcal R_i+Q_i/2\ge J_i+d_i(D+z_i-n_i')
          \ge H_i-v_i+\eta/2-n_i^\star/2 .
\]
Use the maximizing prime sum on the original image class,
even if it was removed in this calculation. Only for the count
restore the primes omitted solely at the current sixth root.
As in \eqref{VC:n20f:op} the change is
$O_x(U^{-x/2+o(1)})$ per representative. All previous
omissions and symbol zeros persist. With $n_i''=x\lfloor n_i^\star/x\rfloor$,
if $g_i>Q_i/2+n_i^\star d_i$ then
\[
 j_i+(.5-d_i)n_i''>\mathcal R_i+Q_i/2+n_i''/2>\max(n_i'',A_i+2Q_i).
\]
This contradicts \eqref{v4op:counting}, \eqref{v4op:prime}
as in the proof of \eqref{VC:n20f:op}.

Return to the selected image before either rounding. For
$0<Z_i\le\min(\nu_i-Y_i,2T_i)$ use the proof of \eqref{sp:Fupper}
with $M_i=H_i-6v_i-Q_i-h_i$ and the independent choice
$t_i^{\,u}=x\lfloor(M_i-D)_+/(2x)\rfloor$ at a fixed tuple.
Indeed the square condition gives
$Q_i\ge Y_i+\nu_i-v_i$ and $z_i-t_i^{\,u}\ge B_i+Z_i/2$,
including the case $M_i<D$. Retaining $-d_i(z_i-t_i^{\,u})$
in \eqref{VQ:pushf:upper}, with $(4d_i-2)\Delta_i\le0$, gives
\begin{equation}\label{sh:Fupper}
 \begin{aligned}
 g_i&\le Q_i/2+n_i^\star d_i,\\
 Q_i+3h_i&\le2Y_i+4G_i+4d_i(n_i^\star-b_i-Z_i/2)-14v_i+8x .
 \end{aligned}
\end{equation}
Both upper estimates leave the prime product for the next
transformation unchanged.

\textit{Parameters before the first transformation.}
On $\mathcal J$ take $u_0=.000012$, $u_c=E+L+\lambda$,
$v_m=(C-I_R+5\varepsilon)/3$, $E_m=3v_m/.367$ and
\[
 (\chi,M_c,\rho_R)=
 \begin{cases}
 (0,u_0+v_m,u_0),&u_c<u_0,\\
 (.0000042,3v_m/.724,(C-I_R+3\varepsilon)/.961),&u_c\ge u_0 .
 \end{cases}
\]
Since $.96(.367)u_0=.00000422784>.0000042$, the proof of
\eqref{ad:Fsplit} yields
\[
 L+v\le M_c,\quad \lambda\le\rho_R,\qquad
 \gamma_1+\eta\le\Lambda_R-d(.000005+2C-\sigma(r))-\chi .
\]
Use $h_r=r-.0074$, $t_d=d-d_R$ and the following choices
before the first transformation.
{\small
\[
 \begin{array}{c|cccccc}
 r&p&b+2.5t_d&c_f+.4t_d&N&\sigma_1&q_m\\ \hline
 {[.005,.0065)}&4&.01372+1.7h_r&.01782-.90h_r&.8279&.01100&.003257\\
 {[.0065,.0069)}&4&.01372+1.7h_r&.01782-.90h_r&.8279&.01315&.003257\\
 {[.0069,.00725)}&5&.01578+2h_r&.01747-.94h_r&.8297&.01520&.003106\\
 {[.00725,.0074)}&6&.01820+3.7h_r&.017075-1.24h_r&.8322&.01490&.00287\\
 {[.0074,.01075)}&6&.01820-1.4h_r&.017075-1.32h_r&.8322&.01490&.00287
 \end{array}
\]
}
For $0\le t_d\le.00032$ change just the following two pairs,
\[
 (N,\sigma_1)=\begin{cases}
 (.82635,.01640),&.0065\le r<.0069,\\
 (.82780,.01924),&.0069\le r<.00725 .
 \end{cases}
\]
Keep the formulas for $A_b,n_m,Z_c,T_{10},d_-,d_+$ in
\eqref{sp:Fprescribe} with these data, and set $c=x\lfloor c_f/x\rfloor$.
Define
\[
 N^\star=1-s_*/2+2\rho_R+w_h-4r-4c_f+.000614 .
\]
In the polynomial estimates after \eqref{sp:Fprescribe}
replace the old comparison for $n_1$ by $N>N^\star+4\varepsilon$.
In particular we verify
\[
 \begin{gathered}
 .0075<b<.019,\quad .0122<c_f-\varepsilon\le c\le c_f<.0204,\quad
 .00223<d_-<d_+<.00835,\\
 b+Z_c/2>\sigma_1+8\varepsilon,\quad A_b<.000145,\qquad
 A_b+\chi\ge\Lambda_R-d(.000005+2C-\sigma(r)+2c_f-b),\\
 .0015<d<.01,\quad \bar n_R<n_m,\quad v_m<.000092,\quad E_m<.00074 .
 \end{gathered}
\]

\textit{The two transformed classes.}
Suppose $g\le S/2-3c-(.5+d_+)b$.
We use the first transformation in Section~\ref{sp:ordinary},
with $Y=Y_1=w-\omega-c$ and $\nu=Q-w+\omega$.
The bounds there give $\nu>.0195$, $\nu-Y\ge Z_c>0$ and
$2dc+(d_+-d)b\ge\gamma_1+\eta-2dx$.
Keep the occurring outer products $p_1f_1$ with the prescribed
factorization through both zero frequencies. The first difference
exceeds $.0195-.0204-C+.49(.0075-3v_k)>0$ and the second
is at least $\eta-2x$. After separating the positive sums,
retain the square of $f_1$ with the same coprimality condition
and omissions as there. Using $H_1=H-6v-6c$ we have
\[
 \begin{gathered}
 .0095<Y<.015,\quad S_1<.096,\quad S_1-6Y>.0021,\quad
 .0239<T_{10}\le T_1<.036,\\
 G_1\le A_b-\eta+3x,\qquad B_1\ge b-2G_1-6x>.0072 .
 \end{gathered}
\]
The argument before \eqref{sp:Fimage} gives
$v'<.0024$ first, then $3v'+d'B_1\le G'_1+5x$,
$v'<.000049-20\varepsilon$ by \eqref{VC:n20f:loss}.
Thus \eqref{sh:Froot} applies with $b_1=b$ and $D_{1,+}=d_+$,
since $T_1>b+2x$ and $.00835(.036)<.00052<(S_1-6Y)/4$.

Now $H=1-6r$, $S\ge s_*-4\rho_R-6r$, $w\le w_h-r$. Hence
\[
 \begin{aligned}
 H_1-T_1&=(H+D)/2+w-3v-\omega-4c\\
         &\le 1-s_*/2+2\rho_R+w_h-4r-4c_f+4x,\\
 n_1^\star&<N^\star-.000001+4x<N-4\varepsilon .
 \end{aligned}
\]
Take $Z_1=Z_c<.0178<2T_1$ in \eqref{sh:Fupper}.
Since $n_1^\star-b-Z_c/2<N-\sigma_1$,
\[
 \begin{gathered}
 Y+\nu-v'\le Q'\le 2Y+4A_b+4(N-\sigma_1)d'-14v'+8x<.065,\\
 d_-<d'<d_+,\qquad
 g'\le Y+2A_b+(3N-2\sigma_1)d'+4x .
 \end{gathered}
\]
Here $4(N-\sigma_1)d'\ge Z_c-4A_b+13v'-8x$.

Only now use \eqref{sp:Fadaptive}, in particular
\[
 q=\min\{q_m,(T_{10}-2A_b-4\varepsilon-(3N-2\sigma_1)d')/(3+.51p)\},
 \qquad c_2=x\lfloor q/x\rfloor,\qquad b_2=pc_2 .
\]
The tests $b-(p-2)q_m>.00035$ and
$b(T_b-.0004K)>(3N-2\sigma_1)A_b$ and the first test
of \eqref{sp:Fthird} still give $.0004<q\le q_m$ and
$0<D_+=R_2/(pq)<.01$. Thus \eqref{sp:Fsecond} follows,
including the rounding term $pD_+x$ for either sign of $D_+-d'$.

For the second transformation take $t_2$ following
\eqref{sp:Fsecond}. We have
$B_1-(p-2)c_2>.00035-2(.000145)-6x>x$ and $3v'<T_1$.
The occurring products $p_2f_2$ are retained through both
zero frequencies. The first difference is positive since
$\nu'=Q'-Y+\omega'\ge\nu-v'>c_2+.000145$ and $b_2>3v'$.
The second difference is at least $\eta-2x$ by \eqref{sp:Fsecond}.
Keep the new outside radical as a square divisor after separation,
with the same omissions, before dropping the old square condition.
For $H_2=H_1-6v'-6c_2$, $Y_2=Y-\omega'-c_2$ we obtain
\[
 \begin{gathered}
 .00605<Y_2<.015,\qquad S_2-6Y_2>.0018,\quad
 .016<T_{10}-2q-.000147\le T_2\le T_1<.036,\\
 G_2\le D_+b_2-\eta+3x<R_2<.000146,\qquad B_2>.00125 .
 \end{gathered}
\]
The proof preceding \eqref{sp:Fimage2} gives
$v''<Y_2/5+.000030$, then $3v''+d''B_2\le G_2'+5x$,
$v''<.000049$. In each case
\[
 T_2-b_2>.0239-.000147-(2+p)q_m>2\varepsilon,\qquad
 .01(.036)<.00045<(S_2-6Y_2)/4 .
\]
Thus \eqref{sh:Froot} applies with $D_{2,+}=D_+$ and gives
an independent bound for the second length,
\[
 \begin{aligned}
 H_2-T_2&=H_1-T_1-3v'-\omega'-4c_2,\\
 n_2^\star&<H_2-T_2+.000613
 <N^\star-4q-.000001+8x<N-4q .
 \end{aligned}
\]
The two corrections in \eqref{sh:Froot} depend on their own
transformed classes.

In the notation of \eqref{sp:Fimage2} put
\[
 Z=Z_c+q-.000049,\quad Z_2=Z+12\varepsilon,\quad
 W_2=pq+Z/2,\quad N_2=N-4q-W_2 .
\]
Then $Z_2<Z+18\varepsilon<\nu'-Y_2$,
$0<Z_2<.0178+.0034<2T_2$ and
$b_2+Z_2/2\ge W_2+(6-p)\varepsilon$. Here
\[
 W_2<.031,\qquad N_2>.82635-4(.0034)-.031>.781,\qquad
 W_2<.04N_2 .
\]
Apply \eqref{sh:Fupper} with $n_2^\star-b_2-Z_2/2<N_2$
in the radical estimate and $n_2^\star<N_2+W_2$ in the count.
This gives \eqref{sp:Fimage2}, specifically
\[
 \begin{aligned}
 Y_2+\nu'-v''&\le Q''\le2Y_2+4R_2+4N_2d''-14v''+8x<.065,\\
 g''&\le Y_2+2R_2+(3N_2+W_2)d''+4x
       \le Y_2+2R_2+3.04N_2d''+4x .
 \end{aligned}
\]

\textit{The last comparison.}
Use $M_2,D_-,P_2,T_{20}$ of Section~\ref{sp:ordinary}.
We have $D_-<d''<D_+$ and
\[
 M_2=Z-4R_2\ge4(N-\sigma_1)d_-+q-4\cdot10^{-7}
             >4N_2(.00223),
\]
since $4(.01924)(.00223)<.0003996$. Thus the four tests
in \eqref{sp:Fthird} apply just as there. The second gives
\[
 c_3=x\left\lfloor\frac{\gamma''+\eta}{2d''x}\right\rfloor
 \le\frac{pq}{2}(D_+/d''-1)+\frac{3\varepsilon}{2d''}<.0046 .
\]
The last two at $D_-,D_+$ give
$3.04N_2d''+3c_3<T_{20}$ by convexity. All bounds used in
the application of the proof of Lemma~\ref{qr21:Fpartial}
after \eqref{sp:Fthird} hold with the same $T_2>.016$,
$S_2-6Y_2>.0018$, $Y_2>.00605$, $v''<.000049$ and $Q''<.065$.
In particular $T_2-2c_3-3v''>3\varepsilon$.
Hence $g''>S_2/2-3c_3$, implying
\[
 T_2<2R_2+4x+3.04N_2d''+3c_3<2R_2+4x+T_{20}\le T_2 .
\]
This excludes our assumption on $g$. The estimate
$Q>s_*-6r-4\rho_R-6c_f-b-2A_b-2d\bar n_R$ now uses
the original class and the new choices in \eqref{sp:Fprescribe}.

\textit{Rational verification.}
Use the normalized Bernstein calculations at the end of
Section~\ref{sp:ordinary}, with the present 82 closed intervals
for the length estimates. In the $\Psi_a$ and gap tests replace
the shift $.00155$ throughout by $.00175$. For the return insert
$.0069$ between $.0068$ and $.007$ in the partition there.
On each interval contained in $[.0065,.00725]$ we check
$d_T-d_R>.00032$ and use both substitutions
\[
 t_d=.00032u,\qquad t_d=.00032+u(d_T-d_R-.00032),
 \qquad 0\le u\le1 ,
\]
with the corresponding $N,\sigma_1$. For the remaining intervals
of $\mathcal J$ use $t_d=u(d_T-d_R)$.
In these tests take $d=d_R+t_d$ with both choices of
$\chi,M_c,\rho_R$, using $N-N^\star-4\varepsilon$ for the
length comparison. For \eqref{sp:Fthird} use the value at $q_m$
and the degree-four coefficients on each half of $[.0004,q_m]$
as there.
Strict lower bounds for the cleared differences are
\[
 \begin{array}{lr}
 (1-2f)A_a(f)&4.87\cdot10^{-8}\\
 (1-2f)F_a(f)\text{ on the small-$G_0$ interval}&.000300\\
 \mathcal L_2\text{ and the divided difference}&.00000800\\
 \text{Comparisons with }Q_a,Q_b,Q_c,Q_e,\ Q_d+.00040&.000176\\
 \text{First and third cases of }\eqref{ad:Fpair}
                    \text{ with the new shift}&.000530,\ .0000105\\
 \text{Return, upper estimates}&.00540\\
 \text{Comparison with }\kappa_d&.00000271\\
 \text{Return, }Q_d&.000150\\
 dP(Q_s)&.0000395\\
 \text{Return, }\eqref{ad:Fres}&.000650\\
 \text{Incidence inequalities}&.0000695\\
 \eqref{sp:Fthird}\text{ at }q_m&8.935\cdot10^{-8}\\
 \eqref{sp:Fthird}\text{ on the two subintervals}&8.396\cdot10^{-7}
 \end{array}
\]
Consequently $d\ge f_R(r)$ on the return. We have
\[
 I_R(.01305)=\frac{442806555186914949}{1000000000000000000000}
          > C+.000002+10\varepsilon .
\]
As in Section~\ref{sp:ordinary}, \eqref{ad:Fproject} gives the
contradiction $-3x\le G^\dagger<-3x$ at the last step.
Each rounded length was chosen on its own limiting class
before further summation, with boundedly many choices at fixed
$x$. This proves the asserted uniform estimate.
\end{proof}

\subsection{The inverse moment with shorter return intervals}\label{sh:inverse}

In this subsection we shorten the intervals on which we use
a common value of $d_i^*$ in Section~\ref{sp:inverse}.
This permits a later stopping point in the first four cases.
We verify the mixed product and the choice of order at the
resulting smaller values of $J$ and $g$. Together with
Lemma~\ref{sh:F} this gives the estimates used in
Section~\ref{sh:integer} to prove Theorem~\ref{sh:bound}.

\begin{lemma}[The inverse moment with shorter return intervals]\leavevmode\label{sh:I}
\resultmark{Lemma}{The inverse moment with shorter return intervals}
Assume the results listed in~\ref{hyp:v4}. Use the field
$\mathbb K\supset\mu_{12}$, characters, sums and tests of
Lemma~\ref{qr21:I}. Fix
\begin{equation}\label{sh:Irange}
 \begin{gathered}
 Q_- = .00165863\le Q\le .00165871=Q_+,\qquad \Gamma_I=Q,\\
 \Xi_I(Q)=.2328377424-.7338(Q-.001652345),\qquad
 a_I=K=.009,\qquad \epsilon_I=10^{-8}.
 \end{gathered}
\end{equation}
For
\[
 \begin{gathered}
 s\ge .213,\qquad .001\le\gamma\le Q,\qquad s+4\gamma\le\Xi_I(Q),\\
 D_0=1-s,\qquad G_0=s/4-11/204+\gamma,\qquad
 z_c=3s/2-2G_0-\epsilon_I ,
 \end{gathered}
\]
take $0<x\le X=10^{-10}$ and multiples $z_0,a_0$ of $x$ with
$|z_0-z_c|\le2x$ and $0\le a_0\le K$. Put $z_{\rm in}=z_0-2a_0=n_0x$.
Then \eqref{qr21:Igoal} holds with the uniformity of Lemma~\ref{sp:I}
for each fixed $Q$. The value of $Q$ may be chosen from
the limiting parameters in Section~\ref{sh:integer}. It is then
kept fixed in applying the estimate.
\end{lemma}

\begin{proof}
We follow Lemma~\ref{sp:I} with the changes specified below.
Write $\Gamma=\Gamma_I$, $\Xi=\Xi_I(\Gamma)$, reserving $Q$
in the moment calculations for the local length of
Section~\ref{qr21:inverse}. Put
\[
 \begin{aligned}
 s_b&=\Xi-4\Gamma,&s_{\max}&=\Xi-.004,&\tau&=.16666666,\\
 a_*&=\tau s,& A_*&=.03815,&N_0&=.93317401,\\
 b_*&=s-2G_0-.000000011-2a_*,&&&\delta&=.05825254 .
 \end{aligned}
\]

\paragraph{Initial lengths and polynomial estimates.}
Put $d_D=.991426551=N_0+\delta+10^{-9}$.
At the four vertices in Section~\ref{sp:inverse} use both
$\Gamma=Q_\pm$ and $z_0=z_c\pm2X$. By affinity, the first
table of that section applies with its third and fourth
comparisons replaced by
\[
 \begin{aligned}
 N_0-.892156873-2\gamma-a_*&>1.32\cdot10^{-8},\\
 D_0+z_0-3a_*-d_D&>1.53\cdot10^{-8}.
 \end{aligned}
\]
In particular $s_{\max}<.228834$, $z_0-3K>.29052$,
$.13999<b_*<.1455$ and $G_0<.004293$.

In \eqref{wt:Ipoly} change only the constant term of $Q_0$ to
$.55830870$. Thus $p_1-p_0=u(.000625u-.000005125)$.
For $v=a_*$ keep $d_i'=\min\{d_i,p_1(a_i;v)\}$ at all single
designations, using \eqref{qr21:IchooseY} on $K\le a_i<a_b=.03747$
and $Y_i=2x$ elsewhere. The coefficient tests for $p_j/u$ and
$\partial_u p_j$ of Section~\ref{sp:inverse} give the same bounds.
The value of $p_1/u$ at zero is $.55830870-.000005125+(v-.0377)Q_1(0)$.
For $P_{\max}(u)=p_1(u;A_*)$ we have $P_{\max}(a_b)<.0202$ and
\[
 4\int_K^{a_b+X}P_{\max}(u)
    \{1-2P_{\max}(u)+4P_{\max}(u)^2\}\,du<.00140232 .
\]
This gives $0\le R_i^*\le.521x$ and $\mathcal L<.00141$.

For $d\le d_c=.02036-.55r$, $a=a_*-r-t$, $\nu\le9r$, we have
\[
 \begin{aligned}
 D_0+z_0-3a-\nu&>d_D-6r+3t,\\
 N_0-5r-t-2\mathcal E-(N_1+2q)&=N_0-.892156873-2\gamma-a_*>0 .
 \end{aligned}
\]
Thus the mixed and pure lengths of Section~\ref{sp:inverse}
satisfy $N_1+2q-x<n'\le H$, $N_1-10^{-8}>.4177$ after
\eqref{qr21:Imixed}, and retain the common strict difference
$13/102000000000$. On the nine intervals of \eqref{qr21:Istrips} use
\[
 C_1=.10449-2r_1,\qquad Z=.20900-5r_1,\qquad N=N_0-5r_0
\]
as in Section~\ref{ad:inverse}. The two shift differences still exceed $.03359,.03423$.
The $18$ pieces and $114$ integer comparisons give the lower
bounds $.04311,.04645$ in the last test of \eqref{qr21:Iends}
and the normalized test of \eqref{qr21:Iinteger}, respectively.
For $D\le M$ the two differences involving $.04874,.026624$
in Section~\ref{ad:inverse} exceed $3.52\cdot10^{-6}$.
The remaining block and origin comparisons of
Section~\ref{sp:inverse} hold with the same bounds.

Recompute the divided polynomials in \eqref{wt:Ifirst} and
\eqref{wt:Isecond} with the present $N_0,\delta,p_0,p_1$.
The Bernstein minima in bidegrees $(4,12)$ and $(6,24)$
on the respective rectangles of Section~\ref{wt:inverse}
exceed $1.0400\cdot10^{-7}$ and $3.0303\cdot10^{-7}$.
The two pairs $(R_1,R_2)$ are bounded componentwise by
$(.008327,.044471)$ and $(.008483,.044549)$, with
$(1+.086R_2)/(N_0-A_*-R_1)<1.133$ in both cases.
Thus \eqref{wt:Iindividual}--\eqref{wt:Ilocal} apply as in
Section~\ref{sp:inverse}. In \eqref{ad:Iintegral} we have
$2p_1(A_*;A_*)<.041062$, and the same triangle estimate gives
\eqref{ad:Iacc} with $0<I_0'(v)<.04235$ on the smooth pieces
and the same bounds for one-sided derivatives.

\paragraph{The tangent and the maximum.}
Put $s_e=.2262655$, $v_1=\tau s_e$, $\xi=\tau(s_e-s)_+$.
By integration at $v_1$ the respective integrals in
\eqref{ad:Iintegral}, including the factors two, exceed
$I_1=.00073033856$ and $I_2=.00000861762$. Thus
\[
 I_0(a_*)>I_1+I_2-.04235\xi,\qquad
 \iota=.0014779122<2(I_1+I_2-.2X).
\]
Use $d_b=.02029$, $M_b,B_\delta$ as in Section~\ref{sp:inverse}
and $R_t=.92647683837$, $c_t=.0000546384765$.
The differences in the slope and intercept there now exceed
$1.44\cdot10^{-11}$ and $1.66\cdot10^{-13}$, respectively.
Thus \eqref{sp:Itangent} holds for $d\le\min\{d_b,d_c\}$.
Take $d'$ as in \eqref{sp:Id} and put
\[
 \begin{gathered}
 W=.03771091,\qquad b_0=.001382915,\qquad
 A_0=.00069145197,\qquad C_0=.000691452,\\
 \chi_0=.00001156,\quad \chi=\min\{\xi,\chi_0\},\qquad
 E=e+r+y+\xi,\quad E'=E-\chi .
 \end{gathered}
\]
Write $\widehat d=\min\{d,d_c\}$.
For each of the three expressions throughout the parameter domain,
we claim
\begin{equation}\label{sh:Imax}
 \begin{aligned}
 V(d')={}&G_0-I_0(a_*)+.2X+.290283\xi-.2476968\chi\\
    &\qquad +.00141(d_b-d')_+-d'(b_*-b_0-X)<A_0 .
 \end{aligned}
\end{equation}
As in \eqref{ad:Imax}, the expression increases in $\gamma$.
On $\gamma=\Gamma$ the one-sided derivatives in $s$ are at least
\[
 \frac14-(.043+.292)\tau-
 \max\left\{\frac{.1455\tau+.03815(.5-2\tau)}{2R_t},
            .02036(.5-2\tau)\right\}>.1776 .
\]
Here $.04235+.290283+.00141/(2R_t)<.043+.292$.
On $s+4\gamma=\Xi$ the value $G_0$ is constant, $I_0(a_*),b_*$
increase and $d'>0$ is nondecreasing. Both
$.290283\xi-.2476968\chi$ and $(d_b-d')_+$ are nonincreasing.
The maximum is therefore attained at $(s_b,\Gamma)$ in all three
comparisons.

At these vertices substitution at $Q_-,Q_+$ gives
\[
 \begin{gathered}
 .226198231763\le s_b\le.226198610467,\qquad a_b<\tau s_b<.03774,\\
 .00001114<\xi<.00001122<\chi_0,\qquad
 (\tau s_b/2-c_t)/R_t<d_b .
 \end{gathered}
\]
Since $b_*-b_0-X>0$, the value at $d'=d_b$ is bounded by
the first value in \eqref{sp:Id} at the vertex.
For the first and third choices $\chi=\xi$ at the vertex
and $A_0-V(d')$ has degree at most six in $\Gamma$.
Indeed the second integral of \eqref{ad:Iintegral} has fixed
upper limit $a_b$ and degree at most five. Using the seven
values $\Gamma_j=Q_-+j(Q_+-Q_-)/6$ and the conversion following
\eqref{ad:Imax}, the respective minima of the degree six
Bernstein coefficients exceed
\[
 6.016\cdot10^{-11},\qquad 1.029\cdot10^{-5}.
\]
This proves \eqref{sh:Imax}.

In \eqref{qr21:Iturnupper} write $\widehat d=d'+(\widehat d-d')$
on $b_*-b_0-X+\mathcal L>0$. By \eqref{ad:Iacc},
\[
 -\mathcal I-d'\mathcal L
 \le-I_0(a_*)+.0416(r+t)+.071(L+e)+.2X+.00141(d_b-d')_+ .
\]
In the first case of \eqref{sp:Id}, use $w=a_*-r-t-e$ and
\eqref{sp:Itangent} to obtain
\[
 d'-\widehat d\le
 \frac{(r+t+e)/2+1.004L+P_c/2+.0884\cdot.02036\xi}{R_t}.
\]
In the second case $d'-\widehat d=d_b-d<0$, so we can discard
the whole correction. In the third case $d'-\widehat d=.55r$.
Now
\[
 \frac{.0884\cdot.02036(.1455-b_0+.00141)}{R_t}<.000283 .
\]
With $m_*=1.004(.1455-b_0+.00141)/R_t$ the five inequalities
preceding \eqref{qr21:Ibefore} all have differences exceeding
$.00054$. Hence \eqref{sh:Imax} gives
\[
 G_t\le A_0-.29(e+r+\xi)+.2476968\chi+.121t+.231L+.0795P_c .
\]

Let $\alpha_0=.0423032=.29-.2476968$ and $\beta=3/22$.
In \eqref{qr21:Iturn} put $h_0=c+v$ with $v$ the sixth-root
length for $d\le d_c$, and $c=v=y=P_c=h_0=0$ for $d>d_c$.
In both cases $t\le h_0+x$. Using $P_c=c+2v-y$ in
the preceding estimate gives the respective coefficients
$-.4205,-2.573,-.0575$ of $c,v,y$ after extracting $-.29E$.
Hence before shortening
\begin{equation}\label{sh:Istart}
 \begin{aligned}
 \mathcal G^+&\le A_0-.29E'-\alpha_0\chi-.4205h_0
                    +.121t+\beta(h_0-t)_+,\\
 w_0&\ge W-E-t ,
 \end{aligned}
\end{equation}
where $v_1>W$. If $d\le d_c$, then \eqref{qr21:Ifrontbounds},
$G-dB\le G_t$ and $t\le P_c+x$ give
\[
 \begin{aligned}
 .29(e+r+\xi)+(4/11-.0795-.121)P_c+.769L
 &\le A_0+.2476968\chi_0+10.121X\\
 &=.000694316357108\\
 &<\min\{.29(.0024),.163(.00427)\}.
 \end{aligned}
\]
In particular $e+r+\xi<.0024$, $h_0<.00427$,
$H_0\ge1-6(.0024+.00427)>.948$, and
$w_0\ge W-.0024-2(.00427)-X>.0267$. The two origin
differences of Lemma~\ref{qr21:Istart} are at least
\[
 b_0/2-C_0>0,\qquad
 2(.0267)-3(.00427)-(b_0+3(.00427)+X)/2-C_0>0 .
\]
For $d>d_c$ there is no complementary operation and $t<x$.
We then have $H_0>.948$, $w_0>.02912$.

\paragraph{Cutoffs and return cases.}
With $h=h_0+\sum b'$, $h_e=(h_0-t)_++\sum(b'-y)$ and
$\eta=10^{-8}$, the shortening rule, \eqref{qr21:Istep}
and \eqref{qr21:Irecycle} give
\[
 \begin{gathered}
 \mathcal G=G+\beta h_e\le C_0-.29E'-\alpha_0\chi-.28h,\qquad
 G\le G_0-(D_0-D)/4,\\
 B-2\mathcal G\ge b_0-2C_0-.082X>\eta .
 \end{gathered}
\]
Here $.4205-\max\{.121,\beta\}>.28$ and $C_0-A_0-.1636X=1.364\cdot10^{-11}>0$.
Use \eqref{qr21:Icutoffs} with \eqref{tr:Icutoffs}. At entry
the bounds just obtained imply these comparisons, and the
argument of Section~\ref{tr:inverse} applies down to the first
$w\le W$. Indeed $s_{\max}\le.228834<.228842$. At
each cutoff use $\bar D=\max\{D,D_0-.0205\}$ at $H>.774$.
As in \eqref{qr21:Ireversecut} we get $D=\bar D$ and
$\mathcal G\ge-4x$. Only after this step do we use
\[
 H-6v>(H+D)/2>(.774+1-.228842-.0205)/2>.76
\]
at the selected sixth root $v<S/12$. Also
\[
 h+E'\le(C_0+4X)/.28<.00247,\qquad
 w_0\ge W-(C_0+4X)/.28-\chi_0-X>.03522987 .
\]

Set $\Delta=10^{-7}$, $l_i=W-(i+1)\Delta$ and replace
\eqref{sp:Icases} by
\begin{equation}\label{sh:Icases}
 \begin{array}{c|ccccc}
 b&W_-&h_+&C&m&10^{17}T_m\\\hline
 1&.03769922&.00000012&.000691452&370000&69145304094440\\
 2&.03769869&.00000065&.000691423&370000&69142850329400\\
 3&.03769614&.00000320&.000691292&369800&69130984378090\\
 4&.03768284&.00001650&.000690661&369000&69069043539270\\
 5&.03761684&.00008250&.000687370&367104&68761897649170\\
 6&.03729934&.00040000&.000671042&351104&67222916246730\\
 7&.03649934&.00120000&.000592492&321104&63182230680460\\
 8&.03510000&.00247000&.000394572&280104&56329064633900
 \end{array}
\end{equation}
Use the first case with $w_0\ge W_-$ and $h\le h_+$,
and stop when $w<W-m\Delta+x$.

\paragraph{Selection of ordinates.}
In increasing order of $b$, then $i=0,\ldots,m-1$, start
each case with $T_0=0$. Set $G_i=\max\{0,C+X-T_i\}$ and start at
\[
 p=\min\{202940,m_{b,i-1},m_{b-1,i}\},
\]
omitting undefined terms. At $d_\circ=10^{-7}p$ use
\eqref{st:Isubst} with $H_-=.774$ and $l=l_i$. Apply the
trial tests following \eqref{sp:Icases}, namely
$l/2>Nd_\circ+X$ and, with $C_1$ increased by $l/12$ and
$Z'$ in place of $Z$,
\[
 0<u_0<u_3,\quad t_1>.00030,\quad R_1>2\mu,\quad
 (\lceil V_1\rceil-1)t_1>L_1
\]
at the endpoints of \eqref{qr21:Ipiece}, together with
\eqref{qr21:Iinteger} throughout the integer range of each piece.
Decrease $p$ by one until the first success. Use the quadratic
test in Section~\ref{sp:inverse} with $\varepsilon=0$ at trials
and $10^{-17}$ on verification. Set
\[
 m_{b,i}=p,\qquad d_i^*=10^{-7}p,\qquad
 T_{i+1}=T_i+10^{-16}\left\lfloor\frac{2p\cdot10^9}{10^7-2p}\right\rfloor .
\]
This gives the last column of \eqref{sh:Icases} and the first integers
\[
 202931,\ 202930,\ 202929,\ 202921,\ 202884,\ 202704,\ 202267,\ 201609 .
\]
The selected integers are positive and nonincreasing in both indices
by the two upper bounds in the search. Thus \eqref{qr21:Ivariation}
holds independently of monotonicity of the trial conditions, and
\begin{equation}\label{sh:Irate}
 2d_i^*/(1-2d_i^*)\le405862/9594138<.0423032=\alpha_0 .
\end{equation}
The total variation in the proof following \eqref{qr21:Ivariation}
is less than $.041$, including the initial zero. Hence the error
$.082x$ there remains valid.

\paragraph{The accumulated return.}
Keep the sums in \eqref{qr21:IchooseReturn} through all
changes of case. In the proof of \eqref{tr:Ipartial} the omitted
length is at most $E+t+\sum b'$, with an additional $x$ at
stopping. Use \eqref{sh:Irate} on the omitted intervals and
keep the former bound $.0426$ on the last error. By
\eqref{sh:Istart} and $t\le h_0+x$,
\[
 \begin{aligned}
 -.29E'-\alpha_0\chi+\alpha_0 E&=-.2476968E'\le-.2474E',\\
 -.4205h_0+(.121+\alpha_0)t+\beta(h_0-t)_+
 &\le-.2569h_0+.1636X,\\
 .5-\beta-\alpha_0&>.2569 .
 \end{aligned}
\]
Indeed $\beta<.121+\alpha_0<.1636$. The initial error
$.1636X$ is covered by $A_0+.1636X<C_0$.
The other errors over the entire sequence, including the
last interval, are at most $(.09+.16+.0426)x<.5x$.

For $b>1$ let $w_p,h_p$ be the preceding values of $W_-,h_+$.
Either $h>h_p$ or $w_0<w_p$ and
$E'+h>W-w_p-\chi_0-X$, since $w_0\ge W-E'-\chi-t$.
Since $C-C_0$ and $W-w_p-\chi_0$ have not changed
from Section~\ref{sp:inverse}, the seven values of
\[
 10^9\big(C-C_0+\min\{.2569h_p,.2474(W-w_p-\chi_0-X)\}\big)
\]
are
\[
 1.828,\quad3.25926,\quad3.12926,\quad2.54926,\quad
 2.94926,\quad2.44926,\quad2.44926 .
\]
For $i<m$ with $w\le W-i\Delta$, and at stopping with
$i=m$ and $w<W-m\Delta+x$, we obtain
\begin{equation}\label{sh:Ipartial}
 \mathcal G\le C_0-.2474E'-.2569h+.5x-T_i
        \le C+.5x-T_i\le G_i .
\end{equation}

\paragraph{Verification of the two operations.}
At each selected ordinate apply the tests at the end of
Section~\ref{tr:inverse}. In \eqref{qr21:Ilengths} take
$J>\max\{.000690,V_0+X\}$. The differences exceed
$10^{-9}$. Before increasing $C_1$, the two shift
differences of \eqref{st:Ishift} exceed $.0015,.0017$,
respectively. Each of
\[
 4l-3h_+-2J-2G_i+\eta,\qquad 2l-3h_+-2G_i,\qquad
 l-J-G_i-(1.5-\beta)h_+
\]
exceeds $10^{-9}$. Thus the mixed product with
\eqref{st:IB} and the joint estimate \eqref{st:Icombined}
apply as in Section~\ref{tr:inverse}. Indeed
$l\ge W-370000\Delta=.00071091$ with equality possible,
so $J<l$ precludes the old bound $J>.00078$ there.
In each case $1.75(W-m\Delta)>6h_++5.5X$. Thus
$S\ge6(l-h_+)>2J$ and the mixed length
$n'=H-2J+\eta'$, $\eta<\eta'\le2\eta$, satisfies $D<n'<H$.
The nonnegative excess following \eqref{st:IB} is unchanged.
For either $n'$ or the pure length in the same interval, denoted
by $n$, we have $J>v$ and
\[
 H/2+n/2+J-v>\max\{n,A+2Q\}
\]
since $2J-v-\eta>0$ and $A+2Q\le H-6v$. This gives the same
mixed and pure comparisons before the two shifts. The shifts
use \eqref{st:Icombined} without assuming $z\ge Z'$.

With $C_1$ increased by $l/12$ for the order comparison,
$\max\{g_0,C_1-u_3/6\}-.000690>.000001$.
Also $g\ge g_0=l-25G_i/16-8X>.000690$ by
\eqref{qr21:Irootbounds} and the direct test at each ordinate.
By the first inequality of \eqref{qr21:Iends}, verified below,
\[
 R-g\ge H_-/2+J-V_0-2M_0/3-Nd_\circ>\mu\ge nd .
\]
Hence $x<10^{-6}g$, $0<x\lfloor g/x\rfloor\le g\le R$ and
$2dg+x\le(2d_\circ+10^{-6})g$. This suffices for
Lemma~\ref{qr21:Icommon} with $\rho=.4999995-d_\circ$.
The bound $L_1\le M_0<.5$ and $t_1>.00030$ still give
$\max\{2,1+\lfloor L_1/t_1\rfloor\}\le1667$.
The $2798216$ return intervals give $6323447$ affine pieces
and $1171217429$ integer comparisons. Including the forward
intervals, these counts are $2798225,6323465,1171217543$,
respectively. With $Z_1=Z$ on the forward intervals and
$Z_1=Z'$ on the return, the strict lower bounds at the
endpoints in \eqref{qr21:Ipiece} are
\[
 \begin{array}{l|r}
 H_+/2+J-V_0-(.5+d_\circ)n_+&.003\\
 H_-/2+J-V_0-2M_0/3-Nd_\circ-\mu&.070\\
 n_+-(.5+\rho)Z_1&.449\\
 t_1&.00030\\
 b-2\mu&.001\\
 (\lceil V_1\rceil-1)t_1-L_1&10^{-17}.
 \end{array}
\]
The difference in \eqref{qr21:Iinteger} divided by $A_m+B_m$
exceeds $10^{-17}$ at every crossing. As in
Lemma~\ref{tr:I} we have $g>.000690$, $k\le1667$, and the
resulting order excludes $D>M$ when $d\le\delta_d\le d_i^*$.

In \eqref{qr21:Ishorttests} the first difference exceeds
$.0023$, $l/2-Nd_\circ-X>10^{-17}$ and $N>2/3$.
Both differences in \eqref{qr21:Iextrashift} exceed $.0006$.
Thus for $\delta_d\le d_i^*$ the complementary operation
\eqref{qr21:Irecycle} is available. Otherwise use
\eqref{qr21:Istep}. For either choice at $w\le W$ take the case
and interval before the operation. Substitution of
$R_i,h_i^+,H_i^-$ in \eqref{qr21:Icutoffs} with \eqref{tr:Icutoffs},
using $G_i$ in place of $\mathcal G$ and $3X$ in the second
origin comparison, gives differences greater than $.000001$.
In particular, by \eqref{sh:Ipartial},
\[
 \mathcal G'\le\mathcal G\le G_i,\qquad
 w'/2\ge R_i/2>h_i^++G_i\ge h'+\mathcal G',\qquad H'>.774 .
\]
This proves the induction through a change of case and at
the last cutoff.

Finally \eqref{sh:Icases} gives $T_m-C-4.5X\ge5.909444\cdot10^{-10}$.
Hence \eqref{qr21:Ireversecut} and \eqref{sh:Ipartial} imply
$-4x\le\mathcal G\le C+.5x-T_m<-4x$ at stopping.
The limiting argument of Lemma~\ref{wt:I} applies for each
fixed $\Gamma,x$, since the numbers of operations and the
moment orders are bounded before the scale tends to infinity.
This gives the required uniformity at converging lengths,
with the same common tests, characters and omissions.
\end{proof}

\subsection{The two exponents at the shorter lengths}\label{sh:integer}
In this subsection we prove Theorem~\ref{sh:bound}. We use the
choice of integers in Section~\ref{sp:integer} with the estimates
of Lemmas~\ref{sh:F} and~\ref{sh:I}. We give the new fractional
parts and check the range of the inverse exponent before applying
either estimate.

Fix $B=B_{\rm sh}$ of \eqref{sh:boundary} and $J=3763734102$.
Use $e,Y,P,\ell,c,d,\omega,\lambda$ of Section~\ref{sp:integer}
at this $B,J$, with
\[
 \begin{gathered}
 K_0=Y-10^{-19},\quad \kappa=K_0/J,\quad x_0=\kappa/P,\quad
 x_-=\kappa/.372632,\quad X=10^{-10},\quad b=.00985 .
 \end{gathered}
\]
In \eqref{sp:real} use \eqref{sh:Fdata} and \eqref{sh:Irange}, so
\[
 \begin{gathered}
 m=.7338,\quad M_F=.23121436,\quad M_I=.2328377424+m(.001652345),\\
 \mu_F=4,\quad\mu_I=4+m,\quad
 k_F=11/102-.018606,\qquad k_I=11/102-.01800001 .
 \end{gathered}
\]
In particular $\Xi_I(Q)=M_I-mQ$, $g_i=c+dz_i$,
$f_i=M_i-\mu_i g_i$ and $z_i=f_i+k_i-2g_i$.

\begin{lemma}\leavevmode\label{sh:vertices}
\resultmark{Lemma}{The two integer lengths with the shorter sums}
Write $h=3\ell/.3679$. For $0\le y\le60$, $0\le W\le hy$,
the functions in \eqref{ad:choices} with the present parameters
satisfy $v_F,v_I>0$ and
\[
 G:=E(1/x_0+.6)+4v_F+2\mu_Iv_I-12\lambda y>.00034642985816 .
\]
\end{lemma}

\begin{proof}
The integer and fractional parts in \eqref{sp:real} satisfy
\[
 \begin{gathered}
 n_F=3139989287,\qquad n_I=3161825742,\qquad
 \lfloor a_I/x_0\rfloor=90995371,\\
 .8708089<\phi_F<.8708090,\quad .8978133<\phi_I<.8978134,\quad
 .0006616<r_I<.0006617 .
 \end{gathered}
\]
Write $C_i-H_i-d=p_i y+q_i W-t_i$. As in
Lemma~\ref{sp:vertices}, $v_F,v_I,G$ are concave on each
polygon cut out by these two lines. Substitution gives
$p_i,q_i,t_i>0$ and, for $j=0,h$,
\[
 0<t_I/(p_I+jq_I)<t_F/(p_F+jq_F)<60 .
\]
Hence the lines do not meet in the triangle. Using the exact
fractions in \eqref{ad:choices} gives the following strict lower
bounds at the seven vertices.
\[
 \begin{array}{c|c|ccc}
 y&W&v_F&v_I&G\\ \hline
 0&0&.00937&.00951&.00034642985816\\
 t_I/(p_I+hq_I)&hy&.01803&.01329&.00278\\
 t_I/p_I&0&.01967&.01497&.000870\\
 t_F/(p_F+hq_F)&hy&.01860&.01895&.01489\\
 t_F/p_F&0&.02153&.02196&.01280\\
 60&0&.04178&.04256&.10711\\
 60&60h&.04713&.04791&.17919
 \end{array}
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sh:bound}]
The conditions of \eqref{qr21:Bbox} hold since
\[
 .000125<2e<.000127,\quad .13826<K_0<Y,\qquad
 3.6747\cdot10^{-11}<\kappa<3.6748\cdot10^{-11}.
\]
Fix the $530$ multiples of $10^{-14}$ from $.00165870863304$
through $.00165870863833$. All lie in \eqref{sh:Irange}.

First take $\mathbb K\supset\mu_{12}$ and $\psi$ nontrivial on
the connected component of the norm-one idele classes. Suppose
$\beta_\psi>B$. Apply Lemmas~\ref{qr21:Bselect}--\ref{qr21:Bstarts}
and keep the family of \eqref{qr21:Blower}. As in
Section~\ref{sp:integer}, put
\[
 \begin{gathered}
 x=\kappa/\tau,\qquad u=1-t,\quad y=u/x,\qquad
 w=(\tau-P)/\kappa,\quad W=w_+,\quad D=.03W+.3028(-w)_+ .
 \end{gathered}
\]
We have $9.8616\cdot10^{-11}<x_-<x<X$, $1/x=1/x_0+w$,
$\Delta_\tau=xD$ and $W\le hy$. The conclusions of
\eqref{sp:couple} hold unchanged. In particular $d_p\le d(1-u)$
for $y\le60$, since the integer $(K_0-K)/\kappa$ then lies
in $[0,720\ell/.3679]\subset[0,1)$.

\paragraph{The two exponents.}
For $-.06\le w\le.6$ and $y\le60$ take
\[
 \gamma_i=g_i-v_i x,\qquad S_i=f_i+\mu_i v_i x,\qquad Q_*=\gamma_I .
\]
Otherwise take
\[
 \gamma_i=g_i-bx-\lambda u,\qquad
 S_i=f_i+\mu_i b x+4\lambda u,\qquad Q_*=g_I-bx .
\]
In both cases $S_F+4\gamma_F=M_F$ and $S_I+4\gamma_I=M_I-mQ_*$.
By \eqref{sp:real},
\[
 -1.258\cdot10^{-11}<E<-1.257\cdot10^{-11},\qquad
 E+(12+2m)b x_->5.02031\cdot10^{-13}.
\]
In the first case $E/x\ge E(1/x_0+.6)$. Thus \eqref{sp:couple}
and Lemma~\ref{sh:vertices} give
\[
 (S_F-s_F)+2(S_I-s_I)\ge
 \begin{cases}
 xG,&-.06\le w\le.6,\quad y\le60,\\
 E+(12+2m)b x_-,&\text{otherwise}.
 \end{cases}
\]
Both lower bounds exceed $3.4163554446\cdot10^{-14}$, since
$.00034642985816(Y-10^{-19})/(.372632J)>3.4163554446\cdot10^{-14}$.

Write $\bar C_i=C_i(60,60h)$ and $L_i=\max\{\bar C_i,b\}$.
Substitution gives
\[
 \begin{gathered}
 2\lambda<dz_i<.3028,\qquad g_i-L_i X-\lambda>.001,\qquad
 f_i+\mu_i L_i X+4\lambda<.23,\\
 .00164788472<g_F<.00164788473<\Gamma_F,\\
 .00165870863303<g_I-L_I X<Q_*<g_I<.00165870863833 .
 \end{gathered}
\]
Here $v_i\le C_i\le\bar C_i$ in the first case.
At the limiting parameters take the next strictly larger multiple
\[
 Q=10^{-14}\big(\lfloor10^{14}Q_*\rfloor+1\big),\qquad
 S'_F=S_F,\qquad S'_I=S_I-m(Q-Q_*) .
\]
Then $Q$ belongs to the fixed set, $\gamma_I\le Q_*<Q$ and
$S'_I+4\gamma_I=\Xi_I(Q)$. Moreover
\[
 (S'_F-s_F)+2(S'_I-s_I)>
 (3.4163554446-2m)10^{-14}>1.94875544\cdot10^{-14}.
\]
Choose $i$ with $s_i<S'_i-6\cdot10^{-15}$. This gives
$s_i<.23$, $.001<\gamma_i<\Gamma_i$ and $s_i+4\gamma_i<\Xi_i$.
Keep $Q$ fixed along the selected subsequence.

\paragraph{The common length.}
Take the integers at the limiting parameters as in
Section~\ref{sp:integer}. Thus
\[
 \begin{gathered}
 m_F=a_F,\quad m_I=x\lfloor a_I/x\rfloor,\quad R_i=(a_i-m_i)/x,\\
 L=s_i+k_i+2R_i x-2\gamma_i,\qquad
 n=\lfloor L/x\rfloor-1,\qquad z=nx .
 \end{gathered}
\]
We have $-2x<z-L\le-x$, also at integral $L/x$.
Since $s_i<S_i$, the estimate \eqref{ad:length} gives
\[
 .297<s_i+k_i-2g_i-2X<z<z_i+6\lambda+(1+\beta_i L_i)X<.33 ,
 \qquad 2z<1-s_i .
\]
Use $a_0=m_i$, with $z_0=z$ on the ordinary side and
$z_0=z+2m_I$ on the inverse side. In the latter case $z_0,a_0$
are multiples of $x$ and $z_{\rm in}=z$. Both signed length
errors are $z-L$.

Keep the orientation $\overline{\chi_a[u]}$, the common tests,
the omissions and the angular weights of Section~\ref{sp:integer}.
With the counts fixed, Lemmas~\ref{sh:F} and~\ref{sh:I} have
the required uniformity in the lengths for \eqref{qr21:Bupper}
at the selected endpoint. Comparison with \eqref{qr21:Blower}
gives \eqref{sp:contradiction}, namely
\[
 R=\frac{\gamma_i+xD-c-2\lambda u-d_p z}{x}\le-\delta s_i/x\le0 .
\]

\paragraph{The final inequalities.}
For $-.06\le w\le.6$ we have $0<r_I+.009w<.01$, so that
$R_i=r_i+A_iw$. If also $y\le60$, then
\[
 \phi_i+2r_i+(z_i+2A_i)60h+\beta_i\bar C_i<2 .
\]
Thus \eqref{ad:length} gives $L/x<n_i+2$, and $L/x<n_i+1$
if $v_i\le H_i$. As in Section~\ref{sp:integer}, using
$d_p\le d(1-u)$ and $dz_i<.3028$ gives
\[
 R\ge
 \begin{cases}
 C_i-v_i,&n\le n_i-1,\\
 C_i-d-v_i,&n=n_i .
 \end{cases}
\]
The second case requires $v_i>H_i$, so both lower bounds
are at least $10^{-6}$ by \eqref{ad:choices}.

In the remaining range put $a=1-\beta_i b-2(r_i+.6A_i)$
and $p=\omega z_i-(3+6d)\lambda$. Then $a>0$, $p-a\omega X>0$.
By \eqref{ad:length} and $d_p\le d-\omega u$ we obtain
\[
 \begin{aligned}
 R&\ge D-b+py+(d-\omega u)(1-\beta_i b-2R_i)\\
 &\ge\begin{cases}
 .018-b-d(1+\beta_i b)>.0027,&w\notin[-.06,.6],\\
 -b+ad+60(p-a\omega X)>.0006,&-.06\le w\le.6,\quad y>60 .
 \end{cases}
 \end{aligned}
\]
In every case $xR>9.8616\cdot10^{-17}$. The combined exponent
errors are eventually less than $10^{-17}$, giving a contradiction.

For norm twists of finite-order characters use~\ref{hyp:v4}.
The abelian extension to $F(\mu_{12})$ and the functional
equation for the contragredient give the conclusion over every
number field as in the proof of Theorem~\ref{qr21:B}.
\end{proof}

\subsection{Near-optimality of the separate two-moment comparison}\label{sh:opt}

For $B=B_0-e$ take $(J,\kappa)$ as in \eqref{qr21:Bbox} and
use the data of \eqref{ad:restricteddata}. In particular
$x=\kappa/P$ and $\bar d=2\ell/Y$. For $i=F,I$ and an endpoint
$s_i$ put
\[
 s'=1-(1-s_i)/H,\qquad x'=x/H,\qquad z'=nx',
 \qquad H\ge1,\quad n\in\Z_{\ge0}.
\]
Let $\mathcal A_i$ consist of the choices of $H,n,\gamma'$ and
initial length satisfying the numerical hypotheses of
Lemma~\ref{sh:F} for $F$ or Lemma~\ref{sh:I} for $I$ at
$(s',x',\gamma')$. Use $z_0=z'$ for $F$ and
$z_{\rm in}=z'$ for $I$, including the choice of $Q$ in
\eqref{sh:Irange} in $\mathcal A_I$. Define
\[
 \mathcal G_i(B,\kappa;s_i,y)=
 \sup_{\mathcal A_i}\left\{
 H\gamma'-(H-1)\frac{113}{204}-c-2\lambda xy
              -\bar d(1-xy)nx\right\},
\]
with the empty supremum equal to $-\infty$. By \eqref{ad:strict},
a positive supremum is equivalent to a strict gain for some
admissible choice. Thus the infimum for this comparison is
\[
 B_{\rm opt}=\inf\left\{B:
 \begin{array}{l}
 \text{there exists a pair }(J,\kappa)\text{ satisfying \eqref{qr21:Bbox} such that}\\
 \displaystyle\max_{i=F,I}\mathcal G_i(B,\kappa;s_i,y)>0
       \quad\text{for every datum in \eqref{ad:restricteddata}}
 \end{array}\right\}.
\]
This definition uses only the numerical hypotheses of the two
lemmas. It requires no realization of the endpoints by twists.

\begin{proposition}\leavevmode\label{sh:near}
\resultmark{Proposition}{Near-optimality of the final numerical comparison}
Every feasible boundary satisfies
$B>B_{\rm n}^{\rm sh}:=.847512744129608565084$. Moreover
\[
 B_{\rm n}^{\rm sh}\le B_{\rm opt}\le B_{\rm sh},
 \qquad 0\le B_{\rm sh}-B_{\rm opt}\le2.34916\cdot10^{-16}.
\]
\end{proposition}

\begin{proof}
For the upper bound take $B=B_{\rm sh}$, $J=3763734102$,
$\kappa=(Y-10^{-19})/J$ and $H=1$. In the numerical argument of
Section~\ref{sh:integer} we have $\tau=P$, $x=x_0$ and
$w=W=D=0$. With $d=2\ell/(J\kappa)$ and $\omega=d(1-6d)$,
\[
 d_p=\bar d(1-u)\le d(1-u)\le d-\omega u .
\]
Thus \eqref{sp:couple} holds for every datum under consideration.
The two choices for $y\le60$ and $y>60$ there give, after rounding
$Q$, an endpoint $s_i<S'_i-6\cdot10^{-15}$. The common length
$n=\lfloor L/x\rfloor-1$ satisfies $-2x<nx-L\le-x$.
The final inequalities of that section give
\[
 \gamma_i-c-2\lambda xy-\bar d(1-xy)nx=xR>0 .
\]
This proves feasibility using only the numerical comparisons.

For the lower bound apply the argument of
Proposition~\ref{ad:necessary} with
\[
 \begin{gathered}
 M_F=.23121436,\qquad M_I=.2328377424+.7338(.001652345),\\
 \mu_F=4,\qquad\mu_I=4.7338,\qquad \beta_i=2+\mu_i,\\
 k_F=11/102-.018606,\qquad k_I=11/102-.01800001 .
 \end{gathered}
\]
Indeed $\gamma'\le Q$ on the inverse side, so on either side
\[
 s'+\mu_i\gamma'\le M_i,\qquad
 z'\ge s'+k_i-2\gamma'-2x'.
\]
These give \eqref{ad:restrictheight} with the new constants.
Put $x_*=3.679\cdot10^{-11}/P$. At $y=0$ a successful side
must satisfy
\[
 s_i<S_i^*=M_i-\mu_i
 \frac{c+\bar d(M_i+k_i-2x_*)}{1+\beta_i\bar d}.
\]
As in Section~\ref{ad:restrict}, both thresholds increase with $B$
and lie in $(.22,.23)$ at both ends of \eqref{qr21:Bbox}.
At $B_{\rm l}=.8475127441296068$ we obtain
\[
 S_F^*+2S_I^*-23/34-6c<-3.37\cdot10^{-13}.
\]
Thus $s_i=S_i^*$ excludes every $B\le B_{\rm l}$ in the box.

On $[B_{\rm l},B_{\rm n}^{\rm sh}]$ use the barred quantities,
weights and transition points of Section~\ref{ad:restrict}.
In particular $\bar z_i,\bar f_i,\bar E$ are given by
\eqref{sp:real} with $\bar d$ in place of $d$.
For $s_i=\bar f_i+\mu_i vx$ and
$n=\lfloor\bar z_i/x\rfloor-1+j$, put $\phi_i=\{\bar z_i/x\}$
and $\eta_i=\bar d\bar z_i-2\lambda$. Then
\[
 v\le(1+j-\phi_i)/\beta_i,\qquad
 v<\eta_i y+\bar d(1-xy)(1+\phi_i-j).
\]
The three cases $j<0$, $j=0$, $j\ge1$ therefore give
\eqref{ad:bothjumps}. We verify the bounds needed to pass from
that inequality to \eqref{ad:Vnecessary}.

Use the lower and upper endpoint bounds of
Section~\ref{ad:restrict}, denoted by $-,+$, respectively.
Here $\bar z_i,\bar f_i,\bar E,x_*$ increase with $B$ and
$\bar d,\lambda,\rho_i$ decrease. With
$\eta_i^\pm=\bar d^\pm\bar z_i^\pm-2\lambda^\mp$,
$p_i^\pm=w_i\eta_i^\pm\rho_i^\pm$ and
$T^\pm=\sum_i w_i\eta_i^\pm-12\lambda^\mp$, substitution gives
\[
 \begin{gathered}
 .22<\bar f_i<.227,\qquad .00060<\eta_i^-<\eta_i^+<.00065,\qquad
 \bar E^+<-1.2662\cdot10^{-11},\\
 .00290440518<T^-<T^+<.00290440520,\qquad
 p_I^-w_F-p_F^+w_I>.0000949,\\
 p_I^--\rho_F^+(T^+-w_F\eta_F^-)>.0001841,\\
 1-\max_i\rho_i^+-
 \max\{\rho_F^++p_I^+/T^-,(p_F^++p_I^+)/T^-\}>.8706 .
 \end{gathered}
\]
In particular both transition points belong to $[0,300]$.
Thus \eqref{ad:Vineq} and the two orders of the transition points
give \eqref{ad:Vnecessary}. But the rational endpoint bounds give
\[
 \begin{aligned}
 V&\le\frac{\bar E^+}{x_*^+}+
 \sum_i w_i\bar d^+\left(1+\frac1{1+\beta_i\bar d^+}\right)
 <.004978324,\\
 w_F\rho_F^-\bar d^-+(p_F^-+p_I^-)w_I\bar d^-/T^+
 &>.004978325 .
 \end{aligned}
\]
This contradiction proves the strict lower bound for each
feasible $B$. Taking the infimum and subtracting
$B_{\rm n}^{\rm sh}$ from $B_{\rm sh}$ gives the assertion.
\end{proof}

The calculations for the two moments and the choice of integers
are reproduced in \texttt{checks/short}. For Lemma~\ref{sh:F} see
\texttt{trial.py}, \texttt{incoming.py} and \texttt{audit.py}.
For Lemma~\ref{sh:I} see \texttt{forward.py} with argument
\texttt{b}, \texttt{power.py}, \texttt{returns.py} and
\texttt{independent.py}. The programs \texttt{radial.py},
\texttt{reduced.py} and \texttt{compare.py} verify the
comparisons of Section~\ref{sh:integer}.

\part{The zero-free half-plane and its applications}\label{v6:applications}
\section{Consequences for prime sums and induction}\label{sec:v4conseq}
Theorem~\ref{sh:bound} gives bounds
for the real parts of zeros over every number field. Applying
these bounds to the contragredient character gives the other
endpoint of the strip. Its explicit endpoints suffice for
the prime sums, while the uniformity in the field permits
induction of Weil representations.

\begin{proof}[Proof of Theorem~\ref{thm:main}(1)]
By the functional equation \cite[Theorem~4.4.1 and \S4.5]{TateThesis},
a nontrivial zero $\rho$ of $L_F(s,\psi)$ gives a zero $1-\rho$
of $L_F(s,\bar\psi)$. Theorem~\ref{sh:bound} therefore gives
\[
      1-B_{\rm sh}\le1-\beta_{\bar\psi}\le\Real\rho
             \le\beta_\psi\le B_{\rm sh}.
\]
Nonvanishing on $\Real s=1$ follows from \cite[\S2.2]{ERH1922},
and the Euler product is absolutely convergent and nonzero
for $\Real s>1$. The only possible pole occurs for
$\psi=\N_F^{it}$, when $L_F(s,\psi)=\zeta_F(s-it)$ has
a simple pole at $1+it$.
\end{proof}

\subsection{Prime sums and the fourth Gaussian character}
We apply \eqref{eq:v4strip} to the explicit formula for
$-L'_F/L_F$. A fixed smooth weight gives an error of order
$X^{B_{\rm sh}}$. To obtain the sum over split rational primes
for the character $\psi_4$ of Section~\ref{ex:01:bounds}, we also
estimate the zero sum for smooth approximations to a
characteristic function.

\begin{corollary}[Prime sums and the fourth Gaussian character]\leavevmode\label{primes20}
\resultmark{Corollary}{Prime sums and the fourth Gaussian character}
Let $F,\psi$ be as in Theorem~\ref{thm:main}, with $\psi$
extended by zero at the ramified primes. Put $B=B_{\rm sh}$ and
$M_W(s)=\int_0^\infty W(u)u^s\,du/u$ for
$W\in C_c^\infty(0,\infty)$. For $X\ge2$ one has
\[
 \sum_\p\psi(\p)\log q_\p\, W(q_\p/X)
    =P_\psi(X,W)+O_{\psi,W}(X^B),
\]
where
\[
 P_\psi(X,W)=
 \begin{cases}
 X^{1+it}M_W(1+it),&\psi=\N_F^{it},\\
 0,&\text{otherwise}.
 \end{cases}
\]
For primes $p\equiv1\bmod4$ choose $a,b$ with $p=a^2+b^2$.
Then
\[
 \sum_{\substack{p\le X\\p\equiv1\bmod4}}
         \frac{p^2-8a^2b^2}{p^2}\log p
       \ll X^B\log^2(2X).
\]
\end{corollary}

\begin{auxlemma}[Zeros in a unit interval and the logarithmic derivative]
\leavevmode\label{ex:18:zeros}
\resultmark{Lemma}{Zeros in a unit interval and the logarithmic derivative}
With $F,\psi,B$ as in Corollary~\ref{primes20}, put $\sigma_1=(1-B)/2$.
Let $\rho$ run over the nontrivial zeros of $L_F(s,\psi)$,
counted with multiplicities. Then
\[
 \begin{gathered}
 \#\{\rho:|\im\rho-t|\le1\}\ll_\psi\log(3+|t|),\\
 \left|\frac{L'_F}{L_F}(\sigma_1+it,\psi)\right|
                      \ll_\psi\log^2(3+|t|).
 \end{gathered}
\]
For every real $T$ with $|T|$ sufficiently large there is
$t\in[T,T+1]$ at which the second estimate holds uniformly
with $\sigma_1$ replaced by any $\sigma\in[\sigma_1,2]$.
\end{auxlemma}
\begin{proof}
Put
\[
 \xi(s)=P(s)\Lambda_F(s,\psi),\qquad
 P(s)=
 \begin{cases}
 (s-\ii\tau)(s-1-\ii\tau),&\psi=\N_F^{\ii\tau},\\
 1,&\text{otherwise}.
 \end{cases}
\]

By \cite[Theorem~4.4.1 and \S4.5]{TateThesis}, $\xi$ is
entire. Its zeros are precisely the nontrivial zeros of
$L_F(s,\psi)$, since $P$ cancels the poles in the norm
character case and the functional equation accounts for
the trivial zeros. For $|s|\le R$, $R\ge2$, we have
\[
 \log^+|\xi(s)|\ll_\psi R\log(2R)
\]
by the Euler product and Stirling's formula
\cite[(5.11.1)--(5.11.3)]{AskeyRoy} on $\Re s\ge2$,
the functional equation on $\Re s\le-1$, and the polynomial
strip bound of \cite[\S2.2]{ERH1922} in between.

Thus $\xi$ has order at most one. By Hadamard's factorization
theorem \cite[pp.~208--209]{Hadamard1893}, in the form of
\cite[Ch.~5, Theorem~5.1, p.~147]{SteinShakarchi}, we have
\[
  \frac{\xi'}{\xi}(s)=b_\psi+
  \sum_\rho\left(\frac1{s-\rho}+\frac1\rho\right),
  \qquad \sum_\rho|\rho|^{-2}<\infty .
\]
In particular $\sum_\rho\Real(1/\rho)$ converges absolutely
since $0<\Real\rho<1$. Taking real parts at $2+\ii t$ gives
\[
 \sum_\rho\frac{2-\Real\rho}{|2+it-\rho|^2}
       \ll_\psi\log(3+|t|).
\]
Indeed the real part of the logarithmic derivative of the
Euler product is bounded there and the gamma factors contribute
$O_\psi(\log(3+|t|))$. Each zero with $|\im\rho-t|\le1$
contributes at least $1/5$, which proves the first assertion.

For $s=\sigma+it$ with $\sigma_1\le\sigma\le2$, subtract
the partial fractions at $2+it$. By the unit interval bound,
the contribution of $|\im\rho-t|>1$ satisfies
\[
 \sum_{|\im\rho-t|>1}\left|\frac1{s-\rho}-\frac1{2+it-\rho}\right|
 \ll_\psi\sum_{k\ge1}\frac{\log(3+|t|+k)}{k^2}
       \ll_\psi\log(3+|t|).
\]
For large $|t|$ the gamma and pole terms are also
$O_\psi(\log(3+|t|))$. Consequently, for sufficiently large
$|t|$ and away from the zeros,
\[
 \frac{L'_F}{L_F}(s,\psi)
    =\sum_{|\im\rho-t|\le1}\frac1{s-\rho}
            +O_\psi(\log(3+|t|)).
\]
On $\Real s=\sigma_1$ the denominators have modulus at least
$\sigma_1$ by \eqref{eq:v4strip}. Bounded $t$ on this line
are covered by compactness. In $[T-1,T+2]$ there are
$O_\psi(\log(3+|T|))$ ordinates. Removing an interval of
radius $c_\psi/\log(3+|T|)$ about each leaves a point of
$[T,T+1]$ if $c_\psi>0$ is sufficiently small. At this
height the displayed sum is $O_\psi(\log^2(3+|t|))$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{primes20}]
Mellin inversion gives
\[
 \sum_{\p}\sum_{j\ge1}\psi(\p)^j\log q_\p\,W(q_\p^j/X)
 =\frac1{2\pi\ii}\int_{\Real s=2}
       -\frac{L'_F}{L_F}(s,\psi) X^s M_W(s)\,ds .
\]
Move the line to $\sigma_1$ using the heights of
Lemma~\ref{ex:18:zeros} above and below the real axis.
The rapid decay of $M_W$ makes the horizontal integrals
tend to zero and bounds the new vertical integral by
$O_{\psi,W}(X^{\sigma_1})$. The pole contributes $P_\psi(X,W)$.

By the same lemma and \eqref{eq:v4strip} the zero sum
converges absolutely and satisfies
\[
 -\sum_\rho X^\rho M_W(\rho)\ll_{\psi,W}X^B.
\]
If $\operatorname{supp}W\subset(0,A]$, each prime ideal power
with exponent at least two and nonzero weight lies over a rational
prime $p\le\sqrt{AX}$. For each $\p$ above $p$, the sum of
$\log q_\p$ over $j$ with $q_\p^j\le AX$ is at most
$\log(2+AX)$. Thus all higher powers together contribute
$O_{F,W}(\sqrt X\log X)$, proving the first assertion.

For the sharp sum on $(Y,2Y]$ take a nonnegative
$\eta\in C_c^\infty(-1,1)$ of integral one and put
\[
 \eta_Y(v)=Y\eta(Yv),\qquad
 W_Y(e^v)=(\one_{(0,\log 2]}*\eta_Y)(v).
\]
The difference from the characteristic function affects only
norms within a bounded distance of $Y$ or $2Y$. Prime ideal
norms are integers with multiplicity at most $[F:\Q]$, so
the error for primes is $O_F(\log(2Y))$. For $Y\ge2$ the
supports of $W_Y$ lie in a fixed compact subset of $(0,\infty)$
and $0\le W_Y\le1$, so the preceding estimate for higher
powers is uniform.

Integrating the interval explicitly and integrating by parts
in the smooth factor, we obtain for $\sigma_1\le\Real s\le2$
and $t=\im s$
\[
 M_{W_Y}(s)=\frac{2^s-1}{s}\int_{\R}\eta(v)e^{sv/Y}\,dv
       \ll (1+|t|)^{-1}(1+|t|/Y)^{-3}.
\]
By Lemma~\ref{ex:18:zeros} we have
\[
 \sum_\rho|Y^\rho M_{W_Y}(\rho)|
 \ll_\psi Y^B\sum_{k\ge0}
   \frac{\log(3+k)}{(1+k)(1+k/Y)^3}
 \ll_\psi Y^B\log^2(2Y).
\]
The vertical integral is $O_\psi(Y^{\sigma_1}\log^3(2Y))$
by the second estimate of that lemma.

Apply this formula to $\psi_4$, which has no pole, and
sum the dyadic estimates. The degree-two primes contribute
$O(\sqrt X\log X)$ and the prime over $2$ contributes $O(1)$.
For $p=a^2+b^2$ split, the two values add to
$2\Real((a+\ii b)^4)/p^2=2(p^2-8a^2b^2)/p^2$.
This proves the second assertion.
\end{proof}

\subsection{Induction of unitary Weil representations}
The constant in Theorem~\ref{sh:bound} is independent
of the field. We can therefore apply the Hecke assertion of
Theorem~\ref{thm:main} over all the inducing fields.
In Corollary~\ref{cor:v4weil}, Frobenius reciprocity
determines the order at $1+it$, where several Hecke
factors may have poles.

\begin{corollary}[Unitary induction and pole multiplicities]\leavevmode\label{cor:v4weil}
\resultmark{Corollary}{Unitary induction and pole multiplicities}
For every continuous
finite-dimensional unitary representation $V$ of the Weil
group $W_F$, the finite $L$-function $L_F(s,V)$ has no zeros in
$\Real s>B_{\rm sh}$. Its only possible poles there are at
$1+it$ and have orders
$m_V(t)=\dim\operatorname{Hom}_{W_F}(\N_F^{it},V)$.

Let $E/F$ be finite and let $\psi$ be a continuous unitary
Hecke character of $E$. Every unitary automorphic induction
satisfying
\[
 \Lambda_F(s,\operatorname{AI}_{E/F}\psi)
             =e^{a_1s+a_2}\Lambda_E(s,\psi)
\]
has the same nontrivial zeros as $\psi$, with multiplicities,
and hence satisfies \eqref{eq:v4strip}.
\end{corollary}
\begin{proof}
We follow \cite[Lemma~9.1, Proposition~9.2 and (9.1)--(9.6)]{HuQRH},
\cite[\S29.2, pp.~112--113]{ERH1922} and
\cite[\S8.2, pp.~14--15]{GaoPairs}. With Tate's inverse
Frobenius convention \cite[(1.4.1), (1.4.6) and (3.3.2)]{TateWeil}
we use
\[
 \N_F=\|\cdot\|^{-1}\text{ on }W_F,\qquad
 \N_F(\mathrm{Frob}_{\p})=q_\p,\qquad
 \N_F|_{W_E}=\N_E.
\]
For a Kummer character specified in Section~\ref{sec:notation}
by its values at arithmetic Frobenius, we therefore use the
inverse Galois character on the Weil side. The values on ideals
then agree.

By \cite[Proposition~(2.3.1)]{TateWeil}, in the Grothendieck
group we may write
\[
  [V]=\sum_j n_j[\operatorname{Ind}_{W_{F_j}}^{W_F}
                (\chi_j\N_{F_j}^{u_j})],\qquad
  n_j\in\Z,\quad u_j\in\R,
\]
where $F_j/F$ is finite and $\chi_j$ is unitary. Indeed
the absolute value of an inducing quasicharacter is trivial on
the compact norm-one id\`ele class group
\cite[Corollary~4.3.1]{TateThesis}, so it is a real power of
the norm. Since $\N_F|_{W_{F_j}}=\N_{F_j}$, we have
\[
 \operatorname{Ind}_{W_{F_j}}^{W_F}(\chi_j\N_{F_j}^{u_j})
       \simeq\left(\operatorname{Ind}_{W_{F_j}}^{W_F}\chi_j\right)
                           \otimes\N_F^{u_j}.
\]

Induction from a subgroup of finite index preserves unitarity
by the orthogonal sum over cosets. On a constituent of
dimension $d$ the absolute value of the determinant after
twisting is $\N_F^{du_j}$. Hence projection onto the
unitarizable irreducible classes retains precisely the terms
with $u_j=0$ and fixes $[V]$.

Outside a common finite set $S$ the Frobenius cycles on the
cosets have lengths equal to the corresponding residue degrees.
The multiplier around each cycle is the inducing character at
that prime, with reciprocity normalized by ideal values.
For a prime $\mathfrak P$ of $F_j$ above $\p$ of residue
degree $f$, the corresponding cycle contributes the local
denominator
\[
  1-\chi_j(\mathfrak P)q_\p^{-fs}
     =1-\chi_j(\mathfrak P)q_{\mathfrak P}^{-s}.
\]

Thus by induction of Euler factors
\cite[(2.3.5), \S\S3.1, 3.3 and proof of (3.5.3)]{TateWeil},
\[
 L_F^S(s,V)=\prod_{u_j=0}L_{F_j}^S(s,\chi_j)^{n_j}.
\]
Here the superscript $S$ on the right omits all places above
$S$. Unitarity implies that the eigenvalues of Frobenius on
inertia invariants have modulus one. Thus the omitted finite
factors are regular and nonzero on $\Real s>0$.

Apply Theorem~\ref{thm:main}(1) to every factor. At $1+it$,
Frobenius reciprocity gives
\[
 \begin{aligned}
 -\ord_{1+it} L_F(s,V)
 &=\sum_{u_j=0}n_j\one_{\chi_j=\N_{F_j}^{it}}\\
 &=\sum_{u_j=0}n_j
   \dim\operatorname{Hom}_{W_{F_j}}(\N_F^{it}|_{W_{F_j}},\chi_j)\\
 &=\dim\operatorname{Hom}_{W_F}(\N_F^{it},V)=m_V(t).
 \end{aligned}
\]
This is nonnegative even when some $n_j$ are negative.
At all other points in the stated half-plane every factor
is regular and nonzero. This proves Theorem~\ref{thm:main}(2).

For the assertion about automorphic induction put
\[
 R(s)=\frac{L_F(s,\operatorname{AI}_{E/F}\psi)}{L_E(s,\psi)}
\]
initially in the half-plane of absolute convergence.
The identity of completions expresses $R$ as the exponential
of an affine function times a quotient of shifted gamma
factors, with the archimedean factors of
\cite[\S\S3.1, 3.3]{TateWeil}. Since
\[
 \Gamma_{\mathbb C}(z)=\Gamma_{\mathbb R}(z)\Gamma_{\mathbb R}(z+1),
 \qquad
 \Gamma_{\mathbb R}(z+2)=\frac{z}{2\pi}\Gamma_{\mathbb R}(z),
\]
$R(s+2)/R(s)$ is rational. Absolute convergence of the two
normalized Dirichlet series gives $R(\sigma)=1+O(2^{-\sigma})$
as $\sigma\to+\infty$ on the real axis.

Thus the rational
function $R(s+2)/R(s)-1$ vanishes identically. Periodicity
and the same limit give $R(\sigma)=1$ for all sufficiently
large real $\sigma$. Continuation proves equality of the
finite $L$-functions, including orders of zeros.
\end{proof}

\subsection{Signed pairs of Gaussian primes}\label{ex:18:pairs}

We apply the zero estimate for $\psi_4$ in
Section~\ref{ex:01:bounds} to the sum introduced by Gao
\cite[Theorem~1 and (1)]{GaoPairs}. The passage from
a half-plane to a bound for pairs is due to Gao
\cite[\S7.1, (21)--(22)]{GaoPairs}. We give the details to
record the exponent at the endpoint of \eqref{eq:v4strip}.

Let $X=2^j$ with $j\ge1$ an integer and put $H=4X$.
Let $p,q$ run over primes in $(X,4X)$ congruent to
$1\bmod 4$. For $p=a^2+b^2$ set
\[
 A_p=p^2-8a^2b^2,\qquad
 c_p=j\min\{2(p-X),4X-p\}A_p,\qquad S_k=\sum_p c_p p^k .
\]
The integer $A_p=\Re((a+\ii b)^4)$ is unchanged by multiplication
of $a+\ii b$ by a unit or by complex conjugation.

\begin{corollary}[Signed Gaussian prime pairs]\leavevmode\label{ex:18:gaopairs}
\resultmark{Corollary}{Signed Gaussian prime pairs}
For every $j\ge1$ we have
\[
 \begin{aligned}
 0\le U(X)&=2HS_1^2-S_0(S_3-S_1)
      +\sum_{p>q}c_pc_q\big((p-q)^3-(p-q)\big)\\
 &\ll X^{9+2B_{\rm sh}},\qquad
 9+2B_{\rm sh}=10.6950254882592176<161/15 .
 \end{aligned}
\]
\end{corollary}

\begin{proof}
Set $c_0=-S_0$ and $c_r=0$ at all other integers apart from
the indicated primes. Put $T(t)=(H-|t-H+1|)_+$. For integers
$0\le d\le H$, summing the two linear pieces gives
\[
 \sum_{n\in\Z}T(n)T(n+d)
 =\frac{2H^3+H}{3}-Hd^2+\frac{d^3-d}{2}.
\]
Since $\sum_r c_r=0$ and
$\sum_{r,s}c_rc_s(r-s)^2=-2S_1^2$, expansion of the square gives
Gao's identity \cite[(21)]{GaoPairs} in the form
\[
 U(X)=\sum_{n\in\Z}|V_n|^2,\qquad
 V_n=\sum_p c_p\big(T(n-p)-T(n)\big).
\]
The terms involving $c_0$ in the cubic and linear parts give
$-S_0(S_3-S_1)$.

It suffices to prove $V_n\ll X^{4+B_{\rm sh}}$, since at most
$3H$ terms are nonzero. For $1\le y\le4$ set
\[
 W_n(y)=\frac{j y^2\min\{2(y-1),4-y\}}{2\log(Xy)}
               \frac{T(n-Xy)-T(n)}{X},
\]
and extend $W_n$ by zero. The sum of $\psi_4$ on the two
primes above $p$ is $2A_p/p^2$. Consequently
\[
 X^{-4}V_n=
 \sum_{\p}\sum_{k\ge1}
  \psi_4(\p)^k\log q_\p\, W_n(q_\p^k/X)
     +O(\sqrt X\log(2X)),
\]
where $\p$ runs over prime ideals of $\Q(\ii)$. The error
bounds the higher powers and the primes of degree two as in
the proof of Corollary~\ref{primes20}. The weight vanishes at
the norm of the prime over $2$ after scaling.

In the variable $v=\log y$ the function $W_n(e^v)$ is
continuous and piecewise smooth. The number of pieces and
the first two derivatives on each open piece are bounded
uniformly in $n$ and $X$, since $j/\log X=1/\log 2$.
Two integrations by parts, including the jumps of the first
derivative, give
\[
 |M_{W_n}(\sigma+\ii t)|\ll (1+|t|)^{-2},
 \qquad (1-B_{\rm sh})/2\le\sigma\le2 .
\]
Apply Mellin inversion and move the line of integration as in
Corollary~\ref{primes20}. There is no pole for $\psi_4$.
By Lemma~\ref{ex:18:zeros} the horizontal integrals tend to
zero and
\[
 X^{-4}|V_n|
 \ll X^{B_{\rm sh}}\sum_{m\ge0}\frac{\log(3+m)}{(1+m)^2}
       +X^{(1-B_{\rm sh})/2}+\sqrt X\log(2X)
 \ll X^{B_{\rm sh}}.
\]
Squaring and summing over $n$ proves the corollary.
\end{proof}

\bookmarksetup{startatroot}

\address{Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA\newline}
\email{liu2053@purdue.edu}

\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}

\bibitem{AskeyRoy} R.~A.~Askey and R.~Roy, \emph{Gamma function},
in NIST Digital Library of Mathematical Functions,
\href{https://dlmf.nist.gov/5.11}{Ch.~5, \S5.11}.

\bibitem{BombieriSieve} E.~Bombieri, \emph{A note on the large sieve},
Acta Arith. \textbf{18} (1971),
\href{https://doi.org/10.4064/aa-18-1-401-404}{401--404}.

\bibitem{Bombieri} E.~Bombieri, \emph{Counting points on curves over finite fields},
S\'eminaire Bourbaki, 1972/73, Exp.~430, \textbf{15} (1974),
\href{https://numdam.org/item/SB_1972-1973__15__234_0/}{234--241}.

\bibitem{Borel1897} \'E.~Borel, \emph{Sur les z\'eros des fonctions
enti\`eres}, Acta Math. \textbf{20} (1897),
\href{https://doi.org/10.1007/BF02418037}{357--396}.

\bibitem{StrictBNS} A.~Borichev, A.~Nishry and M.~Sodin,
\emph{Entire functions of exponential type represented by
pseudo-random and random Taylor series},
J. Anal. Math. \textbf{133} (2017),
\href{https://doi.org/10.1007/s11854-017-0037-0}{361--396}.
Equation numbers follow \href{https://arxiv.org/abs/1409.2736}{arXiv:1409.2736}.

\bibitem{StrictBSW} A.~Borichev, M.~Sodin and B.~Weiss,
\emph{Spectra of stationary processes on $\Z$},
in \emph{50 Years with Hardy Spaces},
Oper. Theory Adv. Appl. \textbf{261} (2018),
\href{https://doi.org/10.1007/978-3-319-59078-3_7}{141--157}.
Theorem numbers follow \href{https://arxiv.org/abs/1701.03407}{arXiv:1701.03407}.

\bibitem{BB} B.~Brubaker and D.~Bump, \emph{On Kubota's Dirichlet series},
J. Reine Angew. Math. \textbf{598} (2006),
\href{https://doi.org/10.1515/CRELLE.2006.073}{159--184}. Numbering follows the
\href{https://citeseerx.ist.psu.edu/document?doi=f15ee63ef8a2a074ddc455da19e127e0c7563b1e\&repid=rep1\&type=pdf}{March 8, 2006 preprint}.

\bibitem{StrictCNS} M.~J. Carro, V.~Naibo and M.~Soria-Carro,
\emph{Rellich identities for the Hilbert transform},
J. Funct. Anal. \textbf{286} (2024),
\href{https://doi.org/10.1016/j.jfa.2023.110271}{110271},
\href{https://arxiv.org/abs/2405.02725}{arXiv:2405.02725}.

\bibitem{StrictCMM} R.~R. Coifman, A.~McIntosh and Y.~Meyer,
\emph{L'int\'egrale de Cauchy d\'efinit un op\'erateur born\'e
sur $L^2$ pour les courbes lipschitziennes},
Ann. of Math. (2) \textbf{116} (1982),
\href{https://doi.org/10.2307/2007065}{361--387}.

\bibitem{DH} H.~Davenport and H.~Hasse,
\emph{Die Nullstellen der Kongruenzzetafunktionen in gewissen
zyklischen F\"allen}, J. Reine Angew. Math. \textbf{172} (1935),
\href{https://doi.org/10.1515/crll.1935.172.151}{151--182}.

\bibitem{dF} A.~de Faveri, \emph{Optimal large sieve for fixed order characters},
\href{https://arxiv.org/abs/2610.04045v1}{arXiv:2610.04045v1}, 2026.

\bibitem{GaoPairs} Z.~Gao, \emph{A $13/15$ half-plane for unitary
Weil $L$-functions and signed Gaussian prime pairs},
\href{https://hexagonmath.org/2612.03421v1}{Hexagon 2612.03421v1}, 2026.

\bibitem{Gao} Z.~Gao, \emph{Unitary character moments and a zero-free
half-plane for unitary Weil $L$-functions},
preprint, \href{https://hexagonmath.org/2611.00334v1}{Hexagon 2611.00334v1}, 2026.

\bibitem{GL} L.~Goldmakher and B.~Louvel, \emph{A quadratic large sieve inequality over
number fields}, Math. Proc. Cambridge Philos. Soc. \textbf{154} (2013),
\href{https://doi.org/10.1017/S0305004112000370}{193--212}.

\bibitem{Hadamard1893} J.~Hadamard, \emph{\'Etude sur les propri\'et\'es
des fonctions enti\`eres et en particulier d'une fonction
consid\'er\'ee par Riemann}, J. Math. Pures Appl. (4)
\textbf{9} (1893), \href{https://www.numdam.org/item/JMPA_1893_4_9__171_0/}{171--215}.

\bibitem{StrictHaj} P.~Haj\l asz, \emph{Change of variables formula under minimal assumptions},
Colloq. Math. \textbf{64} (1993),
\href{https://doi.org/10.4064/cm-64-1-93-101}{93--101}.

\bibitem{HarcosBHM} G.~Harcos, \emph{The Bombieri--Hal\'asz--Montgomery inequality},
\href{https://www.renyi.hu/~gharcos/bombieri-halasz-montgomery.pdf}{notes},
2~pp.

\bibitem{StrictHL} G.~H. Hardy and J.~E. Littlewood,
\emph{A maximal theorem with function-theoretic applications},
Acta Math. \textbf{54} (1930),
\href{https://doi.org/10.1007/BF02547518}{81--116}.

\bibitem{HBquad} D.~R.~Heath-Brown,
\emph{A mean value estimate for real character sums},
Acta Arith. \textbf{72} (1995),
\href{https://doi.org/10.4064/aa-72-3-235-275}{235--275}.

\bibitem{HK} A.~Hoshi and K.~Kanai,
\emph{Davenport and Hasse's theorems and lifts of multiplication
matrices of Gaussian periods}, Finite Fields Appl. \textbf{84} (2022),
\href{https://doi.org/10.1016/j.ffa.2022.102101}{102101}.
Theorem numbering follows
\href{https://arxiv.org/abs/2105.14872v2}{arXiv:2105.14872v2}.

\bibitem{HuQRH} B.~Hu, \emph{A seven-eighths zero-free half-plane for unitary
Weil $L$-functions}, \href{https://hexagonmath.org/pdf/2610.00216v2}{Hexagon 2610.00216v2}, 2026.

\bibitem{Jensen1899} J.~L.~W.~V.~Jensen, \emph{Sur un nouvel et important th\'eor\`eme
de la th\'eorie des fonctions}, Acta Math. \textbf{22} (1899),
\href{https://doi.org/10.1007/BF02417878}{359--364}.

\bibitem{KPcorr} D.~A.~Kazhdan and S.~J.~Patterson,
\emph{Corrections to \textquotedblleft Metaplectic forms\textquotedblright},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{62} (1985),
\href{https://www.numdam.org/item/PMIHES_1985__62__203_0.pdf}{203}.

\bibitem{KP} D.~A.~Kazhdan and S.~J.~Patterson,
\emph{Metaplectic forms}, Publ. Math. Inst. Hautes \'Etudes Sci.
\textbf{59} (1984),
\href{https://doi.org/10.1007/BF02698770}{35--142}.

\bibitem{StrictKenig} C.~E. Kenig, \emph{Weighted $H^p$ spaces on Lipschitz domains},
Amer. J. Math. \textbf{102} (1980),
\href{https://doi.org/10.2307/2374173}{129--163}.

\bibitem{Kubota} T.~Kubota,
\emph{Some results concerning reciprocity law and real analytic
automorphic functions}, in 1969 Number Theory Institute,
Proc. Sympos. Pure Math. \textbf{20}, Amer. Math. Soc., Providence,
RI, 1971, 382--395.

\bibitem{LiuJoint} B.~Liu, \emph{Joint marked moments and
optimized zero-free half-planes for unitary Hecke $L$-functions},
\href{https://hexagonmath.org/2611.00421v2}{Hexagon 2611.00421v2}, 2026.

\bibitem{LiuFinite} B.~Liu, \emph{Masullo's trace comparison and the
extended Riemann hypothesis for finite-order Hecke characters},
\href{https://hexagonmath.org/2612.03173v1}{Hexagon 2612.03173v1}, 2026.

\bibitem{LiuMixed} B.~Liu, \emph{Mixed character moments and a zero-free
half-plane for unitary Hecke $L$-functions},
\href{https://hexagonmath.org/2611.00741v1}{Hexagon 2611.00741v1}, 2026.

\bibitem{LiuSel} B.~Liu, \emph{Selected character moments,
zero-free half-planes for Hecke $L$-functions over number fields,
and Quasi-Riemann Hypothesis},
\href{https://hexagonmath.org/2611.00082v1}{Hexagon 2611.00082v1}, 2026.

\bibitem{V} B.~Liu, \emph{A zero-free half-plane for unitary Hecke and Weil
$L$-functions and the quasi-Riemann hypothesis}, \href{https://hexagonmath.org/2612.03527v1}{Hexagon 2612.03527v1}, 2026.

\bibitem{ERH1922} B.~Liu, \emph{A zero-free half-plane for unitary
Hecke and Weil $L$-functions via cubic and sextic metaplectic covers},
\href{https://hexagonmath.org/2612.04021v1}{Hexagon 2612.04021v1}, 2026.

\bibitem{MM} P.~Mattila and M.~S.~Melnikov,
\emph{Existence and weak-type inequalities for Cauchy integrals of
general measures on rectifiable curves and sets},
Proc. Amer. Math. Soc. \textbf{120} (1994),
\href{https://doi.org/10.1090/S0002-9939-1994-1160305-3}{143--149}.

\bibitem{StrictMelas} A.~D. Melas,
\emph{The best constant for centered Hardy--Littlewood maximal inequality},
Ann. of Math. (2) \textbf{157} (2003),
\href{https://doi.org/10.4007/annals.2003.157.647}{647--688}.

\bibitem{MilneANT} J.~S.~Milne, \emph{Algebraic Number Theory},
\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{version 3.08}, 2020.

\bibitem{Milne} J.~S.~Milne, \emph{Class Field Theory},
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{version 4.03}, 2020.

\bibitem{E} OpenAI, \emph{The extended Riemann hypothesis for Dedekind
zeta functions}, \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026/paper.pdf}{December 11, 2026}.

\bibitem{PRtheta} OpenAI,
\emph{Primitive roots for every admissible integer base},
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Primitive-roots-for-every-admissible-integer-base-October-4-2026/primitive-roots-all-integer-bases.pdf}{October 4, 2026}.

\bibitem{Q} OpenAI, \emph{The quasi-Riemann hypothesis: a zero-free half-plane
$\Re s>7/8$}, \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-Quasi-Riemann-Hypothesis-September-30-2026/paper.pdf}{September 30, 2026}.

\bibitem{StrictOU} I.~Ostrovskii and A.~Ulanovskii,
\emph{On a problem of H.~Shapiro},
J. Approx. Theory \textbf{126} (2004),
\href{https://doi.org/10.1016/j.jat.2003.12.003}{218--232}.

\bibitem{Patterson} S.~J.~Patterson,
\emph{A cubic analogue of the theta series},
J. Reine Angew. Math. \textbf{296} (1977),
\href{https://doi.org/10.1515/crll.1977.296.125}{125--161}.

\bibitem{PL1908} E.~Phragm\'en and E.~Lindel\"of,
\emph{Sur une extension d'un principe classique de l'analyse
et sur quelques propri\'et\'es des fonctions monog\`enes dans le
voisinage d'un point singulier}, Acta Math. \textbf{31} (1908),
\href{https://doi.org/10.1007/BF02415450}{381--406}.

\bibitem{SteinShakarchi} E.~M.~Stein and R.~Shakarchi,
\emph{Complex Analysis}, Princeton Lectures in Analysis, vol.~II,
\href{https://press.princeton.edu/books/hardcover/9780691113852/complex-analysis}{Princeton University Press}, Princeton, 2003.

\bibitem{Stepanov} S.~A.~Stepanov, \emph{On the number of points of a hyperelliptic
curve over a finite prime field}, Math. USSR-Izv. \textbf{3} (1969),
\href{https://doi.org/10.1070/IM1969v003n05ABEH000834}{1103--1114}.

\bibitem{TateThesis} J.~T.~Tate, \emph{Fourier analysis in number fields and Hecke's zeta-functions},
in J.~W.~S.~Cassels and A.~Fr\"ohlich (eds.), Algebraic Number Theory,
Academic Press, London, 1967, 305--347.

\bibitem{TateWeil} J.~T.~Tate, \emph{Number theoretic background}, in Automorphic Forms,
Representations and $L$-Functions, Proc. Sympos. Pure Math. \textbf{33},
Part~2, Amer. Math. Soc., 1979,
\href{https://doi.org/10.1090/pspum/033.2/546607}{3--26}.

\bibitem{TitchmarshZeta} E.~C.~Titchmarsh, \emph{The Theory of the Riemann Zeta-Function},
2nd ed., revised by D.~R.~Heath-Brown, Clarendon Press, Oxford, 1986.

\bibitem{TitiGarloff} J.~Titi and J.~Garloff,
\emph{Matrix methods for the tensorial Bernstein form},
Appl. Math. Comput. \textbf{346} (2019),
\href{https://doi.org/10.1016/j.amc.2018.08.049}{254--271}.

\bibitem{WatkinsJ} M.~Watkins, \emph{Jacobi sums and Gr\"ossencharacters},
Publ. Math. Besan\c con Alg\`ebre Th\'eorie Nr. (2018),
\href{https://www.numdam.org/article/PMB_2018____111_0.pdf}{111--122}.

\bibitem{WeilJacobi} A.~Weil, \emph{Jacobi sums as ``Gr\"ossencharaktere''},
Trans. Amer. Math. Soc. \textbf{73} (1952),
\href{https://doi.org/10.1090/S0002-9947-1952-0051263-0}{487--495}.

\bibitem{WeilIndex} A.~Weil, \emph{Sur certains groupes d'op\'erateurs unitaires},
Acta Math. \textbf{111} (1964),
\href{https://doi.org/10.1007/BF02391012}{143--211}.

\end{thebibliography}
\end{document}